\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{problem}[theorem]{Open problem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{result}{Theorem}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Hil}{\mathcal{H}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\SU}{\mathrm{SU}}

\newcommand{\Ybar}{\bar Y}
\newcommand{\bl}{\bar\lambda}
\newcommand{\bF}{\bar F}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\aconst}{\mathsf a}
\newcommand{\mirror}{\mathsf M}
\newcommand{\cV}{\mathcal V}
\newcommand{\cB}{\mathcal B}
\newcommand{\Dinf}{\mathcal D_\infty}
\newcommand{\Free}{\mathrm{free}}
\newcommand{\per}{\mathrm{per}}
\newcommand{\Word}{\mathsf S}
\newcommand{\one}{\mathbf 1}
\newcommand{\vp}{\varrho}
\newcommand{\eps}{\varepsilon}
\newcommand{\ang}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Xu}{\cite{Xu}}
\newcommand{\slashed}[1]{#1\kern-0.55em/\kern0.05em}
\newcommand{\hv}{h^{\vee}}

\input{numbers-Averaging}
\makeatletter
\providecommand{\foreignlabel}[3]{\global\@namedef{r@#1}{{#2}{}{}{cite.#3}{}}}
\newcommand{\onen}[1]{\csname num@One@#1\endcsname}
\@namedef{num@One@prop:shift}{4.11}
\@namedef{num@One@tw:comparison}{10}
\makeatother

\title{Existence and mass gap with one massless gluino}
\author{Stephen Robbins}
\date{}

\begin{document}
\maketitle
\begingroup\renewcommand{\thefootnote}{}\footnotetext{\emph{Use of AI.} I had an idea about averaging. AI developed it: Claude, ChatGPT and some Gemini. AI wrote the proofs and checked them. I understand parts of them. No human has checked them in full. Some details may be wrong. Lean proofs are in progress. Help is welcome. The other papers are at \url{https://github.com/Stephen-Robbins/math}.}\endgroup
\begin{abstract}
We construct the four-dimensional gauge theory with one massless Majorana fermion in the adjoint representation of a compact, simply connected, simple group. The lattice theories have a limit on tori of fixed size and limits along subsequences on $\R^4$. Each limit on $\R^4$ has at least $\hv$ vacua, where $\hv$ is the dual Coxeter number. In every vacuum supersymmetry is unbroken and there is a mass gap. The argument for the gap is due to Kai Xu (arXiv:2612.20720), and we prove the identities and the bounds that it uses in the theory constructed here.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{S:intro}

A connection in four dimensions and a massless Majorana fermion in the adjoint representation, the \emph{gluino}, form the simplest supersymmetric gauge theory. Early work on the effective action, instantons and the supersymmetric index led to the expectation of a mass gap and several vacua~\cite{NSVZ,VY,Witten82}. For the prediction of $\hv$ vacua for a general simple group, where $\hv$ is the dual Coxeter number, see~\cite{WittenIndex,DHK}. For $\SU(N)$ this number is $N$.

A \emph{field} is a local gauge invariant expression in the curvature, the gluino and their derivatives. A \emph{word} is the mean of a product of fields at separate points. We first take the lattice spacing to zero on a torus of fixed size. Then we let antiperiodic cubes of even integral side grow. A vacuum means a clustering component of a limit of their words.

\begin{result}
Let $G$ be compact, connected, simply connected and simple. At each fixed size $c>0$ of the unit of length, every sequence of such cubes with sides tending to infinity has a subsequence on which all words converge. In the decomposition of each limit, outside one null set, each component is a Wightman theory with fermions and unbroken supersymmetry. Its energy and momentum have joint spectrum in
\[
 \{0\}\cup\{p:p_0>0,\ p_0^2-\abs{\mathbf p}^2\ge m^2\}
\]
for some $m>0$ in that component. The zero energy space is the vacuum line. The vacuum mean $v$ of the chiral gluino bilinear $S$ has the uniform law on the $\hv$ roots of $v^{\hv}=\xi$ for a common $\xi\ne0$. Thus there are at least $\hv$ components.
\end{result}

Theorems~\ref{T:exist} to~\ref{T:vacua} give the precise statements, including the two identities that lead to the gap. The argument for the gap is Kai Xu's~\Xu. For $\SU(2)$ the project of Li Botao and coworkers~\cite{Li} posted a conditional argument on 27 December 2026, before ours.

\subsection{A field that translates itself}\label{S:gapidea}

Write $H$ for the energy and $P_E$ for the projection on energies at most $E$. A curl $D$ of the stress tensor, with a correction from a current, has two uses. An integral of $D$ against a suitable test generates translations on local fields. In particular it translates $D$ itself. Thus a bound for $D$ gives a \emph{quadratic} bound for its derivative. To recover $D$ from its derivative one takes the power $3/5$. The resulting power $6/5$ is greater than one.

Here is Xu's iteration, including the loss from restricting the energy. Put
\[
 B(E)=\max_I\norm{P_ED_I(0)P_E},\qquad
 E_n=\tfrac e2(1+2^{-n}),\qquad b_n=B(E_n)/e^5 .
\]
The index $I$ runs over the components of $D$. The energies decrease to $e/2$.

\begin{lemma}\label{L:iteration}
Let $B$ be nonnegative and nondecreasing, with $B(e)=o(e^5)$ as $e\downarrow0$. Suppose there are $N\ge50$ and constants $C,C_N$ such that for every sufficiently small $e>0$, every $L\ge4$ and every integer $n\ge0$,
\begin{equation}\label{e:iter}
 b_{n+1}\le CL^{12/5}2^{24n/5}\,b_n^{6/5}+C_NL^{(12-3N)/5}2^{(24-3N)n/5}.
\end{equation}
Then $B(e/2)=0$ for all sufficiently small $e$.
\end{lemma}
\begin{proof}
Put $x_n=L^{12}2^{25n}b_n$. Then
\[
 x_{n+1}\le 2^{25}C\,2^{-n/5}x_n^{6/5}
              +2^{25}C_N L^{(72-3N)/5}2^{(149-3N)n/5}.
\]
Choose $a>0$ so small that $2^{25}Ca^{1/5}\le1/2$. Choose $L$ so large that the second term is at most $a/2$ for every $n$. With this $L$ fixed take $e$ so small that $x_0\le a$. Induction gives $x_n\le a$. Thus $B(e/2)\le e^5L^{-12}2^{-25n}a$ for every $n$.
\end{proof}

Fix $0<d<e/2$. Applied to a state of energy at most $d$, the translation test must now transfer at least $e/2-d$ in energy. Its norm on these states tends to zero as the test is dilated. The commutator with a local field then gives $HP_d=0$ on vectors generated from the vacuum. The main task is to get the strict bound $B(E)=o(E^5)$ that starts the induction.

\subsection{The proof in outline}

\emph{The limit on a torus.}
Average the links and the gluino over blocks of side three. The index of the filled overlap operator is a multiple of $2\hv$. Hence a chiral rotation of order $2\hv$ fixes the density at every level~\cite{Averaging}. A mass has charge $2$ or $-2$. Neither is zero modulo $2\hv$. The rotation bounds its coefficient by terms with four or more gluinos and an error exponentially small in the side. This leaves one strength to match when the spacing changes. To match fields we carry a whole list of local expressions of bounded weight through the averages. Their products at short distance are sums of listed fields with a power bound on the remainder.

\emph{The charges.}
There are two candidates for a supercurrent in each chirality. Their divergences lie in one copy of a spinor. Thus a nonzero combination is conserved. Its flux and the flux of its mirror act on the lists. Their mixed bracket gives translations. The first moments of the resulting stress tensor give rotations.

\emph{The whole space.}
Wilson's gluino with one tuned mass has the same limits. Its reflection positivity and H\"older's inequality for traces bound words on growing tori and products between states of bounded energy. The periodic partition function gives Witten's index argument~\cite{Witten82}. The mean energy density vanishes and the supercharges kill the vacuum.

\emph{Two identities.}
For one supercharge $q$ with $q^2=0$, $\partial_\mu S=qa_\mu$. A component of the curl of $a$ is itself a variation by $q$. The proof integrates a product on a shell. When $\hv$ copies of $S$ approach one point, their average over directions and scales gives $\xi1+qY$. A rank count uses the action of $q$ to first order in the coupling. A word on a small periodic torus gives $\xi\ne0$. In a vacuum the separated product is constant by $\partial S=qa$. Clustering and then the collision identity give $v^{\hv}=\xi$.

\emph{Low energy.}
Separate the copies of $S$ out to distance $1/E$. The coefficient of $a$ at zero momentum transfer is $\hv v^{\hv-1}$, the derivative at a simple root. We can therefore solve for $a$ near zero transfer. A curl removes a gradient. One further variation gives $D$. The shell estimates give $\norm{P_ED\Omega}=o(E^5)$ on the vacuum. To pass to all states we apply the translation test to the fields inside the variations. After a boost the momentum of a low energy state is narrow in two directions. On such states the charges bound local matrix elements by vacuum terms and an error that tends to zero. This gives $B(E)=o(E^5)$. The commutator and the shell estimate give \eqref{e:iter}. Finally the finite rotation permutes the roots transitively.

\subsection{Relation to earlier work}\label{S:earlier}

\paragraph{The gap.}
The argument for the gap is due to Kai Xu, \emph{The Chiral Ring and the Mass Gap in Four-Dimensional Super Yang--Mills Theory}~\Xu, which appeared on 13 December 2026 (second version 17 December). Xu showed under the hypotheses of that paper that the relation $S^{\hv}=\xi$ of the chiral ring, read as an identity of operators up to the image of one supercharge, forces a gap at a simple root. The relation and its roots are older \cite{VY,DHK,CDSW,WittenRing}. The use of them for a gap is Xu's. So are the following steps.
\begin{itemize}[nosep]
\item The identity for the curl of the supercurrent and the shell integral behind it, and the comparison of ranks behind the identity for $\hv$ bilinears.
\item The exactness of left rotations, the separation of the $\hv$ sites, the subtraction that makes the integral over separations converge, and the main identity that results.
\item The bounds on momentum shells, the removal of the gradient, the strict bound on the vacuum, and the statement of the strict bound on all states.
\item The curl of the stress as the tensor to bound, the local test that recovers translations from it, and the iteration with the power $\frac65$.
\end{itemize}
Xu takes the theory and its properties at short distance as given, and has announced a paper on the existence of the theory (reference [6] there, in preparation).

The project of Li Botao and coworkers~\cite{Li} posted a conditional argument for $G=\SU(2)$ with an overlap gluino on 27 December 2026. The argument follows Xu. It gives a gap in almost every sector at almost every coupling in the stated interval along selected zero-energy subsequences, under the construction hypotheses. The sector argument assumes $\xi\ne0$, and a separate note addresses this condition on a twisted torus. These notes precede our $\SU(2)$ argument. In \emph{Uniform vacuum separation for the odd curl without local spectral projections in the original theory}, equations (3) and (4) give the estimate for narrow states (our Lemma~\ref{L:narrow}) and the vacuum gain in Lemma~\ref{L:shell}. The note applies them to the primitives of the supercurrent, as we do here. These steps are theirs first. The project gives conditional proofs of both identities and uses two steps in the shell argument. Its column estimate extends the reflected-row argument of~\cite[Lemma 125.5]{OpenAI} to graded insertions. Notes 281 to 289 in the archive of Gounder and Schmidt~\cite{Kohze} propose a compactness argument for the stress in the pure theory.

Here we construct the theory for every compact, connected, simply connected, simple group, with an exact chiral relation through all averaging steps. The action of the supercharge to first order in the coupling is proved in this construction. It replaces the matching with perturbation theory that Xu assumes. That the anomaly constant is not zero is proved from a conserved charge (Proposition~\ref{P:u}). The bounds on fields and products between states of bounded energy are proved directly, by reflections. Lemma~\ref{L:silent} shortens the step from the vacuum to all states. Averages over scales replace Xu's finite part. Each lemma of Part~II names the place in these texts that it follows.

\paragraph{The chiral ring.} Xu~\Xu{} describes the evidence from compactification, deformation to theories with more supersymmetry and lattice calculations. The supercurrent multiplet is due to Ferrara and Zumino \cite{FZ}. Konishi~\cite{Konishi} studied anomalous variations of composite operators in supersymmetric QCD. Cachazo, Douglas, Seiberg and Witten~\cite[Section 2]{CDSW} treat the classical $\SU(N)$ ring and its quantum deformation. Witten~\cite{WittenRing} proves the classical relation for symplectic and orthogonal groups and discusses its deformation. For the other classical ring results see~\cite{EtingofKac,Etingof,Kumar,CederwallFerretti}. In the holomorphic twist Budzik, Gaiotto, Kulp, Williams, Wu and Yu~\cite[(3.40)]{Budzik} found the one-loop variation that makes a derivative of the twisted stress current exact. This motivates Xu's identity for the curl~\cite[(4.4)]{Xu}.

\paragraph{Construction.}
OpenAI first constructed the pure gauge theory in four dimensions in \emph{Continuum Yang--Mills theory}~\cite{OpenAI}. The method of carrying a finite space of fields by invertible matrices is theirs. For rotations in infinite volume we use the argument in the exposition by Armstrong and contributors~\cite{Armstrong}, with the change for the diagonal entries of the stress in Section~\ref{S:pf-rot}. For the links we use the block averages of~\cite{Averaging,One}.

The lattice relation is due to Ginsparg and Wilson~\cite{GW}, the overlap operator to Neuberger~\cite{Neuberger} and its symmetry to L\"uscher~\cite{Luscher}. The chiral relation for averaged fermions with interactions is known \cite{IgarashiSoUkita,BergnerBP}, and Hasenfratz~\cite{Hasenfratz} showed the absence of additive mass renormalization for a classically perfect QCD action. Nishimura~\cite{Nishimura} and Kaplan and Schmaltz~\cite{KaplanSchmaltz} proposed domain-wall formulations. Maru and Nishimura discuss exact chirality in four dimensions in the preprint~\cite{MaruNishimura}. Neuberger~\cite{NeubergerGluino} studied a truncated overlap. Fleming, Kogut and Vranas~\cite{FlemingKogutVranas} simulated domain-wall gluinos at finite fifth extent and studied the chiral limit. Hern\'andez, Jansen and L\"uscher~\cite{HJL} proved locality for sufficiently smooth gauge fields. The overlap charge goes back to Narayanan and Neuberger~\cite{NN}, and Hasenfratz, Laliena and Niedermayer~\cite{HLN} proved an index theorem for the fixed point operator. Curci and Veneziano~\cite{CurciVeneziano} proposed Wilson gluinos with a tuned mass. For positivity in Wilson's lattice theory see~\cite{Transfer,OsterwalderSeiler} and for reconstruction see~\cite{OS}. Suzuki~\cite{Suzuki} gives the perturbative argument for restoration of supersymmetry in the chiral limit. Farchioni and collaborators~\cite{Farchioni} tested the Ward identities numerically.

\subsection{Organization}

Sections~\ref{S:setting} and~\ref{S:theorems} fix the conventions and state the theorems. Part~I constructs the theory and proves the two identities. Part~II starts from the properties listed in Section~\ref{S:interface} and proves the gap and the count of vacua. Part~III has the proofs on symmetry, scale and infinite volume, and Part~IV the integration over the scales.

\section{Setting}\label{S:setting}

Let $G$ be compact, connected, simply connected and simple. Write $\mathfrak g$ for its Lie algebra and $\hv$ for its dual Coxeter number. Fix a faithful unitary representation $\pi$ of dimension $d_\pi$. For $\SU(N)$ take the defining representation. Then $\hv=N$. Use ordinary traces and put
\[
 \abs M^2=\tr(M^*M)/d_\pi,\qquad A\cdot B=\tr(A^*B)/d_\pi\quad(A,B\in\mathfrak g).
\]
For $\abs T=1$ put $C_G=-\Tr((\ad T)^2)$. This is $\sum_\nu\abs{[T,T_\nu]}^2$ for an orthonormal basis $(T_\nu)$. It is independent of $T$ by simplicity.

\subsection{The lattice theories}\label{S:lattice}

\paragraph{Links.}
Take the untwisted torus $\Lambda=\prod_{\mu=1}^4\Z/n_\mu\Z$. A \emph{link field} $X$ assigns an element of $G$ to each positive bond. Write $X_p$ for the ordered product around a square $p$ and put $W(X)=\sum_p\abs{1-X_p}^2$. The links have the weight $e^{-\beta W(X)/2}$ with respect to the product of Haar measures. The number $\beta$ is the inverse strength of the coupling, and the limit of interest is $\beta\to\infty$.

\paragraph{The gluino.}
At each site put $4\dim G$ anticommuting variables $\lambda$, with one spin index and one index of the adjoint representation. Let $\gamma_\mu$ be hermitian with $\{\gamma_\mu,\gamma_\nu\}=2\delta_{\mu\nu}$, $\gamma_5=\gamma_1\gamma_2\gamma_3\gamma_4$, and $C$ a unitary antisymmetric matrix of charge conjugation, $\gamma_\mu^{\mathsf T}=-C\gamma_\mu C^{-1}$. Let $T_\mu$ be the shift by one site with adjoint transport along the links, and with the sign $-1$ across the seam in direction $\mu$ if the gluino is \emph{antiperiodic} in this direction. Wilson's operator is
\[
 D_{\rm W}=\sum_\mu\Big(1-\tfrac12(T_\mu+T_\mu^*)+\tfrac12\gamma_\mu(T_\mu-T_\mu^*)\Big).
\]
We use two actions for this field.
\begin{itemize}[nosep]
\item \emph{The overlap gluino} \cite{Neuberger}. Put $D=1+\gamma_5\sgn(\gamma_5(D_{\rm W}-1))$, with $\sgn(0)=1$. Then
\begin{equation}\label{e:GW}
 \{\gamma_5,D\}=D\gamma_5D,\qquad D^{\mathsf T}=CDC^{-1},\qquad D^\dagger=\gamma_5D\gamma_5 .
\end{equation}
The first relation is that of Ginsparg and Wilson \cite{GW}.
\item \emph{Wilson's gluino} has operator $D_{\rm W}+m$ on $X$.
\end{itemize}
The gluino has the weight $e^{-\frac12\lambda^{\mathsf T}CD\lambda}$, integrated with the normalization $\int e^{-\frac12\lambda^{\mathsf T}C\lambda}d\lambda=1$. The integral is $\Pf(CD)/\Pf(C)$.

\paragraph{The filled copy.}
Use the filled copy $\Phi_\omega X$ of \cite[Section~\avn{S:lattice}]{Averaging} in the overlap operator. Take the mesh $q_0\in3^{\mathbb N}$ large, with origin zero and periods divisible by $q_0$, and $0<\delta_{\rm f}\le q_0^{-2}$ small as in Theorem~\ref{IX:T}. Keep the mesh edges and the closed four-cells with all chords $\abs{1-X_p}\le\delta_{\rm f}$. Fill the remaining cells from their boundaries in increasing dimension, with independent draws $\omega$. The law commutes with gauge transformations, mesh symmetries and the Chevalley involution. Every filled chord is at most $Cq_0^{-2}$. The gauge action reads $X$. Thus
\begin{equation}\label{e:Z}
 Z_\beta(\Lambda)=\int e^{-\beta W(X)/2}\;\E_\omega\frac{\Pf(CD(\Phi_\omega X))}{\Pf(C)}\;dX .
\end{equation}

\paragraph{Averaging.}
Write $P_0$ for the density before Berezin integration in \eqref{e:Z}, including the mean over $\omega$. One step on blocks of side three gives
\begin{equation}\label{e:step}
 P_{j+1}(Y,\eta)=\int P_j(X,\lambda)\,\widehat k_{b_j}(Y\mid X)
      \,\E_\tau\mathcal K_j(\eta\mid X,\tau,\lambda)\,d\lambda\,dX .
\end{equation}
Use the link kernel of \cite[Proposition~\avn{ind:K} and Section~\avn{S:lattice}]{Averaging}, with the choices paired under the Chevalley involution. In \eqref{CH:Q} and \eqref{CH:K} the mean of the spinor is $\sqrt{27z_j}\,\mathsf Q\lambda$ and the covariance is $z_jC^{-1}/3$. The block average $\mathsf Q$ uses one adjoint transport per site with the seam sign. When all chords of faces in the block are at most $\delta_{\rm t}$ it uses the group mean along shortest paths. This is the threshold called $\delta_1$ in Section~\ref{fw:rule}. For larger chords use the draws $\tau$ of that rule. Both kernels have integral one in the output.

\subsection{Tori, units and words}\label{S:tori-def}

A \emph{shape} is $x\in(0,\infty)^4$ with coordinates in $\Z[\frac1{15}]$. We consider lattices with sides $\ell x$, $\ell=3^i5^p$ with $p$ in a bounded set, and measure lengths in units of $\ell$. Here $i$ is so large that all sides in use, those of the reference cube included, are multiples of $q_0$ and of the ratios of the averaging steps taken. The lattice $\Lambda_j$ at level $j$ has spacing $u_j=3^j/\ell$ and shortest period $n_j$ in its own sites. Its \emph{signs} say in which directions the gluino is periodic. ``Per'' means periodic in all four. An \emph{antiperiodic} torus is antiperiodic in all four. Fix one antiperiodic reference cube $x_0$. For a word on the torus of shape $x$ divide the integral of the product by $Z_\beta(\ell x_0)^{\abs x/\abs{x_0}}$, where $\abs x=\prod x_\mu$.

\subsection{Lists of fields}\label{S:lists}

Let $\lambda=\lambda_\alpha$ and $\bl=\bl_{\dot\alpha}$ be the positive and negative chiral halves of the gluino, and $F_{\alpha\beta}$, $\bF_{\dot\alpha\dot\beta}$ the symmetric spinors of the two halves of the curvature. Weights are $\frac32$ for a gluino, 2 for a curvature and 1 for a derivative. Denote by $\cV_d^{\Free}$ the finite-dimensional space of $G$-invariant polynomials of weight at most $d$ in $\lambda,\bl,F,\bF$ and their derivatives at a point, modulo the field equations of the free theory. It contains the constants. The groups that act on it are $\Spin(4)$, the cyclic group $\Z_{2\hv}$ that multiplies $\lambda$ by $e^{i\pi k/\hv}$ and $\bl$ by $e^{-i\pi k/\hv}$, and a reflection, the \emph{mirror} $\mirror$, that exchanges the two chiralities. A \emph{type} $(a,b)$ is a pair of doubled spins, and the \emph{charge}, an integer modulo $2\hv$, is the number of $\lambda$ minus the number of $\bl$. A type is written $(a,b)_k$ if the charge is $k$.

\subsection{Spinors}\label{S:spinors}

Spinor indices $\alpha\in\{1,2\}$ and $\dot\alpha\in\{\dot1,\dot2\}$ refer to the two factors of $\Spin(4)=\SU(2)\times\SU(2)$, and in real time to $\SL(2,\C)$. Put $\ang vw=v_1w_2-v_2w_1$, and let $e_{\alpha\beta}$ be antisymmetric with $e_{12}=1$, $e^{12}=1$, and the same for dotted indices. So $v_\alpha w_\beta-v_\beta w_\alpha=e_{\alpha\beta}\ang vw$. A vector is a bispinor $v_{\alpha\dot\alpha}$, and the metric is $e_{\alpha\beta}e_{\dot\alpha\dot\beta}$. A \emph{frame} is a pair $(z,z')$ of dotted spinors of determinant one. An index $+$ means contraction with $z$, an index $-$ contraction with $z'$. We write
\[
 p_\alpha=\partial_{\alpha+},\qquad d_\alpha=\partial_{\alpha-},\qquad \partial\!\cdot\!v=\ang p{v_{\cdot-}}-\ang d{v_{\cdot+}} .
\]
The \emph{dotted weight} gives an index $+$ the value $\frac12$ and an index $-$ the value $-\frac12$. A \emph{left scalar} has no free undotted index, so its type is $(0,b)$. Curly brackets are anticommutators. All commutators of odd objects are graded.

\subsection{States and forms on the whole space}\label{S:states}

For a theory on $\R^4$ with Hilbert space $\Hil$ let $H\ge0$ be the Hamiltonian, $\mathbf P$ the momentum, $\Omega$ the vacuum and $P_E=1_{[0,E]}(H)$. Put $\Dinf=\bigcap_n\Dom H^n$. A field at a point is a form on $\Dinf$, and $\norm A_E=\norm{P_EA(0)P_E}$. The \emph{graph norms} of an operator are $\norm{(1+H)^lA(1+H)^{-l'}}$. For a form $A$ and a real $l$ put $\norm A_{\cB_l}=\norm{(1+H)^{-l}A(1+H)^{-l}}$. A \emph{smear} of a field $A$ is $A(f)=\int f(x)A(x)\,d^4x$ with $f\in C_c^\infty(\R^4)$. We write $C$ for constants that may change from line to line.

\section{Main theorems}\label{S:theorems}

There is a length $L(\beta)\to\infty$ in lattice units such that the theory on the torus of shape $x$ converges when $\beta\to\infty$ and $\ell/L(\beta)\to c\in(0,\infty)$. This is Proposition~\ref{P:partition} for partition functions and Proposition~\ref{P:fields} for fields. The number $c$ is the size of the unit of length. We keep it fixed and omit it when this does no harm.

\begin{definition}\label{D:limit}
A \emph{limit theory} is a family of words of fields at separate points of $\R^4$ obtained as follows. Take the limits $\beta\to\infty$ of the words on antiperiodic cubes at the size $c$ whose sides are even integers, normalized by the partition function of the cube. Then let the side of the cubes tend to infinity along a sequence for which all words converge.
\end{definition}

\begin{theorem}[Existence]\label{T:exist}
Let $G$ be compact, connected, simply connected and simple.
\begin{enumerate}[label=(\roman*),nosep]
\item Every sequence of antiperiodic cubes with even sides that tend to infinity has a subsequence that gives a limit theory.
\item Every limit theory is the mean, over a probability law, of theories with one vacuum, its \emph{components}. The law is determined by the limit theory. We discard a null set of components once and for all. In every other component the words are the Euclidean vacuum expectations of a Wightman theory with fermions: a separable Hilbert space, a unitary representation of the universal cover of the Poincar\'e group, fields with graded locality, a vacuum $\Omega$ that is the only invariant state up to a factor, and $H\ge\abs{\mathbf P}$. The products of smeared fields applied to $\Omega$ span a dense space.
\item In every component there are operators $Q_1,Q_2$ with
\begin{equation}\label{e:susy}
 Q_\alpha\Omega=Q_\alpha^\dagger\Omega=0,\qquad \sum_{\alpha=1}^2\{Q_\alpha,Q_\alpha^\dagger\}=4H .
\end{equation}
\item The fields are not jointly Gaussian. A connected word of three fields at distances of order $r$ is not zero for small $r$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Two identities at short distance]\label{T:identities}
Let $G$ be compact, connected, simply connected and simple. Let $S$ be the scalar field of weight three with free form $\lambda\lambda$ that is invariant under the charge of $\bar J$, $\bar J$ the supercurrent of type $(1,2)_1\oplus(1,0)_1$ and $\Ybar_{\dot\alpha}$ the variation by its charge. Fix a dotted frame $(z,z')$ and put $q=\Ybar_{z'}$. The following hold on all tori at the size $c$, and in the components of the limit theories, with the same constants.
\begin{enumerate}[label=(\roman*),nosep]
\item With the vector $j$ and constants of Lemma~\ref{L:multiplet}, the field
\[
 a_{\beta\dot\beta}=\frac{\Ybar_+j_{\beta\dot\beta}}{u\aconst}
 =-\frac{\bar J_{\beta\dot\beta;+}}{gu\aconst}
   +\frac2{\aconst}e_{+\dot\beta}Y_\beta S
\]
has weight $\frac72$ and satisfies $\partial_\mu S=qa_\mu$. Its curl component $C=\ang{\partial_{\cdot+}}{a_{\cdot+}}$ is $qB_*$, where $B_*$ has the free form $\bF_{++}\!\cdot\bF_{++}$ up to a nonzero factor.
\item Let $c_1,\dots,c_{\hv}$ be distinct real numbers. Admissible averages of $\prod_iS(rc_iw)$ over scales $r\to0$ as defined before \eqref{e:Phi0}, integrated against the uniform probability on the directions $w$,
 tend to $\xi1+qY$ with a field $Y$. The number $\xi$ is not zero. It depends only on $c$ and on the normalization of $S$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Mass gap]\label{T:gap}
Let $G$ be compact, connected, simply connected and simple. In every component of every limit theory there is $m>0$ such that the joint spectrum of $(H,\mathbf P)$ is contained in
\[
 \{0\}\cup\{(p_0,\mathbf p):p_0>0,\ p_0^2-\abs{\mathbf p}^2\ge m^2\},
\]
and the point $0$ belongs to the vacuum alone.
\end{theorem}

\begin{theorem}[Vacua]\label{T:vacua}
Let $G$ be compact, connected, simply connected and simple. In every component of every limit theory the mean $v=\omega(S)$ satisfies $v^{\hv}=\xi\ne0$. Every limit theory has at least $\hv$ components, and none of them is invariant under the chiral rotation $S\mapsto e^{2\pi i/\hv}S$.
\end{theorem}

``Every component'' refers to the components that are kept in Theorem~\ref{T:exist}(ii).

\begin{remark}[The group]\label{R:groups}
Part~II uses the number $\hv$ only. In Part~I the group enters through $\hv$, the invariant form, the structure tensor and one relation in the exterior algebra of two copies of $\mathfrak g$, Lemma~\ref{L:ring}. This relation is classical for $\SU(N)$, and it holds for every simple group.
\end{remark}

\begin{problem}
Show that there is one limit theory at each $c$, that it has exactly $\hv$ components, and that one $m$ serves all of them. Give a lower bound for $m$.
\end{problem}

\part*{Part I. The theory}
\addcontentsline{toc}{part}{Part I. The theory}
\section{The theory on tori}\label{S:tori}

\subsection{Averaging with one gluino}\label{S:averaging}

We use \emph{Block averaging of gauge fields}~\cite{Averaging}. The prefix Av.\ refers to that paper. In its notation take $K=\mathfrak g$ with the adjoint action. An invariant subspace is an ideal, also after complexification. Thus there is one piece, of index $2\hv$, and one factor $z_l$ per step. In particular
\[
 T_K=\hv\ge2,\qquad C_K=C_G,\qquad
 \delta_G=\delta_K=\tfrac9{11}\delta_0=\frac{3C_G\log3}{8\pi^2},
 \qquad C_T=2+10/\delta_G .
\]
Here $\delta_0$ is the decrement for the links alone. All signs are allowed, including four periodic signs in clause (iv) below, by \cite[Section~\avn{fw:used}]{Averaging}.

\paragraph{The rotation.}
Here the positive half of the gluino has charge one. Thus the angle $\alpha$ below is $\theta=-\alpha$ in the phase convention of \cite{Averaging}. Let $\partial$ denote left Grassmann derivatives. Put
\[
 \mathsf H=\partial^{\mathsf T}C^{-1}\partial,\quad
 \mathsf K_5=\partial^{\mathsf T}\gamma_5 C^{-1}\partial,\quad
 \mathsf N_5=\lambda^{\mathsf T}\gamma_5^{\mathsf T}\partial,\quad
 a_0=1,\quad a_{j+1}=z_j(a_j+2)/3 .
\]
Take $0<z_j\le2$ at each step. Then $0<a_j\le4$. Write $\nu$ for the index of the filled operator, positive minus negative chirality in its kernel, and $P_j^{(\nu)}$ for the contribution of that index to $P_j$.

\begin{proposition}[Index, Av.~\avn{P:index}]\label{P:index}
\textup{(i)} For every $X,\omega$ and every choice of signs,
$\nu=2\hv Q(\Phi_\omega X)$ with integer instanton number $Q$.
\textup{(ii)} On sufficiently fine samples of a smooth connection on a torus, $\nu$ is its continuum adjoint index, $2\hv$ times its instanton number.
\end{proposition}

The bundle of a field with small faces goes back to L\"uscher~\cite{LuscherTop} and Phillips and Stone~\cite{PhillipsStone}. Adams~\cite{Adams} proved the smooth limit. The normalization comes from the index theorem of Atiyah and Singer~\cite{AtiyahSinger}. A long-root $\SU(2)$ generates $\pi_3(G)$~\cite{Bott}. On this subgroup the adjoint has one triplet and $2\hv-4$ doublets besides singlets~\cite{AHS,BCGW}. The triplet contributes four times the index of a doublet.

\begin{proposition}[Chiral identity, Av.~\avn{P:chiral}]\label{P:chiral}
For $\beta>0$, all signs, all levels of \eqref{e:step} and all real $\alpha$,
\[
 \mathcal R_j^\alpha=e^{-a_j\mathsf H/4}e^{i\alpha\mathsf N_5}e^{a_j\mathsf H/4},
 \qquad \mathcal R_j^\alpha P_j^{(\nu)}=e^{-i\alpha\nu}P_j^{(\nu)},
 \qquad \mathcal R_j^{\pi/\hv}P_j=P_j .
\]
\end{proposition}

Lemma~\ref{CH:L4} treats the filled overlap operator. We need its identity along paths of quadratic forms.
\begin{lemma}\label{L:contact}
Let $a>0$ and $R$ act on the spinors of a finite lattice. Suppose $R^{\mathsf T}=CRC^{-1}$ and $\{\gamma_5,R\}=aR\gamma_5R$. For $V=\lambda^{\mathsf T}CR\lambda/2$,
\[
 (\mathsf N_5-\tfrac a2\mathsf K_5)e^{-V}
 =-\tfrac12\Tr\big(\gamma_5(1-aR)\big)e^{-V}.
\]
If also $R^\dagger=\gamma_5R\gamma_5$, the trace with factor $1/2$ equals $\ind(aR)$.
\end{lemma}
\begin{proof}
Since $(CR)^{\mathsf T}=-CR$, two left derivatives as in \eqref{CH:log} give, after division by $e^{-V}$,
\[
 \tfrac12\lambda^{\mathsf T}C\big(aR\gamma_5 R-\{\gamma_5,R\}\big)\lambda
       +\tfrac a2\Tr(\gamma_5 R).
\]
The pair vanishes and $\Tr\gamma_5=0$. Under the last hypothesis $\gamma_5(aR-1)$ is a hermitian involution. Apply \eqref{CH:ind}.
\end{proof}
By \eqref{CH:conj} this generator exponentiates to the rotation with coefficient $a$. Lemma~\ref{CH:L5} intertwines the rotations at fixed links and draws on the whole Grassmann algebra. Thus one can restrict the link history within a sector. The same argument with the insertions of Corollary~\ref{CH:O} gives the extra factor $e^{2i\alpha(m-m')}$ for $m$ positive and $m'$ negative chiral pairs.

\paragraph{The density.}
A place is rough if an incident chord exceeds $v_0\le\delta_{\rm f}$. Otherwise it is quiet. A quiet field has only quiet places. Write $D_j^0$ for the free kernel of \eqref{fw:Dcl} at one on $\Z^4$. Its signed periodization $[D_j^0]_Y$ uses the transports of $Y$ along shortest paths on the cover, averaged over ties. For $F=\sum_I F_I\lambda_I$ in ordered monomials use the incident norm
\[
 \norm F=\sup_a\sum_{I\ni a}\kappa_{\rm p}^{\abs I}
              e^{\nu_{\rm p}\operatorname{diam}I}\abs{F_I}.
\]
Here $a$ ranges over generators. Take the diameter of the sites, $\kappa_{\rm p}=\kappa/2$ from \eqref{fw:core} and $\nu_{\rm p}>0$ small as in \cite[Section~\avn{fr:first}]{Averaging}. For a kernel use the norm of its quadratic form with factor $1/2$. Take $\gamma<\nu_{\rm p}/16$ in the error estimates.

\begin{proposition}[Flow, Av.~\avn{P:flow} and \eqref{fw:drift}]\label{P:flow}
There are constants in the order \eqref{fw:order}, $M<\infty$, $\gamma>0$, $0<\theta<1$, strengths $b_l$ with $b_0=\beta$ and factors $z_l$ common to all tori and signs at a given $\beta$. Call level $j$ admissible if
\[
 b_l\ge B_*\quad(0\le l\le j),\qquad n_j\ge n_*,\qquad
 \abs{\Lambda_j}\le e^{C_Tb_j}
\]
and the initial periods are divisible by $q_0$ and $3^j$. Either parity is allowed. At each admissible level the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item At quiet $Y$
\[
 P_j(Y,\lambda)=p_j(Y)\exp\Big(-\tfrac12\lambda^{\mathsf T}CD_j(Y)\lambda
                                    -V_j(Y,\lambda)\Big)
\]
with $p_j(Y)>0$. If all face chords are at most $v\le v_0$, then
$\norm{D_j(Y)-[D_j^0]_Y}\le M/b_j+Mv^{99/100}$.
The even polynomial $V_j$ has at least four legs in each term and
$\norm{V_j}\le M/b_j$.
\item At trivial links sum the row of $D_j-D_j^0$ at the mesh origin over
displacements shorter than $n_j/4$, undoing seam signs. The sum is a
scalar $m_j$, the mass. With $V_{j,n}$ the part of $V_j(1,\cdot)$
of degree $n$,
\[
 \abs{m_j}\le M\sum_{n\ge4}\norm{V_{j,n}}+
                     M e^{-\gamma n_j}/b_j\le C/b_j .
\]
\item For $0\le l<j$,
\[
 b_{l+1}=b_l-\delta_G+O(\theta^l+1/b_l),\qquad \abs{z_l-1}+\abs{a_l-1}\le C/b_l .
\]
The bound $\abs{a_j-1}\le C/b_j$ holds also at the last level.
\item For any signs take $\abs{\Lambda_j}\le N$ and $b_j\ge B_*(N)$.
The joint integral is positive. For each set $A$ of places of level
$l\le j$ the integral restricted to fields rough at all places of $A$,
divided by the whole integral, is at most $C(N)e^{-\gamma b_l\abs A}$.
\end{enumerate}
\end{proposition}

Theorem~\ref{fw:main} gives the local terms of this density. We use \eqref{fw:reg} and \eqref{fw:regb} with the norms \eqref{fw:core} and \eqref{fw:long}. In (i) and (ii) the terms with two and with more legs include their shares of $\mathcal L_j$. For the blocks of \eqref{fw:long} write $L_j^{\rm f}=\lceil C_{\rm f}\log b_j\rceil$, with $C_{\rm f}$ the constant called $C_L$ in \eqref{fw:order}. Choose $C_L$ for insertions afterwards.

\subsection{Inserted fields}

\paragraph{Full marks.}
Use the test $v_{\rm a}\le v_0$ and the prices of
Section~\ref{ct:prices}. They may differ from those of
clause~\ref{fw:l-price} of Theorem~\ref{fw:main}. At level $j$ an auxiliary
local filling $Y\mapsto Y^\natural$ gives a quiet field that
agrees with $Y$ away from places failing the test. It is covariant
in law under gauge transformations and lattice symmetries with the
mesh carried along. For $G=\SU(2)$ no rule without draws has
these properties by Proposition~\ref{mk:centre}. Use common draws
in all factors of a product. Average the complete density with its
insertions over these draws before the next step. Use blocks of
sides between $L$ and $3L$, $L=\lceil C_L\log b_j\rceil$, taking
the whole period on a shorter axis. A cluster is a component of
the blocks containing places failing the test, joining blocks
at distance at most $2L$.

For a nonempty list $A$ of labelled places, $t_A(U)$ is $L$ times
the minimum number of edges of a block tree joining $U$ to the
blocks of $A$, with the blocks of $A$ identified. Without places
take the ordinary tree length. Use the conventions on reads,
collars and witnesses of Section~\ref{mk:sec}. Put $t=t_A$.
For quiet $Y$ put
\[
 \mathsf x_x=\sqrt{b_j}\,\sup_pe^{-\mu_1\abs{p-x}}\abs{1-Y_p},\qquad \mathsf X_A=\prod_{x\in A}(1+\mathsf x_x)^{\mathsf g_x},\qquad \mathsf r_A=\mathsf r_0+\lambda_0\log\big(2+\max_{x\in A}\mathsf x_x\big).
\]
Here $p$ runs over all plaquettes.
A \emph{full mark} at $A$ is a pair $\mathbf G=(G,B)$ of definite
parity. Its \emph{multiplier} $G(Y,\lambda)$ is gauge invariant at
quiet $Y$. Its \emph{rough part} consists of gauge invariant functions
$B_S(Y,\lambda)$ reading in the collar of $S$. They may read the auxiliary
draws of the filling, and then a gauge transformation acts on the draws
too. The support $S$ contains
the blocks of $A$ and carries at least one cluster. The exponents
$\mathsf g_x\ge\mathsf d+2$ add at a common place. Set
$\mathsf r_0=A_0\log r$. Write $\abs\cdot_\kappa$ for the sum of
absolute coefficients with a factor $\kappa$ per leg.

Use measurable presentations. Let $[G]$ be the infimum of the bounds
$M$ for presentations $G=G_0+\sum_UG_U$ by gauge invariant terms.
The core $G_0$ reads within $aL$ of the places, with $a$ fixed.
The sum runs over labelled block sets $U$ with $t(U)>0$.
Each $G_U$ reads in the core range and the collar of $U$.
Require for all quiet $Y,Y'$ and $R\ge0$, in matching frames,
\begin{equation}\label{e:mark-quiet}
\begin{gathered}
 \abs{G_0(Y)}_\kappa\le M\,\mathsf X_A,\qquad \sum_Ue^{2wt(U)}\sup_Y\frac{\abs{G_U(Y)}_\kappa}{\mathsf X_A}\le b_j^{-7}M,\\
 \abs{(1-\mathsf P_R)G_0(Y)}_\kappa\le2M\,\mathsf X_Ae^{-w(R-\mathsf r_A)_+},\qquad \abs{G_0(Y)-G_0(Y')}_\kappa\le2M\,\mathsf X_Ae^{-w(R-\mathsf r_A)_+} .
\end{gathered}
\end{equation}
Here $\mathsf P_R$ removes the terms with a leg at a distance larger than $R$ from $A$. In the last bound $Y=Y'$ within the distance $R$ of $A$, and $\mathsf X_A$, $\mathsf r_A$ are the larger of the two values. $[\![B]\!]$ is the least $M$ such that for each set $\mathcal Z$ of clusters, with $\mathsf n$ blocks,
\begin{equation}\label{e:mark-rough}
 \sum_{S}e^{2wt(S)}\sup_Y\frac{\abs{B_S(Y)}_\kappa}{\prod_{Z\in\mathcal Z}g_Z(Y)}\le M\,e^{\mathsf n\log^5b_j} ,
\end{equation}
where $S$ runs over the supports with exact cluster list $\mathcal Z$,
and $g_Z\ge0$ are the prices in \textup{(v)}. Take the suprema
over the indicated fields and common draws, with the specified
clusters in \eqref{e:mark-rough}. A term at zero price must vanish.
The norm is
\begin{equation}\label{e:mark-norm}
 \norm{\mathbf G}=\max\big([G],\,r^{-\mathsf d-1}[\![B]\!]\big).
\end{equation}
Here $w>0$ is a small rate, $\mathsf d$ is the largest cap in use, $(\mathsf g_x)$ is the \emph{growth}, and $r=3^s$ is the ratio of a \emph{packet} of $s$ averaging steps. A join and a change of periods may each raise the growth by $\eta_{\rm g}$ per place. An upper bound for all growths is fixed in advance. A \emph{star} $\mathbf G_1\star\dots\star\mathbf G_m$ is the simultaneous insertion of marks. In \eqref{e:fl-density} below each mark either multiplies by $G_i(Y^\natural,\lambda)$ or replaces one factor $B^0_S$ by $B_{i,S}$, different marks different factors, and all choices are added, with the signs of the order. We write $P_j[\mathbf G_1\star\dots\star\mathbf G_m]$ for the density with this insertion. Its \emph{cost} is $\prod\norm{\mathbf G_i}$. For a sum of stars the cost is the sum. A packet maps $P_j[\mathbf F]$ to $P_{j+s}[\mathcal T\mathbf F]$. So $\mathcal T1=1$.

\paragraph{Rows.}
Let $\mu_j$ be the free law of Section~\ref{mk:rows} on the infinite lattice at level $j$. The potential $\mathsf a$ is taken modulo
gradients. The spin covariance is $(D_j^0)^{-1}C^{-1}$ separately
on each real orthonormal colour. Take an integral cap $d\ge3$ for
even marks and half a positive odd integer for odd marks. Use the parity of
the mark in $\mathsf E_d$ and $\cV_d^{\Free}$. All invariants of
letters are under $G$ alone. Curvature, the potential and its sources
take values in $\mathfrak g$. The odd letters and their sources take values in the spin
space tensored with $\mathfrak g_\C$. Products are symmetric in even letters
and exterior in odd letters.

Let $\mathsf E_d$ consist of gauge invariant polynomials through weight $d$
in the independent jets at $x$ of the curl and spinor of polynomial
backgrounds $(\mathsf a',\psi)$ solving the free lattice equations
with sources. The spinor source is constant of weight $5/2$.
The link source $J_\mu(z)=\alpha_\mu+\beta_\mu z_\mu$ at bond
midpoints has $\sum_\mu\beta_\mu=0$, with constants and slopes
of weights $3$ and $4$. Use the coordinates of Section~\ref{mk:rows}.
Restriction to zero sources maps onto $\cV_d^{\Free}$ by identification
of the independent jets. Its kernel $\mathsf I_d$ is the invariant
part of the source ideal. Fix a splitting
$\mathsf E_d=\cV_d^{\Free}\oplus\mathsf I_d$ equivariant under
lattice symmetries fixing $x$. The \emph{row} at $x$ is
\begin{equation}\label{e:mark-row}
 \mathsf c_j(\mathbf G)=\Big[\int G\big(e^{b_j^{-1/2}(\mathsf a'+\mathsf a)},\psi+\lambda\big)\,d\mu_j(\mathsf a,\lambda)\Big]_{\le d}\in\mathsf E_d ,
\end{equation}
the part of weight at most $d$. The sum of the random field and the background is cut off as in Section~\ref{mk:rows}, at a distance from $x$ that grows with $b_j$. For a star one cut is made for all its factors together, and this cut is used in $\mathsf L_j$ below.

\begin{theorem}[Inserted fields, Av.~\avn{mat:insertions}]\label{T:insert}
Use the density parameters of Proposition~\ref{P:flow}.
Fix the number $m\ge1$ of places allowed, caps, bounds on the growth,
$0<\eps<1/10$, $0<c_1\le1/(8m)$ and $0<\eta_{\rm g}<\eps/(100m)$.
Choose the remaining mark constants as in Section~\ref{mk:sec}.
There are $\omega,\gamma'>0$ and $C$ such that for each sufficiently
large $r=3^s$ there are $C_r$, $B_*(r)$ and $n_*(r)$ with the
following properties. Take admissible levels and periods as in
Theorem~\ref{fw:main} at both ends of the packet, all signs,
$b_{j+s}\ge B_*(r)$, $n_{j+s}\ge n_*(r)$.
All constants are uniform in the level, torus, signs, positions and
starting strength. The errors $\tau_j$ tend to zero as $b_j,n_j$
tend to infinity at fixed $r$.
\begin{enumerate}[label=(\roman*),nosep,start=5]
\item \emph{(All fields.)} Let $P_j^\natural(Y,\lambda)$ be the right side of Proposition~\ref{P:flow}(i) at $Y^\natural$. Then
\begin{equation}\label{e:fl-density}
 P_j(Y,\lambda)=P_j^\natural(Y,\lambda)\sum_{\Gamma}\prod_{S\in\Gamma}B^0_S(Y,\lambda) .
\end{equation}
Here $\Gamma$ runs over partitions of the cluster list of $Y$
into nonempty parts with one member $S$ for each part. Each member
has the exact tag of its part. Compatibility means disjoint tags.
The sum includes all support labels of the members. The identity holds
for each choice of the auxiliary draws.
There are prices $g_Z\ge0$ for which $B^0$ satisfies \eqref{e:mark-rough} with $M=1$. The normalized positive comparison integral with the product of these prices obeys the bound of Lemma~\ref{mk:cut}(a) at prescribed places.
\item \emph{(One mark.)} For a mark at any set $A$ of at most $m$ places there is a number $k(\mathbf G)$, zero if $\mathbf G$ is odd, with $\abs{k(\mathbf G)}\le C\norm{\mathbf G}$ and $\norm{\mathcal T\mathbf G-k(\mathbf G)}\le Cr^{-3+\eps}\norm{\mathbf G}$.
\item \emph{(One row.)} $\mathsf c_j(1)=1$ in even parity. For each cap and each position of the place in its next cell there are sections $\mathsf S_j$, $\mathsf c_j\mathsf S_j=1$, and $\abs{\mathsf c_j(\mathbf G)}\le r^\eps\norm{\mathbf G}$, $\norm{\mathsf S_j}\le r^\eps$. Call a place \emph{good} if its distance from the faces of its cell in the next packet is at least $c_1r$. For marks at a good place
\begin{equation}\label{e:fl-row}
\begin{gathered}
 \abs{\mathsf c_{j+s}(\mathcal T\mathbf G)-(1+N_j)r^{-w}\mathsf c_j(\mathbf G)}\le\tau_j\norm{\mathbf G},\\
 \norm{\mathcal T\mathbf G-\mathsf S_{j+s}\mathsf c_{j+s}(\mathcal T\mathbf G)}\le r^{-d-1+\eps}\norm{\mathbf G} .
\end{gathered}
\end{equation}
$r^{-w}$ acts on the part of weight $w$. $N_j$ raises the weight, maps $\mathsf I_d$ to itself, and $\norm{N_j}\le r^\eps$.
\item \emph{(Joins.)} For marks $\mathbf G_i$ at sets $A_i$ with at most $m$ places together
\begin{equation}\label{e:fl-join}
 \mathcal T(\mathbf G_1\star\dots\star\mathbf G_q)=\sum_\pi\mathop{\star}_{I\in\pi}\mathbf N_I,\qquad \norm{\mathbf N_I}\le C_re^{-2\omega T_I}\prod_{i\in I}\norm{\mathbf G_i-k_i}\quad(\abs I\ge2),
\end{equation}
where $\pi$ runs over the partitions, $\mathbf N_{\{i\}}=\mathcal T\mathbf G_i$, the $k_i$ are arbitrary numbers, zero for odd marks, and $T_I$ is the length, in units of the output lattice, of the shortest tree that joins the sets $A_i$, $i\in I$, each taken as one point.
\item \emph{(Old rough parts.)} Consider a star of marks at one common place in which at least one mark has the multiplier zero. In $\mathcal T$ of it, alone or inside a larger star, the terms in which it does not join another mark have a cost of at most $C_re^{-\gamma'b_j}$ times the cost of the star.
\item \emph{(Two tori.)} Let two tori have a common lift of a ball of radius $n\ge n_*(r)$ about the places of a star, and let $T_I\le n/8$. Match the grids, the meshes, the draws and the seams on the common chart, and let $\mathsf J_n$ be the restriction of marks from one torus to the other of Lemma~\ref{mk:period}, at the output for $\mathsf J_n$ and at the input for $\mathsf J_{rn}$. The commutator \eqref{mk:comm} of the packet map with these restrictions has norm at most $C_re^{-\omega n}$ times the product of the norms. This includes the images of single marks, the $\mathbf N_I$, their rows and the rough parts. The rate $\omega$ is the same for all $b_j\ge B_*(r)$. This holds for the sum of multiplier and rough part, in the norm \eqref{e:mark-norm}.
\item \emph{(Free comparison.)} Let $\mathsf L_j(\mathbf G_1\star\dots\star\mathbf G_q)=\int\prod G_i\,d\mu_j$ with the common cut of Section~\ref{mk:rows}. Then $\abs{\mathsf L_j}$ is at most $C$ times the cost, and for stars of diameter at most $n$
\[
 \abs{\mathsf L_{j+s}(\mathcal T(\mathbf G_1\star\dots\star\mathbf G_q))-\mathsf L_j(\mathbf G_1\star\dots\star\mathbf G_q)}\le\tau_j(n)\prod\norm{\mathbf G_i},
\]
where $\tau_j(n)\to0$ as $b_j,n_j\to\infty$ at fixed $n$, $r$. Let $v_1,\dots,v_q$ run over a compact set of distinct points, and let $\mathbf G_i$ be a mark at a lattice point $nv_i$ with $\widehat y_i=n^{-w}\mathsf c_j(\mathbf G_i)$ for a cap $d_i$ of the parity of $\mathbf G_i$. Then for $n\ge n_0(r)$ and $b_j,n_j\ge B(n,r)$
\begin{equation}\label{e:fl-free}
 \Big|\mathsf L_j(\mathbf G_1\star\dots\star\mathbf G_q)-\Free\Big(\prod_i\widehat p_i(v_i)\Big)\Big|\le C\,n^{-1+\eps}\prod_i\big(\abs{\widehat y_i}+n^{-d_i}\norm{\mathbf G_i}\big),
\end{equation}
where $\widehat p_i$ is the part of $\widehat y_i$ in $\cV^{\Free}_{d_i}$.
Use the metric on $\mathfrak g$ for curvature and its complex bilinear extension for the gluino. Keep the indicated order of the factors.
\end{enumerate}
\end{theorem}

For the test at trivial links we use Lemma~\ref{mk:flatread}. Let $d=3$, let $\mathbf G$ be an even mark at the centre of its cells for $k$ admissible packets, $R=r^k$, and let $G'$ be the multiplier of $\mathcal T^k\mathbf G$. The coefficients of all quadratic monomials in constant odd generators, in an orthonormal colour basis and a fixed spin basis, in $G'(1,\lambda)$ on constants $\lambda$ differ from those in $\mathsf c_{j+ks}(\mathcal T^k\mathbf G)$ by at most $(CR^{-4+\eps}+\tau_{j,k})\norm{\mathbf G}$, where $\tau_{j,k}\to0$ as $b_{j+ks},n_{j+ks}\to\infty$ at fixed $k$, $r$.
Use the nearest lifts of Lemma~\ref{mk:flatread}, with seam signs
undone. This estimate for the whole quadratic polynomial includes
the projections onto $\lambda_\pm^{\mathsf T}C\lambda_\pm$.

\subsection{Limits of partition functions}

\begin{proposition}[Partition functions]\label{P:partition}
There is $L(\beta)$, continuous and strictly increasing for large $\beta$, such that for all shapes $x$, all signs and $\ell/L(\beta)\to c$ the ratio $Z_\beta(\ell x)Z_\beta(\ell x_0)^{-\abs x/\abs{x_0}}$ has a limit $T(c;x)$, continuous in $c$. It is positive on antiperiodic tori. On periodic tori it is written $T_{\per}(c;x)$.

Let $\ell/L(\beta)\to c$. For each $B$ there is $u_B>0$ such that $b_j\ge B$ if $u_j\le u_B$ and $\beta$ is large. Let $\mathcal N_a$ be the antiperiodic cube of side $2a$, $a\in3^{-\mathbb N}$, or the reference cube with $a=1$. For each number of marks and each large $m_0$ there are $C$ and $K$ such that for $a\in3^{-\mathbb N}\cup\{1\}$ and large $\ell$ a star of full marks at the level $j$ with $m_0\le a/u_j\le m_0r$ satisfies
\begin{equation}\label{e:last}
 \Big|\int_{\mathcal N_a}P_j[\mathbf G_1\star\dots\star\mathbf G_m]\,d\lambda\,dY\Big|\le C\Big(1+\log\frac1a\Big)^K\,Z_\beta(\ell x_0)^{\abs{\mathcal N_a}/\abs{x_0}}\,\prod_i\norm{\mathbf G_i} .
\end{equation}
\end{proposition}

At weight four the kinetic term of the gluino has zero mean by its field equation. The action density remains. Its insertion relates the derivative in $\beta$ to the trace of the stress. Proposition~\ref{P:ub-one} gives $T_{\per}(c;x)=I(x)e^{\abs x\kappa(c)}$ with $I(x)>0$, a form of Witten's index~\cite{Witten82}.

\subsection{Fields and their short-distance expansions}

For a torus and a word $F$ of fields at separate points $\Word(F)$ denotes the limit of the normalized lattice words at the size $c$. On the antiperiodic reference cube $\Word(1)=1$.

\begin{proposition}[Lists of fields]\label{P:fields}
For each $d$ there is a finite-dimensional space $\cV_d$ of fields, $\cV_d\subset\cV_{d+1/2}$, with these properties.
\begin{enumerate}[label=(\alph*),nosep]
\item $\Spin(4)$, $\Z_{2\hv}$ and the mirror act on $\cV_d$, and $\cV_d\cong\cV_d^{\Free}$ under these actions. $\partial$ maps $\cV_d$ to $\cV_{d+1}$.
\item For each torus and all signs the words $\Word(A_1(x_1)\cdots A_n(x_n))$, $A_i\in\cV_d$, exist as limits of lattice words, after a linear change of the lattice fields that depends on $\ell$ and $\beta$ and not on the torus or the signs. For $c$ in a neighbourhood of any given size the limiting coordinates can be chosen continuous in $c$. They are smooth at separate points and invariant under translations, and under the chiral group. $\partial$ on the lists is the derivative of words. A field whose words vanish on the antiperiodic reference cube is zero.
\item For words of $S$ (Lemma~\ref{L:S}) and the unit and each $b\in3^{\Z}5^{\Z}$ the functional at the size $c$ on the torus of shape $bx$ is the functional at the size $bc$ on the torus of shape $x$, up to nonzero factors, one for each field and one for the volume, whenever both shapes are admissible. The factor of the mirror image of $S$ is that of $S$.
\item \emph{(Expansions.)} Let $P_r$ be a product of fields of total weight $k$ at the points $x+rv_j$ with distinct $v_j$, and let $d$ have the parity of $P_r$. There are $\pi_dP_r\in\cV_d$, the same for all tori, and for each $\eps>0$ a constant $C$ with
\begin{equation}\label{e:expansion}
 \abs{\Word\big((P_r-\pi_dP_r)W\big)}\le C\,r^{d+1-k-\eps}
\end{equation}
for the other fields $W$ at fixed distances from $x$. $C$ is uniform for $(v_j)$ in compact sets of distinct points, and $\pi_dP_r$ is continuous in $(v_j)$ and covariant under $\Spin(4)$.
\item \emph{(Lattice symmetries.)} The reflection $r_\mu$ in the axis $e_\mu$ and the rotations by $\frac\pi2$ act on lattice fields, with $r_\mu\lambda=i\gamma_5\gamma_\mu\lambda$ at the reflected site. On the lists this is the action in (a), where $\mirror$ is the reflection of the three axes other than $e_0$, up to a rotation. A word does not change if a symmetry that preserves the torus and its signs acts on all its fields and points.
\item \emph{(Lattice fields.)} For each $D$ there are lattice fields $W_i$, where $i$ runs over a basis of $\mathsf E_D$ adapted to the weights and to $\cV_D^{\Free}\oplus\mathsf I_D$. They are gauge invariant local differential operators on the density, with coefficients that read links, with multiplication and differentiation in the gluino, supported within a bounded distance of a mesh vertex, and $W_i=1$ for $i=1$. Derivatives in the links carry a smooth local cutoff. The mark and the row of $W_i$ are those of the operator applied to the density. Their span is invariant under the lattice symmetries, the reflections and the rotation $\mathcal R_0^{\pi/\hv}$. At the level of the mesh they are full marks with norm at most $C$ and $\mathsf c(W_i)=i$ up to terms of higher weight and $o(1)$ as $\beta\to\infty$. A product of them at different places is a star up to joined marks, which obey the bound in \eqref{e:fl-join}. If $i\in\mathsf I_D$, then $W_i$ is a total derivative. Its words vanish if the supports of the other fields are disjoint from its variables of differentiation. There are injective linear maps $\mathsf C_{\ell,\beta}$ of $\cV_D$ to the span of the $W_i$ with $i\in\cV_D^{\Free}$, $\mathsf C_{\ell,\beta}1=1$, common to all tori and signs, such that $\mathsf C_{\ell,\beta}\cV_d$ is the span of those of weight at most $d$, and the words of $\mathsf C_{\ell,\beta}A$ converge to those of $A$ as in (b). We write $\mathsf C_\beta$ for $\mathsf C_{\ell,\beta}$ where $\ell$ is understood. The two scalars of weight three among the $W_i$ are the field $O$ of \eqref{e:O} and its mirror image.
\end{enumerate}
\end{proposition}

\begin{proposition}[Short distance]\label{P:frames}
There are a sequence $\vp\to0$ and isomorphisms $\varphi_\vp:\cV_d^{\Free}\to\cV_d$ that respect the actions in Proposition~\ref{P:fields}(a) and send $1$ to $1$, such that on the antiperiodic reference cube:
\begin{enumerate}[label=(\alph*),nosep]
\item Words of at most three fields $\varphi_\vp a_i$ at the points $\vp y_i$ tend to the words of the free theory on $\R^4$, uniformly for $(y_i)$ in compact sets of distinct points.
\item $\vp\,\varphi_\vp^{-1}\partial\varphi_\vp\to\partial^{\Free}$.
\item On a symmetry class in which all free fields have weight $k$ the norms of $\vp^{-k}\varphi_\vp$ and of its inverse are at most $C\vp^{-\eps}$ for each $\eps>0$.
\item Let $P_\vp$ be a product of fields $\varphi_\vp a_j$ of total weight $k$ at points $\vp v_j$, or an integral of such products over a compact set of distinct $v$. There are $\delta>0$ and $C$ such that for each large $\Lambda$, each free field $b$ of norm one and weight $w_b$, and $\abs y=1$
\begin{equation}\label{e:C2prime}
 \limsup_{\vp\to0}\big|\Word\big((P_\vp-\pi_dP_\vp)(0)\,(\varphi_\vp b)(\vp\Lambda y)\big)\big|\le C\Lambda^{-d-\delta-w_b}.
\end{equation}
\end{enumerate}
\end{proposition}

In (d) the partner approaches the cluster at distance $\vp\Lambda$. The gain in $\Lambda$ is uniform after the limit at fixed $\Lambda$.

\subsection{Charges}

\begin{proposition}[Currents and charges]\label{P:charges}
There are $J$ of type $(2,1)\oplus(0,1)$ and charge $-1$ in $\cV_{7/2}$, its mirror image $\bar J$, and a symmetric tensor $T_{\mu\nu}$ in $\cV_4$, all conserved at separate points in all words, with $J\ne0$. Let $Y_\alpha$, $\Ybar_{\dot\alpha}$ be the fluxes of $J$, $\bar J$ through a small sphere about a field.
\begin{enumerate}[label=(\alph*),nosep]
\item The flux of a conserved listed current about a field of weight $k$ is a linear map of lists. It is exact at every radius with no other field inside. $Y_\alpha,\Ybar_{\dot\alpha}:\cV_k\to\cV_{k+1/2}$. For a conserved vector field of weight three it is a map $\cV_3\to\cV_3$. The fluxes of $T$ for translations and rotations are $\partial$ and the action of $\mathfrak{spin}(4)$. $T$ is real: with the reflection $\vartheta_\mu$ of the axis $e_\mu$ one has $\theta_\mu T_{ab}=(\vartheta_\mu)_{aa'}(\vartheta_\mu)_{bb'}T_{a'b'}$. So $\theta_\mu X\theta_\mu=\vartheta_\mu X\vartheta_\mu$ for the action of $X\in\mathfrak{spin}(4)$ on the lists.
\item $\{Y_\alpha,\Ybar_{\dot\alpha}\}=\aconst\,\partial_{\alpha\dot\alpha}$ with a number $\aconst\ne0$, and $\{Y_\alpha,Y_\beta\}=\{\Ybar_{\dot\alpha},\Ybar_{\dot\beta}\}=0$. The maps commute with $\partial$, they are spinors under $\Spin(4)$, $\Ybar$ has charge $1$ and $Y$ charge $-1$, and $\mirror Y_\alpha=\Ybar_{\dot\alpha}\mirror$.
\item The flux through a sphere around a cluster is the graded sum of the fluxes about the separate points, with the same multiplier of the current. For the first moment about $x$ with a skew matrix $K$ the action at $x_i$ is the spin action plus $(K(x_i-x))\cdot\partial_{x_i}$. For a product as in \eqref{e:expansion} the flux of $P_r-\pi_dP_r$ satisfies the same bound.
\item On a periodic torus the graded sum over the fields of a word is zero for the flux of a conserved current that is single valued on the torus, in particular for $J$, $\bar J$ and for translations.
\item In the setting of Proposition~\ref{P:frames} there are $\kappa_\vp\ne0$ with $\kappa_\vp^{-1}\varphi_\vp^{-1}\Ybar\varphi_\vp\to\Ybar^{\Free}$, and the same for $Y$.
\item $2\aconst\,T_{\beta\dot\beta,\alpha\dot\alpha}=\Ybar_{\dot\alpha}J_{\beta\dot\beta;\alpha}+Y_\alpha\bar J_{\beta\dot\beta;\dot\alpha}$ up to a multiple of $\epsilon\partial j$, where $j$ is the field of type $(1,1)_0$ and weight three.
\end{enumerate}
\end{proposition}

On the letters of the free theory, up to nonzero constants,
\begin{equation}\label{e:freeq}
 \Ybar_{\dot\alpha}:\quad\bl_{\dot\beta}\mapsto\bF_{\dot\alpha\dot\beta},\qquad F_{\alpha\beta}\mapsto\partial_{(\alpha\dot\alpha}\lambda_{\beta)},\qquad\lambda\mapsto0,\qquad\bF\mapsto0 .
\end{equation}

With two gluinos the divergence has two possible targets. Here it has one. To identify the mixed bracket with a derivative, we use the fact that $x\mapsto-x$ is a rotation in four dimensions. The translation defect commutes with the first moments of the stress and anticommutes with lattice inversion.

\begin{proposition}[First order]\label{P:first}
Let $U^{-1}$ and $U^0$ be the spaces of free left scalars of weight at most $3\hv-\frac12$, charge $-1$ and dotted weight $\frac12$, and of weight at most $3\hv$, charge $0$ and dotted weight $0$, and $\mathcal H\subset U^0$ the invariants of $2\hv$ fields $\lambda_\alpha$ without derivatives. Put $q=\Ybar_-$ and $\widehat q_\vp=\kappa_\vp^{-1}\varphi_\vp^{-1}q\varphi_\vp$. Along a subsequence of $\vp\to0$ there are $t_\vp>0$ with $t_\vp\to0$, linear maps $T^\vp:U^0\to\mathcal H$ and a number $c_*\ne0$ with
\[
 T^\vp(\widehat q_\vp u)=O(t_\vp)\quad(u\in U^{-1}),\qquad t_\vp^{-1}T^\vp(\widehat q_\vp A)\to c_*\,LA .
\]
Here $A$ runs through the invariant products of $2\hv-2$ fields $\lambda$ and one field $\partial_{(\beta+}\lambda_{\gamma)}$, and $L$ replaces this last factor by the bracket $[\lambda_\beta,\lambda_\gamma]$.
\end{proposition}

The bracket comes from varying the connection in a covariant derivative. Its coefficient is of order $(\log(1/\vp))^{-1/2}$. Thus the comparison with the free action of $q$ must resolve this order.

\begin{proposition}[One quiet level]\label{P:quiet}
The lattice bilinear with the exact charge $2$ under the rotation of Proposition~\ref{P:chiral},
\begin{equation}\label{e:O}
 O_x=(A_+^{\mathsf T}CA_+)_x,\qquad A_\pm=\tfrac12(1\pm\gamma_5)(\lambda+\tfrac12C^{-1}\partial_\lambda),
\end{equation}
converges in words on all tori to $yS+y'\bar S$ with $(y,y')\ne(0,0)$, after multiplication with one factor per field that is free of the torus. If $\hv\ge3$, then $y'=0$, by the charge. Let $\mathcal A$ be a smooth connection on the periodic torus of shape $x$ whose adjoint Dirac operator has exactly $2m$ zero modes, all of positive chirality, $m\in\{0,\hv\}$. Fix the packet length $s_0$ of Section~\ref{S:proof-quiet}. For every $K\ge1$ and $n_{\min}$, for sufficiently small $c$ and then all sufficiently fine lattices at this size, there is a packet end $l$ with $n=\ell3^{-l}\ge n_{\min}$. Its lattice has sides $nx_\mu$, $b_l/n^4\in[K^2,81^{s_0}K^2]$, and the number of later levels is bounded when $\beta\to\infty$ at fixed $c$. There is an open set $\mathcal Y$ of fields near the samples of $\mathcal A$ with
\begin{equation}\label{e:quiet}
 P_l(Y,\lambda)=p_l(Y)\,e^{-\frac12\lambda^{\mathsf T}CR\lambda-w},\qquad p_l>0,\quad\norm w\le C/b_l .
\end{equation}
Here $R=R(Y)$ satisfies $\{\gamma_5,R\}=a_lR\gamma_5R$ and the other relations in \eqref{e:GW}, has the index $2m$, and differs from the free kernel with the transports of $Y$ by at most $Cn^{-19/10}+C/b_l$. The integral of $p_l$ over $\mathcal Y$, in units of the normalization of $\Word$, has a positive lower bound uniform in $\beta$. For $Y\in\mathcal Y$ a product of $m$ operators $O$ at the centres of cells of level $l$ with fixed positive mutual clearance in physical units becomes at the level $l$ a product of
\[
 y_l\,(q_{Y,x}+\mathsf c)+E_l,\qquad\norm{E_l}\le\eta_l\abs{y_l},\qquad\abs{\mathsf c}\le C,
\]
up to terms of size $e^{-cn}\abs{y_l}^m$. Here $\mathsf c$ is a number and $q_{Y,x}$ the bilinear $\lambda_+^{\mathsf T}C\lambda_+$ averaged near $x$ with an exponentially decaying kernel of total weight $\frac12(1+\gamma_5)$, as in \eqref{QU:q}. Here $\eta_l\to0$ as $b_l\to\infty$, and $\abs{y_l}$ has a positive lower bound uniform in $\beta$ in units of the size of $O$.
\end{proposition}

For $\hv=2$ the charges $2$ and $-2$ agree modulo $4$. So the charge does not separate $S$ from its mirror image $\bar S$, and one more statement is needed.

\begin{proposition}[Two colours]\label{P:mix}
Let $G=\SU(2)$. In Proposition~\ref{P:quiet} $y'=0$ and $y\ne0$. Take $b_j,n_j$ above the floors of Proposition~\ref{MX:bilinear}, with $O$ centred in its cells at $x$. Let $Y$ be quiet with $\mathsf x_x(Y)\le b_j^{1/16}$ as in \eqref{MX:xx}. On spinors constant in the frames of \eqref{QU:q}, project the two-leg tensor onto the two invariant pairs, each normalized to have coefficient one on itself. In absolute value the coefficient
 of $\lambda_-^{\mathsf T}C\lambda_-$ in the averaged $O$ is at most $C(b_j^{-1/8}+e^{-cn_j})$ times that of $\lambda_+^{\mathsf T}C\lambda_+$, where $n_j$ is the shortest side of the torus at this level.
\end{proposition}

On a quiet history the index is fixed. The identity at every angle then gives the averaged $O$ charge $2$. At trivial links this separates the two scalar rows even for $\hv=2$, when the finite rotation alone acts on them by the same sign.

\begin{proposition}[Wilson's gluino]\label{P:wilson}
For the strength $v$ of Wilson's gluino let $J$ be the level \eqref{wl:J}. Consider the cube of side $n3^J$ in links with four antiperiodic signs, and on it the correlation \eqref{wl:test} of the pseudoscalar bilinear with the longitudinal axial current, with the fixed $n$ and the fixed displacement of Section~\ref{wl:choice}. For large $v$ there is exactly one mass $m_c(v)$ at which this correlation vanishes, among the masses for which the averaging reaches the level $J$ with strength at least $B$ and mass at most $e$ at the ends of the packets. It satisfies $\abs{m_c(v)}\le C/v$. There is a length $L_{\rm W}(v)\to\infty$ with the following property. If $\ell/L_{\rm W}(v)\to c\in(0,\infty)$, then with this mass the limits of partition functions and of all words of fields at separate points, for all shapes and signs, are those of the overlap gluino at the size $c$. Every sequence of lattices for the overlap gluino at the size $c$ is matched in this way by strengths $v$ on the same lattices.
\end{proposition}

A straight path joins the two operators. Along it the coupling and the mass are moved so that $\lambda^{\mathsf T}C\lambda$ and the action density drop out of the derivative. Modulo numbers, the lattice symmetries allow only one other row of weight at most four, the kinetic equation of Lemma~\ref{wl:rows}. Its integral vanishes alone. In a word its contacts act on the other fields by the identity after \eqref{wl:zero}. We subtract the three rows together. The next allowed weight is five.

\section{The theory on the whole space}\label{S:space}

Propositions~\ref{P:volume} to~\ref{P:between} concern limit theories in the sense of Definition~\ref{D:limit}, at a fixed size $c$. Their words come from Wilson's gluino and from the overlap gluino alike, by Proposition~\ref{P:wilson}. Positivity is read off the first, the chiral group off the second.

\begin{proposition}[Bounds free of the volume]\label{P:volume}
Let $\cV_d$ be a list of fields and $\eps>0$. For antiperiodic tori whose sides are even integers, all $j$, all fields $A_i\in\cV_d$ of size one and points at mutual distances at least $r\in(0,1]$
\begin{equation}\label{e:volume}
 \Big|\Big\langle\prod_{i\le j}A_i(x_i)\Big\rangle\Big|\le C^j\,r^{-\nu j},\qquad \nu=d+\eps,
\end{equation}
where $\langle\cdot\rangle$ is normalized by the partition function of the torus itself, and $C$ depends on $d,\eps,c$ only. On the reference cube the same holds with a constant $C_j$ for each $j$ in place of $C^j$. Every sequence of antiperiodic cubes with even sides tending to infinity has a subsequence that gives a limit theory. The limits are invariant under translations, the signed permutations of the axes and the chiral group, and positive under reflections in the coordinate planes. That is, $\langle(\theta_\mu F)F\rangle\ge0$ for each finite linear combination $F$ of words of one parity with all points in $x_\mu>0$. Here $\theta_\mu$ is the antilinear reflection that reverses products, with $\lambda\mapsto-C\gamma_\mu\lambda$ at the reflected site. For $F$ with all points in $x_\mu<0$ the same holds with $\lambda\mapsto C\gamma_\mu\lambda$. The two maps agree on words with an even number of gluinos.
\end{proposition}

An empty Wilson layer is positive by Lemma~\ref{L:layers}, following~\cite{Transfer,OsterwalderSeiler}. Apply H\"older's inequality for traces in the four directions in turn. An empty cell costs one. A cell with a field gives sixteen reflected copies on a torus of twice its side.

\begin{proposition}[Axioms and components]\label{P:axioms}
\begin{enumerate}[label=(\alph*),nosep]
\item Every limit theory is covariant under $\Spin(4)$ and positive under reflection in each hyperplane. The Euclidean words have the bounds of Osterwalder and Schrader, and there are a separable Hilbert space $\Hil$, $H\ge0$ and $\mathbf P$ with $H\ge\abs{\mathbf P}$.
\item Let $P_0$ be the projection on $\ker H$. The operators $P_0AP_0$, with $A$ a word of fields in a slab, commute with the graded sign, do not depend on the position of $A$, and vanish for odd $A$. $P_0\Hil$ is $L^2(\nu)$ of a probability law $\nu$ on the characters of the commutative algebra that they generate. Each character $\chi$ defines words $\omega_\chi$, and $\omega=\int\omega_\chi\,d\nu(\chi)$. Every $\omega_\chi$ satisfies (a). For almost every $\chi$ the words $\omega_\chi$ cluster and have one vacuum. For a word $A$ in a slab $P_0AP_0$ is multiplication by $\chi\mapsto\omega_\chi(A)$.
\item The statements of Proposition~\ref{P:fields}(d), with the same $\pi_d$, and of Proposition~\ref{P:charges}(a) to (c) and (f), with the same maps, hold in each limit theory and for every $\omega_\chi$.
\item Let $p(r)$ be the mean of $S(x)\bar S(y)$, $r=\abs{x-y}$, in a limit theory or in one $\omega_\chi$. As $r\to0$
\begin{equation}\label{e:ax-pair}
 r^6p(r)\to0,\qquad r^{6-\eps}\abs{p(r)}\to\infty\ \ (\eps>0),\qquad \frac{r\,p'(r)}{p(r)}\to-6 .
\end{equation}
The connected word of $j_{\alpha\dot\alpha}(0)$, $S(re_0)$, $\bar S(2re_0)$, with $j$ as in Proposition~\ref{P:charges}(f), is $p(r)\,r^{-3}$ times a matrix in $\alpha,\dot\alpha$ whose norm is bounded and bounded away from zero as $r\to0$. So the fields are not jointly Gaussian.
\end{enumerate}
\end{proposition}

By Proposition~\ref{P:charges} the first moments of the stress rotate all fields in a word. For the passage to infinite volume see Section~\ref{S:pf-rot}. On $\ker H$ the spectrum condition makes all translations trivial. Thus graded locality at large separation gives the commutativity in (b). The reflected cell bound transfers the small torus expansions to (c).

\begin{proposition}[Unbroken supersymmetry]\label{P:unbroken}
In each limit theory and in almost every component the mean of $T_{\mu\nu}$ is zero. There are closed operators $Q_\alpha$ that kill $\Omega$, whose graded commutators with fields are $Y_\alpha$ up to one constant, and whose adjoints $Q_\alpha^\dagger$ give $\Ybar_{\dot\alpha}$ in the same way. On the span of words applied to $\Omega$, $\sum_\alpha\{Q_\alpha,Q_\alpha^\dagger\}$ is a positive multiple of $H$.
\end{proposition}

Witten's index argument~\cite{Witten82} bounds the energy density from above by zero. The signed trace is nonzero by \eqref{e:Tper} and bounded by the ordinary trace. In the other direction the Fourier transform of the equal-time anticommutator of the supercurrent with its adjoint is nonnegative. At zero momentum it is a positive multiple of the energy density. Its quadratic vanishing there gives a bound of order $1/R$ for the charge cut at radius $R$ against a fixed word.

\begin{proposition}[Bounds between states]\label{P:between}
Let $\eps>0$. In almost every component, with constants that do not depend on the limit or the component:
\begin{enumerate}[label=(\alph*),nosep]
\item $\norm{P_EAP_E}\le C(1+E)^{k+\eps}$ for a field $A$ of weight $k$.
\item Let $P_h$ be a product of fields of total weight $k$ at points $x+hv_j$ of one spacelike hyperplane, $v_j$ distinct, $h\le1$, and let $d\ge k$ have its parity. Then
\[
 \norm{(1+H)^{-d-1}(P_h-\pi_dP_h)(1+H)^{-d-1}}\le Ch^{d+1-k-\eps}.
\]
The form is continuous in $h\in(0,1]$ and in $(v_j)$ in this norm.
\item Smears of fields map $\Dinf$ to itself. Smears with spacelike separated supports commute there, with the graded sign.
\item Let $q$ be one of the charges. Let $G_r$ be a finite sum of integrals of fixed pairs of fields at $y$ and $x$ over the sphere $\abs{y-x}=r$ or the shell $r\le\abs{y-x}\le2r$. Suppose the smooth weights, including the measures, have total variation at most $Cr^{-N}$ for some fixed $N$. If a field $A$ satisfies $\langle(A-qG_r)W\rangle\to0$ for all words $W$ at fixed distance as $r\to0$, then $A=qX$ with a field $X$.
\end{enumerate}
\end{proposition}

A high power of $B^*B$, $B$ the remainder between two factors $e^{-sH}$, is a column of cells. Each cell is bounded on one small torus with reflected copies, and there the remainder is small by \eqref{e:expansion}. The power removes all constants. Part (b) gives a quantitative version of the short-distance assumption~\cite[(B.5)]{Xu}. Appendix D.4 there gives a sufficient test using reflected correlators. Here it is proved directly, by reflections in all directions. For $\SU(2)$ this route, by a column of equal cells, is also in \cite{Li}. (d) is a statement on lists: the listed part of $G_r$ has a variation that tends to $A$, and the image of $q$ on a finite-dimensional space is closed.

\section{Two identities at short distance}\label{S:identities}

We prove Theorem~\ref{T:identities} on tori. The group enters through $\hv$, the invariant form, the bracket and Lemma~\ref{L:ring}. Xu uses both identities~\cite[(4.4), (4.6)]{Xu} as inputs. Appendix A gives arguments for them assuming short-distance matching and, for the nonzero constant, a supersymmetric state with nonzero condensate. For $\SU(2)$ proofs of both in a constructed theory, conditional on its inputs, are in \cite{Li}.

Fix a frame $(z,z')$ and put $q=\Ybar_-$, $q'=\Ybar_+$. By Proposition~\ref{P:charges}(b)
\begin{equation}\label{e:qalg}
 q^2=q'^2=\{q,q'\}=0,\qquad \{q,Y_\alpha\}=\aconst d_\alpha,\qquad\{q',Y_\alpha\}=\aconst p_\alpha .
\end{equation}
$q$ adds $1$ to the charge and lowers the dotted weight by $\frac12$.

\subsection{The bilinear and its words}

\begin{lemma}\label{L:S}
(i) The scalars $S\in\cV_3$ of weight three with $\Ybar S=0$ and charge $2$ form a line. Let $S$ span it. Then $S=s_\vp\varphi_\vp(\lambda\lambda+o(1))$ with $\abs{s_\vp}\ge c\vp^{-3+\eps}$. (ii) $Y_\alpha S\ne0$, and $Y_1S,Y_2S$ span the fields of type $(1,0)$ and charge $1$ in $\cV_{7/2}$.
\end{lemma}
\begin{proof}
Section~\ref{wl:charges} constructs this kernel line with lattice symmetries alone. In the frames of Proposition~\ref{P:frames}, every limiting direction lies in the free kernel by Proposition~\ref{P:charges}(e). This kernel is spanned by $\lambda\lambda$ even for $\hv=2$, since $\Ybar^{\Free}(\bl\bl)\ne0$. The bound on $s_\vp$ is Proposition~\ref{P:frames}(c). (ii) $Y^{\Free}_\alpha(\lambda\lambda)$ is a multiple of $F_{\alpha\beta}\lambda^\beta\ne0$, so $Y_\alpha S\ne0$ by Proposition~\ref{P:charges}(e). The type $(1,0)$ with charge $1$ occurs once in $\cV_{7/2}$.
\end{proof}
$\bar S=\mirror S$ is the mirror image, with $Y\bar S=0$. If $\hv=2$, then $S,\bar S$ is a basis of the plane, since $Y^{\Free}$ kills $\bl\bl$ and not $\lambda\lambda$.

\begin{lemma}\label{L:const}
On a periodic torus $\Word_{\per}(\Ybar U)=0$ for every field $U$, and $\Word_{\per}(S(x_1)\cdots S(x_n))$ does not depend on the points.
\end{lemma}
\begin{proof}
The first part is Proposition~\ref{P:charges}(d) for one field. Next $\aconst\,\partial_{\alpha\dot\alpha}S=\Ybar_{\dot\alpha}Y_\alpha S$. By (d) the word of $\Ybar_{\dot\alpha}(Y_\alpha S)(x_1)$ with further fields $S$ is up to sign the sum of words in which $\Ybar_{\dot\alpha}$ acts on another $S$, and these vanish. The set of $n$ distinct points of a torus is connected.
\end{proof}

That such correlations are constant is well known in physics \cite{NSVZ}. Write
\[
 w(c,x)=\Word_{\per}(S(x_1)\cdots S(x_{\hv})) .
\]

\begin{lemma}\label{L:small}
If for some shape $x$ one has $\Word_{\per}(1)\ne0$ and $w(c,x)\ne0$ for all small $c$, then at every $c$ both are not zero on the torus of shape $3^{-k}x$ for large $k$.
\end{lemma}
\begin{proof}
This is Proposition~\ref{P:fields}(c).
\end{proof}

\subsection{Zero modes of a generic connection}

\begin{lemma}\label{L:generic}
Let $G$ be compact, connected and simple, and $P$ a principal $G$-bundle on a closed connected spin manifold of dimension four. For an open dense set of smooth connections the Dirac operator with values in $\ad P\otimes\C$ has no zero mode of one of the two chiralities.
\end{lemma}
\begin{proof}
Let $\mathcal D_{\mathcal A}:S_+\to S_-$ and its adjoint $\mathcal D_{\mathcal A}^*$ be the two halves. In a given open set take the subset $U$ where $\dim\ker\mathcal D_{\mathcal A}$ is least. It is open, and since the index is constant $\dim\ker\mathcal D^*_{\mathcal A}$ is constant on $U$ too. Suppose that neither kernel is zero on $U$.

\emph{First order.} Let $\varphi\in\ker\mathcal D_{\mathcal A}$, $\chi\in\ker\mathcal D_{\mathcal A}^*$ and $a$ a one-form with values in $\ad P$. The kernels along $\mathcal A+ta$ form a smooth bundle. So there is $\varphi'$ with $\mathcal D_{\mathcal A}\varphi'+\slashed a\varphi=0$, where $\slashed a$ acts by the bracket, and $\slashed a\varphi\perp\ker\mathcal D_{\mathcal A}^*$. The real structure of the adjoint spinors maps $\ker\mathcal D_{\mathcal A}^*$ to itself, so the pairing can be written without complex conjugation of $\chi$. It is a multiple of $\int\ang{a_{\alpha\dot\alpha}}{[\varphi^\alpha,\chi^{\dot\alpha}]}$. As $a$ is arbitrary,
\begin{equation}\label{e:gen1}
 [\varphi_\alpha(x),\chi_{\dot\alpha}(x)]=0\qquad\text{for all }\alpha,\dot\alpha,x .
\end{equation}

\emph{Second order.} \eqref{e:gen1} holds along $\mathcal A+ta$. Differentiate it at a point $x$ off the support of $a$. One may take $\varphi'=-\mathsf G\slashed a\varphi$ and $\chi'=-\mathsf G^*\slashed a\chi$ with Green operators, since by \eqref{e:gen1} adding elements of the kernels changes nothing. Let $a$ tend to $v\,\mathsf t\,\delta_y$ with a vector $v$ and $\mathsf t\in\mathfrak g$. Both Green kernels are $\slashed n/(2\pi^2r^3)+O(r^{-2})$, with $r=\abs{x-y}$ and $n$ the unit vector from $y$ to $x$. Multiply by $r^3$ and let $y\to x$ along $n$:
\begin{equation}\label{e:gen2}
 [(\slashed n\slashed v[\mathsf t,\varphi])_\alpha,\chi_{\dot\alpha}]+[\varphi_\alpha,(\slashed n\slashed v[\mathsf t,\chi])_{\dot\alpha}]=0\quad\text{at }x .
\end{equation}
Take $v\perp n$ of length one. Then $\slashed n\slashed v$ acts on $S_+$ by the self-dual part $M$ of $n\wedge v$ and on $S_-$ by the other part $M'$. These run independently over two spheres, so $(M,M')$ and $(M,-M')$ both occur. Add the two equations: $[(M[\mathsf t,\varphi])_\alpha,\chi_{\dot\alpha}]=0$ for all $M\in\mathfrak{su}(2)$, hence for all matrices $M$ of trace zero. With $M=E_{12},E_{21}$ this is
\begin{equation}\label{e:gen3}
 \ad\chi_{\dot\alpha}(x)\circ\ad\varphi_\beta(x)=0\quad\text{on }\mathfrak g_{\C}.
\end{equation}

\emph{Algebra.} A solution of the Dirac equation that vanishes on an open set is zero. So for $\varphi,\chi\ne0$ there is a point where both are not zero, and there are $X_1,X_2\ne0$ in $\mathfrak g_{\C}$ with $\ad X_2\ad X_1=0$. The pairs of lines $([X_1],[X_2])$ with this property form a closed subset of a product of projective spaces, invariant under the complex group. By Borel's theorem a Borel subgroup has a fixed point in it. The only line of $\mathfrak g_{\C}$ that a Borel subgroup fixes is that of the highest root vector $\mathsf e$. So $(\ad\mathsf e)^2=0$. But $[\mathsf e,[\mathsf e,\mathsf f]]=-2\mathsf e\ne0$ for the opposite root vector $\mathsf f$. So in each open set one kernel is zero somewhere, and this condition is open.
\end{proof}

\emph{Consequence.} On a flat torus a generic connection of instanton number one, in the orientation of positive index, has exactly $2\hv$ zero modes, all of positive chirality. A generic connection on the trivial bundle has none.

\subsection{The word on a small periodic torus}

\begin{lemma}[One sign]\label{L:sign}
Let $D$ satisfy \eqref{e:GW} on a finite lattice. For $m\ge0$ and any sites
\[
 \int\prod_{i\le m}O_{x_i}\,e^{-\frac12\lambda^{\mathsf T}CD\lambda}\,d\lambda=(-2)^m\sigma\,\Pi'\,\mathfrak D(x_1,\dots,x_m)
\]
if $D$ has exactly $2m$ zero modes, all of positive chirality, and the integral is zero otherwise. Here $\sigma=\pm1$ does not depend on the links, $\Pi'>0$, $\mathfrak D\ge0$ and $\sum_{x_1,\dots,x_m}\mathfrak D=m!$.
\end{lemma}
\begin{proof}
By \eqref{e:GW} $\overline D=BDB^{-1}$ with $B=C\gamma_5$, $\overline BB=-1$. So $\mathsf J=B^{-1}\overline{(\cdot)}$ maps the eigenspace $E_\zeta$ to $E_{\bar\zeta}$, keeps the chirality, and $\mathsf J^2=-1$. At each site $f^{\mathsf T}C\,\mathsf Jf=\pm\abs f^2$ for $\gamma_5f=\pm f$. $D$ is normal, so the spaces $E_\zeta$ are orthogonal for the form $f^{\mathsf T}Cg$ too, in the sense that $E_\zeta$ and $E_{\zeta'}$ are orthogonal for $\zeta\ne\zeta'$. Each eigenspace thus has a nondegenerate skew form. With the normalization of \eqref{e:Z},
\[
 \frac{\Pf(C(D+t))}{\Pf C}=\prod_\zeta(\zeta+t)^{\dim E_\zeta/2}
    =t^{\dim\ker D/2}\Pi'(1+O(t)).
\]
Here $\Pi'>0$ since the eigenvalues other than $0,2$ come in conjugate pairs. This gives $m=0$ with $\sigma=1$.

Let $\mathsf H=\partial^{\mathsf T}C^{-1}\partial$. Then $\lambda+\frac12C^{-1}\partial=e^{-\mathsf H/4}\lambda e^{\mathsf H/4}$, and $\int e^{-\mathsf H/4}(\cdot)=\int(\cdot)$. So the integral is that of $\prod(\lambda_+^{\mathsf T}C\lambda_+)_{x_i}$ times $e^{\mathsf H/4}e^{-\frac12\lambda^{\mathsf T}CD\lambda}$. The Fourier transform of the last factor is $\Pi'$ times one factor $(\eta,v_k)$ for each zero mode $v_k$, times $\exp\{-\frac12\eta^{\mathsf T}(D^{-1}-\frac12)C^{-1}\eta\}$ on the complement of the zero modes. By the first relation in \eqref{e:GW} $D^{-1}-\frac12$ anticommutes with $\gamma_5$. So the exponent joins an $\eta_+$ to an $\eta_-$. The integral is a derivative of order $2m$ in $\eta_+$ at $\eta=0$. A factor from the exponent would leave an $\eta_-$ that nothing removes. So the derivatives fall on the zero modes and on nothing else, there are $2m$ of them, and all are positive. The value is the coefficient of $t_1\cdots t_m$ in $(-2)^m\sigma\Pi'\det_{\mathbb H}(\sum_it_i\mathsf H_{x_i})$, where $\mathsf H_x\ge0$ is the quaternionic Gram matrix of the zero modes at $x$. Indeed a mass $t$ on the zero space gives $t^m$ after division by its Pfaffian of $C$. Replacing this mass by $\sum_i t_i\mathsf H_{x_i}$ gives the product of its quaternionic eigenvalues by an orthonormal symplectic change of basis. Each insertion differentiates with the factor $-2$. Write each $\mathsf H_{x_i}$ as a sum of positive terms of rank one, each with its own parameter. The determinant is affine in each parameter, so the coefficient is a sum of determinants of positive matrices, and it is not negative. $\sum_x\mathsf H_x=1$ gives the sum.
\end{proof}

\begin{proposition}\label{P:word}
For each shape $x$ there is $c_0(x)>0$ with $\Word_{\per}(1)\ne0$ and $w(c,x)\ne0$ for $c\le c_0(x)$.
\end{proposition}
\begin{proof}
Take $m=0$ and $\mathcal A$ generic on the trivial bundle, or $m=\hv$ and $\mathcal A$ generic of instanton number one. By Lemma~\ref{L:generic} $\mathcal A$ has exactly $2m$ zero modes, all positive. We use the overlap gluino.

\emph{The sign at each averaged field.} By Lemma~\ref{L:sign} the integral of $m$ operators $O$ over the gluino is, for each link field and each filling, the fixed phase $(-1)^m\sigma$ times a number $\ge0$. Averages over links have positive kernels, and those of the gluino have integral one. So the word with the averaged links $Y$ of level $l$ held fixed has this phase for \emph{every} $Y$. Drop the phase. The word is at least the part that comes from $Y\in\mathcal Y$, with $l$ and $\mathcal Y$ as in Proposition~\ref{P:quiet}.

\emph{The kernel at $Y\in\mathcal Y$.} We prove the estimates uniformly in $Y$ and the level. Remove the gauge in the definition of $\mathcal Y$. Use measure $n^{-4}$ per site and smooth local frames on a finite cover. For a smooth cutoff $f$ supported inside a chart, extend $fv$ by zero to the periodic grid. Then
\[
 D_l^0(fv)=fRv+E_fv,\qquad \norm{E_f}_{p\to p}\le C_f/n\quad(1\le p\le\infty).
\]
Indeed each path of length $a$ in the chart costs $C_f a/n$ times its free coefficient for the commutator and the removal of transport. Paths leaving the chart from the support cost $O(e^{-cn})$ by Lemma~\ref{fw:free}. The error in Lemma~\ref{QU:open} costs $O(n^{-19/10})$ in rows and columns by \eqref{MX:norm}. In reading the quadratic form one may symmetrize the transports for the $C$ transpose. Interchanging coordinate paths costs $O(a^2/n^2)$ by the face bound. For samples $\varphi_n$ of any smooth section,
\[
 \norm{nR\varphi_n-(\mathcal D_{\mathcal A}\varphi)_n}_\infty=o(1)
\]
and likewise for the adjoint, with $\mathcal D_{\mathcal A}$ here the full Dirac operator. Taylor expansion along the paths uses the zero constant moment, the linear symbol $i\gamma\cdot p$ and a bounded absolute second moment. The link errors cost $O(nb_l^{-1/2})$.

Take cutoffs with $\sum f^2=1$. Free ellipticity gives
$\norm{\nabla_Yv}_2\le C_{\mathcal A}(\norm{Rv}_2+n^{-1}\norm v_2)$
for the unscaled covariant differences, since removing the frames and cutoffs costs $O(n^{-1})$ in each difference. For unit vectors with $nRv\to0$ the squared Fourier tail of $fv$ beyond physical frequency $L$ is at most $C/L^2$. Truncation and a subsequence therefore give strong convergence of the step interpolants in $L^2$. The local limits agree under the smooth transitions. Testing by adjoint consistency puts the limit in the continuum kernel. Orthonormality passes to the limit, so $2m+1$ such vectors are impossible. The index supplies $2m$ positive zero modes. All remaining singular values are at least $c_{\mathcal A}/n$.

For a zero mode subtract the samples of its limit and call the difference $v$. Then $\norm v_2=o(1)$ and $\norm{nD_l^0(fv)}_p\le o(1)+C_f\norm v_p$. Off constants the inverse of $nD_l^0$ has kernel bounded at shortest displacement $a$ by $C_x(n/(1+|a|))^3$ in this measure. Indeed on a smooth shell $|p|\asymp t$ the inverse symbol before division by $n$ has derivatives bounded by $C_k t^{-1-k}$ by Lemma~\ref{fw:free}. Counting frequencies and summing by parts $M$ times in the largest displacement coordinate gives $C_{x,M}n^3t^3(1+t|a|)^{-M}$. Each frequency difference costs $O_x(1/(nt))$ relative to the shell bound. Count directly at $t\asymp_x1/n$ and sum dyadically. The kernel is bounded in $L^{6/5}$. The constant mode of $fv$ tends to zero. Young's inequality gives $v=o(1)$ successively in $L^3,L^6,L^\infty$. Applied to an orthonormal basis along any sequence this gives, up to choice of basis, the uniform formula $n^{-2}(\varphi_k(\cdot/n)+o(1))$ in counting norm.

\emph{The inverse.} Let $P$ project onto the kernel, $R^+$ be the inverse extended by zero and $A=R^\dagger R+n^{-2}P$. The singular value bound and the difference estimate give $A\ge c_{\mathcal A}(-\Delta_Y+n^{-2})$ on the whole space. In counting norm the diagonal of $A^{-1}$ is bounded by $C_{\mathcal A,x}$. Indeed invert the inequality and bound the heat kernel path by path by the scalar one. The resulting momentum average of $(4\sum_\mu\sin^2(p_\mu/2)+n^{-2})^{-1}$ is bounded by shells in dimension four.

For $0<s\le\rho$ use $1/s\le\rho/s^2$. These singular values contribute at most $C_{\mathcal A,x}\rho$ to the diagonal of $|R^+|$. Bound the rest by $F_\rho(R^\dagger R)$ with $F_\rho(t)=\max(t,\rho^2)^{-1/2}$. For fixed $\rho$ its diagonal differs from the free diagonal by $o(1)$. Approximate uniformly by polynomials on the common spectral interval, truncate the exponential rows and use local frames on the resulting bounded paths. By equicontinuity the free momentum averages differ by $o(1)$ from the integrals, bounded by the integral of $C/|p|$ independently of $\rho$, shape and connection. Choose $\rho$ to make the first contribution at most one and then increase $n$. Normality and polar decomposition now give Gram vectors for $R^+C^{-1}$ of length bounded before the choice of $\mathcal A,x$.

\emph{The value.} Expand $e^{-w}$ in \eqref{e:quiet}. In a term of order $k$, $2m$ variables meet zero modes, each with $Cn^{-2}$, and the others are contracted. A factor $O$ may contribute its number $\mathsf c$ and no variable. Then variables of the factors $w$ meet the zero modes instead, and there are still $2m$ of them. For $d$ legs there are at most $(1+d)^{2m}\le C_m2^d$ choices of the zero slots. The other slots cost at most $C^d$ by squaring their Pfaffian and using Gram's inequality. Choose $\kappa$ in \ref{MX:input} and the mark norms to pay these factors. The sum over the positions of the $k$ factors gives $n^{4k}$. So the term is at most $\Pi'\abs{y_l}^mn^{-4m}C_m(Cn^4/b_l)^k/k!$. As $b_l/n^4\ge K^2$, the sum over $k\ge1$ is $O(K^{-2})$ relative to the first factor. At order $k=0$ the $m$ bilinears have exactly $2m$ variables. So each of them meets a zero mode, and the numbers $\mathsf c$ do not contribute. By \eqref{QU:slow} each bilinear at the zero modes is its value $\lambda_+^{\mathsf T}C\lambda_+$ at one place up to $o(n^{-4})$. Use the zero-mode determinant of Lemma~\ref{L:sign} for $a_lR$, which has the same kernel, taking $\Pi'$ from the nonzero modes of $R$. The errors in the marks and the joined term obey the same bound with the additional factor $O_K(\eta_l+e^{-cn})$ by their coefficient norms. The word at $Y$ is
\[
 p_l(Y)\,\Pi'\abs{y_l}^mn^{-4m}\big[2^m\mathfrak D_{\mathcal A}(z_1,\dots,z_m)+O(K^{-2})+C_K\eta_l+o(1)\big],
\]
with the operators near $nz_i$ and $\mathfrak D_{\mathcal A}$ made from the zero modes of $\mathcal A$. For $m=\hv$ it is continuous with integral $\hv!>0$. So there are distinct $z_i$ with $\mathfrak D_{\mathcal A}>0$. For $m=0$ put $\mathfrak D_{\mathcal A}=1$. Fix $\mathcal A$ and the $z_i$, then $K$ large, then $c$ small. Then $n$ and $b_l$ are large, and the bracket is positive.

\emph{The limit.} At fixed $c$ the grid sizes are bounded and the nonzero singular values are bounded below, so $\Pi'$ is bounded below. Choose the nearest cell centres to the $z_i$. The error in their physical positions is $O(1/n)$ and the determinant stays positive for large $n$. Pass to a subsequence with fixed $n$ and fixed centres in physical units. By the last clauses of Proposition~\ref{P:quiet} the lower bound is uniform as $\beta\to\infty$. For $m=0$ this is $\Word_{\per}(1)>0$. For $m=\hv$ it says that the word of $\hv$ limits of $O$ is not zero. These are multiples of $S$, by Proposition~\ref{P:quiet} if $\hv\ge3$ and by Proposition~\ref{P:mix} if $\hv=2$. By Lemma~\ref{L:const} it does not depend on the points.
\end{proof}

Xu uses a small spatial circle to determine $\xi$~\cite[Appendix A.3]{Xu}, following the monopole calculation of Davies, Hollowood and Khoze~\cite{DHK}. A small torus with magnetic flux was used for the condensate by Cohen and G\'omez \cite{CohenGomez}, and a small torus for $\xi$ with $\SU(2)$ in \cite{Li}, with the one sign of the zero modes. Here the torus has no flux, and Lemma~\ref{L:generic} takes its place. That a generic connection has only the zero modes that the index asks for is known for twisted Dirac operators in other settings \cite{Anghel}.

\subsection{Averages over scales}

\begin{lemma}\label{L:affine}
Let $v_1,v_2,\dots$ be vectors in a real space $\mathcal E$ of finite dimension, not bounded in general. There are finite sums $\bar v_j=\sum_{n\ge j}\mu_n^{(j)}v_n$ with $\sum_n\mu^{(j)}_n=1$ and $\sum_n\abs{\mu^{(j)}_n}\le2$ such that a subsequence of $(\bar v_j)$ converges.
\end{lemma}
\begin{proof}
Let $K_j$ be the closed absolutely convex hull of $\{v_n:n\ge j\}$, and $\mathcal U\subset\mathcal E^*$ the space of linear forms that are bounded on the sequence. It does not depend on $j$. The polar $K_j^\circ$ spans $\mathcal U$. By the bipolar theorem $K_j\supset\mathcal U^\perp$. Modulo $\mathcal U^\perp$ the sequence is bounded. So write $v_n=a_n+b_n$ with $b_n\in\mathcal U^\perp$ and $a_n$ in a fixed complement, and choose $n_j\ge j$ with $a_{n_j}\to a$. The vector $-jb_{n_j}$ lies in $\mathcal U^\perp\subset K_j$. So there are $\nu_n$, $n\ge j$, finitely many, with $\sum\abs{\nu_n}\le1$ and $\abs{\sum\nu_nv_n+jb_{n_j}}\le\frac1j$. Then $v_{n_j}+\frac1j\sum\nu_nv_n=a_{n_j}+O(j^{-2})$, and its weights have sum $1+O(\frac1j)$. Divide by this sum and start with a large $j$.
\end{proof}

Let $c_1,\dots,c_{\hv}$ be distinct real numbers and $P_r(w)=\prod_iS(rc_iw)$ for $w\in\mathbb S^3$. A family of weights $\mu^{(j)}$ on scales $r\to0$ is \emph{admissible} if the weights have sum one, their absolute sums are bounded, and the averages of $\pi_{3\hv}P_r(w_0)$ converge for one $w_0$. By Lemma~\ref{L:affine} admissible families exist. $\pi_{3\hv}P_r(gw_0)=g\,\pi_{3\hv}P_r(w_0)$ for $g\in\Spin(4)$, since $S$ is a scalar. So the averages converge for all $w$, uniformly, to fields $\Phi(w)\in\cV_{3\hv}$ with $\Phi(gw)=g\Phi(w)$. By \eqref{e:expansion} the same averages of the products themselves converge to $\Phi(w)$ in words. Put
\begin{equation}\label{e:Phi0}
 \Phi^0=\int_{\mathbb S^3}\Phi(w)\,dw .
\end{equation}
Then $\Phi^0$ is a scalar of charge $2\hv\equiv0$. As $qP_r=0$, the field $q\,\pi_{3\hv}P_r$ is $O(r^\delta)$ in words by Proposition~\ref{P:charges}(c), so $q\Phi^0=0$. Such averages take the place of the finite part in \Xu.

\subsection{The collision of \texorpdfstring{$\hv$}{h} bilinears}

Let $\mathsf U^{-1},\mathsf U^0,\mathsf U^1$ be the left scalars in $\cV_{3\hv-1/2},\cV_{3\hv},\cV_{3\hv+1/2}$ of dotted weight $\frac12,0,-\frac12$ and charge $-1,0,1$. These charges are different modulo $2\hv\ge4$. $q$ maps $\mathsf U^{-1}\to\mathsf U^0\to\mathsf U^1$ and $q^2=0$. This complex is that of \cite[(A.1)]{Xu}, and the next lemma and the rank count are Xu's shortcut in Appendix A.2, with the matching assumption replaced by Propositions~\ref{P:frames} and~\ref{P:first}.

\begin{lemma}\label{L:complex}
The middle cohomology of the free complex is $\C1\oplus\mathcal H$, $\mathcal H=\Lambda^{2\hv}(\mathfrak g\otimes\C^2)^{G\times\SU(2)}$, the invariants of $2\hv$ fields $\lambda_\alpha$ without derivatives.
\end{lemma}
\begin{proof}
Modulo the field equations the $k$th derivatives of $\bl$ and $\bF$ have $k+1$ and $k+2$ symmetric dotted indices, those of $F$ and $\lambda$ have $k$. By \eqref{e:freeq} $q$ maps the $k$th derivative of $\bl$ one to one onto those of $\bF$ that have an index $-$, and the $k$th derivative of $F$ one to one onto the $(k+1)$st derivatives of $\lambda$ that have an index $-$. It kills $\lambda$ and $\bF$. The inverse on these pairs, extended as an odd derivation, commutes with $G$ and the left rotations and lowers the weight by $\frac12$. Its anticommutator with $q$ counts the paired letters. So only polynomials in unpaired letters survive: derivatives of $\lambda$ and of $\bF$ with all dotted indices $+$. Their dotted weights are $\frac k2$ and $\frac{k+2}2$. At dotted weight zero only $\lambda_\alpha$ itself is left. $n$ of them have the charge $n$ and the weight $\frac{3n}2\le3\hv$. So $n\in\{0,2\hv\}$.
\end{proof}

\begin{lemma}\label{L:ring}
Let $\mathcal I$ be the ideal of $\Lambda(\mathfrak g\otimes\C^2)$ generated by the components of $[\lambda_\beta,\lambda_\gamma]$. (i) Every invariant of degree $2\hv$ lies in $\mathcal I$. (ii) The map $L$ of Proposition~\ref{P:first} is onto $\mathcal H$.
\end{lemma}
\begin{proof}
(i) We first give an elementary proof for $G=\SU(N)$, $\hv=N$, and then the proof for all groups.

\emph{$\SU(N)$.} Let $U,V$ be the matrices $\lambda_1,\lambda_2$. They have odd entries and trace zero. The brackets are the entries of $U^2$, $V^2$ and $UV+VU$. Invariants of $\SU(N)$ on tensors of matrices are polynomials in traces of words in $U,V$. Modulo $\mathcal I$ equal letters in a word can be moved together. So words of length three or more vanish. $\tr U=\tr V=0$. What is left is $s=\tr UV$, and the only invariant of degree $2N$ is $s^N$.

\emph{$s^N\in\mathcal I$.} Modulo $\mathcal I$ let $Z=UV$. Its entries are even, and $Z^2=-U^2V^2=0$. So $\det(1+xZ)=\exp\tr\log(1+xZ)=e^{xs}$ and $s^N=N!\det Z$.

\emph{The product of all components of $Uv$ is zero for each $v\in\C^N$.} Under $U\mapsto g^{-1}Ug$ this product changes by the factor $\det g$. So let $v=e_1$, and put $P=U_{21}\cdots U_{N1}$. For $a>1$ the entry $(a,1)$ of $U^2=0$ gives
\[
 U_{aa}U_{a1}=-U_{a1}U_{11}-\sum_{j\ne1,a}U_{aj}U_{j1}.
\]
In $U_{aa}P$ move $U_{aa}$ next to $U_{a1}$ and insert this. Each term of the sum repeats a factor $U_{j1}$ of $P$ and vanishes. The first term is $U_{11}U_{a1}$, and moving $U_{11}$ back gives $U_{aa}P=U_{11}P$. So $0=(\tr U)P=NU_{11}P$.

\emph{End.} Expand $\det(UV)=\sum_\sigma\sgn\sigma\prod_a\sum_{j_a}U_{aj_a}V_{j_a\sigma(a)}$ and move all $V$ to the right. The factor $\sum_\sigma\sgn\sigma\,V_{j_1\sigma(1)}\cdots V_{j_N\sigma(N)}$ is symmetric in $j_1,\dots,j_N$, since the $V$ are odd. So only the symmetric part of $U_{1j_1}\cdots U_{Nj_N}$ in the $j$ counts. This is the polarization of $v\mapsto\prod_a(Uv)_a=0$. So $\det Z=0$.

\emph{All groups.} Let $Y$ be the affine Grassmannian of $G_{\mathbb C}$, which is homotopy equivalent to the space $\Omega G$ of based loops. Use complex coefficients. Let $\theta$ be the highest root, $\mathcal C=\{x\text{ dominant},\ \theta(x)\le1\}$ the fundamental alcove, and let $w$ run over the minimal representatives of the cosets of the affine Weyl group by the finite one, so that $w^{-1}\mathcal C$ is dominant. Let $b_w\in H_{2\ell(w)}(Y)$ be the Schubert classes, $\epsilon^w$ the dual basis, and $Y_2$ the union of the Schubert cells with $w^{-1}\mathcal C\subset2\mathcal C$. We use two results.

(1) Let $\mathcal I'\subset\mathcal I$ be the ideal generated by the components of $[\lambda_1,\lambda_1]$ and $[\lambda_2,\lambda_2]$. By Kumar \cite[Section~2]{Kumar} there are maps
\[
 H^*(Y)\longrightarrow H^*(Y_2)\cong\big(\Lambda(\mathfrak g\otimes\C^2)/\mathcal I'\big)^G\longrightarrow\big(\Lambda(\mathfrak g\otimes\C^2)/\mathcal I\big)^G
\]
of algebras, both onto. $H^*(Y)$ is a polynomial algebra in primitive generators $x_1$ of degree two and $x_2,\dots$ of higher degree. The image of $x_1$ is a nonzero multiple of $s=\lambda_1\cdot\lambda_2$, and the images of the other generators are zero.

(2) By Lam and Shimozono \cite[Proposition~2.17]{LamShimozono} the product of loops satisfies $b_{s_0}*b_v=\sum k_i\,b_{s_iv}$. The sum is over the simple reflections $s_i$ for which $s_iv$ is a minimal representative of length $\ell(v)+1$, and the $k_i$ are positive.

By (1) the invariants in the last algebra are the polynomials in $s$. So it is enough to show that $s^{\hv}=0$ there. Normalize $x_1$ by $\ang{x_1}{b_{s_0}}=1$. The generators are primitive, so $\ang P{b_{s_0}^{*n}}=n!\,[x_1^n]P$ for a polynomial $P$ of degree $2n$. Every suffix of a reduced word of a minimal representative is a minimal representative. So (2) shows that $[x_1^{\ell(w)}]\,\epsilon^w$ is a sum of products of the numbers $k_i$ over the reduced words of $w$, divided by $\ell(w)!$, and it is positive. If $w^{-1}\mathcal C\not\subset2\mathcal C$, then $\epsilon^w$ restricts to zero on $Y_2$. By (1) its image is a nonzero multiple of $s^{\ell(w)}$. So we need one $w$ of length $\hv$ with $w^{-1}\mathcal C\not\subset2\mathcal C$.

A positive root $\alpha\ne\theta$ has $\alpha(\theta^\vee)\in\{0,1\}$, and $\theta(\theta^\vee)=2$. The roots with the value one come in pairs $\alpha,\theta-\alpha$. The sum of $\alpha(\theta^\vee)$ over the positive roots is $2(\hv-1)$, so there are $\hv-2$ pairs. Choose $v$ with $\theta(v)=0$ that is positive on the positive roots with the value zero and not zero on the roots with the value one. For small $\varepsilon>0$ put $x=(1+\varepsilon^2)\theta^\vee+\varepsilon v$. Roots with the value zero lie in $(0,1)$ at $x$. In each pair exactly one root is larger than one at $x$, and it is smaller than two. Finally $2<\theta(x)<3$. So $x$ is dominant and regular, and $(\hv-2)+2=\hv$ walls separate its alcove from $\mathcal C$. This alcove is not in $2\mathcal C$. It is $w^{-1}\mathcal C$ for a minimal representative $w$ of length $\hv$.

(ii) An element of $\mathcal H$ is $\sum c_a^{\beta\gamma}[\lambda_\beta,\lambda_\gamma]^a$ with $c$ of degree $2\hv-2$. Average $c$ over $G\times\SU(2)$. The bracket is symmetric in $\beta\gamma$, like $\partial_{(\beta+}\lambda_{\gamma)}$. Replace it by this field. The result $A$ is an invariant left scalar, and $LA$ is the given element.
\end{proof}

Part (i) is the relation $S^{\hv}=0$ of the classical chiral ring, a theorem of Cachazo, Douglas, Seiberg and Witten for $\SU(N)$ \cite{CDSW}. Witten~\cite{WittenRing} proved the classical relation for orthogonal and symplectic groups and Etingof and Kac~\cite{EtingofKac} for $G_2$. See also Etingof~\cite{Etingof}. Kumar~\cite{Kumar} proved generation by $S$ uniformly, and Cederwall and Ferretti~\cite{CederwallFerretti} completed the exceptional cases.

\begin{theorem}[Collision]\label{T:collision}
There is a number $\xi\ne0$ that depends only on $c$ and the normalization of $S$, such that for each pattern $c_1,\dots,c_{\hv}$ of distinct sites and each admissible family of weights
\[
 \Phi^0=\xi1+qY
\]
with a field $Y\in\cV$ that is a left scalar. One has $\ker q=\C1\oplus\im q$ on $\mathsf U^0$.
\end{theorem}
\begin{proof}
\emph{Outgoing rank.} $\widehat q_\vp=\kappa_\vp^{-1}\varphi_\vp^{-1}q\varphi_\vp\to q^{\Free}$. So the rank of $q$ on $\mathsf U^0$ is at least the rank $\rho_+$ of $q^{\Free}$ there.

\emph{Incoming rank.} Let $\rho_-$ be the rank of $q^{\Free}$ on the free $\mathsf U^{-1}$. Choose $u_1,\dots,u_{\rho_-}$ there such that the $q^{\Free}u_j$ are a basis of the image, and $A_1,\dots,A_{\dim\mathcal H}$ as in Proposition~\ref{P:first} with $LA_i$ a basis of $\mathcal H$, by Lemma~\ref{L:ring}. $A_i$ has the weight $\frac32(2\hv-2)+\frac52=3\hv-\frac12$, the charge $2\hv-1\equiv-1$ and the dotted weight $\frac12$. So it is in $\mathsf U^{-1}$, and $q^{\Free}A_i=0$. Let $\mathsf R$ be coordinates dual to the $q^{\Free}u_j$. In the basis $(u_j,A_i)$ the matrix
\[
 \begin{pmatrix}\mathsf R(\widehat q_\vp u_j)&\mathsf R(\widehat q_\vp A_i)\\ t_\vp^{-1}T^\vp(\widehat q_\vp u_j)&t_\vp^{-1}T^\vp(\widehat q_\vp A_i)\end{pmatrix}
 =\begin{pmatrix}1+o(1)&o(1)\\O(1)&c_*LA_i+o(1)\end{pmatrix}
\]
is invertible for small $\vp$. So the rank of $q$ on $\mathsf U^{-1}$ is at least $\rho_-+\dim\mathcal H$.

\emph{Count.} By Proposition~\ref{P:fields}(a) and Lemma~\ref{L:complex} $\dim\mathsf U^0=\rho_-+1+\dim\mathcal H+\rho_+$. So $\ker q/\im q$ on $\mathsf U^0$ has dimension at most one. The unit is in the kernel. It is not in the image: images have $\Word_{\per}=0$ by Lemma~\ref{L:const}, and $\Word_{\per}(1)\ne0$ on some torus at this $c$ by Proposition~\ref{P:word} and Lemma~\ref{L:small}. So $\ker q=\C1\oplus\im q$, and $\Phi^0$ lies in it.

\emph{The constant.} On a periodic torus each average of $\prod S(x_i)$ has the value $w\sum_n\mu_n^{(j)}=w$ by Lemma~\ref{L:const}. So $w=\Word_{\per}(\Phi^0)=\xi\,\Word_{\per}(1)$. Take a torus with $w\ne0$. So $\xi\ne0$. The same formula shows that $\xi$ does not depend on the pattern, the weights or the frame, nor on the torus.
\end{proof}

\subsection{The anomaly constant}

Let $j_{\alpha\dot\alpha}$ be the field of type $(1,1)$, charge $0$ and weight three, with free form $\lambda_\alpha\bl_{\dot\alpha}$. It is unique up to a factor.

\begin{lemma}\label{L:multi0}
There are numbers $u,\bar u$ with
\begin{gather}
 \Ybar_{\dot1}j_{\alpha\dot2}-\Ybar_{\dot2}j_{\alpha\dot1}=uY_\alpha S,\qquad Y_1j_{2\dot\alpha}-Y_2j_{1\dot\alpha}=\bar u\Ybar_{\dot\alpha}\bar S,\label{e:mult}\\
 \aconst\,\partial\!\cdot\!j=2u\,Y_1Y_2S+2\bar u\,\Ybar_{\dot1}\Ybar_{\dot2}\bar S .\label{e:div}
\end{gather}
$\bar u=0$ if and only if $u=0$.
\end{lemma}
\begin{proof}
The left side of the first equation is in $\cV_{7/2}$, of type $(1,0)$ and charge $1$. By Lemma~\ref{L:S} it is a multiple of $Y_\alpha S$. The second equation is the mirror image, since $\mirror j$ is a multiple of $j$. Apply $Y_1$ to the first with $\alpha=2$ and subtract $Y_2$ of it with $\alpha=1$. The right side is $2uY_1Y_2S$. Do the same with $\Ybar_{\dot1},\Ybar_{\dot2}$ in the second, and add. The left sides give
\[
 \{Y_1,\Ybar_{\dot1}\}j_{2\dot2}-\{Y_1,\Ybar_{\dot2}\}j_{2\dot1}-\{Y_2,\Ybar_{\dot1}\}j_{1\dot2}+\{Y_2,\Ybar_{\dot2}\}j_{1\dot1}=\aconst\,\partial\!\cdot\!j .\qedhere
\]
\end{proof}

These are the equations of Ferrara and Zumino \cite{FZ}, \cite[(4.1)]{Xu}, as identities in the lists. The number $u$ is the coefficient of the pure gauge anomaly in the supercurrent equation, in our normalization. See~\cite[Section 2]{ABK}. Xu takes $u\ne0$ as known. Another proof in a constructed theory with $\SU(2)$, by a scaling law for two bilinears, is in \cite{Li}.

\begin{proposition}\label{P:u}
$u\ne0$ for every $c$.
\end{proposition}
\begin{proof}
Suppose $u=0$. Then $\partial\!\cdot\!j=0$. By Proposition~\ref{P:charges}(a) the flux of $j$ is a map $\mathsf F:\cV_3\to\cV_3$ that commutes with $\Spin(4)$ and keeps the charge. So $\mathsf FS=fS+g\bar S$, with $g=0$ if $\hv\ge3$. By Proposition~\ref{P:frames}(a), for $j$, $S$ and one partner, $\mathsf F$ is at the distance $\vp$ a nonzero amplitude times the free flux, up to $o(1)$ of it. The free flux of $\lambda\bl$ counts $\lambda$ minus $\bl$ up to a nonzero factor. So $f\ne0$. By Proposition~\ref{P:charges}(d) the sum of the fluxes over a word of $\hv$ fields $S$ on a periodic torus is zero.

\emph{$\hv\ge3$.} Then $\hv fw=0$. So $w=0$ on every periodic torus at this $c$. This contradicts Proposition~\ref{P:word} with Lemma~\ref{L:small}.

\emph{$\hv=2$.} Then
\begin{equation}\label{e:fluxtwo}
 2fw+g\,\big\{\Word_{\per}(\bar S(x)S(y))+\Word_{\per}(S(x)\bar S(y))\big\}=0 .
\end{equation}
By \eqref{e:expansion} with $d=0$ there are numbers $\alpha(r)$, the same for all tori, such that the bracket is $2\alpha(r)\Word_{\per}(1)+O(r^{\delta-6})$, $r=\abs{x-y}$, $\delta=1-\eps$. On the antiperiodic reference cube $\Word(1)=1$. There Proposition~\ref{P:frames}(a), (c) and Lemma~\ref{L:S} show that the corresponding sum is at least $c\vp^{-6+2\eps}$ at $r=\vp$, since the free pair of $\lambda\lambda$ and $\bl\bl$ is not zero and those of $\lambda\lambda$ with itself vanish. So $\abs{\alpha(\vp)}\ge c'\vp^{-6+2\eps}$. Take a periodic torus with $\Word_{\per}(1)\ne0$. There the bracket is unbounded as $\vp\to0$, and $w$ is constant. So $g=0$, and the first case applies.
\end{proof}

\begin{corollary}[Xu, (4.2), (4.3)]\label{C:descent}
Put $a_\mu=\frac1{u\aconst}q'j_\mu$. Then $qa_\mu=\partial_\mu S$.
\end{corollary}
\begin{proof}
In the frame \eqref{e:mult} reads $q'j_{\alpha-}=uY_\alpha S+qj_{\alpha+}$. Apply $q'$ and use \eqref{e:qalg} and $q'S=0$: $qq'j_{\alpha+}=uq'Y_\alpha S=u\aconst\,p_\alpha S$. Apply $q$ instead: $qq'j_{\alpha-}=uqY_\alpha S=u\aconst\,d_\alpha S$.
\end{proof}

\subsection{The curl of the supercurrent}

\begin{lemma}\label{L:count}
(i) The left scalars of dotted weight $2$ in $\cV_4$ are the multiples of one field $B(z)$ with free form $\bF_{++}\!\cdot\bF_{++}$, with the invariant form of $\mathfrak g$. It is even, of type $(0,4)$, and $q'B=0$. (ii) The left scalars of dotted weight $\frac32$ in $\cV_{9/2}$ have the free forms $\bl_+\!\cdot\bF_{++}$, $\lambda^\alpha\!\cdot\partial_{\alpha+}\bF_{++}$ and $K=f_{abc}\bl_+^a\bl_+^b\bl_+^c$, where $f_{abc}$ is the structure tensor of $\mathfrak g$, of charge $-1$, $1$ and $-3$. (iii) The curl $C(z)=\ang p{a_{\cdot+}}$ is $\varphi_\vp$ of a nonzero amplitude times $\lambda^\alpha\partial_{\alpha+}\bF_{++}$ up to $o(1)$. It has the charge $1$, and $qC=0$. If $\hv\ge3$ it spans the part of charge $1$. If $\hv=2$ this part is a plane, with $K$ as the second free form. (iv) $qB=c_BC$ with a number $c_B$.
\end{lemma}
\begin{proof}
For a monomial let $e$ be its weight minus twice its dotted weight. Modulo the field equations the derivatives with all dotted indices $+$ have $e=0$ for $\bF$, $\frac12$ for $\bl$, $\frac32$ for $\lambda$ and $2$ for $F$, for every number of derivatives. Each index $-$ in place of $+$ adds $2$.

(i) Here $e\le0$. So all letters are derivatives of $\bF_{++}$ of total weight $4$. One letter is not invariant. Two letters without derivatives give one line. $q'B$ has dotted weight $\frac52$ and weight $\frac92$, so $e=-\frac12$, and there is no such field. (ii) Here $e\le\frac32$, and $e\in\Z+\frac12$ for odd fields. $e=\frac12$: one $\bl$ and one $\bF$, of weight $\frac72$. $e=\frac32$ and weight $\frac92$: three $\bl_+$, antisymmetric in colour, and $(\Lambda^3\mathfrak g)^G$ is one line; or one $\lambda$, one $\bF$ and one derivative. A left scalar needs $\alpha$ contracted with $\partial$, and $\partial^\alpha{}_+\lambda_\alpha=0$. So the derivative is on $\bF$. (iii) $a_{\alpha+}$ is at short distance an amplitude times $\lambda_\alpha\bF_{++}$, and its curl in $p$ is $\pm\lambda^\alpha\partial_{\alpha+}\bF_{++}\ne0$. $qC=\ang p{qa_{\cdot+}}=\ang ppS=0$. The charge is $1$. Here $-1\not\equiv1$ modulo $2\hv$, and $-3\equiv1$ only for $\hv=2$. (iv) $qB$ is a left scalar of dotted weight $\frac32$ and charge $1$ in $\cV_{9/2}$. For $\hv\ge3$ this is the claim. For $\hv=2$ the map $q$ does not vanish on the plane, since $q^{\Free}K$ is a nonzero multiple of $f_{abc}\bF^a_{+-}\bl_+^b\bl_+^c$. So its kernel there is the line of $C$. $q(qB)=0$, so $qB$ is in it.
\end{proof}

\begin{theorem}[Curl]\label{T:curl}
One has $u\ne0$, and $C(z)=qB_*(z)$ with a field $B_*(z)$, even, of type $(0,4)$ and with $q'B_*=0$.
\end{theorem}
\begin{proof}
$u\ne0$ is Proposition~\ref{P:u}. By Lemma~\ref{L:count} it is enough that $c_B\ne0$. Then $B_*=B/c_B$. The number $c_B$ is the same for all frames by covariance, and as $\Ybar_zB(z)=0$ the choice of $z'$ does not matter.

Suppose $c_B=0$, so $qB=0$. We evaluate a shell of $B$ around $S$ in two ways. The shell is that of \cite[(A.7)]{Xu}. Xu takes five steps of the descent below. Two are enough, as is also observed in \cite{Li}.

Let $z^\alpha,y^\alpha$ be the coordinates on $\R^4$ with $p_\alpha z^\beta=d_\alpha y^\beta=\delta_\alpha^\beta$, $d_\alpha z^\beta=p_\alpha y^\beta=0$. Up to a constant $\abs x^2$ is $s=z^1y^2-z^2y^1$. Fix $i\in\{1,2\}$. Let $\chi_t$ be a radial cutoff, one for $\abs x\le t$ and zero for $\abs x\ge2t$. For a function $f$ whose derivatives are supported off the origin put
\begin{equation}\label{e:shell}
 \mathsf Z_m[f]=\int(z^i)^m\big[(d_1f)\,Y_2B-(d_2f)\,Y_1B\big]d^4x,\qquad A_m=\mathsf Z_m[\chi_t]\,S(0).
\end{equation}

\emph{Two rules.} (a) $qY_\gamma B=\aconst d_\gamma B$. So $q\mathsf Z_m[f]=\aconst\int(z^i)^m[(d_1f)d_2B-(d_2f)d_1B]=0$ by parts, as $dz=0$. (b) $q(Y_1Y_2B)=\aconst(d_1Y_2B-d_2Y_1B)$. So $\mathsf Z_m[f]=-\aconst^{-1}q\int(z^i)^mf\,Y_1Y_2B$ if $f$ itself is supported off the origin.

\emph{Descent.} Differentiate $A_m$ by moving both factors. $p_i$ on the smeared factor gives minus the derivative of its weight. With $p_iS=qa_{i+}$, $qS=0$, the two rules and the odd sign of $\mathsf Z_m$
\begin{equation}\label{e:desc}
 p_iA_m=-mA_{m-1}+qU_m,\qquad U_m=-\mathsf Z_m[\chi_t]\,a_{i+}(0)+\aconst^{-1}\int(z^i)^m(p_i\chi_t)\,Y_1Y_2B\;S(0).
\end{equation}
With $m=1$ and $m=2$
\begin{equation}\label{e:A0}
 A_0=q\big(U_1-\tfrac12p_iU_2\big)+\tfrac12p_i^2A_2 .
\end{equation}

\emph{Powers.} All smeared fields are at a distance of order $t$ from the origin. So \eqref{e:expansion} applies to the integrands, uniformly. $A_m$ consists of fields of weights $\frac92$ and $3$ with the factor $t^{3+m}$. So its projection to $\cV_d$ has the error $t^{d+1-(9/2-m)-\eps}$. Both terms of $U_m$ have the error $t^{d+1-(5-m)-\eps}$. Let $\delta=1-\eps$.
\begin{center}
\begin{tabular}{lll}
\toprule
Object & projected to & error\\
\midrule
$A_0$ & $\cV_{9/2}$ & $t^\delta$\\
$A_2$, odd; the least weight of an odd field is $\frac72$ & $0$ (cap $\frac52$) & $t^\delta$\\
$U_1$ & $\cV_4$ & $t^\delta$\\
$U_2$, then $p_i$ & $\cV_3$, then $\cV_4$ & $t^\delta$\\
\bottomrule
\end{tabular}
\end{center}
$q$ of a cluster is a flux through one fixed sphere around it, and derivatives of a cluster can be moved to the other fields of the word. So these errors survive $q$ and $p_i$. Hence $A_0=q\Psi_t+O(t^\delta)$ in words with $\Psi_t\in\cV_4$. Let $\Pi$ be the projection of $\cV_{9/2}$ to the left scalars of dotted weight $\frac32$ and charge $1$. It commutes with $q$ if $\cV_4$ is projected to the left scalars of dotted weight $2$ and charge $0$. That is the line of $B$. As $qB=0$,
\begin{equation}\label{e:small}
 \norm{\Pi\,\pi_{9/2}A_0}\le Ct^\delta .
\end{equation}

\emph{Free value.} In the free theory let $b=\bF_{++}$, so $B=b\cdot b$, $Y_\gamma b\propto p_\gamma\bl_+$ and $\langle\bl_+(x)\lambda_\beta(0)\rangle\propto p_\beta s^{-1}$. Let $\sigma_\beta=p_\beta s$, so $\sigma_1=y^2$, $\sigma_2=-y^1$, $p_\gamma\sigma_\beta=0$ and $p_\gamma p_\beta s^{-1}=2\sigma_\gamma\sigma_\beta s^{-3}$. Also $d_1s=-z^2$, $d_2s=z^1$, so $(d_1s)\sigma_2-(d_2s)\sigma_1=-s$. Then the part of $A_0$ with one contraction is a nonzero constant times
\begin{equation}\label{e:freeshell}
 \int\chi_t'(s)\,s^{-2}\,b(x)\,\sigma_\beta\,\lambda^\beta(0)\,d^4x ,
\end{equation}
with $\chi_t$ as a function of $s$. Expand $b(x)$ at $0$. $\sigma_\beta$ is harmonic of degree one, and the derivatives of $b$ of degree $k$ come with harmonic polynomials of degree $k$. So only $k=1$ counts. On spheres $z^\alpha\sigma_\beta$ has the mean $\frac12s\,\delta^\alpha_\beta$, and $y^\alpha\sigma_\beta$ has mean zero by its dotted weight. With $d^4x=\pi^2s\,ds$, \eqref{e:freeshell} is $\frac{\pi^2}2\int\chi_t'\,ds\;\lambda^\beta p_\beta b=-\frac{\pi^2}2\lambda^\beta p_\beta b$. This is the free form of $C$ and not zero. The part with no contraction has weight $\frac{15}2$. No part has two contractions, since $Y_\gamma B$ contains one $\bl$ and no other partner of $\lambda$. So the component of $A_0^{\Free}$ of weight at most $\frac92$ is $c_0C^{\Free}$ with $c_0\ne0$.

\emph{Comparison.} Take $t=\vp$ in the sequence of Proposition~\ref{P:frames}. $Y_\gamma B=\beta_t\varphi_t(Y_\gamma^{\Free}B^{\Free}+o(1))$ and $S=s_t\varphi_t(\lambda\lambda+o(1))$. In the symmetry classes of $Y_\gamma B$ and of $S$ all free fields have the weights $\frac92$ and $3$. For the first class, type $(1,4)$, this is because $e\le\frac12$ there. So $\abs{\beta_t}\ge ct^{-9/2+\eps}$ and $\abs{s_t}\ge ct^{-3+\eps}$. With $x=tv$ the measure $d^4x\,d\chi_t$ gives $t^3$. So $A_0=\alpha_tP_t$ with
\[
 \abs{\alpha_t}=t^3\abs{\beta_ts_t}\ge c\,t^{-9/2+2\eps},
\]
where $P_t$ is an integral of products of fields $\varphi_ta_j$ as in Proposition~\ref{P:frames}(d), up to $o(1)$ in its fields. Let $\widehat R_t=\varphi_t^{-1}\pi_{9/2}P_t$. By Proposition~\ref{P:frames}(a) the word of $P_t$ with $(\varphi_tb)(t\Lambda y)$ tends to the free word of $A_0^{\Free}$ with $b(\Lambda y)$. By \eqref{e:C2prime} with $d=\frac92$, for each $b$
\[
 \Word\big((\varphi_t(\widehat R_t-c_0C^{\Free}))(0)\,(\varphi_tb)(t\Lambda y)\big)=O(\Lambda^{-9/2-\delta'-w_b})+o_\Lambda(1),
\]
where $\delta'>0$ is the smaller one of $1$ and the $\delta$ of \eqref{e:C2prime}. The pairs of $\cV_{9/2}^{\Free}$ with partners at $\Lambda y$ are $\Lambda^{-w_a-w_b}\mathsf G_{ab}(y)$ with an invertible matrix $\mathsf G$, since the free pair is not degenerate. The pairs of the theory tend to them. So the component of $\widehat R_t$ of weight $w_a$ is that of $c_0C^{\Free}$ up to $O(\Lambda^{w_a-9/2-\delta'})+o_\Lambda(1)$. $\varphi_t$ commutes with $\Pi$, and all fields in the range of $\Pi$ have weight $\frac92$. Hence
\[
 \norm{\Pi\widehat R_t-c_0C^{\Free}}\le C\Lambda^{-\delta'}+o_\Lambda(1).
\]
Fix $\Lambda$ so that the first term is below $\frac14\norm{c_0C^{\Free}}$, then take $t$ small. By Proposition~\ref{P:frames}(c) $\norm{\varphi_tv}\ge ct^{9/2+\eps}\norm v$ on this class. So $\norm{\Pi\,\pi_{9/2}A_0}\ge c't^{3\eps}$. With $3\eps<\delta$ this contradicts \eqref{e:small}. So $c_B\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{T:identities}]
On tori the two parts are Corollary~\ref{C:descent} with Theorem~\ref{T:curl}, and Theorem~\ref{T:collision}. Solving \eqref{e:J} for $\Ybar_+j$ gives the stated trace term. The proof of Lemma~\ref{L:multiplet} uses only the list identities and free forms and applies on tori. Both parts are linear relations in the lists $\cV_d$, and $\Phi^0$ is a limit of averages of $\pi_{3\hv}P_r$. By Proposition~\ref{P:axioms}(c) the relations and the projections $\pi_d$ are the same in each limit theory and in its components. At cap $3\hv$ the error in \eqref{e:expansion} is $O(r^{1-\eps})$ uniformly in direction in any separated word. The bounded absolute sums of the weights make its average tend to zero.

\end{proof}

\section{The nine properties}\label{S:interface}

Part~II uses the following properties of one component and nothing else. The group enters through the number $\hv$ only. $\cV_d$ is the finite list of fields of weight at most $d$, with the unit, and $\cV=\bigcup\cV_d$. We say \emph{field} for an element of $\cV$. 

\begin{enumerate}[label=(A\arabic*),ref=A\arabic*,leftmargin=3.2em]
\item\label{A1} \emph{Axioms.} The component is a Wightman theory of the fields in $\cV$, with bosons and fermions: a separable Hilbert space $\Hil$, a unitary representation $U$ of the translations and of $\SL(2,\C)$ under which the fields are covariant, $H\ge\abs{\mathbf P}$, graded locality, and a vacuum $\Omega$. The vacuum is the only vector invariant under translations, up to a factor. Products of smears applied to $\Omega$ span a dense space.
\item\label{A2} \emph{Charges.} There are closed operators $Q_1,Q_2$ with $Q_\alpha\Omega=Q_\alpha^\dagger\Omega=0$. They are the closures of their restrictions to the span $\mathcal W$ of products of smears applied to $\Omega$. This space is invariant under the charges and their adjoints. The operator sum $\sum_\alpha\{Q_\alpha,Q_\alpha^\dagger\}$ equals $4H$.
\item\label{A3} \emph{Lists and expansions.} $\cV_d$ has finite dimension and separated Euclidean words distinguish its elements. A product of fields at distance $h$ is, in words at fixed distance, a sum of fields with scalar coefficients plus an error that is a power of $h$, as in \eqref{e:expansion}. The coefficients are covariant under $\Spin(4)$.
\item\label{A4} \emph{Exact maps.} On the lists there are linear maps $Y_\alpha,\Ybar_{\dot\alpha}$, the fluxes of conserved fields $J,\bar J$, with $\{Y_\alpha,\Ybar_{\dot\alpha}\}=\aconst\,\partial_{\alpha\dot\alpha}$, $\aconst\ne0$, $\{Y,Y\}=\{\Ybar,\Ybar\}=0$, which commute with $\partial$ and are spinors under $\Spin(4)$. Up to constants they are the graded commutators with $Q_\alpha$ and $Q_\alpha^\dagger$. The fluxes of the stress $T$ for translations and rotations are $\partial$ and the action of $\mathfrak{spin}(4)$. The flux around a cluster is the signed sum over its fields, and the flux of the error in \ref{A3} satisfies the same bound. There is a linear map $\mirror$ of the lists, the mirror, with $\mirror Y_\alpha=\Ybar_{\dot\alpha}\mirror$, $\mirror J=\bar J$.
\item\label{A5} \emph{Lowest fields.} The fields of weight $\frac72$ have the types $(3,0)_1$, $(1,0)_1$, $(1,2)_1$ and their mirror images, each once. The fields of weight three are $j$ of type $(1,1)_0$ and the scalars $S$ of charge $2$ and $\bar S=\mirror S$, with $\Ybar S=0$, $Y\bar S=0$, $Y_\alpha S\ne0$. At short distance fields and maps tend to those of the free theory as in Propositions~\ref{P:frames} and~\ref{P:charges}(e).
\item\label{A6} \emph{Stress.} $T$ is symmetric, conserved and hermitian, and $2\aconst T_{\beta\dot\beta,\alpha\dot\alpha}=\Ybar_{\dot\alpha}J_{\beta\dot\beta;\alpha}+Y_\alpha\bar J_{\beta\dot\beta;\dot\alpha}$ up to a multiple of $\epsilon\partial j$.
\item\label{A7} \emph{First identity.} In \eqref{e:mult} $u\ne0$. The curl $C(z)=\ang{\partial_{\cdot+}}{a_{\cdot+}}$ of $a_\mu=\frac1{u\aconst}\Ybar_+j_\mu$ is $\Ybar_-B_*(z)$ with a field $B_*(z)$, even, of type $(0,4)$.
\item\label{A8} \emph{Second identity.} There is a number $\xi\ne0$ such that for every pattern of $\hv$ distinct sites on a line and every admissible family of weights the field $\Phi^0$ of \eqref{e:Phi0} is $\xi1+qY$, $Y\in\cV$.
\item\label{A9} \emph{Bounds between states.} (i) $\norm{P_EAP_E}\le C(1+E)^{k+\eps}$ for a field $A$ of weight $k$. (ii) For a product $P_h$ of fields of total weight $k$ at sites of one spacelike hyperplane, of size $h$, take $d\ge k$ of its parity and $0<\eps<1$. The remainder $P_h-\pi_dP_h$ is $O(h^{d+1-k-\eps})$ in $\cB_{d+1}$ and continuous in $h$ and the sites there, so it is integrable against $dh/h$. (iii) Smears map $\Dinf$ to itself and commute there, with the graded sign, at spacelike distance. (iv) If $qG_r$ tends to a field in all words at fixed distance, with $G_r$ a finite sum of integrals of fixed pairs over spheres or shells as in Proposition~\ref{P:between}(d) and total variation $O(r^{-N})$ for some fixed $N$, the limit is $q$ of a field.
\end{enumerate}

For Theorem~\ref{T:vacua} we use in addition:

\begin{enumerate}[label=(A\arabic*),ref=A\arabic*,leftmargin=3.2em,start=10]
\item\label{A10} \emph{Chiral group.} The words of a limit theory, before the decomposition into components, are invariant under $S\mapsto e^{2\pi i/\hv}S$, $\bar S\mapsto e^{-2\pi i/\hv}\bar S$. The decomposition is that of Proposition~\ref{P:axioms}(b).
\end{enumerate}

\begin{proposition}\label{P:interface}
The averaging results in Section~\ref{S:averaging}, Theorem~\ref{T:insert} and Propositions~\ref{P:partition} to~\ref{P:between} imply \textup{(\ref{A1})} to \textup{(\ref{A9})} in almost every component of each limit theory at each size $c$, and \textup{(\ref{A10})}.
\end{proposition}
\begin{proof}
Take the common full set for the countably many lists, the bounds of Proposition~\ref{P:between}, separation in Lemma~\ref{L:faithful} and the charges. The projections and identities are common on the lists. Thus the choice of weights in an average requires no further exceptional set.

(\ref{A1}) By Proposition~\ref{P:axioms}(a), (b) the words $\omega_\chi$ are covariant under $\Spin(4)$, positive under reflections, with the growth bound of \cite{OS}, they are symmetric with the graded sign, and they cluster. The theorem of Osterwalder and Schrader \cite{OS} gives a Wightman theory. Covariance under $\Spin(4)$ continues to the universal cover $\SL(2,\C)$. Clustering gives one vacuum. The space is separable, since the products of smears with countably many tests are total. $H\ge\abs{\mathbf P}$ is in (a), and follows again from covariance.

(\ref{A2}) Use the closures on $\mathcal W$ in the proof of Proposition~\ref{P:unbroken}. There $\sum_\alpha\{Q_\alpha,Q_\alpha^\dagger\}=\kappa H$ with $\kappa>0$. Multiply the charges by $2\kappa^{-1/2}$. On $\mathcal W$ they commute with translations by covariance of the variations and invariance of $\Omega$. Thus translations preserve their closed graphs and those of their adjoints. The joint spectral projections reduce all these operators, by applying the spectral theorem to the diagonal translation action on the two copies of $\Hil$.

The dense space $\mathcal W\subset\Dinf$ is a core for $H^{1/2}$ and $H$. Indeed time convolution with a smooth compactly supported approximate identity converges in each graph norm. At fixed convolution approximate the input in Hilbert norm by vectors of $\mathcal W$. The convolution maps into each graph norm continuously. On $\mathcal W$ its integral is approximated by sums of translates in that norm.

Write $Q^\#$ for any charge or adjoint. Positivity on $\mathcal W$ gives $\norm{Q^\# v}\le2\norm{H^{1/2}v}$, hence the same on $\Dom H^{1/2}$ by closedness. On finite energy bands commutation gives $\norm{H^{1/2}Q^\#v}\le2\norm{Hv}$. Increase the bands. All products of two charges or adjoints are therefore defined and continuous in the graph norm on $\Dom H$. The equality extends there by the core property. Conversely, on the domain of the operator sum $F$ one has $4HP_Ev=P_E Fv$ for all $E$. Thus $v\in\Dom H$, proving equality of domains.

(\ref{A3}) Use Proposition~\ref{P:fields}(a), (d) on tori, Proposition~\ref{P:axioms}(c) in a component and Lemma~\ref{L:faithful} for separation.

(\ref{A4}) The maps and brackets are in Proposition~\ref{P:charges}(a), (b), (c), with the same constants in a component by Proposition~\ref{P:axioms}(c). That they are graded commutators with $Q_\alpha$ and $Q_\alpha^\dagger$ is in Proposition~\ref{P:unbroken}. $\mirror$ is a linear map of lists. No component has to be invariant under it.

(\ref{A5}) By Proposition~\ref{P:fields}(a) it is enough to count in the free lists. In weight $\frac72$ the invariant products of a curvature and a gluino are $F\lambda$ of type $(2,0)\otimes(1,0)=(3,0)\oplus(1,0)$, $\bF\lambda$ of type $(1,2)$ and the mirror images. A gluino with derivatives is not invariant, and three gluinos have weight $\frac92$. In weight three the pairs of gluinos are $\lambda\lambda$, antisymmetric in the spin indices since the pairing of colours is symmetric, its mirror image, and $\lambda\bl$. The statements on $S$ are Lemma~\ref{L:S}.

(\ref{A6}) This is Proposition~\ref{P:charges}(f). Conservation and symmetry of $T$ are in the same proposition. $T$ is hermitian since reflection positivity holds and the mirror and the reflections map its Euclidean words to their conjugates.

(\ref{A7}), (\ref{A8}) These are Theorems~\ref{T:curl} and~\ref{T:collision}, as relations in the lists, in a component by Proposition~\ref{P:axioms}(c). A relation between lists passes to components. An equality of two \emph{numbers} that holds for the limit theory does not. So $\omega_\chi(S)$ is not determined here.

(\ref{A9}) This is Proposition~\ref{P:between}. Integrability against $dh/h$ needs $d+1-k-\eps>0$, which holds for $d\ge k$.

(\ref{A10}) The chiral group is part of Propositions~\ref{P:fields}(b) and~\ref{P:volume}. $S$ has the charge $2$, so the generator of $\Z_{2\hv}$ multiplies it by $e^{2\pi i/\hv}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{T:exist}]
(i) is Proposition~\ref{P:volume}. (ii) and (iii) are Proposition~\ref{P:axioms} with (\ref{A1}) and (\ref{A2}). (iv) is Proposition~\ref{P:axioms}(d). A connected word of three fields of a jointly Gaussian family vanishes.
\end{proof}

\part*{Part II. The gap}
\addcontentsline{toc}{part}{Part II. The gap}
\section{Algebra of the charges}\label{S:algebra}

From here to the end of Section~\ref{S:gap} we work in one component with the properties (\ref{A1}) to (\ref{A9}). The arguments of this section are those of Sections 4, 5 and Appendices B and E.1 of \Xu, written for the constructed theory. The place is given at each statement.

\subsection{The full algebra}

\begin{lemma}\label{L:algebra}
On $\Dom H$
\begin{equation}\label{e:algebra}
 \{Q_\alpha,Q_\beta^\dagger\}=2P_{\alpha\dot\beta},\qquad\{Q_\alpha,Q_\beta\}=0 .
\end{equation}
$Q_\alpha$ and $Q_\alpha^\dagger$ commute with translations, $\norm{Q_\alpha^\#\psi}^2\le4\ang\psi{H\psi}$ and $\norm{Q_\alpha^\#P_E}\le2E^{1/2}$, where $Q^\#$ is $Q$ or $Q^\dagger$ and $P_E=1_{[0,E]}(H)$.
\end{lemma}
\begin{proof}
On $\mathcal W$ of (\ref{A2}) write $Y=\alpha_0\ad_{\rm gr} Q$ and $\Ybar=\beta_0\ad_{\rm gr} Q^\dagger$ in real-time spin frames, with nonzero constants. Use $[P_\mu,A]=-i\partial_\mu A$ in real time. With Euclidean time $\tau=it$ apply $R=\operatorname{diag}(1,-i,-i,-i)$ to vector indices. Then $R\partial^{\rm E}=-i\partial^{\rm M}$, so the coefficient of the real-time derivative in (\ref{A4}) is $\aconst_{\rm M}=-i\aconst$. The graded product rule and (\ref{A4}) give
\[
 \{Q_\alpha,Q_\beta^\dagger\}
 =\frac{i\aconst_{\rm M}}{\alpha_0\beta_0}P_{\alpha\dot\beta},
 \qquad \{Q_\alpha,Q_\beta\}=0
\]
on $\mathcal W$. Indeed both sides have the same commutators with smears and kill $\Omega$. Taking the spin trace and using $\tr P=2H$ and (\ref{A2}) gives $\aconst_{\rm M}/(\alpha_0\beta_0)=-2i$. If $H=0$, both charges vanish by (\ref{A2}), contrary to $Y_\alpha S\ne0$ in (\ref{A5}) and separation of the list.

As in the proof of (\ref{A2}), translation covariance on $\mathcal W$ passes to the closed graphs and the spectral projections reduce the charges and adjoints. The positive sum in (\ref{A2}) gives the stated bounds. On finite bands commute $H^{1/2}$ through the second charge. Increasing the bands gives the bound $4\norm{H\psi}$ for each product on $\Dom H$. Thus the identities extend from the core $\mathcal W$.
\end{proof}

\subsection{The multiplet}

Put $h_\alpha=j_{\alpha+}$, $l_\alpha=j_{\alpha-}$, $\mathsf A=Y_1Y_2S$ and $\bar{\mathsf A}=\Ybar_{\dot1}\Ybar_{\dot2}\bar S$. So $Y_\alpha Y_\beta S=e_{\alpha\beta}\mathsf A$.

\begin{lemma}\label{L:multiplet}
With $u,\bar u$ of Lemma~\ref{L:multi0} one has $\bar u=-u$, and there is $g\ne0$ with
\begin{gather}
 J_{\beta\dot\beta;\alpha}=g\big(Y_\alpha j_{\beta\dot\beta}-2\bar u\,e_{\alpha\beta}\Ybar_{\dot\beta}\bar S\big),\qquad \bar J_{\beta\dot\beta;\dot\alpha}=-g\big(\Ybar_{\dot\alpha}j_{\beta\dot\beta}-2u\,e_{\dot\alpha\dot\beta}Y_\beta S\big),\label{e:J}\\
 T_{\beta\dot\beta,\alpha\dot\alpha}=\frac g{2\aconst}\,\mathsf T_{\beta\dot\beta,\alpha\dot\alpha},\label{e:stress}
\end{gather}
where $\mathsf T$ is the part of
\[
 (\Ybar_{\dot\alpha}Y_\alpha-Y_\alpha\Ybar_{\dot\alpha})j_{\beta\dot\beta}
 +2e_{\alpha\beta}e_{\dot\alpha\dot\beta}(u\mathsf A-\bar u\bar{\mathsf A})
\]
symmetric under $(\beta\dot\beta)\leftrightarrow(\alpha\dot\alpha)$.
\end{lemma}
\begin{proof}
\emph{The supercurrent.} $\mirror j=\eta j$ with $\eta=\pm1$, and $\bar u$ is defined with $\bar S=\mirror S$, so $\bar u=\eta u$. The part of $J$ that is symmetric in its undotted indices has the type $(2,1)$, which occurs once, and $Y_{(\alpha}j_{\beta)\dot\beta}$ has it, with the nonzero free form $F_{\alpha\beta}\bl_{\dot\beta}$. So $J_{\beta\dot\beta;\alpha}=gY_{(\alpha}j_{\beta)\dot\beta}+(\cdots)e_{\alpha\beta}$. Here $g\ne0$, since the other part alone, a multiple of $e_{\alpha\beta}\Ybar_{\dot\beta}\bar S$, is not conserved by \eqref{e:divpart} below, as $\bar{\mathsf A}\ne0$. By the mirror $\bar J=\eta g\Ybar_{(\dot\alpha}j_{\beta\dot\beta)}+(\cdots)e_{\dot\alpha\dot\beta}$.

\emph{The sign.} If $\eta=1$, the symmetric part of (\ref{A6}) is $\frac g4(\partial_\mu j_\nu+\partial_\nu j_\mu)+\delta_{\mu\nu}\mathsf f$ with a scalar $\mathsf f$. Its divergence has the curl $\frac g4\Box\,dj$. This is not zero in the free list and so not in $\cV$. But $T$ is conserved. So $\eta=-1$ and $\bar u=-u$.

\emph{The trace part of $J$.} By \eqref{e:div} and $Y_\alpha\mathsf A=0$ the divergence of $Y_\alpha j$ is $\frac{2\bar u}{\aconst}Y_\alpha\bar{\mathsf A}$. Let $X_\alpha$ be the divergence of $e_{\alpha\beta}\Ybar_{\dot\beta}\bar S$ in the vector index. With $\aconst\partial_{\beta\dot\beta}=\{Y_\beta,\Ybar_{\dot\beta}\}$ and $Y\bar S=0$ one finds
\begin{equation}\label{e:divpart}
 X_\alpha=\aconst^{-1}Y_\alpha\bar{\mathsf A} .
\end{equation}
So the first expression in \eqref{e:J} is conserved, and no other multiple of its last term makes it so. The second one is the mirror image.

\emph{Stress.} Insert both in (\ref{A6}). The opposite coefficients of $Yj$ and $\Ybar j$ give the difference of the two compositions. $\Ybar_{\dot\alpha}\Ybar_{\dot\beta}\bar S=e_{\dot\alpha\dot\beta}\bar{\mathsf A}$ and $Y_\alpha Y_\beta S=e_{\alpha\beta}\mathsf A$ give \eqref{e:stress} up to a multiple of $\epsilon\partial j$. This is antisymmetric and $T$ is symmetric. So the symmetric part removes it.
\end{proof}

The multiplet is that of Ferrara and Zumino \cite{FZ}, in the normalization of \cite[(4.1)]{Xu}. Here it is derived for the stress of the constructed theory, from the count of types.

\subsection{Descent}

\begin{lemma}[Xu, (4.2) to (4.4)]\label{L:descent}
Let $a_\mu=\frac1{u\aconst}q'j_\mu$. Then $qS=0$ and
\begin{equation}\label{e:descent}
 qa_\mu=\partial_\mu S,\qquad\partial_\nu a_\mu-\partial_\mu a_\nu=q\,b_{\nu\mu},
\end{equation}
\begin{equation}\label{e:b}
 b_{\alpha-,\mu}=\tfrac1{\aconst}Y_\alpha a_\mu-\tfrac1{u\aconst}\partial_\mu j_{\alpha+},\qquad
 b_{\alpha+,\beta+}=e_{\alpha\beta}B_*,\qquad C(z)=\ang p{a_{\cdot+}}=qB_*(z).
\end{equation}
If both indices of $b$ are $-$, take half the difference of the two choices.
\end{lemma}
\begin{proof}
The first equation is Corollary~\ref{C:descent}. In its proof $a_{\alpha-}=\frac1{u\aconst}qh_\alpha+\frac1{\aconst}Y_\alpha S$. Next $qY_\alpha a_\mu=\aconst d_\alpha a_\mu-Y_\alpha\partial_\mu S$. Hence
\[
 q\big(\tfrac1{\aconst}Y_\alpha a_\mu\big)=d_\alpha a_\mu-\tfrac1{\aconst}\partial_\mu Y_\alpha S=d_\alpha a_\mu-\partial_\mu a_{\alpha-}+\tfrac1{u\aconst}q\partial_\mu h_\alpha .
\]
The last statement is (\ref{A7}).
\end{proof}

\paragraph{Boost weights.}
In real time use $a^{\rm M}=iR a^{\rm E}$ and $b^{\rm M}=-(R\otimes R)b^{\rm E}$ so that \eqref{e:descent} holds with real-time derivatives. Thus $C^{\rm M}=-C^{\rm E}$ and $B_*^{\rm M}=-B_*^{\rm E}$. We omit the superscripts when the coordinates specify the convention.

Let $n$ be a real null vector, as a bispinor $n^{\alpha\dot\alpha}=u_n^\alpha z^{\dot\alpha}$, and let $z'$, $u_n'$ be the opposite spinors. The index $n$ means contraction. A boost along the spatial axis of $n$ gives $z,u_n$ the weight $\frac12$ and $z',u_n'$ the weight $-\frac12$. If $w\perp n$ is spatial, $w$ is a combination of $u_nz'$ and $u_n'z$ and has weight $0$. So $a_w$ has the weight $\frac12$, $a_n$ has $\frac32$, and $b_{wn}$ has $2$, since $q$ has the weight $-\frac12$ in \eqref{e:descent}.

\subsection{Left rotations are exact}

\begin{lemma}[Xu, Appendix B.1]\label{L:left}
Let $X$ be a field with $qX=0$ in a sum of representations of left spin $\ge\frac12$. Then $X=qW$ with a field $W$. One can choose $W$ with the left spin of $X$, and with the dotted weight of $X$ raised by $\frac12$.
\end{lemma}
Xu sketches the four blocks of the stress that enter. We write out the coefficients.
\begin{proof}
Let $M$ be a $2\times2$ matrix of trace zero, $\zeta=M\mathsf z$, $\eta=M\mathsf y$, where $\mathsf z^\alpha,\mathsf y^\alpha$ are the coordinates with $p_\alpha\mathsf z^\beta=d_\alpha\mathsf y^\beta=\delta_\alpha^\beta$, $d\mathsf z=p\mathsf y=0$. Take $f(x)=f_1(x/r)$ with $f_1$ smooth, one on the unit ball and zero outside the ball of radius two. By (\ref{A4}) the action $M\!\cdot\!X$ of the left rotation on $X$ at the origin is, up to a constant, the shell integral of $\Theta$ against $X(0)$, with
\begin{equation}\label{e:rot}
 \Theta=\zeta^\alpha\big[\ang{pf}{\mathsf T_{\cdot-,\alpha+}}-\ang{df}{\mathsf T_{\cdot+,\alpha+}}\big]+\eta^\alpha\big[\ang{pf}{\mathsf T_{\cdot-,\alpha-}}-\ang{df}{\mathsf T_{\cdot+,\alpha-}}\big].
\end{equation}
Write $\equiv$ for equality up to $q$ of a field. As $qX=0$, a term $q(G)$ in the shell gives $q$ of the shell of $G$.

\emph{The four blocks.} Put $t_\alpha=q'h_\alpha=u\aconst\,a_{\alpha+}$. One has $\bar{\mathsf A}=-qq'\bar S\equiv0$, so \eqref{e:div} gives $2u\mathsf A\equiv\aconst(\ang pl-\ang dh)$. Also $q'Y_\alpha-Y_\alpha q'
=\aconst p_\alpha-2Y_\alpha q'$, $qY_\alpha-Y_\alpha q\equiv-\aconst d_\alpha$, and $Y_\alpha q'l_\beta=ue_{\alpha\beta}\mathsf A+Y_\alpha qh_\beta\equiv ue_{\alpha\beta}\mathsf A+\aconst d_\alpha h_\beta$. With \eqref{e:stress}
\begin{equation}\label{e:blocks}
\begin{aligned}
 \mathsf T_{\beta+,\alpha+}&\equiv\tfrac{\aconst}2(p_\alpha h_\beta+p_\beta h_\alpha)-(Y_\alpha t_\beta+Y_\beta t_\alpha),\\
 \mathsf T_{\beta-,\alpha-}&\equiv-\tfrac{\aconst}2(d_\alpha l_\beta+d_\beta l_\alpha),\\
 \mathsf T_{\beta-,\alpha+}=\mathsf T_{\alpha+,\beta-}&\equiv\tfrac{\aconst}2(2p_\alpha l_\beta-p_\beta l_\alpha-3d_\alpha h_\beta).
\end{aligned}
\end{equation}
For the last line half of $(q'Y_\alpha-Y_\alpha q')l_\beta+(qY_\beta-Y_\beta q)h_\alpha$ is $\frac{\aconst}2p_\alpha l_\beta-ue_{\alpha\beta}\mathsf A-\aconst d_\alpha h_\beta-\frac{\aconst}2d_\beta h_\alpha$. The trace term adds $2ue_{\alpha\beta}\mathsf A$. Then insert $2ue_{\alpha\beta}\mathsf A\equiv\aconst(p_\alpha l_\beta-p_\beta l_\alpha-d_\alpha h_\beta+d_\beta h_\alpha)$. The coefficients agree with the blocks of \cite[Appendix B.1]{Xu} up to the common factor $-2$ at $\aconst=2$.

\emph{The terms with $t$.} By \eqref{e:mult} and $q'^2=0$, $Y_\alpha t_\beta-Y_\beta t_\alpha=\aconst e_{\alpha\beta}\ang ph$. So these terms contribute to $\int\Theta$
\begin{equation}\label{e:tterms}
 \int\zeta^\alpha e^{\gamma\beta}d_\gamma f\,(Y_\alpha t_\beta+Y_\beta t_\alpha)=2\int\zeta^\alpha e^{\gamma\beta}d_\gamma f\,Y_\beta t_\alpha+\aconst\int\zeta^\alpha d_\alpha f\,\ang ph .
\end{equation}
As $\tr M=0$, $\zeta^\alpha=e^{\alpha\delta}p_\delta\mathsf q$ with a quadratic form $\mathsf q$ in $\mathsf z$, so $d_\alpha\mathsf q=0$. Integrate by parts in $p_\delta$. The first term on the right becomes $I_1+I_2$:
\[
 I_1=2\int\mathsf q\,e^{\gamma\beta}d_\gamma f\,Y_\beta\ang pt,\qquad I_2=-2\int\mathsf q\,e^{\alpha\delta}e^{\gamma\beta}(p_\delta d_\gamma f)\,Y_\beta t_\alpha .
\]
Here the first identity enters. $\ang pt=u\aconst C=u\aconst\,qB_*$, so $Y_\beta\ang pt\equiv u\aconst^2d_\beta B_*$, and $I_1\equiv0$ by parts, since $d\mathsf q=0$ and $\ang dd=0$. In $I_2$ move $d_\gamma$. The brackets give $\aconst\,e^{\gamma\beta}d_\gamma Y_\beta=[q,Y_1Y_2]\equiv-Y_1Y_2q$, and $qt_\alpha=u\aconst p_\alpha S$. So
\[
 I_2\equiv-2u\int\mathsf q\,e^{\alpha\delta}(p_\delta f)\,p_\alpha\mathsf A=-2u\int\zeta^\delta p_\delta f\,\mathsf A\equiv-\aconst\int\zeta^\alpha p_\alpha f\,(\ang pl-\ang dh).
\]

\emph{The rest.} What is left is linear in $l$ and $h$. In units of $\frac{\aconst}2$ it is the integral of
\begin{align*}
 &\zeta^\alpha e^{\gamma\beta}p_\gamma f(2p_\alpha l_\beta-p_\beta l_\alpha-3d_\alpha h_\beta)-\zeta^\alpha e^{\gamma\beta}d_\gamma f(p_\alpha h_\beta+p_\beta h_\alpha)\\
 &-\eta^\alpha e^{\gamma\beta}p_\gamma f(d_\alpha l_\beta+d_\beta l_\alpha)-\eta^\alpha e^{\gamma\beta}d_\gamma f(2p_\beta l_\alpha-p_\alpha l_\beta-3d_\beta h_\alpha)\\
 &-2\zeta^\alpha p_\alpha f(\ang pl-\ang dh)+2\zeta^\alpha d_\alpha f\ang ph .
\end{align*}
Move all derivatives off $l,h$. Use $p_\beta\zeta^\alpha=d_\beta\eta^\alpha=M^\alpha{}_\beta$, $d\zeta=p\eta=0$, $\tr M=0$. Put $N^{\alpha\gamma}=M^\alpha{}_\beta e^{\beta\gamma}$, which is symmetric, and $w_f=\ang pdf$. In the order of the six terms above:
\begin{center}
\small
\begin{tabular}{L{3cm}L{9cm}l}
\toprule
coefficient of & contributions & sum\\
\midrule
$\zeta^\alpha e^{\gamma\beta}(p_\alpha p_\gamma f)\,l_\beta$ & $-2$ (first), $+2$ (fifth) & $0$\\
$N^{\alpha\beta}(p_\beta f)\,l_\alpha$ & $-1$ (first), $-1$ (third), $+2$ (fifth) & $0$\\
$w_f\,\eta^\alpha l_\alpha$ & third: $e^{\gamma\beta}(d_\alpha p_\gamma f)\eta^\alpha l_\beta+w_f\eta^\alpha l_\alpha$; fourth: $-2w_f\eta^\alpha l_\alpha-e^{\gamma\beta}(p_\alpha d_\gamma f)\eta^\alpha l_\beta$; the two mixed terms add to $+w_f\eta^\alpha l_\alpha$ & $0$\\
$N^{\alpha\beta}(d_\beta f)\,h_\alpha$ & $-1$ (second), $+3$ (fourth), $-2$ (sixth) & $0$\\
$\zeta^\alpha h_\beta$ with two derivatives of $f$ & $e^{\gamma\beta}(3d_\alpha p_\gamma+p_\alpha d_\gamma-2d_\gamma p_\alpha-2p_\gamma d_\alpha)f=e^{\gamma\beta}(p_\gamma d_\alpha-p_\alpha d_\gamma)f$, which gives $+w_f\zeta^\alpha h_\alpha$; and $-w_f\zeta^\alpha h_\alpha$ (second) & $0$\\
\bottomrule
\end{tabular}
\end{center}
Here $e^{\gamma\beta}(p_\gamma d_\alpha-p_\alpha d_\gamma)f=\delta^\beta_\alpha w_f$. So $\int\Theta\equiv0$. Thus $M\!\cdot\!X=qG_r$ in words outside the shell. Each discarded variation has a fixed field at the origin and one on the shell. Its weight is a sum of coordinate polynomials times derivatives of $f$. A derivative of order $l$ costs $O(r^{-l})$ and the shell has volume $O(r^4)$. Hence a fixed power of $1/r$ bounds the total variation and (\ref{A9})(iv) gives $M\!\cdot\!X$ in the image of $q$.

\emph{Conclusion.} The left rotations commute with $q$. In the span of the left rotations of $X$ the Casimir is invertible. Writing $X$ as the Casimir applied to its inverse image expresses it as a sum of $M\!\cdot\!X'$ with $qX'=0$. Thus $X=qW$. For each left spin and dotted weight of $X$ project $W$ by the corresponding left character and by the circle Fourier projection at the weight raised by $\frac12$. These projections give the desired preimage since $q$ preserves left spin and lowers dotted weight by $\frac12$.
\end{proof}

\begin{remark}
The coefficients in \eqref{e:blocks} can be tested by conservation. Up to $q$ of a field the divergence of the row $\alpha+$ is $\frac{\aconst}2$ times $p_\alpha\ang dh-d_\alpha\ang ph+\ang pdh_\alpha=0$, and that of the row $\alpha-$ is the same with $l$. The trace condition on $M$ is needed: $S$ is killed by $q$, it is a left scalar, and it is not of the form $qW$.
\end{remark}

\subsection{The product of \texorpdfstring{$\hv$}{h} bilinears}

Let $w$ be a unit spatial vector, $c_1,\dots,c_{\hv}$ distinct real numbers and $x_i=x+rc_iw$, all at one time. Put $v=\omega(S)$, $\sigma=S-v$, $\Pi_i=\prod_{j\ne i}S(x_j)$, $\Pi_{ij}=\prod_{k\ne i,j}S(x_k)$ and
\[
 \Phi_r=\prod_iS(x_i),\qquad U_\mu(r)=\sum_ia_\mu(x_i)\Pi_i,\qquad qU_\mu=\partial_\mu\Phi_r .
\]

\begin{lemma}[Xu, Appendix B.2]\label{L:displace}
Move the sites by $\delta x_i=d_i$ in a fixed frame. Then $\delta U_\mu=\partial_\mu V+q\mathsf Z_\mu$ with
\begin{equation}\label{e:displace}
 V=\sum_ia_{d_i}(x_i)\Pi_i,\qquad \mathsf Z_\mu=\sum_ib_{d_i\mu}(x_i)\Pi_i+\sum_{i\ne j}a_{d_i}(x_i)a_\mu(x_j)\Pi_{ij}.
\end{equation}
\end{lemma}
\begin{proof}
$\delta a_\mu(x_i)=\partial_\mu a_{d_i}+qb_{d_i\mu}$ and $\delta S(x_j)=qa_{d_j}$ by \eqref{e:descent}. In $\partial_\mu V$ the derivative of $\Pi_i$ gives $\sum_{i\ne j}a_{d_i}(x_i)(qa_\mu(x_j))\Pi_{ij}$. In $q$ of the last sum the second factor gives the same term with a minus sign, since $a$ is odd. The first factor gives $(qa_{d_i}(x_i))a_\mu(x_j)\Pi_{ij}$, which is the motion of $S(x_i)$ in $U_\mu$.
\end{proof}

\begin{lemma}\label{L:mean}
$v^{\hv}=\xi$. So $v\ne0$.
\end{lemma}
\begin{proof}
$\delta\Phi=qV$ has mean zero, since the charge kills $\Omega$. So $\omega(\Phi)$ does not depend on the sites. When they are far apart it is $v^{\hv}$, by one vacuum. In the average \eqref{e:Phi0} it is $\omega(\Phi^0)=\xi$ by (\ref{A8}), since $\omega(qY)=0$.
\end{proof}
This is the only use of $\xi\ne0$. That such words do not depend on the points goes back to \cite{NSVZ}. The use for an identity of operators is in \cite[Section 5 and Appendix A.3]{Xu}.

\begin{lemma}\label{L:commute}
Let $P_r$ be a product of fields at $x+rv_j$. Then $q\,\pi_dP_r-\pi_{d+1/2}(qP_r)$ and $\partial\pi_dP_r-\pi_{d+1}(\partial P_r)$ tend to zero in $\cV$ as $r\to0$, if $d$ is at least the total weight of $P_r$ and has its parity.
\end{lemma}
\begin{proof}
By (\ref{A4}) $q(P_r-\pi_dP_r)$ is as small in words as $P_r-\pi_dP_r$. By the product rule $qP_r$ is a finite sum of products of fields and has its own expansion. So the difference is an element of a fixed list that tends to zero in words. Words separate the list. For the common derivative $\partial$ move the derivative of the error to the spectators by translation invariance.
\end{proof}

\begin{lemma}[Separated sites; Xu, (5.4)]\label{L:separated}
Let $n=u_nz$ be null and future directed, $n\perp w$. As forms between vectors of bounded energy, at $r=1$,
\begin{equation}\label{e:separated}
 U_n(1)=\partial_nK_w(z)+q\,Z_{w,n}+\partial_nY_> .
\end{equation}
$K_w(z)$ is linear in $z$ and depends on $n$ through $z$ only. $Z_{w,n}$ is even, of boost weight $2$, has mean zero, and is a sum of fields and an integral $\int_0^1R_{\rho,n}\,d\rho/\rho$ of remainders of products with sites on the segment along $w$. $Y_>$ is an odd field of dotted spin at least $\frac32$.
\end{lemma}
\begin{proof}
\emph{Radial part.} Take $d_i=\rho c_iw$, that is $\delta=\rho\,\partial_\rho$. Integrate \eqref{e:displace}:
\[
 U_n(1)-U_n(b)=\partial_n\int_b^1V_\rho\frac{d\rho}\rho+q\int_b^1\mathsf Z_{\rho,n}\frac{d\rho}\rho .
\]
Take a high cap of the appropriate parity for each product. By (\ref{A9})(ii) each of $U,V,\mathsf Z$ is a field plus a remainder that is $O(\rho^\delta)$ in a fixed norm $\cB_l$. Fix one unit direction. Apply Lemma~\ref{L:affine} once to the real and imaginary parts of all the tensor components of the following listed expressions at $b=r_i\to0$. Include $\Phi$ at cap $3\hv$ and at the high cap, $U$, $V$, $\mathsf Z$ with the displacement index free, and the radial integrals from $b$ to $1$ of the listed parts of $V$ and $\mathsf Z$. Keep all input indices free before contraction with the frame and the displacement. The resulting weights are admissible. The two projections of $\Phi$ differ by $o(1)$ in the larger list, by subtracting their expansion errors in finitely many separating words. The averages of remainders at $b\to0$ tend to zero. So
\[
 U_n(1)-U_n^0(w)=\partial_n(\cdots)+q\Big(\text{field}+\int_0^1R_{\rho,n}\frac{d\rho}\rho\Big),
\]
where $R$ is the remainder of $\mathsf Z$ and $U^0$ a field. The limits hold in $\cB_l$. A derivative costs one more power of $1+H$ and $q$ half a power. So the identity holds in $\cB_{l+1}$.

\emph{Angular part.} Work first in Euclidean words. Under $g\in\Spin(4)$ the projected product in the direction $gw$ is obtained by rotating the inputs back and the output forward. Thus its coefficients as functions of $g$ belong to the span of matrix entries of fixed finite representations. The same holds after contraction with polynomial functions of the direction and the displacement. Thus the listed tensors converge on $\mathbb S^3$ with every angular derivative.

Let $U^0_\mu(w)$ be the resulting field and let $V^0,\mathsf Z^0_\mu$ be the one-forms obtained with $d_i=rc_i\,\delta w$. Test \eqref{e:displace} against a smooth tangent vector field on the sphere. Integrate the angular derivative by parts before replacing the products by their listed parts. A common derivative in $x$ transfers to the spectators by translation invariance. A $q$ on a remainder is bounded by (\ref{A4}). Thus the errors vanish by the uniform expansion and the bounded absolute sums of the weights. For $qU_\mu=\partial_\mu\Phi_r$ use Lemma~\ref{L:commute} with matching output caps. Separation of the lists gives
\[
 dU^0_\mu=\partial_\mu V^0+q\mathsf Z^0_\mu,\qquad qU^0_\mu(w)=\partial_\mu\Phi(w)
\]
first weakly and then pointwise. Apply $\mathsf L=\Delta^{-1}\operatorname{div}$ to the one-forms, taking the inverse on functions of mean zero. Write $U_{0,\mu}$ for the spherical average. Since $\mathsf Ld$ subtracts this average,
\[
 U^0_\mu(w)=U_{0,\mu}+\partial_\mu\mathsf LV^0(w)+q\mathsf L\mathsf Z^0_\mu(w).
\]

\emph{The average.} $q(U_{0,\alpha+}-\partial_{\alpha+}Y)=\partial_{\alpha+}(\Phi^0-qY)=0$ by (\ref{A8}), which holds for our family of weights. Here the second identity enters. Project $Y$ to left spin zero and dotted weight $\frac12$, since $\Phi^0$ is a scalar. Then $U_{0,\alpha+}-\partial_{\alpha+}Y$ is a left doublet, since $w$ has been averaged. By Lemma~\ref{L:left} it is $qW_\alpha$ with $W$ of dotted weight $\frac32$. Choose the doublet equivariantly by averaging the preimage map over the left group. Transport these choices from one dotted frame by the complexified dotted group. The list identities intertwine its action by complexifying the infinitesimal rotations.

\emph{Sorting.} $V$ contains $a$ once and no $z'$. So all gradient terms but $Y$ are linear in $z$. The part of $Y$ of dotted spin $\frac12$ and weight $\frac12$ is $y_{\dot\alpha}z^{\dot\alpha}$, linear in $z$. The rest is $Y_>$. The listed tensors and $\mathsf L$ intertwine the Euclidean stabilizer of $w$. On the finite spaces above they therefore intertwine its complexified Lie algebra, including the generator of the real boost along $n$. This boost fixes $w$ and the sites. It multiplies $z,u_n$ by $e^{\theta/2}$ and $z'$ by $e^{-\theta/2}$. So both sums of $\mathsf Z_n$ in \eqref{e:displace} have weight $2$, also after $\mathsf L$, which commutes with the stabilizer of $w$. $u_n^\alpha W_\alpha$ has the weight $\frac12+\frac32$. A form of boost weight $2$ has mean zero, since $\Omega$ is invariant.
\end{proof}
Averages over scales take the place of the finite part that Xu uses.

\begin{proposition}[Main identity; Xu, (5.7)]\label{P:main}
For $R\ge1$ and $n\perp w$
\begin{equation}\label{e:main}
 v^{\hv-1}\sum_ia_n(x+c_iw)=\partial_n(\text{linear in }z)+q\Big(Z_{w,n}+\int_1^RM_r\frac{dr}r\Big)+\partial_nY_>-W_R,
\end{equation}
\begin{equation}\label{e:WM}
\begin{aligned}
 W_r&=\sum_ia_n(x_i)(\Pi_i-v^{\hv-1}),\\
 M_r&=r\sum_ic_ib_{wn}(x_i)(\Pi_i-v^{\hv-1})+r\sum_{i\ne j}c_ia_w(x_i)a_n(x_j)\Pi_{ij}.
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Subtract from \eqref{e:displace}, $d_i=rc_iw$, $\mu=n$, the variation $\sum_i(\partial_na_{d_i}+qb_{d_in})(x_i)$ times $v^{\hv-1}$. So $r\partial_rW_r=\partial_nN_r+qM_r$ with $N_r=r\sum_ic_ia_w(x_i)(\Pi_i-v^{\hv-1})$, linear in $z$. Now $v^{\hv-1}\sum_ia_n(x_i)|_{r=1}=U_n(1)-W_1$ and $W_1=W_R-\int_1^R(\partial_nN_r+qM_r)\frac{dr}r$. Insert \eqref{e:separated}.
\end{proof}

At transfer $k$ the left side is $\Lambda_w(k)a_n$ with $\Lambda_w(k)=v^{\hv-1}\sum_ie^{ic_ik\cdot w}$, and $\Lambda_w(0)=\hv v^{\hv-1}\ne0$. This is the derivative of $s^{\hv}-\xi$ at the root $v$. So the root is simple exactly because $v\ne0$. The subtraction, which is Xu's, removes from $M_r$ the term $rb$ that is linear in the fields. The convergence of the integral depends on it.

\subsection{A curl of the stress that is a variation}

Choose the phase of $j$ so its real-time vector is hermitian. Its adjoint lies on the same line by reflection and (\ref{A5}). This choice multiplies $u,\bar u$ by the same phase and $g$ by its inverse, leaving $a$ unchanged. Let $F={*dj}$, and let $\mathsf\Pi$ be the projection of tensors with three vector indices $\alpha\beta\gamma$ that makes them antisymmetric in $\alpha\beta$ and then removes the trace and the totally antisymmetric part. For a real number $c$ put, with vector indices,
\begin{equation}\label{e:D}
 D_{\alpha\beta\gamma}=\mathsf\Pi(\partial_\alpha T_{\beta\gamma}+c\,\partial_\gamma F_{\alpha\beta}).
\end{equation}
This is the tensor (7.1) of \Xu. It is hermitian and has 16 components, of the types $(1,3)$ and $(3,1)$. The first part is $D(z)_b=e^{ad}D_{az,dz,bz}$, where a bispinor index $az$ means contraction of the dotted index with $z$.

\begin{lemma}[Xu, (7.1) and Appendix D.1]\label{L:D}
There is one real $c$ with $Y_bC(z)=k_0D(z)_b$ and a number $k_0\ne0$. The part of type $(3,1)$ is the adjoint.
\end{lemma}
\begin{proof}
Use the real-time components of Lemma~\ref{L:algebra}. Write $g_{\rm M}=-ig$ so that $g_{\rm M}/\aconst_{\rm M}=g/\aconst$ in \eqref{e:stress}. Contract with $\dot\alpha=\dot\beta=z$. The metric drops out since $e_{zz}=0$. The difference $\Ybar_zY_\alpha-Y_\alpha\Ybar_z=\aconst_{\rm M}\partial_{\alpha z}-2Y_\alpha\Ybar_z$ enters symmetrized in $\alpha\beta$. Thus
\[
 Y_{(b}\Ybar_zj_{a)z}=-\tfrac{\aconst_{\rm M}}{g_{\rm M}}T_{az,bz}+\tfrac{\aconst_{\rm M}}2\partial_{(bz}j_{a)z}.
\]
The antisymmetric part follows from \eqref{e:mult} and $\Ybar_z^2=0$: $Y_b\Ybar_zj_{az}-Y_a\Ybar_zj_{bz}=\aconst_{\rm M}(\partial_{bz}j_{az}-\partial_{az}j_{bz})$. Together
\begin{equation}\label{e:YYj}
 Y_b\Ybar_zj_{az}=-\tfrac{\aconst_{\rm M}}{g_{\rm M}}T_{az,bz}+\aconst_{\rm M}\big(\tfrac34\partial_{bz}j_{az}-\tfrac14\partial_{az}j_{bz}\big).
\end{equation}
Apply $\ang{\partial_{\cdot z}}{\cdot}$ in the index $a$. The last term drops, and $u\aconst_{\rm M} C(z)=\ang{\partial_{\cdot z}}{\Ybar_zj_{\cdot z}}$ in real time. So
\[
 u\aconst_{\rm M}\,Y_bC(z)=-\tfrac{\aconst_{\rm M}}{g_{\rm M}}\ang{\partial_{\cdot z}}{T_{\cdot z,bz}}+\tfrac{3\aconst_{\rm M}}4\partial_{bz}\ang{\partial_{\cdot z}}{j_{\cdot z}}.
\]
In $D(z)_b$ the trace is gone since $e_{zz}=0$, and the totally antisymmetric part since it would be antisymmetric in three two-valued indices. The star acts on this chirality by $\lambda_*=\pm i$. So $D(z)_b=\ang{\partial_{\cdot z}}{T_{\cdot z,bz}}+2c\lambda_*\partial_{bz}\ang{\partial_{\cdot z}}{j_{\cdot z}}$ up to a common sign. The two tensors on the right are independent. Indeed normalize $j$ to its free vector $\lambda_a\bl_{\dot a}$ at short distance. By (\ref{A5}) and \eqref{e:freeq} the free form of $Y_b\Ybar_zj_{az}$ contains $F_{ab}\bF_{zz}$ with nonzero coefficient. Its contracted derivative contains $e^{da}F_{ab}\partial_{dz}\bF_{zz}$. The derivative of the curl of $j$ has only spinors and contains $\lambda_a e^{da}\partial_{bz}\partial_{dz}\bl_z$. Both terms survive the free equations, which symmetrize the derivative indices. Hence the proportionality holds exactly for $c=-3g_{\rm M}/(8\lambda_*)$.

\emph{Reality.} Write $\bar Q_{\dot c}=Q_c^\dagger$. Then
\[
 \{Q_b,[\bar Q_{\dot c},j_{a\dot d}]\}^\dagger
 =-\{\bar Q_{\dot b},[Q_c,j_{d\dot a}]\}.
\]
Thus $(\Ybar Y-Y\Ybar)j/(\alpha_0\beta_0)$ is hermitian as a tensor. By \eqref{e:stress} its symmetric traceless part is $2\aconst_{\rm M}T^{\rm tf}/(g_{\rm M}\alpha_0\beta_0)$. A pure trace conserved stress would have constant scalar in separated words, hence zero translation flux, contrary to $\partial S\ne0$. Thus $T^{\rm tf}$ is nonzero and hermitian. Since $\aconst_{\rm M}/(\alpha_0\beta_0)=-2i$ by Lemma~\ref{L:algebra}, $g_{\rm M}$ is imaginary and $c$ is real.
\end{proof}

\subsection{A local test that moves every field}

\begin{lemma}[Xu, Appendix E.1]\label{L:test}
There are fixed $f^I_\mu\in C_c^\infty(\R^4)$, where $I$ runs over the components of $D$, such that for each finite product $A$ of smears of fields supported in the ball of radius $\rho$ and all $R\ge C\max(\rho,1)$
\begin{equation}\label{e:test}
 L_R^{(\mu)}=\int f^I_\mu(x/R)\,D_I(x)\,d^4x,\qquad[L_R^{(\mu)},A]=\pm i\,\partial_\mu A\quad\text{on }\Dinf .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The test.} This step is Xu's. Use the signature $(+,-,-,-)$. Let $a$ be a constant vector and $\theta(t)$ smooth, zero below $-1$ and one above $1$. Put
\begin{gather*}
 V_\mu=\tfrac16x^2a_\mu\theta(t/R),\qquad B_{\alpha\beta}=\partial_\alpha V_\beta-\partial_\beta V_\alpha,\qquad w_\beta=\partial^\alpha B_{\alpha\beta},\\
 C_{\alpha\beta\gamma}=\tfrac12(3\partial_\gamma B_{\alpha\beta}-g_{\alpha\gamma}w_\beta+g_{\beta\gamma}w_\alpha).
\end{gather*}
For $t>R$ one has $B_{\alpha\beta}=\frac13(x_\alpha a_\beta-x_\beta a_\alpha)$, $w=a$ and $C=0$. For $t<-R$ all vanish. So $C$ is supported in $\abs t\le R$, and it is a function of $x/R$. It is antisymmetric in $\alpha\beta$, its trace is $\frac12(3-4+1)w_\beta=0$, and its totally antisymmetric part is a multiple of $dB=0$. So $\mathsf\Pi C=C$. Also
\[
 \partial^\alpha C_{\alpha\beta\gamma}=\partial_\gamma w_\beta,\qquad\partial^\gamma C_{\alpha\beta\gamma}=\Box B_{\alpha\beta}=\partial_\alpha w_\beta-\partial_\beta w_\alpha ,
\]
the first by $\partial\!\cdot\!w=0$, the second by $dB=0$. Take a spatial cutoff $\chi_R=\chi(\mathbf x/R)$ equal to one for $\abs{\mathbf x}\le2R$ and zero for $\abs{\mathbf x}\ge3R$, and $L_R=-\int\chi_RC^{\alpha\beta\gamma}D_{\alpha\beta\gamma}$.

\emph{Integration by parts.} Terms with $\partial\chi_R$ are supported at $\abs{\mathbf x}\ge2R$, $\abs t\le R$. This region is spacelike to the support of $A$ for $R\ge C\rho$. By (\ref{A9})(iii) they commute with $A$. The term with $j$ becomes a multiple of $\int\chi_R\,dw\wedge dj=-\int d\chi_R\wedge dw\wedge j$ up to sign, where $dw$ lives in $\abs t\le R$. So it commutes too, for every value of $c$. The term with $T$ is $\int\chi_R(\partial^\gamma w^\beta)T_{\beta\gamma}$. The function $w-a\theta(t/R)$ has compact support in time and $T$ is conserved. Integrating the difference by parts leaves only a wall term commuting with $A$. Thus in the commutator replace $w$ by $a\theta(t/R)$. What is left is $T_{\beta0}a^\beta$ with the cutoff $\chi_R$ in space and the time profile $R^{-1}\theta'(t/R)$ of integral one. Let $T_\chi(t)$ be $\int\chi_R T_{\beta0}a^\beta d^3x$ at the time $t$. The passage from its flux to a commutator in real time is written out now.

\emph{Passage to real time.} Only the spectral bound, locality, reconstruction, the Euclidean flux and the one-field bound (\ref{A9})(i) enter this passage. Let $A$ be a field at the origin. Fix $s>0$ and put $\Psi=e^{-sH}v$, $\Psi'=e^{-sH}v'$ for arbitrary vectors $v,v'$. In the strips $0<\pm\Re\tau<s/2$ respectively put
\[
 f_+(\tau)=\ang{e^{\bar\tau H}\Psi'}{T_\chi e^{-\tau H}A\Psi},
 \qquad
 f_-(\tau)=\ang{A^\dagger\Psi'}{e^{\tau H}T_\chi e^{-\tau H}\Psi}.
\]
Interpret the products as forms, summing the three energies in unit intervals. By (\ref{A9})(i) each matrix block grows at most polynomially in the two endpoints. The outer energies retain damping at least $s/2$ and the intermediate energy has damping $\abs{\Re\tau}$. Thus the sums are holomorphic with bounds
\[
 C_{s,R}\norm v\norm{v'}(1+\abs{\Re\tau}^{-m}).
\]
On testing in $t=\Im\tau$ the sums converge to the ordered boundary products. Indeed between intervals $i,j$ at $T_\chi$ integration by parts gives arbitrary powers of $(1+|i-j|)^{-1}$. Factor out $e^{it(i-j)}$ first, leaving generators of norm at most one. This pays for the intermediate sum even on the boundary.

The difference of the boundary values is the matrix element of $[T_\chi(t),A]$. Its derivative vanishes on $|t|<3R/2$ by conservation and locality at the spatial wall. To apply locality first smear $A$ with a smooth approximate identity at zero. The block bounds above are uniform for nonnegative smears of integral one and each fixed block converges by translation continuity on finite bands. Thus the assertion holds for the point field. The constant $k_s(v',v)$ on this interval is a bounded form by testing with one function of integral one there. By the one-variable edge of the wedge theorem $f_+-k_s$ and $f_-$ continue through zero as one holomorphic function. Hence
\[
 k_s(v',v)=\lim_{\epsilon\downarrow0}
   \big(f_+(\epsilon)-f_-(-\epsilon)\big).
\]

\emph{Flux.} Take $v,v'$ first from the dense span of Euclidean words at strictly negative, distinct times. Reflection gives the later spectators. The heat shifts both sets at least $s$ from zero. By the time semigroup the two values are Euclidean insertions on the planes $\pm\epsilon$. Apply Gauss' theorem between the planes outside a sphere of radius $\epsilon/2$ about $A$. The term with $\nabla\chi_R$ is $O_{v,v',s,R}(\epsilon)$ by smoothness on a compact set of separated configurations. The sphere gives the translation derivative by (\ref{A4}). In real components $T_{\beta0}$ carries one factor $\operatorname{diag}(1,-i,-i,-i)_\beta{}^\nu$ of the continuation matrix of Lemma~\ref{L:algebra} on its first index. Thus
\[
 k_s(v',v)=-i\ang{\Psi'}{a^\beta\partial_\beta A\,\Psi}.
\]
The right side too is bounded in $v,v'$ by the one-field estimate with heat. Density proves the equality for all vectors. Taking $v=e^{sH}\Psi$, $v'=e^{sH}\Psi'$ on a finite band removes the heat.

\emph{Smears and products.} Translate the point to $x'$ with $|x'|\le\rho$. The relative time stays in the above interval for $|t|\le R$ and $R$ large against $\rho$. The shift of the spatial cutoff changes the commutator only by a spacelike term. Smear in $x'$ and integrate against $R^{-1}\theta'(t/R)$. Both sides extend from finite bands to $\Dinf$ by the graph bounds for smears. Take $a$ along each axis. The product rule gives \eqref{e:test}.
\end{proof}

\section{Estimates at low energy}\label{S:analysis}

This section follows Section 6 and Appendices C and D.1 of \Xu. Lemma~\ref{L:narrow} and the gain in Lemma~\ref{L:shell} are in \cite{Li}.

\paragraph{Notation.}
$\norm A_E=\norm{P_EA(0)P_E}$. The unit of length is fixed. $k$ is the transfer of energy and momentum of a form and $\abs k$ a Euclidean norm. $A_\tau$ is $A$ with a smooth cutoff to $\abs k\sim\tau$, perhaps in a fixed cap of directions, and $s=\tau/E$. A cutoff is an average over translates. Its cost is the $L^1$ norm of its inverse Fourier transform, which linear changes of $k$ do not alter. So $\partial$ costs $C\tau$ on a shell, and division by $k\!\cdot\!n$ costs $C/\tau$ on a cap where $\abs{k\!\cdot\!n}\ge c\tau$. For a null vector $n=(1,\mathbf m)$ write $p_-=p\!\cdot\!n$ and $p_+$ for the other null component. Then $p_-+p_+=2p_0$, and $p_-p_+\ge\abs{p_\perp}^2$ on the spectrum.

\paragraph{Local elements.}
A \emph{local element} of radius $\rho$ is a finite sum of products of smears supported in a double cone of radius $\rho$, or a limit of these in graph norms. By (\ref{A9}) it maps $\Dinf$ to itself and commutes there, with the graded sign, with local elements at spacelike distance. Products, adjoints, translates and variations by the charges are again local elements. In a \emph{uniform family} the radius and all graph bounds are common. We form no bounded function of a field.

\subsection{Products at separate points}

\begin{lemma}[Xu, Appendix C.1]\label{L:products}
Let $\norm{A_i}_E\le c(1+E)^m$, $i\le M$, for fields with graded locality, and let $x_i$ be points at one time with mutual distances at least $\vp$. Then $\norm{P_LA_1(x_1)\cdots A_M(x_M)P_L}\le C(1+L)^{m'}$, with $C,m'$ depending on $c,m,M,\vp$ only.
\end{lemma}
\begin{proof}
First smear each site in space and time at a scale $\epsilon\le\vp/8$, so that all factors are operators on $\Dinf$. Split each energy transfer smoothly into boxes. A factor with transfer in a box $\beta$ is $\int\check\chi_\beta(t)A(t,x)\,dt$ and has norm at most $C(1+K+\abs\beta)^m$ on $P_K$, uniformly in $\epsilon$. Order the choices of $M$ boxes by the dyadic size $K$ of the largest transfer, with boxes of width $c'K$, a bounded number for each $K$.

\emph{$K\le C_M(1+L)$.} All intermediate energies are at most $C(1+L)$. Multiply the bounds.

\emph{$K>C_M(1+L)$.} The transfers add up to at most $L$ in modulus. So one factor has all its transfers below $-c''K<-L$, and it kills $P_L$. Move it to the right. Its kernel is $Ke^{i\omega t}\eta(Kt)$ with a Schwartz function $\eta$. Let $\theta\in C_c^\infty(\abs t<\vp/4)$ be one on $\abs t\le\vp/8$, and split each kernel in $k_\theta=\theta(t)Ke^{i\omega t}\eta(Kt)$ and the rest $k_\infty$. For $K\vp\ge1$ the Fourier transform of $k_\theta$ at $\nu$ is at most $C_l(1+\abs{\nu-\omega}/K)^{-l}$, and that of $k_\infty$ has the further factor $C_{N'}(K\vp)^{-N'}$ for every $N'$. So both pieces are bounded between graph norms, with powers of $K$, and the second one with $K^{-N'}$. The pieces with $k_\theta$ at different sites commute up to sign, since $\frac\vp4+\frac\vp4+2\epsilon<\vp$. So each commutator has a factor with $k_\infty$, and the product between $P_L$ is at most $C_{N'}K^{C-N'}(1+L)^C$. Sum over $K$. The dyadic values with $K\vp<1$ are finitely many.

The bounds are uniform in $\epsilon$ and in the sites. Each factor in a box has a limit as $\epsilon\to0$. So the smeared products converge to a form that is continuous in the sites. It is the product at the points.
\end{proof}
A similar bound on the smooth domain is in \cite{Li}.

\paragraph{Change of units.}
If $\norm A_E\le CE^\Delta$ for $E\le1$ and $\norm A_E\le CE^m$ for $E\ge1$, $m\ge\Delta$, then the family $r^\Delta A(rx)$, $r\ge1$, with the Hamiltonian $rH$ has norm at most $C(1+K)^m$ at scaled energy $K$. For $K\le r$ it is $r^\Delta C(K/r)^\Delta$, for $K>r$ it is $r^\Delta C(K/r)^m\le CK^m$. So Lemma~\ref{L:products} is uniform in $r\ge1$ for these families. The charges in these units are $r^{1/2}Q$.

\subsection{Narrow states}

For $0<\kappa\le1$ let $\Pi_\kappa$ be the spectral projection on $p_-\le2$, $p_+\le2\kappa^2$. There $\abs{p_\perp}\le2\kappa$ and $p_0\le2$. Choose the spinor basis with $\{Q_1,Q_1^\dagger\}=2p_-$ and $\{Q_2,Q_2^\dagger\}=2p_+$. The charges commute with $\Pi_\kappa$, and $\norm{Q_1^\#\Pi_\kappa}\le2$, $\norm{Q_2^\#\Pi_\kappa}\le2\kappa$. The boost along $\mathbf m$ that multiplies $p_-$ by $1/\kappa$ and $p_+$ by $\kappa$ maps $P_\kappa\Hil$ into $\Pi_\kappa\Hil$.

Let $Y$ be an odd local element of radius $\rho$, $Y_x$ its spatial translates, $Y(g)=\int g(x)Y_x\,d^3x$, and $\Pi\le P_2$ a projection that commutes with translations. Then \cite[(C.2)]{Xu}
\begin{equation}\label{e:anti}
 \norm{Y(g)\Pi}^2\le\Big\lVert\iint\bar g(x)g(y)\,\Pi\{Y_x^\dagger,Y_y\}\Pi\Big\rVert\le C_\rho\gamma\norm g_2^2,\qquad\gamma=\sup_{\abs z\le C\rho}\norm{\Pi\{Y^\dagger,Y_z\}\Pi}.
\end{equation}
The first step adds a positive term. The second holds since the anticommutator vanishes for $\abs{x-y}>C\rho$. Estimates of this kind, where commutators at a distance bound a transfer of momentum, are due to Buchholz \cite{Buchholz}.

\begin{lemma}[Narrow states]\label{L:narrow}
For an even local element $A$ of radius $\rho$ with $\omega(A)=\ang\Omega{A\Omega}$
\begin{equation}\label{e:narrow}
 \norm{\Pi_\kappa(A-\omega(A))\Pi_\kappa}\le C\kappa^{1/2},\qquad0<\kappa\le1 .
\end{equation}
$C$ depends on $\rho$ and on the norms of $(1+H)^{1/2}A^\#P_2$ only.
\end{lemma}
The estimate in this form is \cite[\emph{Uniform vacuum separation}, (3)]{Li}, and the proof is nearly the same. It has the scheme of \cite[Appendix D.2]{Xu}, with narrow states in place of a small region.
\begin{proof}
For even $A$
\begin{equation}\label{e:jacobi}
 [\{a,b\},A]=\{a,[b,A]\}+\{b,[a,A]\}.
\end{equation}
By \eqref{e:algebra} $[P_\mu,A]$ is a sum of terms $\{Q^\#,Y\}$ with $Y=[Q^\#,A]$ odd. Between vectors of $\Pi_\kappa$ the transfer has $\abs{k_3}\le2$ along $\mathbf m$ and $\abs{k_\perp}\le4\kappa$. Cut in $\mathbf k$ only.

\emph{Region $\abs{k_3}\sim\lambda$, $\kappa\le\lambda\le2$.} Divide by $k_3$. $2P_3=\pm(P_- -P_+)$ uses the pairs $Q_1,Q_1^\dagger$ and $Q_2,Q_2^\dagger$, and the outer charge costs at most $2$. The multiplier has $\norm g_2\le C\lambda^{-1}(\lambda\kappa^2)^{1/2}$. By \eqref{e:anti} the piece is at most $C\kappa\lambda^{-1/2}$. The dyadic sum is $C\kappa^{1/2}$.

\emph{Region $\abs{\mathbf k}\sim\mu\le C\kappa$.} Divide by one component of $\mathbf k$ on caps. The outer charge costs at most $2$ and $\norm g_2\le C\mu^{-1}\mu^{3/2}$. The sum is $C\kappa^{1/2}$.

\emph{Zero transfer.} What is left is the limit in norm of $\Pi_\kappa A^{(\epsilon)}\Pi_\kappa$, where $A^{(\epsilon)}$ has the multiplier $\theta(\mathbf k/\epsilon)$, $\theta(0)=1$. Test it between vectors $B'\Omega$, $B\Omega$ with products of smears $B',B$. These are dense in the graph norms. The average passes $B$ but for translates in a bounded set, of weight $O(\epsilon^3)$. $A^{(\epsilon)}\Omega$ tends to the part of $A\Omega$ with $\mathbf p=0$. The spectral projection on $\{\mathbf p=0,\,p_0>0\}$ is zero: its images under boosts are uncountably many, mutually orthogonal and unitarily equivalent, in a separable space. So the part is $\omega(A)\Omega$, by one vacuum, and the limit is $\omega(A)\Pi_\kappa$.
\end{proof}

\subsection{Odd and even fields on a shell}

Let $X$ be a form at the origin, a field or a product at sites of one spatial line orthogonal to $\mathbf m$, of boost weight $j$: undoing the boost above gives $X$ the factor $\kappa^j$, as it gives $p_-$ the factor $\kappa$. The sites do not move. Fix $h\in C_c^\infty(\R^4)$ with $\hat h\ne0$ on $\abs k\le6$.

\begin{lemma}\label{L:shell}
Let $X(h)$ run in a uniform family. For $\abs k\sim s\kappa$, $s\le1$,
\begin{equation}\label{e:shells}
\begin{aligned}
 \norm{P_\kappa X_{s\kappa}P_\kappa}&\le C\kappa^{j+1}s^{3/2}\gamma^{1/2}&&(X\text{ odd}),\\
 \norm{P_\kappa X_{s\kappa}P_\kappa}&\le C\kappa^{j+1}s^{1/2}\gamma^{1/2}&&(X\text{ even, }\abs{k\!\cdot\!n}\ge cs\kappa),
\end{aligned}
\end{equation}
\begin{equation}\label{e:gamma}
 \gamma\le\min\big(C,\ \norm{Y\Omega}^2+\norm{Y^\dagger\Omega}^2+C\kappa^{1/2}\big),
\end{equation}
with $Y=X(h)$ for odd $X$, and the maximum over $Y=[Q_1,X(h)]$, $[Q_1^\dagger,X(h)]$ for even $X$.
\end{lemma}
For $\gamma=1$ these are \cite[(6.1), (6.2)]{Xu}. The factor $\gamma$ is in \cite[\emph{Uniform vacuum separation}, (4)]{Li}. See also \cite[note 278]{Kohze}.
\begin{proof}
The norm is at most $\kappa^j$ times that of $\Pi_\kappa X\Pi_\kappa$ with transfers $\abs{k_-}\le Cs$, $\abs{k_\perp}\le Cs\kappa$, $\abs{k_+}\le Cs\kappa^2$. Pass to $X(h)$ by the multiplier $1/\hat h$. A cutoff in $\mathbf k$ on this box has $\norm g_2^2\le Cs(s\kappa)^2$. In the odd case \eqref{e:anti} gives $C(s^3\kappa^2\gamma)^{1/2}$. In the even case write $2k_-X$ by \eqref{e:jacobi} with $a,b=Q_1,Q_1^\dagger$. Division costs $C/s$ and the outer charge $2$, and \eqref{e:anti} gives $Cs^{-1}(s^3\kappa^2\gamma)^{1/2}$. \eqref{e:gamma} is Lemma~\ref{L:narrow} for the even local element $\{Y^\dagger,Y_z\}$, whose mean is at most $\norm{Y\Omega}^2+\norm{Y^\dagger\Omega}^2$.
\end{proof}

The powers are those of a free field, so they cannot be improved without $\gamma$.

\paragraph{Fields.}
A field of type $(j_1,j_2)$, here with spins and not their doubles, satisfies \eqref{e:shells} with $j=j_1+j_2$ in all components and all caps. Its extremal component for $n=\bar zz$ is a polynomial of degree $2j_1$ in $\bar z$ and $2j_2$ in $z$. The values for $z$ in an open set determine the polynomial. So for each cap finitely many $n$ with $\abs{k\!\cdot\!n}\ge c\abs k$ recover all components.

\paragraph{Sums over shells.}
If the right sides of \eqref{e:shells} are summable over dyadic $s$, the sum is $X-\omega(X)$. The rest at zero transfer is the mean, by the last step of Lemma~\ref{L:narrow}. For a derivative there is no rest.

\subsection{Sizes}

\begin{lemma}\label{L:sizes}
Let $E\le1$.
\begin{enumerate}[label=(\roman*),nosep]
\item For fields
\begin{gather*}
 \norm\sigma_E,\norm j_E\le CE^2,\qquad\norm a_E\le CE^{5/2},\qquad\norm b_E,\norm{B_*}_E\le CE^3,\qquad\norm{Y_>}_E\le CE^{5/2},\\
 \norm{(a_n)_\tau}_E\le CE^{5/2}s^{3/2},\qquad\norm{(Y_>)_\tau}_E\le CE^{5/2}s^{3/2}.
\end{gather*}
\item For $1\le r\le1/E$ and caps with $\abs{k\!\cdot\!n}\ge c\tau$: $\norm{(M_r)_\tau}_E\le CE^3s^{1/2}/r$ and $\norm{(Z_{w,n})_\tau}_E\le CE^3s^{1/2}$.
\item Let $X$ be $M_r$ at fixed $r$, or $Z_{w,n}$, or an adjoint. With constants that may depend on $r$, for all transfers,
\begin{equation}\label{e:log}
 \norm X_E\le CE^3\log\tfrac2E,\qquad\norm{\partial_0X}_E\le CE^4,\qquad\norm{P_EX\Omega}\le CE^3 .
\end{equation}
\item For $R=1/E$: $\norm{(W_R)_\tau}_E\le CE^{9/2}s^{3/2}$.
\end{enumerate}
\end{lemma}
For parts (i), (ii) and (iv) see~\cite[(6.1)--(6.4) and the paragraph on taking the curl]{Xu}. Part (iii) is a supplement, which we need in Section~\ref{S:gap}.
\begin{proof}
(i) $j$ has $j_1+j_2=1$ and mean zero, so \eqref{e:shells} gives $E^2s^{1/2}$ on shells. $a$ is a charge of $j$, which costs $CE^{1/2}$. $a_n$ is extremal with boost weight $\frac32$. For $\sigma$ divide $\partial_nS=qa_n$ by $k\!\cdot\!n$: $\tau^{-1}E^{1/2}E^{5/2}s^{3/2}=E^2s^{1/2}$. By \eqref{e:b} $b$ is made of $Ya$, $\partial j$ and $B_*$. The first two are $E^{1/2}E^{5/2}$ and $E\,E^2$. $B_*$ is even with $j_1+j_2=2$ and mean zero. $Y_>$ is odd with $j_1+j_2\ge\frac32$. Larger spins are smaller.

(ii) Take $r$ as the unit. $r^2\sigma$, $r^{5/2}a$, $r^3b$ are uniform families by (i) and the change of units. By \eqref{e:WM} and Lemma~\ref{L:products} the smears of $r^4M_r$ are uniform, since the terms are $r\cdot b\sigma$ and $r\cdot aa$, that is $r\cdot r^{-5}$, and each further factor $\sigma$ costs $r^{-2}$. The weight is $2$ and the axis of the boost is orthogonal to $w$. \eqref{e:shells} at the scaled energy $rE\le1$ gives $r^{-4}C(rE)^3s^{1/2}$.

For $Z_{w,n}$ use its own unit. It is a field plus $F=\int_0^1R_\rho\,d\rho/\rho$. By (\ref{A9})(ii) $F_b=\int_b^1R_\rho\,d\rho/\rho\to F$ in $\cB_l$. Let $\Pi_i$ be the projection of $H$ on $[i,i+1)$. A smear of a form $\mathsf G\in\cB_l$ satisfies
\[
 \norm{\Pi_i\mathsf G(h)\Pi_j}\le C_m\norm{\mathsf G}_{\cB_l}(1+i)^l(1+j)^l(1+\abs{i-j})^{-m}\quad\text{for every }m .
\]
By Schur's test $F_b(h)\to F(h)$ in graph norms. $F_b(h)$ is a limit in the same norms of finite sums of products of smears near the support of $h$ and the segment, by Lemma~\ref{L:products} with $\vp=cb$. So $F(h)$ is a local element. So \eqref{e:shells} applies to $Z_{w,n}$.

(iii) \eqref{e:shells} needs $\abs{k\!\cdot\!n}\ge c\tau$ with $n\perp w$. This fails near $k\parallel w$. Split $k=(k_T,k_w)$ with $k_T$ orthogonal to $w$, time included. Let $X^{(\varphi)}$ be $X$ turned about $w$ by $\varphi$. The sites lie on the line of $w$ and stay fixed. So $X^{(\varphi)}$ is the same expression with $n,z,z'$ turned, and these enter with a fixed degree. So it is a trigonometric polynomial in $\varphi$ of fixed degree, and $X$ is a combination of finitely many $X^{(\varphi_i)}$ with $\varphi_i$ in any given arc. Let $\abs k\sim sE$ and $\abs{k_T}\sim\delta sE$, with $k_T$ in a small cap.

\emph{$E\le\delta\le1$.} On some arc $\abs{k\!\cdot\!n(\varphi)}\ge c\delta sE$. Boost with $\kappa=E$. The three spatial widths become $C\delta s$, $C\delta sE$, $CsE$. Division by $k_-$ costs $C/(\delta s)$. As in Lemma~\ref{L:shell} the piece is at most $CE^2(\delta s)^{-1}(\delta^2s^3E^2)^{1/2}=CE^3s^{1/2}$. \emph{$\delta\le E$, one piece.} The widths are $CsE$, $CsE^2$, $CsE$. Divide by $k_w\sim sE$, where $P_w$ is a combination of the $\{Q_a,Q_b^\dagger\}$. This gives $CE^2(sE)^{-1}(s^3E^4)^{1/2}=CE^3s^{1/2}$. Sum over dyadic $\delta\ge E$, which gives the logarithm, and over $s$. The mean is zero. $\partial_0$ costs $\delta sE$, in the last piece $sE^2$, and the sum over $\delta$ converges. On $\Omega$ the transfer lies in the forward cone, where $\abs{k_w}\le k_0$. So only $\delta\ge c$ occurs.

(iv) In the unit $R$ the smears of $R^{9/2}W_R$ are uniform, by the terms $a\sigma$. $W_R$ is odd of boost weight $\frac32$. Use \eqref{e:shells} at scaled energy one.
\end{proof}

\subsection{The gradient drops out}

\begin{lemma}[Xu, Appendix C.3]\label{L:geometry}
For each direction of $k\in\R^4\setminus0$ there are a cap around it, four spatial unit vectors $w_i$, on each circle $n\perp w_i$ four future null vectors $n_{il}=\bar z_{il}z_{il}$ with $\abs{k\!\cdot\!n_{il}}\ge c\abs k$ on the cap, and smooth functions $m_{il}(k)$, homogeneous of degree one, with
\begin{equation}\label{e:geometry}
 \ang{k_{\cdot z}}{A_\cdot(z)}=\sum_{i,l}m_{il}(k)\big[A(\bar z_{il},z_{il})-(k\!\cdot\!n_{il})\,\mathsf Y_i(z_{il})\big]
\end{equation}
for every $A(u,z)=u^\alpha A_\alpha(z)$ quadratic in $z$ and all linear forms $\mathsf Y_i$.
\end{lemma}
\begin{proof}
It is enough that the left side vanishes when all brackets do, and that the kernel of the brackets has constant dimension on the cap. Then a right inverse of the bracket map on its range is smooth in $k$, and the left side factors through it. Finitely many caps cover the sphere.

Suppose that all brackets vanish. Let $kz$ be the undotted spinor $k_{\alpha\dot\alpha}z^{\dot\alpha}$, so that $k\!\cdot\!n=u^\alpha(kz)_\alpha$. On the circle of $w$ one has $u^\alpha(wz)_\alpha=0$, so $u^\alpha$ is proportional to $e^{\alpha\beta}(wz)_\beta$. So $A-k\mathsf Y_i$ restricts to the cubic $\ang{w_iz}{A(z)-kz\,\mathsf Y_i(z)}$, which vanishes if it does at four points. Then $A(z)=kz\,\mathsf Y_i(z)+w_iz\,\mathsf Y_i'(z)$ with $\mathsf Y_i'$ linear, since $w_i$ is invertible. Hence $\ang{kz}{w_iz}$ divides the cubic $\ang{kz}{A(z)}$ for each $i$.

The map $w\mapsto\ang{kz}{wz}$ has rank at least two on complex spatial $w$. If $k$ is invertible its kernel is the line of $k$. If $k=\mathsf a\otimes\mathsf b$ its kernel is $\{\mathsf a\otimes\mathsf c\}$, which meets the spatial hyperplane in one dimension. So four spatial $w_i$ give four nonzero quadratics, no two proportional. A nonzero cubic has at most three quadratic divisors up to scale. So $\ang{kz}{A(z)}=0$. The restriction of $k(u,z)$ to the circle of $w_i$ is the quadratic $\ang{w_iz}{kz}\ne0$. So the four points can avoid its zeros.

\emph{The kernel.} If $k$ is invertible, the two entries of $kz$ have no common factor. So $A(z)=kz\,\mathsf Y(z)$ with $\mathsf Y$ linear, and $\ang{w_iz}{kz}(\mathsf Y-\mathsf Y_i)=0$ gives $\mathsf Y_i=\mathsf Y$. If $k=\mathsf a\otimes\mathsf b$, then $A(z)=\mathsf a\,\mathsf g(z)$ with $\mathsf g$ quadratic, and $\ang{w_iz}{\mathsf a}(\mathsf g-\mathsf b\,\mathsf Y_i)=0$. As $\ang{w_iz}{\mathsf a}\ne0$, all $\mathsf Y_i$ are equal. In both cases the kernel is the space of linear forms $\mathsf Y$, of dimension two.
\end{proof}

\subsection{The bound on shells}

\begin{proposition}[Xu, (6.5), (7.4) and (D.3)]\label{P:shell}
There is $E_0>0$ such that for $\tau\le E\le E_0$
\begin{equation}\label{e:Dshell}
 \norm{D_\tau}_E\le CE^5s^{3/2},\qquad\norm{D_{\le\tau}}_E\le CE^{7/2}\tau^{3/2},\qquad B(E):=\max_I\norm{D_I}_E\le CE^5 .
\end{equation}
\end{proposition}
\begin{proof}
Use \eqref{e:main} with $R=1/E$. At transfer $k$ it reads
\[
 \Lambda_w(k)\,a_n=(k\!\cdot\!n)(\text{linear in }z)+q\hat Z+\partial_nY_>-W_R,\qquad\hat Z=Z_{w,n}+\int_1^{1/E}M_r\frac{dr}r .
\]
$\Lambda_w$ is smooth, does not depend on the point of the circle, and $\abs{\Lambda_w}\ge\tfrac12\hv\abs v^{\hv-1}$ for $\abs k\le CE_0$. Here $v\ne0$ enters. On the caps of Lemma~\ref{L:geometry}, by Lemma~\ref{L:sizes}:
\begin{center}
\begin{tabular}{ll}
\toprule
Term & Bound on the shell\\
\midrule
$q\hat Z$ & $CE^{1/2}\cdot E^3s^{1/2}\big(1+\int_1^{1/E}r^{-2}dr\big)\le CE^{7/2}s^{1/2}$\\
$\partial_nY_>$ & $C\,sE\cdot E^{5/2}s^{3/2}=CE^{7/2}s^{5/2}$\\
$W_R$ & $CE^{9/2}s^{3/2}$\\
\bottomrule
\end{tabular}
\end{center}
So $a_n$ is a gradient linear in $z$ plus $O(E^{7/2}s^{1/2})$ at the sixteen points. By \eqref{e:geometry} $C(z)$ on the shell is $O(sE\cdot E^{7/2}s^{1/2})$. One more charge costs $E^{1/2}$. By Lemma~\ref{L:D} this bounds $D(z)$, and by adjunction the other half. Sum over dyadic shells. $D$ is a derivative, so nothing sits at zero transfer.
\end{proof}

\subsection{The vacuum column is smaller}

Let $1_>$ be the spectral projection on $p^2>0$ and $1_0$ that on $p^2=0$, $p\ne0$.

\begin{lemma}[Xu, Appendix C.2]\label{L:offcone}
Let $X$ be a fixed form as in Lemma~\ref{L:shell}. For fixed $s>0$, and for even $X$ on caps with $\abs{k\!\cdot\!n}\ge c\abs k$,
\begin{equation}\label{e:offcone}
 \norm{1_>P_EX_{sE}\Omega}=o(E^{j+1}),\qquad E\to0 .
\end{equation}
\end{lemma}
\begin{proof}
Boost with $\kappa=E$. The vectors live in
\[
 \mathcal K_E=\{p^2>0,\ p_0\le2,\ \abs{p_\perp}\le2E,\ 0<p_0-\abs{\mathbf p}\le p_+\le2E^2\}.
\]
It is enough that $\norm{1_{\mathcal K_E}Y\Omega}=o(E)$ for a fixed odd local element $Y$. For odd $X$ take $Y=X(h)$. For even $X$, $2p_-X(h)\Omega$ is a sum of $Q_1^\#Y\Omega$ with $Y=[Q_1^\#,X(h)]$, the charges preserve the range of $1_{\mathcal K_E}$ and cost $2$, and $p_-\ge cs$.

\emph{Density.} Let $\mu_Y$ be the spectral measure of $Y\Omega$. Its projection to $\mathbf p$, added to the reflected one of $Y^\dagger\Omega$, is the Fourier transform of $x\mapsto\omega(\{Y^\dagger,Y_x\})$, which has compact support. So the density is at most $C_\rho(\norm{Y\Omega}^2+\norm{Y^\dagger\Omega}^2)$.

\emph{Averages.} Let $f_\delta$ be a smooth approximate identity on $\Spin(3)$ and $Y_\delta=\int f_\delta(g)U(g)YU(g)^{-1}dg$. By Cauchy and Schwarz
\[
 \norm{1_{\mathcal K_E}Y_\delta\Omega}^2\le\norm{f_\delta}_2^2\int\mathrm{Haar}\{g:gp\in\mathcal K_E\}\,d\mu_Y(p)\le C_\delta E^2\int_{0<p_0-\abs{\mathbf p}\le2E^2,\ p_0\le2}\frac{d\mu_Y(p)}{\abs{\mathbf p}^2},
\]
since the share of directions within $2E$ of the axis is at most $CE^2/\abs{\mathbf p}^2$. $\abs{\mathbf p}^{-2}$ is locally integrable in three dimensions and the density is bounded. The sets decrease to the empty set. So this is $o(E^2)$ for fixed $\delta$. For the rest use the density bound for $Y-Y_\delta$ and the volume $CE^2$ of the projected $\mathcal K_E$: $\norm{1_{\mathcal K_E}(Y-Y_\delta)\Omega}^2\le CE^2(\norm{(Y-Y_\delta)\Omega}^2+\norm{(Y-Y_\delta)^\dagger\Omega}^2)$. The bracket tends to zero with $\delta$. Let $E\to0$, then $\delta\to0$.
\end{proof}

\begin{lemma}[Xu, Appendix D.1]\label{L:cone}
$1_0D_I\Omega=0$.
\end{lemma}
\begin{proof}
On the punctured cone the positive matrix of spectral measures of the field $j_\mu$ is $\mathsf m(p)$ times the invariant measure, with $\mathsf m$ covariant. The stabilizer of $p$ acts on the range of $\mathsf m(p)$ and keeps the positive form that $\mathsf m(p)$ induces there. So it acts unitarily on a space of finite dimension. Null rotations are unipotent, and a unipotent unitary matrix is one. So the range consists of vectors that null rotations fix. These are the multiples of $p_\mu$. So $1_0j_\mu\Omega$ is $p_\mu$ times one vector-valued function, and $1_0\ang{\partial_{\cdot z}}{j_{\cdot z}}\Omega=0$, because $\ang{p_{\cdot z}}{p_{\cdot z}}=0$. Next
\[
 k_0u\aconst\,D(z)_b=u\aconst\,Y_bC(z)=Y_b\ang{\partial_{\cdot z}}{\Ybar_zj_{\cdot z}}=Y_b\Ybar_z\ang{\partial_{\cdot z}}{j_{\cdot z}} .
\]
The charges kill $\Omega$ and commute with $1_0$. So $1_0D(z)_b\Omega=0$. The adjoint half is the same with the charges exchanged.
\end{proof}
The argument with unipotent matrices is Xu's. Xu applies it to $j$ and to $T$. With Lemma~\ref{L:D} the part for $j$ is enough.

\begin{proposition}[Xu, (D.3)]\label{P:vacuum}
$\norm{P_ED_I\Omega}=o(E^5)$.
\end{proposition}
\begin{proof}
Nothing sits at $p=0$, as $D$ is a derivative, or on the cone, by Lemma~\ref{L:cone}. On $p^2>0$ apply \eqref{e:main} to $\Omega$ and Lemma~\ref{L:offcone} at fixed $s$. $1_>$ commutes with multipliers and charges. $Z_{w,n}$ and each $M_r$, $r$ fixed, give $o(E^3)$, and $CE^3/r$ dominates in the integral against $dr/r$. $\partial_nY_>$ gives $o(E^{7/2})$ and $W_R$ is $O(E^{9/2})$. With \eqref{e:geometry} and one charge, $1_>P_ED_{sE}\Omega=o(E^5)$ at fixed $s$. By \eqref{e:Dshell} $CE^5s^{3/2}$ is a majorant that is summable over dyadic $s$. For the other half of $D$ use the adjoint of \eqref{e:main}.
\end{proof}

\section{From the vacuum to the gap}\label{S:gap}

So far $\norm D_E\le CE^5$ on all states and $\norm{P_ED\Omega}=o(E^5)$ on the vacuum. The next step makes the first bound strict too. Xu does this on $D$, with a net of local von Neumann algebras \cite[Appendices D.2, D.3]{Xu}. Li Botao and coworkers do it on the primitives $M_r$, $Z_{w,n}$, $Y_>$ of \eqref{e:main}, without local algebras in the theory, and with a limit space made by an ultrafilter \cite{Li}. The notes of Gounder and Schmidt propose a compactness argument for the stress of the pure theory and do not assume that the limiting vacuum is cyclic~\cite[notes 281 to 289, especially 284]{Kohze}. We work on the primitives too. They sit exactly at the power $E^{j+1}$ of Lemma~\ref{L:shell}, where every gain in $\gamma$ is enough. Lemma~\ref{L:silent} takes the place of the limit space.

\subsection{If the curl of the stress is silent, every field is}

\begin{lemma}\label{L:silent}
Let $X$ be a field or a form with sites on a segment as in Lemma~\ref{L:separated}, and $d>0$. Suppose that for $E\le1$, for $X$ and for $X^\dagger$,
\begin{equation}\label{e:hyp}
 \norm X_E\le CE^d\log\tfrac2E,\qquad\norm{\partial_0X}_E\le CE^{d+1},\qquad\norm{P_EX\Omega}\le CE^d ,
\end{equation}
with polynomial bounds for $E\ge1$. For $\epsilon\to0$ put $X_\epsilon(x)=\epsilon^{-d}X(x/\epsilon)$, $H_\epsilon=H/\epsilon$ and $A_\epsilon=X_\epsilon(h)$ with $h$ as in Lemma~\ref{L:shell}. Then $A_\epsilon\Omega\to0$ and $A_\epsilon^\dagger\Omega\to0$ in every graph norm of $H_\epsilon$.
\end{lemma}
The test that it uses is Xu's, Lemma~\ref{L:test}. That locality and analyticity determine a field by its action on the vacuum is the idea of Reeh and Schlieder \cite{RS}.
\begin{proof}
Put $D_\epsilon(x)=\epsilon^{-5}D(x/\epsilon)$. In the new unit \eqref{e:test} reads
\begin{equation}\label{e:testeps}
 L_\epsilon=\int f^I(x/R)\,D_{\epsilon,I}(x)\,d^4x,\qquad[L_\epsilon,A]=\pm i\,\partial_0A,\qquad R\text{ fixed},
\end{equation}
on local elements of a fixed radius. The coefficient is exactly one, because $D$ has dimension five and is a derivative of the stress. \eqref{e:test} passes from products of smears to limits in graph norms. By \eqref{e:Dshell} the smears of $D_\epsilon$ are uniform. By \eqref{e:hyp} those of $\partial_0X_\epsilon$ are uniform, and those of $X_\epsilon$ up to a factor $C\log(2/\epsilon)$. By Proposition~\ref{P:vacuum}, and the tails in energy of a smear, $D_\epsilon(f)\Omega\to0$ in every graph norm.

\emph{Step 1: $L_\epsilon\partial_0A_\epsilon\Omega\to0$.} Let $\psi_\epsilon$ be this vector. It is bounded. Consider
\[
 \mathsf s_\epsilon(x,y)=\ang{\psi_\epsilon}{D_\epsilon(x)\,\partial_0X_\epsilon(y)\Omega}=\ang{\psi_\epsilon}{e^{iP\cdot x}D_\epsilon(0)e^{iP\cdot(y-x)}\partial_0X_\epsilon(0)\Omega}.
\]
These distributions are bounded by one fixed Schwartz seminorm. So every sequence $\epsilon\to0$ has a subsequence along which they converge weakly to some $\mathsf s$. The spectrum in $x$ and in $y-x$ lies in the closed forward cone, also for $\mathsf s$. So $\mathsf s$ is the boundary value of a function that is holomorphic in a tube. For $y-x$ spacelike and small $\epsilon$ the sites have shrunk, and after smearing
\[
 D_\epsilon(f)\,\partial_0X_\epsilon(g)\Omega=\partial_0X_\epsilon(g)\,D_\epsilon(f)\Omega\to0 .
\]
So $\mathsf s$ vanishes on an open set of real points, hence everywhere. In particular $\norm{\psi_\epsilon}^2=\mathsf s_\epsilon(f(\cdot/R)\otimes h)\to0$.

\emph{Step 2.} $\partial_0A_\epsilon L_\epsilon\Omega\to0$ by the uniform bounds and $L_\epsilon\Omega\to0$. So \eqref{e:testeps} for $A=\partial_0A_\epsilon$ gives $\norm{H_\epsilon^2A_\epsilon\Omega}\to0$.

\emph{Step 3: nothing is left at low energy.} By \eqref{e:hyp} $\norm{1_{H_\epsilon\le\delta}A_\epsilon\Omega}\le C\delta^d$ for $\delta\le1$, with no logarithm. So
\[
 \norm{A_\epsilon\Omega}\le C\delta^d+\delta^{-2}\norm{H_\epsilon^2A_\epsilon\Omega}.
\]
Let $\epsilon\to0$, then $\delta\to0$. All graph norms of $A_\epsilon\Omega$ are bounded, by \eqref{e:hyp} in low bands and by the tails of the smear above. Interpolate. The same holds for $X^\dagger$.
\end{proof}

For $Y=X_\epsilon(h)$ and for $Y=[Q_1^\#,X_\epsilon(h)]$ it follows that $Y\Omega,Y^\dagger\Omega\to0$, since $Q^\#\Omega=0$ and $\norm{Q^\#\psi}\le2\norm{H^{1/2}\psi}$. In words: a scaled limit in which the curl of the stress does nothing to the vacuum has no time evolution on the vacuum columns, and by (\ref{A1}) nothing else is at rest.

\begin{remark}
A scaled limit in which all vacuum columns vanish need not be zero, since its vacuum need not be cyclic. The lemma speaks of vacuum columns only. The step to other states is Lemma~\ref{L:narrow}.
\end{remark}

\subsection{The strict bound on all states}

\begin{proposition}\label{P:strict}
There is $\varepsilon(E)\to0$ with
\begin{equation}\label{e:strict}
 \norm{D_\tau}_E\le\varepsilon(E)\,E^5s^{3/2},\qquad B(E)=o(E^5).
\end{equation}
\end{proposition}
The conclusion $B(E)=o(E^5)$ is~\cite[(7.3)]{Xu}. The proof below also gives a factor $\varepsilon(E)$ tending to zero in the shell estimate. That the step is made on the primitives of the supercurrent, at fixed $r$ and with dominated convergence in $r$, and without local algebras, is also in \cite{Li}.
\begin{proof}
\emph{One primitive.} Let $X$ be $M_r$ at fixed $r$ or $Z_{w,n}$, with $j=2$, $d=3$, or $Y_>$ with $j\ge\frac32$, $d=j+1$. \eqref{e:hyp} holds by Lemma~\ref{L:sizes}(iii), and for $Y_>$ by \eqref{e:shells} in all caps, with no logarithm. Let $E\le1$, $\kappa=E^{1/2}$ and $\epsilon=E/\kappa=E^{1/2}$. In the unit of $X_\epsilon$ the energy $E$ is $\kappa$. Apply Lemma~\ref{L:shell} and multiply by $\epsilon^d$. As $d=j+1$, $\epsilon^d\kappa^{j+1}=E^d$. The bounds of the family $X_\epsilon(h)$ are at most $C\log(2/\epsilon)$ and enter \eqref{e:narrow} for $\{Y^\dagger,Y_z\}$ squared. So
\begin{equation}\label{e:oneprim}
 \norm{X_{sE}}_E\le CE^d\,s^{1/2}\,\big(\mathsf v(\epsilon)+C\kappa^{1/2}\log^2\tfrac2\epsilon\big)^{1/2},
\end{equation}
with $s^{3/2}$ in place of $s^{1/2}$ for $Y_>$, and on caps with $\abs{k\!\cdot\!n}\ge c\abs k$ for even $X$. Here $\mathsf v(\epsilon)$ is the sum of the $\norm{Y\Omega}^2+\norm{Y^\dagger\Omega}^2$, and it tends to zero by Lemma~\ref{L:silent}. So the bracket tends to zero, and it does not depend on $s$.

\emph{The integral.} $\norm{(M_r)_{sE}}_E\le CE^3s^{1/2}/r$ by Lemma~\ref{L:sizes}(ii), and it is $o(E^3)s^{1/2}$ at each fixed $r$ by \eqref{e:oneprim}. By dominated convergence against $dr/r$ on $[1,\infty)$
\[
 \Big\lVert\Big(Z_{w,n}+\int_1^{1/E}M_r\frac{dr}r\Big)_{sE}\Big\rVert_E=o(E^3)\,s^{1/2}
\]
uniformly in $s$. So \eqref{e:oneprim} is used at fixed $r$ only, and its constants may depend on $r$.

\emph{The end.} Repeat the table in Proposition~\ref{P:shell}. $q\hat Z$ is $o(E^{7/2})s^{1/2}$, $\partial_nY_>$ is $o(E^{7/2})s^{5/2}$, $W_R$ is $O(E^{9/2})s^{3/2}$. By \eqref{e:geometry} the curl costs $sE$, and one charge costs $E^{1/2}$. The adjoint gives the other half of $D$. Sum over dyadic $s\le1$.
\end{proof}

\subsection{The iteration}

This subsection is Xu's argument. Put $G(E)=\max_{\mu,I}\norm{\partial_\mu D_I}_E$, $\mathsf b(E)=B(E)/E^5$ and $\mathsf g(E)=G(E)/E^6$.

\begin{lemma}[Xu, (7.5)]\label{L:interp}
For $E\le E_0$, $\mathsf b(E)\le C\,\mathsf g(E)^{3/5}$.
\end{lemma}
\begin{proof}
Below the transfer $sE$ use \eqref{e:Dshell}. Above it divide by a component of $k$ on each cap and sum over shells. So $\mathsf b\le C(s^{3/2}+\mathsf g/s)$ for $0<s\le1$. If $\mathsf g=0$ let $s\downarrow0$. Take $s=\mathsf g^{2/5}$ if $0<\mathsf g\le1$. If $\mathsf g>1$ use $\mathsf b\le C$.
\end{proof}

\begin{proposition}[Xu, (7.6) and Appendix E.2]\label{P:iteration}
There is $e>0$ with $P_{e/2}D_I(x)P_{e/2}=0$ for all $I$ and $x$.
\end{proposition}
\begin{proof}
Use $E_n,b_n$ of Section~\ref{S:gapidea}. For $e\le E_0$, $L\ge4$ and $n\ge0$ put
\[
 h_n=E_n-E_{n+1}=e2^{-n-2},\qquad R_n=L2^{2n}/e .
\] Apply \eqref{e:test} with $R=R_n$ to $A=D_I$ smeared by an approximate identity of small support, between vectors of $P_{E_{n+1}}\Hil$, and let the smear shrink. Insert $1=P_{E_n}+(1-P_{E_n})$ between $L_{R_n}$ and $A$.

\emph{Low part.} $\norm{f(\cdot/R)}_1=CR^4$. So it is at most $CR_n^4B(E_n)^2$.

\emph{High part.} $L_{R_n}$ must transfer an energy of at least $h_n$. The test $f(x/R)$ with its transfers below $h$ removed has $L^1$ norm at most $C_{N'}R^4(Rh)^{-N'}$ for each $N'$. Use $B(2e)^2$ for intermediate energies up to $2e$. On $(2^\ell e,2^{\ell+1}e]$, $\ell\ge1$, the transfer is at least $2^{\ell-1}e\ge h_n$, and $B(2^{\ell+1}e)\le Ce^52^{m(\ell+1)}$ with one $m\ge5$, by \eqref{e:Dshell} and (\ref{A9})(i). The sum over $\ell$ converges for $N'>2m$ and is at most $C_{N'}R_n^4e^{10}(R_nh_n)^{-N'}$. As $R_nh_n=L2^n/4$, in all
\begin{equation}\label{e:G}
 G(E_{n+1})/e^6\le CL^42^{8n}b_n^2+C_{N'}L^{4-N'}2^{(8-N')n}.
\end{equation}
Lemma~\ref{L:interp} now gives \eqref{e:iter} with $N=N'$.
Indeed $1/2<E_{n+1}/e\le1$, and the power $3/5$ applies to each term of \eqref{e:G}. Take $N'\ge50$ with $N'>2m$.
The constants are independent of $e,L,n$. By \eqref{e:strict} and Lemma~\ref{L:iteration}, $B(e/2)=0$ for small $e$.
\end{proof}

\begin{remark}
If \eqref{e:Dshell} had the power $s^p$, the exponent would be $2p/(p+1)$. So any $p>1$ would do.
\end{remark}

\subsection{The gap}

\begin{proof}[Proof of Theorem~\ref{T:gap}]
This is the last step of \cite[Section 7]{Xu}. By Proposition~\ref{P:interface} almost every component has the properties (\ref{A1}) to (\ref{A9}). Take one of them. Let $e$ be as in Proposition~\ref{P:iteration} and $0<d<e/2$. Smears of $D$ also vanish between vectors of $P_{e/2}\Hil$. So $L_RP_d$ has its output above $e/2$, and the transfer is at least $e/2-d$. As before, $\norm{(1+H)^lL_RP_d}\le C_{N',l}R^{4-N'}\to0$ for each $l$, and $L_R$ is symmetric. Let $A$ be a product of compact smears of fields. Take $\mu=0$ in \eqref{e:test}. As $H\Omega=0$,
\[
 \pm HP_dA\Omega=P_d[L_R,A]\Omega=(L_RP_d)^\dagger A\Omega-P_dA\,L_R\Omega\to0 .
\]
In the second term $P_dA$ is bounded in a graph norm and $L_R\Omega\to0$ in all of them. The left side does not depend on $R$, so it is zero. The vectors $A\Omega$ are dense and $HP_d$ is bounded. So $HP_d=0$, and $P_d$ projects on $\ker H$. There $\mathbf P=0$ too, by $H\ge\abs{\mathbf P}$, and one vacuum gives $P_d\Hil=\C\Omega$.

The spectrum is closed and Lorentz invariant. A point $p\ne0$ with $0\le p^2<d^2$ would have a boost with $0<p_0<d$: to rest if $p^2>0$, and to small energy if $p^2=0$. So $m=d$ will do.
\end{proof}

States made by odd fields are covered, and so are states that the stress does not create, since \eqref{e:test} holds on every product of smears. The number $m$ comes from the rate in \eqref{e:strict}, which a limit provides and which is not explicit.

\paragraph{The powers of the energy.}
\begin{center}
\small
\begin{tabular}{lll}
\toprule
Object & Power & Comes from\\
\midrule
charge $Q$ & $E^{1/2}$ & \eqref{e:algebra}\\
odd field of weight $j$ on a shell & $E^{j+1}s^{3/2}$ & volume $s^3\kappa^2$, square root\\
even field & $E^{j+1}s^{1/2}$ & two charges, one division\\
$M_r$ & $r^{-4}(rE)^3=E^3/r$ & dimensions $\frac52+\frac52-1$ or $3+2-1$, weight $2$\\
$q\hat Z$ & $E^{7/2}s^{1/2}$ & one charge\\
$C(z)$ & $E^{9/2}s^{3/2}$ & the curl, $sE$\\
$D$ & $E^5s^{3/2}$ & one charge\\
$[L_R,D]$ at $R\sim1/E$ & $E^{-4}E^{10}=E^6$ & the size of $\partial D$: nothing is lost\\
\bottomrule
\end{tabular}
\end{center}

\section{Vacua}\label{S:vacua}

\begin{proof}[Proof of Theorem~\ref{T:vacua}]
Let $\omega=\int\omega_\chi\,d\nu(\chi)$ be the decomposition of a limit theory into components, and $v(\chi)=\omega_\chi(S)$. By Lemma~\ref{L:mean} $v(\chi)^{\hv}=\xi\ne0$ in almost every component. So the law of $v$ under $\nu$ lives on the $\hv$ roots.

Let $1\le m<\hv$. Put $m$ fields $S$ at Euclidean times with distances at least $t\ge1$. In a component the word is at most $\norm{e^{-tH/2}Se^{-tH/2}}^m$, which by Proposition~\ref{P:between}(a) has a bound that does not depend on the component. As $t\to\infty$ it tends to $v(\chi)^m$, since the component clusters. By dominated convergence the word of the limit theory tends to $\int v^m\,d\nu$. By (\ref{A10}) this word is multiplied by $e^{2\pi im/\hv}$ under the chiral rotation and does not change. So it is zero, and
\[
 \int v^m\,d\nu=0,\qquad1\le m<\hv .
\]
A law on the $\hv$ roots of $v^{\hv}=\xi$ with these moments is uniform, because the powers $v^0,\dots,v^{\hv-1}$ are a basis of the functions on the roots. So each root has the mass $1/\hv$, and there are at least $\hv$ components. The rotation moves $v$, so no component is invariant.
\end{proof}

The scheme is well known in physics: the rotation of order $2\hv$ breaks to $\Z_2$ \cite{Witten82,NSVZ,VY,WittenIndex,DHK}.

\part*{Part III. Symmetry, scale and infinite volume}
\addcontentsline{toc}{part}{Part III. Symmetry, scale and infinite volume}
\section{The rotation at every angle}\label{S:proof-mix}

On a quiet history the index is fixed by the last field. This gives the charge of the averaged bilinear at every angle. Proposition~\ref{MX:input} bounds the contribution of the other histories.

We write $\Gamma=\gamma_5$, $a=a_j$, and $\mathcal L_j=\mathsf N_5-\frac{a_j}2\mathsf K_5$, so $\mathcal R_j^\alpha=e^{i\alpha\mathcal L_j}$ by \eqref{CH:conj}. All Grassmann functions are even. Take $v_0$ below the thresholds of Section~\ref{S:proof-index}, using the comparison of chord and distance in \eqref{IX:size}. So a quiet field has the index $\nu(Y)=\ind D(Y)$, and $\nu(Y)\in2\hv\Z$ by Theorem~\ref{IX:T}.

\subsection{Local sums}

A \emph{local sum} is $F=\sum_SF_S$ over finite nonempty sets $S$ of places, where $F_S(Y,\lambda)$ is gauge invariant and reads $Y$ and $\lambda$ in $S$ only. For a Grassmann function $f$ let $\abs f$ be the sum of the absolute values of its coefficients, and let $F_{S,n}$ be the part of $F_S$ with $n$ legs. Put
\begin{equation}\label{MX:norm}
 h_n(F)=\sup_x\sum_{S\ni x}e^{\mu\operatorname{diam}S}\abs{F_{S,n}(Y,\cdot)},\qquad \norm F_\kappa=\inf\sup_{Y\text{ quiet}}\sum_n\kappa^n\,h_n(F).
\end{equation}
The infimum is over the ways to write $F$. We take $\mu>0$ small and write $\norm F$ if $\kappa$ is the fixed large number below. For a kernel $K$ on the spinor fields let $\norm K$ be the norm of $\lambda^{\mathsf T}CK\lambda$ with $\kappa=1$. In this section we may use fixed shortest coordinate paths for $[D_j^0]_Y$. On fields of chord at most $v$ this changes the kernel by $O(v)$ in the local sum norm. Indeed two shortest paths with the same lifted endpoints at distance $l$ differ by at most $Cl^2$ interchanges of adjacent steps. Each costs $Cv$ by \eqref{IX:size}, with the same seam sign. The entire comparison reads a box of diameter $O(l)$. Its polynomial cost, including the possible roots of a box meeting a given site, is summable by the exponential rows of Lemma~\ref{fw:free}.

\subsection{The input on one packet}\label{S:mx-input}

\emph{Quiet histories.} For each averaging step let $0\le\chi\le1$ be the mask of Lemma~\ref{lo:collar}, the same at every step. It reads the links before and after the step and the draws of this step, is one near the trivial history, and vanishes unless both link fields satisfy $K\le v_*=8C_1v_0<\min(\delta_{\rm f},\delta_{\rm t})$ and the hypothesis of Corollary~\ref{IX:step}. Marks are evaluated at $K(Y)\le v_0$ only. Put $P_0^\circ=P_0$ at the fields with $K\le v_*$, and let $P_{j+1}^\circ$ come from $P_j^\circ$ by the step \eqref{e:step} with the factor $\chi$. So $P_j^\circ$ is the part of $P_j$ from quiet histories.

\emph{Marks.} A mark $F$ at a place, which we call $0$, is a gauge invariant function of $Y$ and $\lambda$ at quiet $Y$. Let $F_I(Y)$ be its coefficients in the frames given by the coordinate paths from $0$, with $I$ the set of legs, $\abs I$ their number and $D(I)$ the greatest distance of a leg from $0$. Put $\abs F=\sup_Y\sum_I\kappa^{\abs I}\abs{F_I(Y)}$ and
\begin{equation}\label{MX:core}
 [\![ F]\!]=\sum_I\kappa^{\abs I}e^{\mathsf aD(I)}\sup\big\{\abs{F_I(Y)},\ \abs{\partial_hF_I(Y)},\ \abs{\partial_h\partial_{h'}F_I(Y)},\ e^{\mathsf al}\abs{F_I(Y)-F_I(Y')}\big\} .
\end{equation}
The supremum is over quiet $Y$, over directions with $\abs{h_b}\le\rho e^{\gamma d(b,0)}$ in these frames, over $l\ge1$ and over quiet $Y'$ that agree with $Y$ up to the distance $l$ from $0$.

Let $L_j=C_L\log b_j$. We split a mark into a number, a \emph{core} that reads up to the distance $200L_j$ from $0$, and \emph{long} terms $F_S$ with sets $S\ni0$ that reach further. On a smaller torus the core is the whole mark. The \emph{sizes} of $F$ are
\begin{itemize}[nosep]
\item $H=[\![\cdot]\!]$ of the part of the core with four and more legs,
\item $T$, the coefficient tensor of the two-leg part of the core at $Y=1$ on functions $\lambda$ that are constant near $0$,
\item $J=\sum_Ie^{4\mathsf aD(I)}\abs{\cdot}$ of the two-leg part of the core at $Y=1$, less $T$ placed at $0$,
\item $K_2=[\![\cdot]\!]$ of the two-leg part of the core, less its value at $Y=1$ in the same frames,
\item $K_0=[\![\cdot]\!]$ of the scalar part of the core, less its value at $Y=1$,
\item $W=\sum_Se^{\mathsf uL_jt(S)}[\![ F_S]\!]$ of the long terms, $t(S)$ the length of a tree through $S\cup\{0\}$ in units of $L_j$.
\end{itemize}
Put $N(F)=H+\abs T+J+K_2+K_0+W$. It does not see the number. If the scalar part of $F$ vanishes at $Y=1$, then $\abs F\le CN(F)$.

For $i<j$ let
\[
 \mathcal A_{ij}F=(P_j^\circ)^{-1}\big(\text{the steps from $i$ to $j$ with the factors $\chi$ on }P_i^\circ F\big).
\]
So $\mathcal A_{ij}1=1$ and $\mathcal A_{ij}=\mathcal A_{kj}\mathcal A_{ik}$. At quiet fields put $m_j=P_j[O]/P_j$ and $M_j=P_j^\circ[O]/P_j^\circ$ for the operator \eqref{e:O} at the place $0$, which is the centre of its cells at all levels. So $M_0=m_0$ and $M_j=\mathcal A_{ij}M_i$. Let $n_j$ be the shortest side of the torus at the level $j$, and $\theta_j=b_j^{-1/8}+e^{-cn_j}$.

\begin{proposition}[One packet with the bilinear]\label{MX:input}
For large $\kappa$ and suitable $\mathsf a,\mathsf u,\gamma,\rho,\mu,C_L>0$, $v_0>0$ there are $s_0$, $\sigma,\tau>0$, $B_*$ and $n_*$ with the following properties, on the tori of Proposition~\ref{P:flow}, for all signs, at all levels with $b_j\ge B_*$ and $n_j\ge n_*$, and at all quiet $Y$. None of the numbers depends on the level or the torus.
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{(Quiet histories.)} $P_j^\circ=q_j\exp(-\frac12\lambda^{\mathsf T}CD_j^\circ\lambda-v_j^\circ)$ with $q_j(Y)>0$, $v_j^\circ$ with four and more legs, $\norm{v_j^\circ}\le C/b_j$ and $\abs{a_j-1}\le C/b_j$. Further
\begin{equation}\label{MX:D}
 \norm{D_j^\circ-[D_j^0]_Y}\le C\big(b_j^{-1}+e^{-cn_j}+v^{99/100}\big)
\end{equation}
if the faces of $Y$ are at most $v$. Here $D_j^0$ is the kernel of $j$ free steps, $D^0_j(p)^{-1}=\frac12-i\gamma\!\cdot\!v_j(p)$ for $p\ne0$, with
\begin{equation}\label{MX:free}
 v_j(p)=3^{-j}\sum_{3^jk=p}\alpha_k\,v(k),\qquad \alpha_k=\prod_\mu\frac{\sin^2(p_\mu/2)}{9^j\sin^2(k_\mu/2)},
\end{equation}
$v(k)$ as in \eqref{IX:inv}. $\norm{D_j^0}$ is bounded uniformly in $j$ and free of $\kappa$.
\item \emph{(All histories.)} $P_j=P_j^\circ e^{c_j+U_j}$ with a number $c_j$ and a local sum $U_j$, $\norm{U_j}\le Ce^{-\sigma b_j}$.
\item \emph{(The mark on all histories.)} There are $\mathsf r_j\ge0$, $\mathsf r_0\le C$, such that for $j=i+s'$ with $s_0\le s'<2s_0$ and $i=0$ or $i\ge s_0$,
\[
 N(m_j-\mathcal A_{ij}m_i)\le Ce^{-\tau b_j}\big(N(m_i)+\mathsf r_i\big),\qquad \mathsf r_j\le\eta\,\big(N(m_i)+\mathsf r_i\big),
\]
where $\eta\to0$ as $B_*\to\infty$. For $i=0$ and $j<s_0$ the first bound holds with $F=m_0$. On an axis whose period is shorter than a block whole periods are used. On tori of bounded aspect ratio with $n_j\le C_1L_j$ one has also
\[
 \abs{m_j-\mathcal A_{ij}m_i}\le e^{(\log b_j)^6-\tau b_j}\big(\abs{m_i}+\mathsf r_i\big),\quad \mathsf r_j\le e^{(\log b_j)^6}\big(\abs{m_i}+\mathsf r_i\big),\quad\abs{\mathcal A_{ij}F}\le e^{(\log b_j)^6}\abs F .
\]
\item \emph{(Strings of quiet steps.)} Let $s\ge s_0$, $R=3^s$, $j=i+s$, $F'=\mathcal A_{ij}F$, and let $H',T',\dots$ be the sizes of $F'$. There are $C$, $\mathsf D_s=C(1+s)^C$ and $C_s$ such that with $e=C_s\theta_jN(F)+\omega_sW$, where $\omega_s\to0$ as $B_*,n_*\to\infty$,
\begin{equation}\label{MX:matrix}
\begin{aligned}
 H'&\le\mathsf D_sR^{-5.4}H+e,\qquad\abs{T'-R^{-3}T}\le C_sH+e,\qquad W'\le e,\\
 J'&\le C_s(H+\abs T)+CR^{-7/2}J+e,\\
 K_2'&\le C_s(H+\abs T+J)+\mathsf D_sR^{-4.4}K_2+e,\\
 K_0'&\le C_s(H+\abs T+J+K_2)+\mathsf D_sR^{-3.8}K_0+e .
\end{aligned}
\end{equation}
For $l<2s$ one has $H+W\le C_s\theta_l$, $J+K_2+K_0\le C_s$ and $\abs{T-3^{-3l}T_0}\le C_s\theta_l$ for the sizes of $M_l$, where $T_0$ is the tensor of $\lambda_+^{\mathsf T}C\lambda_+$.
\end{enumerate}
\end{proposition}

This is proved in Sections~\ref{in:free} and~\ref{in:strengthening}. (i) and (ii) are statements on the density. (iii) says that histories with a rough place change the mark by an exponentially small amount. $\mathsf r_j$ is the size of the part of the marked density that has a rough place. (iv) is the free packet to first order: a leg gains $R^{-3/2}$, a curvature $R^{-2}$, and a flat pair without its constant part another $R^{-1/2}$.

\subsection{The exact kernel and the index}

Write $P_j^\circ=q_je^{-V}$, $V=\frac12\lambda^{\mathsf T}CD_j^\circ\lambda+v_j^\circ$. By Corollary~\ref{IX:step} every quiet history that ends in $Y$ has the index $\nu(Y)$. So Proposition~\ref{P:chiral} on these histories gives
\begin{equation}\label{MX:exact}
 \mathcal L_jP_j^\circ=-\nu(Y)\,P_j^\circ,\qquad\mathcal R_j^\alpha P_j^\circ=e^{-i\alpha\nu(Y)}P_j^\circ,\qquad\mathcal R_j^\alpha(P_j^\circ M_j)=e^{i\alpha(2-\nu(Y))}P_j^\circ M_j
\end{equation}
for all $\alpha$. The last equation is Corollary~\ref{CH:O}.

\begin{lemma}\label{MX:kernel}
For quiet $Y$ there is a kernel $R=R_j(Y)$ with $\norm{D_j^\circ-R}\le C/b_j$, $R^{\mathsf T}=CRC^{-1}$ and $\Gamma R+R\Gamma=aR\Gamma R$. For $\widehat\Gamma=\Gamma(1-aR)$ one has $\widehat\Gamma^2=1$ and $\frac12\Tr\widehat\Gamma=\nu(Y)$.
\end{lemma}
\begin{proof}
As in \eqref{CH:log}, $0=(P_j^\circ)^{-1}\mathcal L_jP^\circ_j+\nu=\nu-\mathsf N_5V+\frac a2\big(\partial^{\mathsf T}\Gamma C^{-1}\partial V-(\partial V)^{\mathsf T}\Gamma C^{-1}\partial V\big)$. The part with two legs is
\[
 \tfrac12\lambda^{\mathsf T}CE\lambda=\tfrac a2\big[\partial^{\mathsf T}\Gamma C^{-1}\partial v_j^\circ\big]_2,\qquad E=\Gamma D_j^\circ+D_j^\circ\Gamma-aD_j^\circ\Gamma D_j^\circ .
\]
So $\norm E\le C/b_j$. Put $u=\Gamma(1-aD_j^\circ)$. Then $u^2=1-a\Gamma E$, and $\widehat\Gamma=u(u^2)^{-1/2}$ is given by the binomial series. So $\widehat\Gamma-u=O(1/b_j)$ and $\widehat\Gamma^2=1$. Put $R=a^{-1}(1-\Gamma\widehat\Gamma)$. Then $\widehat\Gamma=\Gamma(1-aR)$, and $\widehat\Gamma^2=1$ is the relation for $R$. $(CD_j^\circ)^{\mathsf T}=-CD_j^\circ$ and \eqref{CH:C} give $u^{\mathsf T}=C\Gamma u\Gamma C^{-1}$. This passes to $\widehat\Gamma$, and $(\Gamma\widehat\Gamma)^{\mathsf T}=C\Gamma\widehat\Gamma C^{-1}$.

\emph{The index.} Let $\widehat\Gamma_{\rm ov}=\Gamma(1-D(Y))$ be the involution of the overlap operator of $Y$, so $\frac12\Tr\widehat\Gamma_{\rm ov}=\nu(Y)$ by \eqref{CH:ind}. We show that $\widehat\Gamma+\widehat\Gamma_{\rm ov}$ is invertible. Then the traces agree: if $\dim\{\widehat\Gamma=1\}+\dim\{\widehat\Gamma_{\rm ov}=-1\}$ or $\dim\{\widehat\Gamma=-1\}+\dim\{\widehat\Gamma_{\rm ov}=1\}$ were larger than the dimension of the space, there would be a null vector.

First take trivial links. In \eqref{MX:free}, for $0<p_\mu<\pi$ fix the other coordinates of $k$ with nonzero weight. Order the $3^j$ aliases $k_\mu=(p_\mu+2\pi l_\mu)/3^j$ by increasing absolute value. As in Lemma~\ref{IX:coarse}, their contributions alternate from positive to positive. The sizes are proportional to
$\cot(\abs{k_\mu}/2)/(\omega_k+w-1)$ in the notation of \eqref{IX:free}. They decrease strictly. Reflection gives the other half of the interval, and the sum vanishes at the endpoints $0,\pi$ whenever $p\ne0$.

Put $A_j=\Gamma(1-D_j^0)+\Gamma(1-D(1))$. By \eqref{IX:V}, if any $\sin p_\mu\ne0$, the corresponding vector coefficients of the two unitaries have the same strict sign. Their sum is invertible. At the corners the two unitaries coincide, including at zero. This gives $A_j^*A_j\ge b_*>0$ uniformly in $j$. Indeed Lemma~\ref{in:prop} gives uniform convergence of the direct symbols. At fixed $p\ne0$ the limiting alias sum is dominated by $C_p\prod_\mu(1+\abs{l_\mu})^{-2}$ and has the same strict sign. The first two terms already give a positive difference in the limit, by the strict decrease of $1/(\abs{p_\mu+2\pi l_\mu}\abs{p+2\pi l}^2)$ with the other indices fixed. Thus the limiting sum of unitaries is invertible too, and compactness gives the bound.

Replace the two kernels in $A_j$ by $[D_j^0]_Y$ and $D(Y)$. Apply Lemma~\ref{IX:box} to the product of the adjoint of this sum with the sum. The smallness threshold can be chosen uniformly in $j$. Truncate the transported rows at length $l$ by Lemma~\ref{fw:free} and the overlap series at order $l$ by \eqref{IX:series}. The error is $Ce^{-cl}$ in operator norm. At fixed $l$ the stencils have common finite range and bounded coefficient sums, so the box size in that proof is common. We obtain the bound $b_*/2$ for every sign. Finally \eqref{MX:D} and $\abs{a-1}\le C/b_j$ give a change of at most $C(v_0^{99/100}+b_j^{-1}+e^{-cn_j})$ in replacing $[D_j^0]_Y$ by $aR$. This preserves invertibility.
\end{proof}

\begin{lemma}\label{MX:rot}
Let $R$ and $\widehat\Gamma$ be as in Lemma~\ref{MX:kernel}, or any kernels with these relations, and $\mathsf G=e^{-\frac12\lambda^{\mathsf T}CR\lambda}$. Then $\mathcal R_j^\alpha\mathsf G=e^{-\frac i2\alpha\Tr\widehat\Gamma}\,\mathsf G$ and $\mathcal R_j^\alpha(\mathsf GF)=(\mathcal R_j^\alpha\mathsf G)\;\E F(e^{i\alpha\widehat\Gamma}\lambda+\xi_\alpha)$, where $\xi_\alpha$ is a Gaussian Grassmann variable with the covariance
\begin{equation}\label{MX:cov}
 \tfrac a2\,(e^{i\alpha\Gamma}-e^{-i\alpha\Gamma})\,C^{-1}\,(e^{i\alpha\widehat\Gamma})^{\mathsf T},\qquad e^{i\alpha\widehat\Gamma}=\cos\alpha+i\sin\alpha\,\widehat\Gamma .
\end{equation}
\end{lemma}
\begin{proof}
The first claim is the trace identity of Lemma~\ref{L:contact}. By Lemma~\ref{CH:L1} and $[\mathsf H,\lambda]=-2C^{-1}\partial$
\[
 \mathcal R_j^\alpha\lambda(\mathcal R_j^\alpha)^{-1}=e^{i\alpha\Gamma}\lambda+\tfrac a2(e^{i\alpha\Gamma}-e^{-i\alpha\Gamma})C^{-1}\partial .
\]
On $\mathsf G$ one has $C^{-1}\partial\mathsf G=-R\lambda\mathsf G$. So one leg becomes $\big(\cos\alpha+i\sin\alpha\,\Gamma(1-aR)\big)\lambda$. These operators anticommute, and the second of two derivatives on the first factor gives \eqref{MX:cov}. This is Wick's rule.
\end{proof}

\subsection{Every angle}

For a local sum $F$ and $z>0$ put $\abs F_z=\sum_nz^nh_n(F)$ at a fixed $Y$, and for a mark $\abs F_z=\sum_nz^n\abs{F_n(Y,\cdot)}$. Let $F\mapsto\dot F$ denote the derivative in $z$ of these polynomials.

\begin{proposition}\label{MX:defect}
There are $\gamma'>0$ and $C$ such that at every quiet $Y$ and for every real $\alpha$ with $\abs\alpha\le\pi$
\[
 \norm{P_j^{-1}\mathcal L_jP_j+\nu(Y)}_2\le C\,e^{-\gamma'b_j},\qquad
 \Big\|\log\frac{\mathcal R_j^\alpha P_j}{P_j}+i\alpha\,\nu(Y)\Big\|_2\le C\,e^{-\gamma'b_j} .
\]
The index $2$ is the value of $\kappa$ in \eqref{MX:norm}, and the logarithm is continuous in $\alpha$ and zero at $\alpha=0$.
\end{proposition}
\begin{proof}
\emph{(1) The equation.} For even $W$ one has $e^{-W}\partial_b\partial_ce^W=\partial_b\partial_cW+(\partial_bW)(\partial_cW)$ up to the order of the factors, and $\Gamma C^{-1}$ is antisymmetric. With \eqref{MX:exact}
\begin{equation}\label{MX:gen}
\begin{aligned}
 (P_j^\circ e^W)^{-1}\mathcal L_j(P_j^\circ e^W)&=-\nu+\mathcal E(W),\\
 \mathcal E(W)&=\mathsf N_5W-\tfrac a2\,\partial^{\mathsf T}\Gamma C^{-1}\partial W+a\,(\partial V)^{\mathsf T}\Gamma C^{-1}\partial W-\tfrac a2\,(\partial W)^{\mathsf T}\Gamma C^{-1}\partial W .
\end{aligned}
\end{equation}
Let $W(\alpha)$ solve $W'=i\,\mathcal E(W)$, $W(0)=U_j$. Then $e^{-i\alpha\nu}P_j^\circ e^{c_j+W(\alpha)}$ solves the linear equation for $\mathcal R_j^\alpha P_j$ with the same value at $\alpha=0$. So
\begin{equation}\label{MX:dlog}
 \mathcal R^\alpha_jP_j=e^{-i\alpha\nu}P_j^\circ e^{c_j+W(\alpha)},\qquad\log\frac{\mathcal R_j^\alpha P_j}{P_j}+i\alpha\nu=W(\alpha)-U_j
\end{equation}
as long as $W$ exists. On a finite torus the equation is a system of finitely many ordinary differential equations with polynomial right side, for the coefficients of the terms $W_S$. A product of a term at $S$ and a term at $S'$ that have a common place of differentiation is a term at $S\cup S'$.

\emph{(2) The bound for $\mathcal E$.} Fix $Y$, and let $W_z=\abs{W}_z$, $V_z=\abs V_z$ as functions of $z$. All three contractions are local in the place. \emph{$\mathsf N_5$} multiplies $h_n$ by at most $n$. \emph{The second term} takes two legs at one place from a term with $n$ legs. There are at most $4\dim G\cdot n$ such pairs. \emph{The third term} joins a term of $W$ with $n$ legs to one of $V$ with $n'$ legs at a place $y$ where both have a leg. In $h_{n+n'-2}$ we sum over $S\cup S'\ni x$. If $x\in S$, sum over the legs $y$ of the term at $S$, then over $S'\ni y$. If $x\in S'$, do it the other way. As $\operatorname{diam}(S\cup S')\le\operatorname{diam}S+\operatorname{diam}S'$, this gives at most $C(n+n')h_n(W)h_{n'}(V)\le Cnn'h_n(W)h_{n'}(V)$. \emph{The fourth term} is the same with $W$ for $V$. Hence, coefficient by coefficient in $z$,
\begin{equation}\label{MX:maj}
 \sum_nz^nh_n(\mathcal E(W))\le C\big(z+z^{-1}+\dot V_z\big)\dot W_z+C\,\dot W_z^2 ,
\end{equation}
where $z^{-1}\dot W_z$ has no negative powers, since all degrees are even. The numbers $h_n$ depend on $\alpha$ in a Lipschitz way, and \eqref{MX:maj} bounds their upper derivatives.

\emph{(3) A shrinking radius.} Let $z(\alpha)=z_0e^{-C_0\abs\alpha}$ and $\varpi(\alpha)=\dot W_{z(\alpha)}=\sum_nn\,z(\alpha)^{n-1}h_n(W(\alpha))$. Both sides of \eqref{MX:maj} are polynomials in $z$ with coefficients $\ge0$, so the inequality may be differentiated in $z$. With $\ddot W=\partial_z\dot W$
\[
 \frac{d\varpi}{d\abs\alpha}\le\Big[C\big(z+z^{-1}+\dot V_z\big)+2C\varpi-C_0z\Big]\ddot W_z+C\big(1+\ddot V_z\big)\varpi .
\]
The two-leg part of $V$ contributes at most $C'z$ to $\dot V_z$ and $C'$ to $\ddot V_z$, where $C'$ is free of $\kappa$ by \ref{MX:input}(i) if $v_0$ is small and $b_j$, $n_j$ are large. Let $z\ge2$ and $\varpi\le1$. Take $C_0$ with $C_0z\ge C(z+z^{-1}+C'z+1)+2C$, then $z_0=4e^{\pi C_0}$, and $\kappa\ge2z_0$. By \ref{MX:input}(i) the rest of $V$ contributes at most $C_\kappa/b_j\le1$ for $z\le z_0$. So the bracket is $\le0$ and $\varpi'\le C(2+C')\varpi$ while $\varpi\le1$. Since $\varpi(0)\le C\norm{U_j}_\kappa\le Ce^{-\sigma b_j}$, we get $\varpi(\alpha)\le C''e^{-\sigma b_j}$ for all $\abs\alpha\le\pi$, if $b_j$ is large. All $h_n(W)$ with $n\ge2$ are bounded by $\varpi$, and $h_0(W)$ changes at a rate of at most $C\varpi$ by \eqref{MX:maj}. So $W$ exists up to $\abs\alpha=\pi$, $z(\alpha)\ge4$, and $\norm{W(\alpha)}_2\le C''e^{-\sigma b_j}$. This is the second claim, by \eqref{MX:dlog}, and the first one is \eqref{MX:maj} at $\alpha=0$.
\end{proof}

For a mark $F$ at a quiet field put
\[
 U_\alpha F=(\mathcal R_j^\alpha P_j)^{-1}\mathcal R_j^\alpha(P_jF),\qquad U^\circ_\alpha F=(\mathcal R_j^\alpha P^\circ_j)^{-1}\mathcal R_j^\alpha(P^\circ_jF).
\]
Both maps fix the numbers.

\begin{lemma}\label{MX:insert}
For marks $F$, at each quiet $Y$ and for $\abs\alpha\le\pi$
\[
 \abs{U_\alpha F}_2+\abs{U_\alpha^\circ F}_2\le C\abs F_\kappa,\qquad\abs{U_\alpha F-U_\alpha^\circ F}_2\le C\,e^{-\gamma'b_j}\,\abs F_\kappa .
\]
\end{lemma}
\begin{proof}
By \eqref{MX:gen} $\partial_\alpha U_\alpha F=i\,X_\alpha U_\alpha F$ with
\begin{equation}\label{MX:X}
 X_\alpha F=\mathsf N_5F-\tfrac a2\,\partial^{\mathsf T}\Gamma C^{-1}\partial F+a\,(\partial(V-W(\alpha)))^{\mathsf T}\Gamma C^{-1}\partial F ,
\end{equation}
and for $U^\circ_\alpha$ the same with $W=0$. As in step (2) of the last proof the sum over all terms satisfies $\partial_{\abs\alpha}\abs{U_\alpha F}_z\le C(z+z^{-1}+\dot V_z+\dot W_z)\,\partial_z\abs{U_\alpha F}_z$. So $\abs{U_\alpha F}_{z(\alpha)}$ does not grow along the curve of step (3), also if $z(\alpha)$ is replaced by $\frac12z(\alpha)\ge2$. This is the first claim. The difference $\Delta=U_\alpha F-U_\alpha^\circ F$ satisfies the equation of $U_\alpha F$ with the source $-ia\,(\partial W)^{\mathsf T}\Gamma C^{-1}\partial U_\alpha^\circ F$. At $\frac12z(\alpha)$ the source is at most $C\dot W_z\,\partial_z\abs{U^\circ_\alpha F}_z\le Ce^{-\sigma b_j}\abs{U_\alpha^\circ F}_{z(\alpha)}\le Ce^{-\sigma b_j}\abs F_{z_0}$. Integrate along the curve $\frac12z(\alpha)$.
\end{proof}

\section{The averaged bilinear}\label{S:mix-bilinear}

We keep the notation of Section~\ref{S:proof-mix}, in particular the sizes $H,T,J,K_2,K_0,W$ of a mark, $m_j=P_j[O]/P_j$, $M_j=P_j^\circ[O]/P_j^\circ$ and $\theta_j=b_j^{-1/8}+e^{-cn_j}$. Let $\mathsf BF$ be the part of $F$ with four and more legs. At the trivial field let $a_\pm(F)$ be the coefficients of $\lambda_\pm^{\mathsf T}C\lambda_\pm$ in the two-leg part of $F$ on functions $\lambda$ that are constant near $0$. For a place $x$ let
\begin{equation}\label{MX:xx}
 \mathsf x_x(Y)=\sqrt{b_j}\,\sup_pe^{-\mu_1\abs{p-x}}\abs{1-Y_p}
\end{equation}
be the scaled size of the faces near $x$, with $0<\mu_1\le\frac1{32}\mathsf a$, and $\mathsf x=\mathsf x_0$. We write $\lambda^\flat(u)$ for $\lambda(u)$ with the transport of $Y$ to $x$ along the coordinate path, and
\begin{equation}\label{QU:q}
 q_{Y,x}(\lambda)=\sum_{u,v}\lambda^\flat(u)^{\mathsf T}C\,k(u-x,v-x)\,\lambda^\flat(v),\quad \sum_{u,v}\abs{k(u,v)}e^{2\mu(\abs u+\abs v)}\le C,\quad \sum_{u,v}k(u,v)=\tfrac12(1+\Gamma)
\end{equation}
with spin matrices $k(u,v)$, for a bilinear of this form. So $q_{1,x}(\lambda)=\lambda_+^{\mathsf T}C\lambda_+$ on constants.

\begin{proposition}\label{MX:bilinear}
There are $C$, $c$, $B_*$, $n_*$ such that for $b_j\ge B_*$, $n_j\ge n_*$ and $t_j=\abs{a_+(M_j)}$ the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $t_j>0$, and at every quiet $Y$
\[
 \abs{m_j}\le C\,t_j,\qquad\abs{m_j-M_j}\le C\,e^{-cb_j}\,t_j,\qquad\abs{\mathsf Bm_j}\le C\,\theta_j\,t_j .
\]
\item $\abs{a_+(m_j)}\ge\frac12t_j$ and $\abs{a_-(m_j)}\le C\,\theta_j\,\abs{a_+(m_j)}$.
\item For each $\eps>0$ there are $B(\eps)$, $n(\eps)$, $C_\eps$ with
\[
 C_\eps^{-1}\,3^{-(3+\eps)(j-i)}\le\frac{t_j}{t_i}\le C_\eps\,3^{-(3-\eps)(j-i)}\qquad(i\le j,\ b_j\ge B(\eps),\ n_j\ge n(\eps)).
\]
\item At quiet $Y$ with $\mathsf x(Y)\le b_j^{1/16}$ one has $m_j=a_+(m_j)\,(q_{Y,0}+\mathsf c)+E$ with $q_{Y,0}$ as in \eqref{QU:q}, a number $\abs{\mathsf c}\le C$ and $\abs E\le C\,\theta_j\,t_j$.
\end{enumerate}
\end{proposition}

So after multiplication with $3^{3j}$ the amplitude rises and falls slower than every power of $3^j$. We prove the proposition in four steps. In the first three we often use two consequences of Proposition~\ref{P:flow}(iii): $b_i-b_j\ge d_+(j-i)-d_-$ for $i\le j$ with $d_\pm>0$, and $\theta_i\le C\theta_j$, as also $n_i\ge n_j$.

\subsection{Quiet histories}

\begin{lemma}\label{MX:amp}
Let $0<\delta\le\frac1{20}$. For all large $s$ there are weights $w_H,w_J,w_2,w_0>0$ and floors $B_*$, $n_*$ such that for $Q=w_HH+w_JJ+w_2K_2+w_0K_0+W$ and every string from $i$ to $j$ of length $s'\in[s,2s)$, $R=3^{s'}$,
\begin{equation}\label{MX:Q}
 R^3Q'\le\tfrac14Q+\tfrac\delta2\abs T,\qquad\abs{R^3T'-T}\le\tfrac\delta2\big(Q+\abs T\big)
\end{equation}
for all marks. For $F=M_j$ at all levels $Q\le\abs T$ and
\begin{equation}\label{MX:small}
 (1-\delta)\,\abs{T(M_i)}\le R^3\abs{T(M_j)}\le(1+\delta)\,\abs{T(M_i)},\qquad H(M_j)+W(M_j)\le C_s\,\theta_j\,\abs{T(M_j)} .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The weights.} Let $s$ be so large that $R^3$ times each of $\mathsf D_sR^{-5.4}$, $CR^{-7/2}$, $\mathsf D_sR^{-4.4}$, $\mathsf D_sR^{-3.8}$ is at most $\frac1{16}$ for $R\ge3^s$. In \eqref{MX:matrix} without $e$ the sizes act on each other in one direction only, in the order $H,T,J,K_2,K_0$. Choose $w_J$ small, then $w_2$ small against $w_J$, then $w_0$ small against $w_2$, and $w_H$ large, such that the sum of the weighted entries below each diagonal entry, times $R^3$, is at most $\frac\delta8$ times the weight of its column, where $T$ has the weight one. These are finitely many entries, for finitely many $R$. Then take the floors so that $R^3e$ with its weights adds at most $\frac\delta8(Q+\abs T)$. This gives \eqref{MX:Q}.

\emph{The marks $M_j$.} Write $j=l+ks$ with $0\le l<s$. By the last clause of \ref{MX:input}(iv) the sizes $J,K_2,K_0$ of $M_l$ are at most $C_s$, $H+W\le C_s\theta_l$, and $T=3^{-3l}T_0+O_s(\theta_l)$. Decrease $w_J,w_2,w_0$ with fixed ratios, and then raise the floors. So $Q\le\abs T$ at the level $l$. If $Q\le\abs T$ at one level, then \eqref{MX:Q} gives $\abs{R^3T'-T}\le\delta\abs T$ and $R^3Q'\le(\frac14+\frac\delta2)\abs T\le R^3\abs{T'}$. So $Q\le\abs T$ at all levels, and the first part of \eqref{MX:small} follows.

\emph{The second part.} Let $\mathsf h=H+W$. By the bounds for $H'$ and $W'$ in \eqref{MX:matrix} $R^3\mathsf h'\le\frac14\mathsf h+C_s\theta_j\abs{T(M_i)}$ if the floors are high, since $N\le C_s\abs T$. Divide by $R^3\abs{T'}\ge(1-\delta)\abs T$: the quotient $\mathsf h/\abs T$ at the level $j$ is at most $\frac13$ of that at the level $i$ plus $C_s\theta_j$. At the level $l$ it is at most $C_s\theta_l$. As $\theta_i\le C\theta_j$, the sum is at most $C_s\theta_j$.
\end{proof}

From here on $\delta=\frac1{20}$ and $s$ is fixed, apart from the proof of (iii). So $C_s$ is a constant.

\subsection{The scalar part and the charge}

\begin{lemma}\label{MX:pair}
$c\abs{T(M_j)}\le t_j\le C\abs{T(M_j)}$, $\abs{M_j}\le Ct_j$ and $\abs{a_-(M_j)}\le C\theta_jt_j$.
\end{lemma}
\begin{proof}
\emph{The scalar part.} Let $z=M_j(1,0)$ be the value at the trivial field without legs, and $M_>=M_j-z$. By \eqref{MX:exact} $U_\alpha^\circ M_j=e^{2i\alpha}M_j$. At $\alpha=\frac\pi\hv$ compare the parts without legs at the trivial field. $U_\alpha^\circ$ fixes $z$, so
\begin{equation}\label{MX:scalar}
 \big(e^{2\pi i/\hv}-1\big)z=\big[U^\circ_{\pi/\hv}M_>\big]_{\text{no legs}},\qquad\abs{e^{2\pi i/\hv}-1}=2\sin\tfrac\pi\hv>0 .
\end{equation}
With Lemma~\ref{MX:insert} $\abs z\le C\abs{M_>}\le CN(M_j)\le C\abs{T(M_j)}$, by Lemma~\ref{MX:amp}. So $\abs{M_j}\le C\abs{T(M_j)}$.

\emph{The pair at the trivial field.} Let $T_{\rm tot}$ be the tensor of the whole two-leg part of $M_j$ on constants. It differs from $T$ by at most $CW\le C\theta_j\abs T$. It is an antisymmetric form on $\mathfrak g\otimes\C^4$ that is invariant under $G$. $\mathfrak g$ is simple, so the form is the invariant form of $\mathfrak g$ times an antisymmetric form on $\C^4$. On each of the two spaces $\Gamma=\pm1$, of dimension two, this is a multiple of $C$. So
\[
 T_{\rm tot}\ \text{ is the tensor of }\ a_+\lambda_+^{\mathsf T}C\lambda_++a_-\lambda_-^{\mathsf T}C\lambda_-+\lambda_+^{\mathsf T}C\mathsf n\lambda_-
\]
with a spin matrix $\mathsf n$.

\emph{The charge.} Differentiate $U_\alpha^\circ M_j=e^{2i\alpha}M_j$ at $\alpha=0$. With \eqref{MX:X} for $W=0$
\begin{equation}\label{MX:two}
 \mathsf N_5M_j-\tfrac a2\,\partial^{\mathsf T}\Gamma C^{-1}\partial M_j+a\,(\partial V)^{\mathsf T}\Gamma C^{-1}\partial M_j=2M_j .
\end{equation}
Take the part with two legs at the trivial field on constants. The second term contributes at most $C\abs{\mathsf BM_j}\le C\theta_j\abs T$, by \eqref{MX:small}. In the third term $v_j^\circ$ has at least four legs, and $\partial v_j^\circ$ has at least three. A product with $\partial M_j$, which has at least one leg, has at least four. So only the quadratic part of $V$ contributes. It acts on a leg of $M_j$ together with $\mathsf N_5$ by
\[
 \mathsf N_5+a\,(CD_j^\circ\lambda)^{\mathsf T}\Gamma C^{-1}\partial=\big(\Gamma(1-aD_j^\circ)\lambda\big)^{\mathsf T}\partial ,
\]
because $(CD_j^\circ)^{\mathsf T}=-CD_j^\circ$ and $C^{-1}\Gamma^{\mathsf T}=\Gamma C^{-1}$. By \eqref{MX:free} $D_j^0$ vanishes on constants on $\Z^4$. So for $\lambda$ constant near $0$ and $\abs u\le\frac14n_j$ one has $\abs{(D_j^\circ\lambda)(u)}\le C(b_j^{-1}+e^{-cn_j})\abs\lambda$ at the trivial field, by \eqref{MX:D}. Legs further out cost $Ce^{-cn_j}\abs T$, by the weight in $J$, and $CW$. So \eqref{MX:two} says
\[
 \pm2\,a_\pm(M_j)=2\,a_\pm(M_j)+O(\theta_j\abs T),\qquad0=2\,\mathsf n+O(\theta_j\abs T) .
\]
Hence $\abs{a_-}+\abs{\mathsf n}\le C\theta_j\abs T$, and $\abs T\le C\abs{T_{\rm tot}}+C\theta_j\abs T$ gives $\abs T\le C\abs{a_+}$.
\end{proof}

\subsection{All histories}

\begin{lemma}\label{MX:diff}
$\abs{m_j-M_j}\le Ce^{-cb_j}t_j$.
\end{lemma}
\begin{proof}
\emph{Large tori.} Let $n_j>C_1L_j$ at the levels considered, or let the aspect ratio be unbounded. Let $E_j=(Q+\abs T)(m_j-M_j)$. Write a string of length $s$ from $i$ to $j$ as a composition of packets from \ref{MX:input}(iii) with the levels $i=k_0<\dots<k_p=j$. Then
\[
 m_j-M_j=\mathcal A_{ij}(m_i-M_i)+\sum_{q\ge1}\mathcal A_{k_qj}\big(m_{k_q}-\mathcal A_{k_{q-1}k_q}m_{k_{q-1}}\big).
\]
By \eqref{MX:matrix} and the first bound in \ref{MX:input}(iii) $N(m_{k_q})$ and $\mathsf r_{k_q}$ are at most $C(N(m_i)+\mathsf r_i)$, and $N(m_i)\le C(\abs{T(M_i)}+E_i)$. Put $T_i=\abs{T(M_i)}$. With \eqref{MX:Q}, $R=3^s$,
\begin{equation}\label{MX:E}
 E_j\le R^{-3}(1+\delta)\,E_i+Ce^{-\tau b_j}(T_i+E_i+\mathsf r_i),\qquad\mathsf r_j\le C\eta\,(T_i+E_i+\mathsf r_i).
\end{equation}
Suppose $E_i\le T_i$ and $\mathsf r_i\le C_2T_i$. Since $T_i\le2R^3T_j$, the second bound gives $\mathsf r_j\le C_2T_j$ if $\eta$ is small, and the first one
\[
 \frac{E_j}{T_j}\le\frac{1+\delta}{1-\delta}\,\frac{E_i}{T_i}+Ce^{-\tau b_j}.
\]
At the levels $l<s_0$ the bare reading gives $E_l\le Ce^{-\tau b_l}$ directly on the regular domain. Otherwise write $j=h+ks$ with $s_0\le h<s+s_0$ and split $h$ into packets as in \ref{MX:input}(iii). This gives $E_h\le Ce^{-\tau b_h}$ and $\mathsf r_h\le C$, since $m_0=M_0$. By \eqref{fw:drift} $b_{j-ks}\ge b_j+\delta_Gks-C-C'ks/B_*$. So with $d_+=\frac12\delta_G$ a source that is $k$ strings back contributes at most $C\big(\frac{1+\delta}{1-\delta}\big)^ke^{-\tau b_{j-ks}}\le Ce^{-\tau b_j}\big(\frac{1+\delta}{1-\delta}e^{-\tau d_+s}\big)^k$. Here $\tau$ does not depend on $s$. So for large $s$ the sum is at most $Ce^{-\tau b_j}$. For large $B_*$ this is at most one, and the induction closes. Hence $N(m_j-M_j)\le Ce^{-\tau b_j}T_j$.

\emph{The scalar part.} $U_{\pi/\hv}m_j=e^{2\pi i/\hv}m_j$, by Corollary~\ref{CH:O}, $\mathcal R_j^{\pi/\hv}P_j=P_j$ and $\nu\in2\hv\Z$. With $m_>=m_j-m_j(1,0)$ the analogue of \eqref{MX:scalar} holds, and
\[
 \big(e^{2\pi i/\hv}-1\big)\big(m_j(1,0)-M_j(1,0)\big)=\big[U_{\pi/\hv}(m_>-M_>)+(U_{\pi/\hv}-U^\circ_{\pi/\hv})M_>\big]_{\text{no legs}} .
\]
By Lemma~\ref{MX:insert} this is at most $C(e^{-\tau b_j}+e^{-\gamma'b_j})T_j$. So $\abs{m_j-M_j}\le Ce^{-cb_j}t_j$.

\emph{Small tori.} Let $k$ be the first level with $n_k\le C_1L_k$, and $j\ge k$ with $n_j\ge n_*$. Then $j-k\le C\log\log b_k$, so $b_j\ge b_k-C\log\log b_k$. There are at most $C\log\log b_j$ packets. By the lemmas above $\abs{M_i}\le CT_i$ on all tori, and $T_i/T_{i'}\le C$ over one packet. By the second part of \ref{MX:input}(iii) each packet multiplies $\abs{m_i-M_i}/T_i$ and $\mathsf r_i/T_i+1$ by at most $e^{2(\log b_j)^6}$, and adds at most $e^{2(\log b_j)^6-\tau b_j}(1+\mathsf r_i/T_i)$ to the first quotient. So it stays below $\exp\big(C(\log b_j)^7-cb_j\big)\le e^{-cb_j/2}$.
\end{proof}

\subsection{Proof of Proposition~\ref{MX:bilinear}}

(i) is contained in Lemmas~\ref{MX:amp}, \ref{MX:pair} and \ref{MX:diff}, since $\abs{\mathsf BM_j}\le C(H+W)$. (ii) follows from $\abs{a_\pm(m_j)-a_\pm(M_j)}\le Ce^{-cb_j}t_j$.

(iii) Given $\eps$ take $s$ in Lemma~\ref{MX:amp} with $3^{-\eps s/2}\le1-\delta$ and $1+\delta\le3^{\eps s/2}$. Cut $j-i\ge s$ into strings with lengths in $[s,2s)$ and multiply \eqref{MX:small}. Let $j-i<s$. If $i\ge s$, compare both levels with the level $i-s$, by one string each, of lengths $s$ and $s+j-i$ in $[s,2s)$. This costs a factor $C_\eps$. Earlier levels have larger tori, and $b_{i-s}\ge b_i-C$. If $i<s$, both levels are below $2s$, and by \ref{MX:input}(iv) from the level $0$ their $\abs{T(M_l)}$ lie between $\frac12$ and $2$ times $3^{-3l}\abs{T(M_0)}$, for $B(\eps)$ and $n(\eps)$ large. Here $T(M_0)\ne0$. Finally use $c\,\abs{T(M_j)}\le t_j\le C\,\abs{T(M_j)}$.

(iv) By (i) we may replace $m_j$ by $M_j$. By \eqref{MX:small} the parts $H$ and $W$ go into $E$. What is left is the core with two legs and with none. Use the frames given by the coordinate paths from $0$. Let
\[
 l=\min\big(\lfloor C_6\log b_j\rfloor,\lfloor\tfrac18n_j\rfloor\big),\qquad\mathsf aC_6=\tfrac14 .
\]
Let $Y'$ be $Y$ in these frames on the bonds inside the ball of radius $l$ about $0$, and one elsewhere. A link of $Y$ at distance $d\le l$ from $0$ in these frames is the transport around a loop that is a product of at most $C(1+d)$ conjugates of faces. So its distance from one is at most
\[
 C(1+l)\,b_j^{-1/2}\,e^{2\mu_1l}\,\mathsf x\le C(1+\log b_j)\,b_j^{-\frac12+\frac1{64}+\frac1{16}}\le b_j^{-1/4},
\]
as $2\mu_1C_6\le\frac1{64}$. So $Y'$ and the fields between $1$ and $Y'$ are quiet. In the norm \eqref{MX:core} the change from $Y$ to $Y'$ costs $e^{-\mathsf al}\le C(b_j^{-1/4}+e^{-cn_j})$ times the size, and the change from $Y'$ to $1$ costs $Cb_j^{-1/4}$ times the size, by the first derivative. Hence, in these frames, the core with at most two legs is its value at the trivial field up to $C\theta_jt_j$.

At the trivial field the scalar part is a number, at most $Ct_j$. The two-leg part is invariant under constant rotations by $G$, and $\mathfrak g$ is simple. So with the weights in $J$ and $T$ it is
\[
 \sum_{u,v}\lambda(u)^{\mathsf T}C\,\widehat k(u,v)\,\lambda(v),\qquad\sum_{u,v}\abs{\widehat k(u,v)}\,e^{\mathsf a(\abs u+\abs v)}\le Ct_j ,
\]
with spin matrices $\widehat k(u,v)$.
The sum of $\widehat k$ is the tensor in the proof of Lemma~\ref{MX:pair} up to $C\theta_jt_j$, so it is $a_+(M_j)\frac12(1+\Gamma)+O(\theta_jt_j)$. Change $\widehat k(0,0)$ by $O(\theta_jt_j)$ such that the sum is exactly $a_+(M_j)\frac12(1+\Gamma)$, and divide by $a_+(M_j)$. This is $q_{Y,0}$ with $2\mu\le\mathsf a$. Finally replace $a_+(M_j)$ by $a_+(m_j)$. \qed

\subsection{Proof of Proposition~\ref{P:mix}}

Let $G=\SU(2)$. The two projections on transported constants are bounded by the absolute coefficient sum times a fixed constant. By \eqref{QU:q} and Proposition~\ref{MX:bilinear}(iv) they give $a_+(m_j)+O(\theta_jt_j)$ and $O(\theta_jt_j)$ respectively. Restricting to distance $n_j/4$ in the main term costs $O(e^{-cn_j}t_j)$. By (ii) the first coefficient has modulus at least $t_j/4$ after increasing the floors. Division proves the second assertion.

For the first statement let the normalized $O$ converge in words to $A=yS+y'\bar S$ with $(y,y')\ne(0,0)$, along a sequence $\beta\to\infty$, as in Proposition~\ref{QU:limit}. By Lemma~\ref{QU:read}(ii) the ratio of the coordinates of $\mathsf R_hA$ at $\bl\bl$ and $\lambda\lambda$ tends to zero as $h\to0$. The proofs of these two statements do not use Proposition~\ref{P:mix}.

On the other hand $S=s_h\varphi_h(\lambda\lambda+o(1))$ with $s_h\ne0$ by Lemma~\ref{L:S}, and $\varphi_h$ commutes with $\mirror$. So $\bar S=s_h\varphi_h(\bl\bl+o(1))$ up to a sign, with the \emph{same} factor. By \eqref{e:fr-Rphi}
\[
 s_h^{-1}\,\mathsf R_hA\longrightarrow y\,\lambda\lambda\pm y'\,\bl\bl .
\]
So $y'=0$. As $(y,y')\ne(0,0)$, also $y\ne0$. \qed

\section{One quiet level}\label{S:proof-quiet}

For Proposition~\ref{P:quiet} use the notation of Sections~\ref{S:proof-mix} and~\ref{S:mix-bilinear}. Put $t_j=\abs{a_+(M_j)}$.

\subsection{The bilinear \texorpdfstring{$\lambda_+^{\mathsf T}C\lambda_+$}{} on a coarse lattice}

An average of a bilinear reads $\lambda$ at several places. So the bilinear in Proposition~\ref{P:quiet} is $q_{Y,x}$. Already at the level zero the operator $O$ acts on the weight as such a bilinear plus a number. Two remarks say how it is used.

\emph{Slow functions.} Let $f$ be a function with values in the fibre that satisfies $\abs{f^\flat(u)-f(x)}\le\delta(1+\abs{u-x})\sup\abs f$. Then
\begin{equation}\label{QU:slow}
 \abs{q_{Y,x}(f)-f_+(x)^{\mathsf T}Cf_+(x)}\le C\delta\sup\abs f^2 .
\end{equation}
This holds also for the bilinear form that belongs to $q_{Y,x}$. Samples $n^{-2}\varphi(\cdot/n)$ of a smooth section satisfy it with $\delta=C/n$. \emph{Order zero.} Let $R$ have $2m$ zero modes. In the integral of a product of $m$ factors $q_{Y,x_i}+\mathsf c$ with the weight $e^{-\frac12\lambda^{\mathsf T}CR\lambda}$ every zero mode takes one variable. There are at most $2m$ variables. So each of them meets a zero mode, and the numbers $\mathsf c$ do not contribute.

\subsection{The scale}\label{S:qu-input}

\begin{proposition}[Scalar part and last level]\label{QU:packet}
Let $b_j\ge B_*$ and $n_j\ge n_*$.
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{(Scalar part.)} There are numbers $E_j$, which depend on $\beta$ and $j$ only, with $\abs{\log p_j(Y)-E_j\abs{\Lambda_j}}\le Cb_j\abs{\Lambda_j}$ for quiet $Y$, on all tori of Proposition~\ref{P:flow} and for all signs. Here $\abs{\Lambda_j}$ is the number of places.
\item \emph{(Last level.)} Let $J_*(\beta)$ be the last level with $b_j\ge B_*$. Then $C^{-1}3^{J_*}\le L(\beta)\le C3^{J_*}$ with $L(\beta)$ of Proposition~\ref{P:partition}.
\end{enumerate}
\end{proposition}

(i) is proved in Section~\ref{in:free}, and (ii) in Proposition~\ref{pt:last} and Section~\ref{in:free}.

\subsection{The density at a quiet field}

\begin{lemma}\label{QU:density}
For $b_j\ge B_*$, $n_j\ge n_*$ and quiet $Y$
\[
 P_j(Y,\lambda)=p_j(Y)\,e^{-\frac12\lambda^{\mathsf T}CR\lambda-w},\qquad p_j>0,\quad\norm w\le C/b_j,
\]
where $R=R_j(Y)$ satisfies $\{\Gamma,R\}=a_jR\Gamma R$, $R^{\mathsf T}=CRC^{-1}$, $R^\dagger=\Gamma R\Gamma$ and $\ind(a_jR)=\ind D(Y)$. If the faces of $Y$ are at most $v$, then $\norm{R-[D_j^0]_Y}\le C(b_j^{-1}+e^{-cn_j}+v^{99/100})$.
\end{lemma}
\begin{proof}
Let $R$ be the kernel of Lemma~\ref{MX:kernel}. By \ref{MX:input}(i), (ii) $P_j=P_j^\circ e^{c_j+U_j}$, and the part of $P_j$ without legs is $p_j>0$ by Proposition~\ref{P:flow}(i). So $w=\frac12\lambda^{\mathsf T}C(D_j^\circ-R)\lambda+v_j^\circ-U_{j,>}$ with the part $U_{j,>}$ of $U_j$ that has legs, and $\norm w\le C/b_j$. The last bound is \eqref{MX:D}.

\emph{The adjoint.} Let $B=C\Gamma$. For a Grassmann function $F$ let $\mathsf KF(\lambda)=\overline F(B\lambda)$, where $\overline F$ has the complex conjugate coefficients. Since $C$ is unitary and antisymmetric and $C\Gamma=\Gamma^{\mathsf T}C$, one has $\overline C=-C^{-1}$ and $B^{\mathsf T}\overline CB=C$. So $\mathsf K$ maps $e^{-\frac12\lambda^{\mathsf T}CM\lambda}$ to the Gaussian with $B^{-1}\overline MB$ in place of $M$. By \eqref{e:GW} $\overline D=(D^\dagger)^{\mathsf T}=BDB^{-1}$, so $\mathsf K$ fixes the starting weight for all links and fillings. It fixes $e^{-\frac12\lambda^{\mathsf T}C\lambda}$, hence the normalization of the integral, and the kernel $\mathcal K$ in \eqref{e:step}, because the transports are real and read no spin. The averages over links and the factors $\chi$ are real. So $\mathsf KP^\circ_j=P^\circ_j$, and $\overline{D_j^\circ}=BD_j^\circ B^{-1}$. With $(D_j^\circ)^{\mathsf T}=CD_j^\circ C^{-1}$ this is $(D_j^\circ)^\dagger=\Gamma D_j^\circ\Gamma$. Then $u=\Gamma(1-a_jD_j^\circ)$ is hermitian. So $\widehat\Gamma=u(u^2)^{-1/2}$ in the proof of Lemma~\ref{MX:kernel} is hermitian, and $R=a_j^{-1}(1-\Gamma\widehat\Gamma)$ gives $R^\dagger=\Gamma R\Gamma$.

\emph{The index.} $a_jR$ satisfies all relations in \eqref{e:GW}. By \eqref{CH:ind} its index is $\frac12\Tr\Gamma(1-a_jR)=\frac12\Tr\widehat\Gamma$, and this is $\ind D(Y)$ by Lemma~\ref{MX:kernel}.
\end{proof}

\subsection{Two tori and several operators}

Let $\mathbf M_j$ be the full mark of $O$ at the level $j$, at the centre of its cells. Its multiplier is $m_j$. In this section levels are ends of packets, $r=3^{s_0}$.

\begin{lemma}\label{QU:full}
$\norm{\mathbf M_j}\le Ct_j$ for $b_j\ge B_*$ and $n_j\ge n_*$. Here $B_*$ and $n_*$ are large enough for all statements that we use. The row of $\mathbf M_j$ for the cap $3$ differs from $a_+(m_j)\lambda_+^{\mathsf T}C\lambda_++a_-(m_j)\lambda_-^{\mathsf T}C\lambda_-$ by $o(1)\,t_j$ as $b_j,n_j\to\infty$.
\end{lemma}
\begin{proof}
Let $y_j$ be this row, with the coordinates $y_{j,\pm}$ at $\lambda_\pm^{\mathsf T}C\lambda_\pm$. The even part of $\mathsf I_3$ is zero. The type $(1,1)$ does not occur, since $O$ is invariant under the lattice rotations. The coordinate at the unit is $o(1)\abs{y_j}$ by Lemma~\ref{L:sc-chiral}, since $2\not\equiv0$ modulo $2\hv$. By Lemma~\ref{L:sc-flat}(i) $y_{j,\pm}=a_\pm(m_j)+o(1)\abs{y_j}$. With Proposition~\ref{MX:bilinear}(ii) $C^{-1}t_j\le\abs{y_j}\le Ct_j$. By Proposition~\ref{P:fields}(f) $O$ is one of the $W_i$. So $\norm{\mathbf M_j}\le C\abs{y_j}$ by Lemma~\ref{L:sc-list}.
\end{proof}

\begin{lemma}\label{QU:tori}
Let $m_j$, $m_j'$ be the marks of $O$ on two tori with sides at least $n$ at the level $j$, for the same $\beta$, $b_j\ge B_*$, $n\ge n_*$. Then $\abs{a_\pm(m_j)-a_\pm(m_j')}\le C\,e^{-cn}\,(t_j+t_j')$.
\end{lemma}
\begin{proof}
At the level $i$ the two tori have a common lift of a ball of radius $c\,n_i$ about the place, $n_i=3^{j-i}n$. Read both marks on it. Write $N_i$ for the chart radius. At entrance
$\norm{\mathsf J_{N_0}\mathbf M_0-\mathbf M'_0}\le Ce^{-cN_0}$.
Indeed use the full comparison of the initial columns in the specifications before \eqref{pt:variation}, part (ii). For $O$ this can be seen directly in \eqref{mk:bareexp}. Write its scalar and pair multiplier at $U$ as the value at $V$ plus the difference. At most two rows of $D$ start at the insertion. In the grouped expansion difference one factor at a time. A changed read touches a failed test. Put its cluster and the two walks in the distinguished component and merge conflicts as in \eqref{mk:bareexp}. The sum at grouped length $a$ costs $C_\kappa(1+a)^3 4^{-a}$ before adjoining the ordinary components. For $d$ rough blocks the extra tree length is at most $C(1+a)+CLd$. The ordinary sum after prices costs at most $\exp(C_\kappa L^4d)$ as there. Thus there is a spare exponential in $a$ and in $Ld$ after the rough norm. Lost terms on large charts have $1+a+Ld\ge cN_0$, and the regular part has the same walk estimate. For $N_0\le C_*L$ the discarded long and rough terms cost $O(\beta^{-7}+e^{-\log^5(\beta)/2})$, exponentially small in $N_0$. For the core use the walk tail at the inner boundary. For a packet from $i$ to $i'$
\[
 \mathsf J_{N_{i'}}\mathbf M_{i'}-\mathbf M_{i'}'=\mathcal T'(\mathsf J_{N_i}\mathbf M_i-\mathbf M'_i)+(\mathsf J_{N_{i'}}\mathcal T-\mathcal T'\mathsf J_{N_i})\mathbf M_i ,\qquad N_i=rN_{i'} ,
\]
with the packet maps of the two tori. By Theorem~\ref{T:insert}(x) and Lemma~\ref{QU:full} the last term has norm at most $Ce^{-cn_{i'}}t_i$. Use the extra growth only here. By Theorem~\ref{T:insert}(vi) it is transported to the level $j$ at bounded cost: a mark is a number plus a mark with a smaller norm after each packet. By Proposition~\ref{MX:bilinear}(iii) $t_i\le C3^{4(j-i)}t_j$. So
\[
 \norm{\mathsf J_{N_j}\mathbf M_j-\mathbf M_j'}\le Ct_j\sum_{i\le j}3^{4(j-i)}e^{-cn3^{j-i}}\le Ce^{-c'n}t_j .
\]
At one, removing the restriction from the constant-spinor reading costs $Ce^{-cn}t_j$ by the leg and support tails, using $b_j^{-7}$ on charts of size at most $C_*L_j$.
\end{proof}

\begin{lemma}[Several operators]\label{QU:prod}
Let $x_1,\dots,x_m$ be places of the level $l$ with distances at least $\delta n_l$, and let $\mathsf x_{x_i}(Y)\le K'$ at a field $Y$ with $K(Y)\le v_{\rm a}$. For $n_l\ge n(\delta,m)$ and $b_l\ge B_*$
\[
 \frac{P_l\big[\prod_iO_{x_i}\big]}{P_l}=\prod_im_l^{(x_i)}+E',\qquad\abs{E'}\le C_{K'}\,e^{-c\,\delta n_l}\,t_l^m ,
\]
where $O_{x_i}$ is the operator at the centre of the cell of $x_i$ on the starting lattice and $m_l^{(x_i)}$ is the function $m_l$ at the place $x_i$.
\end{lemma}
\begin{proof}
By Proposition~\ref{P:fields}(f) the product is at the level of the mesh a star of $m$ marks, up to joined marks. By Lemma~\ref{QU:full} and Proposition~\ref{MX:bilinear}(iii) the single marks at a level $i\le l$ have norm at most $C\,3^{4(l-i)}\,t_l$. So by Lemma~\ref{L:sc-transport}(ii), where the distances are $\sigma=\delta n_l$ times the unit of the level $l$, the joined terms cost at most $Ce^{-c\delta n_l}t_l^m$ at the level $l$. The rest is the star of the marks $\mathbf M_l$ at the places $x_i$. Since every comparison test passes, the sum in \eqref{e:fl-density} has the empty family only. So $P_l[\mathbf G]/P_l$ is the multiplier of $\mathbf G$, and that of a star is the product of the multipliers. This gives the main term. By \eqref{e:mark-quiet} the multipliers of the joined terms are at most $C(1+K')^{m\mathsf g}$ times their cost.
\end{proof}

\subsection{The limit of the bilinear}

Let $u_j=3^j/\ell$ be the unit of the level $j$. We use sequences $\beta\to\infty$ as in Section~\ref{S:pf-scale}, on which $\ell$ is a power of $3$ times a fixed power of $5$.

\begin{lemma}\label{QU:read}
Fix $c$. There are $z_\beta>0$, free of the torus, such that every sequence $\beta\to\infty$ has a subsequence along which the words of $z_\beta O$ converge on all tori to those of a field $A\in\cV_3$ with $\abs A=1$. Along a further subsequence one has the maps $\mathsf R_h$ of Lemma~\ref{L:scale}(v), and for the level $j=j(h)$ with $u_j=h/n(h)$ and the marks on the reference cube:
\begin{enumerate}[label=(\roman*),nosep]
\item for each $h\le h_0$ the numbers $z_\beta\,t_{j(h)}$ stay between two positive bounds as $\beta\to\infty$,
\item the coordinate of $\mathsf R_hA$ at $\bl\bl$ is $o(1)$ times that at $\lambda\lambda$ as $h\to0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Proposition~\ref{P:fields}(f) $O=\mathsf C_\beta A_\beta$ with $A_\beta\in\cV_3$, $A_\beta\ne0$. Put $z_\beta=1/\abs{A_\beta}$. Along a subsequence $z_\beta A_\beta\to A$. Use Proposition~\ref{P:fields}(b).

(i) By Lemma~\ref{QU:full} the row of $z_\beta O$ for the cap $3$ has for large $b_j$, $n_j$ a size between $C^{-1}z_\beta t_j$ and $Cz_\beta t_j$, and up to $o(1)z_\beta t_j$ it has the weight three. The rows of weight larger than three are at most $Cz_\beta t_j$, by the bound for $\norm{\mathbf M_j}$. After multiplication with $n(h)^{-w}$ they are smaller than $n(h)^{-3}z_\beta t_j$ by a factor $n(h)^{-1/2}$. The coordinate of $\mathsf R_hA$ at the unit is $o(1)\abs{\mathsf R_hA}$ as $h\to0$, by Lemma~\ref{L:scale}(ii), since $A$ has the charge $2$. So by \eqref{e:sc-row} $n(h)^{-3}z_\beta t_j$ lies for $h\le h_0$ and large $\beta$ between two positive multiples of $\abs{\mathsf R_hA}$, which is not zero.

(ii) is Lemma~\ref{L:sc-flat}(ii) for $z_\beta O$. Its hypothesis on $a_\pm(m_j)$ is Proposition~\ref{MX:bilinear}(ii).
\end{proof}

\begin{proposition}\label{QU:limit}
Fix $c$ and let $z_\beta$ be as in Lemma~\ref{QU:read}. Every sequence $\beta\to\infty$ has a subsequence along which $z_\beta O$ converges in words on all tori to $yS+y'\bar S$, with $(y,y')\ne(0,0)$ and $C^{-1}\le\abs y+\abs{y'}\le C$. If $\hv\ge3$, then $y'=0$, and with other factors $z_\beta$ of this kind $z_\beta O$ converges to $S$ for $\beta\to\infty$.
\end{proposition}
\begin{proof}
\emph{The form of $A$.} $O_x$ is invariant under the lattice rotations about $x$ and has the charge $2$ under $\Z_{2\hv}$. By Proposition~\ref{P:fields}(a), (b) the same holds for $A$. The list $\cV_3^{\Free}$ has the types $1$, $\lambda\lambda$, $\bl\bl$ and $\lambda_\alpha\bl_{\dot\alpha}$. The last one is a vector and contains nothing that is invariant under all lattice rotations. The charge excludes $1$, and $\bl\bl$ if $\hv\ge3$. So $A=yS+y'\bar S$ by Lemma~\ref{L:S}, with $y'=0$ if $\hv\ge3$. Since $\abs A=1$, the bounds for $\abs y+\abs{y'}$ follow.

\emph{The full limit for $\hv\ge3$.} By Proposition~\ref{P:fields}(b) there is a product $W$ of listed fields with $\Word(SW)\ne0$ on the reference cube. The limit points of the word of $z_\beta O$ with $W$ are $y\Word(SW)$ with $C^{-1}\le\abs y\le C$. Divide $z_\beta$ by this word, multiplied with $\Word(SW)^{-1}$. Then $y=1$ along every subsequence.
\end{proof}

For $\hv=2$ the proof of Proposition~\ref{P:mix} shows that $y'=0$ for each limit in Proposition~\ref{QU:limit}. So the last paragraph applies there too.

\subsection{The level and the open set}

Let $\mathcal A$, $m$, $x$ and $K\ge1$ be as in Proposition~\ref{P:quiet}. On the torus with sides $\ell x$ the level $j$ has the sides $n_jx_\mu$, $n_j=\ell3^{-j}$. (Here $n_j$ is the shortest side up to a factor that depends on $x$.) Let $\beta$ be large and $\ell/L(\beta)$ near $c$.

\begin{lemma}\label{QU:window}
For $c\le c(K)$ there is a packet end $l$ with $b_l/n_l^4\in[K^2,81^{s_0}K^2]$. At fixed $c$ the numbers $b_l$, $n_l$ and $J_*-l$ are bounded as $\beta\to\infty$. For $c\to0$ one has $b_l\to\infty$ and $n_l\to\infty$, uniformly for large $\beta$.
\end{lemma}
\begin{proof}
Fix $j_0$ and then $B_1\ge B_*$ so large that $\frac{b_{j+1}}{b_j}\in[\frac{50}{81},1]$ and $\frac{\delta_G}2\le b_j-b_{j+1}\le2\delta_G$ whenever $j\ge j_0$ and $b_{j+1}\ge B_1$, by Proposition~\ref{P:flow}(iii). Let $J_1$ be the last level with $b_j\ge B_1$. Then $J_*-J_1\le C$, $b_{J_1}\le C$, and $C^{-1}c\le n_{J_1}\le Cc$ by \ref{QU:packet}(ii). Put $f(j)=b_j/n_j^4$. So $f(j+1)/f(j)\in[50,81]$ for $j_0\le j<J_1$, $C^{-1}c^{-4}\le f(J_1)\le Cc^{-4}$, and $f(j_0)=81^{j_0}(\beta+O(1))\ell^{-4}\to0$ as $\beta\to\infty$. Use the strengths on the lift up to $J_1$. For small $c$ the last packet end before $J_1$ has $f>K^2$, since $f(J_1)>81^{s_0}K^2$. Take $l$ at the first packet end after $j_0$ with $f(l)\ge K^2$. Its preceding end is beyond $j_0$ for large $\beta$, so $f(l)\le81^{s_0}K^2$. From $50^{J_1-l}\le f(J_1)/f(l)\le81^{J_1-l}$ one gets
\[
 \frac{\log\big(c^{-4}/CK^2\big)}{\log81}\le J_1-l\le\frac{\log\big(Cc^{-4}/K^2\big)}{\log50} .
\]
So $J_1-l$ is bounded at fixed $c$ and tends to infinity as $c\to0$. Since $b_l-b_{J_1}$ lies between $\frac{\delta_G}2(J_1-l)$ and $2\delta_G(J_1-l)$, the same holds for $b_l$, and for $n_l=(b_l/f(l))^{1/4}$.
\end{proof}

Write $n=n_l$. Since the power of five is bounded and clears both shapes, the power of three in $n$ tends to infinity. Thus both grids exist through $l$. Their volumes there are $O_{x,x_0}(b_l)$, within the volume bound, which also holds at earlier levels by the drift. Let $Y^{\mathcal A}$ be the sample of $\mathcal A$ on the lattice with sides $nx_\mu$, whose links are the transports of $\mathcal A$ along the bonds. For a fixed $\rho_0\in(0,1)$ let $\mathcal Y$ be the set of all gauge transforms of fields $Y$ with $\abs{Y_b-Y^{\mathcal A}_b}<\rho_0b_l^{-1/2}$ for all bonds $b$. It is open.

\begin{lemma}\label{QU:open}
For $n\ge n(\mathcal A,K)$ all $Y\in\mathcal Y$ are quiet, their faces are at most $C_{\mathcal A}n^{-2}$, $\mathsf x_x(Y)\le C_{\mathcal A}K$ for every place $x$, and the kernel $R$ of Lemma~\ref{QU:density} has the index $2m$. It differs from $[D_l^0]_Y$ by at most $Cn^{-19/10}+C/b_l$.
\end{lemma}
\begin{proof}
The faces of $Y^{\mathcal A}$ are at most $C_{\mathcal A}n^{-2}$. Those of $Y\in\mathcal Y$ differ from them by at most $4\rho_0b_l^{-1/2}\le4n^{-2}$, as $b_l\ge n^4$. Also $n^{-2}\le9^{s_0}Kb_l^{-1/2}$. So $\mathsf x_x(Y)\le C_{\mathcal A}K$, and for large $b_l$ all places are quiet and the faces are below $v_{\rm a}$ and $\eps_1$ of \eqref{IX:gap}. The path $Y_b(t)=\exp(t\log(Y_b(Y_b^{\mathcal A})^{-1}))\,Y^{\mathcal A}_b$ stays among such fields. By Lemma~\ref{IX:path} and Proposition~\ref{P:index}(ii) $\ind D(Y)=\ind D(Y^{\mathcal A})$ is the index of the Dirac operator of $\mathcal A$, which is $2m$. The rest is Lemma~\ref{QU:density} with $v=C_{\mathcal A}n^{-2}$.
\end{proof}

\begin{proposition}[Weight of the open set]\label{QU:weight}
For $n\ge n(\mathcal A,K)$
\[
 Z_\beta(\ell x_0)^{-\abs x/\abs{x_0}}\int_{\mathcal Y}p_l(Y)\,dY\ge\big(c\,\rho_0b_l^{-1/2}\big)^{4\dim G\,\abs x\,n^4}\,e^{-Cb_ln^4},
\]
with $c,C>0$ that depend on $G$, $x$ and $x_0$ only. At fixed $c$ in Lemma~\ref{QU:window} the right side is bounded below as $\beta\to\infty$.
\end{proposition}
\begin{proof}
\emph{Upper bound for the reference cube.} Put $V=n^4\abs{x_0}$ and $b=b_l$, so $V\le b\abs{x_0}$. Use \eqref{fw:all} on this cube. The regular exponential at $Y^\natural$, with its constant, costs at most $\exp((E_l+Cb)V)$ in coefficient norm by \eqref{fw:reg}, \eqref{fw:regb}, nonnegativity of the classical action and \ref{QU:packet}(i) at one. For each partition of the clusters drop compatibility and sum \eqref{fw:Bb} over the supports. The cost is at most $\exp(V\log^5(b)/2)\prod_Zg_Z$. By \eqref{fw:comp} this product of prices is at most $e^{Vb^{-9}}$ times the ratio of the comparison densities at $Y$ and $Y^\natural$. The log ratio costs $CbV$. Indeed at fixed input move the final links one at a time along paths of bounded length. The last pin has log derivative at most $Cb_{l-1}$ per link by (K5) of \cite{Averaging}. The extra face term costs $O(V)$ and $b_{l-1}\le b+C$. Integrate the pointwise inequality against the same positive entering measure. At level zero use the bounded face costs directly.

There are at most $(1+V)^V$ partitions and $\log(1+V)+\log^5 b\le Cb$. Extract the top coefficient and integrate in normalized Haar measure. Thus
\[
 Z_\beta(\ell x_0)\le \exp((E_l+Cb)V),\qquad
 Z_\beta(\ell x_0)^{\abs x/\abs{x_0}}\le\exp((E_l+Cb)n^4\abs x).
\]

\emph{Lower bound on the torus of shape $x$.} By \ref{QU:packet}(i) $p_l(Y)\ge\exp(E_ln^4\abs x-Cb_ln^4)$ for $Y\in\mathcal Y$. The number $E_l$ is the same, and it cancels. $\mathcal Y$ contains a product of $4n^4\abs x$ balls in $G$ with the radius $\rho_0b_l^{-1/2}$. Each has Haar measure at least $(c\rho_0b_l^{-1/2})^{\dim G}$. The last claim follows from Lemma~\ref{QU:window}.
\end{proof}

\subsection{Proof of Proposition~\ref{P:quiet}}

\emph{The limit of $O$} is Proposition~\ref{QU:limit}.

\emph{Order of the constants.} Fix $\mathcal A$, then the distance $\delta$ of the points in units of the torus, then $K$. Choose the lower cutoff $n(\mathcal A,K)$ large, then $c$ small
, and finally $\beta\to\infty$. Let $l$ be the level of Lemma~\ref{QU:window}. The number of later levels is bounded at fixed $c$.

\emph{The density.} \eqref{e:quiet}, the relations for $R$, its index and its distance from the free kernel are Lemmas~\ref{QU:density} and \ref{QU:open}. The lower bound for the integral of $p_l$ is Proposition~\ref{QU:weight}.

\emph{The operators.} Let $Y\in\mathcal Y$ and $y_l=a_+(m_l)$, so $\frac12t_l\le\abs{y_l}\le2t_l$. By Lemma~\ref{QU:prod}, with $K'=C_{\mathcal A}K$ from Lemma~\ref{QU:open}, the product of $m$ operators becomes $\prod_im_l^{(x_i)}$ up to $C_Ke^{-c\delta n}\abs{y_l}^m$. For large $b_l$ one has $\mathsf x_{x_i}(Y)\le C_{\mathcal A}K\le b_l^{1/16}$. So by Proposition~\ref{MX:bilinear}(iv) each factor is $y_l(q_{Y,x_i}+\mathsf c)+E_l$ with $\abs{E_l}\le\eta_l\abs{y_l}$, $\eta_l=C\theta_l$. As $c\to0$, $b_l\to\infty$ and $n_l\to\infty$ by Lemma~\ref{QU:window}, so $\eta_l\to0$.

\emph{Size of $y_l$.} The unit for the size of $O$ is $1/z_\beta$ with $z_\beta$ as in Lemma~\ref{QU:read}. The factors in the last part of Proposition~\ref{QU:limit} differ from $z_\beta$ by bounded factors. Let $t_l'$ and $y_l'$ belong to the reference cube at the level $l$. By Lemma~\ref{QU:tori} $\abs{y_l-y_l'}\le Ce^{-cn}(\abs{y_l}+\abs{y'_l})$. So $\abs{y_l}\ge\frac12\abs{y_l'}\ge\frac14t_l'$ for large $n$ and $b_l$. The unit of the level $l$ is $1/n_l$. By Lemma~\ref{QU:window} it lies between two positive bounds as $\beta\to\infty$ at fixed $c$. So the distance of the levels $l$ and $j(h_0)$ is bounded, and by Proposition~\ref{MX:bilinear}(iii) $t_l'\ge c\,t_{j(h_0)}$. By Lemma~\ref{QU:read}(i) $z_\beta\abs{y_l}\ge\frac14z_\beta t_l'$ has a positive lower bound uniform in $\beta$. \qed

\section{First order: one packet and words of three fields}\label{S:proof-first}

To prove Proposition~\ref{P:first} we compute three-field words to first order in the coupling. We use Proposition~\ref{FO:packet} and the scale estimates of Lemma~\ref{L:scale}. The norm of a sum of stars is its cost. All levels are ends of packets of ratio $r=3^s$. Put $h=\hv$. Let $W_k$ be the part of weight $k$ of the free list, and $t_j=b_j^{-1/2}$.

\subsection{Polynomial marks to first order}

Let $\mathsf e$ be an even symbol with $\mathsf e^2=0$. On the grid $\Z^4$ let $a$ be a potential with values in $\mathfrak g$ on the positive bonds and $\psi$ a gluino variable. The links are $X=\exp(\mathsf ea)$. Let $\omega:\Z^4\to\mathfrak g$ have finite support. The gauge transformation $\exp(\mathsf e\omega)$ acts by
\begin{equation}\label{FO:gauge}
 a\mapsto a+\nabla\omega+\mathsf e\,\beta_\omega(a),\quad\psi\mapsto\psi+\mathsf e[\omega,\psi],\qquad(\nabla\omega)_b=\omega(x)-\omega(x+e_\mu),\quad b=(x,x+e_\mu),
\end{equation}
with $\beta_\omega(a)_{xy}=\frac12[\omega(x)+\omega(y),a_{xy}]-\frac12[\omega(x),\omega(y)]$. A \emph{polynomial mark} at $x$ is $F=F_0+\mathsf eF_1$ with $F_0,F_1$ polynomials of bounded degree in $(a,\psi)$. We require invariance under \eqref{FO:gauge} and constant rotations by $G$. Its norm $\norm{F}_x$ sums the absolute coefficients of both polynomials with weight $e^{\mu T_{\{x\}}(S)}$ for a monomial reading $S$. Here $T_A(S)$ is the least length of a graph joining every point of $S$ to a point of $A$.

At several places $A$ a polynomial mark has a given presentation
\[
 P=\sum_\nu\prod_{x\in A}F_{\nu x},\qquad
 \norm P=\sum_\nu\prod_{x\in A}\norm{F_{\nu x}}_x
\]
with a separately invariant polynomial mark at each place, allowing the unit. Fix the order of the places and use exterior signs. This cost bounds the coefficient norm with weight $e^{\mu T_A(S)}$ by taking the union of the graphs. Bound the total degree of each product before truncation. Choose the growths $\mathsf g_x$ in \eqref{e:mark-quiet} sufficiently large for this bound as in Proposition~\ref{in:first}. We retain the factors for all lifts and estimates. Only in formal calculations do we multiply out modulo $\mathsf e^2$.

\emph{The rooted part.} Let $A=\{x\}$. Let $\omega_a(v)$ be the sum of $a$ along the coordinate path from $x$ to $v$ with the sign for which $\mathsf T_xa=a+\nabla\omega_a$ vanishes on the tree of these paths. $\mathsf T_xa$ is a linear function of the curl of $a$. The transformation with $\omega_a$ gives
\begin{equation}\label{FO:root}
 F_1(a,\psi)=F_1^{\rm rt}(\mathsf T_xa,\psi)+\delta_xF_0 ,
\end{equation}
where $F_1^{\rm rt}$ is the value of $F_1$ in the tree gauge and $\delta_xF_0$ is the derivative of $F_0$ along $\psi\mapsto[\omega_a,\psi]$ and $a\mapsto\beta'(a,a)$ with a bilinear $\beta'$. At $F_0$ the same transformation shows $F_0(a,\psi)=F_0(\mathsf T_xa,\psi)$.

\emph{The lift.} For a quiet link field let $a$ be $t_j^{-1}$ times the logarithm of the links in the tree gauge at $x$, cut off smoothly where the links leave the domain of the logarithm. Keep complete monomials and their paths within the radius of Lemma~\ref{in:readback}. Then $[F]_j$ is the mark of level $j$ with the multiplier $F_0+t_jF_1^{\rm rt}$ at this $a$ and the transported $\lambda$, and with the rough part zero. For $P$ take the sum of the stars of the individual lifts. By Lemma~\ref{in:readback} their cost is at most $C\norm P$.

\emph{Rows.} For a polynomial mark at one place let $\mathsf c(F)\in\mathsf E_k[\mathsf e]$ be the row \eqref{e:mark-row} for the cap $k$ of $F_0+\mathsf eF_1^{\rm rt}$, as a polynomial in $(\mathsf a,\lambda)$, with the limit of the free laws $\mu_j$. It reads $F$ on polynomial backgrounds that solve the free equations up to sources. The elements of $\mathsf I_k$ vanish on backgrounds without source. Let $f=(g,A)$ be a spinor and a potential on $\R^4$ that solve the free equations near $0$. Put $\psi_v=\epsilon^{3/2}\bar g(\epsilon v)$ and $a_b=\epsilon\bar A_b$, with the means of \ref{FO:packet}(i) over cells of side $\epsilon$. Write $Q=\sum_d :Q_d:$ in the limiting free law, with $Q_d$ homogeneous of degree $d$ in $\mathsf T_0a,\psi$ and weights of the parity of $k$. Denote by $Q_{\rm ext}(f)$ the sum of the $Q_d$ on the samples. This is the mean of $Q$ after shifting the free variables by those samples. Then
\begin{equation}\label{FO:taylor}
 \mathsf c(Q)\in\mathsf I_k\quad\Longrightarrow\quad\abs{Q_{\rm ext}(f)}\le C\norm Q\,\epsilon^{k+1}\sum_{d=0}^{\deg Q}\norm f^d,
\end{equation}
with a norm $\norm f$ of finitely many derivatives of $g$ and of the curl of $A$ near $0$ and polynomial bounds further away.
Indeed the Wick subtractions cancel every internal pair. On source-free Taylor polynomials the symbols in \eqref{in:sample} reduce to the cell and segment means. Thus all coefficients through weight $k$ vanish, separately in each degree by scaling $f$. At radius $l$ with $\epsilon(2+l)$ small the Taylor remainder costs $\epsilon^{k+1}$ times a fixed power of $1+l$, by parity. The tree projection uses only sums of curls in this box. The exponential coefficient weight pays this power and the polynomial growth on the remaining tail. Wick ordering costs a bounded factor by Lemma~\ref{in:zero}. The same estimate holds by polarization in each degree, taking exterior coefficients for odd arguments.

\subsection{The input on one packet}

Let $n_j$ be the shortest side of the torus at the level $j$.

\begin{proposition}[First order of one packet]\label{FO:packet}
Let $r$ be large, $b_j\ge B_*(r)$ and $n_j\ge n_*(r)$. There are $\delta_1,c_1,c>0$ with the following properties.
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{(Free limit.)} After many steps the quadratic part of the density is that of the grid variables
\[
 \psi_x=\int_{x+[-\frac12,\frac12]^4}(\lambda,\bl)(z)\,dz+\xi_x,\qquad a_b=\bar A_b+\zeta_b .
\]
Here $(\lambda,\bl,A)$ are the free fields on $\R^4$, and $\bar A_b$ is a mean of integrals of $A$ over lines from the cell of $x$ to that of $x+e_\mu$. $\xi$ and $\zeta$ are Gaussian, independent of the free fields, with covariances of finite range. Write $\frac12\psi^{\mathsf T}CD\psi$ and $\frac12\ang a{Ha}$ for the quadratic forms. The normalization of $\lambda$ is such that $D(p)=i\gamma\!\cdot\!p+O(p^2)$. The potential $a$ is taken modulo gradients, and the fields are the spinor and the curl. The conditional means of these fields and their derivatives at a centre, given the grid variables, have exponentially decaying coefficients, and the conditional covariance of two such fields at distinct centres decays exponentially in their distance.
\item \emph{(Weight.)} To first order the density of a level is $e^{-\frac12\ang a{Ha}-\frac12\psi^{\mathsf T}CD\psi-\mathsf e(\mathsf U+\mathsf V)}$, $\mathsf V=\frac12\psi^{\mathsf T}CD'[a]\psi$, where $\mathsf U$ is a cubic form in $a$, and $D'[a]$ is linear in $a$ with
\begin{equation}\label{FO:cov}
 D'[\nabla\omega]=[\omega,D],\qquad\Gamma D_a+D_a\Gamma=D_a\Gamma D_a,\quad D_a=D+\mathsf eD'[a],
\end{equation}
and $\abs{D'_b(v,v')}\le Ce^{-c(\abs{v-v'}+\abs{v-b})}$ for the coefficient of $a_b$. The kernels of a packet have the same form, with cubic parts $\mathsf U^{\rm pin}(a,y)$, $\mathsf V^{\rm pin}(a,y,\psi,\chi)$. They are normalized in the coarse variables $(y,\chi)$. At every $a,y,\psi$ the Gaussian mean of $\mathsf V^{\rm pin}$ over $\chi$ is zero. Let $\mathsf M$ be the conditional mean of $(a,\psi)$ given $(y,\chi)$ under the quadratic forms, and $\mathsf U_*,\mathsf V_*$ the sums with the pins. The packet reproduces the weight. Thus $\mathsf M(\mathsf U_*+\mathsf V_*)$ is $\mathsf U'(y)+\frac12\chi^{\mathsf T}CD'[y]\chi$ with a cubic form $\mathsf U'$. Put
\begin{equation}\label{FO:T}
 \mathsf T P=\mathsf MP_0+\mathsf e\big(\mathsf MP_1-\mathsf M(P_0(\mathsf U_*+\mathsf V_*))+\mathsf M(P_0)\,\mathsf M(\mathsf U_*+\mathsf V_*)\big).
\end{equation}
\item \emph{(Comparison.)} Put $\varsigma_j=t_j^{1+\delta_1}+3^{-c_1j}+e^{-cn_j}$. For polynomial marks $P$ at a set of at most three places and $j=i+s$, apply the partition formula of Proposition~\ref{in:first} to each product. Lift each connected factor at its first place. Then
\[
 \norm{\mathcal T[P]_i-[\mathsf TP]_j}\le C_r\,\varsigma_j\norm P .
\]
If $P$ is at one place, then $\mathsf c_j([P]_j)$ differs from $\mathsf c(P)|_{\mathsf e=t_j}$ by at most $C\varsigma_j\norm P$.
\end{enumerate}
\end{proposition}

This is proved in Section~\ref{in:free} for (i), and in Lemmas~\ref{in:box}, \ref{in:vertex} and Proposition~\ref{in:first} for (ii) and (iii).

The main term in Lemma~\ref{FO:true} below has size $t_i$. The exponent $1+\delta_1$ in (iii) makes the error smaller than this term, also after multiplication with a small power of $b_i$.

\emph{Order zero.} By Lemma~\ref{in:zero} one has for singletons $F$ without $\mathsf e$
\begin{equation}\label{FO:zero}
\begin{gathered}
 \norm{\mathsf MF-k(F)}\le Cr^{-3+\eps}\norm F,\qquad\mathsf c(\mathsf MF)=\mathsf C_0\,\mathsf c(F),\\
 \norm{\mathsf MF-\mathsf S\,\mathsf c(\mathsf MF)}\le Cr^{-(k+1-\eps)}\norm F,\qquad\norm{\mathsf S}\le Cr^\eps,
\end{gathered}
\end{equation}
where $k(F)$ is a number, the place is arbitrary in the first bound and at the centre of its cell in the others, $\mathsf C_0=(1+N)r^{-w}$ on $\mathsf E_k$, $\mathsf C_0$ preserves $\mathsf I_k$, and $\norm{\mathsf C_0^{-1}}\le Cr^{k+\eps}$. Here $0<\eps<\frac1{10}$, and we write $\eps$ also for fixed multiples of $\eps$.

\subsection{The lists to first order}

Let $\mathbf H_j$ be the carried list of Lemma~\ref{L:sc-list} for the cap $k$: marks $\mathbf H_j(y)$ of norm at most $2r^\eps\abs y$, linear in $y\in\mathsf E_k$, with $\mathsf c_j\mathbf H_j=1$ and $\mathcal T\mathbf H_i=\mathbf H_j\mathsf A_i$. They belong to combinations of the lattice fields $W_i$ of Proposition~\ref{P:fields}(f). A place of level $i$ is the centre of its cells at all levels before $i$.

\begin{lemma}\label{FO:list}
Let $3\le k\le3h$, and let $r$ be large.
\begin{enumerate}[label=(\roman*),nosep]
\item There is exactly one linear map $\mathsf w=\mathsf w_0+\mathsf e\mathsf w_1$ from $\mathsf E_k$ to polynomial marks with $\mathsf c\,\mathsf w=1$ and $\mathsf T\mathsf w=\mathsf w\,\mathsf C$ with some $\mathsf C\in\operatorname{End}(\mathsf E_k)[\mathsf e]$. Let $E$ be a space of finite dimension and $\mathsf v$ a linear map from $E$ to polynomial marks with $\mathsf T\mathsf v=\mathsf v\,\mathsf C'$, $\norm{\mathsf C_0'^{-1}}\le Cr^{k+\eps}$. Then $\mathsf v=\mathsf w\,\mathsf c(\mathsf v)$.
\item For $a\in\cV_k^{\Free}$ let $\mathsf v_0(a)$ be the conditional mean of the Wick ordered free field $a(0)$ given the grid variables. Then $a\mapsto\mathsf c(\mathsf v_0(a))$ identifies $\cV_k^{\Free}$ with a complement of $\mathsf I_k$ in $\mathsf E_k$. With this identification $\mathsf w_0=\mathsf v_0$ on $\cV_k^{\Free}$, and $\mathsf C_0=r^{-k'}$ on $W_{k'}$.
\item $\norm{\mathbf H_j-[\mathsf w]_j}\le C_r\big(t_j^{1+\delta_1}+e^{-cn_j}+2^{-c_2j}\big)$ with $c_2=c_2(r)>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Uniqueness.} Let $\mathsf w$ be a map as in the first sentence of (i) and $F=\mathsf v-\mathsf w\,\mathsf c(\mathsf v)$. So $\mathsf c(F)=0$ and $\mathsf TF-\mathsf w\,\mathsf c(\mathsf TF)=\mathsf v\mathsf C'-\mathsf w\,\mathsf c(\mathsf v)\mathsf C'=F\mathsf C'$, because $\mathsf T\mathsf w=\mathsf w\,\mathsf c(\mathsf T\mathsf w)$. At order zero $\mathsf c(\mathsf MF_0)=0$ by \eqref{FO:zero}. So $\norm{F_0\mathsf C_0'}=\norm{\mathsf MF_0}\le Cr^{-(k+1-\eps)}\norm{F_0}$, and $\norm{F_0}\le Cr^{-1+2\eps}\norm{F_0}$. For large $r$ this gives $F_0=0$. Then $F=\mathsf eF_1$, where $F_1$ is invariant under $a\mapsto a+\nabla\omega$, $F_1=F_1^{\rm rt}$, and the same argument gives $F_1=0$.

\emph{Existence.} For maps with $\mathsf c\,\mathsf w=1$ put $\Phi(\mathsf w)=\mathsf T\mathsf w\;\mathsf c(\mathsf T\mathsf w)^{-1}$. At order zero $\mathsf c(\mathsf M\mathsf w)=\mathsf C_0$, and two such maps satisfy $\mathsf c(\mathsf w-\mathsf w')=0$. So
\begin{equation}\label{FO:phi}
 \norm{\Phi(\mathsf w)-\Phi(\mathsf w')}=\norm{\mathsf M(\mathsf w-\mathsf w')\,\mathsf C_0^{-1}}\le Cr^{-1+2\eps}\norm{\mathsf w-\mathsf w'} .
\end{equation}
This is a contraction, and it has a fixed point $\mathsf w_0$. Lift $\mathsf w_0$ to polynomial marks by gauge covariance, as in \eqref{FO:root}. Two maps over $\mathsf w_0$ with $\mathsf c=1$ differ by $\mathsf eF$ with $\mathsf c(F)=0$, and \eqref{FO:phi} holds for $F$. So there is a fixed point $\mathsf w$ over $\mathsf w_0$.

(ii) Conditional means are consistent, and a change of the unit of length by $r$ multiplies $a\in W_{k'}$ by $r^{-k'}$. So $\mathsf M\mathsf v_0=\mathsf v_0r^{-k'}$ on $W_{k'}$. On a background without source $\mathsf v_0(a)$ has the value $a$. So $\mathsf c\mathsf v_0$ followed by the restriction $\mathsf E_k\to\cV_k^{\Free}$ is the identity. This is the first claim, and the others follow from the uniqueness at order zero.

(iii) Put $E_j=\mathbf H_j-[\mathsf w]_j$. By \ref{FO:packet}(iii) $\mathsf c_i(E_i)=O(C\varsigma_i)$ and $\mathcal T\mathbf H_i=[\mathsf w]_j\,\mathsf C(t_i)+\mathcal TE_i+O(C_r\varsigma_i)$. Here $t_i$ may be replaced by $t_j$, as $\abs{t_i-t_j}\le C_rt_j^3$. By \eqref{e:fl-row}
\[
 \abs{\mathsf c_j(\mathcal TE_i)}\le C_r\varsigma_i+\tau_i\norm{E_i},\qquad\norm{\mathcal TE_i}\le\big(r^{-(k+1-\eps)}+r^\eps\tau_i\big)\norm{E_i}+C_r\varsigma_i .
\]
Hence $\mathsf A_i=\mathsf c_j(\mathcal T\mathbf H_i)=\mathsf C(t_j)+O(C_r\varsigma_i+\tau_i\norm{E_i})$. Multiply $\mathcal T\mathbf H_i$ with $\mathsf A_i^{-1}$, which is at most $Cr^{k+\eps}$:
\[
 \norm{E_j}\le C\big(r^{-1+2\eps}+C_r\tau_i\big)\norm{E_i}+C_r\varsigma_i\le\tfrac12\norm{E_i}+C_r\varsigma_i ,
\]
for large $r$ and then large $b_j$, $n_j$. $\norm{E_0}$ is bounded. Since $t_i\le t_j$ and $n_i\ge n_j$ for $i\le j$, the sum over the packets gives the claim.
\end{proof}

\emph{Charges.} For a polynomial mark $F$ let $U_\alpha F=\mathcal R^\alpha(\mathsf GF)/\mathcal R^\alpha\mathsf G$, with $\mathsf G=e^{-\frac12\psi^{\mathsf T}CD_a\psi}$ and $1$ in place of $a_j$ in $\mathcal R_j^\alpha$. By \eqref{FO:cov} and Lemma~\ref{MX:rot} $\mathcal R^\alpha\mathsf G$ is a number times $\mathsf G$, and $U_\alpha$ maps polynomial marks to such marks. $(U_\alpha)$ is a group with $U_{2\pi}=1$. It commutes with $\mathsf T$, since $\mathcal R^\alpha$ passes through an averaging step at fixed links by Lemma~\ref{CH:L5}.

\begin{lemma}\label{FO:charge}
For $a\in\cV_k^{\Free}$ let $\mathsf q\in\Z$ be the number of letters $\lambda$ in $a$ minus the number of letters $\bl$. There is a linear map $\sigma:\cV_k^{\Free}\to\mathsf E_k$ such that $\mathsf w'(a)=\mathsf w(a+\mathsf e\sigma a)$ satisfies $U_\alpha\mathsf w'(a)=e^{i\alpha\mathsf q}\,\mathsf w'(a)$ for all $\alpha$.
\end{lemma}
\begin{proof}
$\mathsf T(U_\alpha\mathsf w)=(U_\alpha\mathsf w)\mathsf C$. So $U_\alpha\mathsf w=\mathsf w\,g_\alpha$ with $g_\alpha=\mathsf c(U_\alpha\mathsf w)$, by Lemma~\ref{FO:list}(i). At $\mathsf e=0$ one has $g_\alpha a=e^{i\alpha\mathsf q}a$ for $a\in\cV_k^{\Free}$, since $\mathsf w_0(a)$ is the conditional mean of a field of charge $\mathsf q$. Put $\mathsf w'(a)=\frac1{2\pi}\int_0^{2\pi}e^{-i\alpha\mathsf q}\,U_\alpha\mathsf w(a)\,d\alpha=\mathsf w\big(\frac1{2\pi}\int_0^{2\pi}e^{-i\alpha\mathsf q}g_\alpha a\,d\alpha\big)$. The argument of $\mathsf w$ is $a+\mathsf e\sigma a$. The group law gives the claim.
\end{proof}

\subsection{The mean of a word to first order}

Let $\E_\psi$ and $\E_a$ be the means for the quadratic forms $D$ and $H$. $\E_a$ is defined on polynomials that are invariant under $a\mapsto a+\nabla\omega$. For a polynomial mark $P$ at a finite set with
\begin{equation}\label{FO:null}
 \E_\psi P_0(a,\psi)=0\quad\text{for every }a
\end{equation}
put
\begin{equation}\label{FO:R}
 \mathcal Z_P(a)=\E_\psi P_1-\Cov_\psi(P_0,\mathsf V)(a),\qquad\mathsf Z^1(P)=\E_a\,\mathcal Z_P .
\end{equation}
So $\mathsf e\,\mathcal Z_P(a)$ is the mean of $P(a,\cdot)$ in the Gaussian law with the kernel $D_a=D+\mathsf eD'[a]$.

\begin{lemma}\label{FO:S}
(i) $\mathcal Z_P(a+\nabla\omega)=\mathcal Z_P(a)$. So $\mathsf Z^1(P)$ is defined, and $\abs{\mathsf Z^1(P)}\le C\norm P$. (ii) $\mathsf TP$ satisfies \eqref{FO:null}, and $\mathsf Z^1(\mathsf TP)=\mathsf Z^1(P)$.
\end{lemma}
\begin{proof}
(i) Let $\E^{D_a}_\psi$ be the mean with the kernel $D_a$. By \eqref{FO:cov} $D_{a+\nabla\omega}=(1+\mathsf e\,\ad\omega)D_a(1-\mathsf e\,\ad\omega)$. So the invariance of $P$ under \eqref{FO:gauge} gives $\E_\psi^{D_{a'}}P(a',\cdot)=\E_\psi^{D_a}P(a,\cdot)$ for $a'=a+\nabla\omega+\mathsf e\beta_\omega(a)$. The term of first order is $\mathcal Z_P(a+\nabla\omega)+\partial_a(\E_\psi P_0)\cdot\beta_\omega(a)=\mathcal Z_P(a)$, and the second summand vanishes by \eqref{FO:null}.

\emph{Bound.} By \ref{FO:packet}(i) the covariance $\E\psi_x\psi_{x'}^{\mathsf T}$ is at most $C(1+\abs{x-x'})^{-3}$, so its rows are bounded in $\ell^2$. In $\Cov_\psi(P_0,\mathsf V)$ both legs of $\mathsf V$ are joined to legs of $P_0$. By \ref{FO:packet}(ii) and Schur's test the coefficients of $a_b$ have a bounded sum over $b$. The covariance of two curls or of a curl with a potential in a fixed gauge is bounded too. So each pairing is at most $C\norm P$.

(ii) Put $Q=\mathsf TP$. The joint quadratic form of $(\psi,\chi)$ does not depend on the links. So for fixed $a,y$ the mean over $\psi$ given $\chi$ and then over $\chi$ is $\E_\psi$. Hence $\E_\chi Q_0(y,\chi)$ is the conditional mean $\E_{a|y}\E_\psi P_0=0$. Take $\E_\chi$ of the coefficient of $\mathsf e$ in \eqref{FO:T}.

\emph{$\mathsf U_*$.} It contains no spinor. So $\E_\chi\mathsf M(P_0\mathsf U_*)=\E_{a|y}(\mathsf U_*\E_\psi P_0)=0$ and $\E_\chi\big(\mathsf M(P_0)\mathsf M(\mathsf U_*)\big)=\mathsf M(\mathsf U_*)\,\E_\chi Q_0=0$.

\emph{$\mathsf V_*$.} By \ref{FO:packet}(ii) $\mathsf M(\mathsf V_*)=\frac12\chi^{\mathsf T}CD'[y]\chi$ up to a function of $y$ alone. So $\E_\chi(\mathsf M(P_0)\mathsf M(\mathsf V_*))=\Cov_\chi(Q_0,\frac12\chi^{\mathsf T}CD'[y]\chi)$, since $\E_\chi Q_0=0$. In $\E_\chi\mathsf M(P_0\mathsf V_*)$ integrate over $\chi$ first, at fixed $a,y,\psi$. The spin pin cubic has mean zero there. Thus $\E_\chi\mathsf M(P_0\mathsf V_*)=\E_{a|y}\E_\psi(P_0\mathsf V)=\E_{a|y}\Cov_\psi(P_0,\mathsf V)$.

Together $\mathcal Z_Q(y)=\E_{a|y}\mathcal Z_P(a)$. Take the mean over $y$. Gaussian means of invariant polynomials are consistent, since the quadratic form of $y$ is that of the marginal law.
\end{proof}

The cubic form $\mathsf U$ of the gauge field does not contribute, because the spinors are integrated first.

\begin{lemma}\label{FO:true}
Let $P$ have a presentation of cost $\norm P\le1$ on at most three places of level $i$. Let $\eta=\eta_0+\mathsf e\eta_1$ be a separately lifted polynomial mark in $a$ at one of these places, such that $P^\circ=P-\eta$ satisfies \eqref{FO:null}. Let $\mathbf F$ be a sum of stars at these places with $\norm{\mathbf F-[P]_i}\le\delta$. Let $b_i\ge B_*(r)$, and let $C_r\log\frac1{t_i}$ packets follow with $b_j\ge\frac12b_i$ and $n_j\ge b_i$. Then the mean of $\mathbf F$ on the reference cube is
\[
 t_i\,\mathsf Z^1(P^\circ)+O\big(C_r(t_i^{1+\delta_1/2}+3^{-c_1i}+\delta+\norm\eta)\big) .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{L:sc-transport}(i) and \eqref{e:last} with $a=1$ the reference mean of $\mathbf F-[P]_i+[\eta]_i$ costs at most $C(\delta+\norm\eta)$. Apply Corollary~\ref{in:iteration} to the remaining $[P]_i-[\eta]_i$.
\end{proof}

\subsection{Three fields}\label{S:fo-three}

Use the sequence of $\beta\to\infty$ in Lemma~\ref{L:scale}(v). So $\ell$ is a power of $3$ times a fixed number $5^p$, and levels have the units $u_i=3^i/\ell$. Let $\vp\in3^{-\mathbb N}$ tend to zero, and let $b(\vp)$ be the limit, along a subsequence, of $b_j$ at the last level with $u_j\le\vp$. So $b(\vp)\to\infty$ for $\vp\to0$. Fix a small $c_0>0$. Let
\begin{equation}\label{FO:eps}
 \epsilon=\max\big\{\epsilon'\le b(\vp)^{-c_0}:\ \epsilon'\vp=u_i\text{ at the end of a packet}\big\},\qquad u_i=\epsilon\vp,\qquad t_\vp=\lim_{\beta\to\infty}t_i .
\end{equation}
So $\epsilon\ge r^{-1}b(\vp)^{-c_0}$, and $\epsilon$ does not depend on $\beta$. By Proposition~\ref{P:flow}(iii) $t_\vp=b(\vp)^{-1/2}(1+o(1))$. Given a number $K$, we take $c_0$ so small that $\epsilon^{-K}\le Ct_\vp^{-\delta_1/4}$. For small $\vp$ the number $\epsilon^{-1}$ is an integer, so $e_0\in\epsilon\Z^4$.

Put $\Psi_\vp1=1$. For $a\in W_k$, $3\le k\le3h$, let $\mathsf G_\beta(a)$ be the combination of the $W_i$, $i\in\mathsf E_k$, that has the mark $\epsilon^{-k}\,\mathbf H_i(a+t_\vp\sigma a)$ at the level $i$, for the cap $k$.

\begin{lemma}\label{FO:frame}
Along a subsequence of $\beta\to\infty$ the words of $\mathsf G_\beta(a)$ converge to those of a field $\Psi_\vp a\in\cV_k$. The linear map $\Psi_\vp$ sends $\cV_d^{\Free}$ to $\cV_d$ for each $d\le3h$, and $\Psi_\vp^{-1}\varphi_\vp\to1$ as $\vp\to0$.
\end{lemma}
\begin{proof}
Let $j$ be the level of Lemma~\ref{L:scale}(v) for the distance $\vp$, so $u_j=\vp/n(\vp)$, where $n(\vp)$ grows so slowly that $j\ge i$. Let $p$ be the number of packets from $i$ to $j$, so $r^p=1/(\epsilon n(\vp))$. At the level $j$ the mark of $\mathsf G_\beta(a)$ is $\epsilon^{-k}\mathbf H_j\mathsf A(a+t_\vp\sigma a)$ with the product $\mathsf A$ of the $\mathsf A_{i'}$. By the proof of Lemma~\ref{FO:list}(iii) $\mathsf A_{i'}=\mathsf C_0+O(C_r(t_\vp+3^{-c_2'i}+e^{-cn_j}))$, and for $\beta\to\infty$ the last two terms are less than $t_\vp$ if $\vp$ is small. $\mathsf C_0$ is $r^{-k}$ on $a$, and its powers are bounded. So
\[
 \epsilon^{-k}\mathsf A(a+t_\vp\sigma a)=n(\vp)^ka+O\big(C_r(1+p)\,\epsilon^{-k}t_\vp\big) .
\]
With $c_0$ small the error is $o(1)$. After multiplication with $n(\vp)^{-w}$ the row for the cap $k$ is $a+o(1)$. The mark has norm at most $C_rn(\vp)^k$. So by Theorem~\ref{T:insert}(vii) its rows of weight larger than $k$ are, after the same scaling, at most $C_rn(\vp)^{-1/2}$. Hence the class of the row modulo the divergences is $a+o(1)$.

Modulo divergences $\mathsf G_\beta(a)=\mathsf C_\beta B_\beta$ with $B_\beta\in\cV_k$. By \eqref{e:sc-row} $\mathsf R_\vp B_\beta=a+o(1)$. So $B_\beta$ is bounded. Let $\Psi_\vp a$ be a limit point. Then $\mathsf R_\vp\Psi_\vp\to1$. Use $\mathsf R_\vp\varphi_\vp\to1$ from \eqref{e:fr-Rphi}.
\end{proof}

Let $\mathsf j\in W_{7/2}$ and $u\in\cV_{3h-1/2}^{\Free}$ be odd, and let $\tau\in W_{3h}$ be an invariant left scalar of $2h$ fields $\bl$ without derivatives. For $y\in\epsilon\Z^4$ with $\frac14\le\abs y\le\frac13$ consider on the grid of level $i$ the polynomial mark
\[
 P=\mathsf w'(\mathsf j)(y/\epsilon)\;\mathsf w'(u)(0)\;\mathsf w'(\tau)(e_0/\epsilon).
\]

\begin{proposition}\label{FO:three}
Let $\mathsf j$, $u$ have the weights $\frac72$, $k_u$ and the charges $\mathsf q_{\mathsf j}$, $\mathsf q_u$ of Lemma~\ref{FO:charge}. Uniformly in $y\in\epsilon\Z^4$ with $\frac14\le\abs y\le\frac13$
\[
 \Word\big((\Psi_\vp\mathsf j)(\vp y)\,(\Psi_\vp u)(0)\,(\Psi_\vp\tau)(\vp e_0)\big)=t_\vp\,\epsilon^{-\frac72-k_u-3h}\,\mathsf Z^1(P^\circ)+O(t_\vp^{1+\delta_1/4}),
\]
with $P^\circ=P-\eta$ as in Lemma~\ref{FO:true} and $\norm\eta\le Ce^{-c/\epsilon}$. The first term is $O(e^{-c/\epsilon})$ unless $\mathsf q_{\mathsf j}=1$ and $\mathsf q_u=2h-1$. In this case $u$ consists of $2h-1$ letters $\lambda$ and at most one derivative.
\end{proposition}
\begin{proof}
\emph{\eqref{FO:null}.} Two letters of different factors of $P_0$ are conditional means. Their covariance is that of the free fields up to the conditional covariance, which is $O(e^{-c/\epsilon})$. Free pairs join $\lambda$ with $\bl$ only. So up to $O(e^{-c/\epsilon})$ the $2h$ letters $\bl$ of $\tau$ are paired with letters $\lambda$ of $\mathsf j$ and $u$. An odd element of $W_{7/2}$ has one curvature and one gluino, and $u$ has at most $2h-1$ letters $\lambda$, by its weight. So $\mathsf j$ contains one $\lambda$ and $u$ contains $2h-1$. This leaves the weight $1$ and no curvature in $u$. Hence $\E_\psi P_0(a)$ is linear in $a$, up to $O(e^{-c/\epsilon})$, with the curl of $\mathsf j$ as its only potential. Its coefficients are vectors in $\mathfrak g$ that are invariant under $G$, so they vanish. Put $f=\E_\psi P_0$ and $\eta=f+\mathsf e\,\delta_xf$ with the first place $x$ as root, as in \eqref{FO:root}. This is the first order expansion of $f$ in the tree gauge, hence invariant. The pair estimate gives $Ce^{-c/\epsilon}$ for $f$ with the forest weight. Joining the three roots to $x$ costs length at most $C/\epsilon$. At a sufficiently small fixed positive rate the exponential bound therefore holds at $x$, with $c$ reduced. A further reduction pays the powers of the path lengths in $\delta_x f$.

\emph{The word.} It is the limit of the lattice words of $\mathsf G_\beta(\mathsf j)$, $\mathsf G_\beta(u)$, $\mathsf G_\beta(\tau)$ at the places $y/\epsilon$, $0$, $e_0/\epsilon$ of the level $i$. By Proposition~\ref{P:fields}(f) the product is a star up to joined marks at the level of the mesh. By Lemma~\ref{L:sc-list} the single marks at the units $u_i/v$, $v\ge1$, have norm at most $C\epsilon^{-3h}v^{3h+1}$. The distances are at least $\frac14\vp=u_i/4\epsilon$. So by Lemma~\ref{L:sc-transport}(ii) the joined terms cost at most $Ce^{-c/\epsilon}$ at the level $i$, and the rest is the star $\mathbf F$ of the three marks $\epsilon^{-k}\mathbf H_i(a+t_\vp\sigma a)$, $a\in\{\mathsf j,u,\tau\}$. By Lemma~\ref{FO:list}(iii) it differs from $\epsilon^{-\frac72-k_u-3h}[P]_i$ by stars of cost at most
\[
 C_r\,\epsilon^{-\frac72-k_u-3h}\big(t_i^{1+\delta_1}+\abs{t_i-t_\vp}+2^{-c_2i}+e^{-cn_i}\big) .
\]
Remove the common scaling. Normalize by a fixed positive upper bound for the product cost. Use Lemma~\ref{FO:true} and let $\beta\to\infty$, so $i\to\infty$. Here $n_i\ge1/(\epsilon\vp)$, and $b_j$ grows like $\log\frac1{u_j}$. So $C_r\log\frac1{t_i}$ packets with $b_j\ge\frac12b_i$ and $n_j\ge b_i$ follow if $\vp$ is small, and $e^{-cn_i}\le t_\vp^2$. The powers of $\epsilon^{-1}$ cost $Ct_\vp^{-\delta_1/4}$. Since $e^{-c/\epsilon}\le\exp(-cb(\vp)^{c_0})$, it is smaller than every power of $t_\vp$.

\emph{Charges.} The first variation of the mean of $P$ in the Gaussian law of $D_a$ differs from $\mathcal Z_{P^\circ}$ by $\eta_1$. Since $\int\mathcal R^\alpha f\,d\psi=\int f\,d\psi$ by Lemma~\ref{CH:L2}, this mean does not change if $P$ is replaced by $U_\alpha P$. By \eqref{MX:cov} the noise in $U_\alpha$ has an exponentially decaying covariance. So $U_\alpha P$ is the product of the three rotated factors up to $O(e^{-c/\epsilon})$, and this product is $e^{i\alpha(\mathsf q_{\mathsf j}+\mathsf q_u-2h)}P$. If the exponent is not zero, $\mathsf Z^1(P^\circ)=O(e^{-c/\epsilon})$. Now $\mathsf q_{\mathsf j}\le1$, and $\mathsf q_u\le2h-1$ with equality only if $u$ has $2h-1$ letters $\lambda$ and none $\bl$. The rest of its weight is at most $1$.
\end{proof}

\section{First order: the value}\label{S:first-value}

We keep the notation of Section~\ref{S:proof-first}. The first lemma evaluates a flux by Gaussian integration. The rest compares the sum on the grid with it.

\subsection{The potential of the smeared current}

Let $\Xi$ be the Grassmann algebra with the generators $\theta^{c\dot\alpha}$, where $c$ runs over an orthonormal basis of $\mathfrak g$. Let $\mathcal G$ be the fundamental solution of the Weyl equation in $\R^4$, $\slashed\partial\,\mathcal G=\delta$, and
\begin{equation}\label{FV:Lambda}
 \Lambda(x)=\mathcal G(x-e_0)\,\theta ,\qquad \Lambda^c_\alpha(x)\in\Xi .
\end{equation}
$\Lambda$ solves the Weyl equation off $e_0$ and is odd. For $\tau$ as in Section~\ref{S:fo-three} there is a linear form $\widehat\tau$ on the part of $\Xi$ of degree $2h$ with
\begin{equation}\label{FV:tau}
 \Free\big(\ell_1\ell_2\cdots\ell_{2h}\,\tau(e_0)\big)=\widehat\tau\big(\Lambda[\ell_1]\Lambda[\ell_2]\cdots\Lambda[\ell_{2h}]\big)
\end{equation}
for letters $\ell_i$ that are components of $\lambda$ or its derivatives at points other than $e_0$. Here $\Lambda[\ell]$ is the same component of $\Lambda$. For a polynomial $A$ in the letters at $0$ write $A(\Lambda)$ for its value at $\Lambda$. For $\mathfrak g$-valued elements put $[v,w]^a=f_{abc}v^bw^c$ with the structure constants.

Let $\bar\rho\in C_c^\infty((\frac14,\frac13))$ with $\int\bar\rho=1$, and $\chi(x)=\int_{\abs x}^\infty\bar\rho$. So $\chi=1$ for $\abs x\le\frac14$ and $\chi=0$ for $\abs x\ge\frac13$. Let $\mathsf j_0=\bF_{\dot\alpha\dot\beta}\lambda_\alpha$ be the free current of $\Ybar_{\dot\beta}$, $n$ the radial unit vector, and for potentials $A$ on $\R^4$
\[
 \mathsf J(A)=\int\bar\rho(\abs y)\,n^{\alpha\dot\alpha}(y)\,\bF^c_{\dot\alpha-}(A)(y)\,\Lambda^c_\alpha(y)\,dy .
\]

\begin{lemma}\label{FV:pot}
For the free gauge field there are a number $c'\ne0$ and an odd function $\omega$ with values in $\mathfrak g\otimes\Xi$, smooth and $O(\abs x^{-3})$ at infinity, with
\begin{equation}\label{FV:a}
 \mathfrak a_{\gamma\dot\gamma}(x):=\E\big[A_{\gamma\dot\gamma}(x)\,\mathsf J(A)\big]=c'\,\chi(x)\,e_{\dot\gamma-}\Lambda_\gamma(x)+\partial_{\gamma\dot\gamma}\omega(x)
\end{equation}
up to the choice of the gauge for $A$.
\end{lemma}
\begin{proof}
Let $\mathsf D v_{\dot\alpha\dot\beta}=\partial^\gamma{}_{(\dot\alpha}v_{\gamma\dot\beta)}$ be the half $\bF$ of the curl of a one-form $v$. For one-forms with compact support $\int dv\wedge dv'=0$. So both halves of the curl have the same quadratic form, and $\mathsf D^*\mathsf D=\kappa_1(-\Delta)\Pi_\perp$ with $\kappa_1>0$ and the projection $\Pi_\perp$ on forms with zero divergence. The covariance of $A$ on invariant functions is $\kappa_2(-\Delta)^{-1}\Pi_\perp$, $\kappa_2>0$.

Let $v_{\gamma\dot\gamma}=\chi\,e_{\dot\gamma-}\Lambda_\gamma$. On the support of $\chi$ the function $\Lambda$ is smooth and $\partial^\gamma{}_{\dot\alpha}\Lambda_\gamma=0$. Hence $\mathsf Dv_{\dot\alpha\dot\beta}$ is the symmetric part of $(\partial^\gamma{}_{\dot\alpha}\chi)\,\Lambda_\gamma\,e_{\dot\beta-}$. Since $\partial_{\gamma\dot\gamma}\chi=-\bar\rho\,n_{\gamma\dot\gamma}$, the pairing of $\mathsf Dv$ with $\bF(A)=\mathsf DA$ is $\kappa_3\,\mathsf J(A)$, $\kappa_3\ne0$. So
\[
 \mathfrak a=\kappa_3^{-1}\kappa_2(-\Delta)^{-1}\Pi_\perp\mathsf D^*\mathsf Dv=c'\,\Pi_\perp v,\qquad c'=\kappa_1\kappa_2/\kappa_3,\qquad \Pi_\perp v=v-\partial\,\Delta^{-1}(\partial\!\cdot\!v).
\]
$\partial\!\cdot\!v$ is smooth with compact support and integral zero.
\end{proof}

\begin{lemma}\label{FV:value}
Let $\omega_0$ be a function on $\R^4$ with values in $\mathfrak g\otimes\Xi$, odd, smooth, with support in $\abs x<\frac18$, such that $\mathfrak a'=\mathfrak a-\partial\omega_0$ vanishes at $0$. Put
\begin{equation}\label{FV:delta}
 \delta\Lambda(x)=-\int\mathcal G(x-v)\,[\slashed{\mathfrak a}'(v),\Lambda(v)]\,dv .
\end{equation}
Let $A$ be an invariant product of $2h-2$ letters $\lambda$ and one last letter $\partial_{(\beta+}\lambda_{\gamma)}$, and let $\mathsf dA$ be the value at $0$ of the odd derivation with $\mathsf d\Lambda[\ell]=\delta\Lambda[\ell]$ on $A(\Lambda)$. Then
\[
 \mathsf dA=c'\,e_{+-}\,(LA)(\Lambda)(0).
\]
\end{lemma}
\begin{proof}
By \eqref{FV:a} $\mathfrak a'=c'\chi e_{\cdot-}\Lambda+\partial\omega'$ with $\omega'=\omega-\omega_0$. In $[\slashed{\mathfrak a}'(v),\Lambda(v)]$ the first summand gives a multiple of $\chi\,e^{\gamma\delta}f_{abc}\Lambda^b_\delta\Lambda^c_\gamma$. Since $\Lambda$ is odd and $f_{abc}$ is antisymmetric, $f_{abc}\Lambda_\delta^b\Lambda^c_\gamma$ is symmetric in $\gamma,\delta$. So this term vanishes at every $v$, and $[\slashed{\mathfrak a}',\Lambda]=[\slashed\partial\omega',\Lambda]$.

\emph{Solution.} Let $\Phi(x)=-[\omega'(x),\Lambda(x)]+\mathcal G(x-e_0)[\omega'(e_0),\theta]$. With $\slashed\partial\Lambda=\delta_{e_0}\theta$ one finds $\slashed\partial\Phi=-[\slashed\partial\omega',\Lambda]$ on $\R^4$. $\Phi$ tends to zero at infinity, and so does $\delta\Lambda$. Their difference solves the free equation everywhere, so it is zero. Thus
\[
 \delta\Lambda=-[\omega',\Lambda]+\mathcal G(\cdot-e_0)[\omega'(e_0),\theta],\qquad
 \partial\,\delta\Lambda=-[\omega',\partial\Lambda]-[\partial\omega',\Lambda]+\partial\mathcal G(\cdot-e_0)[\omega'(e_0),\theta].
\]

\emph{Three contributions to $\mathsf dA$.} (1) The terms with $\omega'(0)$ give $-\sum_b\omega'^b(0)$ times the derivative of $A(\Lambda)(0)$ under the rotation of all letters by the basis element $b$ of $\mathfrak g$. It vanishes, since $A$ is invariant. (2) The terms with $\omega'(e_0)$ give $\sum_b\omega'^b(e_0)$ times the derivative of $A(\Lambda)(0)$, a polynomial in $\theta$, under the rotation of all $\theta$ by $b$. This polynomial is invariant too, so the term is zero. (3) The letter $\partial_{(\beta+}\lambda_{\gamma)}$ gives $-[\partial_{(\beta+}\omega',\Lambda_{\gamma)}](0)$. As $\mathfrak a'(0)=0$ and $\chi(0)=1$, $\partial_{\beta\dot\gamma}\omega'(0)=-c'e_{\dot\gamma-}\Lambda_\beta(0)$. So this is $c'e_{+-}[\Lambda_\beta,\Lambda_\gamma](0)$, which is symmetric in $\beta,\gamma$. It stands behind an even number of odd factors. This is the claim.
\end{proof}

So the charge maps the connection in the covariant derivative to the gluino, and the symmetric derivative of $\lambda$ to the bracket. In the classical theory this is \cite[(A.2)]{Xu}.

\subsection{The sum on the grid}

Let $\epsilon^{-1}$ be an integer, as in \eqref{FO:eps}, and let $\mathsf j,u,\tau$ be as in Proposition~\ref{FO:three} with $\mathsf q_{\mathsf j}=1$, $\mathsf q_u=2h-1$. So $\mathsf j$ is a component of $\bF\lambda$ or $F\lambda$. Let $\rho$ be a smooth function with support in $\frac14<\abs y<\frac13$, and
\begin{equation}\label{FV:De}
 \mathfrak D_\epsilon(\mathsf j,u,\tau)=\epsilon^{-\frac72-k_u-3h}\sum_{y\in\epsilon\Z^4}\epsilon^4\rho(y)\,\mathsf Z^1\big(P^\circ_y\big),
\end{equation}
with $P_y=P$ of Section~\ref{S:fo-three}. For $\mathsf j_0$ we sum over the components of $\mathsf j$ with the weights $\bar\rho(\abs y)\,n^{\alpha\dot\alpha}(y)$.

\begin{proposition}\label{FV:grid}
$\abs{\mathfrak D_\epsilon(\mathsf j,u,\tau)}\le C$ with $C$ free of $\epsilon$. If $\mathsf j=\mathsf j_0$ with $\dot\beta=-$ and $u=A$ is as in Lemma~\ref{FV:value}, then $\mathfrak D_\epsilon\to\pm\widehat\tau(\mathsf dA)$ for $\epsilon\to0$, with one sign for all $A,\tau$.
\end{proposition}
\begin{proof}
We use the scaled grid $\epsilon\Z^4$, $\psi=\epsilon^{3/2}\psi^\epsilon$ and $a_b=\epsilon\,a^\epsilon_\mu(x)$. We drop terms of size $e^{-c/\epsilon}$.

\emph{(1) Lines.} By \ref{FO:packet}(i) the covariance of a spinor letter at $0$, $y$ or $e_0$ with $\psi^\epsilon$ is the cell mean of the continuum covariance. Indeed $\mathsf w_0$ takes conditional means and the noise is independent. With $m$ derivatives the bound at distance $d$ is $C(\epsilon+d)^{-3-m}$. In the cell containing the pole, rescale to unit size and move the derivatives onto a smooth cutoff equal to one near the centre. The rest of the cell stays away from the pole. Elsewhere use the point bound. Divided differences satisfy the bounds with the corresponding extra orders, by subtraction within a fixed number of cells and differentiation further out. Off the pole they converge to the continuum derivatives.

Use $\Lambda_\epsilon$ for the lines from $\tau$ as in \eqref{FV:Lambda}. At a grid spinor this is the cell mean. At the current it is $\Lambda(y)$ up to the exponentially small conditional covariance. Pair the curl at $y$ with $a^\epsilon_\mu(x)$, multiply by the line at the current and sum with $\epsilon^4\rho(y)$ to obtain $\mathfrak a_\epsilon$. We may use the continuum Feynman gauge pairing averaged over the cell and segment. Conditioning gives this pairing on coclosed grid tests. To see that these suffice, leave out the curl at $y$ and transport the remaining spinor there in its tree frame. Multiply by $\mathsf w'(u)$ and $\mathsf w'(\tau)$ and take the spin mean with $D_a$. By \eqref{FO:cov} the mean transforms by the adjoint action at $y$. Its constant term in $\mathsf e$ is an invariant colour vector, hence zero. Thus its first variation is invariant under additive gauges, as in Lemma~\ref{FO:S}. Its linear part tests the potential against a coclosed row. The other contributions at the current are a function of curls in the tree gauge and the variation of the curl itself. The latter has zero colour contraction by antisymmetry.

The averaging density is at most $C\epsilon^{-4}$ within $3\epsilon$ of $x$. Integrating $C|v-y|^{-3}$ there for $|x-y|\le 6\epsilon$, and using the point bound otherwise, gives $C(\epsilon+|x-y|)^{-3}$. Thus the terms within distance $d$ cost $C(d+\epsilon)$ by shells, and the corresponding integral costs $Cd$. Outside this ball the sums converge uniformly on compact sets by smoothness. Both tails at infinity are bounded by $C(1+|x|)^{-3}$. This gives uniform convergence to the continuum potential, also with first divided differences near $0$ and $e_0$ since the current is supported away from them.

\emph{(2) Which terms occur.} $\mathcal Z_P=\E_\psi P_1-\Cov_\psi(P_0,\mathsf V)$. In $P_0$ there are $2h$ letters $\lambda$, one in $\mathsf j$ and the others in $u$, and $2h$ letters $\bl$ in $\tau$. The only potential in $P_0$ is the curl $F^c$ in $\mathsf j=F^c\lambda^c$.

\emph{In $\Cov_\psi(P_0,\mathsf V)$} both legs of $\mathsf V$ are paired with letters, and letters are paired among themselves only as $\lambda$ with $\bl$, in different factors. So one leg of $\mathsf V$ is paired with a $\lambda$, the other one with a $\bl$. Suppose the $\lambda$ is that of $\mathsf j$. The mean over $a$ joins the curl of $\mathsf j$ with the potential in $\mathsf V$. Their colours coincide with that of the spinor at the current. The colour factor therefore vanishes by antisymmetry. So the $\lambda$ belongs to $u$.

\emph{In $\E_\psi P_1$} one factor has the order one. By \eqref{FO:root} it is $\mathsf w'_1(m)=\mathsf w_1'(m)^{\rm rt}+\delta\,\mathsf w_0(m)$ for $m\in\{\mathsf j,u,\tau\}$, and $\mathsf w'_1(m)^{\rm rt}=\mathsf w_0(\sigma^\circ m)+z_m$. Here $\sigma^\circ m$ is the part of $\sigma m$ in $\cV_{k_m}^{\Free}$, $k_m$ is the weight of $m$, and $\mathsf c(z_m)\in\mathsf I_{k_m}$, since $\mathsf c(\mathsf w_1(m)^{\rm rt})=0$. The term with $\mathsf w_0(\sigma^\circ m)$ is a free word up to $e^{-c/\epsilon}$, and it vanishes. A word of $\sigma^\circ\mathsf j\in\cV_{7/2}^{\Free}$ with $u$ and $\tau$, or of $\mathsf j$, $\sigma^\circ u\in\cV^{\Free}_{3h-1/2}$ and $\tau$, needs $2h$ letters $\lambda$ for those of $\tau$, and then one curvature is left alone. A word of $\mathsf j$, $u$ and $\sigma^\circ\tau\in\cV_{3h}^{\Free}$ needs in $\sigma^\circ\tau$ a curvature and $2h$ letters $\bl$, which have the weight $3h+2$. Expand $z_m$ in Wick order. The two other factors are Wick products of conditional means. Take out $\epsilon^{k_l}$ from each such factor $l$. Pairs between them are then bounded by separation. Each line to $z_m$ gives a sampled free solution near $m$, differentiated at its source if necessary. Indeed the grid noises have zero covariance with the continuum fields. For a potential read in the tree gauge only its curl enters. Cut the solutions off smoothly outside a fixed neighbourhood of $m$ disjoint from the other insertions. By (1) this changes only an exponential tail times a fixed power of $\epsilon^{-1}$. Now the remaining contractions evaluate precisely the polarized tensors of \eqref{FO:taylor}. They cost $O(\epsilon^{k_m+1})$, hence $O(\epsilon)$ after the remaining scaling, uniformly in $y$.

\emph{In $\delta\mathsf w_0(m)$} the part with $a\mapsto\beta'(a,a)$ occurs for $m=\mathsf j$ only. It has two potentials at one place and no other one in the word, so its colour factor $f_{abc}\delta_{bc}$ vanishes. The part with $\psi\mapsto[\omega_a,\psi]$ for $m=\mathsf j$ pairs $\omega_a$ with the curl in $\mathsf j$ itself, and $f_{abc}\delta_{ab}=0$. For $m=\tau$ the potential in $\omega_a$ is replaced by $\mathfrak a_\epsilon$ near $e_0$. At a grid distance $d$ from $e_0/\epsilon$ one has $\abs{\omega_a}\le C\epsilon d$, and the coefficients of $\mathsf w_0(\tau)$ decay exponentially in $d$. So this is $O(\epsilon)$ after the scaling.

What is left is
\begin{equation}\label{FV:B}
 B_\epsilon(\mathfrak a_\epsilon)=\big(\text{$\delta\mathsf w_0(u)$ in the background $\mathfrak a_\epsilon$}\big)-\big(\text{$\mathsf V$ with $a=\epsilon\,\mathfrak a_\epsilon$ between $u$ and $\tau$}\big),
\end{equation}
where all other letters $\lambda$ are replaced by $\Lambda_\epsilon$.

\emph{(3) Change of the gauge.} Choose a smooth cutoff $\zeta$ supported in $\abs x<\frac18$ and equal to one near zero. Put
\[
 \omega_{0,\epsilon}(x)=-\zeta(x)\sum_\mu x_\mu\mathfrak a_{\epsilon,\mu}(0),\qquad
 \epsilon\,\mathfrak a_\epsilon'=\epsilon\,\mathfrak a_\epsilon-\nabla\omega_{0,\epsilon}.
\]
By the sign in \eqref{FO:gauge}, $\mathfrak a_\epsilon'(0)=0$ and $\epsilon^{-1}\nabla\omega_{0,\epsilon}\to\partial\omega_0$ with $\omega_0(x)=\zeta(x)\sum_\mu x_\mu\lim_{\epsilon\to0}\mathfrak a_{\epsilon,\mu}(0)$. Test the coclosed row of (1) in colour $c$ against a gradient in the same colour supported in $\abs x<\frac18$. The tree terms in the rooted parts read only curls. The changes of spin frame at $y$ and $e_0$ cost $O(e^{-c/\epsilon})$ by separation. The vertex joined to the spinor at $y$ vanishes by the colour contraction in (2). Thus only the two terms of \eqref{FV:B} enter this test, up to the exponential error. Subtract the gradient separately for each current component before summing over $y$. Since the cutoff operation is linear, the sum gives
\[
 B_\epsilon(\mathfrak a_\epsilon)=B_\epsilon(\mathfrak a'_\epsilon)+O(e^{-c/\epsilon}).
\]
The line at the current is kept first in the exterior product.

\emph{(4) Bounds.} By (1) $\abs{\mathfrak a'_\epsilon(x)}\le C\min((1+\abs x)^{-3},\abs x+\epsilon)$. \emph{First term of \eqref{FV:B}.} At the grid distance $d$ from $0$ now $\abs{\omega_a}\le C\epsilon^2d^2$. The scaling of $u$ leaves the factor $\epsilon^{-1}$ if $u$ has a derivative and $1$ if not. So this term is $O(\epsilon)$. \emph{Second term.} $u$ has at most one derivative. Without a derivative use the extra decay of the potential at infinity to supply one more inverse power. By \ref{FO:packet}(ii) the kernel $D'$ has exponential decay on the grid. So the term is at most
\[
 C\int\big(\epsilon+\abs v\big)^{-4}\,\min(1,\abs v+\epsilon)\,\big(\epsilon+\abs{v-e_0}\big)^{-3}\,dv\le C .
\]
The part $\abs v\le\delta$ contributes at most $C(\delta+\epsilon)$, and the same holds for $\abs{v-e_0}\le\delta$ and for $\abs v\ge\delta^{-1}$. This proves the bound.

\emph{(5) Limit.} For smooth functions $g$ and $\mathfrak b$ the value of $\epsilon^{-1}D'[\epsilon\mathfrak b]$ at $g$ tends to $[\slashed{\mathfrak b},g]$. Indeed, for $\omega(x)=-x_\mu Z$ with $Z\in\mathfrak g$ the potential $\nabla\omega$ is the constant $Z$ on the bonds in direction $\mu$, and \eqref{FO:cov} gives $D'[\nabla\omega](v,v')=(v'-v)_\mu D(v,v')\,\ad Z$. (Take $\omega$ with a cutoff at a large distance and use the decay of both sides.) By $D(p)=i\gamma\!\cdot\!p+O(p^2)$ the sum of this kernel over $v'$ is $\gamma_\mu\ad Z$. For smooth inputs the remaining differences cost $O(\epsilon)$ by the exponential rows. On $\delta\le\abs v\le\delta^{-1}$, $\abs{v-e_0}\ge\delta$ we may first replace the grid inputs by their smooth limits. Indeed (1) gives uniform convergence on a larger compact set away from the poles. The exponential rows pay the polynomial bounds outside it. Hence the sum over the places of $\mathsf V$ converges there. With (4) the second term of \eqref{FV:B} converges to the value with $\mathfrak a'=\lim\mathfrak a_\epsilon'$. Each letter $\ell$ of $u$ in turn is replaced by $-\int\mathcal G[\ell](0-v)[\slashed{\mathfrak a}'(v),\Lambda(v)]dv$, which is $\delta\Lambda[\ell]$ of \eqref{FV:delta}. The odd factor $\Lambda(y)$ of the current stands in front of all letters of $u$. Moving it to its place in $\mathfrak a'$ gives the signs of an odd derivation. For $\mathsf j=\mathsf j_0$ the limit of $\mathfrak a_\epsilon$ is $\mathfrak a$ of Lemma~\ref{FV:pot}.
\end{proof}

\subsection{Proof of Proposition~\ref{P:first}}

\emph{The current.} Let $\bar J_{\cdot;-}$ be the part of $\bar J$ whose flux is $q=\Ybar_-$. An odd field in $\cV_{7/2}$ has weight $\frac72$, and the free fields of the type and charge of $\bar J$ are the multiples of $\bF_{\dot\alpha\dot\beta}\lambda_\alpha$ of type $(1,2)$ and of $F_{\alpha\beta}\lambda^\beta$ of type $(1,0)$. For $h=2$ the charges are taken modulo $4$, and weight $\frac72$ allows only $\pm1$ for a curvature times a gluino, so nothing is added. Hence
\[
 \varphi_\vp^{-1}\bar J=c_\vp\,\bF\lambda+c_\vp'\,(F\lambda),\qquad (F\lambda)_{\alpha\dot\alpha;\dot\beta}=e_{\dot\alpha\dot\beta}F_{\alpha\gamma}\lambda^\gamma .
\]
$\bar J$ is conserved. By Proposition~\ref{P:frames}(b) the free divergence of $\varphi_\vp^{-1}\bar J/(\abs{c_\vp}+\abs{c'_\vp})$ tends to zero. $\bF\lambda$ is conserved. The divergence of $(F\lambda)$ is a multiple of $F^{\alpha\gamma}\partial_{\alpha\dot\beta}\lambda_\gamma\ne0$. So $c_\vp'/c_\vp\to0$, and $c_\vp\ne0$ since $\bar J\ne0$. With Lemma~\ref{FO:frame}
\begin{equation}\label{FV:J}
 \Psi_\vp^{-1}\bar J_{\cdot;-}=c_\vp\,(\mathsf j_0+\mathsf j_\vp),\qquad\mathsf j_\vp\to0\text{ in }W_{7/2}.
\end{equation}

\emph{The factor $\kappa_\vp$.} By Proposition~\ref{P:charges}(a) the flux of $\bar J$ through the sphere $\abs x=\vp s$ about a field at $0$ does not depend on $s\in(\frac14,\frac13)$. Average with $\bar\rho(s)$. For $u\in\cV_d^{\Free}$ and a further field $B$ at $\vp e_0$
\begin{equation}\label{FV:flux}
 \Word\big((q\varphi_\vp u)(0)\,B(\vp e_0)\big)=\vp^3\int\bar\rho(\abs y)\,n^{\alpha\dot\alpha}(y)\,\Word\big(\bar J_{\alpha\dot\alpha;-}(\vp y)\,(\varphi_\vp u)(0)\,B(\vp e_0)\big)\,dy .
\end{equation}
Take $B=\varphi_\vp b$ and divide by $\vp^3c_\vp$. By Proposition~\ref{P:frames}(a) the right side tends to the free flux of $\mathsf j_0$ about $u$, paired with $b$. The left side is $\frac{\kappa_\vp}{\vp^3c_\vp}\big(\Free((q^{\Free}u)(0)\,b(e_0))+o(1)\big)$ by Proposition~\ref{P:charges}(e). For $u=\bl_{\dot\gamma}\bl^{\dot\gamma}$ both free expressions are nonzero for suitable $b$: the flux of $\mathsf j_0$ about $\bl_{\dot\gamma}$ is a nonzero multiple of $\bF_{\dot\gamma-}$, because $\int_{\abs y=s}n^{\alpha\dot\alpha}\,\mathcal G_{\alpha\dot\gamma}(y)$ is a nonzero multiple of the unit matrix. So
\begin{equation}\label{FV:kappa}
 \kappa_\vp=\kappa_0\,\vp^3c_\vp\,(1+o(1)),\qquad\kappa_0\ne0 .
\end{equation}

\emph{The maps $T^\vp$.} Let $H_1,H_2,\dots$ be a basis of $\mathcal H$. The matrix $\mathcal G(-e_0)$ is invertible and commutes with $G$. It is an isometry up to a factor and identifies undotted with dotted spinors. So on $\Lambda^{2h}(\mathfrak g\otimes\C^2)$ the free pairing of $2h$ letters $\lambda$ at $0$ with $2h$ letters $\bl$ at $e_0$ is not degenerate, and it is invariant under $G$ and the rotations of spinors. So it is not degenerate between the invariants. Hence there are invariants $\tau_k\in W_{3h}$ of $2h$ letters $\bl$ with $\Free(H_i(0)\tau_k(e_0))=\delta_{ik}$. For $v\in U^0$ put
\[
 T^\vp(v)=\sum_kH_k\,\Word\big((\varphi_\vp v)(0)\,(\Psi_\vp\tau_k)(\vp e_0)\big)\in\mathcal H .
\]

\emph{The expression for the charge.} Let $u\in U^{-1}$, $\abs u=1$, and $u_\vp=\Psi_\vp^{-1}\varphi_\vp u$. By Lemma~\ref{FO:frame} $u_\vp=u+o(1)$ in $\cV_{3h-1/2}^{\Free}$, and $u_\vp$ is odd. With $\varphi_\vp\widehat q_\vp=\kappa_\vp^{-1}q\varphi_\vp$, \eqref{FV:flux}, \eqref{FV:J} and \eqref{FV:kappa}
\begin{equation}\label{FV:T}
 T^\vp(\widehat q_\vp u)=\frac{1+o(1)}{\kappa_0}\sum_kH_k\int\bar\rho\,n\cdot\Word\big((\Psi_\vp(\mathsf j_0+\mathsf j_\vp))(\vp y)\,(\Psi_\vp u_\vp)(0)\,(\Psi_\vp\tau_k)(\vp e_0)\big)\,dy .
\end{equation}

\emph{The integral as a sum.} By Proposition~\ref{P:frames}(a), (b) every derivative in $y$ of the integrand is bounded uniformly in $\vp$: $(\vp\partial)^m\varphi_\vp=\varphi_\vp(\partial^{\Free}+o(1))^m$. The integrand is smooth with compact support. By Poisson's formula the integral differs from $\epsilon^4$ times the sum over $y\in\epsilon\Z^4$ by at most $C_m\epsilon^m$ for every $m$. By \eqref{FO:eps} $\epsilon^m\le Ct_\vp^2$ if $m$ is large, and $m$ depends on $c_0$ only.

\emph{The bound.} Expand $\mathsf j_0+\mathsf j_\vp$ and $u_\vp$ in elements with fixed weight and charge. By Proposition~\ref{FO:three} the sum is $t_\vp$ times a combination of terms $\mathfrak D_\epsilon(\mathsf j,u',\tau_k)$ of \eqref{FV:De} with bounded coefficients, up to $O(t_\vp^{1+\delta_1/4})$. They are bounded by Proposition~\ref{FV:grid}. So $T^\vp(\widehat q_\vp u)=O(t_\vp)$ for all $u\in U^{-1}$.

\emph{The limit.} Let $u=A$. The terms with $\mathsf j_\vp$ and with $u_\vp-A$ are $o(t_\vp)$ by the same bound. By Proposition~\ref{FV:grid}, Lemma~\ref{FV:value} and \eqref{FV:tau}
\[
 t_\vp^{-1}T^\vp(\widehat q_\vp A)\longrightarrow\pm\frac{c'e_{+-}}{\kappa_0}\sum_kH_k\,\widehat\tau_k\big((LA)(\Lambda)(0)\big)=c_*\sum_kH_k\,\Free\big((LA)(0)\,\tau_k(e_0)\big)=c_*\,LA ,
\]
with $c_*=\pm c'e_{+-}/\kappa_0\ne0$. Since $LA\in\mathcal H$, the last step is the choice of the $\tau_k$. The number $c_*$ does not depend on $A$. \qed

\emph{A nonzero bracket.} In a real orthonormal colour basis $T_i$ put $x_i=\lambda_1^i$, $y_i=\lambda_2^i$, $\Omega=\sum_i x_i y_i$, $B_{ab}=[\lambda_a,\lambda_b]$ and $D_{ab}=\partial_{(a+}\lambda_{b)}$. Contract the two symmetric tensors with the alternating forms to give the left scalar
\[
 A=\tfrac12\Omega^{h-2}
 (B_{11}\cdot D_{22}+B_{22}\cdot D_{11}-2B_{12}\cdot D_{12}).
\]
Then $LA=\Omega^{h-2}(B_{11}\cdot B_{22}-B_{12}\cdot B_{12})$.
For $i<j$ the coefficients of $[T_i,T_j]$ in the three brackets are $2x_ix_j,2y_i y_j,x_i y_j-x_j y_i$, respectively. Thus the two products in parentheses contribute $-4$ and $-2$ times $\abs{[T_i,T_j]}^2$ to $x_i y_i x_j y_j$, including the minus sign. For $\abs I=h$ the coefficient of $\prod_{i\in I}x_i y_i$ is
\[
 -6(h-2)!\sum_{i<j,\ i,j\in I}\abs{[T_i,T_j]}^2 .
\]
For the highest root $\theta$ the positive roots take values in $\{0,1,2\}$ on $\theta^\vee$, with $2$ attained only by $\theta$. The adjoint Casimir gives $\sum_{\alpha>0}\alpha(\theta^\vee)^2=2h$ as in the index calculation. Hence $\sum_{\alpha>0}\alpha(\theta^\vee)=2h-2\le 2\#\{\alpha>0\}$ and $h\le\dim G$. Choose $I$ containing a noncommuting pair. The coefficient is strictly negative, also for $h=2$.

\section{One scale for the local fields}\label{S:pf-scale}

At a distance $h$ we use the free rows of Theorem~\ref{T:insert} as coordinates for the fields. In these coordinates words at distance $h$ tend to free words and the error of an expansion gains a power at every scale.

The size $c$ is fixed, $u_j=3^j/\ell$, and $\mathcal N_a$ is as in \eqref{e:last}. On the reference cube $a=1$ and $\Word(1)=1$. Let $w$ be the weight and $\Free$ the free words on $\R^4$, as in Section~\ref{S:pf-frames}.

\begin{lemma}[One scale]\label{L:scale}
Let a cap $D$ and a number $m_*$ of fields be given. For $h\in3^{-\mathbb N}$ there are linear isomorphisms $\mathsf R_h:\cV_D\to\cV_D^{\Free}$ that preserve the parity, with $\mathsf R_h1=1$. Put $\abs A_h=\abs{\mathsf R_hA}$. For other $h\in(0,1]$ let $\abs A_h=\abs A_{h'}$ with the largest power $h'\le h$ of $3$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $m\le m_*$ and each compact set $K$ of $m$-tuples of distinct points there are $\delta(h)\to0$ with
\begin{equation}\label{e:fr-near}
 \big|\Word\big(\textstyle\prod_{i\le m}A_i(hy_i)\big)-\Free\big(\prod_{i\le m}(\mathsf R_hA_i)(y_i)\big)\big|\le\delta(h)\prod_i\abs{A_i}_h\qquad(y\in K,\ h\le h_K)
\end{equation}
on the reference cube.
\item $\abs{\mathsf R_h\gamma A-\gamma\mathsf R_hA}\le\delta(h)\abs A_h$ for $\gamma=\theta_\mu$, for the rotations by $\frac\pi2$ in the coordinate planes, for $\Z_{2\hv}$ and for $\mirror$. Moreover $\sup_{g\in\Spin(4)}\norm{\mathsf R_hg\mathsf R_h^{-1}-g}\to0$.
\item Let $\eta>0$ and $a\in3^{-\mathbb N}\cup\{1\}$. Let $R^i=P^i-\pi_{d_i}P^i$, $i\le n$, with $P^i=\prod_jA_{ij}(x_i+hv_{ij})$, $0\le d_i\le D$ of the parity of $P^i$ and $v_{i\cdot}$ in a compact set of distinct points, or an image of such a remainder under reflections, and let $B_l\in\cV_D$, $l\le q$, with at most $m_*$ fields in all. Let all distances between the points $x_i$, $z_l$ be at least $s$, $0<s\le a$, and $h\le c_*s$. Then
\begin{equation}\label{e:fr-power}
 \Big|\Word_{\mathcal N_a}\Big(\prod_iR^i\prod_lB_l(z_l)\Big)\Big|\le C\,a^{-\eta}\prod_i\Big[\Big(\frac hs\Big)^{d_i+1-\eta}\prod_j\abs{A_{ij}}_h\Big]\prod_l\abs{B_l}_s .
\end{equation}
$C$ and $c_*>0$ depend on $\eta,D,m_*$ and the compact sets. They do not depend on $h,s,a$ or the points.
\item For $\eta>0$ and $A\in\cV_d$, $d\le D$, one has $\abs A_h\le Ch^{-d-\eta}\abs A$. If $A_i\in\cV_{k_i}$, $i\le m_*$, have mutual distances at least $r'\le1$ on the reference cube, then
\begin{equation}\label{e:sc-size}
 \big|\Word\big(\textstyle\prod_iA_i(x_i)\big)\big|\le C\,r'^{-\sum k_i-\eta}\prod_i\abs{A_i} .
\end{equation}
If $O_i$ is a basis of $\cV_D$ such that those with $w_i\le d$ are a basis of $\cV_d$ for each $d$, and $A=\sum a_iO_i$, then $\abs{a_i}\le Ch^{w_i-\eta}\abs A_h$.
\item There are $n(h)\to\infty$ and a sequence $\beta\to\infty$ such that for small $h$ and the level $j$ with $u_j=h/n(h)$
\begin{equation}\label{e:sc-row}
 \mathsf R_hA=\lim_\beta\big[n(h)^{-w}\,\mathsf c_j(\mathsf C_\beta A)\big].
\end{equation}
Here $\mathsf c_j$ is the row \eqref{e:mark-row} of the mark at the level $j$, at the centre of its cells, and $[\,\cdot\,]$ is the class modulo the rows of the divergences $W_i$, $i\in\mathsf I_D$, represented in $\cV_D^{\Free}$. $n(h)$ may be taken to grow as slowly as one likes.
\end{enumerate}
\end{lemma}

In \eqref{e:fr-power} each remainder has its own gain, each field is measured at the scale at which it meets the others, and the constant is the same for small tori. \eqref{e:expansion} is the case $n=1$ at fixed $s$.

\paragraph{Order of constants.} Increase $m_*$ to at least three. Fix $D$, $m_*$ and provisionally one loss $\eta$, then a number $m$ of marks that is larger than $m_*$ by the number of the centres $x_i$ and of the test fields below. Let the caps go up to $\mathsf d=D+1$, and take $c_1=\frac1{8m}$. Choose $\eps$ small against $\eta/m$, then $\eta_{\rm g}$ and the constants of Theorem~\ref{T:insert}, then $r$ so large that $Cr^{-3+\eps}\le r^{-3+2\eps}\le\frac14$ and finitely many similar inequalities hold, then the floors $B_*$ and $n_*$ for $b_j$ and $n_j$. From now on $C$ may depend on $r$, but not on $j,\beta,h,s,a$. We write $\eps$ also for fixed multiples of $\eps$. A packet is $s_0$ steps, $r=3^{s_0}$. Use the ordinary runs of Lemma~\ref{pt:comparison}. By Proposition~\ref{P:partition}, taking $m_0$ large ensures both floors up to the stop $m_0\le a/u_j\le rm_0$ on $\mathcal N_a$. The volume bound at earlier packet ends follows as in Section~\ref{pr:start}, since the terminal volume is bounded. Pass to a sequence of $\ell=3^i5^p$ with $p$ and $i$ modulo $s_0$ fixed. We let packets end at the levels $j\equiv 0$ modulo $s_0$, and round places to the mesh. This does not change limits.

\subsection{Stars and grids}

\begin{lemma}[Good grids]\label{L:sc-grid}
For at most $m$ places on a torus one can translate the cells of the averaging by a multiple of the mesh such that all places are good in every packet.
\end{lemma}
\begin{proof}
Apply the first assertion of Lemma~\ref{pt:carry} with $q=q_0$ and $r>16mq_0$.
\end{proof}

\begin{lemma}[Transport]\label{L:sc-transport}
(i) $\mathcal T^k$ maps a star of at most $m$ marks of cost $M$ to a number of size at most $CM$ plus a sum of stars without scalar part of cost at most $C2^{-k}M$. (ii) Let the distances of the marks be at least $\sigma$, and let the single images at the units $v\le u$ have norms at most $M_i(u/v)^K$. Then the terms in which some of them have joined at a unit up to $u$ have at $u$ a cost of at most $C\prod M_i\;e^{-c\sigma/u}$, if $\sigma\ge u$.
\end{lemma}
\begin{proof}
These are the last assertion of Lemma~\ref{pt:carry} and \eqref{pt:join} for groups of one mark. In that estimate the distance in links is $\sigma\ell$ and the last spacing is $u\ell$. Entrance joins are included by Proposition~\ref{P:fields}(f).
\end{proof}

On $\mathcal N_a$, at a last level with $a/u_j\in[m_0,m_0r]$, \eqref{e:last} bounds the word of a star by $C(1+\log\frac1a)^K$ times its cost. By (i) the same holds for stars at earlier levels, with the factor $C a^{-\eta}$.

\subsection{Carried lists}

Let $3\le d\le\mathsf d$ be a cap of one parity, and let $\mathbf W_j$ be the marks at the level $j$ of the $W_i$, $i\in\mathsf E_d$, at a place that is good in all packets.

\begin{lemma}[Carried lists]\label{L:sc-list}
The matrices $\mathsf c_j(\mathbf W_j)$ on $\mathsf E_d$ are invertible. Put $\mathbf H_j=\mathbf W_j\,\mathsf c_j(\mathbf W_j)^{-1}$. Then $\norm{\mathbf H_j}\le2r^\eps$, and
\begin{equation}\label{e:sc-step}
 \mathcal T\mathbf H_j=\mathbf H_{j+s_0}\mathsf A_j,\qquad\mathsf A_j=(1+N_j)r^{-w}+O(\tau_j),\qquad \norm{\mathsf A_{j'}^{-1}\cdots\mathsf A_j^{-1}}\le C\,t^{\,d+\eps}
\end{equation}
for the product over the packets between two levels with $u_{j'}/u_j=t$. So a combination of the $W_i$ with the row $y$ at the level $j$ has a mark of norm at most $C\abs y$ there, of norm at most $C\abs y$ later, and of norm at most $Ct^{d+\eps}\abs y$ at the units $u_j/t$.
\end{lemma}
\begin{proof}
Use \eqref{pt:propagate} at $v=3^j$, with the slack there chosen below $\eps$ and $C_v=\mathsf c_j(\mathbf W_j)$. The entrance norm is bounded independently of $r$ by Proposition~\ref{P:fields}(f). At later steps the proof gives $\norm{\mathbf H_j-\mathsf S_j}\le1$, hence the stated $2r^\eps$. The product of inverses is $C_vC_{v'}^{-1}$ for $v'/v=t$. For forward transport use Lemma~\ref{L:sc-transport}(i).
\end{proof}

\subsection{The short test}

Let $G^1,\dots,G^q$ be combinations of the $W_i$, $i\in\mathsf E_{D}$, at places $nu_jv_i$ of the reference cube, in a good grid, with the rows $y_i$ at the level $j$. Put $\widehat y_i=n^{-w}y_i$ and let $\widehat p_i$ and $\widehat s_i$ be the parts of $\widehat y_i$ in $\cV_D^{\Free}$ and $\mathsf I_D$.

\begin{lemma}[Short test]\label{L:sc-test}
Let $K$ be a compact set of distinct points. For $\delta>0$ there is $n_0$, and for each $n\ge n_0$ there is $B(n)$, such that for $b_j,n_j\ge B(n)$ and $v\in K$
\[
 \Big|\Word_\beta\Big(\prod_iG^i\Big)-\Free\Big(\prod_i\widehat p_i(v_i)\Big)\Big|\le\delta\prod_i\abs{\widehat y_i} .
\]
Here $\Word_\beta$ is the lattice word divided by $Z_\beta(\ell x_0)$.
\end{lemma}
\begin{proof}
Use the full rows in the proof of Lemma~\ref{pt:pair}, before taking the quotient. The ordinary reference word is $\Word_\beta$. For $k$ further packets the error divided by $\prod_i\abs{\widehat y_i}$ is bounded by
\[
 C n^{qD}\Big(e^{-cn}+2^{-k}+\sum_{l<k}\tau_{j+ls_0}(C_n)\Big)
       +C_r(n^{-1+\eps}+n^{-1/2}) .
\]
Here $c$ uses the least separation in $K$, and $C_n$ uses its diameter. The last term includes the rows above $D$. Keep the terminal range of \eqref{e:last} fixed. Choose $n$, then $k$, then $B(n)$ so the next $k$ packets are available and the displayed sum is small.
\end{proof}

\paragraph{Divergences.} By the quotient argument in Lemma~\ref{pt:pair} the rows of the divergences form a graph $\widehat p=\Gamma_j\widehat s$ with $\norm{\Gamma_j}\le C\delta$. We use the test also on the pair annulus in that lemma. Put $[\widehat y]=\widehat p-\Gamma_j\widehat s$. The representative with $\widehat s=0$ has the same disjoint words. Thus the test holds with $[\widehat y_i]$ in place of both $\widehat p_i$ and $\widehat y_i$. Put
\[
 U_{j,x}A=[n^{-w}\mathsf c_j(\mathsf C_\beta A)]
\]
for the field at a place $x$ of a good grid. It depends on the position $x$ of the place relative to the grid at the level $j$, a residue modulo $3^j$. For $x=0$ let the place be the centre of all its cells.

\begin{lemma}[Independence of the grid]\label{L:sc-indep}
$U_{j,x}=(1+\mathsf e_x)U_{j,0}$ with $\norm{\mathsf e_x}\le C(\delta+\frac1n)$ for all good residues $x$, where $\delta$ is the error in Lemma~\ref{L:sc-test} for a fixed compact set.
\end{lemma}
\begin{proof}
The maps here are $U_{3^j,x}$ of Lemma~\ref{pt:pair} composed on the right with the common isomorphism $\mathsf C_\beta$ on physical columns. This factor cancels in the ratio. In particular, for $\mathsf M_v(p,p')=\Free(p(v)p'(0))$ and two grids at the same displacement $nu_jv$, the comparison there is
\begin{equation}\label{e:sc-e}
 \mathsf M_v(\mathsf e_xp,p')+\mathsf M_v(p,\mathsf e_{x'}p')
 =\mathsf M_v(\mathsf e_{\bar x}p,p')+\mathsf M_v(p,\mathsf e_{\bar x'}p')
 +O((\mathsf m^2+\delta)\abs p\abs{p'}),
\end{equation}
where the two pairs of residues are $(x,x')$ and $(\bar x,\bar x')$, and $\mathsf m=\max_x\norm{\mathsf e_x}$. The induction in that proof gives $\mathsf m\le 2C_0\delta$ for $n\ge4C_0$ and sufficiently large floors.
\end{proof}

\subsection{\texorpdfstring{The maps $\mathsf R_h$: proof of (i) and (v)}{The maps R: proof of (i) and (v)}}

Let $h$ be a small power of $3$, $n$ in the range of Lemma~\ref{L:sc-test}, and $u_j=h/n$. Write $U$ for $U_{j,0}$.

\emph{Upper bound at fixed $h$.} $\theta_0$ maps the mark at the centre of a cell to the one at the centre of the reflected cell, and its row to the reflected row. So by Lemmas~\ref{L:sc-test} and~\ref{L:sc-indep}
\begin{equation}\label{e:sc-gram}
 \Word_\beta\big((\theta_0\mathsf C_\beta A)(he_0)\,(\mathsf C_\beta A)(-he_0)\big)=\ang{UA}{UA}_0+O(\delta)\abs{UA}^2 .
\end{equation}
The left side converges as $\beta\to\infty$, and $\ang\cdot\cdot_0$ is positive definite. So $U$ stays bounded as $\beta\to\infty$.

\emph{Lower bound at fixed $h$.} Suppose $\abs{A_\beta}=1$ and $UA_\beta\to0$ along a sequence, and let $A_\beta\to A$. Test against the fixed separating partners of \eqref{pt:gram} on a common good grid. By Lemma~\ref{L:sc-indep} the class still tends to zero. Take a level with a unit $v\le u_j$ that is small against all distances. Represent $\mathsf C_\beta A_\beta$ modulo divergences with $\widehat s=0$. By Lemma~\ref{L:sc-list} its mark at $v$ has norm at most $C(h/v)^{D+\eps}n^D\abs{UA_\beta}\to0$. The marks of the other fields at $v$ stay bounded, by the upper bound. Earlier norms acquire only the powers of \eqref{e:sc-step}, so earlier joins are $o(1)$ by Lemma~\ref{L:sc-transport}(ii). By \eqref{e:last} all the limiting pairs vanish. Thus $A=0$. This contradicts $\abs A=1$.

\emph{Definition.} Let $K_1\subset K_2\subset\cdots$ exhaust the tuples of at most $m_*$ distinct points and let $\delta_k\to0$. Choose $n_k$ such that Lemma~\ref{L:sc-test} holds for $K_k$ with $\delta_k$ for all $n\in[n_k,rn_k]$. Choose the number $p_k$ of further packets for the scalar estimate uniformly on this interval, using $(rn_k)^{m_*D}$ for the power loss. Choose $h_k\downarrow0$ so that the floors for this test and the residue bounds hold through $u_j\le r^{p_k}h_k/n_k$. This covers all the required packets for $h\le h_k$. This is possible by the statement on $u_B$ in Proposition~\ref{P:partition}. For $h_{k+1}<h\le h_k$ take $n(h)\in[n_k,rn_k]$ such that $u_j=h/n(h)$ is the end of a packet. As $i$ modulo $s_0$ is fixed, $n(h)$ does not depend on $\beta$. Choose a sequence $\beta\to\infty$ along which the matrices $U$ converge for all these $h$, and let $\mathsf R_h$ be the limit. By the lower bound it is an isomorphism. It preserves the parity and the unit. For the finitely many $h>h_1$ let $\mathsf R_h$ be any isomorphisms with these two properties. This is (v). One may take $n_k$ larger, and $h_k$ smaller, so $n(h)$ grows as slowly as one likes.

\emph{(i).} Lemmas~\ref{L:sc-test} and~\ref{L:sc-indep} give \eqref{e:fr-near} on the lattice for $\mathsf C_\beta A_i$ at $hy_i$, with $\delta(h)=C(\delta_k+\frac1{n_k})$. Let $\beta\to\infty$.

\emph{Sizes of marks.} Fix $n_0$ with a small $\delta$ in Lemma~\ref{L:sc-test}. Read the same reflected pair in \eqref{e:sc-gram} with the same rounded points at both stops. Denote its limit by $B_h(A)$. At $n(h)$ positivity of the free pair gives
\begin{equation}\label{e:sc-two}
 B_h(A)\asymp\abs A_h^2\asymp\abs{U_{j,x}A}^2,\qquad n_0\le h/u_j\le rn_0 .
\end{equation}
For the second comparison use \eqref{e:sc-gram} again in the indicated fixed range and Lemma~\ref{L:sc-indep}. At fixed $h$ the pair matrices converge, so take their error below half the least eigenvalue of $B_h$. Only the threshold on $\beta$ depends on $h$. Lift at this stop with zero source coordinates. Undoing $n^{-w}$ costs a bounded factor. By Lemma~\ref{L:sc-list} on each good grid the field $\mathsf C_\beta A$ has a representative modulo divergences with
\begin{equation}\label{e:sc-marks}
 \norm{\mathbf G_A}\le C\Big(1+\frac hu\Big)^{D+\eps}\abs A_h\qquad\text{at the units }u\le C'h .
\end{equation}
For $h\ge h_1$ this holds with a constant that depends on $h_1$, by the same bounds at fixed $h$. \eqref{e:sc-marks} is how the numbers $\abs A_h$ enter from now on. For comparable scales read both pairs at one stop. The free reflected forms at the resulting separations have uniform upper and positive lower bounds by dilation and compactness. Thus the norms are comparable. We use $h/n_0$ below for the packet end in this fixed range.

Keep the maps just obtained. For each new loss repeat the estimates with its own packets. All resulting norms are equivalent by the first comparison in \eqref{e:sc-two}, since the limiting reflected form is the same. Hence (iii) and (iv) transfer to the chosen maps. Enlarge constants at the finitely many remaining scales.

\subsection{Symmetries: proof of (ii)}

\begin{lemma}[Lattice symmetries]\label{L:sym}
(i) Proposition~\ref{P:fields}(e) holds for all words, and $\theta_\mu$, the lattice rotations and $\mirror$ satisfy the first claim of Lemma~\ref{L:scale}(ii). (ii) On words with an even number of gluinos the $r_\mu$ commute and $r_\mu^2=1$. There is one antilinear map $\mathsf K$, which moves no point, such that $\theta_\mu=r_\mu\mathsf K=\mathsf Kr_\mu$ on even words for \emph{every} axis $\mu$.
\end{lemma}
\begin{proof}
(i) The weight, the fillings, the averaging and the free laws $\mu_j$ are symmetric. A symmetry that fixes $0$ maps the grid centred at $0$ to itself. So \eqref{e:mark-row} commutes with it, and so do the rows of divergences. In $\cV_D$ the fields $\gamma\mathsf C_\beta A$ and $\mathsf C_\beta\gamma A$ have the same limit in words. So their classes differ by $o(1)$ at fixed $h$, by the lower bound above. With \eqref{e:sc-row} the claim follows, with an error that is zero for $h\le h_1$.

(ii) The \emph{signs}. Take $C$ unitary and $B=C\gamma_5$. Since $\gamma_5^{\mathsf T}=C\gamma_5C^{-1}$ and $\overline C=-C^{-1}$, one has $\overline{\gamma_\nu}=B\gamma_\nu B^{-1}$ and $B^{\mathsf T}\overline CB=C$. So the antilinear multiplicative map $\mathsf K'$ with $\lambda\mapsto B\lambda$ that fixes real functions of the links preserves the weight. Let $\theta_\mu$ be the antilinear reflection that reverses products, with $\lambda\mapsto C\gamma_\mu\lambda$ at the reflected site. $r_\mu$ has the matrix $i\gamma_5\gamma_\mu$, with square one. For $\mu\ne\nu$ the matrices anticommute, so the $r_\mu$ commute on even words. $Bi\gamma_5\gamma_\mu=iC\gamma_\mu$. On a product of $n$ gluinos the reversal gives $(-1)^{n(n-1)/2}$. So $r_\mu\mathsf K'=i^n(-1)^{n(n-1)/2}\theta_\mu=i^{n^2}\theta_\mu$, and $\mathsf K'r_\mu=(-1)^nr_\mu\mathsf K'$. For even $n$ both factors are $1$, for all axes. The averaging respects these maps, so they pass to the lists, and $\mathsf K$ is the limit of $\mathsf K'$.
\end{proof}

\paragraph{The chiral rotation.} Let $\alpha=\pi/\hv$, $\mathsf s=e^{i\alpha\gamma_5}$, and $\mathsf z=\frac{a_j}2(\mathsf s-\mathsf s^{-1})$. By Lemma~\ref{CH:L5} each step intertwines the rotations on the whole algebra, and $\mathcal R_j^\alpha P_j=P_j$ by Proposition~\ref{P:chiral}. So if $\mathbf G$ is the mark of a combination of the $W_i$ and $\mathbf G'$ that of the rotated combination, then $P_j[\mathbf G']=\mathcal R_j^\alpha P_j[\mathbf G]$. At small fields, with $P_j=p_je^{-\frac12\lambda^{\mathsf T}CD_j\lambda-V_j}$, this reads $G'=P_j^{-1}\mathcal R_j^\alpha(P_jG)$. From $[\mathsf H,\lambda]=-2C^{-1}\partial$ one finds $\mathcal R_j^\alpha\lambda(\mathcal R_j^\alpha)^{-1}=\mathsf s\lambda+\mathsf zC^{-1}\partial$. So $G'$ is obtained from $G$ by putting
\begin{equation}\label{e:sc-rot}
 (\mathsf s-\mathsf zD_j)\lambda+\mathsf zC^{-1}\partial-\mathsf zC^{-1}(\partial V_j)
\end{equation}
for each factor $\lambda$, in the order of the product, and applying the result to $1$.

\begin{lemma}\label{L:sc-chiral}
For the cap $D$ one has $\mathsf c_j(\mathbf G')(\mathsf a',\psi)=\mathsf c_j(\mathbf G)\big(\mathsf a',(\mathsf s-\mathsf zD^0)\psi\big)+o(1)(\norm{\mathbf G}+\norm{\mathbf G'})$ as $b_j,n_j\to\infty$, with the free kernel $D^0$ of the level. In particular the parts in $\cV_D^{\Free}$ are related by the free rotation $\lambda\mapsto\mathsf s\lambda$.
\end{lemma}
\begin{proof}
\emph{Errors.} $D_j$ has bounded rows, and a derivative removes a leg. So each factor in \eqref{e:sc-rot} is bounded by $C(\kappa')$ as a map between the norms with a smaller $\kappa'$. If $\kappa\ge2C(\kappa')$, then the sum over the degree converges with $2^{-\deg}$, and this is used once. Cut $G$ and $G'$ at the same large distance, degree and background. By \eqref{e:mark-quiet} and the Gaussian moments the remaining parts are small uniformly in $j$. At bounded distance, scaled links and degree, Proposition~\ref{P:flow}(i) allows us to replace $D_j$ by $D^0$ and to drop $V_j$, with an error that tends to zero with $1/b_j$.

Put $\mathsf z_0=(\mathsf s-\mathsf s^{-1})/2$, $\mathsf l=\mathsf s-\mathsf z_0D^0$ and $\mathsf v=(D^0)^{-1}C^{-1}$. At the fixed cuts replacing $\mathsf z$ by $\mathsf z_0$ costs $O(1/b_j)$ times the norm by Proposition~\ref{P:flow}(iii). The derivative terms contract later factors. Thus the new covariance is
\[
 (\mathsf l\,\mathsf v+\mathsf z_0 C^{-1})\mathsf l^{\mathsf T}
 =(\mathsf s(D^0)^{-1}\mathsf s-\mathsf s\mathsf z_0)C^{-1}=\mathsf v .
\]
Indeed $(D^0)^{-1}-1/2$ anticommutes with $\gamma_5$ off zero momentum and the singularity is integrable. In the mean $\mathsf l\psi$ restore $\mathsf z$ at cost $O(1/b_j)$ on the fixed jet space, since $D^0\psi$ is constant. The uniform tails above give the stated error.
\end{proof}

If $D^0\psi$ is a constant source, then so is $D^0\gamma_5\psi=-\gamma_5D^0\psi+D^0\gamma_5D^0\psi=-\gamma_5D^0\psi$, since $D^0$ kills constants. So the substitution in Lemma~\ref{L:sc-chiral} preserves $\mathsf E_D$. Its second term replaces $\psi$, of weight $\frac32$, by a source of weight $\frac52$, so it raises the weight. Represent $A$ modulo divergences with $\widehat s=0$. After scaling the row of the rotated field is $\widehat y'=(\mathsf s+O(\frac1n))\widehat y+n^Do(1)(\abs{\widehat y}+\abs{\widehat y'})$. So $\widehat y'$ is bounded by $C\abs{\widehat y}$, and its class is $\mathsf s\widehat p$ up to $O(\delta+\frac1n)+n^Do(1)$. Here $o(1)$ refers to $b_j$ at fixed $n$. Include these bounds in the choice of $h_k$. This proves the first claim of (ii) for $\Z_{2\hv}$.

\paragraph{Rotations by every angle.} This uses only \eqref{e:fr-near}, the first claim of (ii), and \eqref{e:fr-power} for one remainder with $d=0$, which is shown below without the present paragraph. Let $X$ generate the rotations in the plane of $e_\mu,e_\nu$, let $\rho_h(g)=\mathsf R_hg\mathsf R_h^{-1}$, $\mathsf t_h=d\rho_h(X)$, and for $p,p'\in\cV_D^{\Free}$ of equal parity
\[
 \mathsf M^h_v(p,p')=\pi_0\big((\mathsf R_h^{-1}p)(hv)\,(\mathsf R_h^{-1}p')(0)\big)\in\C .
\]
By Proposition~\ref{P:fields}(d) $\pi_0$ is covariant. So in the sense of distributions in $v\ne0$
\[
 \mathsf M^h_v(\mathsf t_hp,p')+\mathsf M_v^h(p,\mathsf t_hp')+(Xv)\!\cdot\!\nabla\mathsf M^h_v(p,p')=0 .
\]
By \eqref{e:fr-power} with $n=1$, $q=0$, $d=0$, $s=a=1$ and $\Word(1)=1$, $\mathsf M^h_v(p,p')$ is the word up to $O(h^{1-\eta})\abs p\abs{p'}$. So by \eqref{e:fr-near} $\mathsf M^h_v\to\mathsf M_v$ locally uniformly. If $\norm{\mathsf t_h}$ is not bounded, a limit $\mathsf y$ of $\mathsf t_h/\norm{\mathsf t_h}$ along a subsequence has norm one and
\begin{equation}\label{e:sc-inf}
 \mathsf M_v(\mathsf yp,p')+\mathsf M_v(p,\mathsf yp')=0\qquad(v\ne0) .
\end{equation}
If it is bounded, the same holds for each limit $\mathsf y$ of $\mathsf t_h-X$, since $X$ satisfies the equation for $\mathsf M$.

\emph{$\mathsf y$ commutes with $\Spin(4)$.} Let $\mathfrak y$ be the complex space of solutions of \eqref{e:sc-inf}. $\mathsf y\mapsto\theta_0\mathsf y\theta_0$ is an antilinear involution of $\mathfrak y$, since $\theta_0$ maps free pairs to their conjugates with the reflected points in the other order. So $\mathfrak y=\mathfrak y_0+i\mathfrak y_0$ with the real space $\mathfrak y_0$ of those that commute with $\theta_0$. For $\mathsf y\in\mathfrak y_0$ the maps $e^{t\mathsf y}$, $t\in\R$, belong to the group of Lemma~\ref{L:fr-K}. So they commute with $\Spin(4)$.

\emph{$\mathsf y=0$.} Let $\gamma$ be the rotation by $\pi$ in a plane of $e_\mu$ and a third axis. It is a lattice rotation and $\gamma X\gamma^{-1}=-X$. So $\rho_h(\gamma)\mathsf t_h\rho_h(\gamma)^{-1}=-\mathsf t_h$. By the first claim of (ii) $\rho_h(\gamma)\to\gamma$. Hence $\gamma\mathsf y\gamma^{-1}=-\mathsf y$ in both cases. As $\mathsf y$ commutes with $\gamma$, $\mathsf y=0$. So $\mathsf t_h$ is bounded and tends to $X$, for each plane. Every $g\in\Spin(4)$ is the exponential of an element of a bounded set of the Lie algebra. So $\rho_h(g)\to g$ uniformly. \qed

\subsection{One cluster on the reference cube}

Let $P=\prod_jA_j(x+hv_j)$, with $v$ in a compact set of distinct points, and $M=\prod_j\abs{A_j}_h$. Use a good grid for $x$ and the points of the cluster, and the representatives in \eqref{e:sc-marks}. The internal distances are at least $ch$. By Lemma~\ref{L:sc-transport}(ii), followed by a bounded number of packets, $P$ is a sum of stars of cost $CM$ at a unit $u_0=C'h$. Here $C'$ is so large that all points of the cluster lie in the cell of $x$, as $x$ is good. Choose $u_0$ at a packet output. At the units $u\le u_0$ the cost is at most $CM(u_0/u)^K$.

\begin{lemma}[Absorption]\label{L:sc-absorb}
Let $L$ be given, and let $B_*$ be large. At the units $u_0t$, $t=r^k$, the part of $P$ that has not joined any other field is $\sum_{w\le t}\mathcal T_{w\to t}\mathbf G_w$ plus stars at one place, where $\mathbf G_w$ is a single mark and $\mathcal T_{w\to t}$ the product of the packets in between. The cost of the stars and the norm $\norm{\mathbf G_t}$ are at most $CMt^{-L}$.
\end{lemma}
\begin{proof}
Use the first step of the proof of Lemma~\ref{pt:fit} with $v_0=u_0\ell$. The product of the multipliers gives $\mathbf G_1$ at once. Each further split after $k$ packets gives $\mathbf G_{r^k}$. For the remaining stars choose the floor so the factor from Theorem~\ref{T:insert}(ix), including the cost of a split, is at most $r^{-L}$. One can use a larger $L$ throughout.
\end{proof}

\begin{lemma}[Subtraction]\label{L:sc-sub}
Let $0\le d\le D$ have the parity of $P$, and $p=d+1-\eps$. For each $\beta$ and each good grid there is $Q\in\mathsf C_\beta\cV_d$, up to divergences, at the place $x$, such that on the reference cube the part of $P-Q$ that has not joined any other field is a sum of single marks and stars at one place, of cost at most $CMt^{-p}$ at the units $u_0t$, $t\ge1$, and at most $CM(u_0/u)^K$ at the units $u\le u_0$.
\end{lemma}
\begin{proof}
Take for $Q$ the grid subtraction $Q'$ in the proof of Lemma~\ref{pt:fit}, before fitting by fixed partners. Use $v_0=u_0\ell$, loss $\delta=\eps$ there and $L>d+2$ in Lemma~\ref{L:sc-absorb}. By Proposition~\ref{P:fields}(f) the bare columns through $d$ give exactly $\mathsf C_\beta\cV_d$ modulo divergences.

For $d\ge3$ the mark entering at ratio $w$ leaves a residual $\mathbf E$ with zero row after removal of $\mathbf H_j\mathsf c_j(\mathbf G_w)$. At the next step the row $e$ to be removed has $\abs e\le\tau_j\norm{\mathbf E}$ by \eqref{e:fl-row}. The residual bound of Lemma~\ref{pt:fit}, including all later subtractions, gives the total cost
\[
 CM\Big(\sum_{w\le t}w^{-L}(t/w)^{-p}+
          \sum_{w>t}w^{-L}(w/t)^{d+\eps}+t^{-L}\Big)
 \le C'Mt^{-p}.
\]
The sums are over powers of $r$. Before $u_0$ the subtractions cost $CM(u_0/u)^{d+\eps}$ by Lemma~\ref{L:sc-list}. Increase $K$ to include this exponent.

For the even caps below three the same construction retains only the scalar increments. For odd $d\le5/2$ it takes $Q=0$. Indeed through $7/2$ there is one odd weight and no source. The products of curvature and spinor give $(3,0)_1,(1,0)_1,(1,2)_1$ and their mirrors, once each. Three spinors have weight $9/2$. Replacing either letter of a pair by its source raises the weight to $9/2$. Thus the two contraction factors in the proof of Lemma~\ref{pt:fit} are $Cr^{-3+\eps'}$ and $Cr^{-7/2+3\eps'}$ respectively. Choose $3\eps'<\eps$ before fixing $r$. Both suffice for their respective $p$. The construction also applies to a single mark entering at $u_0$, with just $w=1$.
\end{proof}

\subsection{Sizes: proof of (iv)}

\emph{The size.} Let $A\in\cV_d$ and $\abs A=1$. For $d<3$ there is only the unit. Let $d\ge3$, and use the rows of the cap $d$. $\mathsf C_\beta A$ is a combination of the $W_i$ with $w_i\le d$. At a small fixed $h_1$ its class modulo the $W_i$, $i\in\mathsf I_d$, is bounded, by the upper bound above for the cap $d$. So modulo these divergences it has a mark of norm at most $C$ at the unit $h_1/n_0$. By Lemma~\ref{L:sc-list} for the cap $d$ this mark has norm at most $C(h_1/h)^{d+\eps}$ at the unit $h/n_0$. This bounds its row for the cap $D$, hence its class modulo all divergences. With \eqref{e:sc-two} $\abs A_h\le Ch^{-d-\eps}$. For $h>h_1$ there are finitely many maps.

\emph{Words.} In \eqref{e:fr-power} take $n=0$, $a=1$, and for $s$ the largest power of $3$ up to $r'$. Use the size. This is \eqref{e:sc-size}. The proof of \eqref{e:fr-power} below for $n=0$ uses no remainder.

\emph{Coefficients.} First take a basis of definite parity adapted to the weights. A change to any adapted basis uses only weights at least $w$ in the coefficient of weight $w$. Let $w$ be a weight, $w\ge3$, and $d=w-1$. Split $A$ by parity and take the part with the parity of $2w$. Represent $\mathsf C_\beta A$ by \eqref{e:sc-marks}, and apply the proof of Lemma~\ref{L:sc-sub} to this single mark at the unit $h/n_0$ and the cap $d$. There is $Q\in\mathsf C_\beta\cV_d$ up to divergences such that the mark of $\mathsf C_\beta A-Q$ at the unit $h_1/n_0$ has norm at most $C(h/h_1)^{d+1-\eps}\abs A_h$. This is a field of $\mathsf C_\beta\cV_D$ up to divergences, with a class of this size at the fixed distance $h_1$. So by the lower bound its coefficients in the basis $O_i$ are at most $Ch^{w-\eps}\abs A_h$. Those with $w_i\ge w$ are the coefficients of $A$. The coefficient of the unit is $\Word(A)$ minus the contributions of the other fields, and $\abs{\Word(A)}\le C\abs A_h$ by \eqref{e:fr-near}. \qed

\subsection{Several remainders on a small cube: proof of (iii)}

If $h$, and so $s$ and $a$, are bounded below, then \eqref{e:fr-power} holds with some constant, since the words are continuous at separate points. So let $h$ be small, and $c_*$ small.

\paragraph{Change of the torus.} The cube $\mathcal N_a$ and the reference cube have a common lift of a ball of radius $ca$. Carry the cluster $P^i-Q_i$ of Lemma~\ref{L:sc-sub} on both, with the \emph{same} $Q_i$, that of the reference cube. Let $M_i$ be its $M$.

\begin{lemma}\label{L:sc-torus}
On $\mathcal N_a$ the part of $P^i-Q_i$ that has not joined any other field has at the units $u\le c_2s$ a cost of at most $CM_i\big(\frac hs\big)^{p_i}\big(\frac su\big)^K$, where $p_i=d_i+1-\eps$ and $K\ge p_i$.
\end{lemma}
\begin{proof}
Compare the two evolutions packet by packet: up to the unit $v$ take the one on the reference cube, in the packet at $v$ the difference of Lemma~\ref{mk:period} including the multiplication at its output as in the proof of \eqref{pt:fiterror}, and afterwards the one on $\mathcal N_a$. By Theorem~\ref{T:insert}(x) with $n=ca/v$ the commutator at $v$ costs at most $Ce^{-c'a/v}$ times the cost at $v$ on the reference cube. Joins with a tree longer than $n/8$ obey the same bound on each side, by \eqref{e:fl-join}. The extra term for multiplication costs $C_r e^{-c'a/v}$ times the incoming cost of the stars in Lemma~\ref{L:sc-absorb}, with $L>p_i$. The later singles have bounded transport by Lemma~\ref{L:sc-transport}(i), and the remaining stars sum geometrically by (ix).

For $v\le u_0$ the cost on the reference cube is at most $CM_i(u_0/v)^K$. The sum of the differences is at most $CM_i\sum_v(u_0/v)^Ke^{-c'a/v}\le CM_ie^{-c''a/u_0}$. If $u=u_0t\le c_2s\le c_2a$, this is at most $CM_it^{-p_i}$. For $v=u_0w\ge u_0$ the cost on the reference cube is that of the \emph{signed} expression $P^i-Q_i$, at most $CM_iw^{-p_i}$. So the sum is at most
\[
 CM_i\sum_{w\le t}w^{-p_i}e^{-c'a/(u_0w)}\le CM_i\,t^{-p_i}\sum_{k\ge0}r^{kp_i}e^{-c'r^k/c_2}\le CM_i\,t^{-p_i} .
\]
So at $u=u_0t$ the cost on $\mathcal N_a$ is at most $CM_it^{-p_i}\le CM_i(h/u)^{p_i}=CM_i(h/s)^{p_i}(s/u)^{p_i}$. At $u\le u_0$ it is at most $CM_i(u_0/u)^K\le CM_i(h/s)^{p_i}(s/u)^K$, since $K\ge p_i$.
\end{proof}

Here it matters that the differences are measured in the norm of full marks and with a rate that is the same for all $b_j\ge B_*$. At early levels $b_j$ is of the order of $\log\frac1{u_j}$, and a separate bound of the rough parts by $e^{-\gamma b_j}$ would be much larger than $e^{-ca/u_j}$.

\paragraph{The groups.} Take a grid that is good for all points, and the field $B_l$ with a representative of size $C\abs{B_l}_s(1+s/u)^{D+\eps}$ at the units $u\le c_2s$, by \eqref{e:sc-marks}. Carry each cluster $P^i-Q_i$ and each $B_l$ by itself as long as no two of these groups have joined. The distances of the groups are at least $s/2$ for small $c_*$. By \eqref{e:fl-join} the first join between groups at the unit $u$ costs $Ce^{-cs/u}$. At this time each group has its cost from Lemma~\ref{L:sc-torus}. So all terms at the unit $c_2s$, joined or not, cost together at most
\begin{equation}\label{e:sc-groups}
 C\Big(1+\sum_{u\le c_2s}\Big(\frac su\Big)^{K'}e^{-cs/u}\Big)\prod_iM_i\Big(\frac hs\Big)^{p_i}\prod_l\abs{B_l}_s ,
\end{equation}
and the sum is bounded. Every group has its gain before the join, also those that do not take part in it. Transport this to the last level by Lemma~\ref{L:sc-transport}(i), and use \eqref{e:last}. So
\begin{equation}\label{e:sc-bare}
 \Big|\Word_{\mathcal N_a}\Big(\prod_i(P^i-Q_i)\prod_lB_l(z_l)\Big)\Big|\le C\Big(1+\log\frac1a\Big)^K\prod_iM_i\Big(\frac hs\Big)^{p_i}\prod_l\abs{B_l}_s
\end{equation}
for the lattice words at large $\beta$. An image of a remainder under a reflection is treated in the same way: the averaging commutes with the reflection, so the image of $P^i-Q_i$ has the cost of $P^i-Q_i$ in the reflected grid. For $n=0$ \eqref{e:sc-bare} is \eqref{e:fr-power}.

\paragraph{Change of the fit.} $Q_i$ depends on $\beta$ and on the grid. Use \eqref{e:sc-bare} on the reference cube for one cluster and one field $B\in\cV_D$ at a small fixed distance $s_1$. For $\abs B=1$
\begin{equation}\label{e:sc-fit}
 \abs{\Word((P^i-Q_i)B)}\le CM_ih^{p_i} .
\end{equation}
The pairs at the distance $s_1$ separate the points of $\cV_D$, by \eqref{e:fr-near}. So the coefficients of $Q_i$ stay bounded as $\beta\to\infty$. Along a subsequence $Q_i$ tends in words to a field of $\cV_{d_i}$, which we denote by $Q_i$ again. We may take the same subsequence for the finitely many words in which some of the clusters are replaced by fields of a basis.

Compare $Q_i$ with $\pi P^i=\pi_{d_i}P^i$. Expand $A_{ij}$ in an adapted basis. By \eqref{e:expansion} and the bound of the coefficients in (iv)
\[
 \abs{\Word((P^i-\pi P^i)B)}\le C\,h^{d_i+1-\eps}\,\prod_j\abs{A_{ij}}_h ,
\]
since a product of basis fields of the weights $w_{j}$ has the error $h^{d_i+1-\sum w_j-\eps}$ and the coefficients give $h^{\sum w_j-\eps}$. With \eqref{e:sc-fit} the pairs of $Q_i-\pi P^i\in\cV_{d_i}$ with all $B$ are at most $CM_ih^{d_i+1-\eps}$. So $\abs{Q_i-\pi P^i}\le CM_ih^{d_i+1-\eps}$, and by the size in (iv)
\begin{equation}\label{e:sc-change}
 \abs{Q_i-\pi P^i}_s\le CM_ih^{d_i+1-\eps}s^{-d_i-\eps}\le CM_i\Big(\frac hs\Big)^{d_i+1-\eps} .
\end{equation}
Write $R^i=(P^i-Q_i)+(Q_i-\pi P^i)$ and multiply out. The second term is a single field at $x_i$ with the size \eqref{e:sc-change}, and it takes the place of some $B_l$ in \eqref{e:sc-bare}. For a reflected remainder the size of the reflected field is the same up to a constant, by the first claim of (ii). With $(1+\log\frac1a)^K\le Ca^{-\eta}$ and $\eps$ small against $\eta$ this is \eqref{e:fr-power}. \qed

\subsection{Coefficients at trivial links}

\begin{lemma}\label{L:sc-flat}
Let $G_\beta$ be even combinations of the $W_i$ with $w_i\le3$. Take $j$ at a packet end, including zero. Let $m_j$ be the multiplier of $G_\beta$ at the level $j$, at the centre of its cells, $a_\pm(m_j)$ the coefficients of $\lambda_\pm^{\mathsf T}C\lambda_\pm$ in $m_j(1,\lambda)$ on constants, and $y_{j,\pm}$ those in the row $y_j$ for the cap $3$.
\begin{enumerate}[label=(\roman*),nosep]
\item $\abs{a_\pm(m_j)-y_{j,\pm}}\le o(1)\abs{y_j}$ as $b_j,n_j\to\infty$.
\item Suppose the words of $G_\beta$ converge to those of $0\ne A\in\cV_3$. Let $G_\beta$ be invariant under the lattice rotations and of charge $2$ under $\mathcal R_0^{\pi/\hv}$, and let $\abs{a_-(m_j)}\le o(1)\abs{a_+(m_j)}$. Then the coordinate of $\mathsf R_hA$ at $\bl\bl$ is $o(1)$ times that at $\lambda\lambda$ as $h\to0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The even part of $\mathsf I_3$ is zero: a constant source of the links is a vector of the adjoint representation, and there is no invariant linear form on it. If the number of packets tends to infinity, go back $k$ packets, $R=r^k$. By Lemma~\ref{L:sc-list} for the cap $3$ the mark there has norm at most $CR^{3+\eps}\abs{y_j}$. So by Lemma~\ref{mk:flatread} the difference is at most $(CR^{-4+\eps}+\tau_{j,k})\,CR^{3+\eps}\abs{y_j}$. Let first $b_j,n_j\to\infty$ and then $R\to\infty$.

Otherwise it suffices by subsequences to treat a fixed number of packets. Normalize the initial coefficients to norm one. In the free limit the multiplier is a constant plus a quadratic spin polynomial independent of links. Indeed only bilinears enter besides the unit, with uncontracted letters $(1-D_0^0/2)\lambda$ by Lemma~\ref{pt:jets}. Each free conditional mean preserves this form by linear substitution and contraction. On constant spinors its quadratic coefficient is exactly the row coefficient, since contractions affect only the constant. This calculation gives both limits. Cut to fixed boxes and bounded scaled links at each of the finitely many steps. Lemma~\ref{mk:lim}(i) gives the conditional means there and Lemma~\ref{mk:read} the rows. The moment bounds remove the link cuts, and \eqref{e:mark-quiet} removes the leg cuts uniformly by bounded transport. Long terms cost $O(b_j^{-7})$. Thus the difference is $o(1)$ in this normalization. The initial inverse bound and \eqref{e:sc-step} bound $\abs{y_j}$ below for this fixed number of packets.

(ii) The type $(1,1)$ is excluded by the lattice rotations. The part of $y_j$ at the unit is $o(1)\abs{y_j}$ by Lemma~\ref{L:sc-chiral}, as $2\not\equiv0$ modulo $2\hv$. So by (i) $\abs{y_{j,-}}\le o(1)\abs{y_{j,+}}$. The words of $G_\beta$ and of $\mathsf C_\beta A$ have the same limit, so $\mathsf R_hA=\lim[n(h)^{-w}\mathsf c_j(G_\beta)]$ by the lower bound in the construction. The mark of $G_\beta$ has norm at most $C\abs{y_j}$. So the coordinates of its row for the cap $D$ of weight larger than three are, after scaling, at most $\frac Cn$ times those of weight three, and the rows of divergences change the class by less than this. Both coordinates in question are multiplied by $n(h)^{-3}$. Let $h\to0$.
\end{proof}

\section{Short distance: proof of Proposition~\ref{P:frames}}\label{S:pf-frames}

Nothing in this section depends on the group beyond the number $\hv\ge2$. Fix a cap $D$ and a number $m_*$ of fields that are as large as needed. All fields are in $\cV_D$. We use the maps $\mathsf R_h$ and the norms $\abs A_h=\abs{\mathsf R_hA}$ of Lemma~\ref{L:scale}. We take the sides of $x_0$ to be at least one and put the origin in the centre of each torus. Words are graded symmetric in their fields.

\subsection{Notation}

\paragraph{Free words.} $\Free(\cdots)$ denotes the words of the free theory on $\R^4$. Elements of $\cV_D^{\Free}$ are Wick ordered, so $\Free(a(y))$ is the coefficient of $1$ in $a$. Let $\cV_D^{\Free}=\bigoplus_wW_w$ be the decomposition by weight and $\mathsf D_t=t^{-w}$ on $W_w$. Then
\begin{equation}\label{e:fr-scaling}
 \Free\big(\textstyle\prod a_i(ty_i)\big)=\Free\big(\prod(\mathsf D_ta_i)(y_i)\big),\qquad t>0 .
\end{equation}

\paragraph{Reflections.} Let $\vartheta_\mu$ be the reflection $y_\mu\mapsto-y_\mu$. The antilinear reflection of lattice fields, which reverses the order of products, gives antilinear maps $\theta_\mu$ of $\cV_D$ and of $\cV_D^{\Free}$ that preserve every $\cV_d$, with $\overline{\Word(A_1(x_1)\cdots A_n(x_n))}=\Word(\theta_\mu A_n(\vartheta_\mu x_n)\cdots\theta_\mu A_1(\vartheta_\mu x_1))$ on antiperiodic tori. On a gluino we take $\theta_\mu\lambda=C\gamma_\mu\lambda$. This is the sign for which the free pair $\gamma\!\cdot\!x\,C^{-1}/(2\pi^2\abs x^4)$ is positive when the reflected field stands on the left at the \emph{larger} coordinate. In Lemma~\ref{L:layers} the reflected field stands at the smaller coordinate, and there the other sign is used. The two maps differ by the parity and agree on even words. On the free list $\theta_\mu$ commutes with the rotations that fix the axis $e_\mu$. In the free theory $\theta_0a=a^*$ is the adjoint of the field $a$, and
\[
 \ang ab_0:=\Free\big((\theta_0a)(e_0)\,b(-e_0)\big)=\big(e^{-H}a(0)\Omega,\;e^{-H}b(0)\Omega\big)
\]
is a \emph{positive definite} form on $\cV_D^{\Free}$: the wave functions of $a(0)\Omega$ are the values of the polynomial $a$ on products of independent solutions of the free equations, and these vanish only if $a=0$ modulo the equations.

\subsection{Maps that preserve the free pairs}

\begin{lemma}\label{L:fr-K}
Let $\mathsf K$ be the group of linear maps $N$ of $\cV_D^{\Free}$ that commute with $\theta_0$ and satisfy $\Free(Na(y)Nb(y'))=\Free(a(y)b(y'))$ for all $a,b$ and $y\ne y'$. Then $\mathsf K$ is compact, and its elements commute with the weight, with $\Spin(4)$ and with all $\theta_\mu$.
\end{lemma}
\begin{proof}
$N$ preserves the positive form $\ang\cdot\cdot_0$. So $\mathsf K$ is a closed subgroup of a unitary group.

\emph{Weight.} Let $a\in W_w$ and $Na=\sum a_{w'}$. By \eqref{e:fr-scaling}
\[
 t^{-2w}\ang aa_0=\Free((\theta_0Na)(te_0)Na(-te_0))=\sum_{w',w''}t^{-w'-w''}\ang{a_{w'}}{a_{w''}}_0 .
\]
The highest and the lowest weight in $Na$ give the terms that dominate for $t\to0$ and $t\to\infty$, with positive coefficients. So both are equal to $w$.

\emph{Rotations.} The free theory is a Wightman theory. The group $\SL(2,\C)$ acts on the list by a representation $\tau$ of finite dimension, which commutes with $a\mapsto a^*=\theta_0a$, and $\langle(\tau_\Lambda a)(\Lambda x)(\tau_\Lambda b)(0)\rangle=\langle a(x)b(0)\rangle$ for real $x$. By analytic continuation $N$ preserves the real time pairs, and conversely. So $\tau_\Lambda N\tau_\Lambda^{-1}\in\mathsf K$ for all $\Lambda$, and this orbit is bounded. Let $\Lambda=e^{sB}$ be the boosts in one direction. $\tau$ of $B$ is diagonalizable with real eigenvalues $\beta_i$, and the block $N_{ij}$ of $N$ is multiplied by $e^{s(\beta_i-\beta_j)}$. This is bounded for $s\in\R$ only if $N_{ij}=0$ for $\beta_i\ne\beta_j$. So $N$ commutes with all boosts, hence with $\SL(2,\C)$, since boosts generate it. The complex span of its Lie algebra contains that of $\Spin(4)$. Finally $\theta_\mu=\pm g\theta_0g^{-1}$ on fields of one parity, for a rotation $g$ with $ge_0=e_\mu$.
\end{proof}

By the lemma there is an inner product on $\cV_D^{\Free}$ for which $\mathsf K$, $\Spin(4)$, $\Z_{2\hv}$ and $\mirror$ are unitary and different weights are orthogonal: average $\sum_w\ang{a_w}{b_w}_0$ over the last three groups. From now on $\abs\cdot$ is its norm.

\begin{lemma}\label{L:fr-near}
Let $N_h$ be linear maps of $\cV_D^{\Free}$ and $\delta'(h)\to0$ such that for $\abs a=\abs b=1$ and $(y,y')$ in a compact set that is a neighbourhood of $(e_0,-e_0)$
\[
 \abs{\Free(N_ha(y)N_hb(y'))-\Free(a(y)b(y'))}\le\delta'(1+\norm{N_h}^2),\qquad \norm{N_h\theta_0-\theta_0N_h}\le\delta'(1+\norm{N_h}) .
\]
Then $N_h$ is bounded and its distance to $\mathsf K$ tends to zero. The same holds with $\theta_\mu$ and $e_\mu$ for $\theta_0$ and $e_0$.
\end{lemma}
\begin{proof}
The two bounds give $\ang{N_ha}{N_ha}_0=\ang aa_0+O(\delta'(1+\norm{N_h}^2))$. The form is positive definite, so $\norm{N_h}$ is bounded for small $h$. A limit point $N$ commutes with $\theta_0$ and preserves the pairs on an open set. Free pairs are real analytic for $y\ne y'$, a connected set. So $N$ preserves all pairs, and it is injective. Hence $N\in\mathsf K$. For $\mu\ne0$ the group obtained with $\theta_\mu$ is conjugate to $\mathsf K$ by a rotation, so it is $\mathsf K$ by Lemma~\ref{L:fr-K}.
\end{proof}

\subsection{One step in the scale}

\begin{lemma}\label{L:fr-step}
$\mathsf R_{h/3}\mathsf R_h^{-1}=3^{w}(K_h+o(1))$ with $K_h\in\mathsf K$, where $3^w$ acts on $W_w$ as multiplication by $3^w$.
\end{lemma}
\begin{proof}
Read $\Word(A(hy)B(hy'))$ by \eqref{e:fr-near} at the scale $h$ and at the scale $h/3$ with the points $3y,3y'$. By \eqref{e:fr-scaling} $N_h=\mathsf D_3\mathsf R_{h/3}\mathsf R_h^{-1}$ satisfies the first hypothesis of Lemma~\ref{L:fr-near}. The second follows from Lemma~\ref{L:scale}(ii) at both scales. $\mathsf D_3^{-1}=3^w$.
\end{proof}

\subsection{Weights, and the definition of the frames}

\begin{lemma}\label{L:fr-flag}
For each $d\le D$ the orthogonal projection on $\mathsf R_h\cV_d$ tends to that on $\cV_d^{\Free}$. Moreover $\mathsf R_h1\to1$.
\end{lemma}
\begin{proof}
Let $e=\mathsf R_hA$, $A\in\cV_d$, and let $e_>$, $e_\le$ be its parts of weight above and up to $d$. Suppose $\abs{e_>}\ge\zeta\abs{e}$, $\zeta<1$. By Lemma~\ref{L:fr-step}, if $h\le h(\zeta)$ this relation persists when $h$ is replaced by $h/3$, and $\abs{e_>}$ grows at least by $3^{d+1/4}$. By induction $\abs A_{3^{-n}h}\ge\zeta3^{n(d+1/4)}\abs A_h$ for all $n$. This contradicts $\abs A_{3^{-n}h}\le C(3^{-n}h)^{-d-\eps}\abs A$ with $\eps<\frac14$, which is Lemma~\ref{L:scale}(iv). So $\abs{e_>}/\abs e\to0$ uniformly on $\mathsf R_h\cV_d$. The dimensions of $\mathsf R_h\cV_d$ and $\cV_d^{\Free}$ agree, and the first claim follows. For $d=0$ it says that $\mathsf R_h1$ is near a multiple of $1$. \eqref{e:fr-near} with $m=1$ and $\Word(1)=1$ gives the factor.
\end{proof}

\paragraph{Definition of $\varphi_h$.} Let $q^d$ be the projections on the spaces $W_d$ and $q^d_h$ those on the orthogonal complement of $\mathsf R_h\cV_{d-1/2}$ in $\mathsf R_h\cV_d$. By Lemma~\ref{L:fr-flag} $T_h=\sum_dq^dq_h^d\to1$, and $T_h\mathsf R_h\cV_d=\cV_d^{\Free}$ for small $h$. Multiply the term $d=0$ by a factor near one such that $T_h\mathsf R_h1=1$. Let $\mathsf G$ be the compact group generated by $\Spin(4)$, $\Z_{2\hv}$ and $\mirror$, which acts on both lists, and put
\[
 \mathsf R''_h=\int_{\mathsf G}\gamma^{-1}\,T_h\mathsf R_h\,\gamma\,d\gamma,\qquad\varphi_h=(\mathsf R''_h)^{-1},\qquad\vp\in3^{-\mathbb N},\ \vp\to0 .
\]
By Lemma~\ref{L:scale}(ii) $T_h\mathsf R_h\gamma(T_h\mathsf R_h)^{-1}\to\gamma$ uniformly. So $\mathsf R_h''(T_h\mathsf R_h)^{-1}\to1$. Hence $\varphi_h$ exists for small $h$, maps $\cV_d^{\Free}$ onto $\cV_d$ for each $d\le D$, commutes exactly with $\mathsf G$, and sends $1$ to $1$. Also
\begin{equation}\label{e:fr-Rphi}
 \mathsf R_h\varphi_h\to1,\qquad\varphi_{h/3}^{-1}\varphi_h=3^w(K_h+o(1)),\qquad \theta_\mu\varphi_h=\varphi_h(\theta_\mu+o(1)) .
\end{equation}
If $D$ tends to infinity slowly with $h\to0$, one family serves for all $d$.

\subsection{The four statements}

\begin{proof}[Proof of Proposition~\ref{P:frames}]
\emph{(a)} is \eqref{e:fr-near} with $\mathsf R_\vp\varphi_\vp\to1$. It holds for any fixed number of fields, if $m_*$ is at least this number.

\emph{(b)} Let $a\in\cV_d^{\Free}$, $d+1\le D$, and $c_\vp=\vp\varphi_\vp^{-1}\partial_\mu\varphi_\vp a\in\cV_{d+1}^{\Free}$. Take $\psi\in C_c^\infty$ with support near a point $y_0\ne0$ and $b\in\cV_D^{\Free}$. Since $\partial_\mu$ on lists is the derivative of words,
\[
 \int\psi(y)\,\Word\big((\varphi_\vp c_\vp)(\vp y)(\varphi_\vp b)(0)\big)dy=-\int\partial_\mu\psi(y)\,\Word\big((\varphi_\vp a)(\vp y)(\varphi_\vp b)(0)\big)dy .
\]
By (a) the right side tends to $\int\psi\,\Free(\partial_\mu a(y)b(0))$, and the left side is $\int\psi\,\Free(c_\vp(y)b(0))+o(1)\abs{c_\vp}$. Since the free pair is not degenerate, finitely many $b$ and $\psi$ separate the points of $\cV_{d+1}^{\Free}$. So $\abs{c_\vp-\partial_\mu a}\le o(1)(1+\abs{c_\vp})$, and $c_\vp\to\partial_\mu a$.

\emph{(c)} $\varphi_h$ maps a symmetry class of $\cV^{\Free}_d$ onto the same class of $\cV_d$. If all free fields of the class have weight $k$, then by \eqref{e:fr-Rphi} $\varphi_{h/3}^{-1}\varphi_h$ on the class is $3^k$ times a map that is unitary up to $\omega_h\to0$. Hence
\[
 \norm{\varphi_\vp^{-1}}\le C\vp^{-k}\prod(1+\omega_{h}),\qquad\norm{\varphi_\vp}\le C\vp^{k}\prod(1+\omega_h)
\]
on the class, with products over the $\log_3\frac1\vp$ steps. As $\omega_h\to0$, they are at most $C\vp^{-\eps}$.

\emph{(d)} Let $\abs{a_j}=1$, $h=\vp$, $s=\vp\Lambda$ with $\Lambda\ge1/c_*$, $a=1$ and $\eta=\frac12$ in \eqref{e:fr-power}. By \eqref{e:fr-Rphi} $\abs{\varphi_\vp a_j}_\vp\to\abs{a_j}$. Let $3^m$ be the largest power of $3$ up to $\Lambda$, up to one step. By \eqref{e:fr-Rphi}, used $m$ times, and since $m$ is fixed when $\vp\to0$,
\[
 \limsup_{\vp\to0}\abs{\varphi_\vp b}_{s}\le C3^{-mw_b}\le C'\Lambda^{-w_b} .
\]
Here the elements $K_h$ do not change the weight of $b$. So the word in \eqref{e:C2prime} has a limsup of at most $C\Lambda^{-(d+1/2)}\Lambda^{-w_b}$. This is the claim with $\delta=\frac12$. $C$ is uniform for $v$ in a compact set of distinct points, so the same holds for integrals over such a set. No factor $\vp^{-\eps}$ occurs, because the fields are measured at the scale $\vp$ itself.
\end{proof}

\subsection{Sizes of fields and of coefficients}

We state what the later sections use. A \emph{basis adapted to the weights} is a basis $O_i$ of $\cV_D$ such that the $O_i$ with $w_i\le d$ are a basis of $\cV_d$.

\begin{lemma}\label{L:sizes-h}
Let $\eta>0$. (i) $\abs A_h\le Ch^{-d-\eta}\abs A$ for $A\in\cV_d$ and $0<h\le1$. (ii) Let $P_h$ be a product of fields $A_j$ at the points $x+hv_j$, $d\le D$ of its parity, and $\pi_dP_h=\sum_{w_i\le d}c_iO_i(x)$. Then $\abs{c_i}\le Ch^{w_i-\eta}\prod_j\abs{A_j}_h$. If $A_j\in\cV_{k_j}$ are of size one and $k=\sum k_j$, then $\abs{c_i}\le Ch^{w_i-k-\eta}$. (iii) $\varphi_\vp^{-1}\pi_dP_\vp\to\pi_d^{\Free}\prod a_j(v_j)$ for $P_\vp=\prod(\varphi_\vp a_j)(\vp v_j)$.
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{L:scale}(iv).

(iii) Let $q_\vp=\varphi_\vp^{-1}\pi_dP_\vp$, let $q$ be the free projection, and pair both with $\varphi_\vp b$ at $\vp\Lambda y$. By (a), by (d), and by the expansion in the free theory,
\[
 \abs{\Free((q_\vp-q)(0)b(\Lambda y))}\le C\Lambda^{-d-1/2-w_b}\abs b+o_\Lambda(1)(1+\abs{q_\vp})\abs b .
\]
By \eqref{e:fr-scaling} and since the free pair is not degenerate, the part of weight $w$ of $q_\vp-q$ is at most $C\Lambda^{w-d-1/2}+o_\Lambda(1)(1+\abs{q_\vp})$. Let $\vp\to0$ and then $\Lambda\to\infty$. Since $w\le d$, $q_\vp\to q$.

(ii) By linearity let the $\mathsf R_hA_j$ be of size one. The proof of (iii) at one fixed $\Lambda$ shows that $\varphi_h^{-1}\pi_dP_h$ is bounded for small $h$. The coefficients $c_i$ with $w_i=w$ are found in $\cV_d/\cV_{w-1/2}$. There $\varphi_h$ acts from $\cV_d^{\Free}/\cV_{w-1/2}^{\Free}$, and by \eqref{e:fr-Rphi} $\varphi_h^{-1}\varphi_{h/3}=(K_h^{-1}+o(1))3^{-w'}$ has norm at most $3^{-w}(1+o(1))$ on this quotient, since all weights $w'$ in it are at least $w$. So $\varphi_h$ has norm at most $Ch^{w-\eta}$ there. For $h_0\le h\le1$ the points $hv_j$ stay in a compact set of distinct points, and $\pi_dP_h$ depends continuously on them by Proposition~\ref{P:fields}(d). The last claim follows from (i).
\end{proof}

\begin{remark}[The factor $\vp^{-\eps}$]\label{R:fr-log}
The factor $\vp^{-\eps}$ in (c) cannot be dropped for every field. By Lemma~\ref{L:S} $S=s_\vp\varphi_\vp(\lambda\lambda+o(1))$, and $\vp^3s_\vp\to0$ by Lemma~\ref{L:ax-sizes}. So $\vp^{-3}\varphi_\vp$ is not bounded on the line of $S$, also if $\hv=2$. On the traceless part of the stress it is bounded. Put $t_\vp=\vp^4\varphi_\vp^{-1}T$. The flux of $T$ is $\partial$ exactly, by Proposition~\ref{P:charges}(a). So by (a), (b) the free flux of $t_\vp$ tends to $\partial^{\Free}$. Its two parts $F\bF$ and $\lambda\partial\bl$ are fixed by the fluxes about $F\!\cdot\!F$ and $\lambda\lambda$. Hence the traceless part of $t_\vp$ tends to the free stress.

The isomorphisms are not unique. They may be changed by linear maps that preserve all free words, fix $1$ and commute with $\mathsf G$, for example by the change of sign of $F$ and $\bF$ at fixed $\lambda,\bl$. Such a map commutes with $\partial$. The change of sign replaces $\kappa_\vp$ by $-\kappa_\vp$. Nothing below depends on this choice. An element of $\mathsf K$ need not preserve words of three fields.
\end{remark}

\section{Currents and their fluxes}\label{wl:charges}

We prove Proposition~\ref{P:charges} and obtain the spin action and the covariant coefficients of Proposition~\ref{P:fields}. The current multiplet is that of Ferrara and Zumino~\cite{FZ}. For the recovery of supersymmetry with a chiral regulator see the perturbative argument of Suzuki~\cite{Suzuki}.

\subsection{The lattice group}\label{wl:order}

Use the lists, the fit $\pi^0$ by fixed partners and the maps $R_h$ of Section~\ref{pt:compact}. These use only finite symmetries. The maps take the weight filtration to the free filtration. In these coordinates the words at distances of order $h$ on the reference cube tend to free words, and $hR_h\partial R_h^{-1}\to\partial^{\Free}$. We use these two tests with $h\downarrow0$. Until we integrate the moments of the stress, $(a,b)$ denotes a free type restricted to the proper lattice spin group. Write $V=(1,1)$. Include the colour involution of Section~\ref{pt:colour} among the finite symmetries. It acts trivially through weight four, since the only invariant colour tensors needed there are the constants and the metric.

Identify $\R^4$ with the quaternions. The lifts of the proper signed
permutations contain left and right multiplication by the quaternion
group $Q_8$ independently, and simultaneous conjugation permuting the
three imaginary axes with the signs of a rotation. A lattice
intertwiner of two types is a fixed tensor in their product.
In each spin factor the central sign first requires even degree.
Through degree six the $Q_8$ invariants of degrees $0,2,4,6$ are
respectively the constants, zero, the traceless diagonal quadrics
and the span of $xyz$. Indeed the spin of degree $2l$ is realized
on harmonic polynomials of degree $l$ in three variables. The
harmonic space has dimension $2l+1$ by splitting off squared radius,
and contains the highest vector $(x+iy)^l$ of this spin, hence is
the full module. The half turns require all three exponents of a
monomial to have the same parity. The quadrics have no fixed vector
under permutations, and $xyz$ changes sign on interchanging two
axes by a rotation. Thus through total degree eight, with neither
degree above six, only $(4,4)$ can add to the ordinary intertwiner
count. The same argument gives irreducibility and separation of the
two Weyl doublets and of the vector under the lattice group.

We use the tensor rule that doubled spins $a,b$ give $a+b,a+b-2,\ldots,|a-b|$, by successive alternating contractions. In particular $(2,1)$ is irreducible and distinct from $(0,1)$. Indeed the left quaternion units have three distinct characters on the symmetric square, permuted transitively by conjugation, and the right doublet is irreducible. Likewise with the factors reversed.

\begin{lemma}\label{pt:current}\label{wl:current}
There is a conserved lattice-covariant $J_{i;a}$ of charge $-1$ through $7/2$, vector index $i$ and left spinor index $a$, unique up to a scalar. Its free direction is $J^0_{a\dot a;b}=F_{ab}\cdot\bl_{\dot a}$. The mirror gives the other current.
\end{lemma}
\begin{proof}
The possible columns are the two copies giving $(2,1)$ and $(0,1)$ from $F\bl$ and $\bF\bl$. The remaining $(0,3)$ contains neither by the tests above. The divergence uses the colour-even part. Its target doublet $(1,0)$ occurs exactly once. At $7/2$ the charge and the sign of the central lift of coordinate inversion exclude it. The free equations symmetrize the differentiated indices of the same chirality. Thus $F\partial\bl$, $(\partial F)\bl$, $\bF\partial\bl$ and $(\partial\bF)\bl$ give respectively
\[
 (3,2)+(1,2),\quad (3,2)+(3,0),\quad
 (1,4)+(1,2)+(1,0),\quad (1,4)+(1,2).
\]
The right quaternion units exclude the terms with right label two. The tests above exclude $(1,4),(3,0)$. The cubic spin slots with bracket colour are fully symmetric, giving $(3,0),(2,1),(1,2),(0,3)$, none with the required doublet even at coincident charges. The free first candidate is conserved, while the divergence of the trace candidate contains $\bF^{\dot a\dot b}\partial_{a\dot a}\bl_{\dot b}\ne0$ by the independent jets. Since $hR_h\partial R_h^{-1}$ tends to the free derivative, the divergence has rank one and its kernel has the asserted direction.
\end{proof}

\subsection{Local integration}

Let $X_i(y;x)=\sum_l m_l(y-x)B_{il}(y)$ be conserved in $y$,
with $m_l$ homogeneous of degree $l$, $B_{il}\in\cV_{w_l}$ and
$w_l-3-l=\sigma$ independent of $l$. Use the parity of each weight
and take $k+\sigma\ge0$. For $A\in\cV_k$ its outward
flux about $A(x)$ gives a map $Q:\cV_k\to\cV_{k+\sigma}$.
In fact integrate the coefficient of $B_{il}(y)A(x)$ through
$d=k+\sigma$ against $n_i m_l$ on the sphere of radius $r$, with
$n$ the outward unit normal. The error in words with fixed spectators is
\[
 O(r^{3+l+d+1-w_l-k-\eps})=O(r^{1-\eps}).
\]
The integral before expansion is constant by Gauss' theorem.
Finitely many words separate the target on the reference cube, so
the integrated coefficients converge to one field. Passing to the
limit in any word proves exact equality at every admissible radius.
Here we use $\pi^0$ and \eqref{pt:fiterror}. For the finite symmetries transform the integral on the reference cube. A curl $\partial_j B_{ij}$ with
$B_{ij}=-B_{ji}$ has zero flux by Stokes' theorem on the sphere.
The flux about $1$ is zero by smoothness.

A surface surrounding several points splits into small spheres with
the sign $(-1)^{|Q|\sum_{i<j}|A_i|}$ at the $j$th field, where the
bars in this exponent denote parity. The polynomial is still centred at
$x$. In particular a rotation about $x$ has the extra translation term
at each displaced centre. For a single-valued current opposite faces
cancel on cutting open the torus. This gives the zero sum for $J,\bar J$
on the periodic torus and for a constant multiplier of an even periodic
current for all signs.

For two fluxes put the first sphere outside the second. Shrink the
first onto the centre and the running point $y$ of the second. The
centre term is the reversed product with the graded sign. Thus
\begin{equation}\label{wl:nest}
 [Q,Q']_{\rm gr}=\text{flux of }Q^{(x)}X'_i(y;x),
\end{equation}
where $Q^{(x)}$ acts at $y$ with its original centre $x$.
All surfaces can be taken a positive distance apart. Moving $x$ inside
a fixed sphere proves that constant-multiplier fluxes commute with
$\partial$. If $p_b,L_K$ are the fluxes of a symmetric conserved
tensor $T_{ib}$ with multipliers $1$ and $(K(y-x))_b$ respectively,
$K^{\mathsf T}=-K$, the same calculation gives
\begin{equation}\label{wl:move}
 [L_K,\partial_b]=\sum_iK_{ib}p_i,\qquad
 L_K^{(x)}B(y)=(L_K B)(y)+(K(y-x))_i(p_iB)(y).
\end{equation}

Let $Y,\Ybar$ be the fluxes of $J,\bar J$, and write $R_hJ=c_h(J^0+o(1))$. Put $\kappa_h=h^3c_h$. Then $R_hYR_h^{-1}/\kappa_h\to Y^0$, the free flux, and similarly for the mirror with the same factor. In fact pair with a full set of target partners at distance $h$ and integrate at $h/4$. The three-field test gives the result by inversion of the pair. A linear multiplier contributes one more $h$.

The separated free contractions are proportional with nonzero factors to $y_{a\dot a}/|y|^4$ and $y_{a(\dot c}y_{b\dot d)}/|y|^6$ for opposite spinors and opposite curvatures, by applying the Dirac derivative or two curls to $1/(4\pi^2|y|^2)$. Like halves have zero contraction by chirality or the Laplace equation. For these quadratic currents a double contraction removing weight $b>0$ is separately conserved and scales as $t^{3+l-w-b}$, hence vanishes on integration. A term without a contraction is regular. Single contractions act by derivations on Wick products. Against $\lambda_c$ the contraction in $n^{a\dot a}F_{ab}\bl_{\dot a}$ leaves the mean of $F_{cb}$. Against $\bF_{\dot c\dot d}$ it leaves the mean of $y_{b(\dot c}\bl_{\dot d)}(y)/t^2$, up to a nonzero factor. The linear Taylor term gives the symmetrized derivative since $\E n_i n_j=\delta_{ij}/4$ on the sphere. Thus the two actions have nonzero coefficients and the other two vanish. Their mirrors give \eqref{e:freeq}. The mixed bracket is $a_0\partial$ with $a_0\ne0$, the product of the two coefficients, by symmetry of the differentiated spinor and curvature indices.

\subsection{The three brackets}

\begin{lemma}\label{pt:brackets}\label{wl:squares}
The equal brackets vanish. For $B_{a\dot b}=\{Y_a,\Ybar_{\dot b}\}$ one has
\begin{equation}\label{wl:central}
 [B,Y]=[B,\Ybar]=0 .
\end{equation}
\end{lemma}
\begin{proof}
In the frames, a limit of normalized conserved tuples is conserved for the free derivative. We may first remove exact curls and normalize in their orthogonal complement in the frame. Curls whose free symbols are independent remain independent after division by the derivative scale. Thus it suffices to bound the possible free kernels modulo these curls.

By \eqref{wl:nest}, with $\mathcal F$ denoting the outward flux,
\begin{equation}\label{pt:nest}
 \{Y_a,Y_b\}=\mathcal F(Y_{(a}J_{i;b)}) .
\end{equation}
The label is $(2,0)$ and the charge is $-2$. The weight-three scalars supply no vector tuple of this label. Through four the charged fields with a derivative have types $(1,3)+(1,1)$ and, only if $\hv=2$, $(3,1)+(1,1)$. The vector copies are exactly gradients of the charged scalars, by the free derivative test. Their contribution is a curl since the label occurs in $V\otimes V$ only as a self-dual form. In $V\otimes(1,3)$ the only possible additional occurrence on restriction is in $(2,4)$, by the quaternion tests. In $V\otimes(3,1)$ only $(2,0)$ can serve. In particular $(4,0)$ has no such copy, since spin two times spin one has only spins one, two and three, all without a cube invariant. The extra $(2,4)$ has injective free divergence. With both external left slots highest its highest divergence differentiates $\bl_{\dot1}\cdot\partial_{1\dot1}\bl_{\dot1}$ by $\partial_{1\dot1}$. It is nonzero by independence of these jets. Irreducibility under the free continuous group gives injectivity. Different free types have independent images because free divergence intertwines that group.

The sole possible remaining direction is therefore the ordinary undotted current $E$ proportional modulo curls to $\lambda_{(a}\cdot\partial_i\lambda_{b)}$. It has nonzero free flux $M_{ab}$ sending $\bl_{\dot c}$ to a multiple of $\partial_{(a\dot c}\lambda_{b)}$ and killing the other letters. In the two contractions the radial derivative of the spinor propagator gives $-3/t$ times the propagator, with the linear Taylor term of the remaining spinor. The other contraction differentiates that spinor with the opposite exterior sign. The common second moment thus has coefficient proportional to $-3-1$. If the bracket were nonzero, remove the curls in its current and pass to a subsequence of normalized tuples. The limit has this nonzero direction. Divide the Jacobi identity for three $Y_1$ by $\kappa_h$ and the corresponding flux factor of the normalized current. It would give $[Y^0_1,M_{11}]=0$. On $\lambda_d\cdot\bl_{\dot c}$ the terms in which $Y^0_1$ hits the first letter cancel, leaving a nonzero multiple of $\lambda_d\cdot\partial_{1\dot c}F_{11}$. This contradiction proves the first assertion and its mirror.

Jacobi now makes $[B_{a\dot b},Y_c]$ alternating in $a,c$. By \eqref{wl:nest} its current is the corresponding contraction of $BJ$, conserved, with a dotted doublet label, charge $-1$ and cap $9/2$. We show it is a curl. Cubic terms cannot be conserved in the free kernel. Polarize on three waves with independent odd amplitudes. At fixed spinor polarizations the undifferentiated tensor is independent of the momenta. The momenta of two same-chirality waves with independent spinors vary in planes spanning four-space. Conservation kills the tensor identically. The lower bilinears have the wrong inversion sign.

For the differentiated bilinears tensor the four displays in Lemma~\ref{pt:current} with $V$. To contain $(0,1)$ on restriction the left label must be zero or four. At zero, right labels three and five are excluded since their products with the doublet require cube invariants among spins one, two and three. At four, $(4,1)$ is excluded by the single-factor test. There are two possible extra copies of $(4,3)$, from $(3,2)$. Their free divergences are jointly injective. The highest divergences differentiate $F_{11}\cdot\partial_{1\dot1}\bl_{\dot1}$ and $(\partial_{1\dot1}F_{11})\cdot\bl_{\dot1}$ by $\partial_{1\dot1}$. The two terms with both derivatives on one letter are independent jets. This proves injectivity on the two multiplicity spaces, hence on the two full free types. For the ordinary $(0,1)$ there are four candidates, one for each $(1,2)$ and $(1,0)$ in that display. The divergence has rank at least one since $\partial^a{}_{\dot b}(\bF^{\dot c\dot d}\partial_{a\dot c}\bl_{\dot d})$ contains a nonzero product of two first derivatives. There are three independent curls, from the two-forms with dotted label of types $(2,1),(0,3),(0,1)$ at $7/2$. Indeed for fixed polarizations the sum of the two momenta ranges over a space of dimension at least three generically. A skew matrix killing it is zero. Polarization proves independence. Thus the free kernel is exhausted and the actual kernel consists of curls as claimed. Reflect to get the other commutator.
\end{proof}

\subsection{The stress and the translation defect}
The tensor $U_{i,a\dot b}=\Ybar_{\dot b}J_{i;a}+Y_a\bar J_{i;\dot b}$ is conserved in $i$ and has flux $2B$ by \eqref{wl:nest}. Its skew part is a multiple of $\epsilon_{ijkl}\partial_k j_l$, where $j$ is the axial vector $\lambda\bl$ in the list through three. Indeed the neutral bilinears through four give the unit, the axial vector, curvature squares of types $(0,0),(4,0),(0,4),(2,2)$ and differentiated spinors of types $(2,2),(2,0),(0,2)$. Only the last two contain a two-form by the preceding restriction tests. Both projections of $dj$ are nonzero by the free derivative test. The reflection exchanges the two summands of $U$ as a true tensor and $j$ is axial by $r_\mu$ on $\lambda^{\mathsf T}C\gamma_i\gamma_5\lambda$. This selects $*dj$. It is separately conserved and has zero flux.

Take $S$ on the kernel of $\Ybar$ in the scalar space of charge 2. If $\hv>2$, a dotted doublet through $7/2$ has charge $-1\not\equiv3$, by the restriction tests. For $\hv=2$ there is just one such target and the rank is one by the free flux on $\bl\bl$. Thus in either case $R_h S=s_h(\lambda\lambda+o(1))$, and its mirror has the mirrored direction and the same coefficient. This proves the line assertion of Lemma~\ref{L:S} with only lattice symmetries. The only vectors of charge 2 through four are the gradients of the corresponding scalars. Indeed $(3,1)$ contains no $(1,1)$ by the right quaternion commutant and the cube test, and likewise for $(1,3)$. Write
\[
 BS=\aconst\partial S+b\partial\bar S ,
\]
omitting the last term for $\hv>2$. Apply $hR_h/s_h$. The left side is $h\kappa_h^2(a_0\partial^{\Free}(\lambda\lambda)+o(1))$. The two limiting gradients on the right are independent. Thus $h\kappa_h^2$ stays bounded and $b=0$. Also $\aconst\ne0$ since the left side is nonzero for small $h$. By reflection the coefficient is the same on $\bar S$. Put
\[
 T=U_{(ij)}/(2\aconst),\qquad p=B/\aconst,\qquad D=p-\partial .
\]
Take the whole symmetric part, including its component along the unit. This gives Proposition~\ref{P:charges}(f). The flux of $T$ is $p$. The defect $D$ kills $S,\bar S$ and commutes with both charges and the derivatives by Lemma~\ref{pt:brackets}.

\begin{lemma}\label{pt:defect}\label{wl:short}
$D$ kills $j,J,\bar J$ and $T$.
\end{lemma}
\begin{proof}
We give the short test that transfers the assertion from the scalars to $j$. Put $\phi_h=R_h^{-1}$ and restrict $h$ to powers of three. On the weight-three scalar plane and on the vector space of $j$ the largest and smallest singular values of $\phi_h$ lie between $c_\delta h^{3+\delta}$ and $C_\delta h^{3-\delta}$ in fixed coordinates. In fact compare the reflected form at separation $2h$ using $R_h$ and $R_{h/3}$, with separations two and six respectively in free units. The two spaces are preserved by their finite symmetries and have just weight three. In the free positive metric $3^{-3} R_{h/3}R_h^{-1}$ and its inverse thus have norm $1+o(1)$. Multiply the bounds along the powers of three.

Take $A_h=\phi_h(\lambda\lambda)$ and $B_h=\phi_h(\bl\bl)$. Write the neutral fit through three of $A_h(hv)B_h(0)$ as a number plus $c_h(v)\cdot\phi_h j^0$, where $j^0$ denotes the free vector. The four rows $c_h(e_i)$ form a uniformly invertible matrix for small $h$. We justify this statement with a moving partner.

For a fixed large $R$ test against $\phi_h j^0$ at $Rh e_0$. In the lattice approximation at spacing comparable with $h\ell$ the two scalar columns have cost $O(1)$ up to equations, uniformly as $h\downarrow0$ after the cutoff limit. Indeed test the reflected pairs at separation $2h$, whose limits in these coordinates are bounded. Apply Lemma~\ref{pt:pair} with one fixed sufficiently large $n$ and $v\asymp h\ell/n$, then transport a bounded further ratio. At earlier spacings $w$ the cost grows by at most $C(h\ell/w)^{3+\delta}$, by \eqref{pt:propagate}. The same test for the partner at separation $2Rh$ bounds its cost at spacing comparable with $Rh\ell$ by $CR^{-3}$ in the limit superior, since its free square there is $O(R^{-6})$ at each fixed $R$. Constants here do not grow with $R$.

Use the subtraction in the proof of Lemma~\ref{pt:fit} up to the original fixed stop. At $w\ge C h\ell$ the signed residual costs $C(w/(h\ell))^{-4+\delta}$. At earlier spacings it has polynomial growth. Up to $w\asymp Rh\ell$ the first join with the partner costs the additional factor $CR^{-3}(1+Rh\ell/w)^{3+\delta}e^{-cRh\ell/w}$. Sum as in \eqref{pt:join} and transport the remaining star at bounded cost. Replacing the grid subtraction by the fixed fit costs at most $Ch^{4-\delta}(Rh)^{-3-\delta}$ for fixed $R$, by the fixed partner comparison and \eqref{pt:size}. This tends to zero. Hence the error against the moving partner has limit superior at most $CR^{-7+\delta}$. These estimates also hold after the finite average.

The unit pairs to zero with the vector by inversion. The free vector pair matrix at the partner is $R^{-6}$ times an invertible matrix. The free three-field word is this pair applied to a nonzero constant times $v/|v|^4$, up to $O(R^{-7})$. Indeed one spin contraction joins the two scalars and two join the remaining letters to the partner. Exchanging the two letters of either scalar changes both the alternating tensor and the Wick sign, so the four terms add. Taylor expansion at the remote point gives the stated error. At fixed $R$ invert the actual pair matrix, which converges in frame units to the free one. The limit superior of the discrepancy of the rows is $O(R^{-1+\delta})$. Take $R$ sufficiently large. This proves the asserted invertibility.

Apply $D$ to the fitted identity using a fixed outer sphere for $p$ and by translating the spectators oppositely for $\partial$. Both remainders in fixed tests are $O(h^{-2-\delta}h^{6-2\delta})$ by \eqref{pt:fiterror} and the sizes of $A_h,B_h$. The limiting directions of $S,\bar S$ are independent, also for $\hv=2$. Hence $S,\bar S$ span the weight-three scalar plane. The defect kills $A_h$ and $B_h$ separately. Pair separation therefore gives $D\phi_h j^0=O(h^{4-3\delta})$. The lower singular value bound gives $Dj=0$. The $(2,1)$ projection of $Yj$ spans that copy by its nonzero free limit, and $\Ybar\bar S$ spans the $(0,1)$ copy. Hence $D$ kills $J$ and, by reflection, $\bar J$. Their symmetric sum after variation gives $DT=0$.
\end{proof}

\subsection{The first moments}\label{pt:turns}
Let $L_K$ be the flux of $T_{ib}(y)(K(y-x))_b$ for a real skew matrix $K$. Since $T$ is symmetric this current is conserved. Use \eqref{wl:move} and then \eqref{wl:nest} with $p_b$ outside. We obtain
\[
 [L_K,\partial_b]=\sum_i K_{ib}p_i=[L_K,p_b].
\]
For the second equality use $p_bT=\partial_bT$ from Lemma~\ref{pt:defect} and integrate the derivative of the entire current, whose flux is zero by translation of the surface. Thus $D_b$ commutes with $L_K$.

Since $h\kappa_h^2\to\aconst/a_0$, $h^4 R_hT$ tends to the symmetric free tensor with translation flux. Its first moment acts by the ordinary free spin $R_K^0$. Indeed the free flux acts one letter at a time by the single contraction argument. On letters its difference from spin preserves weight, commutes with derivatives, is diagonal in colour and must preserve the equations at fixed momentum. At null momentum $u\otimes v$ the spinor and curvature lines are those of $u,v,u^2,v^2$. There is no mixing of the two independent chiralities since one spinor can be held fixed while the other varies. An endomorphism preserving each such line is scalar, since this connected spanning family of lines lies in the finite union of its eigenspaces. No scalar linear in $K$ is invariant under proper signed permutations. Hence by the three-field flux test
\begin{equation}\label{pt:spinlimit}
 R_h L_K R_h^{-1}\longrightarrow R_K^0 .
\end{equation}
Choose $K$ making a half turn in each of two orthogonal coordinate planes, and $I$ the corresponding lattice lift. $D_b$ anticommutes with $I$ by vector covariance. Thus it anticommutes with $Z=e^{L_K}I^{-1}$. In the frame, $Z$ tends to one on both source and target. The identity $2D_b=D_b(1-Z)+(1-Z)D_b$ gives $D_b=0$. This proves translation on every cap.

For fixed spin index the tuple $L_KJ_{i;a}-K_{ji}J_{j;a}$ is now conserved by the derivative bracket. All odd conserved tuples through $7/2$ are spanned by the four columns of $J,\bar J$. To see the upper bound it suffices by the derivative test to count odd free tuples without rotation restrictions. Only one curvature paired with one spinor can occur.
 For equal chiralities the momenta with fixed generic polarizations span four-space, killing the value as in Lemma~\ref{pt:brackets}. For opposite polarizations $u^2,v$ they span $(u\otimes v)^\perp$. Thus the value is proportional to $u\otimes v$, with factor linear in $u$ alone. The factor is polynomial since the components $u_a v_{\dot b}$ have no common divisor. Reflection gives the other two columns. Charge therefore expresses the displayed tuple by a constant matrix on the doublet of $J$. By \eqref{pt:spinlimit} and the common amplitude of the doublet this matrix is exactly the spin matrix. Reflect for the other doublet.

In \eqref{wl:nest} the orbital term $(K(y-x))\cdot\partial$ and the rotation of the vector index cancel by changing variables on the sphere. Thus $[L_K,Y]$ is the spin action, and likewise for $\Ybar$. The defining symmetric sum shows that $L_K$ acts on both indices of $T$. The same change of variables for the multiplier $K'(y-x)$ leaves $(KK'-K'K)(y-x)$. Hence $[L_K,L_{K'}]=L_{[K,K']}$. To integrate these matrices on $\Spin(4)$, solve the linear equation along paths from the identity with coefficient $L_{g'g^{-1}}$. Differentiating in a homotopy with fixed ends, the bracket identity gives zero derivative at the terminal point by uniqueness of the linear equation. Simple connectedness gives independence of the path and concatenation gives the representation.

In the frames the integrated representation tends uniformly to the free one by \eqref{pt:spinlimit} and bounded exponential coordinates in the two $\SU(2)$ factors. Each proper lattice lift acts by this representation. Indeed its discrepancy commutes with the representation by covariance of the moment under lattice rotations, has bounded finite order, and tends to one in the frames. Its eigenvalues are therefore all one for small $h$ and it is diagonalizable. The mirror conjugates the moments by the geometric reflection and charge commutes with them. Average $R_h$ over the compact group generated by spin, charge and mirror, acting on both lists. The result differs from $R_h$ by a factor $1+o(1)$, so gives a flag isomorphism. This proves Proposition~\ref{P:fields}(a),(e).

\paragraph{Covariant projections.}
Apply the moment on a fixed sphere to $P_t-\pi_d^0 P_t$. Its word is $O(t^{d+1-k-\delta})$ by \eqref{pt:fiterror}. The action on the product is the sum of spin variations and orbital terms $t(Kv_i)\cdot\partial_i$. Fitting these through $d$ costs the same error since $t$ pays for one derivative. Against the fixed partners this proves the infinitesimal covariance identity for $\pi_d^0$ up to that error in the list. The fit is smooth at separated points, so differentiation in the offsets here is ordinary differentiation of the fixed partner equations. Integrate along bounded exponential paths, using compactness of the rotated configurations. Averaging over $\Spin(4)$ thus gives an exactly covariant continuous $\pi_d$ with the same error. This proves Proposition~\ref{P:fields}(d) and completes (b) by Section~\ref{pt:compact}.

\subsection{The fluxes in the spin frames}

The action of a constant flux is spin covariant by integrating the covariant expansion on a sphere. The derivative is a vector by \eqref{wl:move} with $p=\partial$. For a first moment the last formula of \eqref{wl:move} gives the orbital part at each displaced point.

For the flux of $P_r-\pi_dP_r$ insert the current on one fixed sphere
clear of the other fields. On the reference cube the bound follows
uniformly from \eqref{e:fr-power} with fixed $s$, using
Lemma~\ref{L:scale}(iv) and sharing $\eps$ among the factors.
On each small sphere expand the polynomial about its own centre.
The coefficients of the displacement are separately conserved,
by differentiating the conservation identity in the old centre.
A term with a factor $r^i$ raises the total weight by at most
$\sigma+i$. Thus projecting the signed sum through $d+\sigma$ gives
the original error by \eqref{e:expansion} on every torus. On the
reference cube this projection and $Q\pi_dP_r$ differ by that error in
the finite list, by separation. This proves (c) on all tori.

For the particular frames of Proposition~\ref{P:frames}, write
$\varphi_\vp^{-1}J=c_\vp(J^0+o(1))$. Indeed every limiting direction is conserved for the free derivative by (b) of that proposition, and Lemma~\ref{pt:current} gives the free kernel. The mirror has the same multiplier. The three-field test above at radius $\vp/4$ applies by (a) of that proposition. It gives Proposition~\ref{P:charges}(e) with $\kappa_\vp=\vp^3c_\vp$. Since the frames intertwine spin, for the free spin action $R_K^0$ we have in particular
\begin{equation}\label{wl:turn}
 \varphi_\vp^{-1} L_K\varphi_\vp=R_K^0 .
\end{equation}

For reality use the multiplicative antilinear symmetry $\mathsf K'$ of
Lemma~\ref{L:sym}. It commutes with proper lattice rotations and
preserves each chiral subspace, since it conjugates the finite rotation
to its inverse. The latter follows by conjugating $\mathsf H$ and
$\mathsf N_5$, which it fixes. On each conserved doublet it acts by
the spin conjugation times a scalar. Indeed it preserves the space
of odd conserved tuples,
and the two noncommuting half-turn lifts on a
Weyl doublet have scalar commutant. It acts on the corresponding
flux by the same rule. Thus it sends $U$ to a scalar times $U$,
since the tensor product of the two spin conjugations is real vector
conjugation up to a scalar. The symmetric projection gives the same
line property for $T$. Its factor is one since the flux is $\partial$,
nonzero and fixed by $\mathsf K'$. On even fields $\theta_\mu=
r_\mu\mathsf K'$ by Lemma~\ref{L:sym}. This gives the asserted
reality of $T$. Transforming the moment integral gives the reflected
generator, since $T$ is even and reversing the order past it costs
no sign. This completes the proof of Proposition~\ref{P:charges}.

\paragraph{A period in a first moment.}
The single-valuedness condition for the zero sum in
Proposition~\ref{P:charges}(d) is essential. Consider a periodic
torus with $\Word_{\per}(1)\ne0$, for instance one as in
Proposition~\ref{P:word}. On it the pair
$\Word_{\per}(S(x)\bar S(0))$ is nonconstant. Indeed take
$x=\vp e_1$. Divide by the product of the two frame multipliers
of the scalars. By Lemma~\ref{L:sizes-h}(iii) its unit term tends
to the nonzero free scalar pair times $\Word_{\per}(1)$.
The error tends to zero by \eqref{e:expansion} through zero
and the two lower bounds $c\vp^{-3+\eps}$, taking $3\eps<1$.
Thus the original pair is unbounded at the origin.
At a point with nonzero gradient choose a period $a$ and a skew
$K$ such that $Ka$ pairs nontrivially with this gradient.
Changing just the lift of $x$ by $a$ changes the sum of the
first moments by $(Ka)\cdot\partial_x$ of the pair, by
\eqref{wl:move}. The two sums cannot both vanish.

\section{Bounds between states: proof of Proposition~\ref{P:between}}\label{S:pf-between}

The limits on $\R^4$ are taken along cubes whose sides are even integers. So every cube is made of an even number of cells of side $a$ in each direction, for each $a\in3^{-\mathbb N}\cup\{1\}$. The group enters through the action only: for another group replace $\tr$ in the action by the real part of the trace in a faithful unitary representation.

\subsection{Layers of the torus are operators}

Consider Wilson's gluino with a mass $m>-1$ on a torus with $n$ layers in the direction $0$. This covers the mass $m_c(\beta)$ of Proposition~\ref{P:wilson} for large $\beta$. A \emph{wall} is a hyperplane halfway between two layers.

\begin{lemma}[Wilson layers, following {\cite{Transfer,OsterwalderSeiler}}]\label{L:layers}
Fix the other three sides and the signs of the gluino in these directions. There are a Hilbert space with a parity $(-1)^{\mathsf F}$ and a positive operator $\mathsf t$ of trace class that commutes with it, such that the partition function is $\Tr\mathsf t^n$ for antiperiodic and $\Tr(-1)^{\mathsf F}\mathsf t^n$ for periodic time. If the layers are cut by walls into blocks and $F_i$ is a polynomial in the fields of the block $i$, of one parity, then the integral with the insertion $F_1\cdots F_k$ is up to a sign the trace of $\widehat F_1\cdots\widehat F_k$, with an extra $(-1)^{\mathsf F}$ for periodic time. An empty block of $j$ layers gives $\mathsf t^j$, and the reflection of a block in a wall gives the adjoint operator.
\end{lemma}
\begin{proof}
Let $P_\pm=\frac12(1\pm\gamma_0)$, $\chi=P_+\lambda$, $\psi=P_-\lambda$ and $\bar c=\chi^{\mathsf T}C$. From $C^{\mathsf T}=-C$ and $CP_-=P_+^{\mathsf T}C$ the two hops over one link add up, and the exponent $-\frac12\lambda^{\mathsf T}C(D_{\rm W}+m)\lambda$ is
\[
 \sum_t\Big(\bar c_tU_t\psi_{t+1}-\bar c_tA_t\psi_t-\tfrac12\psi_t^{\mathsf T}\Gamma_t\psi_t-\tfrac12\chi_t^{\mathsf T}\Gamma_t\chi_t\Big),\quad A=4+m-\tfrac12\sum_{i=1}^3(T_i+T_i^*),\quad\Gamma=\tfrac12\sum_iC\gamma_i(T_i-T_i^*),
\]
with the transport $U_t$ along the links in time. One has $A\ge1+m>0$. Use coherent states on the Fock space of the modes of $\psi$ on a slice. The first term is the kernel of the second quantization of $U_t$. The integral over $\psi_t,\chi_t$ with the weight $e^{-\bar cA\psi}$ in place of $e^{-\bar c\psi}$ inserts $\det A\cdot\Gamma_2(A^{-1})$, where $\Gamma_2$ is second quantization. So a slice gives the operator
\[
 W=\det A\;E\,\Gamma_2(A^{-1})\,E^*,\qquad E=\exp\big(-\tfrac12\mathsf a^{\mathsf T}\Gamma\mathsf a\big),
\]
with annihilation operators $\mathsf a$. The factor on the right is $E^*$ because $T_i-T_i^*$ is real and antisymmetric and $C$ is unitary: both exponents are $\frac12\cdot\frac12\,\mathsf a^*\sum_i\gamma_i(T_i-T_i^*)C^{-1}(\mathsf a^*)^{\mathsf T}$. So $W\ge0$ for each field of links in space. The faces in space multiply by a positive function. The faces in time and the integral over the links in time give the convolution with $\prod e^{(\beta/d_\pi)\operatorname{Re}\tr X
}$ up to a constant, times the projection on gauge invariant vectors, and the two commute. This function is a power series with positive coefficients in characters, so the convolution is a positive operator $\mathsf K$, of trace class. Hence $\mathsf t=\mathsf K^{1/2}W'\mathsf K^{1/2}\ge0$, where $W'$ contains the faces in space. The walls are in the middle of $\mathsf K$. The Grassmann integral with antiperiodic time is the trace, and with periodic time it has the factor $(-1)^{\mathsf F}$. The reflection in a wall is the antilinear map that reverses products, reflects links, and sends $\lambda$ to $-C\gamma_0\lambda$ at the reflected site. It exchanges $\psi$ and $\bar c$ and gives the adjoint kernel.
\end{proof}

By the symmetry between the axes the lemma holds for all four directions.

\subsection{Cells}

Let $V$ be an antiperiodic torus whose sides are even integers, cut into cells of side $a$ by walls in all directions. For a finite linear combination $F$ of words of one parity with points inside one cell let $[F]$ be the product of its $16$ images under the reflections in the walls of this cell, on the cube $\mathcal N_a$ of side $2a$, which is the union of the $16$ images of the cell. For odd $F$ the order of the factors is fixed by successive adjoints: first $F^*F$ for the direction $0$, which is even, and then the same for the other directions.

\begin{lemma}\label{L:cells}
Let $F_c$ be such combinations, one for each cell $c$ of $V$, and $F_c=1$ for all but finitely many $c$. Then in the limit $\beta\to\infty$, with the normalized means on the left,
\begin{equation}\label{e:cells}
 \Big|\Big\langle\prod_cF_c\Big\rangle_V\Big|\le\prod_{F_c\ne1}C\,\Word_{\mathcal N_a}([F_c])^{1/16},\qquad\Word_{\mathcal N_a}([F_c])\ge0 .
\end{equation}
$C$ does not depend on $V$, on $a\le1$ or on the $F_c$. Reflected combinations have the same $\Word_{\mathcal N_a}([\,\cdot\,])$.
\end{lemma}
\begin{proof}
Work on the lattice with Wilson's gluino. Write $Z_V[\cdot]$ for integrals that are not normalized. Let $p$ be the even number of cells in direction $0$. By Lemma~\ref{L:layers} and H\"older's inequality for traces
\[
 \big|Z_V[F]\big|=\big|\Tr\widehat F_1\cdots\widehat F_p\big|\le\prod_{i\le p}\big(\Tr(\widehat F_i^*\widehat F_i)^{p/2}\big)^{1/p} .
\]
The trace on the right is the integral on $V$ with the block $i$ and its reflections repeated. It is a product over cells again. Repeat this in the other three directions. With the number $n_V$ of cells,
\[
 |Z_V[F]|\le\prod_cZ_V[F_c^{\rm rep}]^{1/n_V},
\]
where $F_c^{\rm rep}$ is the array of all reflected images of $F_c$. An empty cell gives $Z_V^{1/n_V}$ exactly. Next, $\Tr B^{p/2}\le(\Tr B)^{p/2}$ for $B=\widehat F^*\widehat F\ge0$. This replaces the side $pa$ by $2a$. In four directions this gives $Z_V[F_c^{\rm rep}]\le Z_{\mathcal N_a}[F_c]^{n_V/16}$. Divide by $Z_V=\prod_cZ_V^{1/n_V}$, and insert the powers of $Z_\beta(\ell x_0)$. They match, since $n_Va^4=\abs V$. By Propositions~\ref{P:fields} and~\ref{P:wilson} one can pass to the limit:
\[
 \Big|\Big\langle\prod F_c\Big\rangle_V\Big|\le\prod_{F_c\ne1}T(c;V)^{-1/n_V}\,\Word_{\mathcal N_a}([F_c])^{1/16} .
\]

\emph{Lower bound of $T$.} It remains to see that $T(c;V)\ge e^{-C\abs V}$ for antiperiodic tori with integer sides. For such tori $\Tr\mathsf t^{nj}\le(\Tr\mathsf t^j)^n$ gives $T(c;V)\le e^{C\abs V}$, and $\log\Tr\mathsf t^n$ is convex in $n$, so $\log T$ is a convex function of each side. We show the lower bound for tori with $\nu$ arbitrary sides and the others in $\{1,2,3\}$, by induction on $\nu$. For $\nu=0$ this is $T>0$ in Proposition~\ref{P:partition}. Let $f(L)$ be $\log T$ as a function of one more side, and $L\ge3$. By convexity
\[
 f(L)\ge f(3)-(L-3)\,\tfrac12\abs{f(3)-f(1)} ,
\]
and $f(1),f(3)$ are at most $C$ times the product of the other sides in absolute value, by the induction hypothesis and the upper bound. So $T(c;V)^{-1/n_V}\le e^{Ca^4}\le C$.
\end{proof}

The proof is a use of reflections in all directions at once \cite{FILS}. The point is that an empty cell costs exactly nothing, so that the volume does not enter.

\subsection{A column of equal cells}

Let a limit theory with its space $\Hil$ be given. Later times stand to the left. Let $F$ be a finite linear combination of words with all points at time zero, and $K_F(s)=e^{-sH}Fe^{-sH}$. It is defined on the span $\mathcal D$ of the vectors $v\Omega$ with words $v$ at negative times: $K_F(s)v\Omega$ is the word with $F$ at time $-s$ and $v$ shifted by $-2s$.

\begin{lemma}\label{L:column}
Let $F=F_1\cdots F_m$, where the points of $F_i$ lie in the interior of a cube $c_i$ of side $a$, the $c_i$ are different cells of one grid in $\R^3$, and $F_i$ has one parity. Then in every limit theory
\begin{equation}\label{e:column}
 \norm{K_F(a)}\le\prod_{i\le m}C\,\Word_{\mathcal N_a}([F_i])^{1/16},
\end{equation}
where the points of $F_i$ are in the middle of the cell $c_i\times(-\frac a2,\frac a2)$.
\end{lemma}
\begin{proof}
Let $B$ be the right side. Take words $v$ with no point on a wall of the grid in space and no time in $a(\Z+\frac12)$. By continuity their vectors span a dense space $\mathcal D'$, and $K=K_F(a)$ maps $\mathcal D'$ to itself. The operator $K^*$ on $\mathcal D'$ is the same with the reflected combination. Put $T=K^*K$. For $q=2^j$ the number $\norm{T^qv\Omega}^2=(v\Omega,T^{2q}v\Omega)$ is a sum of words. Each contains $4q$ copies of $F$ or its reflection, at the times $\pm a,\pm3a,\dots,\pm(4q-1)a$, with $v$ shifted by $-4qa$ and its reflection shifted by $4qa$. Take cells whose walls in time are at $a(\Z+\frac12)$. Every copy of $F_i$ sits in its own cell, in the middle of it, and the points of $v$ are in other cells. Their position in the cells does not depend on $q$, since $4qa$ is a multiple of $a$. By \eqref{e:cells} on large cubes, and then in the limit at fixed $q$,
\[
 \norm{T^qv\Omega}^2\le C_vB^{4q}
\]
with $C_v$ independent of $q$. $T$ is symmetric and positive on $\mathcal D'$, so $\norm{Tu}^2\le\norm u\norm{T^2u}$, and by iteration
\[
 \norm{Tv\Omega}\le\norm{v\Omega}^{1-1/q}\norm{T^qv\Omega}^{1/q}\le\norm{v\Omega}^{1-1/q}C_v^{1/2q}B^2\longrightarrow B^2\norm{v\Omega} .
\]
So $\norm{Kv\Omega}^2\le\norm{v\Omega}\norm{Tv\Omega}\le B^2\norm{v\Omega}^2$. The same holds for finite sums of words.
\end{proof}

The $\SU(2)$ notes~\cite{Li} use a column of equal cells to bound matrix elements, extending the reflected-row argument of~\cite[Lemma 125.5]{OpenAI}. The high power removes $C_v$ and leaves one cell.

\begin{lemma}[From a limit theory to its components]\label{L:comp}
Let $B(F)$ be a bound $\norm{K_F(s)}\le B(F)$ in a limit theory, for countably many $F$ and $s$. Then the same bounds hold in almost every component.
\end{lemma}
\begin{proof}
A word is a product of products of fields at one time, with heat between them. So by Lemma~\ref{L:column} every word $w$ at negative times gives, with heat at both ends, a bounded operator. Let $w,w'$ be such words and $u,u'$ words in a slab, which we shift by $-t$. As $t\to\infty$ the vector of $w\,u(-t)$ converges, since $e^{-tH}u\Omega\to P_0u\Omega$. By Proposition~\ref{P:axioms}(b) $P_0u\Omega$ is the function $f(\chi)=\omega_\chi(u)$ in $L^2(\nu)$, these functions are dense in $L^2(\nu)$, and a word between $P_0$ and $P_0$ is multiplication by its mean in $\chi$. This function is essentially bounded, since the operator is bounded. So for $f,f'\in L^2(\nu)$ there are vectors $w\otimes f$ with
\[
 (w\otimes f,K_F(s)\,w'\otimes f')=\int\bar ff'\,(w\Omega_\chi,K_F^\chi(s)w'\Omega_\chi)\,d\nu(\chi),\qquad\norm{w\otimes f}^2=\int\abs f^2\norm{w\Omega_\chi}^2d\nu ,
\]
and the same for finite linear combinations $w,w'$. Take $f,f'$ supported in a measurable set $M$, with $\abs f=\abs{f'}=1$ there and with the phase that makes the integrand positive. Then
\[
 \int_M\abs{(w\Omega_\chi,K^\chi_F(s)w'\Omega_\chi)}\,d\nu\le B(F)\Big(\int_M\norm{w\Omega_\chi}^2d\nu\Big)^{1/2}\Big(\int_M\norm{w'\Omega_\chi}^2d\nu\Big)^{1/2}
\]
for all $M$. So $\abs{(w\Omega_\chi,K_F^\chi(s)w'\Omega_\chi)}\le B(F)\norm{w\Omega_\chi}\norm{w'\Omega_\chi}$ for almost every $\chi$. One null set serves for all $F,s$ and for all combinations $w,w'$ of words with rational points and coefficients. Their vectors are dense in the space of each component.
\end{proof}

This is the only place where the decomposition is used in (a) and (b), and it is used up to a null set. The constant is that of the limit theory, and by \eqref{e:fr-power}, \eqref{e:cells} it is the same for all limit theories at the size $c$.

\subsection{Two bounds with heat}

\begin{lemma}\label{L:heat}
Let $\eta>0$ and $0<s\le1$. In every limit theory and in almost every component, with constants that depend on $\eta,c$, the list and the compact sets of shapes only:
\begin{enumerate}[label=(\roman*),nosep]
\item $\norm{K_F(s)}\le Ct^{-k-\eta}$ with $t=\min(s,r)$, for a product $F$ of $m$ fields of size one and total weight $k$ at time zero, at mutual distances at least $r$.
\item $\norm{K_{R}(s)}\le Ch^{-k-\eta}(h/s)^{d+1-\eta}$ for $R=P_h-\pi_dP_h$, $P_h$ a product of fields of size one and total weight $k$ at the points $x+hv_j$ at time zero, $v$ in a compact set of distinct points, and $h\le c_0s$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $a\le s$, then $\norm{K_F(s)}\le\norm{K_F(a)}$. So it is enough to treat one $a\in3^{-\mathbb N}\cup\{1\}$ of the order of $t$ or $s$, for limit theories, and for a countable dense set of points. The general case follows by continuity and with Lemma~\ref{L:comp}.

(i) Take $a\le s$ with $2a<r$ and $a\ge ct$. Then a cell of side $a$ has at most one point. In each coordinate the shifts of the grid for which one of the $m$ points is closer than $a/16m$ to a wall have measure at most $a/8$. So some shift keeps all points at distance $a/16m$ from the walls. In $\Word_{\mathcal N_a}([A_i])$ there are $16$ single fields at mutual distances at least $a/8m$. By \eqref{e:fr-power} with $n=0$ and Lemma~\ref{L:sizes-h}(i) it is at most $Ca^{-\eta}(a^{-k_i-\eta})^{16}$. Insert this in \eqref{e:column}.

(ii) Take $a\in(s/3,s]$ and a grid with $x$ in the middle of a cell. If $h\le c_0s$ the cluster stays near the middle. $[R]$ is a word of $16$ images of the remainder at mutual distances at least $a/2$. By \eqref{e:fr-power} with $n=16$, $q=0$ and Lemma~\ref{L:sizes-h}(i) it is at most $Ca^{-\eta}\big[(h/a)^{d+1-\eta}h^{-k-\eta}\big]^{16}$. The root of order $16$ of $a^{-\eta}$ is at most $h^{-\eta}$. Rename $\eta$.
\end{proof}

In (ii) the subtraction $\pi_dP_h$ is fixed once, on all tori. So no large volume and no component changes the expansion.

\subsection{The four statements}

\begin{proof}[Proof of Proposition~\ref{P:between}]
\emph{(a)} For $s=(1+E)^{-1}$ the form $P_EAP_E=(P_Ee^{sH})K_A(s)(e^{sH}P_E)$ does not depend on $s$, and $\norm{e^{sH}P_E}\le e$. Use Lemma~\ref{L:heat}(i) with $m=1$.

\emph{(b) At time zero.} Let $\eta$ be small against $\eps$ and $d+1-k$. We show for $0<h\le1$ and $E\ge0$
\begin{equation}\label{e:RE}
 \norm{P_E(P_h-\pi_dP_h)P_E}\le Ch^{d+1-k-4\eta}(1+E)^{d+1-2\eta} .
\end{equation}
Put $s=(1+E)^{-1}$. If $h\le c_0s$, then Lemma~\ref{L:heat}(ii) gives $Ch^{-k-\eta}(h/s)^{d+1-\eta}\le Ch^{-k-\eta}(h/s)^{d+1-2\eta}$, which is smaller than the right side. Let $h>c_0s$. Then $\min(s,ch)\asymp s$, and Lemma~\ref{L:heat}(i) gives $\norm{P_EP_hP_E}\le C(1+E)^{k+\eta}$. By Lemma~\ref{L:sizes-h}(ii) and (a)
\[
 \norm{P_E\,\pi_dP_h\,P_E}\le C\sum_{w_i\le d}h^{w_i-k-\eta}(1+E)^{w_i+\eta} .
\]
The quotients of the right side of \eqref{e:RE} by these terms are
\[
 \big(h(1+E)\big)^{d+1-k-4\eta}(1+E)^{\eta},\qquad\big(h(1+E)\big)^{d+1-w_i-3\eta}(1+E)^{0} .
\]
Both are bounded below, since $h(1+E)>c_0$, $k\le d$ and $w_i\le d$. This proves \eqref{e:RE}.

Let $\Pi_i$ be the spectral projection of $1+H$ for $[2^i,2^{i+1})$, and $R=P_h-\pi_dP_h$. By \eqref{e:RE}
\[
 \norm{(1+H)^{-d-1}R(1+H)^{-d-1}}\le Ch^{d+1-k-4\eta}\sum_{i,j\ge0}2^{-(d+1)(i+j)}2^{(d+1-2\eta)\max(i,j)} ,
\]
and the sum converges.

\emph{Continuity.} The part of this sum with $\max(i,j)\ge M$ is small for large $M$, uniformly for $h\ge h_1>0$ and $v$ in a compact set. At bounded energy $P_h$ is Lipschitz in $(h,v)$ by Lemma~\ref{L:heat}(i), applied to the integral of the products in which one field is replaced by its derivative. The coefficients of $\pi_dP_h$ depend on the points $hv_j$ only and are continuous in them by Proposition~\ref{P:fields}(d).

\emph{(b) Other hyperplanes.} Let the points lie in a spacelike hyperplane with unit normal $n$ in a compact set, and let $\Lambda$ be a boost with $\Lambda e_0=n$. The remainder there is $U(\Lambda)R'U(\Lambda)^{-1}$, with $R'$ the remainder at time zero of a product whose fields are turned by a bounded matrix that preserves weights. This defines $\pi_dP_h$ off the time slice, and the choice of $\Lambda$ does not matter since $\pi_d$ is covariant under rotations. Let $H'=U(\Lambda)HU(\Lambda)^{-1}$. Since $\abs{\mathbf P}\le H$, one has $C^{-1}H\le H'\le CH$, and $H$ and $H'$ commute. So $(1+H')^{l}(1+H)^{-l}$ and its inverse are bounded, and the bound passes to all normals in the compact set.

\emph{(c)} Let $B=A(f)$, $A$ of weight $k$, and let $\Pi_i$ now be the projection for $H\in[i,i+1)$. Let $\mathrm{ad}$ be the commutator with $H$. Then $\mathrm{ad}^nB$ is up to a phase the smear of $A$ with $\partial_0^nf$. From
\[
 (i-j)\,\Pi_iX\Pi_j=\Pi_i(\mathrm{ad}X)\Pi_j-(H-i)\Pi_iX\Pi_j+\Pi_iX\Pi_j(H-j)
\]
and (a), by induction, $\norm{\Pi_iB\Pi_j}\le C_n(1+i+j)^{k+\eps}(1+\abs{i-j})^{-n}$ for all $n$. By Schur's test $(1+H)^nB(1+H)^{-n-m}$ is bounded for $m>k+\eps$ and all $n\ge0$. So $B$ maps $\Dinf$ to itself. Let $\mathcal D_0$ be the span of the products of smears applied to $\Omega$. By \cite{OS}, with Proposition~\ref{P:axioms}, smears with spacelike separated supports commute on $\mathcal D_0$ with the graded sign. $\mathcal D_0$ is dense, contained in $\Dinf$ and invariant under $e^{itH}$. So it is a core for each $H^n$. For large $n$ the two products $B_1B_2(1+H)^{-n}$ and $B_2B_1(1+H)^{-n}$ are bounded, and the relation extends to $\Dinf$.

\emph{(d)} For each pair of total weight $k$ take a cap $d$ of its parity with $d+1>k+N+\eps$. Let $g_r$ be the sum of the integrals of the listed parts. The rescaled displacements lie in the compact annulus $1\le |v|\le2$. Thus by \eqref{e:expansion} and Propositions~\ref{P:charges}(c) and~\ref{P:axioms}(c) each integrated remainder costs $O(r^{d+1-k-N-\eps})$ in separated words, also under the flux of $q$ on a fixed surrounding sphere. Hence the words of $q(G_r-g_r)$ tend to zero. So the words of $A-qg_r$ tend to zero. All these fields lie in one list. By Lemma~\ref{L:faithful} the words of the component separate its points, so finitely many words give a norm on the list. Hence $qg_r\to A$ in the list, and $A\in q\cV_D$ for the largest chosen cap $D$, since a linear image of a space of finite dimension is closed.
\end{proof}

\begin{lemma}[No field is lost in a component]\label{L:faithful}
In almost every component no field $A\ne0$ of a list has only vanishing words.
\end{lemma}
\begin{proof}
Let $P=(\theta_1A)(he_1)\,A(-he_1)$ with $h\in3^{-\mathbb N}$. This product is at time zero. By \eqref{e:fr-power} on the reference cube, by \eqref{e:fr-near} and by Lemma~\ref{L:scale}(ii) the real part of the number $\pi_0P$ is
\[
 \Free\big((\theta_1\mathsf R_hA)(e_1)(\mathsf R_hA)(-e_1)\big)+o(1)\abs A_h^2\ \ge\ c\abs A_h^2
\]
for small $h$. In the component the mean of $P-\pi_0P$ is $(\Omega,K_{P-\pi_0P}(1)\Omega)$. By the proof of Lemma~\ref{L:heat}(ii) with $d=0$ and the sizes $\abs A_h$ kept, it is at most $Ch^{1-\eta}\abs A_h^2$. So the mean of $P$ is not zero for small $h$. The null set is that of Lemma~\ref{L:comp} for a countable dense set of $A$, and the bounds are continuous in $A$.
\end{proof}

\begin{remark}
(i) Part (b) implies the estimate in \cite[(B.5)]{Xu}. (ii) In (b) the points have to lie in one spacelike hyperplane. For points at different imaginary times the bound holds only for $h(1+E)\le c$. In the free theory take $A(\tau)B(-\tau)$ between two states of one particle of energy $E$. The part in which $B$ annihilates and then $A$ creates passes through the vacuum and grows like $e^{2\tau E}$. So integrals over Euclidean spheres are not forms between states with a power bound, and (d) treats them as identities of fields.
\end{remark}

\section{Bounds free of the volume: proof of Proposition~\ref{P:volume}}\label{S:pf-volume}

The proof rests on the bound by cells, Lemma~\ref{L:cells}, and on Lemma~\ref{L:scale} for single fields on a small cube. The group $G$ is compact, connected, simply connected and simple.

\subsection{The bound}

Let $\nu=d+\eps$ and $r\in(0,1]$, and let $V$ be an antiperiodic torus whose sides are even integers.

\begin{proof}[Proof of \eqref{e:volume}]
The bound on the reference cube is \eqref{e:sc-size}, for each fixed number of fields.

\emph{One field near the walls.} Let $0<a\le1$ be a power of $3$, and let $x$ be a point of a cell of side $a$ with distance $t>0$ from the walls. The product $[A(x)]$ consists of $16$ single fields on $\mathcal N_a$ at mutual distances at least $2t$. By \eqref{e:fr-power} with $n=0$, $s=2t\le a$, and by Lemma~\ref{L:scale}(iv)
\[
 \Word_{\mathcal N_a}([A(x)])^{1/16}\le C\,a^{-\eps}\,t^{-d-\eps} .
\]

\emph{Choice of the grid.} Take the largest power $a$ of three strictly below $r/2$. Then $r/6\le a<r/2$.
 The diameter of a cell is $2a<r$. So a cell contains at most one point. The sides of $V$ are even integers, so $V$ is made of an even number of cells in each direction. Shift the grid by a vector with the uniform law on $[0,a]^4$. For one point the distance $t_i$ from the walls satisfies $\mathbb P(t_i<\sigma a)\le8\sigma$. So the mean of $\log(a/t_i)$ is at most a number $C_0$. Hence some shift satisfies
\begin{equation}\label{e:vol-shift}
 \sum_{i\le j}\log\frac a{t_i}\le C_0j .
\end{equation}
Lemma~\ref{L:cells} with this grid gives
\[
 \Big|\Big\langle\prod A_i(x_i)\Big\rangle_V\Big|\le\prod_{i\le j}C\,a^{-\eps}t_i^{-d-\eps}\le C^j\,a^{-(d+2\eps)j}\,e^{(d+\eps)C_0j} .
\]
Rename $\eps$.
\end{proof}

No factorial appears since the mean of the \emph{sum} in \eqref{e:vol-shift} is taken. The pure power $C^j$ lets a bound pass to each component, see Lemma~\ref{L:ax-roots}.

\begin{lemma}[Words with expansions]\label{L:vol-words}
Let $D$ be a product of fields at fixed distances, or of a remainder $P_h-\pi_dP_h$ near a point $x$ and fields $W$ at distances at least $\sigma$ from $x$ and from each other, $h\le c_0\sigma$. Let $D_1,\dots,D_m$ be translates of $D$ or of a reflection $\theta_\mu D$, far from each other, placed such that \textup(for a grid fixed by $D$\textup) each copy has the same position in the grid, up to the reflection. Then on all $V$ as above that are large enough
\[
 \Big|\Big\langle\prod_{i\le m}D_i\Big\rangle_V\Big|\le B(D)^m,\qquad B(D)=C_{\sigma,W}\,h^{d+1-k-\eps}\quad\text{for a remainder of weight }k .
\]
$C_{\sigma,W}$ is uniform for the positions in compact sets.
\end{lemma}
\begin{proof}
Take $a\in3^{-\mathbb N}$ with $a<\sigma/4$. Shift the grid such that $x$ and the points of $W$ have a distance at least $c_na$ from the walls, where $n$ is the number of these points. This is possible as in \eqref{e:vol-shift}. If $h$ is small against $c_na$, then the remainder is inside one cell, and no field of $W$ is in this cell. By \eqref{e:fr-power} with $16$ remainders, by Lemma~\ref{L:scale}(iv) and \eqref{e:cells} the cell of the remainder gives $C_\sigma h^{d+1-k-\eps}$, and the other cells give constants. All constants are uniform on compact sets.
\end{proof}

\subsection{Limits}

\begin{proof}[Proof of Proposition~\ref{P:volume}]
The bounds are shown above.

\emph{Compactness.} Fix bases of the lists $\cV_d$, $d\in\frac12\mathbb N$. They are countable together. A derivative of a word is a word, by Proposition~\ref{P:fields}(b). So by \eqref{e:volume} the words of basis fields and all their derivatives are bounded on each compact set of distinct points, uniformly in the cubes whose side is large enough to contain the set. By the theorem of Arzel\`a and Ascoli and a diagonal sequence every sequence of cubes has a subsequence along which all words converge, with all derivatives, locally uniformly at distinct points. This is a limit theory. The bound \eqref{e:volume} holds in it.

\emph{Invariance.} Translations and the chiral group preserve the words on each torus, by Proposition~\ref{P:fields}(b). Signed permutations of the axes preserve an antiperiodic cube and its signs. By Proposition~\ref{P:fields}(e) they preserve its words, and then those of the limit.

\emph{Positivity.} Let $F=\sum c_iw_i$ with words $w_i$ that have all points in $0<x_0<R$ and one parity. For a cube of side $L>2R$ cut the torus by the walls $x_0=0$ and $x_0=\frac L2$. Let $\theta_0$ have the sign of Lemma~\ref{L:layers}. By this lemma the integral of $(\theta_0F)F$ with Wilson's gluino is $\Tr\widehat F^*\widehat F\ge0$, where $\widehat F$ is the operator of the block $0<x_0<\frac L2$. Let $\beta\to\infty$ by Propositions~\ref{P:fields} and~\ref{P:wilson}, and then $L\to\infty$. So $\langle(\theta_0F)F\rangle\ge0$. Mixed terms of different parity vanish. The other axes follow by symmetry, and the other coordinate hyperplanes by translation.
\end{proof}

\section{Rotations of the whole space: proof of Proposition~\ref{P:axioms}(a)}\label{S:pf-rot}

Let $\langle\cdot\rangle$ be a limit theory. It is invariant under translations and signed permutations, it is positive in the four axes, and it satisfies \eqref{e:volume}. We use the stress. The flux of $T$ for a rotation acts on the fields, so the change of a word under a rotation is an integral of $T$ against the word over a region far away. We show that this integral tends to zero. The reason is positivity: one function has to be positive in one axis and negative in another.

The scheme is that of \cite{Armstrong} for the gauge field. From there are the comparison of opposite signs with corrected profiles (Lemma~\ref{L:rot-signs}), the identity on a line (Proposition~\ref{P:rot-line}) and the continuation from a line to all configurations. The diagonal entries of the stress are treated in another way, with the test \eqref{e:rot-w} in time, and three powers of one length are enough for the cutoffs. The arguments hold for every compact, connected, simply connected, simple group.

\subsection{Spectral measures of the axes}

Let $U$ be a finite linear combination of words with an even number of gluinos, and $\mu$ an axis. By positivity in the axis $\mu$ there are a Hilbert space $\Hil_\mu$, and on it $e^{-tH_\mu}$, $H_\mu\ge0$, and unitary translations in the other directions. That $e^{-tH_\mu}$ is a contraction follows from $\norm{e^{-tH_\mu}v}^2\le\norm v\,\norm{e^{-2tH_\mu}v}$ by iteration, since the norms on the right stay bounded by \eqref{e:volume}. If $r_\mu U=\eps_\mu U$, then Lemma~\ref{L:sym}(ii) gives for combinations $U'$
\begin{equation}\label{e:rot-spec}
 \langle(\mathsf KU)(0)\,U'(x)\rangle=\eps_\mu\int e^{-tE+ip\cdot x_\perp}\,d\nu_\mu^{U,U'}(E,p),\qquad x=te_\mu+x_\perp ,
\end{equation}
when $t>0$ is larger than the sum of the extents of $U,U'$ in the direction $\mu$. Here $U'(x)$ is $U'$ shifted by $x$. If $r_\mu U'=\eps_\mu'U'$, then the left side at $-te_\mu+x_\perp$ is the same integral with the factor $\eps'_\mu$ in place of $\eps_\mu$. $\nu_\mu^U=\nu_\mu^{U,U}\ge0$, and $\nu_\mu^{U,U'}$ obeys Schwarz's inequality. The left side does not depend on $\mu$. Write $F_U(x)$ for it if $U'=U$.

Derivatives of fields are fields. So by \eqref{e:volume}, with the excess $s\le1$ of $t$ over the extents,
\begin{equation}\label{e:rot-moments}
 \int e^{-tE}(1+\abs p)^{2M}\,d\nu_\mu^U\le C_M\,s^{-D(M)},\qquad
 \int(1+E)^{-D(M)-1}(1+\abs p)^{2M}d\nu_\mu^U\le C_M .
\end{equation}
The second bound holds if all points of $U$ have the same coordinate $x_\mu$. It follows from the first with $\int_0^1t^{D}e^{-tE}dt\ge c(1+E)^{-D-1}$.

\subsection{Opposite signs}

\begin{lemma}\label{L:rot-signs}
Let $r_jU=\eps_jU$ for all axes $j$. Let $\mathcal A$ be a set of axes such that all points of $U$ have the coordinate $0$ in the directions of $\mathcal A$, and such that $\eps$ takes both values on $\mathcal A$. For each $\delta>0$ there are $a>0$ and $C$ such that for $0<\rho\le1$, $\rho\le r_j\le\rho^{-a}$ and $i\in\mathcal A$
\begin{equation}\label{e:rot-signs}
 \int_{E\le\rho^{-a}}\frac{r_i}{r_i+E}\prod_{j\in\mathcal A\setminus i}1(\abs{p_j}\le r_j)\,d\nu_i^U\le C\rho^{-\delta}\prod_{j\in\mathcal A}r_j .
\end{equation}
If all points of $U$ lie on the line $\R e_l$ and $\mathcal A$ consists of the other three axes, then for $\rho\le r_l\le1$ also
\begin{equation}\label{e:rot-signs-line}
 \int_{E\le1}\frac{r_l}{r_l+E}\prod_{j\in\mathcal A}1(\abs{p_j}\le r_j)\,d\nu_l^U\le C\rho^{-\delta}\,r_l\prod_{j\in\mathcal A}r_j .
\end{equation}
\end{lemma}
\begin{proof}
It is enough to take $\rho$ small.

\emph{Profiles.} For an even $g\in C_c^\infty(\R)$ put $g^\vee(t)=\int g(p)e^{ipt}dp$ and
\[
 \mathsf Lg(E)=\int_{\R}g^\vee(t)e^{-\abs tE}dt=\int g(p)\,\frac{2E}{E^2+p^2}\,dp,\qquad \mathsf Lg(0)=2\pi g(0).
\]
Fix a large integer $m$. For $q>0$ put $q_s=(s+1)q$, $s=1,\dots,m$. Partial fractions give for $p^2<q^2$
\[
 \frac{2E}{E^2+p^2}\prod_{s\le m}\frac{q_s^2-p^2}{q_s^2+E^2}=\frac{2E}{E^2+p^2}-\sum_sc_s(p)\,\frac{2E}{E^2+q_s^2},\qquad c_s(p)=\prod_{s'\ne s}\frac{q_{s'}^2-p^2}{q_{s'}^2-q_s^2}.
\]
Let $g$ be supported in $[-\varsigma,\varsigma]$. Multiply by $g(p)$, integrate, and average over $q\in[\varsigma,2\varsigma]$ with a smooth density. So $g$ is replaced by $\tilde g=g-g^{\rm c}$ with an even smooth function $g^{\rm c}$, the \emph{correction at the radius $\varsigma$}, such that
\begin{enumerate}[label=(\alph*),nosep]
\item $g^{\rm c}$ lives in $2\varsigma\le\abs p\le C_m\varsigma$, and $\abs{g^{\rm c}}\le C_m\varsigma^{-1}\int\abs g$,
\item $\tilde g^\vee(t)=O(t^{2m})$ at $t=0$, since $\mathsf L\tilde g(E)=O(E^{-2m-1})$ at infinity,
\item if $0\le g\le1$, then $0\le\mathsf L\tilde g\le C_m\min(1,(\varsigma/E)^{2m})$, and $\mathsf L\tilde g\ge c_m\mathsf Lg$ for $E\le\varsigma$.
\end{enumerate}

\emph{One function, two axes.} Let $i,i'\in\mathcal A$ have opposite signs, let $g_j\ge0$, $j\in\mathcal A$, be profiles, and replace $g_i,g_{i'}$ by $\tilde g_i,\tilde g_{i'}$ with the radii $\varsigma,\varsigma'$. Integrate $F_U(x)$, $x\in\R^{\mathcal A}$, against $\prod_jg_j^\vee(x_j)$. On $\R^{\mathcal A}$ the function $F_U$ has a singularity at $x=0$ only, of finite order, and by (b) the integral converges absolutely if $m$ is large. By \eqref{e:rot-spec}, \eqref{e:rot-moments} and Fubini's theorem, up to a common power of $2\pi$,
\[
 \eps_i\int\mathsf L\tilde g_i(E)\,\tilde g_{i'}(p_{i'})\prod_{j\ne i,i'}g_j(p_j)\,d\nu_i^U=\eps_{i'}\int\mathsf L\tilde g_{i'}(E)\,\tilde g_i(p_i)\prod_{j\ne i,i'}g_j(p_j)\,d\nu_{i'}^U .
\]
The signs are opposite. Insert $\tilde g=g-g^{\rm c}$ for the transverse profiles and drop the term with $g_i$ on the right, which has a favourable sign:
\begin{equation}\label{e:rot-transfer}
 \int\mathsf L\tilde g_i\,g_{i'}\prod g_j\,d\nu_i^U\le\int\mathsf L\tilde g_i\,\abs{g^{\rm c}_{i'}}\prod g_j\,d\nu_i^U+\int\mathsf L\tilde g_{i'}\,\abs{g_i^{\rm c}}\prod g_j\,d\nu_{i'}^U .
\end{equation}
In the first term on the right $\abs{p_{i'}}\ge2\varsigma'$. If all profiles are at most one and $\varsigma,\varsigma'\ge1$, then by (c) and \eqref{e:rot-moments} it is at most
\begin{equation}\label{e:rot-far}
 C\,\varsigma'^{-2M}\int\min\big(1,(\varsigma/E)^{2m}\big)\abs{p_{i'}}^{2M}d\nu_i^U\le C\,\varsigma^{D(M)+1}\varsigma'^{-2M},\qquad 2m>D(M) .
\end{equation}
In the second term the time axis is $i'$, and $\abs{g_i^{\rm c}}\le C\varsigma^{-1}\int g_i$ is a wide profile.

\emph{The walk.} There is a finite sequence $i_0=i,i_1,\dots,i_n$ in $\mathcal A$ such that neighbours have opposite signs and $i_0,\dots,i_{n-1}$ contains all of $\mathcal A$: between two axes of equal sign insert one of the other sign. Start with $g_j=f(\cdot/r_j)$, where $f$ is even and smooth, $0\le f\le1$, $f=1$ on $[-1,1]$ and $f=0$ off $[-2,2]$. Use \eqref{e:rot-transfer} for $(i_s,i_{s+1})$, $s=0,\dots,n-1$, with the radius $\varsigma_s=\rho^{-a_s}$ for the axis $i_s$, where $0<a<a_0<a_1<\dots<a_n$. After each step replace $\abs{g^{\rm c}}$ by a larger smooth even profile of comparable height and width. When the walk leaves an axis $j$ for the first time, the profile of height one and width $2r_j$ becomes one of width $C\varsigma_s$ and height at most $Cr_j$. Later its height stays at most $Cr_j$. So after $n$ steps all factors $r_j$ have come out, and what is left is at most $C\varsigma_n^{D(0)+1}\prod r_j$ by \eqref{e:rot-moments}. The errors \eqref{e:rot-far} are at most $C\rho^{2Ma_{s+1}-(D(M)+1)a_s}$.

The constants are chosen in this order. First $a_n$ with $(D(0)+1)a_n\le\delta$. If $a_{s+1}$ is chosen, then $M$ with $2Ma_{s+1}\ge5$, and then $a_s$ with $(D(M)+1)a_s\le1$. So the errors are at most $C\rho^4\le C\prod r_j$. Then $a<a_0$, and $m$ large for all $M$ that occurred. Finally $\mathsf L\tilde g_i\ge c\,\mathsf Lg_i\ge c'\frac{r_i}{r_i+E}$ for $E\le\rho^{-a}$ by (c). This proves \eqref{e:rot-signs}.

\emph{The line as time.} Let the points of $U$ have $\abs{x_l}\le\ell_0$. Let $\chi\in C_c^\infty(\R)$ be even, $0\le\chi\le1$, $\chi=1$ on $[-2\ell_0-1,2\ell_0+1]$, and $q=(f^\vee/f^\vee(0))^2\ge0$. Choose $i'\in\mathcal A$ with the sign opposite to that of $l$. Integrate $F_U$ over $\R^4$ against $(1-\chi(x_l))\,q(r_lx_l)\,\tilde g_{i'}^\vee(x_{i'})\prod_{j\ne l,i'}g_j^\vee(x_j)$, with $\tilde g_{i'}$ corrected at the radius $\rho^{-a_0}$. In the axis $l$ the time profile is $R(E)=\int(1-\chi(t))q(r_lt)e^{-\abs tE}dt$, and
\[
 R(E)\ge\frac c{r_l+E}\quad(E\le1),\qquad R(E)\le\frac C{r_l}e^{-(2\ell_0+1)E}.
\]
In the axis $i'$ the profile in $p_l$ is $Q_1-Q_2$, where $Q_1\ge0$ is the transform of $q(r_l\,\cdot)$ and $Q_2$ that of $\chi\,q(r_l\,\cdot)$. So $\abs{Q_2}\le C$, uniformly in $r_l$. As before
\[
 \int R(E)\,g_{i'}\prod g_j\,d\nu_l^U\le\int R(E)\abs{g_{i'}^{\rm c}}\prod g_j\,d\nu_l^U+C\int\mathsf L\tilde g_{i'}(E)\prod g_j\,d\nu_{i'}^U .
\]
The first term is at most $C_Mr_l^{-1}\rho^{2Ma_0}$ for each $M$. The second has no restriction on $p_l$. It is the left side of the first step of the walk in $\mathcal A$ that starts at $i'$, so it is at most $C\rho^{-\delta}\prod_{j\in\mathcal A}r_j$. Multiply by $r_l$.
\end{proof}

\begin{corollary}\label{C:rot-weights}
Let $U,U'$ be eigenvectors of all reflections, with sets $\mathcal A,\mathcal A'\ni i$ as in the lemma, and $\rho\le r_j\le1$. Let $\abs{f_j(p_j)}\le(1+\abs{p_j}/r_j)^{-M}$ for $j\ne i$ and $\abs{f_i(E)}\le\frac{r_i}{r_i+E}e^{-\kappa E}$, where $\kappa$ is larger than twice the extents in the direction $i$. If $M\ge M(\delta)$, then
\[
 \Big|\int f_i(E)\prod_{j\ne i}f_j(p_j)\,d\nu_i^{U,U'}\Big|\le C\rho^{-\delta}\Big(\prod_{j\in\mathcal A}r_j\prod_{j\in\mathcal A'}r_j\Big)^{1/2}.
\]
\end{corollary}
\begin{proof}
By Schwarz's inequality let $U=U'$. Cut each $\abs{p_j}$, $j\in\mathcal A$, into the parts $2^{n-1}r_j<\abs{p_j}\le2^nr_j$ as long as $2^nr_j\le\rho^{-a}$. \eqref{e:rot-signs} with $2^nr_j$ in place of $r_j$ gives a convergent sum if $M\ge2$. In the rest $E\ge\rho^{-a}$, or some $f_j$ is at most $C\rho^{aM}$. Since $e^{-\kappa'E}d\nu_i^U$ is finite for some $\kappa'<\kappa$, this is at most $C\rho^4$ for large $M$.
\end{proof}

\subsection{The diagonal entries of the stress}

We may take $T$ as a tensor under signed permutations with $\mathsf KT=T$, since averaging over these symmetries changes neither its conservation and symmetry nor its fluxes. Then $r_jT_{\mu\nu}=-T_{\mu\nu}$ if exactly one of $\mu,\nu$ is $j$, and $r_jT_{\mu\nu}=T_{\mu\nu}$ otherwise. So $T_{\mu\nu}$ with $\mu\ne\nu$ has both signs, and $T_{bb}$ has only the sign $+$. The derivative $\partial_bT_{jk}$ with $j,k\ne b$ has both signs again: $-$ for $b$, and $+$ for some other axis.

\begin{lemma}\label{L:rot-diag}
For $\delta>0$ and $\rho\le r_j\le1$, $j\ne b$, with $\mathsf w=\max_jr_j$,
\begin{equation}\label{e:rot-diag}
 \int_{E\le1}E\prod_{j\ne b}1(\abs{p_j}\le r_j)\,d\nu_b^{T_{bb}}\le C\rho^{-\delta}\,\mathsf w^4\prod_{j\ne b}r_j .
\end{equation}
If $\mathsf w\le\rho^{1/40}$ and $M\ge M(\delta)$, this holds with $\prod(1+\abs{p_j}/r_j)^{-M}$ in place of the indicators.
\end{lemma}
\begin{proof}
Let $C_{\mu\nu,\sigma\tau}(y)=\langle T_{\mu\nu}(y)T_{\sigma\tau}(0)\rangle$, $y\ne0$.

\emph{Extension to $y=0$.} By \eqref{e:volume} $C$ has a singularity of finite order at $0$. So it extends to a tempered distribution $\widehat C$. By averages we can give it the symmetries of $C$: it is a tensor under signed permutations, even in $y$, and symmetric in $\mu\nu$, in $\sigma\tau$ and under exchange of the two pairs. $\partial_\mu\widehat C_{\mu\nu,\sigma\tau}$ is supported at $0$, so it is a finite sum of derivatives of $\delta_0$, of odd orders. The part of order one is $q_{\alpha\nu,\sigma\tau}\partial_\alpha\delta_0$ with a tensor $q$ that is invariant under signed permutations. Such a tensor is a combination of $\delta_{\alpha\nu}\delta_{\sigma\tau}$, $\delta_{\alpha\sigma}\delta_{\nu\tau}$, $\delta_{\alpha\tau}\delta_{\nu\sigma}$ and $\delta_{\alpha\nu\sigma\tau}$, and the second and third have the same coefficient. So $q$ has the symmetries of $\widehat C$. Replace $\widehat C$ by $\widehat C-q\,\delta_0$. Then
\begin{equation}\label{e:rot-contact}
 \partial_\mu\widehat C_{\mu\nu,\sigma\tau}=\sum_{\abs\alpha\ge3}q^\alpha_{\nu,\sigma\tau}\,\partial^\alpha\delta_0\qquad\text{(a finite sum)}.
\end{equation}

\emph{The test in time.} Consider $\mathsf P(x)=7x-14x^2+9x^3-2x^4=x(1-x)(7-7x+2x^2)$. It is not negative on $[0,1]$, since $7-7x+2x^2>0$. Let $w$ be the even function that is for $t>0$ the average of $7\delta_s-14\delta_{2s}+9\delta_{3s}-2\delta_{4s}$ over $s\in[\frac18,\frac14]$ with a smooth density. Then
\begin{equation}\label{e:rot-w}
 \int w(t)e^{-\abs tE}dt\ge0\quad(E\ge0),\qquad\int w(t)e^{-\abs tE}dt\ge cE\quad(E\le1),
\end{equation}
because this is an average of $2\mathsf P(e^{-sE})$. The coefficients $(\alpha_1,\dots,\alpha_4)=(7,-14,9,-2)$ satisfy $\sum\alpha_k=\sum k^2\alpha_k=\sum k^4\alpha_k=0$. Hence $\int_0^\infty w\,t^{n}dt=0$ for $n=0,2,4$. Let $u(t)=\frac16\int_{\abs t}^\infty(s-\abs t)^3w(s)ds$. Near $t=0$ the terms with $\abs t$ and $\abs t^3$ vanish, so $u=u_0+u_2t^2$ there. So $u$ is even, smooth, of compact support, $u''''=w$, and $\int u=0$. Hence $u=v''$ with an even $v\in C_c^\infty(\R)$.

\emph{Conservation four times.} Let $q=(f^\vee/f^\vee(0))^2$ as before and $\Phi(y)=\prod_{j\ne b}q(r_jy_j)$. Its transform is a product of nonnegative functions that are at least $cr_j^{-1}$ on $\abs{p_j}\le r_j$. By \eqref{e:rot-spec} and \eqref{e:rot-w}
\begin{equation}\label{e:rot-I}
 \mathsf I:=\int C_{bb,bb}(y)\,w(y_b)\Phi(y)\,dy\ \ge\ c\prod_{j\ne b}r_j^{-1}\int_{E\le1}E\prod_{j\ne b}1(\abs{p_j}\le r_j)\,d\nu_b^{T_{bb}} .
\end{equation}
$w$ vanishes near zero, so $\mathsf I=\widehat C_{bb,bb}(\partial_b^4(u\Phi))$. Use \eqref{e:rot-contact} twice for the first pair of indices and twice for the second. Each time an index $b$ and a derivative $\partial_b$ are replaced by $j\ne b$ and $-\partial_j$. So
\[
 \mathsf I=\sum_{j,k,l,m\ne b}\widehat C_{jk,lm}\big(u\,\partial_j\partial_k\partial_l\partial_m\Phi\big)+\mathsf I_0 .
\]
$\mathsf I_0$ is a finite sum of derivatives of $u\Phi$ at $0$, of order at least six. In $y_b$ only the orders $0$ and $2$ occur, because $u=u_0+u_2y_b^2$ near $0$. So there are at least four derivatives in the other directions, and $\abs{\mathsf I_0}\le C\mathsf w^4$.

\emph{The remaining terms.} Write $u=v''$ and move $\partial_b^2$ to $\widehat C$. Away from zero $\partial_b^2C_{jk,lm}=-\langle X_{jk}(y)X_{lm}(0)\rangle$ with $X_{jk}=\partial_bT_{jk}$. The test function $v\,\partial_j\partial_k\partial_l\partial_m\Phi$ is $v(y_b)$ times at most $\mathsf w^4$ times $\prod_{n\ne b}\psi_n(r_ny_n)$ with Schwartz functions $\psi_n$ from a finite set. Put $\chi_0(y)=\prod_n\chi(y_n)$ with an even cutoff $\chi\in C_c^\infty$, $\chi=1$ near $0$. The part with $\chi_0$ is at most $C\mathsf w^4$, since $\widehat C$ has finite order. For the rest write
\[
 1-\chi_0=\sum_n(1-\chi(y_n))\prod_{n'<n}\chi(y_{n'}) .
\]
In the term $n$ use the axis $n$ as time, where $\abs{y_n}\ge c_1>0$. The factors in the other directions are $\psi(r\,\cdot)$, with a transform at most $C_Mr^{-1}(1+\abs p/r)^{-M}$, or they have compact support, which is the case $r=1$. The factor in time gives at most $Cr_n^{-1}\frac{r_n}{r_n+E}e^{-c_1E/2}$, with $r_b=1$. $X_{jk}$ and $X_{lm}$ have both signs on the set $\mathcal A$ of all four axes. So Corollary~\ref{C:rot-weights} bounds the term by $C\mathsf w^4\rho^{-\delta}$. Hence $\mathsf I\le C\rho^{-\delta}\mathsf w^4$, and \eqref{e:rot-I} gives \eqref{e:rot-diag}.

\emph{Tails.} Sum \eqref{e:rot-diag} over dyadic multiples of the $r_j$ up to one. This converges for $M\ge6$. In the rest some $\abs{p_j}>1$, and the weight is at most $r_j^M\le\rho^{M/40}\le\rho^8$.
\end{proof}

\subsection{No flux at infinity}

Let $K$ be an antisymmetric matrix. For a word $W=\prod A_i(x_i)$ let $\Theta_KW$ be the sum over $i$ of the words in which $A_i$ is replaced by $K\!\cdot\!A_i+(Kx_i)_\nu\partial_\nu A_i$, where $K\!\cdot\!A_i$ is the action of $\mathfrak{spin}(4)$ on the list. By Proposition~\ref{P:charges}(a) the identities for the flux of $T$ through a small sphere hold on every torus. They are integrals over compact sets, so they hold in the limit theory. Let $V$ be a vector field of compact support that is equal to $Ky$ near all $x_i$. Since $T$ is conserved and symmetric, Gauss' theorem gives
\begin{equation}\label{e:rot-ward}
 \langle\Theta_KW\rangle=-\int\partial_\mu V_\nu(y)\,\langle T_{\mu\nu}(y)\,W\rangle\,dy .
\end{equation}
One can differentiate in the $x_i$ with $V$ fixed. So $\partial_{x_i}\langle\Theta_KW\rangle=\langle\Theta_KW'\rangle$, where $W'$ has the differentiated field at $x_i$.

\begin{proposition}\label{P:rot-line}
If all points of $W$ lie on a coordinate line, then $\langle\Theta_KW\rangle=0$ for all $K$, and all derivatives of $\langle\Theta_KW\rangle$ in the points vanish there.
\end{proposition}
\begin{proof}
Let the line be $\R e_a$, and first $(Ky)_b=y_a$, $(Ky)_a=-y_b$, and $0$ for the other two axes $c,d$. Odd words vanish, so let $W$ be even.

\emph{The vector field.} Let $\eta\in C_c^\infty(\R)$ be even and equal to one on $[-1,1]$, $\ell(t)=t\eta(t)$, $\ell_L(t)=L\ell(t/L)$, and for large $L$
\[
 V_b=\ell_L(y_a)\,\ell_L'(y_b)\,\eta_c\eta_d,\qquad V_a=-\ell_L'(y_a)\,\ell_L(y_b)\,\eta_c\eta_d,\qquad\eta_c=\eta(y_c/L^2),\ \eta_d=\eta(y_d/L^2).
\]
The two terms with $T_{ab}$ in \eqref{e:rot-ward} cancel, since $\partial_aV_b+\partial_bV_a=0$. There remain the terms with
\begin{equation}\label{e:rot-terms}
 \ell_L(y_a)\ell_L''(y_b)\eta_c\eta_d\,T_{bb},\qquad-\ell_L''(y_a)\ell_L(y_b)\eta_c\eta_d\,T_{aa},\qquad \partial_\mu V_bT_{\mu b}+\partial_\mu V_aT_{\mu a},\ \ \mu\in\{c,d\}.
\end{equation}
Under $r_a$ and under $r_b$ these densities are odd, and under $r_c,r_d$ they are even. So we may replace $W$ by its projection on the signs $(-,-,+,+)$ for $(a,b,c,d)$. This is a combination of words on the same line. Lemma~\ref{L:rot-signs} holds for it with $l=a$ and $\mathcal A=\{b,c,d\}$. Put $r_a=r_b=L^{-1}$, $r_c=r_d=L^{-2}$, $\rho=L^{-40}$. So
\[
 r_br_cr_d=r_ar_cr_d=L^{-5},\qquad r_ar_br_cr_d=L^{-6},\qquad r_cr_d=L^{-4}.
\]
In each term use as time the axis in which the cutoff is differentiated. There $\abs{y_\mu}\ge L$ or $L^2$, outside $W$. Transforms of the other cutoffs are at most $Cr_j^{-1}(1+\abs{p_j}/r_j)^{-M}$, with one more factor $L$ for $\ell_L$. Let $\delta$ denote small numbers that may change.

\emph{Time $c$ or $d$.} The entries are $T_{cb},T_{ca}$, which have both signs. The time profile is at most $L^{-2}\int\abs{\eta'(t/L^2)}e^{-tE}dt\le C\frac{r_c}{r_c+E}e^{-\kappa E}$. In the axes $a,b$ the factors are $L\cdot L$ and $L$, and in the axis $d$ it is $L^2$. By Corollary~\ref{C:rot-weights} the term is at most
\[
 C\,L^5\big(L^{-6}\cdot L^{-5}\big)^{1/2}L^{\delta}=C\,L^{-1/2+\delta}.
\]

\emph{Time $b$.} The entry is $T_{bb}$. The time profile is at most $Ce^{-LE}$, and the other factors are $L^2\cdot L^2\cdot L^2=L^6$. The part $E\ge1$ is exponentially small. For $L^{-40}\le E\le1$ use Schwarz's inequality with the weights $E$ for $T_{bb}$ and $E^{-1}$ for $W$. Lemma~\ref{L:rot-diag} gives $L^{-4+\delta}L^{-5}$ for the first. For the second use \eqref{e:rot-signs} with $i=b$ and dyadic numbers $e$ in place of $r_b$. The mass of $E\le e$ is at most $CL^{\delta}e\,r_cr_d$, so the sum over $e$ of $e^{-1}$ times this is at most $CL^{-4+\delta}$. Together
\[
 C\,L^6\big(L^{-9}\cdot L^{-4}\big)^{1/2}L^\delta=C\,L^{-1/2+\delta}.
\]
For $E\le L^{-40}$ the mass of $T_{bb}$ is bounded and that of $W$ is at most $CL^{-44+\delta}$. This part is at most $CL^{6-22+\delta}$.

\emph{Time $a$.} The entry is $T_{aa}$, and the other factors are again $L^6$. By \eqref{e:rot-signs-line} the mass of $W$ in $E\le e$ is at most $CL^\delta e\,r_br_cr_d$. The same computation gives $CL^6(L^{-9}L^{-5})^{1/2}L^\delta=CL^{-1+\delta}$.

The left side of \eqref{e:rot-ward} does not depend on $L$. So it is zero. This holds for all words on the line, so also for those with differentiated fields. Hence all derivatives of $\langle\Theta_KW\rangle$ vanish on the line, for the three $K$ whose plane contains it. The operators $\mathsf D_K:\langle W\rangle\mapsto\langle\Theta_KW\rangle$ are differential operators on the family of all words, and $\mathsf D_{[K,K']}=[\mathsf D_K,\mathsf D_{K'}]$ up to the sign convention. So the statement holds for commutators, and then for all $K$.
\end{proof}

\subsection{From a line to all configurations}

\begin{lemma}\label{L:rot-analytic}
Let $A$ be a field, $e_\mu$ an axis and $\tau>0$. The vector $v(q)=e^{-\tau H_\mu}A(q)\Omega_\mu\in\Hil_\mu$ is real analytic in $q\in\{q_\mu<0\}$.
\end{lemma}
\begin{proof}
Fix $q_\mu$, let $z\perp e_\mu$ and $v(z)=v(q+z)$. Then $(v(z),v(z'))=\mathsf f(z'-z)$, where $\mathsf f(z)$ is the mean of $\theta_\mu A$ and $A$ at the displacement $(-2t,z)$ with $t=\tau+\abs{q_\mu}$. For small $z$ let $g(z)\in\Spin(4)$ be the rotation in the plane of $e_\mu$ and $z$ that turns $(-2\sqrt{t^2+z^2/4},0)$ into $(-2t,z)$. Let $\hat{\mathsf f}(z)$ be the value that covariance would give: the mean of $g(z)^{-1}\theta_\mu A$ and $g(z)^{-1}A$ on the axis at the distance $2\sqrt{t^2+z^2/4}$. By the spectral theorem the means of two fields on the axis are analytic in the distance. So $\hat{\mathsf f}$ is analytic near $0$. By Proposition~\ref{P:rot-line} all derivatives at $g=1$ of the function $g\mapsto g^{-1}\langle\,\cdot\,\rangle(g\,\cdot\,)$ on words of two fields on the axis vanish. So $\mathsf f$ and $\hat{\mathsf f}$ have the same derivatives at $0$, and with some $R>0$
\[
 \norm{\partial^\alpha v(z)}^2=\abs{\partial^{2\alpha}\mathsf f(0)}=\abs{\partial^{2\alpha}\hat{\mathsf f}(0)}\le C\,R^{-2\abs\alpha}(2\abs\alpha)!
\]
for every $z$. Derivatives in $q_\mu$ are powers of $H_\mu$, and $\norm{H_\mu^ke^{-\tau H_\mu/2}}\le(2k/\tau)^k$. Use half of the heat for each. So the Taylor series of $v$ converges near every point to $v$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{P:axioms}(a)]
\emph{Covariance.} Let $W$ be a word and $x_1$ a point whose coordinate $\mu$ is larger than that of all other points, or smaller than that of all of them. As a function of $x_1$ in this half space, with the other points fixed, $\langle W\rangle$ is locally the product of a fixed vector with one of Lemma~\ref{L:rot-analytic}. So it is analytic there. The same holds for $\langle\Theta_KW\rangle$ and for its derivatives in the other points. Hence, if $\langle\Theta_KW\rangle$ vanishes with all derivatives in all points at one position of $x_1$ in the half space, then it does so at all positions of $x_1$ in it.

Fix two axes $a,b$, and let the numbers $\abs{(x_i)_b}$ be distinct and not zero. Such configurations are dense. Number the points by decreasing $\abs{(x_i)_b}$. Move $x_1$ first. It is extreme in the direction $b$. Keep $(x_1)_b$ and move it to the position where its coordinate $a$ is a number $L_1$ larger than all other coordinates $a$, and its other two coordinates are zero. There it is extreme in the direction $a$. Keep $(x_1)_a$ and move $(x_1)_b$ to zero. Then move $x_2$ in the same way, with $L_2>L_1$. It is extreme in the direction $b$, since the points already moved have the coordinate zero there. After all moves the points are distinct and on the line $\R e_a$. There $\langle\Theta_KW\rangle$ vanishes with all derivatives, by Proposition~\ref{P:rot-line}. Go back through the moves. So $\langle\Theta_KW\rangle=0$ at the start, and by continuity at all configurations of distinct points. Integrate this identity along one-parameter groups. The words are covariant under $\Spin(4)$.

\emph{Positivity} in each hyperplane follows from that in $x_0=0$ by covariance, with $\theta=g\theta_0g^{-1}$.

\emph{Reconstruction.} Words are symmetric with the graded sign, since lattice words are. Let $f$ be a test function of $n$ points that vanishes with all derivatives where two points coincide. If $r\le1$ is the smallest distance, then Taylor's formula gives $\abs{f(x)}\le C^nr^{\nu n}\abs f$ with a Schwartz norm of an order proportional to $n$. With \eqref{e:volume} the words are bounded by $C^n$ times such a norm. This is the growth condition of \cite{OS}, in the form for test functions that vanish at coinciding points, as in \cite{AMT}. The theorem of Osterwalder and Schrader gives a separable Hilbert space $\Hil$, with $H\ge0$ from the axis $e_0$, and a unitary representation of the universal cover of the Poincar\'e group. Since $H\ge0$ after each boost, $H\ge\abs{\mathbf P}$.
\end{proof}

\section{Components and short distance: proof of Proposition~\ref{P:axioms}(b) to (d)}\label{S:pf-comp}

Let $\omega=\langle\cdot\rangle$ be a limit theory with its space $\Hil$. We use Proposition~\ref{P:axioms}(a), \eqref{e:volume} and Lemmas~\ref{L:column} and~\ref{L:vol-words}. The group is compact, connected, simply connected and simple.

\subsection{Words between vectors of energy zero}

We use negative times for vectors, with later times on the left. Write $\Theta$ for the antilinear time reflection reversing products and sending $\lambda$ to $C\gamma_0\lambda$ at the reflected point. Thus $\Theta w=(-1)^{|w|}\theta w$ for the reflection $\theta$ of Lemma~\ref{L:layers}.

Let the distinct points of $w$ lie strictly between $-s$ and $s$. The operator $e^{-sH}we^{-sH}$, with heat from each end to the nearest field, is bounded locally uniformly in the points. The same holds with any of the fields differentiated.

Indeed choose a grid of side $a\in3^{-\mathbb N}$ small enough to put at most one point in each cell. Shift the walls to give all points positive clearance, still positive in a neighbourhood. Take an inner slab between two time walls with all occupied cells strictly inside it. The two remaining heat factors are contractions. Translate the upper wall of the inner slab to zero and write $ma$ for its width. On negative words avoiding the walls the inner operator $K$ appends the slab to the word shifted by $-ma$. Its reflected slab gives the adjoint on this space by reflection of matrix elements. Thus both operations preserve null vectors and act on a common dense invariant domain.

Put $T=K^*K$ there. For $q=2^j$ the word for $\norm{T^qv\Omega}^2$ contains $4q$ copies of the slab, alternately reflected, translated by whole cells. The two end words keep their positions within their cells. Lemma~\ref{L:cells} gives
\[
 \norm{T^qv\Omega}^2\le C_v B^{4q},
\]
where $B$ is the product of the cell bounds of one copy. It is locally bounded by the clearance and the one-field estimate in the proof of \eqref{e:volume}. The iteration of Lemma~\ref{L:column} gives $\norm K\le B$. Matrix elements between negative words are smooth by separation. Integrating the locally uniform bounds for their derivatives gives norm continuity, also for every derivative word. Integrating once more identifies the norm derivatives. Put
\[
 M(w)=P_0\,w\,P_0:=P_0\big(e^{-sH}we^{-sH}\big)P_0 .
\]
This does not depend on $s$. It does not change if $w$ is shifted in time. Since $H\ge\abs{\mathbf P}$, vectors in $P_0\Hil$ are invariant under all translations, so $M(w)$ does not change under any translation. Reflection of the slab gives $M(w)^*=M(\Theta w)$. The vectors $w\Omega$ for words at negative times span a dense space, hence so do the vectors $P_0w\Omega=M(w)\Omega$ in $P_0\Hil$.

\begin{lemma}\label{L:ax-far}
Let $w_1,\dots,w_n$ be words, and let $w_i$ be shifted to $x_i$. If $(x_{i+1}-x_i)_0\to\infty$ for all $i<n$, then
\begin{equation}\label{e:ax-far}
 \omega\big(w_n(x_n)\cdots w_1(x_1)\big)\longrightarrow\big(\Omega,M(w_n)\cdots M(w_1)\Omega\big),
\end{equation}
uniformly in the other coordinates of the $x_i$. The same holds for each axis.
\end{lemma}
\begin{proof}
The word is a vacuum expectation of bounded operators $e^{-sH}w_ie^{-sH}$ with factors $E_i=e^{-t_iH+i\mathbf u_i\cdot\mathbf P}$ between them, $t_i\to\infty$. Replace $E_i$ by $P_0$, one after the other from the right. Each step costs at most a constant times $\norm{(E_i-P_0)v}$ with a vector $v$ that does not depend on the $x_i$, and $\norm{(E_i-P_0)v}=\norm{(e^{-t_iH}-P_0)v}\to0$. For another axis use covariance.
\end{proof}

\begin{lemma}\label{L:ax-commute}
The operators $M(w)$ commute with the graded sign, and $M(w)=0$ for odd $w$. Moreover $M(gw)=M(w)$ for all $g\in\Spin(4)$.
\end{lemma}
\begin{proof}
\emph{Order.} Let $\sigma$ be a permutation of $1,\dots,n$, and put $w_i$ at $x_i=T(\sigma(i)e_0+ie_1)$. Use Lemma~\ref{L:ax-far} for the axis $e_0$. As $T\to\infty$ the word of $w_1(x_1),\dots,w_n(x_n)$, written in a fixed order, tends to the graded sign of $\sigma$ times the vacuum expectation of the product of the $M(w_i)$ in the order of $\sigma$. Use it for the axis $e_1$. Then the limit does not depend on $\sigma$, since the differences $x_{i+1}-x_i$ have the coordinate $T$ along $e_1$ for each $\sigma$. So all orders give the same number up to the graded sign. With $T(\sigma(i)e_0+\sigma'(i)e_\mu)$ one sees in the same way that the limits for all axes agree. Keep the outside words $\Theta u,v$ fixed in the order and interchange two inner words. This gives graded commutation between $M(u)\Omega$ and $M(v)\Omega$, hence on $P_0\Hil$.

\emph{Odd words.} Let $w$ be odd. Then so is $\Theta w$, and $M(w)^*M(w)=-M(w)M(w)^*$. Positivity gives $M(w)=0$. Thus $M(\theta w)=M(\Theta w)$ for every word.

\emph{Rotations.} By covariance $\omega\big(gw_1(gx_1)\cdots gw_n(gx_n)\big)=\omega\big(w_1(x_1)\cdots w_n(x_n)\big)$. Let $x_i=iTe_0$ and $T\to\infty$. The vector $ge_0$ has a coordinate that is not zero, so the $gx_i$ separate along this axis. By Lemma~\ref{L:ax-far} and the first part
\begin{equation}\label{e:ax-moments}
 \big(\Omega,M(gw_1)\cdots M(gw_n)\Omega\big)=\big(\Omega,M(w_1)\cdots M(w_n)\Omega\big).
\end{equation}
Let $g$ be a rotation in a plane that contains $e_0$. Then $\theta g=g^{-1}\theta$ by Proposition~\ref{P:charges}(a), so by \eqref{e:ax-moments} for two words
\begin{equation}\label{e:ax-sym}
 \big(M(gv)\Omega,M(w)\Omega\big)=\big(\Omega,M(g^{-1}\theta v)M(w)\Omega\big)=\big(\Omega,M(\theta v)M(gw)\Omega\big)=\big(M(v)\Omega,M(gw)\Omega\big).
\end{equation}
Let $\mathcal D_0$ be the span of the $M(w)\Omega$. By \eqref{e:ax-sym} $U_gM(w)\Omega=M(gw)\Omega$ is well defined on $\mathcal D_0$ and symmetric. With the rotation $g'$ by half of the angle $U_g=U_{g'}^2$, so $U_g\ge0$. If the angle is a rational multiple of $2\pi$, then $U_g^N=1$ for some $N$ on even words. The span of the vectors $U_g^kM(w)\Omega$ has finite dimension and is invariant. A positive operator on it with $U_g^N=1$ is the identity. So $M(gw)\Omega=M(w)\Omega$. Since $M(w')\Omega$, $w'$ arbitrary, span a dense space and commute with these operators up to sign, $M(gw)=M(w)$. By continuity this holds for all angles. Rotations in the planes that contain $e_0$ generate $\Spin(4)$.
\end{proof}

So at infinite distance a word keeps no memory of its direction. The reason is that a rotation in a plane with the time axis acts on $P_0\Hil$ as a positive operator and, by rational angles, as one of finite order.

\subsection{The decomposition}

\begin{proof}[Proof of Proposition~\ref{P:axioms}(b)]
Let $\mathfrak M$ be the $C^*$-algebra generated by the operators $M(w)$ and $1$ on $P_0\Hil$. By Lemma~\ref{L:ax-commute} it is commutative. It is separable, since words of basis fields at rational points suffice by continuity. Let $\mathsf X$ be its compact metrizable space of characters. The functional $(\Omega,\cdot\,\Omega)$ is a probability measure $\nu$ on $\mathsf X$. $\Omega$ is cyclic for $\mathfrak M$, so $P_0\Hil\cong L^2(\nu)$, $\Omega\mapsto1$, and $\mathfrak M$ acts by multiplication. Since $\mathfrak M$ acts faithfully, $\nu$ has full support. Put
\[
 \omega_\chi(w)=\chi(M(w)),\qquad\text{so}\quad\omega(w)=(\Omega,w\Omega)=(\Omega,M(w)\Omega)=\int\omega_\chi(w)\,d\nu(\chi).
\]
Each configuration of distinct points lies in a slab, so $\omega_\chi$ is defined on all words.

\emph{Each $\omega_\chi$ satisfies} (a). It is multilinear in the fields and smooth in the points, with derivatives given by those of the fields, since $M$ is so in norm. It is symmetric with the graded sign, invariant under translations, and covariant under $\Spin(4)$ by Lemma~\ref{L:ax-commute}. For $F$ supported strictly at negative times use a slab ending at zero. The past heat acts as the identity on $P_0\Hil$, so $FP_0$ is bounded. Joining to the reflected slab gives $M((\Theta F)F)=(FP_0)^*FP_0\ge0$. For $G$ of parity $p$ at positive times take $F=\Theta G$. Then
\[
 (\Theta F)F=G(\Theta G)=(-1)^p(\Theta G)G=(\theta G)G .
\]
Applying the character gives both positivities. Positivity in the other hyperplanes follows by covariance. The next lemma with $D=\prod A_i(x_i)$ gives \eqref{e:volume} with the same constants. The theorem in \cite{OS} applies as before.

\emph{One vacuum.} Let $\Hil_\chi,H_\chi,\Omega_\chi$ belong to $\omega_\chi$, and let $P_{0,\chi}$ be the projection on $\ker H_\chi$. For a combination $w$ of words at negative times let $w_t$ be $w$ shifted by $-t$, $t>0$. In each space the reflected square has mean $\norm{e^{-tH}w\Omega}^2$ with the corresponding Hamiltonian and vacuum. The value at $t=0$ dominates and is integrable. Hence
\[
\begin{aligned}
 \int\norm{P_{0,\chi}w\Omega_\chi}^2d\nu
 &=\lim_{t\to\infty}\int\omega_\chi\big((\Theta w_t)w_t\big)d\nu
 =\lim_{t\to\infty}\omega\big((\Theta w_t)w_t\big)\\
 &=\norm{P_0w\Omega}^2=\int\abs{\omega_\chi(w)}^2d\nu .
\end{aligned}
\]
Since $\norm{P_{0,\chi}w\Omega_\chi}\ge\abs{\omega_\chi(w)}$ for each $\chi$, there is equality for almost every $\chi$. Then $P_{0,\chi}w\Omega_\chi=\omega_\chi(w)\Omega_\chi$. One null set serves for all combinations with rational points and coefficients, whose vectors are dense in $\Hil_\chi$. So $P_{0,\chi}$ has rank one. So $\omega_\chi(w'(x)w)\to\omega_\chi(w')\,\omega_\chi(w)$ as $x_0\to\infty$, uniformly in $\mathbf x$, and by covariance in each direction.
\end{proof}

\begin{lemma}[Bounds in components]\label{L:ax-roots}
Let $D$ be a word as in Lemma~\ref{L:vol-words} with its bound $B(D)$, or a word as in Proposition~\ref{P:volume} with $B(D)=C^jr^{-\nu j}$. Then $\abs{\omega_\chi(D)}\le B(D)$ for every $\chi$.
\end{lemma}
\begin{proof}
For $q\ge1$ Lemma~\ref{L:ax-far} shows that
\[
 \int\abs{\omega_\chi(D)}^{2q}d\nu=\big(\Omega,(M(\theta D)M(D))^q\Omega\big)
\]
is the limit of words with $q$ translates of $D$ and $q$ of $\theta D$, whose distances in time tend to infinity along multiples of the side of a cell. The words in $\omega$ are limits of those on cubes. So the integral is at most $B(D)^{2q}$. Take the root of order $2q$ and let $q\to\infty$. This bounds the essential supremum. $\omega_\chi(D)$ is continuous in $\chi$, and $\nu$ has full support.
\end{proof}

The constants in $B(D)$ enter as pure powers. This is why no constant is lost, and no component is left out in (c) below.

\begin{proof}[Proof of Proposition~\ref{P:axioms}(c)]
\emph{Expansions.} Let $D=(P_h-\pi_dP_h)W$ with $W$ at fixed distances. $\pi_dP_h$ is that of Proposition~\ref{P:fields}(d). Lemma~\ref{L:vol-words} with $m=1$ gives $\abs{\omega(D)}\le Ch^{d+1-k-\eps}$ on all cubes that are large enough, hence in $\omega$. Lemma~\ref{L:ax-roots} gives it for each $\omega_\chi$. Continuity and covariance of $\pi_dP_h$ are statements on lists.

\emph{Charges.} Conservation of $J,\bar J,T$ at separate points, and the symmetry of $T$, say that certain fields vanish in all words. They pass to the limit. The flux identity for $A$ and $YA$ says that
\[
 N=\int_{\abs{y-x}=s}J_\mu(y)A(x)\,d\sigma_\mu(y)\;W-(YA)(x)\,W
\]
vanishes in words on each torus, for all $W$ outside the sphere. The integral is over a compact set, so $\omega(N)=0$. This holds also if $W$ contains further words $u,u'$ at times far before and after the others. Move them to infinity. By Lemma~\ref{L:ax-far} $(\Omega,M(u')M(N)M(u)\Omega)=0$ for all $u,u'$, where $M(N)$ is an integral that converges in norm. So $M(N)=0$, and $\omega_\chi(N)=0$ for each $\chi$. The same holds for $\bar J$, for the fluxes of $T$ and for spheres around clusters. The flux of $P_h-\pi_dP_h$ is an integral of words as in the first part over a compact set of positions of the current, so it satisfies the same bound. The relations in Proposition~\ref{P:charges}(b) and (f) are relations between maps and elements of lists, and these are the same.
\end{proof}

\subsection{The pair of the bilinear}

Let $h$ run through the powers of $3$, and let $\varphi_h$ be the maps of Proposition~\ref{P:frames}. By Lemma~\ref{L:S} $S=s_h\varphi_h(\lambda\lambda+o(1))$. Apply $\mirror$: $\bar S=s_h\varphi_h(\bl\bl+o(1))$, with a fixed normalization of $\bl\bl$. The field $j$ is the only one of type $(1,1)$ and charge $0$ in $\cV_3$ up to a factor, so $j=j_h\varphi_h(\lambda\bl+o(1))$.

\begin{lemma}\label{L:ax-sizes}
As $h\to0$, $h^3\abs{j_h}$ has a limit in $(0,\infty)$, and $h^3s_h\to0$. For each $\eps>0$ $h^{3-\eps}\abs{s_h}\to\infty$.
\end{lemma}
\begin{proof}
By Proposition~\ref{P:charges}(e) $\Ybar=\kappa_h\varphi_h(\Ybar^{\Free}+o(1))\varphi_h^{-1}$ and $Y=\kappa_h'\varphi_h(Y^{\Free}+o(1))\varphi_h^{-1}$. With the mirror one can take $\kappa_h'=\kappa_h$. Insert this in $\{Y,\Ybar\}=\aconst\partial$ and use Proposition~\ref{P:frames}(b). So $h\kappa_h^2$ tends to a number that is not zero.

\emph{The current.} The types $(2,1)_{-1}$ and $(0,1)_{-1}$ occur once each in $\cV_{7/2}$, with free forms $F\bl$ and $\bF\bl$. So $J=\varphi_h\big(p_hF\bl+p_h'\bF\bl+o(\abs{p_h}+\abs{p_h'})\big)$. Divide by $\abs{p_h}+\abs{p_h'}$. By Proposition~\ref{P:frames}(a) a limit point $pF\bl+p'\bF\bl$ is conserved in the free theory. Since $\partial\!\cdot\!(F\bl)=0$ and $\partial\!\cdot\!(\bF\bl)\ne0$ there, $p'=0$. The flux of $J$ through the sphere of radius $h$ is $Y$ at every $h$. So $h^3p_h$ times the free flux of $F\bl$, which is a nonzero multiple of $Y^{\Free}$, is $\kappa_h(Y^{\Free}+o(1))$. Hence $h^3p_h/\kappa_h$ has a nonzero limit.

\emph{The field $j$.} The part of $Y_\alpha j_{\beta\dot\beta}$ that is symmetric in $\alpha\beta$ has the type $(2,1)_{-1}$. So it is a number $n$ times the part of $J$ of this type, and $n$ does not depend on $h$. In frames it is $\kappa_hj_h\varphi_h(F\bl+o(1))$ up to a nonzero constant. So $n\ne0$, and $\kappa_hj_h/p_h$ has a nonzero limit. With the above $h^3j_h$ has one.

\emph{The field $S$.} By \eqref{e:mult} $\Ybar_{\dot1}j_{\alpha\dot2}-\Ybar_{\dot2}j_{\alpha\dot1}=uY_\alpha S$, with $u\ne0$ by Proposition~\ref{P:u}. In the free theory $\Ybar^{\Free}_{\dot\alpha}(\lambda_\alpha\bl_{\dot\beta})$ is a multiple of $\lambda_\alpha\bF_{\dot\alpha\dot\beta}$, which is symmetric in the dotted indices. So the left side is $\kappa_hj_h\varphi_h(o(1))$. The right side is $u\,\kappa_hs_h\varphi_h(Y_\alpha^{\Free}(\lambda\lambda)+o(1))$ with $Y^{\Free}_\alpha(\lambda\lambda)\ne0$. So $s_h=o(j_h)=o(h^{-3})$. The last claim is in Lemma~\ref{L:S}.
\end{proof}

The decay of $h^3s_h$ is the anomaly: $u\ne0$, while the same relation in the free theory has $u=0$.

\begin{proof}[Proof of Proposition~\ref{P:axioms}(d)]
Let $\omega$ be the limit theory or one of the $\omega_\chi$. Let $r=hy$ with $1\le y<3$. By Proposition~\ref{P:frames}(a) on the reference cube
\[
 \Word\big(S(re_0)\bar S(0)\big)=s_h^2\,(c_1y^{-6}+o(1)),\qquad c_1y^{-6}=\Free\big(\lambda\lambda(ye_0)\;\bl\bl(0)\big),\ c_1\ne0 .
\]
By Proposition~\ref{P:axioms}(c) with $d=0$ and no further field, $p(r)$ and this word differ by $O(r^{-5-\eps})$, since both have the same $\pi_0$ and the unit has the mean one. By Lemma~\ref{L:ax-sizes} this is $o(s_h^2)$. So the first two claims hold. For the third, $\partial S$ is a field and $\partial S=h^{-1}s_h\varphi_h(\partial^{\Free}(\lambda\lambda)+o(1))$ by Proposition~\ref{P:frames}(b). So $p'(r)=h^{-1}s_h^2(-6c_1y^{-7}+o(1))$ with the same argument.

For three fields the word on the reference cube is $j_hs_h^2$ times the free word at $0,ye_0,2ye_0$ up to $o(1)$. The free word has one contraction scheme: $\bl$ in $j$ with one factor $\lambda$ at $ye_0$, the other $\lambda$ with one factor $\bl$ at $2ye_0$, and the other $\bl$ there with $\lambda$ in $j$. Each contraction is a nonzero multiple of $x_{\alpha\dot\alpha}\abs x^{-4}$. All three differences are parallel to $e_0$. So the word is a nonzero multiple of $\dim G\;y^{-9}(e_0)_{\alpha\dot\alpha}$. As before the error in passing to $\omega$ is $O(r^{-8-\eps})=o(j_hs_h^2)$. In the connected word $\omega(j)=0$ by covariance, and the terms $\omega(S)\,\omega(j\bar S)$ and $\omega(\bar S)\,\omega(jS)$ are $O(r^{-6-\eps})$. All connected words of three fields of a jointly Gaussian family vanish.
\end{proof}

\section{The strength is the size}\label{S:pf-strength}

A theory on tori has one free number, the size $c$. It can be changed in two ways: by the strength $\beta$ at fixed $\ell$, which inserts the action density, and by the unit of length, which inserts the trace of the stress. We show that the two agree, with no free constant. Partition functions then know the density of energy.

The group is compact, connected, simply connected and simple. In this section $[F]_{c;x}$ denotes the word of $F$ on the torus of shape $x$ at the size $c$, with its signs, so $[1]_{c;x}=T(c;x)$ and $[1]_{c;x_0}=1$. Put $\Sigma=\sum_\mu T_{\mu\mu}$, $S_+=S+\bar S$, $P_r=S_+(0)S_+(re_0)$ and
\[
 \mathring\Sigma_c=\Sigma-[\Sigma]_{c;x_0}1,\qquad \psi_c(r)=[P_r]_{c;x_0},\qquad \mathsf g_c(u)=\log\abs{\psi_c(e^{-u})} .
\]

\subsection{The insertion of the action}

Give each face a quarter of its weight at each of its four vertices. Cut the lattice into cells of $q^4$ sites, $q=q_0$, centred at the vertices $z$ of the mesh, and let $W_z$ be the sum of the weights in the cell of $z$. It is symmetric under the symmetries of the mesh that fix $z$, and $\sum_zW_z=W(X)$. Let $[F]_{\beta;x}$ be the integral of $F$ on the lattice with sides $\ell x$ over $Z_\beta(\ell x_0)^{\abs x/\abs{x_0}}$. By Propositions~\ref{P:quiet} and~\ref{P:mix} there are numbers $a_{\ell,\beta}$ such that $a_{\ell,\beta}(O+\mirror O)$ converges to $S_+$ in words. Let $r>0$ be smaller than the injectivity radius of the torus of shape $x_0$, and let $P^\beta_r$ be the product of two of these fields at $0$ and at the mesh vertex next to $r\ell e_0$.

\begin{proposition}[Insertion of the action]\label{I:action}
\begin{enumerate}[label=(\roman*),nosep]
\item The limits in Propositions~\ref{P:partition} and~\ref{P:fields}(b) hold along every sequence with $\ell/L(\beta)\to c$, for finitely many tori at once, locally uniformly at separate points. The field $T$ is continuous in $c$. For $c$ in a compact set the constant in \eqref{e:expansion} is uniform for $P_r$ with $d=0$ on the cube $x_0$, alone and with one field $T_{\mu\nu}$ at a fixed distance.
\item There are $M_{\ell,\beta}>0$, continuous in $\beta$, such that
\[
 A_z=\frac\beta{M_{\ell,\beta}}\big(W_z-[W_z]_{\beta;x_0}\big)
\]
has the following property. Each sequence with $\ell/L(\beta)\to c$ has a subsequence along which $A_z$ at $z/\ell\to y$ tends to $B(y)$ with a nonzero field $B\in\cV_4$, the same on all tori, alone and in words with $P^\beta_r$, locally uniformly at separate points.
\item For $\sigma\le r/4$ let $\mathcal N_\sigma(r)$ be the set of cells with centres within $\sigma\ell$ of the two places of $P^\beta_r$. There are numbers $m_{\ell,\beta}(\sigma)$ that do not depend on $r$, and $C_r$ that is uniform for $c$ in compact sets, with
\[
 \Big|\Big(\frac q\ell\Big)^4\sum_{z\in\mathcal N_\sigma(r)}[A_zP^\beta_r]_{\beta;x_0}-m_{\ell,\beta}(\sigma)\,[P^\beta_r]_{\beta;x_0}\Big|\le C_r\big(\sigma+\ell^{-1}\big)^{1/2}.
\]
\end{enumerate}
\end{proposition}

This is proved in Section~\ref{pt:section}.

The numbers $m_{\ell,\beta}$ may be unbounded. The content of (iii) is that they do not depend on $r$: the cells at one distance from a place form a set with the symmetry of the lattice, so the listed part of their sum is a number times $S_+$.

By (i) the limits are continuous in $c$, and the convergence is uniform for $c$ in compact sets. In particular $\psi_c(r)$, $\partial_r\psi_c(r)$ and words with one field $T$ are continuous in $(c,r)$ and in the points.

\emph{Reality.} Let $\mathsf K$ be the antilinear map of Lemma~\ref{L:sym}(ii). Reflection positivity and invariance under $r_\mu$ give $[\mathsf KF]_{c;x}=\overline{[F]_{c;x}}$ for even words. We take $\mathsf KT=T$, as in Section~\ref{S:pf-rot}. $\mathsf K$ commutes with $\mirror$ by Lemma~\ref{L:sym}(ii). It keeps the types and maps conserved currents to conserved currents. Those of the class of $\bar J$ form a line, so $\mathsf K\bar J$ is a multiple of $\bar J$, and $\mathsf K$ maps the kernel of $\Ybar$ among the scalars of charge $2$ to itself. This is the line of $S$ (Lemma~\ref{L:S}). So $\mathsf KS_+$ is a multiple of $S_+$, and we choose the phase of $S_+$ such that $\mathsf KS_+=S_+$. Then $\psi_c(r)$ and $[\mathring\Sigma_c(y)P_r]_{c;x_0}$ are real. $T(c;x)$ is real.

\subsection{The pair, and the flux of the dilation}

\begin{lemma}\label{L:ub-log}
For each $c$ write $\mathsf g_c(u)=6u+\mathsf f_c(u)$. Then as $u\to\infty$
\begin{equation}\label{e:ub-log}
 \mathsf f_c(u)\to-\infty,\qquad \partial_u\mathsf f_c(u)\to0 .
\end{equation}
In particular $\abs{\psi_c(r)}\ge r^{-6+\eps}$ for each $\eps>0$ and $r\le r(\eps,c)$. There is no number $a_0$ with $\partial_u\mathsf g_c(u)=a_0+O(e^{-u/2})$, and for $\tau\ne0$ there is no number $b$ with $\mathsf g_c(v-\tau)-\mathsf g_c(v)=b+O(e^{-v/2})$.
\end{lemma}
\begin{proof}
Let $r=hy$ with a power $h$ of $3$ and $1\le y<3$. By Lemma~\ref{L:S} $S_+=s_h\varphi_h(\lambda\lambda+\bl\bl+o(1))$. In the free theory the pairs of $\lambda\lambda$ with itself and of $\bl\bl$ with itself vanish. So by Proposition~\ref{P:frames}(a), (b), with a number $c_1\ne0$,
\[
 \psi_c(r)=s_h^2\,(2c_1y^{-6}+o(1)),\qquad \psi_c'(r)=h^{-1}s_h^2\,(-12c_1y^{-7}+o(1)) .
\]
The quotient gives $r\psi_c'/\psi_c\to-6$, which is $\partial_u\mathsf g_c\to6$. By Lemma~\ref{L:ax-sizes} $h^3s_h\to0$. So $r^6\psi_c(r)\to0$, and $\mathsf f_c\to-\infty$.

If $\partial_u\mathsf g_c=a_0+O(e^{-u/2})$, then $a_0=6$ and $\partial_u\mathsf f_c=O(e^{-u/2})$. So $\mathsf f_c$ is bounded, which is false. In the last case $\mathsf f_c(v-\tau)-\mathsf f_c(v)\to0$ since $\partial_u\mathsf f_c\to0$. So $b=-6\tau$ and $\mathsf f_c(v-\tau)-\mathsf f_c(v)=O(e^{-v/2})$. Apply this along $v,v+\abs\tau,v+2\abs\tau,\dots$. The errors have a bounded sum. So $\mathsf f_c(v+n\abs\tau)$ is bounded in $n$, which is false.
\end{proof}

Let $\Omega_\sigma(r)$ be the cube $x_0$, centred at $0$, without the balls of radius $\sigma\le r/4$ about $0$ and $re_0$.

\begin{lemma}[Dilation]\label{L:ub-dilation}
There are numbers $m_c(\sigma)$ that do not depend on $r$, such that the limit
\begin{equation}\label{e:ub-H}
 \mathsf h_c(r)=\lim_{\sigma\to0}\Big(\int_{\Omega_\sigma(r)}[\mathring\Sigma_c(y)P_r]_{c;x_0}\,dy+m_c(\sigma)\,\psi_c(r)\Big)
\end{equation}
exists for small $r$. It is continuous in $(c,r)$, and
\[
 \mathsf h_c(r)=-r\,\partial_r\psi_c(r)+O(r^{-5-\eps}),
\]
uniformly for $c$ in compact sets.
\end{lemma}
\begin{proof}
Off the fields $\partial_\mu(T_{\mu\nu}(y)y_\nu)=\Sigma(y)$, since $T$ is conserved and symmetric. So the integral of $[\Sigma P_r]$ is a flux through the faces of the cube minus the outward fluxes through the two small spheres.

\emph{Faces.} $T$ is even, so its words are periodic. On opposite faces $T_{\mu\nu}y_\nu$ differs only through the coordinate $y_\mu$, which jumps by the side $(x_0)_\mu$. Let $\mathsf F_\mu$ be a face orthogonal to $e_\mu$. The faces give
\[
 \sum_\mu(x_0)_\mu\int_{\mathsf F_\mu}[T_{\mu\mu}(y)P_r]_{c;x_0}\,dy=\abs{x_0}\,[\Sigma]_{c;x_0}\,\psi_c(r)+O(r^{-5-\eps}) .
\]
Here \eqref{e:expansion} with $d=0$ was used twice, with $T_{\mu\mu}$ at a fixed distance and for $\psi_c(r)=\pi_0P_r+O(r^{-5-\eps})$, where $\pi_0P_r$ is read as a number, and $(x_0)_\mu\abs{\mathsf F_\mu}=\abs{x_0}$. The constants are uniform by \ref{I:action}(i).

\emph{The mean.} The term $-[\Sigma]_{c;x_0}1$ in $\mathring\Sigma_c$ contributes $-[\Sigma]_{c;x_0}(\abs{x_0}-2\abs{\mathsf B_\sigma})\psi_c(r)$ with the volume $\abs{\mathsf B_\sigma}$ of a small ball. The terms with $\abs{x_0}$ cancel.

\emph{Spheres.} Let $y=x_i+z$, $\abs z=\sigma$, about $x_i\in\{0,re_0\}$. The part with $x_i$ gives $x_i\cdot\partial$ on the field at $x_i$, by Proposition~\ref{P:charges}(a). The sum is $r\partial_r\psi_c(r)$. In the other part expand $T(x_i+z)S_+(x_i)$, of weight seven, by \eqref{e:expansion} with $d=3$. The sphere and $z$ give $\sigma^4$, so the error is $O_r(\sigma^{4+3+1-7-\eps})=O_r(\sigma^{1-\eps})$. The listed part is a scalar in $\cV_3$ that depends linearly on $S_+$. Words are invariant under the chiral group and covariant under the mirror, so $\pi_3$ can be averaged over both. Then the map from $S_+$ to this scalar commutes with them. The scalars of charge $\pm2$ are $S$ and $\bar S$, and the unit has another charge. A map of their span that commutes with the mirror multiplies $S_+$ by a number $n_c(\sigma)$. It is the same at both points and for all $r$.

Put $m_c(\sigma)=2n_c(\sigma)-2[\Sigma]_{c;x_0}\abs{\mathsf B_\sigma}$. Then the bracket in \eqref{e:ub-H} is $-r\partial_r\psi_c(r)$ plus the faces minus $\abs{x_0}[\Sigma]_{c;x_0}\psi_c(r)$, up to $O_r(\sigma^{1-\eps})$. The limit consists of terms that are continuous in $(c,r)$.
\end{proof}

\subsection{The proposition}

\begin{proposition}[The strength is the size]\label{P:ub-one}
For each $c$ the field $\Sigma$ is not a multiple of the unit. For each torus and all signs $T(c;x)$ is continuously differentiable in $c$, and
\begin{equation}\label{e:ub-A}
 c\,\partial_cT(c;x)=-\abs x\,[\mathring\Sigma_c]_{c;x} .
\end{equation}
There is a function $\kappa$ with $c\,\kappa'(c)=[\Sigma]_{c;x_0}$ such that on all periodic tori
\begin{equation}\label{e:Tper}
 T_{\per}(c;x)=I(x)\,e^{\abs x\kappa(c)},\qquad0<I(x)<\infty .
\end{equation}
On antiperiodic tori $h(c;x)=\log T(c;x)-\abs x\kappa(c)$ satisfies
\begin{equation}\label{e:ub-one}
 c\,\partial_ch(c;x)=-\abs x\,\langle\Sigma\rangle_{c;x},\qquad \langle\Sigma\rangle_{c;x}=[\Sigma]_{c;x}/T(c;x) .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1. $\Sigma$ is not a multiple of $1$.} Let $\Sigma=k1$ at the size $c$. Fix a shape $x$. By Proposition~\ref{P:word} the periodic torus of shape $x$ at the size $3^{-n}c$ has a nonzero partition function for large $n$. By Proposition~\ref{P:fields}(c) so does the periodic torus of shape $3^{-n}x$ at the size $c$. On it $[\Sigma]_{\per}=0$: by Proposition~\ref{P:charges}(f) $\Sigma$ is a sum of variations by the two charges, since $\epsilon\partial j$ has no trace, and the mean of a variation is zero by Proposition~\ref{P:charges}(d). So $k=0$ and $\Sigma=\mathring\Sigma_c=0$. Then \eqref{e:ub-H} says that $m_c(\sigma)$ has a limit $m$ and that $m\,\psi_c(r)=-r\partial_r\psi_c(r)+O(r^{-5-\eps})$. Divide by $\psi_c(r)$. By the lower bound in Lemma~\ref{L:ub-log} $\partial_u\mathsf g_c=m+O(e^{-u/2})$. This contradicts Lemma~\ref{L:ub-log}.

\emph{Step 2. The limits of the action density.} Let $B$ be as in \ref{I:action}(ii). $W_z$ is a real function of the links, symmetric under the symmetries of the cube, and it does not contain the gluino. So $B$ is invariant under the signed permutations of the axes, under $\Z_{2\hv}$ and under $\mathsf K$, and $[B]_{c;x_0}=0$. We count the invariant fields in $\cV_4$ in the free list, by Proposition~\ref{P:fields}(a). Below weight four there is only the unit. In weight four and charge zero there are products of two curvatures and bilinears $\lambda\partial\bl$, $\bl\partial\lambda$. The first are the scalars $F\!\cdot\!F$ and $\bF\!\cdot\!\bF$ and fields of the types $(4,0)$, $(0,4)$, $(2,2)$. Modulo the field equation the bilinears have the types $(2,2)$, $(2,0)$, $(0,2)$. The types $(4,0)$ and $(0,4)$ have no vector that is invariant under the rotations among the signed permutations, as the representation of spin two has none under the group of the cube. The type $(2,2)$ is that of traceless symmetric tensors. An invariant one is diagonal with equal entries, hence zero. The types $(2,0)$, $(0,2)$ are antisymmetric tensors and have none. The mirror changes the sign of $F\!\cdot\!F-\bF\!\cdot\!\bF$. So the invariant fields are spanned by $1$ and one more field. $\Sigma$ is invariant and not in $\C1$, so $1,\Sigma$ span them. Hence
\begin{equation}\label{e:ub-B}
 B=\alpha\,\mathring\Sigma_c,\qquad\alpha\in\R,\ \alpha\ne0 .
\end{equation}
$\alpha$ is real since $\mathsf KB=B$ and $\mathsf K\Sigma=\Sigma$. It may depend on the subsequence.

\emph{Step 3. A test.} Fix $c_0$. For small $r$ let $\mathsf e_c(r)=\mathsf h_c(r)/\psi_c(r)$. By Lemmas~\ref{L:ub-dilation} and~\ref{L:ub-log} $\mathsf e_{c_0}=\partial_u\mathsf g_{c_0}+O(e^{-u/2})$ is not constant on any interval $(0,r_0)$. Choose $r,r'$ such that $\psi_c(r),\psi_c(r')$ and $D_c=\mathsf e_c(r)-\mathsf e_c(r')$ are not zero at $c=c_0$. By continuity this holds on a closed interval $\mathsf I$ around $c_0$.

\emph{Step 4. Derivatives at fixed $\ell$.} $\beta$ and $c=\ell/L(\beta)$ determine each other, since $L$ is continuous and strictly increasing. All integrals are finite, and the filling does not depend on $\beta$. The lattice with sides $\ell x$ has $(\ell/q)^4\abs x$ cubes. So for a product $F$ of lattice fields that does not depend on $\beta$
\begin{equation}\label{e:ub-deriv}
 \partial_\beta[F]_{\beta;x}=-\frac12\sum_z\big[(W_z-[W_z]_{\beta;x_0})F\big]_{\beta;x}=-\frac{M_{\ell,\beta}}{2\beta}\sum_z[A_zF]_{\beta;x} .
\end{equation}
The mean is subtracted by the derivative of the normalization. Put $d\nu_\ell=\big(\frac\ell q\big)^4\frac{M_{\ell,\beta}}{2\beta}\,d\beta\ge0$.

First let $F=1$. $[A_z]$ does not depend on $z$. Along a subsequence as in \ref{I:action}(ii), with $\ell/L(\beta)\to c$, \eqref{e:ub-B} gives
\begin{equation}\label{e:ub-dT}
 \frac{d}{d\nu_\ell}[1]_{\beta;x}\longrightarrow-\alpha\,\abs x\,[\mathring\Sigma_c]_{c;x} .
\end{equation}
Next consider $\mathsf q_\ell(r,r')=[P_r^\beta]/[P_{r'}^\beta]$ on $x_0$ for any two small separations with $\psi_c(r')\ne0$. The factor $a_{\ell,\beta}$ cancels before we differentiate. Off the balls of radius $\sigma$ the sums over $z$ are Riemann sums that converge, and near the places we use \ref{I:action}(iii). The number $m_{\ell,\beta}(\sigma)$ cancels in the quotient. So
\[
 \frac{d\mathsf q_\ell}{d\nu_\ell}\longrightarrow-\frac\alpha{\psi_c(r')}\Big(\int_{\Omega_\sigma(r)}[\mathring\Sigma_cP_r]-\frac{\psi_c(r)}{\psi_c(r')}\int_{\Omega_\sigma(r')}[\mathring\Sigma_cP_{r'}]\Big)+O_{r,r'}(\sigma^{1/2}) .
\]
The left side does not depend on $\sigma$. Add and subtract $m_c(\sigma)\psi_c(r)$ and let $\sigma\to0$. By \eqref{e:ub-H}
\begin{equation}\label{e:ub-dq}
 \frac{d\mathsf q_\ell(r,r')}{d\nu_\ell}\longrightarrow-\frac\alpha{\psi_c(r')}\Big(\mathsf h_c(r)-\frac{\psi_c(r)}{\psi_c(r')}\,\mathsf h_c(r')\Big) .
\end{equation}
For the pair of Step 3 let $\mathsf Q_\ell=\log\abs{\mathsf q_\ell(r,r')}$. Then $d\mathsf Q_\ell/d\nu_\ell\to-\alpha D_c$ on $\mathsf I$.

\emph{Step 5. The measure.} For large $\ell$ the derivative $d\mathsf Q_\ell/d\nu_\ell$ has no zero with $c\in\mathsf I$. Otherwise there are zeros at $c_\ell\in\mathsf I$ for infinitely many $\ell$. A subsequence has $c_\ell\to c\in\mathsf I$ and a limit $-\alpha D_c\ne0$, a contradiction. The derivative is continuous in $\beta$. So $\mathsf Q_\ell$ is monotone on $\mathsf I$. By \ref{I:action}(i) $\mathsf Q_\ell$ converges on $\mathsf I$ uniformly to $\mathsf Q(c)=\log\abs{\psi_c(r)/\psi_c(r')}$, which is continuous and monotone. Put
\[
 d\mu=\frac{d\mathsf Q}{D_c}\qquad\text{on }\mathsf I .
\]
This is a finite real measure of one sign without atoms. Let $\mathsf X_\ell$ be the real part of $[1]_{\beta;x}$ or of some $\mathsf q_\ell$, with the limit $\mathsf X(c)$, and let $-\alpha\mathsf x_c$ be the limit of $d\mathsf X_\ell/d\nu_\ell$ in \eqref{e:ub-dT} or \eqref{e:ub-dq}. In the quotient $d\mathsf X_\ell/d\mathsf Q_\ell$ both $\alpha$ and $\nu_\ell$ drop out. So it converges to $\mathsf x_c/D_c$ along every sequence, hence uniformly on $\mathsf I$. Integrate it against the monotone functions $\mathsf Q_\ell$, which converge uniformly to the continuous function $\mathsf Q$. This gives
\begin{equation}\label{e:ub-measure}
 d\mathsf X=\mathsf x_c\,d\mu .
\end{equation}
With $\mathsf X=\mathsf Q$ for another test it shows that the measures of two tests agree where both are defined. So $\mu$ is a locally finite real measure on $(0,\infty)$ without atoms, and \eqref{e:ub-measure} holds there. In particular
\begin{equation}\label{e:ub-dTmu}
 dT(c;x)=\abs x\,[\mathring\Sigma_c]_{c;x}\,d\mu .
\end{equation}

\emph{Step 6. Transport of the pair.} Let $a<b$, $\mu(c)=\mu((a,c])$. First suppose that $\psi_c(r_*)\ne0$ on $[a,b]$ for one $r_*$, and put $\mathsf R_c(r)=\psi_c(r)/\psi_c(r_*)$. By \eqref{e:ub-dq}, \eqref{e:ub-measure} and Lemma~\ref{L:ub-dilation}
\[
 d\mathsf R_c(r)=\big(-r\partial_r\mathsf R_c(r)+\mathsf k_c\mathsf R_c(r)+O(r^{-5-\eps})\big)\,d\mu(c),\qquad \mathsf k_c=-\mathsf h_c(r_*)/\psi_c(r_*) ,
\]
with an error that is uniform in $c\in[a,b]$. All terms are continuous in $(c,r)$. Follow $r(c)=r\,e^{\mu(c)}$, so that $dr(c)=r(c)\,d\mu(c)$. Since $\mu(c)$ is continuous and of bounded variation and $\mathsf R$ is continuously differentiable in $r$, the chain rule holds, as one sees on fine partitions. The terms with $\partial_r\mathsf R$ cancel:
\[
 d\big(\mathsf R_c(r(c))\big)=\big(\mathsf k_c\mathsf R_c(r(c))+O(r^{-5-\eps})\big)\,d\mu(c) .
\]
Hence $\mathsf R_b(r\,e^{\mu(b)})$ is a positive number times $\mathsf R_a(r)$ up to $O(r^{-5-\eps})$. In general cover $[a,b]$ by finitely many such intervals. A change of $r_*$ multiplies $\mathsf R$ by a nonzero number that does not depend on $r$. So for small $r$
\begin{equation}\label{e:ub-transport}
 \psi_b(r\,e^{\mu(b)})=\mathsf n_1\,\psi_a(r)+O(r^{-5-\eps}),\qquad\mathsf n_1\ne0 .
\end{equation}

\emph{Step 7. Units.} Let $b=\Lambda a$ with $\Lambda\in\mathsf A=3^\Z5^\Z$, $\Lambda>1$. The lattice with sides $\ell x_0$ at the size $b$ is the lattice with sides $\ell'\Lambda x_0$, $\ell'=\ell/\Lambda$, at the size $a$, and the distance $r\ell$ is $\Lambda r\ell'$. Only the normalizations of the volume and of $S_+$ differ, the latter by a real factor $k=k(a,\Lambda)\ne0$. So
\[
 \psi_b(r)=k^2\,\frac{[P_{\Lambda r}]_{a;\Lambda x_0}}{T(a;\Lambda x_0)}=k^2\psi_a(\Lambda r)+O(r^{-5-\eps})
\]
by \eqref{e:expansion} with $d=0$ on both tori, where $\pi_0$ is the same. Insert this in \eqref{e:ub-transport} and put $\tau=\mu(b)+\log\Lambda$:
\[
 \psi_a(r\,e^\tau)=\mathsf n_1\,\psi_a(r)+O(r^{-5-\eps}) .
\]
Divide by $\psi_a(r)$, which is at least $r^{-6+\eps}$ in absolute value at the one size $a$. With $r=e^{-v}$ this is
\begin{equation}\label{e:ub-shift}
 \mathsf g_a(v-\tau)-\mathsf g_a(v)=\log\abs{\mathsf n_1}+O(e^{-v/2})\qquad(v\to\infty).
\end{equation}
By Lemma~\ref{L:ub-log} $\tau=0$. So $\mu((a,\Lambda a])=-\log\Lambda$ for all $a$ and all $\Lambda>1$ in the dense set $\mathsf A$. Since $\mu$ has no atoms, $d\mu=-dc/c$. With \eqref{e:ub-dTmu} this is \eqref{e:ub-A}, and its right side is continuous in $c$.

\emph{Step 8. Periodic and antiperiodic tori.} On a periodic torus $[\Sigma]_{c;x}=0$ as in Step 1. So \eqref{e:ub-A} reads
\[
 c\,\partial_cT_{\per}(c;x)=\abs x\,[\Sigma]_{c;x_0}\,T_{\per}(c;x) .
\]
This is \eqref{e:Tper} with $c\kappa'(c)=[\Sigma]_{c;x_0}$ and a number $I(x)$. By Proposition~\ref{P:word} $T_{\per}(c;x)\ne0$ for small $c$, so $I(x)\ne0$. By Lemma~\ref{L:sign} with $m=0$ the quotient $\Pf(CD)/\Pf(C)$ in \eqref{e:Z} is not negative for any link field. So $T_{\per}\ge0$ and $I(x)>0$. On an antiperiodic torus divide \eqref{e:ub-A} by $T(c;x)>0$ and subtract $\abs x\,c\,\kappa'(c)=\abs x[\Sigma]_{c;x_0}$.
\end{proof}

Two facts fix the constant that joins the trace and the stress. The periodic torus excludes a multiple of the unit in $\Sigma$, since $T_{\per}\ne0$. The decay of $r^6\psi_c(r)$ fixes the factor: for a pair that is a pure power \eqref{e:ub-shift} would hold for each $\tau$. That a periodic partition function has the form \eqref{e:Tper} is a version of Witten's index \cite{Witten82}.

\section{Unbroken supersymmetry: proof of Proposition~\ref{P:unbroken}}\label{S:pf-unbroken}

The size $c$ is not fixed in the first part of this section. In each limit theory and in almost every component the mean of $T_{\mu\nu}$ is invariant under $\Spin(4)$, so it is $\rho\,\delta_{\mu\nu}$ with a number $\rho$. Euclidean time is the direction $0$, later times stand to the left, and $A(t)=e^{tH}Ae^{-tH}$. So $\partial_0A=[H,A]$. The outward flux of $T_{\mu0}$ about $A$ is the integral of $T_{00}$ over the slice above minus that over the slice below. By Proposition~\ref{P:charges}(a) it is $\partial_0A$. So $\rho$ is the density of energy. We show:
\begin{itemize}[nosep]
\item $\rho\le0$ in each limit theory. This uses tori of finite size, their partition functions and the index. It is a statement on antiperiodic cubes that grow.
\item $\rho\ge0$ in almost every component. This uses locality and positivity on $\R^4$ and no box.
\end{itemize}
Since the mean of a limit theory is the mean over its components, $\rho=0$ in both. The two halves speak of the same number only if no constant enters between the trace, which knows the pressure, and the stress. This is the content of Proposition~\ref{P:ub-one}. The stress is fixed without a free constant by Proposition~\ref{P:charges}(f): it is a variation by the two charges up to a derivative. So its mean on a periodic torus is zero, by Proposition~\ref{P:charges}(d). Put $\Sigma=\sum_\mu T_{\mu\mu}$, as in Section~\ref{S:pf-strength}.

\subsection{Scales and pressure}

As before $\mathsf A=3^{\Z}5^{\Z}$, a dense subgroup of $(0,\infty)$.

\begin{lemma}\label{L:ub-scale}
After a constant is added to $\kappa$ in \eqref{e:Tper}, one has $I(ax)=I(x)$ for $a\in\mathsf A$, and for antiperiodic tori the function $h(c;x)$ of Proposition~\ref{P:ub-one} satisfies $h(c;ax)=h(ac;x)$.
\end{lemma}
\begin{proof}
The lattice with sides $\ell ax$ is that of the shape $x$ in the unit $a\ell$. So
\[
 T(c;ax)=T(ac;x)\,T(c;ax_0)^{\abs x/\abs{x_0}}
\]
for all signs. On periodic tori this says $\log I(ax)-\log I(x)=\alpha(a)\abs x$ with a number $\alpha(a)$ that does not depend on $x$. From $I(abx)$ in two ways, $\alpha(a)b^4+\alpha(b)=\alpha(b)a^4+\alpha(a)$, so $\alpha(a)=B(a^4-1)$. Replace $I(x)$ by $I(x)e^{-B\abs x}$ and $\kappa$ by $\kappa+B$. Then $\alpha=0$ and $a^4\kappa(c)=\kappa(ac)+\abs{x_0}^{-1}\log T(c;ax_0)$. This gives the relation for $h$.
\end{proof}

\begin{lemma}[Pressure]\label{L:ub-pressure}
$\varphi(y)=h(c;y)$ extends to a function of real sides $y\in(0,\infty)^4$ that is convex in each side. There is $e\ge0$ with $\varphi(y)/\abs y\to e$ when all sides tend to infinity.
\end{lemma}
\begin{proof}
By Lemma~\ref{L:layers} and Proposition~\ref{P:wilson} $T(c;\cdot)$ is for antiperiodic tori a limit of $\Tr\mathsf t^n$ with $\mathsf t\ge0$, in each of the four directions. So $\varphi$ is convex in each side on the dense set $\Z[\frac1{15}]$, hence locally bounded, and it extends. Also $\Tr\mathsf t^{nj}\le(\Tr\mathsf t^j)^n$, so $\varphi$ with one side multiplied by $n$ is at most $n\varphi$.

Let $e=\inf\varphi(y)/\abs y$ over $y$ with sides at least one, and $e'>e$. Choose $y^*$ with $\varphi(y^*)\le e'\abs{y^*}$. Let $y$ have large sides, $n_\mu y^*_\mu\le y_\mu\le(n_\mu+1)y_\mu^*$. A function that is convex in each variable is at most its largest value at the corners of a box. So $\varphi(y)\le\max e'\abs{y^*}\prod(n_\mu+s_\mu)$ over $s_\mu\in\{0,1\}$, and $\limsup\varphi(y)/\abs y\le e'$. Hence the limit exists and is $e\in[-\infty,\infty)$.

Finally \emph{the index}. $\abs{\Tr(-1)^{\mathsf F}\mathsf t^n}\le\Tr\mathsf t^n$. Change the signs of the gluino from periodic to antiperiodic one direction after the other. So
\begin{equation}\label{e:ub-index}
 0<I(x)e^{\abs x\kappa(c)}=T_{\per}(c;x)\le T(c;x),\qquad\text{that is}\quad\varphi(x)\ge\log I(x) .
\end{equation}
Take the cubes $x=3^n(1,1,1,1)$. There $I(x)$ does not depend on $n$. So $e\ge0$.
\end{proof}

\eqref{e:ub-index} is Witten's argument \cite{Witten82}: the trace with the sign of the parity bounds the trace without it, and it is not zero. Only one shape is used, and $I>0$ for it.

\subsection{The density of energy is not positive}

\begin{lemma}\label{L:ub-upper}
$\rho\le0$ in every limit theory.
\end{lemma}
\begin{proof}
Let $L=(L,L,L,L)$ be a cube of the sequence. By Lemma~\ref{L:ub-scale} $h(ac;L)=\varphi(aL)$ for $a\in\mathsf A$, and then for all $a>0$. So by \eqref{e:ub-one}
\[
 -L^4\langle\Sigma\rangle_{c;L}=\frac{d}{da}\Big|_{a=1}\varphi(aL) .
\]
Go from $L$ to $aL$, $1<a\le2$, one side after the other. The change of $\varphi$ in one step is by convexity at least $(a-1)L$ times the slope over $[\frac12L,L]$ in this side, with the other sides in $[L,2L]$. By Lemma~\ref{L:ub-pressure} this slope is at least $(e-o(1))$ times the product of the other sides, uniformly. So the derivative is at least $4(e-o(1))L^4\ge-o(L^4)$. Hence $\langle\Sigma\rangle_{c;L}\le o(1)$. The mean of one field does not depend on its place, so it passes to the limit, and $4\rho\le0$.
\end{proof}

\subsection{The density of energy is not negative}

Let now one limit theory or one component outside a null set be given. By \cite{OS} and Proposition~\ref{P:axioms} it has Wightman fields with graded locality. Vectors $v\Omega$ with products $v$ of smears span the dense space $\mathcal D_0$. Fix a real $\chi\in C_c^\infty(\R)$ with $\int\chi=1$ and small support. For $g\in C_c^\infty(\R^3)$ let $J_\alpha(g)=\int\chi(t)g(\mathbf y)J_{0\alpha}(t,\mathbf y)\,dt\,d\mathbf y$ in real time.

The next lemma is the usual passage from a conserved current to a local charge \cite{KRS}.

\begin{lemma}\label{L:ub-comm}
Let $v$ be a product of smears in real time and $g=1$ on a ball that is large against the supports in $v$. The graded commutator of $J_\alpha(g)$ with $v$ is $Y_\alpha v$ on $\mathcal D_0$, where $Y_\alpha v$ is the signed sum over the factors. The same holds for each conserved current of weight $\frac72$ and its map.
\end{lemma}
\begin{proof}
Use the passage to real time in the proof of Lemma~\ref{L:test} with $J_{0\alpha}(g)$ in place of $T_\chi$. Here the spatial smearing is by $g$ alone until the last integration in time. Multiply the second ordering by $(-1)^{|A|}$ for a field $A$. The boundary difference is then the graded commutator. Its derivative vanishes as long as the wall of $g$ stays spacelike to $A$. The Euclidean sphere gives $Y_\alpha A$ by Proposition~\ref{P:charges}(a), with the time component unchanged in continuation. Integrating against $\chi$ and using the graded product rule gives the assertion.

Indeed that passage for a current uses only reconstruction, locality, the one-field energy estimate and the flux identity. Here they follow from Proposition~\ref{P:axioms}(a) to (c) and Lemma~\ref{L:heat}(i), by the proof of Proposition~\ref{P:between}(a), (c) also in the limit theory.
\end{proof}

\paragraph{The adjoint current.} At time zero let $J_{0\alpha}^*$ be the adjoint of the field $J_{0\alpha}$, $J_{0\alpha}^*=\theta_0J_{0\alpha}$, and $Y^*_\alpha$ the map of this conserved current. Here $\theta_0$ is the reflection of Section~\ref{S:pf-frames} with $\theta_0\lambda=C\gamma_0\lambda$. In its class the conserved currents in $\cV_{7/2}$ form a line, since by Proposition~\ref{P:frames}(b) the kernel of the divergence is not larger than that in the free list. So $J_\alpha^*$ is a number $\omega\ne0$ times $\bar J_{\dot\alpha}$, where $\dot\alpha=\alpha$ in the identification of the two spinors by the time axis. Contract Proposition~\ref{P:charges}(b), (f) with $\delta^{\alpha\dot\alpha}$. With one number $c_0\ne0$
\begin{equation}\label{e:ub-c0}
 \sum_\alpha\{Y_\alpha,Y_\alpha^*\}=c_0\,\partial_0,\qquad\sum_\alpha\big(Y_\alpha J_{0\alpha}^*+Y_\alpha^*J_{0\alpha}\big)=2c_0T_{00} .
\end{equation}
The two constants agree because the flux of $T$ for translations is $\partial$. The term $\epsilon\partial j$ has dropped out, as it is antisymmetric in the two vector indices, and no multiple of $1$ can be added.

\begin{lemma}\label{L:ub-sign}
$c_0>0$.
\end{lemma}
\begin{proof}
By Proposition~\ref{P:charges}(e) $\varphi_\vp^{-1}Y_\alpha\varphi_\vp=\kappa_\vp(Y_\alpha^{\Free}+o(1))$. Taking adjoints and using that $\varphi_\vp$ commutes with $\theta_0$ up to $o(1)$, \eqref{e:fr-Rphi}, one has $\varphi_\vp^{-1}Y^*_\alpha\varphi_\vp=\bar\kappa_\vp(Y_\alpha^{\Free*}+o(1))$. By \eqref{e:ub-c0} and Proposition~\ref{P:frames}(b)
\[
 c_0\,\vp^{-1}(\partial_0^{\Free}+o(1))=\abs{\kappa_\vp}^2\Big(\sum_\alpha\{Y_\alpha^{\Free},Y_\alpha^{\Free*}\}+o(1)\Big).
\]
In the free theory there are charges $Q^{\Free}_\alpha\ne0$ on the Fock space that kill the vacuum, and $\sum\{Q^{\Free}_\alpha,Q^{\Free*}_\alpha\}$ is a nonzero operator $\ge0$ whose commutator with the fields is a multiple of $\partial_0^{\Free}$. So it is $c^{\Free}H^{\Free}$ with $c^{\Free}>0$. Hence $c_0=\lim\vp\abs{\kappa_\vp}^2c^{\Free}\ge0$, and $c_0\ne0$ since $\aconst\ne0$.
\end{proof}

\begin{lemma}\label{L:ub-lower}
Let $D(\mathbf y)=\sum_\alpha\langle\{J_\alpha(\mathbf y),J_\alpha(0)^*\}\rangle$, with the currents smeared in time by $\chi$. Its Fourier transform $P(\mathbf p)$ is a smooth function of polynomial growth, $P\ge0$ and $P(0)=c_0\rho$. So $\rho\ge0$ in almost every component.
\end{lemma}
\begin{proof}
By locality $D$ has compact support. So $P$ is smooth of polynomial growth. For $g\in C_c^\infty(\R^3)$
\[
 \int\overline{g(\mathbf y)}g(\mathbf y')D(\mathbf y-\mathbf y')=\sum_\alpha\big(\norm{J_\alpha(\bar g)^*\Omega}^2+\norm{J_\alpha(\bar g)\Omega}^2\big)\ge0 .
\]
So $P\ge0$. By Lemma~\ref{L:ub-comm} $\int D(\mathbf y)d\mathbf y=\sum_\alpha\langle Y_\alpha J_{0\alpha}^*\rangle$. By translations $\int D(\mathbf y)d\mathbf y=\int D(-\mathbf y)d\mathbf y=\sum_\alpha\langle Y_\alpha^*J_{0\alpha}\rangle$. The mean of the two is $c_0\langle T_{00}\rangle=c_0\rho$ by \eqref{e:ub-c0}.
\end{proof}

\subsection{The charges}

\begin{proof}[Proof of Proposition~\ref{P:unbroken}]
Let $\rho$ be the number of a limit theory and $\rho_\chi$ that of its components. By Proposition~\ref{P:axioms}(b) $\rho=\int\rho_\chi d\nu(\chi)$. By Lemmas~\ref{L:ub-upper} and~\ref{L:ub-lower} $\rho\le0$ and $\rho_\chi\ge0$ almost everywhere. So $\rho=0$, and $\rho_\chi=0$ for almost every $\chi$.

From here on let the theory be a limit theory or one of these components. Then $P\ge0$ is smooth and $P(0)=0$. So $P(\mathbf p)\le C\abs{\mathbf p}^2$ for $\abs{\mathbf p}\le1$.

\emph{The vacuum is killed weakly.} Let $v$ be a product of smears, $g\in C_c^\infty(\R^3)$ real and equal to one near $0$, and $g_R(\mathbf y)=g(\mathbf y/R)$. For odd $v$ write $P_v$ for the transform of $\langle\{v(\mathbf y),v^*\}\rangle$. It is smooth of polynomial growth by locality. Put $X_1=J_\alpha$, $X_2=v^*$. Both matrices
\[
 \big(\langle X_i(\mathbf y)X_j^*\rangle\big)_{ij},
 \qquad \big(\langle X_j^*X_i(\mathbf y)\rangle\big)_{ij}
\]
are of positive type, by the two squared norms of a sum of smears and its adjoint on the vacuum. In Fourier space their diagonal measures add to densities bounded by $P(\mathbf p)$ and $P_v(-\mathbf p)$ respectively, by translation. Positivity gives absolute continuity of both matrices and bounds each off-diagonal density by $\sqrt{P(\mathbf p)P_v(-\mathbf p)}$. Write $P^+(\mathbf p)=P(\mathbf p)+P(-\mathbf p)$ and likewise for $P_v$. Thus
\begin{equation}\label{e:ub-R}
 \abs{\langle J_\alpha(g_R)v\rangle}+\abs{\langle vJ_\alpha(g_R)\rangle}\le C\Big(\int\abs{\hat g_R}P^+\,d\mathbf p\Big)^{1/2}\Big(\int\abs{\hat g_R}P_v^+\,d\mathbf p\Big)^{1/2}\le\frac{C_v}R ,
\end{equation}
since $\abs{\hat g_R(\mathbf p)}=R^3\abs{\hat g(R\mathbf p)}$. The first integral is $O(R^{-2})$ by the quadratic zero and rapid decay, the second $O_v(1)$. For even $v$ both means vanish. Taking adjoints gives the same bounds for $J_\alpha^*$.

\emph{Definition.} For $v$ in the algebra of products of smears put $Q_\alpha v\Omega=(Y_\alpha v)\Omega$ and $Q'_\alpha v\Omega=(Y^*_\alpha v)\Omega$. Let $q=J_\alpha(g_R)$ with large $R$, and let $u,v$ have parities. By Lemma~\ref{L:ub-comm}
\[
 (u\Omega,(Y_\alpha v)\Omega)=((Y_\alpha^*u)\Omega,v\Omega)
 +(-1)^{|u|}\langle q\,u^*v\rangle-(-1)^{|v|}\langle u^*v\,q\rangle .
\]
Indeed expand $Y_\alpha v=qv-(-1)^{|v|}vq$ and use $q^*u=Y_\alpha^*u+(-1)^{|u|}u q^*$. The left side and the first term on the right do not depend on $R$. The other terms tend to zero by \eqref{e:ub-R}. So
\begin{equation}\label{e:ub-adj}
 (u\Omega,(Y_\alpha v)\Omega)=((Y^*_\alpha u)\Omega,v\Omega) .
\end{equation}
If $v\Omega=0$, then $(Y_\alpha v)\Omega$ is orthogonal to the dense space $\mathcal D_0$, so it is zero. Hence $Q_\alpha$ and $Q_\alpha'$ are well defined on $\mathcal D_0$, and each is contained in the adjoint of the other. So they are closable. Write $Q_\alpha$ for the closure. Then $Q_\alpha^\dagger$ is an extension of $Q'_\alpha$. Since $Y_\alpha1=0$, $Q_\alpha\Omega=Q_\alpha^\dagger\Omega=0$. By the product rule the graded commutator of $Q_\alpha$ with a field $A$ on $\mathcal D_0$ is $Y_\alpha A$, and that of $Q_\alpha^\dagger$ is $Y_\alpha^*A=\omega\Ybar_{\dot\alpha}A$.

\emph{The algebra.} $\mathcal D_0$ is invariant under $Q_\alpha,Q_\alpha^\dagger$, and by \eqref{e:ub-c0}
\[
 \sum_\alpha\{Q_\alpha,Q_\alpha^\dagger\}v\Omega=c_0(\partial_0v)\Omega=c_0[H,v]\Omega=c_0Hv\Omega,\qquad c_0>0 .\qedhere
\]
\end{proof}

\part*{Part IV. The integration}
\addcontentsline{toc}{part}{Part IV. The integration}
\section{The free packet and the last scale}\label{in:free}

Write $g=\dim G$ and use the metric of Section~\ref{S:setting}.
All the estimates below are uniform in the starting lattice, the depth,
the periods and their signs in the range of Proposition~\ref{P:flow}.
A constant with a torus as subscript can depend on that finite grid.
The estimates on a conditional integral hold for every permitted exterior.
We use the free normalization $z=1$ in \eqref{CH:K}. A scale change of
the interacting variables belongs to the error in the quadratic form.

\subsection{The quadratic laws}

\begin{lemma}\label{in:prop}
The free gluino has \eqref{MX:free}. Its direct symbols converge in a
fixed complex strip at rate $C3^{-cj}$ and have uniformly bounded
exponential rows. In a free packet from $i$ to $i+s$, $R=3^s$, let $M_u$
be the row of the conditional mean at the fine site $u$ in the central
cell. In the sum over the coarse sites with weight $e^{c|x|}$,
\[
 \|M_u\|\le CR^{-3/2},\quad
 \|M_u-M_0\|\le CR^{-3/2}(|u|/R)^{1/2},\qquad
 M_u\one=R^{-3/2}\one .
\]
The last formula is on the lift. On a torus use signed periodization.
\end{lemma}
\begin{proof}
The inverse formula \eqref{MX:free} for $p\ne0$ is \eqref{fw:vj}.
Lemma~\ref{fw:free} gives the common strip and exponential rows.
At level zero use \eqref{IX:free} directly. The square under the
root is at least one on the real zone, hence has positive real
part in a fixed strip.
Put $k=(p+2\pi l)/R$, $2|l_\mu|<R$, and
$F_l=\prod_\mu\sin(Rk_\mu/2)/(R\sin(k_\mu/2))$.
Summing the amplitudes of \eqref{fw:Mk} at offset $u$ gives
\begin{equation}\label{in:mean}
 M_u(p)=R^{-5/2}\sum_l e^{ik\cdot u}F_l D_i^0(k)^{-1}D_{i+s}^0(p).
\end{equation}
At the central pole use the factorization in Lemma~\ref{fw:free}.
Near zero the inverse symbol from level zero is $A^{-1}+B$
with $A=R D_0^0(p/R)/F_0^2$ and $B$ bounded analytic, including
the noise. The direct symbol there is $A(1+BA)^{-1}$.

For the limit from level zero replace $R\sin(k_\mu/2)$ by
$(p_\mu+2\pi l_\mu)/2$ and the rescaled inverse, apart from its
contact, by $-i\gamma\cdot(p+2\pi l)/(p+2\pi l)^2$. On
$0<|l|\le R^{1/2}$ the relative error of each filter factor is $O(R^{-1})$
with removable values understood, and the absolute error of the
rescaled inverse is $O(R^{-1})$. The remaining squared filters have
sum $O(R^{-1/2})$. At $l=0$ compare $A$ and $B$ separately in the
factorization above. This proves the asserted rate. In \eqref{in:mean}
the same factorization cancels the central pole. After removal of
$R^{-3/2}$ a summable bound is
$C(1+|l|)^{-1}\prod(1+|l_\mu|)^{-1}$. Subtracting $M_0$ costs at most
$C(|u|/R)^{1/2}(1+|l|)^{1/2}$ more. On $|l|\asymp2^m$ the resulting
majorant sums to at most $C(1+m)^4 2^{-m/2}$ apart from the distance
factor. Shift contours in the recombined periodic symbols. At $p=0$
only the central pole contributes. This gives all three assertions.
\end{proof}

\begin{lemma}\label{in:continuum}
The free limits have the description of \ref{FO:packet}(i), with
$a$ understood modulo gradients. For the gauge field the local
letters are the curl and its derivatives. Conditional covariances
of point letters are taken at different centres.
\end{lemma}
\begin{proof}
The limiting filter for the spinor is the transform of the unit cube
at $p+2\pi l$. Thus the inverse just computed is that of the cell
averages of the continuum spinor with independent noise of covariance
$C^{-1}/2$.

For links use Lemma~\avn{ind:free} and (\avn{ind:freerec}) to~(\avn{ind:freeinv}) of \cite{Averaging}. They concern
the Hessian and the linear mean alone, separately in each colour. On
the quotient by gradients the $R$-step mean is the average over the
cell of the sum along the $R$ straight bonds. In midpoint coordinates
its multiplier divided by $R$ tends to the diagonal matrix
\[
 B_{l,\mu}=(-1)^{l_\mu}
 \frac{\sin(q_\mu/2)}{q_\mu/2}\prod_\nu
 \frac{\sin(q_\nu/2)}{q_\nu/2},\qquad q=p+2\pi l .
\]
This is the cell average of the integral over a segment of length one.
The covariance on transverse tests is the compression of
\[
 G(p)=\sum_{l\in\Z^4}B_l B_l^*/q^2+G_{\rm noise}(p).
\]
Here and below adjoints of symbols are continued from the real zone.
At scale $R$ a white link noise contributes a covariance of size
$O(R^{-2})$ by the squared filters. Two straight sums can share an
entry only in the same or adjacent cells. Hence the sum of the
noises has finite range. Their independence of the starting field
follows by using new noises in successive normalized kernels.
For Wilson's Hessian the initial gauge fixed inverse is
$(\sum_\mu4\sin^2(k_\mu/2))^{-1}$ times the identity. The filter and
tail estimates of Lemma~\ref{in:prop}, with this denominator squared
in momentum order, give convergence at rate $C3^{-ci}$ on real
momenta away from zero and in $L^1$ on the whole zone. At the central
term the error is bounded by $CR^{-2}$ by Taylor expansion. For the
direct forms one can also compare two consecutive starts by
Lemma~\avn{ind:free}(c) of \cite{Averaging}, with the first iterate as second start.
Thus $H_i$ and the fixed-length pinned inverses converge in exponential
rows. The pinned spinor inverses do so by Lemma~\ref{in:prop} and the
resolvent identity, using the positive lower bound in its proof at
fixed length, also for the limit.

We give details about conditioning at a point. On the unit cell with
quasiperiod $p$ split the continuum Green operator into the central
wave and the remaining waves. The kernel of the remainder and its
point derivatives off the diagonal are analytic in a fixed strip in
$p$, locally bounded there. Its pairing in one argument with a cell
filter has this property also at the centre of that cell. To see this,
use $1/q^2=\int_0^\infty e^{-u q^2}\,du$, with one more derivative for
the spinor. For $u\ge1$ the noncentral series converges with every
derivative. For $0<u<1$ periodize the Euclidean heat kernel with
phases $e^{ip\cdot m}$, $m\in\Z^4$, and subtract the central wave.
A positive separation gives a factor $e^{-c/u}$ after any fixed
number of derivatives. Near a centre the cell filters are constant
or affine, since the segment adds a triangular factor in its own
direction. With a smooth cutoff there, integrate the derivatives onto
the filter. This proves the assertion, including the bounded complex
phases. For two point arguments the same proof gives an analytic
remainder for the covariance between different cells after omitting
the coincident singularity. More precisely, at identical offsets in
the two cells discard the $m=0$ short-time heat kernel before taking
point values. This changes only the Fourier coefficient of displacement
zero.

Write $B=B_0$, $G=BB^*/p^2+G_1$ near zero. The coarse precision $H$
kills $h_\mu=2\sin(p_\mu/2)$ and $1-GH$ has range in $\C h$ on real
momenta. Since $Bp$ is proportional to $h$,
\[
 (p^2)^{-1}B^*H=B^{-1}(1-G_1H)\quad\text{modulo gradients}.
\]
The left side followed on the left by a curl is therefore analytic.
This is the only possible pole of the conditional mean. The central
part of the covariance after conditioning is
$I/p^2-B^*HB/(p^2)^2$. Modulo gradients on the left this equals
$B^{-1}G_1HB/p^2$, analytic after taking the curl on the right by
the transposed identity. Mixed terms have just the pole of a mean.
For the spinor use the same computation with central propagator
$S=(i\gamma\cdot p)^{-1}$, scalar filter $f$, and
$D^{-1}=f S f^*+G_1$. Then $S f^*D=f^{-1}(1-G_1D)$ and
$S-Sf^*DfS=f^{-1}G_1DfS$. Momentum factors for point derivatives
preserve the cancellations. The conditional mean and residual covariance
are periodic, so a contour shift gives the two exponential bounds.
This proof also gives the unrestricted spinor pair bound
$C(1+|x|)^{-3}$ by averaging the continuum kernel, which is locally
integrable in four dimensions.
\end{proof}

\subsection{Reading the scale from two volumes}

Let $\mathcal C_j$ denote the classical minimum in Theorem~\avn{ind:run}
of \cite{Averaging}, starting from $W/2$, with the value zero at one.
Use the normalization of the link pin in that theorem. The following
is the scalar clause of the local estimate in Lemma~\ref{in:local}
below. Write $V_j=|\Lambda_j|$ in this subsection. With
$p_0(1)=1$ it reads
\begin{equation}\label{in:scalar}
\begin{split}
 |\log(p_j(Y)/p_j(1))+b_j\mathcal C_j(Y)|&\le C V_j,\\
 \left|V_j^{-1}\log\frac{p_j(1)}{p_{j-1}(1)}-d_j\right|
 &\le Ce^{-c n_j}.
\end{split}
\end{equation}
The $d_j$ are independent of the torus and the signs. The second
bound concerns one integration with its incoming constant removed.
The first needs only an oscillation bound for the terms of order one
per site. We show why these estimates suffice even if no formula
for $L(\beta)$ is available.

\begin{proposition}\label{in:last}
Under \eqref{in:scalar}, Proposition~\ref{P:flow}(i), (iii), (iv),
Theorem~\ref{T:insert}(v) and Proposition~\ref{P:partition}
imply both assertions of \ref{QU:packet}.
\end{proposition}
\begin{proof}
Set $E_0=0$ and $E_j=81 E_{j-1}+d_j$. The error per site at one
is at most
\[
 C\sum_{k=0}^{j-1}81^ke^{-c3^k n_j}
 \le C'e^{-c'n_j}.
\]
For quiet $Y$ we have
\begin{equation}\label{in:price}
 c W(Y)\le\mathcal C_j(Y)\le C W(Y),\qquad
 |\log p_j(Y)-E_j V_j+b_j\mathcal C_j(Y)|\le C V_j .
\end{equation}
For the first lower bound apply Proposition~\avn{ind:falling} of \cite{Averaging} on
the whole grid successively along any history of the minimum. Its
energy $\sum A_x$ dominates $cW$ at the top and is at most $CW$ at
the bottom. The intervening costs are bounded by $C$ times the sum
of the pin energies. Thus there is no period error for the Wilson
start. The upper bound is Theorem~\avn{ind:run} of \cite{Averaging}. This proves (i).

We next give two finite-grid estimates. On a fixed torus with any spin signs
$\Lambda$ of volume $V$ and sufficiently large shortest side put $b=b_j$.
Then
\begin{equation}\label{in:powers}
 c_\Lambda b^{-3gV/2+g/2}
 \le e^{-E_j V}\int_{\rm quiet}p_j(Y)\,dY
 \le C_\Lambda b^{-3gV/2+3g/2}.
\end{equation}
Fix a spanning tree to one, using independent Haar changes at
vertices, with the root fixed. There remain $3V+1$ independent Haar
variables. Choose a tree inside the cut box, including the four
coordinate axes from the root at one corner. Keep the four closing
bonds of these axes free. The loop of any other bond with its two
tree paths is a word in the four axis loops up to a product of at
most $C_\Lambda$ conjugated faces. Indeed commute successive steps
of different directions by squares, then cancel backtracking steps.
Consequently if $W\le u^2$, at fixed closing bonds each of the
$3V-3$ others is in a ball of radius $C_\Lambda u$ about a prescribed
group element. Its Haar volume is at most $C_\Lambda u^g$ by smooth
coordinates, also for $u\ge1$. Integrating this distribution bound
against $2cb u e^{-cb u^2}\,du$ proves the upper estimate.
For the lower estimate put a common $U_\mu$ on the crossings of the
cut in direction $\mu$, one elsewhere. Let the four $U_\mu$ range in
balls of radius $b^{-1/4}$ about one. Each face is one or a commutator
of size $O(b^{-1/2})$, by Taylor's formula. Allow each remaining
free bond an independent error $b^{-1/2}$ about this array.
The fields are quiet for large $b$ and $b W\le C_\Lambda$.
Their volume is at least
$c_\Lambda b^{-g}b^{-g(3V-3)/2}$. Apply \eqref{in:price}.

Suppose now that $\beta\to\infty$ along any sequence. Use $L(\beta)\to\infty$ as in
Section~\ref{S:theorems}. Choose a fixed $p$ clearing the powers
of five in the denominators of the shapes, and
$\ell=3^i5^p$ with $1\le\ell/L(\beta)<3$, and pass to a subsequence with
ratio tending to $c\in[1,3]$. Take $a\in3^{-\mathbb N}$ fixed so
small that $q=|\mathcal N_a|/|x_0|<1/3$. At $j=i-M$ the two grids
have fixed volumes $V$ and $V_{\rm ref}$ with $V=qV_{\rm ref}$. Choose $M$ large
enough for the periods, the mesh, the lower strength bound of
Proposition~\ref{P:partition} and \eqref{e:last} with $m_0=a3^M5^p$.
The common unit is $u_j=3^{-M}5^{-p}$. To bound $b_j$ it
suffices to exclude a subsequence with $b_j\to\infty$. On such a
subsequence both grids pass the floor in Proposition~\ref{P:flow}(iv)
with $N=V_{\rm ref}$. Fix the packet ratio first and take $M$
large enough also for the side and divisibility tests at $j+s$.
The strengths at both ends then tend to infinity, by the bounded
increments. The volumes there are fixed. Thus Theorem~\ref{T:insert}
applies at $j$.

On $\mathcal N_a$ insert as one multiplier the product of all
Grassmann variables, normalized to have integral one. It is invariant
since each adjoint rotation has determinant one. Give it zero rough
part. For large $b$ the core covers this fixed grid. Its
coefficient norm costs $\kappa^{4gV}$ up to the normalization,
and the leg weight costs at most the exponential of a fixed
multiple of the grid diameter. Thus its norm is bounded independently of $b$. In \eqref{e:fl-density} only the bodies of
the factors survive. The integral is therefore the integral of the
body over all links. This body is nonnegative on every field by the argument at \eqref{lo:pivot}.
On the reference grid, by \ref{P:flow}(iv) and a union bound the
quiet fields give at least half the total integral for $b$ large.
The integrated fermion factor there is bounded by $C_{\Lambda_0}$
by \ref{P:flow}(i) and extraction of the top coefficient. Thus
\eqref{e:last} and \eqref{in:powers} give
\[
 c_\Lambda b^{-3gV/2+g/2}
 \le C_{\Lambda,\Lambda_0}
 \left(b^{-3gV_{\rm ref}/2+3g/2}\right)^q .
\]
The volume constants cancel before this comparison. It bounds $b$
since $1-3q>0$.

After a fixed number of initial steps the decrement is between
$\delta_G/2$ and $2\delta_G$ above a sufficiently large floor,
by Proposition~\ref{P:flow}(iii). The bound on $b_{i-M}$ and
the lower bound there imply $0\le J_*-(i-M)\le C$ along the
subsequence, using the strength sequence on the lift. If either
ratio in \ref{QU:packet}(ii) were unbounded one could start with a
sequence on which it diverged. This proves (ii).
\end{proof}

\subsection{The polynomial norm at order zero}\label{in:prows}

The passage from a norm on actual fields to an absolute sum of
polynomial coefficients requires care. We prove the estimate
\eqref{FO:zero} directly on the limiting free grid. Use the
source space with constant spinor source and
\begin{equation}\label{in:source}
 J_\mu(z)=\alpha_\mu+\beta_\mu z_\mu,\qquad\sum_\mu\beta_\mu=0
\end{equation}
at bond midpoints. Indeed the adjoint of the straight mean,
applied to a coclosed current, is in the central cell at a
bond from $x$ to $x+e_\mu$
\[
 r^{-4}\big((x_\mu+(r+1)/2)J_\mu(e_\mu/2)
       +((r-1)/2-x_\mu)J_\mu(-e_\mu/2)\big).
\]
These are the numbers of segments covering that bond.
The gradient from the arms pairs to zero. For \eqref{in:source}
the result is $r^{-3}J_\mu((x+e_\mu/2)/r)$ at every bond.
In contrast the coclosed choice $J_1(z)=z_2$, $J_\nu=0$
for $\nu\ne1$, gives a step function in $x_2$ with zero
transverse slope in the central cell. It cannot give the
diagonal action on that source. For example the coordinate
$|\nabla_2(Ha)_1|^2$ in Wick order would have a nonzero
row of weight eight on this source and its conditional image
would vanish, by $HP^{\rm lin}=Q^*H$.

\begin{lemma}\label{in:zero}
At a cell centre the singleton polynomial map of order zero
has the row and remainder bounds of \eqref{FO:zero} with
\eqref{in:source}. At an arbitrary offset the bound modulo
constants holds on every invariant singleton. These estimates
use the exponential coefficient norm.
\end{lemma}
\begin{proof}
Use full Wick ordering in the free law. This changes norms in
both directions by bounded factors for fixed degree. Indeed
a contracted pair has bounded covariance and dropping its
arguments cannot enlarge the tree. In this ordering conditional
integration is substitution of the two mean rows followed by
coarse Wick ordering. To verify this, split the full covariance
as the conditional covariance plus the covariance of the means.
Expand the Wick subtractions. Each use of conditional noise
cancels against the corresponding subtraction with opposite
sign. A Taylor row therefore reads a Wick tensor by plain
evaluation on the background. For an invariant polynomial of
order zero use the linear tree projection to write all potentials
as sums of curls. The increase is polynomial in the radius, and
the projected output radius from a monomial of radius $d$ is
at most $C(1+d/r)$ plus the paths of the mean kernels.
Such powers cost a bounded factor against the spare input
exponential. Each remaining spinor gives $Cr^{-3/2}$, each
curl $Cr^{-2}$ by Lemma~\ref{in:prop} and Lemma~\avn{ind:free} of
\cite{Averaging}. No invariant linear term exists. This proves the
bound modulo constants.

We detail the higher order estimate at the centre. In the
coupling of the continuum and the grid of
Lemma~\ref{in:continuum}, write $g(z)$ and $F(z)$ for the
conditional continuum spinor and curl given the unit grid.
On $|z|_\infty<1/3$ their derivatives of each fixed order are
bounded in exponential rows. This follows from the heat
kernel proof there, with the cutoff supported away from the
cell boundary. The conditional continuum equations in this
box are
\[
 \slashed\partial g=\theta,\qquad dF=0,\qquad d^*F=J ,
\]
where $\theta$ is constant and $J$ is as in \eqref{in:source}.
Indeed applying the free operator to the cross covariance
leaves the adjoint averaging filter on the coarse precision.
The transverse projection drops out for the coclosed current.
The filter is constant for the spinor and a tent in its own
direction for each bond. Divergence gives the trace condition.

The correspondence with lattice polynomials is
exact. Let $f$ denote the central cube filter and $B$ the
central link filter of Lemma~\ref{in:continuum}. Write
$D^{-1}=f^2(i\gamma\cdot p)^{-1}+N_s$ and
$G=BB^*/p^2+N_b$. The $N$'s are analytic near zero.
They agree through first degree with their noise terms, since
each noncentral filter vanishes at zero and occurs twice.
On a polynomial spinor or potential use the maps with symbols
\begin{equation}\label{in:sample}
 f+N_s f^{-1}i\gamma\cdot p,\qquad
 B+N_b(B^*)^{-1}(|p|^2 I-pp^*) .
\end{equation}
All symbols here act by their Taylor series on polynomials.
Multiplying by $D$ or $H$ gives respectively
$f^{-1}i\gamma\cdot p$ and $(B^*)^{-1}(|p|^2 I-pp^*)$.
For the second identity use $HBp=0$ and $HGv=v$ for
$h^*v=0$, with $Bp=f h$. Both inverse filters have constant
term one and no linear term. Thus the maps preserve the
specified sources exactly. They induce triangular bijections
on polynomial solutions modulo gradients, with identity on
leading terms. Indeed the matrices have analytic inverses near
zero, and the link matrix and its inverse carry gradients to
gradients in the respective conventions.

At fine sites in the central box the conditional mean of the
fine spinor is its rescaled cell mean of $g$ plus the response
of the fine contact noise. The latter is
$\tfrac12 r^{-5/2}\theta$. For links, modulo gradients, the
mean is the rescaled segment average of a potential of $F$
plus the fine noise covariance applied to the adjoint mean
of the coarse current. This follows by taking cross covariances
with the coarse variables. The old noise is independent of
the continuum fields, and enters the coarse variables through
the linear averages. Its covariance has range one, so on the
smaller box it sees precisely the affine source above.
Consequently on a Taylor polynomial of the continuum fields
these formulas coincide with \eqref{in:sample} in fine units.
Use the Taylor polynomial of the curl and integrate along
radial lines to get a potential. Near the centre the curl is
closed degree by degree. Each homogeneous spinor or curl term
satisfies the indicated equations with its own homogeneous
source. Taylor's formula now gives, up to each degree $m$,
a sum of polynomial solutions of weights $b_*+l$ multiplied
by $r^{-b_*-l}$, $0\le l\le m$, where $b_*=3/2,2$
respectively. The error on radius $d<r/8$ is bounded by
$C_m(1+d)^{m+3}r^{-b_*-m-1}$ in exponential rows. On larger
radii the global mean bounds and the polynomial growth of
the subtractions suffice, since the old tail is $O(e^{-cr})$.

For an entering tensor of zero row through weight $k$, substitute
these expansions through degree $k$ rounded up. Every term
through weight $k$ vanishes by the polynomial row identity,
including its polarized coefficients. The next allowed weight
is at least $k+1$ by parity. The estimates just proved give
$Cr^{-k-1}$ in coefficient norm. The same argument with a
general tensor gives a remainder after subtracting the terms
through weight $k$.

On a coarse polynomial from \eqref{in:sample} the mean gives its
fine sample with lengths rescaled by $r$. For the spinor this
follows from $D M=Q^*D$ and the filter formula. More explicitly
the conditional continuum spinor on such a grid is the
polynomial itself. In its Fourier formula the central multiplier
on a sampled polynomial is
$(i\gamma\cdot p)^{-1} f D$ times the first symbol in
\eqref{in:sample}, hence the identity. Each noncentral multiplier
contains a noncentral filter times the constant source and vanishes.
For the curl the central product gives the identity modulo
gradients by the second symbol in \eqref{in:sample}. The
noncentral adjoint filter on \eqref{in:source} vanishes too:
for a nonzero index in direction $\nu$ it has a double zero
in component $\nu$, and a zero in $p_\nu$ in every other
component, whose affine term differentiates only its own
coordinate. These computations use the analytic products
before acting on the polynomial. This proves the rescaling
claim. In the sample coordinates the row map $\mathsf C_0$
is therefore diagonal $r^{-w}$. A fixed change $B_0$ of these coordinates preserving the
descending weight filtration gives
$B_0 r^{-w} B_0^{-1} r^w=1+N$. Indeed each entry of
$r^{-w} B_0^{-1} r^w$ from weight $u$ to weight $v$
has multiplier $r^{u-v}$ with $v\ge u$. Thus $N$ is bounded
and raises weight. The source ideal is preserved, by restriction
to the zero-source backgrounds. The inverse of the row map
has norm at most $Cr^k$.

Finally let $S$ be a bounded polynomial right inverse of the
row, obtained by evaluation of curls and spinors on finitely
many squares and sites that separate the finite-dimensional
polynomial backgrounds modulo gradients, followed by Wick
ordering and averaging over colour. Such a finite set exists by
descending dimension of the common kernel. Indeed vanishing on
all sites gives an identically zero polynomial by univariate
interpolation in each variable. A polynomial potential of zero
curl is a gradient by summing on coordinate paths. The resulting
primitive is polynomial since a sum of powers up to a variable
integer is polynomial, as is seen in the binomial basis.
The map $\mathsf M S\mathsf C_0^{-1}$ is bounded independently
of $r$ by the expansion on each weight just proved, since a
basis stencil of weight $w$ has zero row through $w-1$.
Use this map for the section in \eqref{FO:zero} and apply
the zero-row estimate to $F-S\mathsf c(F)$. This proves the lemma.
\end{proof}

\subsection{The local estimate for the integration}\label{in:strengthening}

There are three different uses of a conditional integral here. For
\ref{MX:input} one differentiates at a fixed output. For
\ref{QU:packet} one keeps the constant of the logarithm. For
\ref{FO:packet} one expands on a growing but finite set of sites.
Lemma~\ref{in:local} strengthens Proposition~\ref{P:flow}(i)
and Theorem~\ref{T:insert}(v), (viii) and (x) for these purposes.
Sections~\ref{lo:start} and~\ref{pr:start} prove it.

\paragraph{Conventions.}
Use the sums of absolute coefficients, with the supremum inside
the sum in a bound on individual kernels. All distances in a kernel
are in its output units unless indicated otherwise. A row bound at
rate $c$ includes $e^{c d}$ for the diameter $d$ of the arguments,
with one argument fixed. On a torus keep the paths on the cover,
and put in the signs on returning the legs. In a local sum keep
the support of a term, including the variables used in its definition.
Compare with a lifted expression up to the first read or path leaving
the common chart. A bound on these omitted terms includes their
distance to the boundary. Core supports and the long supports of
\eqref{MX:core} are kept in linear combinations. Use a whole period
on an axis shorter than a block. A tree through blocks has length
$L$ times its edge count in site units, $L=C_L\log b$, up to rounding.
At joins keep every original place in $\mathsf X_A$, with repetitions.
All these conventions apply also to subproducts.

For the restricted integral use a link mask $0\le\chi\le1$ as in
Section~\ref{S:mx-input}, equal to one in a fixed neighbourhood
of the trivial history in the cell trees. Use (\avn{eq:kernel}) of \cite{Averaging}
on its support and the group mean of Section~\ref{fw:rule} for \eqref{CH:Q}.
It has bounded derivatives through order two there.
Use one mask on each step, independent of the subdivision into
packets. On its support both fields satisfy $K\le v_*=8C_1v_0<\min(\delta_{\rm f},\delta_{\rm t})$. The pin discrepancy
satisfies Corollary~\ref{IX:step} and the initial field is in the
identity range of the filling. A smooth extension of a section to
larger charts is used only for estimates on that section. Use the
same restricted integral in the numerator and denominator.

Here is the kernel convention for a local change of the density.
Retain a region of the entering links and a slot for each ordered
spin monomial there. Equivalently use a letter $z$, $z^2=0$, and
multiply the regular density at the repaired links by $1+zF$.
For an old rough member one may instead use $B_S^0+zB_S$ on its
exact list of clusters. Keep the remaining members and all conflicts.
Use the coefficient of $z$ in the regular logarithm and in the
remaining cover after division by the regular exponential.
At the first step also allow an insertion before averaging over
the filling, retaining the common draw. The empty coefficient uses
the same representatives. For several regions use distinct
letters and all sublists. Use the exterior sign on interchanging
odd letters. This defines the kernels by ordinary multilinear
pairing. In bounds for a removed member put the price of that member
in the measure, dividing the array by the price, and use zero at
a zero price. A bound for an arbitrary retained array uses its
$\kappa$-weighted coefficient sum, including the prescribed growth
if present. Thus the bound is on the joint integral over the retained
variables.

For the real derivatives of a core use
\[
 U(F)=\sum_I \kappa^{|I|}\sup
 \max\{|F_I|,|\partial_h F_I|,|\partial_h\partial_{h'}F_I|\}
\]
in the frames of \eqref{MX:core}, with unit bounded directions and
no spatial weights. For a long member one can take its whole read
as the region. For a kernel with derivatives, use this norm on
its pairing, or the bound on its coefficients and their first two
derivatives before pairing if the array is measurable. Derivatives
then keep all variables of the array fixed.
In the difference of normalized operations one may subtract a
constant from the input scalar. In (c) the operation on a constant
is exact.

\begin{lemma}[Local integration with retained variables]\label{in:local}
For the overlap run of \eqref{e:step} there is a choice of the
masks just specified for which the following estimates hold
with the quantifiers of Proposition~\ref{P:flow}. They hold uniformly
for the permitted exteriors, also on grids covered by the retained
region. Put $j=i+s$, $R=3^s$, $b=b_j$. Constants $C_R$ are allowed
for a fixed packet. In (b) and (c) it suffices to use
$s_0\le s<2s_0$ for one sufficiently large $s_0$. Use (a) at
each level separately and on the lift. Allow a shorter
first packet on the bare quadratic density with a local differential
insertion of order at most two.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The scalar part satisfies \eqref{in:scalar}. The restricted
density has positive body. Its negative logarithm, up to a constant,
has scalar part $b_i\mathcal C_i+g_i$, quadratic kernel $D_i^\circ$
and higher part of norm $C/b_i$. At the trivial field the derivatives
of $g_i$ through order two and of $D_i^\circ$ through order two
have bounded exponential rows, also in a fixed neighbourhood in
link coordinates. Their lifted expressions agree up to $Ce^{-cn_i}$
in these rows at one. The higher part has the same locality at
radius $2\kappa$ with its $C/b_i$ bound. The logarithms of the
full and restricted densities at quiet output, after subtraction
of the scalar at one, have differences with incident sums at most
$Ce^{-c b_i}$ in \eqref{MX:norm} at radius $2\kappa$.
Use the signed periodization of Proposition~\ref{P:flow}(i).
Here the stronger norm \eqref{MX:norm} counts the link reads too.
\item For the one-region kernel at quiet output, compare the full
integral to the restricted integral starting with $P_i^\circ$.
In the regular logarithms the difference has the factor $e^{-c b}$.
For a removed member the restricted term is zero. More precisely
the following are bounds on sums of local terms before application
of spatial and direction weights. Write $p$ for the incoming long
tree length in sites (zero for a core), $D$ for additional length
through new reads, zero or at least $L$, $q$ for the number of
removed rough blocks and $n$ for the number of prescribed rough
blocks at output. Use the weight $e^{cD}$ in these sums. For a unit
retained array the bounds are
\begin{equation}\label{in:removal}
\begin{array}{ll}
 C_R b^{C_R}(1+p)^{C_R}e^{o_b(1)p-c b(1+q)}
 &\text{on the difference at }n=0,\\
 C_R b^{C_R}e^{o_b(1)p+C_R L^4n-c b_i q}\prod_Z g_Z
 &\text{at }n>0 .
\end{array}
\end{equation}
In the first line include two real derivatives, at fixed raw
variables on measurable reads. Allow a reduction of $c$ on applying
these derivatives. In both lines a sum over old clusters is included
or their positions are fixed. The output tree length and the largest
read distance are at most $C(L(1+n+q)+p/R+D)$. An incoming core with
$n=q=D=0$ returns to the core. For $n=q=0$ and
$p/R+D<L/C$ use the same core convention for a projected
old long term, so that no new long weight is charged. The second line and the geometry
hold also for up to three retained groups, with the tree joining
the groups included on the left of the geometric bound.
For $n=q=p=0$, on up to three groups,
the part with $D>0$ of the full logarithm costs
$C_R b^{-12}$ in the kernel norm with growth. Its remaining terms
are supported within $C L$ of the places and have bounded norm
with growth. For both kinds of terms retain common expressions on
a lift, with every unmatched term reaching the boundary.
Count this witness as a read. In particular for the common
cuts of the incoming arrays the core terms coincide on a
common chart with margin greater than $C L$.
On a grid covered by boundedly many blocks use also the
bounds of \eqref{in:removal} without derivatives for arbitrary
bounded arrays without growth in the supremum of the coefficient
sum, allowing an extra factor $e^{C_R|\Lambda_i|}$. For general short sides
use the same local value bound on the core as on the long grids.
In particular the restricted operation on bounded arrays on the
whole entering grid has norm at most $e^{C_R(1+\log b)^5}$ when
the shortest side is at most $C_1 L$ and the aspect ratios
are bounded. In (b) the estimates on a core at $n=q=0$ include
a union of up to three core reads separated by $O_R(L)$,
with any fixed constant in this bound. The supports of the
connected terms with $D=0$ still satisfy the stated geometry.
\item In the restricted integral on a core the leading operation
is conditional Gaussian integration of the fine spinors at
stationary links. Denote the stationary link map by $X(Y)$, the
spin mean by $M(Y)$ and the antisymmetric noise covariance by $K(Y)$.
The following specifies the real error in this description.
For the values and first two derivatives of the output core,
with unit bounded directions, use the chain rule for
\begin{equation}\label{in:stationary}
 \E_K F(X(Y),M(Y)\lambda+\xi).
\end{equation}
In the term with two derivatives of $F$ in the links, average
$F''$ at displaced links instead, against a probability of mass
one on quiet fields with displacements at most $b^{-1/4}$ on
the core in the same frames. Identify tangent vectors by group
translation. The other factors in that term are unchanged.
The remaining error in $U$ is at most
$C_R b^{-1/4}(1+L)^{C_R} U(F)$.
The long part of the actual restricted image costs
$C_R b^{-8}U(F)$ in the long norm of \eqref{MX:core}.
The comparison for the core uses the entire leading expression
at each point. No difference of two evaluations of $F''$
at nearby points is required.
For an old long region of length $p$ the bound before the new
spatial and direction weights is
$C_R(1+L+p)^{C_R}e^{o_b(1)p}U(F)$ with the same $D$ weight and
geometry as in (b).

The stationary section has faces at most $v_0/4$ over quiet
output. It is gauge covariant up to the choice of
internal frames. At one it is one. Its linearization modulo gradients
is the free link mean of Lemma~\avn{ind:free} of \cite{Averaging}, up to
$C_R(b^{-1}+e^{-c n_j})$. At one $M$ differs from \eqref{in:mean}
by the same error. For a fine site $u$ the rows of $M$ with weight
$e^{c|x-u/R|}$ and of $K$ with weight $e^{c|v-u|/R}$ are bounded by
$C_R$. For $K$ use a bound on the exit to independent pairs at
most $\kappa/4$ in absolute coefficient sum at unit noise radius. These bounds apply with the surviving
legs in the root frames. Through two derivatives the section and
the spin kernels have bounds $C_R$ with exponential weights on the
additional paths from the arguments to the differentiated links.
The same path bounds through one derivative hold for changes outside
a common chart, with the distance to its boundary. For the link
section use also the derivative bounds on the smooth neighbourhood
of one, in ordinary link coordinates. These last estimates in local frames
allow fixed polynomial factors in the distance to the root for coordinate
paths. Use $CR^B$ for the undifferentiated agreement bounds, with
$B$ fixed before the elementary lengths, including first derivatives
of the link section on this neighbourhood. Before entering root frames
the bounds are uniform in the
position. The constants for the undifferentiated mean at small
curvature can be taken arbitrarily close to the flat row bounds
at fixed $R$ by decreasing the regular radius and raising the floors.
For the shorter initial packet use the same bounds with constants
$C_R$ on the bare reading only. The strict face improvement
is required only for the elementary lengths.
\end{enumerate}
\end{lemma}

For the substitution in (c) one may take
$\xi=\zeta-K\bar\zeta/2$ for independent pairs with
$\E\zeta_i\bar\zeta_j=\delta_{ij}$. The two cross terms give
$K$ and the remaining moments follow by expansion.
One needs a fixed exit bound only for the elementary lengths.
The covariance of a single long packet in absolute rows need
not be uniformly bounded as its length tends to infinity.

\paragraph{What has to be estimated.}
The scalar in (a) is the constant term in the same local logarithm.
For example, suppose that after subtraction of a common number per
site this one-step logarithm at one is a sum of rooted expressions
of rate $u$, identical before reaching a seam on the lift. Divide
a term equally among its possible roots. Average the rooted sums
over a fundamental domain, translating the seams with the root.
Only terms of diameter at least $n_j/2$ can differ from the
infinite sum. Their total per root is at most $Ce^{-u n_j/2}$,
giving the second line of \eqref{in:scalar}. A common number of
order $\log b_j$ is harmless in this argument.

There is a corresponding identity for the derivatives in (b).
In a common chart write a coefficient of the integral before
normalizing as $\int f(x)W_Y(x,z)\,dx\,dz$, with $x$ containing
every variable of the old member, also its old prices. The
derivatives fall on $W_Y$ alone. For a positive factor $w$ of
this kernel the two derivatives replace $w$ by
\[
 w\big((\log w)_h(\log w)_{h'}+(\log w)_{hh'}\big).
\]
Keep derivatives of a vanishing cutoff as derivatives of the
cutoff. For a Gaussian factor with precision $A\ge cI$ in
$(x,z)$ the conditional precision of $z$ is $A_{zz}\ge cI$.
Indeed translation by $-A_{zz}^{-1}A_{zx}x$ completes the square
for a centred law. Each monomial of fixed degree in centred
conditional coordinates has bounded absolute mean by the
one-dimensional Gaussian moment bounds and H\"older's inequality.
Consequently, if the conditional absolute moment of a score
product is bounded by $P(x)$, its total cost is bounded by
$\int |f(x)|P(x)\,dw_X(x)$ with $w_X$ the marginal. The old
price occurs once in this estimate. In particular a bound on
a differentiated kernel is of the same form as the estimate
for a removed member in Theorem~\ref{T:insert}(v),(viii).
The exponential gain against the true prices in
\eqref{in:removal} is part of the lemma.

A value estimate alone cannot supply these derivatives. Even a
scalar $e^{-b}\sin(e^b y)$ has second derivative of supremum
$e^b$. Nor does convergence of the value to first order specify
a power in its remainder. For the probability weights
$(1\pm t/\log(1/t))/2$ on $\{\pm1\}$ the mean of the sign
is $o(t)$ and its ratio to $t^{1+\delta}$ tends to infinity
for every $\delta>0$.

\paragraph{Order of constants.}
Fix the group, the mesh, the caps and the largest degrees first.
Use a common lower exponential rate in the free estimates.
Fix the coefficient rates of the polynomial marks below the
free rates, reserving smaller rates for joins and tree projections.
These rates are independent of the weights of \eqref{MX:core}.
Choose the leg radius large for the exits of the first elementary
strings and for Proposition~\ref{MX:defect}, then the real derivative
radius $\rho$ and the regular field radius. Then take $C_L$ large for
the cuts at all these rates, and fix $\mathsf u$ below the path rates,
$\mathsf a\le\mathsf u/200$, $\gamma\ll\mathsf a$, with
$10^6(\mathsf u+\mathsf a+\gamma) C_L<1/32$.
For \eqref{MX:norm} take $\mu$ smaller than the retained rates.
Choose the elementary lengths large after these weights, and the
floors last. This is the order after Lemma~\ref{lo:collar}.
For the polynomial comparison choose the small positive $\delta$
there independently of the regular field radius. Then choose the
growth, the chart lengths and the mark rates as in
Proposition~\ref{in:first}. Constants
for removal may depend on the regular radius. The strength
and side floors are always increased last.

\subsection{Comparing histories}\label{in:comparison}

\begin{proposition}\label{in:hist}
Lemmas~\ref{in:local} and~\ref{lo:return} give
Proposition~\ref{MX:input}(i) to~(iii) and the short-grid total
norm bound for bounded aspect ratios.
In (iii) the strength
exponent is fixed before the length of a string of packets.
\end{proposition}
\begin{proof}
At fixed quiet output the logarithm exists by positivity of the
body. Extract degrees from (a). The degree zero constant of the
difference at one is $c_j$ of \ref{MX:input}(ii). The rest is $U_j$.
The two-leg difference costs $Ce^{-c b_j}$.
Lemma~\ref{in:prop} gives the free formula, with a bound independent
of $\kappa$.

\emph{The curved part.}
By Lemma~\ref{lo:return} and the two-leg difference, the bound
on the restricted kernel is
\begin{equation}\label{in:curved}
 \|D_j^\circ-[D_j^0]_Y\|\le
 C(b_j^{-1}+e^{-cn_j}+v^{99/100}).
\end{equation}
At one the signed periodization gives the sharper $C/b_j$
before allowing for the omitted winding paths.
Proposition~\ref{P:flow}(iii) gives $|a_j-1|\le C/b_j$
also at the last level and $|z_l-1|\le C/b_l$ for $l<j$.
The free kernel uses $z=1$ at every step.

\emph{One distinguished member.}
For any even element $P$ with nonzero body,
$[z]\log(P+zP_1)=P^{-1}P_1$. Apply this at the quiet output to
the products defining the star, using all old representatives
from \eqref{e:fl-density}. In the regular integral the result is
$\mathcal A_{ij}m_i$. In the true integral it is $m_j$.
The difference is exactly the kernel in (b) on the incoming pair,
by linearity. Subtract $m_i(1,0)$ times the whole entering density
on both sides. This changes neither the difference nor the removed
member. On the rough output the letter is either on the regular
factor or on one member of the cover. Indeed differentiating
a product selects one factor, and the derivative of the regular
divisor removes the product of the ordinary cover and the regular
insertion. This is the rough representative for the next step.

Use the size in \eqref{e:mark-rough} with weight
$e^{\mathsf u p}$ and the supremum of each summand after division
by its exact prices. Sum also over old cluster lists for fixed
support, or label that support by the list. Count tree lengths
in sites. Take $D_i$ to be the infimum of this size over exact
representatives of the inserted density with the same quiet
multiplier and ordinary cover. For each packet one may use any
such representative at entrance. Its returned density is the
same by linearity, and the returned representative bounds $D_j$
from above. Thus one family of numbers works for all subdivisions. For a core the
ordinary array with its scalar subtracted costs $C N(m_i)$.
For a long summand of length $p$ it costs its contribution to
$W$ times $e^{-\mathsf u p}$. A removed member contributes the same
weight with $D_i$ and the factor $e^{q\log^5 b_i}$.
The coarse length in (b) costs at most
\[
 \exp\{C(\mathsf u+\mathsf a+\gamma)
 (L(1+n+q)+p/R+D)\}
\]
including the two directions, the $4\mathsf a$ weight on the flat
pair and the agreement test. This follows by using twice the value
for agreement below the radius of the read and zero above it.
The power of $b$ in \eqref{in:removal} pays changes of frames for
the two differentiated links and polynomial factors in core radii.
For the old long terms reserve half of $\mathsf u p$ by the large
elementary ratio. The number of supports of $k$ blocks containing
a root in a tree of $k$ edges, including a choice of a subset and
of its cluster list, is at most $C^{1+k}$. Traverse the doubled
tree and label each visited block. This costs $e^{O(p/L_i)}$ at
input. For output terms the sums with the $D$ weight are already
taken. Thus all polynomial losses are absorbed by the long weights
or by a fixed power of $b$. Since $b_i=b+O_R(1)$, the first line of
\eqref{in:removal} leaves $Ce^{-\tau b}$, with $\tau>0$ fixed for
the finite set of elementary ratios. In the second line $n\ge1$.
After division by $e^{n\log^5 b}\prod_Zg_Z$ it leaves at most
$C_R\exp(-\tfrac12\log^5 b)$. This proves the two bounds with
$\mathsf r_i=D_i$.

At the start, apply \eqref{e:O} to the Gaussian before averaging
the draw. Each undifferentiated leg becomes
$\frac12(1+\Gamma)(1-D/2)\lambda$. A derivative on the other leg
gives a scalar. The two rows and this scalar have bounded exponential
tails, also on filled links. Indeed by \eqref{IX:gap} the squared
Wilson kernel used in the sign lies in $[c,C]$. Expand its inverse
square root around $C$ in the variable $1-H^2/C$, where
$H=\Gamma(D_{\rm W}-1)$. The $k$th power has range $2k$ and norm
at most $(1-c/C)^k$. One or two derivatives insert at most $C(k+1)^2$
terms, losing at most two powers of the contraction. The number of
sites in the read is polynomial in $k$. This proves the required
bounds on quiet links. Elsewhere retain the draw in the measurable
array, enlarging the read by the fixed filling range. The short
initial estimate in (b) gives the same inequalities with
$\mathsf r_0$ a fixed bound for this array.

On a grid with shortest side below $C_1L$ and bounded aspect ratios
use the value version of (b). The whole torus is in boundedly many
blocks. The input multiplier can be paired at cost $|m_i|$, and the
lost factors in the two lines are bounded by $e^{C_R(1+\log b)^5}$.
This fits in $e^{\log^6 b}$ above the final floor. The same holds for
the restricted value bound. This proves the short-grid estimates.
On elongated grids the local estimates on regions still apply.
\end{proof}

\subsection{Two derivatives of a centred insertion}\label{in:two}

Use the coordinates $H,T,J,K_2,K_0,W$ of Section~\ref{S:mx-input}.
An input pair is split in the frames at the root. Its flat tensor
is independent of the links in these frames. Indeed an endomorphism
of the complex adjoint that commutes with the group is scalar,
since every eigenspace is an ideal. This applies separately at
each ordered pair of spin and site indices. Thus the flat pair
can be put back on coordinate paths. The same observation shows
that a scalar coefficient has derivative zero at one. A derivative
in a single bond would be an invariant functional on the Lie algebra.
Centre each scalar by subtracting its value at one. Such constants
pass unchanged through the normalized integral.

\begin{lemma}\label{in:matrix}
The restricted packet satisfies
\eqref{MX:matrix}, including the estimates at the initial levels
in \ref{MX:input}(iv). One can take the lengths of the elementary
packets in $[s_0,2s_0)$. The rates and the regular radius are
fixed before composing these packets.
\end{lemma}
\begin{proof}
We first establish the diagonal estimates for one elementary
length $s$, $R=3^s$. In this proof the constants without a subscript
in estimates for powers of $R$ may depend on the spatial weights.
They are independent of the eventual small derivative radius $\rho$.
We are free to take $\rho$ small for the finitely many elementary
lengths, then $v_0$ small compared with $\rho$.

\emph{The real direction in a link.}
Write $Z$ for the entering field $X(Y)$ in the coordinate frame at
the root and $d$ for a fine link's distance from that root. For a
direction $|h_e|\le\rho e^{\gamma|e|}$ at the output put
$|k|_* = \sup_d e^{-\gamma d}|k_d|/\rho$ on entering link
directions, taking the supremum over links at the indicated distance.
Use logarithmic tangent coordinates. We claim that
\begin{equation}\label{in:onehit}
 |Z'[h]|_*\le C R^{-2},\qquad
 |Z''[h,h']|_*\le C_R\rho .
\end{equation}
The second differential here includes the change of logarithmic
coordinates in the chain rule. For the first assertion at one,
differentiate the loop that goes out from the root, traverses the
link and returns. The gradient in the linear mean cancels. The
loop bounds a signed sum of at most $C(1+d)^2$ squares at distances
at most $C(1+d)$. By Lemma~\avn{ind:free}(b) of \cite{Averaging} the sum of the
curl rows applied to $h$ is bounded by
$C\rho R^{-2}(1+d)^2 e^{C\gamma(1+d)/R}$. The error at one in
Lemma~\ref{in:local}(c) has a vanishing bound at fixed $R$.
On the torus use this calculation in a lifted ball. At all links
the crude bound from the derivative rows and the product rule for
paths is $C_R\rho(1+d)^C e^{C\gamma d/R}$, and for the second
derivative it is $C_R\rho^2(1+d)^C e^{2C\gamma d/R}$. The factors
in $d$ count the choices of path segments. The exponential comes
from summing the direction weights against the exponential rows.
Thus the second assertion follows, and in the first one we may
discard the links beyond a large fixed distance depending on $R$.
For the remaining finitely many links, first cut the rows beyond
a still larger fixed distance. The cut costs arbitrarily little
by the local bounds including the derivatives. In the output
frame on this ball all links are within $C_R' v_0$ of one, by the
same square filling. Extend by one, using the smooth neighbourhood
of the stationary map. Its second derivative bounds and the
agreement bound on differentiated rows give the first assertion
after shrinking $v_0$ and increasing $n_*$.

We record the locality argument for a coefficient $f$ of the
incoming mark. Divide by its individual supremum in
\eqref{MX:core} so that its bounds are one. Suppose $f(1)=0$.
At the stationary section $|f(Z)|$ can be made smaller than any
fixed positive number. Choose an agreement radius $m$ first.
In this ball the links of $Z$ tend uniformly to one by the
plaquette bound. We need an extension that agrees in this ball and stays in the
domain of $f$, also during the estimate of a scalar derivative.

Use maximum distance. Pull back $Z$ from the ball
by folding each coordinate separately, with steps $0,1,-1$,
fixing the inner box and ranging in it. A square pulls back to a
square, its inverse up to transport, or the identity. The
folded field is quiet, agrees in the inner box and has all links
of size at most $C(1+m)^2 v_0$ in these coordinates. Along the
linear interpolation of the logarithms to one the linear curl
is multiplied by the interpolation parameter. All other terms
cost $C(1+m)^4v_0^2$ in each face by the product formula for
exponentials. Since the original faces are at most $v_0/4$, the
path is quiet when $(1+m)^4v_0$ is small. Thus
\begin{equation}\label{in:fold}
 |f(Z)|\le C e^{-\mathsf a m}+C(1+m)^2v_0/\rho .
\end{equation}
For an invariant scalar the last term may be squared, since
$f'(1)=0$. The folded array is in a common choice of frame in
the inner box. For the scalar no external frame is required.
For a pair the legs inside the box retain their frames. If a
leg lies outside, one can use the old leg weight instead of
\eqref{in:fold}.

For the scalar we need the first derivative at $Z$ on directions
$Z'[h]$ and $Z''[h,h']$. Cut either of these outside $m/2$.
The discarded norm is at most $C_R e^{-\gamma m/4}$ by the crude
rows above. At the folded field the first derivative on the
remaining direction is bounded by $C_R(1+m)^2v_0/\rho$ by
integration of the second derivative. To compare with $Z$,
take a difference quotient of step $v_0^2$ on the same truncated
direction at the two fields. Both edits are quiet if
$C_R(1+m)^C e^{2C\gamma m/R}v_0$ is small. The agreement error
divided by the step is at most $C e^{-\mathsf a m}/v_0^2$,
and the Taylor error is $C_R v_0^2$ by the second derivative
bound. Take $m=\lceil 8\mathsf a^{-1}\log(1/v_0)\rceil$ and
$n_*$ large enough for the fold. All these errors tend to zero
at fixed elementary length. In particular the scalar term
$f'(Z)Z''$ can be made as small as desired. In the term with
$f''$ use the two factors in \eqref{in:onehit} at the actual
displaced argument of Lemma~\ref{in:local}(c). There is no
continuity estimate for a translated second derivative in this
argument. It gives $C R^{-4}$ for the scalar. For a pair coefficient
vanishing at one the value and both derivatives cost at most
$C R^{-2}$ before the two spin means. Indeed use \eqref{in:fold},
\eqref{in:onehit}, and choose $C_R\rho\le R^{-2}$. For a leg
outside the fold the lost factor is paid by
$e^{-\mathsf a m/2}$ in the incoming weight.

\emph{The spinors.}
Choose the elementary lengths so large that the absolute mean
row, including displacement at a fixed small rate, is bounded
by $p=R^{-1.46}$. This is possible by Lemma~\ref{in:prop} and
Lemma~\ref{in:local}(c). Use independent noise pairs as after that
lemma. A product of noise generators has integral of modulus zero
or one. For $n$ old legs and $k$ survivors the absolute coefficient
sum divided by the old leg weight is at most
\begin{equation}\label{in:legs}
 \binom{n}{k} p^k 2^{k-n}.
\end{equation}
Here half of the allowance for noise is spare. The factor for
the farthest new leg uses the old radius $D$ only as
$e^{4\mathsf a(D/R+2)}$ and the displacement weights on the rows.
There is no sum over the volume. For either derivative the row
of a differentiated spin factor has bound
$C_R\rho(1+D)^C e^{C\gamma D/R}$, with a second factor of $\rho$
for two derivatives. This follows by differentiating the paths
at their two endpoints and applying the differentiated rows.
Shrink $\rho$ so that the prefactors are at most $p$ or $1/4$
for a mean or a noise factor, respectively. The powers of $1+D$
and exponentials for at most two such factors fit in half the
old radius weight, with a constant independent of $R$.
For a general old coefficient the chain rule in
\eqref{in:onehit} costs a bounded factor. Thus one may multiply
\eqref{in:legs} by $C(1+n)^2$. The sum for $k\ge4$ is at most
$C p^4$, since one can distinguish four survivors first and
sum the others with $1/2+p\le3/4$. This proves the high-degree
bound for values and derivatives. A curved pair with two survivors
costs $C R^{-2}p^2$, also when a derivative hits a mean. A scalar
has no surviving spinor in \eqref{in:stationary}.

\emph{Agreement.}
We include details because a bound for the derivatives at a
fixed field alone does not control this part of the norm.
For output agreement through $l\ge C$ cut old legs at $Rl/C_0$
and cut the paths from those legs before they leave the common
ball of radius $l/2$, for a fixed large $C_0$. The discarded
legs cost $C e^{-\mathsf a Rl/(2C_0)}$ including the output
leg weight. The cut paths or changed rows cost
$C R^B e^{-c'l}$ by Lemma~\ref{in:local}(c), increasing $B$
for the coordinate paths. Distinguish one changed factor in
\eqref{in:legs} and sum the rest with the spare margin.
The bottom links inside the cut differ by
$CR^B e^{-c'l}$ in the two sections, with a further polynomial
in $l$ absorbed by reducing $c'$. For a splice of these links
the required slack is at most $v_0/8$. For $l$ above $m'=A(\log R+\log(1/v_0))$ this slack suffices
by the absolute agreement bound, with $A$ large and fixed.
For $l\le m'$ put both outputs in the common coordinate frame
and cut to one beyond $4m'$. Use $n_*>20m'$. This changes
each inner section by at most $CR^B e^{-2c'm'}$. In the cut
fields the links at distance $d$ cost $C(1+d)^2v_0$.
Interpolate their logarithms in the fixed smooth neighbourhood.
The differentiated rows applied beyond $l$ now bound the change
by $CR^B v_0 e^{-c'l}$, increasing $B$ for path factors
and reducing $c'$ for polynomial factors in $l$. The truncation
error fits this bound by the choice of $A$. Thus for
$l>C_2\log R$, $C_2$ sufficiently large, splice in one field
on the inner ball, interpolating the changed links by the
logarithm. All faces stay quiet. Use the first derivative of
the old coefficient along the edit and its agreement bound
for the field equal on the inner ball. Thus, after summation,
the bound for a difference is
\begin{equation}\label{in:agree}
 C\big(R^B e^{-c'l}+e^{-\mathsf a Rl/(2C_0)}\big)
\end{equation}
times the incoming size. The comparison on one torus uses
periodized rows at the distances on that torus. Only the
small ball of radius $4m'$ needs an embedded lift.

Choose $C_2$ so that the first term times $e^{\mathsf a l}$
is $O(R^{-7})$ for $l>C_2\log R$, using
$\mathsf a<c'/2$. Take $\mathsf a C_2<1/20$ in the initial
choice of rates. The second term then works also for large $R$.
For $l\le C_2\log R$ the value estimates cost at most $R^{1/20}$
more. In particular the high, curved pair and scalar diagonal
bounds are at most $CR^{-5.79}$, $CR^{-4.87}$ and $CR^{-3.95}$ on a regular domain that
may depend on $R$. On the fixed domain \eqref{pr:real},
\eqref{pr:twice} and \eqref{pr:exit} give these three bounds, for
each $0<\epsilon<1/100$, in the form
$C_\epsilon(1+s)^4R^{-5.79+2\epsilon}$,
$C_\epsilon(1+s)^4R^{-4.87+3\epsilon}$ and
$C_\epsilon R^{-3.95+4\epsilon}$. So the regular domain is chosen
before the length. For the other entries a fixed $C_R$ suffices.

\emph{The flat pair.}
At the identity the leading pair from a pair is obtained with
the two mean rows alone. By Lemma~\ref{in:local}(c) replacing
them by the free lifted rows costs
$C_R(b^{-1}+e^{-c n_j})$. An old leg near a seam costs the
same exponential from its leg weight. On constants one obtains
$R^{-3}T$ by Lemma~\ref{in:prop}. For $J$ the term with both
rows replaced by the row at the origin vanishes identically.
In the proof of that lemma the exponent $1/2$ may be replaced
by $3/4$, since $\sum_m(1+m)^4 2^{-m/4}<\infty$.
Subtract one row at a time for $D\le R/4$. This gives
$CR^{-3-3/4}D^{3/4}$ against the old exponential. For $D>R/4$
use the ratio of the old and projected radius weights. This
bounds $J'$ from $J$ by $CR^{-3.75}J$. The curved pair contributes
zero at the stationary identity. The old high part can feed
both flat rows at bounded cost for fixed $R$. Returning the
flat tensor at the new root is bounded, since two path derivatives
and the agreement factor cost at most
$C(1+D)^2e^{(2\gamma+2\mathsf a)D}$ against $e^{4\mathsf aD}$.
A stationary tensor with two legs has no term with four legs.
These are exactly the triangular zero entries in \eqref{MX:matrix}.

\emph{Errors and composition.}
On a core the extra weights in passing from $U$ to the sizes
in \eqref{MX:matrix} cost at most
$C_\rho(1+L)^C\exp(10^4(\mathsf a+\gamma)L)$, also for
the two differentiated directions and the agreement test by
twice the error. This leaves $C_R b^{-1/8}$. For an old long
summand the diameter of its reads is at most $C(p+L_i)$,
$p\ge 30 L_i$. The output weights cost at most
$\exp(C(\mathsf u+\mathsf a+\gamma)(L+p/R+D))$.
Use the actual tree lengths for this comparison. An incoming
walk of length $2p$ can be cut in pieces of length $R L$.
Each piece meets at most $16$ coarse blocks before enlargement
by one block in each direction. One may charge the initial
and final pieces to a fixed collar when the projection is short.
In particular a projected read within the core costs only
the leg, direction and agreement weights there. For a long
output use the tree of the projected walk and the added paths,
paying the rounding out of $D$ or $p/R$ when the walk leaves
the core. With $\mathsf a,\gamma$ small against $\mathsf u$
and $R$ large this leaves $e^{-\mathsf u p/2}$ from the old
weight, absorbing the polynomial and $e^{o_b(1)p}$ of (c).
The supremum over $p\ge30L_i$ tends to zero. These estimates
give the error in \eqref{MX:matrix} for the elementary lengths.

Enlarge the elementary lengths initially so the three diagonal
bounds just proved and the $J$ bound, with their constants,
are below $R^{-5.4},R^{-4.4},R^{-3.8},R^{-7/2}$ respectively.
All other lower entries may depend on the elementary length.
Cut any longer string into lengths in $[s_0,2s_0)$. In the
product of the triangular matrices only the diagonal multiplies
into itself. A term with a first error costs $C_s\theta_j N$
or $o(1)W$ at fixed $s$ by boundedness of the remaining factors,
since $b_i=b_j+O_s(1)$ and $n_i\ge n_j$. The row $T$ uses the
signed difference from its main term, so its main multiplier
remains exactly $3^{-3s}$. This proves \eqref{MX:matrix}.

Finally the bare mark has just the two rows and the scalar
computed in Proposition~\ref{in:hist}. Cutting its exponentially
decaying paths to the core leaves $O(b^{-8})$ in the long
norm by the choice of $C_L$. Its flat tensor on constants is
$T_0+O(e^{-c n_0})$ since $D_0^0(0)=0$. For a shorter initial
packet the stationary calculation has no high term and has
flat tensor $3^{-3l}T_0$ on the lift. The bounded-length
error of (c) and the free period estimate apply. Iterate with
the elementary bounds for any remaining bounded number of
packets. This gives all the initial estimates.
\end{proof}
\subsection{The first variation of the packet}\label{in:jet}

We use $t_i=b_i^{-1/2}$ as in Section~\ref{S:proof-first}.
In this subsection a product at several places means a product
of separately invariant polynomial marks, or a sum of such products
with its sum of costs. A connected part has one root and carries
all its original places for the growth estimate. The norm before
lifting is the exponential coefficient norm of
Section~\ref{S:proof-first} at that root. A join can use a smaller
exponential rate. There are at most two joins for three places.
Use one common ordering of the spinors and the signs from their
exterior product.

\paragraph{Coordinates.}
For the convention of \eqref{FO:gauge} the full quadratic correction
at a bond $(x,y)$ is
\[
 \beta_\omega(a)_{xy}
 =\tfrac12[\omega(x)+\omega(y),a_{xy}]
  -\tfrac12[\omega(x),\omega(y)] .
\]
Indeed expand $\exp(t\omega(x))\exp(ta_{xy})\exp(-t\omega(y))$
and take its logarithm through degree two before dividing by $t$.
Even at $a=0$ the second commutator can be nonzero.

For a singleton use the coordinate tree based at the mark, for
both the additive potential in \eqref{e:mark-row} and its background.
Use the same tree in the lift. Thus $F_1^{\rm rt}$ is the
restriction to tree coordinates. Returning a pair of polynomials
to general coordinates includes the variation $\delta_x F_0$
of \eqref{FO:root}. Indeed along a path with signed entries $A_l$
one has
\[
 t^{-1}\log\prod_l\exp(tA_l)
 =\sum_l A_l+\tfrac t2\sum_{l<k}[A_l,A_k]+O(t^2),
 \qquad \operatorname{Ad}(\exp(tA))=1+t\ad A+O(t^2).
\]
These are obtained by multiplication through degree two. In a
neighbourhood where $t\sum_l|A_l|$ is small the remainder in the
first formula is bounded by $Ct^2(\sum_l|A_l|)^3$, by the
absolutely convergent series. Changing the tree in the order-one
coefficient of the lift costs just this first variation of the
order-zero part. For an invariant order-zero polynomial the
restriction followed by the linear tree projection is the identity.

\begin{lemma}\label{in:readback}
Cut a singleton at radius $\min(M\log b_i,n_i/32)$ in the tree
representation, retaining complete monomials and their paths.
For fixed sufficiently large $M$ the lift has bounded full norm
with rough part zero. For some $c>0$,
\[
 \left|\mathsf c_i([P]_i)-\mathsf c(P)|_{\mathsf e=t_i}\right|
 \le C(b_i^{-2}+3^{-ci}+e^{-cn_i})\|P\| .
\]
\end{lemma}
\begin{proof}
A loop in the frame with radius $d$ is filled with $C(1+d)^2$
squares. Telescoping the conjugated squares and using a bounded
smooth cutoff of the logarithm bounds each scaled logarithm by
$C(1+d)^2 e^{C\mu_1 d}\mathsf x_x$. Each spin transport has
bounded norm. The same estimate on the tail at radius $l$ applies
to a deleted leg or a change outside radius $l$. Take $\mu_1$
small against the coefficient rate divided by the degree.
The sum of the retained terms thus gives the two tests in
\eqref{e:mark-quiet} and the discarded tail costs
$C(b_i^{-12}+e^{-c n_i})$ after increasing $M$. A different
fixed large multiple of $\log b_i$ in the row cut has the same
property.

In the additive Gaussian integral the tree bonds are zero. Each
other entry is a sum of polynomially many curls with bounded
variances by Lemma~\ref{in:continuum}. A Gaussian tail bound and a
union bound over the box give probability $O_N(b_i^{-N})$
of leaving the logarithm chart or the quiet set, for every $N$.
This persists for every fixed number of Taylor derivatives in
the polynomial backgrounds. Indeed shift the mean in the marginal
density. The logarithmic derivatives of the Gaussian are polynomials
with moments bounded by a polynomial in the box radius. To see this,
extend the shift on the retained tree bonds and the other bonds by
zero outside the box. The energy of this extension is bounded
by $C\ell_0^4$ times the squared maximum of the shift for radius
$\ell_0$, by the bounded rows of $H_i$. Marginalization can only
decrease the squared norm of a shift, by minimizing over extensions.
Spinor shifts are finite polynomial expansions. Hence in the row
integral one can use exactly $P_0+t_iP_1^{\rm rt}$ in tree
coordinates up to an error smaller than any fixed inverse power.
The differences of the free covariances cost $C3^{-ci}$ by
Lemmas~\ref{in:prop} and~\ref{in:continuum}. For the inverse spinor
symbols use the factor $C|p|^{-2}$ from the two inverses, which
is integrable. Each contraction and each tree projection costs
at most a polynomial in the monomial radius, paid by the coefficient
weight. The finite polynomials used for backgrounds may be chosen
by solving for successive lower degrees with the fixed leading
equations. Their coefficients then differ by $O(3^{-ci})$, since
this procedure uses only finitely many Taylor coefficients of
the direct symbols. This proves the bound.
\end{proof}

\subsection{Reproduction of the cubic terms}\label{in:cubic}
Fix a large elementary ratio $r=3^s$ and let $j=i+s$.
On the lift let $B_i[a]$ be the differential at one of
$D_i^\circ$ in the link potential. Denote by $U_i$ the cubic
Taylor term of $\mathcal C_i$. In this subsection these letters
refer to the two vertices, independently of the log difference
of Section~\ref{S:proof-mix}. Write $D_i^0,H_i$ for the free
quadratics. The symbol $\mathsf M_i$ means conditional integration
for the entire free packet with those entering forms. Intermediate
fields are integration variables. Denote by $V_i$ the vertex
$\psi^{\mathsf T}CB_i[a]\psi/2$. A star on a vertex adds all
corresponding pin terms. For the spinor pin put
$Q=\sqrt{27}\mathsf Q(1)$ and
$Q'[a]=\sqrt{27}\,d\mathsf Q(1)[a]$ at each step. Its cubic is
\[
 -3(\chi-Q\psi)^{\mathsf T}C Q'[a]\psi .
\]
This follows by differentiating \eqref{CH:K} at $z=1$.
For a random path take the average of this expression. At zero
all paths give the same zeroth order kernel. The scalar pin cubic
is the third Taylor term of the normalized classical cost.
In particular the subtraction of its minimum is included.
The two pins integrate to one at each input. Differentiation of
the normalized integrals gives mean zero of the combined first
variation at fixed input. In exponential coordinates Haar measure
has no linear term by invariance under inversion.

Use a torus of sides between $A\log b$ and $2A\log b$ in output
units and write the output links as $\exp(b^{-1/2}y)$.
\begin{lemma}\label{in:box}
At $|y|_\infty\le b^{2\delta}$,
the normalized restricted image of a product of lifts of total
degree at most $D_*$ and unit cost is
\begin{equation}\label{in:poly}
 \mathsf M_i P_0+t_i\{\mathsf M_i P_1
 -\mathsf M_i(P_0(U_{i,*}+V_{i,*}))
 +(\mathsf M_iP_0)\mathsf M_i(U_{i,*}+V_{i,*})\}
\end{equation}
up to $C_{A,r} b^{-3/4}$ in the output coefficient sum. In the
negative logarithm with no insertion the first variation is
$\mathsf M_i(U_{i,*}+V_{i,*})$. These estimates hold with
$3\delta(D_*+8)<1/10$ and $A$ sufficiently large. For the
quadratic output coefficient the finite-volume error in returning
to the lift on an inner chart is exponentially small in its margin.
\end{lemma}
\begin{proof}
Work with the tree-fixed link integrals, deleting the gauge volumes
by invariance of Haar measure. Put $t=t_i$ and $H_*=b^{3\delta}$.
The side and every path in it cost at most powers of $1+\log b$,
which we denote here by $L^C$. The quadratic part on the slots
is the full pinned form. In particular no off-diagonal quadratic
term is put in the error. Complete the free spinor squares by a
linear change with mean and independent pairs as in
Lemma~\ref{in:local}. At fixed $r$ this has bounded coefficient
cost per generator by the pinned inverse bounds of
Lemmas~\ref{in:prop} and~\ref{in:continuum}. A substitution in an
interaction of arbitrarily high degree is bounded by its norm at
the entering leg radius. For this use the accumulated noise
in independent pairs from each elementary elimination and the
exit margin, choosing $\kappa$ large for the fixed elementary
lengths. The resulting norm is submultiplicative before integration.
The exterior integration on independent pairs has norm one.

\emph{Cutting the integral.}
Remove the entering scalar at one. By \eqref{in:price} and
Lemma~\ref{in:local}(a) the absolute link cost up to $O_r(L^4)$
in the log is bounded below by
\[
 cb\left(W(X_i)+\sum_{l=i}^{j-1}\sum_e E_e(X_l,X_{l+1,e})\right),
\]
where $E_e$ is the pin energy in (\avn{eq:kernel}) of \cite{Averaging}. Here the
pin normalizers are treated separately. The expression in
parentheses dominates $c_r W(X_l)$ for each intermediate $l$
by Proposition~\avn{ind:falling} of \cite{Averaging}. In a cell tree each internal
link is a product of boundedly many transported faces. A crossing
differs from the corresponding straight word by such products.
All pin words then differ from that word by at most
$C\sqrt{W(X_l)}$. Evaluating the pin function at that word
bounds its minimum by $C W(X_l)$. Thus a crossing differs
from the prescribed coarse bond by at most
$C(\sqrt{W(X_l)}+\sqrt{E_e})$. Iterating down the fixed
packet shows that a link outside the scaled box of radius $H_*$
costs at least $c_r H_*^2$ in the exponent. This also covers
leaving the chart. Only quiet entering links occur on the
restricted support.

The reciprocal pin normalizers cost at most $e^{C_r L^5}$ in
total, by integrating balls of radius $1/b_l$ at the minima.
On the small box each logarithm after removal of its constant
has bounded first and second derivatives uniformly in $b_l$.
Indeed the minimum near coincident words is unique by the
positive Hessian there and compactness outside a neighbourhood.
Translate to it. The energy and both parameter derivatives
vanish to second order in the translated variable. A lower
quadratic bound and the change of variable by $\sqrt{b_l}$
give the differentiated integral bounds and the lower bound
$c b_l^{-g/2}$. Outside the chart there is a fixed energy cost.
The odd factors and the fixed degree readings cost at most
$e^{C_r L^5}$ by coefficient extraction. The free integral
including its scalar factors and its inverse have norm at most
$\exp(C_r(L^5+b^{4\delta}L^4))$. This follows by the uniform
pinned inverse bounds, the Jacobian of scaling and the free
quadratic cost at $y$. Hence the discarded part relative to the
free integral is $O_N(b^{-N})$ for each fixed $N$. On the small
box the mask is one. This argument uses absolute bounds only
after reduction to the logarithmic grid.

\emph{Taylor expansion.}
The classical term has multiplier $t^{-2}$, so its fourth and
higher Taylor remainder is at most $C_r t^2 H_*^4 L^C$.
The requisite fourth derivatives of the classical action follow
from Theorem~\avn{ind:run} and the law bounds of Section~\avn{sec:indJ} of \cite{Averaging}.
The scalar remainder $g_i$ and scalar pin logarithms have zero
linear terms by colour invariance. They cost $C_rt^2 H_*^2 L^C$
after subtraction of constants. The two-leg remainder costs
$C_rt^2(1+H_*^2)L^C$ by Lemma~\ref{in:local}(a) and
\eqref{in:curved} at one. Terms with at least four spinors cost
$C_r t^2L^C$. Here $A$ is large enough that the period errors of
the kernels at one times $L^C$ are $O(b^{-3})$.
Changing $z_l$ to one and changing $b_l/b_i$ to one in a
quadratic costs $C_rt^2(1+H_*^2)L^C$. Changing $t_j$ to $t_i$
in a lift costs $C_rt_i^3$ times its coefficient bound by
Proposition~\ref{P:flow}(iii), or a relative $O_r(t_i^2)$ in a
scaled logarithm.

The first variation of the exponent is bounded by
$C_rt H_*^3 L^C=o(1)$. Exponentiation and expansion of the
readings therefore leave an error at most
\[
 C_r t^2 H_*^{D_*+6} L^C\le C_{A,r} b^{-3/4}.
\]
The variation of each reading in unfixed coordinates is exactly
$P_1$ by \eqref{FO:root}. To remove the box from the polynomial
integrals, the free pinned covariance has bounded diagonal and
the conditional mean is at most $C_r b^{2\delta}L^C$. These
follow by square completion in the cell trees with the inverses
in Lemma~\avn{ind:free} of \cite{Averaging}. Thus the omitted Gaussian tails,
even with any fixed polynomial, are $O_N(b^{-N})$.
The free denominator after this normalization is one. Expansion
of the inverse of $1+O_r(t H_*^3 L^C)$ gives precisely the last
term of \eqref{in:poly}. The log expansion gives the second claim.
A contraction in a single cubic is a linear invariant and vanishes
since there is no invariant adjoint vector. Thus the surviving
terms of the log at first order are just the cubics on the
conditional means. The pinned rows are exponential. A term
changed in passing to the lift has a path from a fixed external
leg to the boundary. Summing with half the path rate proves
the last assertion.
\end{proof}

\begin{lemma}\label{in:vertex}
There are translation invariant vertices $\mathsf U,D'$ with
exponential rows such that in a smaller fixed row rate
\[
 \|U_i-\mathsf U\|+\|B_i-D'\|
 \le C_r(3^{-c_1 i}+b_i^{-c_2}),\qquad c_1,c_2>0 .
\]
They obey \ref{FO:packet}(ii).
\end{lemma}
\begin{proof}
The classical minimum is independent of the gluino. Its cubic
converges at exponential rate in $i$ by Theorem~\avn{ind:run} of
\cite{Averaging}. In taking three derivatives one may first use
the convergence on each tuple from the smooth norm there and
then interpolate with the uniform exponential rows. The third
term of a stationary value is the cubic at the linear minimum.
Indeed the contribution of the quadratic evaluated with one
quadratic displacement is its first variation at that minimum,
hence zero. This gives reproduction of the link cubic.

For the spinor write $M_i$ and $P_i^{\rm lin}$ for the free means
from the final to the entering lattice and define $\mathcal D_i B$
by
\[
 C(\mathcal D_i B)[y]=M_i^{\mathsf T} C B[P_i^{\rm lin}y]M_i .
\]
Let $J_i$ denote the corresponding mean of the spinor pin
vertices, as a two-spinor kernel. We first obtain
\begin{equation}\label{in:vertexrec}
 B_{i+s}=\mathcal D_i B_i+J_i+O_r(b_i^{-c_2}).
\end{equation}
Apply Lemma~\ref{in:box} at $y=0$ and with a single unit link
coordinate. Subtract the two quadratic coefficients and divide
by $t_i$. The left side gives $B_{i+s}$ on this coordinate
up to $O_r(t_i)$ by the second derivative bound and
$t_{i+s}/t_i=1+O_r(t_i^2)$. On the right only the two-spinor
vertex can contribute. The error after division is
$O_{A,r}(b_i^{-1/4})$. All kernels here have exponential rows,
the right side by the pinned estimates at fixed $r$. For a fixed
first spinor retain the second spinor and link within $C_3\log b_i$.
There are $O((1+\log b_i)^8)$ choices. First choose $C_3$ to
give tail $O(b_i^{-1})$ at half rate, then $A>10C_3$ for the
period comparison, then take the row rate small enough that its
weight inside costs at most $b_i^{1/16}$. This proves
\eqref{in:vertexrec} with a positive exponent. In particular
the estimate is on the lift, even if the torus of subsequent
application has small sides.

The noncontracting part of $B_i$ is fixed by gauge invariance.
Let $L(D)$ be the derivative of the return of $D$ along coordinate
paths, reversing the path for the transposed entry. Its row bound
in a smaller rate follows by counting the links of each path.
Gauge covariance says exactly
$B_i[\nabla\omega]=[\ad\omega,D_i^\circ(1)]$.
Subtract $L(D_i^\circ(1))$, writing $A_i$ for the difference.
Then $A_i$ annihilates gradients. One has
$D_i^\circ(1)=D_i^0+O(1/b_i)$ on the lift by \eqref{in:curved}.
Replacing the returned terms by $L(D_i^0)$ therefore costs $O_r(1/b_i)$.
Set
\[
 J_i^0=\mathcal D_i L(D_i^0)+J_i-L(D_{i+s}^0).
\]
It annihilates gradients. Indeed a pure gauge variation conjugates
the input Gaussian and its covariant pins in the fine and coarse
fibres. The changes of fine variable cancel by invariance of
Berezin integration. The remaining variation is the commutator
on the coarse kernel. A choice of interior link gauges in
$P_i^{\rm lin}$ has the same cancellation. The limiting vertices
of this formula exist at rate $C_r3^{-ci}$ by convergence of
the fixed-length quadratic means and the fixed spin transport
rule. Denote the limit of $J_i^0$ by $J^0$ and that of the
linear map on gradient-annihilating kernels by $\mathcal D$.

Here is the contraction, in the norm summing over the second
spinor and the link with the first spinor fixed and an exponential
in the diameter. In an input row of radius $d$, gauge
$P_i^{\rm lin}y$ on coordinate paths from the first spinor.
Each link becomes a sum of at most $C(1+d)^2$ curls. By
Lemma~\avn{ind:free}(b) of \cite{Averaging} each such curl has weighted row
$Cr^{-2}$ about its projected position. The two spin rows cost
$Cr^{-3/2}$ each. With the first coarse spinor fixed, the sum over
its possible fine origins costs at most
$C\sum_u e^{-c|u/r|}\le Cr^4$. The transferred radius costs
$e^{C\mu d/r}$ apart from the exponential path weights, which
have spare rate. Hence
\begin{equation}\label{in:gain}
 \|\mathcal D_i A\|\le C_\mu r^4 r^{-3} r^{-2}\|A\|
 \quad\text{if } A[\nabla\omega]=0 .
\end{equation}
All row rates can be fixed before the large ratio. In the proof
of \eqref{in:vertexrec} use the common exponential bounds on
the external rows, taking the side constant $A$ larger if
necessary. The rate in \eqref{in:gain} need not be the rate
of the error there. If that error was obtained at a smaller rate,
interpolate with the bounded stronger rows, decreasing $c_2$.

Choose $r$ with the factor in \eqref{in:gain} below $1/2$.
The limiting affine map has the unique fixed point
$A_* = \sum_{k\ge0}\mathcal D^k J^0$ there. Comparing
\eqref{in:vertexrec} with this fixed point gives
\[
 \|A_{i+s}-A_*\|\le\tfrac12\|A_i-A_*\|
       +C_r(3^{-ci}+b_i^{-c_2}).
\]
Sum along each residue class, using $b_l\ge b_i$ for $l\le i$.
This proves the claimed bound with $D'=A_*+L(D)$. The same
limit works for every fixed packet by \eqref{in:vertexrec},
or by composing packets of two consecutive lengths.
In particular $D'[\nabla\omega]=[\ad\omega,D]$, with the adjoint
action implicit in \eqref{FO:cov}.

Finally apply \eqref{MX:exact} and take the two-leg part as in
Lemma~\ref{MX:kernel}. At $Y=\exp(t_i a)$ the defect in the
quadratic relation for $D_i^\circ$ is $O(t_i^2)$.
Test a single link and subtract the relation at one. After
division by $t_i$ the remainder is $O(t_i)$, uniformly by
Lemma~\ref{in:local}(a). Take the limit on growing grids,
then in the rows by their exponential bounds. Since $a_i\to1$
this gives exactly the second identity in \eqref{FO:cov} in
the algebra $\mathsf e^2=0$. The transpose symmetry passes by
the same operation. The normalized quotient at this order is
\eqref{FO:T} by \eqref{in:poly}. For the endpoint pins first fix the whole link history.
Write $Q_0+\mathsf e Q_1$ for the product of the scaled spin
averages $Q+\mathsf e Q'$ along it. By \eqref{fw:drift} the
$z_l$ have no first variation in $t_i$. Thus in \eqref{fw:K}
the precision is $2/(1-r^{-1})$ to this order. The spin kernel
at order zero is independent of the intermediate links.
The variation of their law therefore contributes only to the
link pin. Differentiating the spin square and taking the
conditional mean in the quadratic link pins gives
\[
 \mathsf V^{\rm pin}(a,y,\psi,\chi)
 =-\frac{2}{1-r^{-1}}(\chi-Q_0\psi)^{\mathsf T}C
       \E[Q_1\mid a,y]\psi .
\]
The last mean is linear in $a,y$. The spin Gaussian centres
$\chi$ at $Q_0\psi$, proving the asserted vanishing.
\end{proof}

\begin{proposition}\label{in:first}
The comparison in \ref{FO:packet}(iii) holds for singletons and for
products in the convention of Section~\ref{in:jet}. More precisely
expand $\mathsf T$ on a product by the partition formula for its
conditional cumulants, lift each resulting factor and take the
star over the factors of each partition. Use the same partition
formula on the true side. For each connected factor the difference
in full mark norm is at most
\[
 C_r(t_j^{1+\delta_1}+3^{-c_1 j}+e^{-c n_j})\prod_a\|P_a\|,
 \qquad \delta_1,c_1,c>0 .
\]
The constants are uniform over at most three places, with the
prescribed growth kept at each. The row estimate holds for
singletons at the same rate.
\end{proposition}
\begin{proof}
Fix a bound $D_*$ allowing the total degree, the extra letter of a
first variation and the fixed caps. Work first with unit inputs.
Take $\delta$ as in Lemma~\ref{in:box}, then growth larger than
$D_*+4/\delta$ at each place. The bounds with the smaller growth
$D_*+2$ will be used before division by this larger weight.

\emph{Connected polynomials.}
Expand the coefficient of the product of source letters in the
logarithm of the normalized Gaussian integral. Wick graphs survive
only if they connect the readings and, in the differentiated
covariance, the additional vertex. Indeed after disabling all
other pairings a disconnected graph factors on a proper partition,
whose logarithm is additive. An integrated cubic therefore uses
at least one contraction, raising the degree by at most one.
Its location is summed from that contraction by an exponential
row. Each surviving leg follows a mean row. Each contraction
follows a pinned covariance row. At fixed $r$ all these rows
are exponential in output units by the fixed-length inverses
in Lemmas~\ref{in:prop} and~\ref{in:continuum}. The cost of a
tree joining the input places and all new arguments is bounded
by a constant times the sum of these path lengths, the input
radii divided by $r$ and a fixed rounding cost. Split the available
exponential to pay for a tree through the places and for the
radius from the first place. The sums are absolutely convergent
since the degree is fixed. This proves the polynomial bound
$C_r e^{-c T}$ with $T$ the output tree length. For a singleton
the radius of the old monomial enters as $d/r+O(1)$ so its
coefficient rate can be kept unchanged. Path changes in
\eqref{FO:root} cost polynomials in the radius. All outputs
are invariant to first order by the gauge change of variables
in the conditional integral. The same estimates for a difference
of two graphs use one changed row at a time. Thus replacing the
finite-level Gaussian forms and vertices by their limits in
\eqref{in:poly} costs
\[
 C_r(3^{-c_1 i}+t_i b_i^{-c_2})
\]
in a fixed positive coefficient rate, by Lemma~\ref{in:vertex}.
Only the vertex difference uses the factor $t_i$.

\emph{Localizing the comparison.}
Use the regular core and long terms of Lemma~\ref{in:local}(b).
For polynomial lifts the old regions are cores, with enlarged
fixed logarithmic cut if necessary. There is no removed member.
Thus the rough output in units of \eqref{e:mark-rough} is
$O_r(\exp(-\log^5 b/2))$, by the second line of
\eqref{in:removal}. The weighted part with $D>0$ costs $C_r b^{-12}$
before the factor $b^7$, with spare exponential rate for
\eqref{e:mark-quiet}. The remaining core is bounded with the
smaller growth. When some $\mathsf x_a>b^\delta$ this gives a
gain $b^{-2}$ after division by the larger growth. It applies
to the lifted polynomial also, by Lemma~\ref{in:readback}.

Here are the chart and locality constants for the other outputs.
Cut each input polynomial and connected output polynomial at
$M\log b$ as in Lemma~\ref{in:readback}, increasing $M$ for
the smallest of the finitely many coefficient rates. Take $C_L$
large enough to include these cuts in the regular cores. Let
$D_0\log b$ dominate the core read distances, the corresponding
join lengths and the cuts, with $D_0$ large enough that a
polynomial join longer than this costs $O(b^{-12})$. A true
term beyond this length has $D>0$ by (b). Take $A$ large enough for Lemma~\ref{in:box} and so that
$A\log b/100$ exceeds the diameters of the retained cores
with their comparison witnesses. Choose $\mu_1$ so small that
on this ball the additive link bound in a common coordinate
frame is at most $C(1+\log b)^2 b^{3\delta/2}$ if every
$\mathsf x_a\le b^\delta$. These choices are possible because
the condition is $C A\mu_1<\delta/2$. Choose the rate in the core tests
smaller still, with $e^{4\omega D_0\log b}\le b^\delta$.

For a shortest side larger than $A\log b$, use the common
chart to compare with the logarithmic grid, retaining all
the core reads. The output agrees in the inner ball, and in
its coordinate frame can be extended by identity outside it.
All the new faces are quiet by the bound just obtained. At
the places the growth changes by at most a constant if the
extension is made by coordinate folding instead. In fact a
fold has distance to every interior place no greater than
before folding and pulls each face back to a face or the
identity. Use this fold, in the common frame. All the scaled
logs are then at most $b^{2\delta}$. Restrict the spinor
variables to the common reads, keeping the frame signs. The core expressions are identical by the witness bound of
Lemma~\ref{in:local}(b). In comparing just these expressions
one needs no extension of a rough member. The far terms on
either grid have the bound already proved.

On the logarithmic grid at quiet output the logarithmic
coefficient through several groups is the alternating partition
sum of normalized moments. This follows by expanding the finite
logarithm in the source letters. Since the lifts have rough
part zero, each moment uses the product at the repaired links.
Compare the entire product as one regular array by (b).
Its cost and its first two derivatives are bounded by a
fixed power of $b$ by the cutoff, including its logarithmic
support. The difference from the restricted integral is thus
smaller than any inverse power. Equivalently apply the
one-region estimate to the union of the retained reads.
Lemma~\ref{in:box} now gives the cumulant of \eqref{in:poly}
up to $C_{A,r} b^{-3/4}$, with the total degree used for the
whole product in the Taylor estimate. The finitely many
products of first variations in this partition expansion obey
the same squared-cubic bound. The replacement of its main
polynomial by the limiting one has already been estimated in
coefficient norm, hence in lifted norm. For the Taylor error
in the core use twice the value estimate in both locality
tests through $2D_0\log b$. Outside this distance each test
vanishes. The cost $b^\delta$ leaves at least $b^{-2/3}$.
In using these tests one may subtract the finite-level
polynomial first and take the difference of the two polynomial
lifts separately, so no logarithmic loss multiplies the
initial-level error.

If the shortest side $n_j$ is smaller, a tree of length at
least $n_j/2000$ gives $C_r e^{-c n_j}$ directly by
\eqref{e:fl-join} and the polynomial estimate. Otherwise
lift the places to a common ball of radius $n_j/32$. Use
Theorem~\ref{T:insert}(x) from the logarithmic grid to this grid in
the full norm. The input and output polynomial restrictions
differ from the corresponding local lifts only on tails of
radius at least $c n_j$ with cost $C_r e^{-c'n_j}$.
This comparison uses the same cuts and frames on the inner
ball. It introduces no power of $b$ multiplying the finite
period error.

Taking $0<\delta_1<\min(1/3,2c_2)$ proves the claimed estimate.
The row assertion is Lemma~\ref{in:readback}. For a longer fixed
packet compose elementary packets, using the exact partition
formula at every step. A term with an error has bounded further
transport for a fixed number of steps by
Theorem~\ref{T:insert}(vi),(viii). Two first variations cost
$O_r(t_j^2)$ and the replacement of an intermediate $t_l$ by
$t_j$ costs $O_r(t_j^3)$. The conditional means compose by
integration of the normalized pins and reproduction of the
two vertices. This gives the statement with a constant
depending on the packet.

For each partition subtract the two stars one factor at a time.
Use the difference bound on that factor and the polynomial bound
and Lemma~\ref{in:readback} on the others, adding the difference
bound for any true factors. Each input cost occurs once.
Summing over partitions and then products gives \ref{FO:packet}(iii).
\end{proof}

\begin{corollary}\label{in:iteration}
Under the hypotheses of Lemma~\ref{FO:true} the reference mean
of $[P]_i-[\eta]_i$ is
\[
 t_i\mathsf Z^1(P-\eta)
 +O_r\big((1+\|\eta\|)(t_i^{1+\delta_1/2}+3^{-c_1 i})\big).
\]
\end{corollary}
\begin{proof}
By homogeneity take the combined cost at most one.
Use coordinates $(F_0,F_1^{\rm rt})$ at each root, extending the
second coordinate by the linear tree projection. Both entries
are invariant under additive gauges. The pair $(F_0,0)$
represents $F_0+\mathsf e\delta_xF_0$ in general coordinates.
Its lift reads just $F_0$ in the tree gauge. At order zero separate
the scalar from each singleton image as in Lemma~\ref{in:zero}.
The remaining singleton costs at most $Cr^{-3}<1/4$ times the
old cost, for large $r$. A join costs $C_r$ by the connected
polynomial estimate of Proposition~\ref{in:first} and decreases
the number of factors. Keep its polynomial at the first root
for the next step. Keep all its places in the estimate for
the true error. This is legitimate since the lift of the
polynomial at the first root has zero rough part and uses only
that root for growth. Its cost there is bounded by
Lemma~\ref{in:readback}.

On the first-order coordinate alone the diagonal operation is
the same order-zero map. The other operation, from order zero
to order one, uses \eqref{FO:root} at entrance and exit and
the connected variation in \eqref{FO:T}. It has cost $C_r$
and kills the unit. Reserve successively smaller coefficient
rates for two joins and one variation. This pays the fixed
powers of the path lengths in a tree projection, since every
new path stays in the old coordinate box. Between these events
use the singleton estimate at unchanged rate.

In $p$ packets a term still active has at most two joins,
three deletions of a factor for a number and one change of
order. At every other step it contracts by at least a factor
four. Summing over the exceptional times gives active cost
$C_r(1+p)^6 4^{-p}$. The increments of the numbers are
summable with the same tail bound up to a constant. Apply this
to $P-\eta$. Its order-zero mean stays zero. Its first-order
functional stays fixed by Lemma~\ref{FO:S}, so the limiting
number is $\mathsf e\mathsf Z^1(P-\eta)$.

On evaluating the products of lifts, discarding two first
variations costs $C_rt_j^2$ times the entering cost by
submultiplicativity of star cost. Changing $t_j$ in an
extracted number costs $C_rt_j^3$ per packet by
Proposition~\ref{P:flow}(iii). Thus the comparison for
$p=\lceil C\log(1/t_i)\rceil$ follows by summing
Proposition~\ref{in:first} with Lemma~\ref{L:sc-transport}(i),
which transports each error at bounded cost. Indeed the total
entering cost is bounded by the summable tails above. In applying
the comparison one may return to general coordinates at a smaller
fixed rate, keeping the original rate for the next iteration.
The $3^{-c_1 j}$ sum is $O_r(3^{-c_1 i})$ and the other errors
sum to $O_r(p t_i^{1+\delta_1})=O_r(t_i^{1+\delta_1/2})$.
For large $C$ the active tail costs $O_r(t_i^2)$.
The last lift evaluates the limiting number with
$t_{i+ps}=t_i+O_r(p t_i^3)$. Take the reference mean using
\eqref{e:last} with $a=1$.
\end{proof}

\section{The scalar and the restricted history}\label{lo:start}

We use the Wilson classical minima $\mathcal C_i$, the cell trees,
the linear maps $P_i$ and the slot Hessians $L_i$ of
(\avn{ind:freerec}) to~(\avn{ind:dom}), Lemmas \avn{ind:free}, \avn{ind:chartS}, \avn{ind:taylorS}, \avn{ind:forceS}, Proposition \avn{ind:stat}
and Theorem \avn{ind:run} of \cite{Averaging}. We use the classical part of that
recursion. Its pin is (\avn{eq:kernel}) of \cite{Averaging}. The positive kernel on
arbitrary fields is that of Proposition \avn{ind:K} there. We use its
product before averaging the branches. For the cover we use
Lemma~\ref{mk:cut}, with the common auxiliary variables of
Section~\ref{mk:sec}. The comparison of integrals that remains is
Lemma~\ref{lo:cut}. It is proved in Section~\ref{pr:start}.

All local bounds are uniform in the mesh lattice, level, periods,
signs and permitted exterior. They hold on the lift when the
expressions are local limits. A constant $C_R$ can depend on the
fixed packet ratio $R=3^s$. In particular $b_l=b_j+O_R(1)$ within
a packet by \eqref{fw:drift}. Let $c_f\ge1$ bound the absolute
row and column sums of each orthonormal fibre change, including
the conversion from Euclidean to coordinate norms. We use the
unmarked flow at radius $\kappa_f=8c_f^2\kappa$. Use the path signs
on the lift throughout. Use the analytic group mean and the draws of
Section~\ref{fw:rule}, common to the density and its insertions.

\subsection{A single family of masks}\label{lo:masks}

We distinguish the domain of evaluation $K(Y)\le v_0$ from the
domain of the intermediate integrations $K\le v_*$, where $K$
is maximum face chord. We give the version of Lemma~\ref{in:local}
using the latter domain inside the history. The marks at packet
ends still have exactly the domain of \eqref{MX:core}.
The following construction uses a fixed cell tree. One can impose
its tests for all signed permutations of the tree by multiplication.

\begin{lemma}\label{lo:collar}
There are smooth local tests of slot values, the same for all
subdivisions, with the following properties. Multiply them and
restrict both fields to $K\le v_*$. The mask is one near the
trivial history in cell gauges. On its support the hypotheses of
Corollary~\ref{IX:step} hold and the filling at the first level
is the identity. Over $K(Y)\le v_0$ all lower levels have
$K<v_*/2$. After $s_0$ or more steps down they have $K<v_0/4$.
All the tests are one in a fixed slot neighbourhood of the
successive classical minima over such $Y$.
\end{lemma}

\begin{proof}
Use the coordinates $\xi$ of (\avn{ind:smchart}) of \cite{Averaging}, relative to
the parent copy, after clearing the trees. Truncate the deterministic
part of (\avn{ind:smchart}) at a fixed distance $H$ in parent units, calling
the result $m_i(Y)$. Its error is at most $Ce^{-cH}K(Y)$, by
the strip of Lemma \avn{ind:free} there and the strip of faces bounding
a framed link at distance $d$ by $C(1+d)K(Y)$. For each free
link take a smooth function of $|\xi_\nu-m_{i,\nu}|^2/w^2$ equal
to one through $1/4$ and zero from one on, between zero and one.
Extend by zero off the coordinate patch. These tests are invariant
under the residual rotations. Clearing the trees makes them tests
of the original links. All positive order derivatives through
order two in the parent have bounded entries, supported, for a
hit on a test, on its transition annulus.

Write $\widehat K$ for (\avn{ind:dom}) of \cite{Averaging}, including the choices
of trees. We have $K\le\widehat K\le C_1K$. The inverse of the
matrix $\mathsf N_i$ in (\avn{ind:smchart}) has bounded rows by its exponential
series and Lemma \avn{ind:free} there. Thus a passing field is in the full
chart with noise bounded by $C(w+e^{-cH}K(Y))$. Lemma \avn{ind:chartS}(b)
there gives
\[
 \widehat K(X)\le (\vartheta+Ce^{-cH})\widehat K(Y)+Cw,
 \qquad \vartheta=3^{-19/10}.
\]
Choose $H$ so the coefficient is below $1/4$. Take $s_0$ large
enough that $C_1 4^{-s_0}<1/32$, $v_*=8C_1v_0$ and
$w=\alpha v_0$ with $2C\alpha<1/32$, decreasing $\alpha$ also
to fit the chart. Increase $H$ for this $\alpha$.
Take $v_0$ so small that $v_*<\min(\delta_{\rm f},\delta_{\rm t})$
and take the side floor large. Iteration proves
both strict bounds. All slots differ from the copy by $O(v_*)$,
so the three-link products differ from the parent by $O(v_*)$.
This proves the index and filling assertions on decreasing $v_0$.
By Proposition \avn{ind:stat}(e) of \cite{Averaging} the exact classical slot
differs from $m_i$ by at most
$C(e^{-cH}K+\widehat K^2+e^{-cn})$, $n$ the parent shortest
side. The choices give $w/8$ here, increasing $H$ first if
necessary. The same holds in every tree. Iteration gives the
assertion about a neighbourhood, with a uniform tolerance for
deviations from the minimum at the current parent.
\end{proof}

The order for the local estimates is the following. Fix the group,
bare filling, pin and growth data, the free and classical rates and the lower
rates for the local expansions. Use a first length $s_f$ for the
elementary strings of the flow without insertions and for the
collar. Choose $\kappa$, the direction radius, $\alpha,H$, the small
domains and the constants of the flow as in Lemma~\ref{ct:jets}. Take
$l=\lceil D_0\log b\rceil$ for the product comparison, then $C_L$ for
the insertions with $C_L/D_0$ a sufficiently large fixed number, and
the small weights of \eqref{MX:core} at this scale. Then choose the
least length $s_0$ of the packets large for these weights, the
projections and the age of the old price, the remaining long lengths,
and the floors. For the auxiliary repair
of Section~\ref{mk:sec} fix a sufficiently small ratio
$v_{\rm a}/v_0>0$ before $s_0$, taking the auxiliary mesh
after $v_0$. The choices of $s_0$ and $\alpha$ in the
preceding proof can give $K<v_{\rm a}/4$ instead of $v_0/4$
at the entrance to an elementary packet. Use this choice.
Take the incident rate $\mu$ last, below the long rate in
\eqref{fw:long}. Fixed powers of lengths
in the estimates can be paid by reducing a rate before choosing
$C_L$. The floors can depend on the elementary lengths.
In a shorter first packet evaluate the bare polynomial throughout
$K\le v_*$.

\subsection{Strict positivity without a lower bound on the Dirac spectrum}

\begin{lemma}\label{lo:positive}
The body of the restricted density is strictly positive at
$K(Y)\le v_0$ at every finite depth, for every choice of the
positive $z_l$ in \eqref{CH:K}. This holds also for the full density.
\end{lemma}
\begin{proof}
At depth zero the assertion follows from the Wilson weight.
At fixed links, after $j>0$ steps the total pin has mean
$Q\lambda$ with $Q$ the product of $\sqrt{27z_l}\,\mathsf Q_l$, and noise
$dC^{-1}$. Indeed $d_0=0$ and $d_{l+1}=z_l(1+d_l)/3$ by
\eqref{CH:Q} and addition of independent Gaussian covariances,
or by applying \eqref{CH:gauss} to a generating polynomial.
Thus $d=d_j>0$. At zero output spinor the body integrand apart
from positive factors is
\begin{equation}\label{lo:pivot}
 \Pf\big(C(D+d^{-1}Q^*Q)\big)/\Pf C .
\end{equation}
Here $D$ is the initial overlap operator on the filled links.
The matrix in parentheses has Hermitian part
$D^*D/2+d^{-1}Q^*Q$ by Lemma~\ref{CH:L3}. Its nullspace is
$\ker D\cap\ker Q$. The involution in the proof of
Lemma~\ref{QU:density} gives reality also on adding $uI$,
$u\ge0$, since $Q$ is real and commutes with spin. For $u>0$
the Pfaffian never vanishes, and its leading coefficient after
normalization is positive. Continuity proves nonnegativity at zero. This argument holds for every output, also off the quiet set.

We prove strict positivity first on the history of successive
refinements of Lemma~\ref{IX:refine}, whether or not it passes the
slot tests. Write $r=3^j$ and $e$ for the maximum initial face
distance in that history. By \eqref{IX:faces}, $e\le C v_0/r^2$.
On $\ker D$ one has
\begin{equation}\label{lo:grad}
 \sum_\mu\|(T_\mu-1)\psi\|_2^2\le Ce\|\psi\|_2^2 .
\end{equation}
To see this, put $S_\mu=1-T_\mu$,
$B_\mu=S_\mu^*S_\mu/2$ and $A=D_{\rm W}-1$.
Commutators of shifts or their adjoints in different directions
have norm at most $Ce$, by factoring out the two transports and
using \eqref{IX:size}. Expanding $A^*A$ as in \eqref{IX:free}
gives $1+\sum_{\mu<\nu}(B_\mu B_\nu+B_\nu B_\mu)+O(e)$
in operator norm. Indeed the single-direction terms cancel by
$B_\mu^2-2B_\mu=(T_\mu-T_\mu^*)^2/4$, and the mixed spin terms
are commutators. Moving $S_\nu^*$ to the left past $S_\mu$
and ordering the adjoints gives
$B_\mu B_\nu=(S_\mu S_\nu)^*(S_\mu S_\nu)/4+O(e)$.
Hence $|A|\ge1-Ce$. Let $D\psi=0$ and let $U=A|A|^{-1}$ be the
unitary polar factor, so $D=1+U$. Then $U\psi=-\psi$, hence $U^*\psi=-\psi$ and
$A^*\psi=|A|U^*\psi=-|A|\psi$. The real parts of $A$ and $A^*$ agree. This
gives \eqref{lo:grad}.

Trivialize each $r$-cell from its centre by coordinate paths of
the initial field. Every transformed internal link is within
$Cre$ of one by filling a strip. Each individual transport of
$Q$ back to the centre differs in this frame from one by
$Cr^2e$. In fact along one ancestral chain replace each mean
by a coordinate path, at cost $C 9^l e$ at level $l$ since every
coarse face is tiled by $9^l$ initial faces. All the straight
products are exact. The resulting path has length at most $Cr$
on the lift and commutation of its steps uses at most $Cr^2$
faces. Spin signs agree on this lift.
Thus $Q\psi=0$ implies that the norm of the orthogonal projection
onto cell constants in these frames is at most $Cr^2e\|\psi\|_2$.
The common nonzero scalar in $Q$ cancels. The complementary
projection has norm on $\psi$ at most
\[
 Cr\left(\Big(\sum_\mu\|(T_\mu-1)\psi\|_2^2\Big)^{1/2}
            +Cre\|\psi\|_2\right).
\]
Indeed in one coordinate the squared distance to the average is
the sum of squared pair differences divided by twice the length.
Telescope and use Cauchy's inequality, then apply the four
commuting orthogonal averages successively. By \eqref{lo:grad}
the two bounds sum to at most $C(\sqrt{v_0}+v_0)\|\psi\|_2$.
This proves injectivity on the nullspace.

Finally the Pfaffian is real analytic in the links on the open
small-face domain of \eqref{IX:gap} and the group means, using
the identity filling. For the square root, the series
\eqref{IX:series} converges on a complex neighbourhood of each
such real point. The classical history and the refinement history
lie in one component of this domain at fixed $Y$. To join them,
replace the lowest step by refinement, then the next lowest,
continuing with refinements below each step being changed.
At the changing step put both fields in the same cell tree gauge.
Both are within $Cv_0$ of the parent copy on each bond, for the
refinement by its exact straight products and the face bound in
one cell. Interpolate the relative logarithms. All its faces are
$O(v_0)$, and the refinements below obey \eqref{IX:faces} with
this new starting bound. These refinements are continuous by
the logarithm construction in Lemma~\ref{IX:refine}. Tree gauge
changes can be joined by paths since $G$ is connected, extending
the changes constantly to descendants. The entire path lies in
the analytic domain for small $v_0$, independently of $j$.
Consequently \eqref{lo:pivot} cannot vanish on a neighbourhood
of the classical history. There the mask is one, by
Lemma~\ref{lo:collar}, and the link weights are positive. The
integral is strictly positive.
\end{proof}

\subsection{The unmasked contribution to the scalar}\label{lo:full}

\begin{lemma}\label{lo:return}
On the range of Theorem~\ref{fw:main}, its clauses
\ref{fw:l-one} and \ref{fw:l-reg}
give \eqref{in:scalar}, including its error independent of
the strength. With clauses \ref{fw:l-cl} and
\ref{fw:l-lift} the full quadratic satisfies \eqref{in:curved}
with $D_j$ in place of $D_j^\circ$, in the local sum norm
\eqref{MX:norm} including the link reads. At one the bound is
$C/b_j$ against the whole signed free periodization. The part of
degree at least four has norm $C/b_j$ in \eqref{MX:norm} at
$2\kappa$ if the flow norms are used at $\kappa_f$.
\end{lemma}

\begin{proof}
Put $V=|\Lambda_j|$. Then
\[
 V^{-1}\log\{p_j(1)/p_{j-1}(1)\}
     =\epsilon_j(T)-81\epsilon_{j-1}(T).
\]
The preceding field has $81V$ sites on this same history.
Equation~\eqref{fw:eps} gives the asserted return.
At general quiet $Y$ take degree zero of \eqref{fw:reg}
and subtract its value at one. The estimate after
\eqref{fw:regb} applies since the regular domain contains
the quiet domain. No choice of a density representative on
the rough sets enters this calculation.

We explain the change of norms. Group a core term of
\eqref{fw:core} by its root $x$. Restrict its links to the box
of radius $k$ and extend by coordinate folds in the remaining
directions. In a direction already covered keep the entire
circle. A fold fixing an interval of $2k+1$ sites returns
along the complementary arc by unit steps, with steps of length
zero allowed. Use this when the complement is long enough,
and otherwise take the full circle, of length at most $4k+2$.
A square is sent to a square or its inverse up to translation
of the base, or to the identity. Thus a field of maximum
chord $v$ stays in the same domain. In the frame at $x$ keep
only legs within distance $k$, and use the same fixed shortest
coordinate paths for these legs. They read the original links
within the box. The construction is gauge invariant, since a
gauge transformation pulls back by the same map. Compare with
the uncut term by the agreement and leg bounds in
\eqref{fw:core}. The error is at most $Ce^{-ck}$ times its
norm. Telescope successive radii. A difference at radius $k$
reads a box of diameter $C(1+k)$ and at most $C(1+k)^4$
roots of such boxes are incident to one site. This proves
the desired estimate at small exponential rate for $E_j,V_j$.
For $V_j$ the ratio of the two leg radii supplies $2^{-n}$
for degree $n$, allowing its separate supremum and sum in
\eqref{MX:norm}. The same proof for a long term uses its
given block set. Its diameter is at most $C L_j^{\rm f} |U|$ and
there are boundedly many choices of a block within one layer
of a given site. Use \eqref{fw:long} with $\mu$ small enough
that $C\mu<8\omega$.

For $D_j^{\rm cl}-[D_j^0]_Y$ telescope the actual rows at
the first endpoint. The agreement and leg tails in these
rows follow by summing \eqref{fw:core} over $x$, splitting
at distance $k/2$ from that endpoint. For the transport part
use the paths of Section~\ref{S:averaging}, cutting the lifted
displacements also at $k$. More precisely for the comparison
at chord $v$ one can evaluate the \emph{whole difference}
on the folded field, retaining only the endpoints within $k$.
All winding transports then read the folded field, hence use
only the stated box. This gives both $Ce^{-ck}$ for the
successive differences and $Cv$ by \eqref{fw:curved}.
Their minimum is at most $C v^{99/100}e^{-ck/100}$.
For a fixed order of coordinate steps use the path comparison
following \eqref{MX:norm}.
This proves the claim, with no winding loss at one since
\eqref{fw:curved} vanishes there. All arguments use a single
fixed smaller rate.
\end{proof}

For the base of a local expansion one can keep a tree through
the actual reads of \eqref{IX:series}. Choose $k$ as in
Proposition~\ref{mk:initial}, so the row and column sums of
entry suprema of $h^k$ are below $1/4$. In a power $h^{lk+t}$
keep the intermediate indices of the $l$ products of $h^k$.
The read of each factor has fixed radius and successive ends
are at distance at most $2k$. Thus the support is covered by
a walk of length at most $C_k(1+l)$ with fixed margins.
Differentiating twice replaces at most two factors by bounded
ones, at cost $C_k(1+l)^2 4^{-l}$. This proves the exponential
tree estimate also for the two bare rows and scalar of
Proposition~\ref{in:hist}, by joining the walks at the place.

\subsection{Removing histories in one packet on a small grid}\label{lo:direct}

The following comparison uses the \emph{full} entering
density on both sides. It applies in particular to every
first packet in the indicated volume range. It uses the
prices and blocks of Theorem~\ref{fw:main}.

\begin{lemma}\label{lo:discard}
Assume Theorem~\ref{fw:main}. Put $b=b_j$, $N=1+|\Lambda_i|$
and fix $j-i=s>0$. Suppose $N\le b^{1/2}$ and $K(Y)\le v_0$.
Multiply the integrand between $i$ and $j$ by the masks of
Lemma~\ref{lo:collar}. The change in the logarithm at $Y$,
and in the normalized integral with one bounded unit array
at entrance, is at most $C_R e^{-c_R b}$ with two derivatives
at fixed entering links. Use the same bounded array on both
sides. It can depend on the auxiliary draws in \eqref{fw:all},
or on the original filling draw at level zero. For the
logarithm take the real branch on the body. For $s\ge r_0$
as in clause~\ref{fw:l-price} of Theorem~\ref{fw:main},
the full operation on a vacant member of the entering cover
with $q\ge1$ prescribed rough blocks costs at most
$C_R e^{-c_R b_i q}$, with the same derivatives.
Use any fixed output leg radius within the flow bound.
\end{lemma}

\begin{proof}
Use $m_l$ for the positive comparison density of
\eqref{fw:m}. Write $d\mu_Y$ for its conditional probability
on this packet, given the output. At one step the tilt
on the output cancels in this probability. We first show
\begin{equation}\label{lo:badmask}
 \mu_Y\{\text{a slot is outside the inner plateau}\}
       \le C_R N e^{-c_R b}.
\end{equation}
Include a failed intermediate field constraint in this event.
Consider the first failure going downwards. The parent is
in the small domain by the iteration of Lemma~\ref{lo:collar}.
By (B) of Subsection \avn{ind:list} of \cite{Averaging}, applied through
clause~\ref{fw:l-chain} of Theorem~\ref{fw:main} with all
columns free, all slots of this step are within $t_0$ of
their centres in the chart except at probability at most
$C_R N e^{-\zeta b}$. Use the small $t_0$ of Table~\avn{ind:table} there
and a side floor covering the fixed box. We explain how to
pass from this tolerance to the smaller fixed tolerance in
the mask.

For one step $l$ to $l+1$ at such a parent $V$, in the
$t_0$ neighbourhood the integrand of the link probability,
divided by $m_l(1)$ and referred to the free logarithms of
the slots, is
\[
 \exp\{-b_l(\mathcal C_l(X)+\textstyle\sum_e E_e(X,V_e))
                  +O(CN\log b)\}.
\]
Indeed (S2) and (D) of Subsection \avn{ind:list} of \cite{Averaging} give the classical law up to
$O(CN)$ in the logarithm on the half domain, by Lemma \avn{ind:taylorS}
there and the oscillation bound in (D1). The terms from
the normalized pins and Haar Jacobians cost $CN\log b$ by
Lemma \avn{ind:pins} and Proposition \avn{ind:K} there. We use the chart
only for a single step here. Its small neighbourhood lies
in the half domain by Lemma \avn{ind:chartS}(b) there, since the parent
is $O(v_0)$, and $t_0$ is small compared with the chart
radius. The centre of the smooth cost differs from the
classical centre by $O(1/b_l)$ per slot. To see this subtract the two
stationary equations in Proposition \avn{ind:stat} there, use the
bounded first derivative of the remainder divided by $b_l$
and sum the inverse series with ratio below $1/2$.

In this neighbourhood the classical loss above the minimum
is at least $c$ times the squared Euclidean distance from
the classical centre. This is the single-step Hessian
argument of \eqref{lo:convex} below. Hence a failed inner
plateau costs a fixed positive amount since at the minimum the
test argument in length is at most $w/8$, while failure
requires at least $w/2$. If several trees are used, changing
the tree is Lipschitz in maximum norm with a uniform
constant, since the cell has bounded size. To bound the
normalizing integral below, integrate within $b_l^{-1/2}$
in every slot about the classical centre. The cost in the
logarithm is at most $CN\log b$ beyond the minimum by
the upper Hessian bound and the volume of this box.
The failure probability inside the chart is therefore at
most $\exp(CN\log b-c b_l)$. The assertion follows by
successive conditioning. A field constraint cannot fail
first while the slot tests pass.

We need the cost of replacing the positive density by the
spin integral. In the preceding one-step comparison the
integral in the $t_0$ neighbourhood has at least half the
mass by (B). At $V=1$ its minimum cost is zero. Consequently
\[
 |\log(m_j(1)/m_i(1))|\le C_R N\log b .
\]
For the lower bound it suffices again to use the small box.
At both ends (S2),(D) compare the regular values of $m_l$
to $m_l(1)e^{-b_l\mathcal C_l}$ within $e^{\pm CN}$.

The bound needed at entrance, also at arbitrary
links $X$, is
\begin{equation}\label{lo:absolute}
 |P_i(X,\cdot)|_{\rm abs}\le
 p_i(1)e^{C_R N\log^5 b}\,m_i(X)/m_i(1).
\end{equation}
Here take absolute coefficient sums at fixed radius, even
summing absolute products in \eqref{fw:all}. The same
majorant applies with a unit price-divided coefficient put
in the vacancy, retaining its event. Indeed at the repair
use \eqref{fw:reg} and the regular comparison for $m_i$.
All terms beyond the classical exponent cost $CN$ by
\eqref{fw:regb}. For each partition of the exact clusters
among members drop disjointness in the bound and apply
\eqref{fw:Bb} to each group. In a vacant group keep the
product of its prices once. There are at most $N^N$
partitions and at most $2^{C N}$ choices of a specified
support. Use \eqref{fw:comp} for the resulting single
product of all prices. At level zero one can estimate the
filled overlap exponential directly by $e^{C N}$ from
\eqref{IX:series}. This permits the original draw in the
array.

The other spin kernels and contraction of all interior legs
cost $e^{C_R N}$ by their fixed range and the normalization
of \eqref{CH:K}. The omitted scalar tilts cost the same
by \eqref{fw:drift}. Multiply the result by the inverse
of $P_j(Y,\cdot)$ using \eqref{fw:reg}. Its absolute norm
is at most $p_j(1)^{-1}e^{b_j\mathcal C_j(Y)+CN}$.
By \eqref{fw:eps}, $|\log(p_j(1)/p_i(1))|\le C_R N\log b$.
The classical cost at $Y$ cancels the one in $m_j(Y)$.
Thus the normalized absolute integral on any event $A$
costs at most
\begin{equation}\label{lo:vol}
 \exp(C_R N\log^5 b)\,\mu_Y(A).
\end{equation}
The bound also holds for the sum of coefficient suprema
with the supremum of the probability on the right, since
there are at most $e^{C_RN}$ coefficients.

Take both derivatives in the original Haar variables.
Only the last pins, tests and normalizing factors can be
hit. Proposition \avn{ind:K} of \cite{Averaging} costs a polynomial in
$b,N$, and a hit on a test uses its closed annulus.
The latter event is included in \eqref{lo:badmask}.
Derivatives of the inverse at $Y$ cost a further polynomial
by \eqref{fw:reg} and (S1). Thus for the masked integral
divided by the full one the difference from one and its
two derivatives cost $C_R e^{-c_R b}$. Take its logarithm
and inverse by the convergent series. For an inserted
quotient, the undifferentiated and differentiated full
numerators divided by the full denominator may cost
\eqref{lo:vol} with probability one. This still leaves
a fixed exponential in $b$ on using the inverse difference.

Finally select one rough place per prescribed block and
a separated sublist of at least $c_R q$ places. Such a
sublist exists by greedy deletion since only boundedly many
blocks meet a ball of the fixed separation radius. Use
clause~\ref{fw:l-price}(c) of Theorem~\ref{fw:main}
in \eqref{lo:vol}. There are at most $N^q$ choices of
the places. The factor $e^{C_RN\log^5 b}$ and this count
are absorbed by reducing the exponent. This proves the
last assertion.
\end{proof}

\subsection{The two stationary kernels and the scalar normalization}\label{lo:kernels}

Use a step from $l$ to $l+1$. Write $q_l=P_l^\circ(\,\cdot\,,0)$
and write the restricted negative logarithm, modulo a number, as
\[
 b_l\mathcal C_l+g_l+
 \tfrac12\lambda^{\mathsf T}CD_l^\circ\lambda+v_l^\circ ,
 \qquad g_l(1)=0.
\]
Here $g_l$ is the scalar remainder for the restricted law.
The logarithm exists by Lemma~\ref{lo:positive}. Write $\mathcal D_l$
for $D_l^\circ$ in cell frames before returning to a root. The
following bounds on coefficients will be used as hypotheses in
the estimates of integrals. They refer to a neighbourhood of the
fields where the coefficients are evaluated. For a short start
at zero use the whole small chart.
\begin{equation}\label{lo:coeff}
\begin{gathered}
 |g_l|\le C|\Lambda_l|,\qquad
 \|\partial^{1,2}g_l\|_{\rm row}\le C,\qquad
 \|\partial^{0,1,2}\mathcal D_l\|_{\rm row}\le C,\qquad
 \|\partial^{0,1,2}v_l^\circ\|_{2\kappa,\rm loc}\le C/b_l,\\
 \|\mathcal D_l(1)-D_l^0\|_{\rm row}\le C/b_l,\qquad
 |z_l-1|\le C/b_l .
\end{gathered}
\end{equation}
The superscripts list the orders. For the stationary
calculation take also a smooth matrix $\mathcal D_l^{\rm s}$
with the same bounds and a bounded third derivative row.
Require its difference from $\mathcal D_l$ through order
two to have rows at most $C/b_l$. In applications it is
$D_l^{\rm cl}$, and at zero both matrices are the bare one.
Use exponential rows as in
Section~\ref{in:strengthening}, with agreement at the same rate
in a common chart through order two. At degree zero use rooted
summands for the undifferentiated scalar. The local norm uses
absolute sums incident to a site including the differentiated
bonds. Use common lifted expressions at one. The agreement bound
for order zero and one of the spin matrix can be taken with a
constant independent of the final small radius. At level zero
these bounds on the action follow from \eqref{IX:series}.
Indeed a product of $k$ powers has range $2k$ and norm at
most $(99/100)^k$. A fixed number $a$ of derivatives costs
$C_a(1+k)^a$ and loses at most $a$ powers. The possible indices
of these derivatives and of the ends of the row cost another
polynomial. Terms failing to agree at distance $d$ have
$2k+1\ge d$. The minimum at level zero is $W/2$.

\begin{lemma}\label{lo:section}
Use \eqref{lo:coeff} at entrance to a packet $i$ to $j$,
and the bound on $z$ throughout. Take the successive classical
minima starting at $Y$, with $\mathcal C_l$ at each step.
Use the quadratic $\mathcal D_i^{\rm s}$ there and all the actual
spin pins. The resulting bottom field $X$, spin mean $M$ and
covariance $K$ obey the section, derivative, agreement and exit
bounds of Lemma~\ref{in:local}\textup{(c)}. In the bare short
case the field belongs to $K(X)<v_*/2$.
\end{lemma}

\begin{proof}
The successive classical sections are those of Proposition
\avn{ind:stat}(e) of \cite{Averaging}. Their composition is stationary for
\begin{equation}\label{lo:class}
 \mathcal C_i(X_i)+\sum_{l=i}^{j-1}\sum_e E_e(X_l,X_{l+1,e}),
 \qquad X_j=Y .
\end{equation}
Indeed minimization in the first field gives $\mathcal C_{i+1}$
by Theorem \avn{ind:run} there. Differentiation of the minimum has no
contribution from the stationary variable. The identity maps
to the identity by uniqueness and colour covariance.
Differentiating there gives $P_i\cdots P_{j-1}$ by (\avn{ind:freerec}).
Lemma~\ref{lo:collar} gives the strict face estimates.

Here are details of the rates. In one step the first three
derivatives of the section have exponential rows, by Lemma \avn{ind:chartS}
and Proposition \avn{ind:stat} of \cite{Averaging} at zero fluctuation. For
agreement of the first derivative, differentiate the stationary
equation $z_*=-\mathsf B(Y,z_*)$ of that proposition. Terms of
its inverse series use rows of norm below $1/2$ at a fixed rate.
On a common inner ball the difference of either partial derivative
of $\mathsf B$ is exponentially small in the margin. This follows
by the force and Hessian estimates of Lemma \avn{ind:forceS} there, the
differentiated path series in (\avn{ind:smchart}) and part (d) of that
proposition at zero fluctuation. In applying the Hessian estimate
one may splice the two inner images to agree exactly on half the
ball. The edit is $O(e^{-cd})$ at margin $d$, by the value
estimate there. The third derivative rows bound the cost. Use
the interior of the larger classical domain for the splice.
Bound small margins by the row bound. The inverse identity
$A^{-1}-B^{-1}=A^{-1}(B-A)B^{-1}$ then gives the assertion.
All these arguments apply to the smooth chart near one as well.

In a product of steps a path with displacements $d_l$ in the
successive parent units has displacement at most
$\sum_l3^{l+1-j}(d_l+C)$ in final units. Charge the same weight
to a path to a disagreement. More explicitly, for unequal parent
arguments on a ball, add to the agreement error the convolution
of their bond differences with $Ce^{-cd}$, by interpolating
the small edits in the larger chart. Large edits can be taken
as the first disagreement, since a fixed positive threshold
times the exponential bounds its cost with a fixed constant.
The same argument for differentiated kernels uses one further
row. Iteration, summing from the last changed argument, costs
at most $C^s$ for values and first derivatives, increasing $C$
to cover a choice of level, at a fixed smaller rate. For the
derivative of a product there are at most $s$ choices of a
changed row. Each uses at most two chains of $s$ bounded rows.
This gives $CR^B$ with $B$ fixed. Two or three derivatives cost
$C_R$. The weights for the union of a fixed number of paths
are obtained by decreasing the rate by their number. The choices
of rates here precede $s_0$.

For the spinors compose the pins as in Lemma~\ref{lo:positive}
starting at $d_i=0$. At the stationary fields put
\begin{equation}\label{lo:schur}
 A=\mathcal D_i^{\rm s}(X)+d_j^{-1}Q^*Q,\qquad
 M=A^{-1}Q^*/d_j,\quad K=A^{-1}C^{-1},\quad
 D'=d_j^{-1}(1-QM).
\end{equation}
The last spin variable has been called $\lambda$ in
\eqref{in:stationary}. Translation of the bottom spinor by
$M\lambda$ completes the square, since $CA$ is skew and $Q$
commutes with $C$. This gives exactly the mean, noise and output
precision displayed. Here $K$ as a matrix denotes spin covariance.

At flat links and $z_l=1$ replace $\mathcal D_i^{\rm s}$ by $D_i^0$.
For one step the inverse of $A$ has uniformly bounded exponential
rows. On a momentum fibre the Hermitian part is
$D_i^{0*}D_i^0/2+3Q^*Q$. Its kernel is zero by
Lemma~\ref{in:prop}. The same argument holds for the limiting
symbol, whose only zero is at the origin by the inverse formula
with contact $1/2$. Compactness and strip convergence give a
uniform lower bound and then a strip of invertibility, by the
resolvent identity. For a string, conditional elimination gives
the product of the means and the sum of the noise covariances
transported by the preceding means on the left and their
transposes on the right. This follows by successive independent
Gaussian translations, also at momentum zero. Thus the inverse
has rows at most $C^s$ at a fixed rate in output units, by the
same path estimate. The product mean has the sharper estimate
of Lemma~\ref{in:prop}. The direct matrix $A$ also has rows
bounded by $CR^B$, by \eqref{CH:Q}. Both row and column estimates
hold, either by transposition with $C$ or by the formulas for
the translations. On finite grids put the signs on all paths.

To compare on curved fields, transport the flat inverse on the
bottom grid along coordinate paths for each lifted displacement,
and call it $J$. Then
\[
 \|A J-1\|_{\rm row}+\|J A-1\|_{\rm row}=o(1)
\]
at a smaller fixed rate, as $v_0$ decreases and both floors
increase at fixed $R$. Indeed tails of the two factors outside
any fixed ball are uniformly small. In a larger ball trivialize
on coordinate paths. The links in the inner calculation tend
to one, including the links defining $Q$ on the higher grids
by Lemma~\ref{lo:collar}. Equivalently use the copies down the
cells and clear the internal trees, which also keeps the parent
links small on fixed balls. Extend the inner links by one.
The agreement estimate in \eqref{lo:coeff}, followed by the
first derivative bound along the logarithmic interpolation,
compares with one. One may use a fixed larger regular chart
for this argument, or first take the ball fixed and fold the
interior field as in \eqref{in:fold} using the strict face
margin. The two paths of a matrix product and the direct path
differ on this ball by $O_R(v_0)$ with a constant depending on
the ball. Taking its radius large first proves the claim.
The series $J\sum_{m\ge0}(1-AJ)^m$ now gives inverse rows at
most $CR^B$. At one the resolvent identity gives error
$C_R/b$ relative to the periodized free result. Dropping
displacements winding out of a central chart adds
$C_Re^{-cn_j}$.

Differentiate \eqref{lo:schur}, using
$(A^{-1})'=-A^{-1}A'A^{-1}$. For agreement on different grids
compare inverse rows by applying the second matrix to the
first inverse column cut to the common ball. The residual at
its centre is bounded by the common row difference. At its
boundary the column has the exponential tail. More precisely
split the column and the multiplying inverse at one third of
the margin. A long factor pays that distance, and otherwise
the matrix difference has at least one third of the margin.
This proves exponential agreement, including one derivative by
the displayed identity. The bounded factors in the value
estimate are products of a fixed number of $CR^B$ bounds.
In all these estimates take a spare part of the row exponent
for the arguments still summed. At small curvature the mean
has the transported flat bound plus an arbitrarily small
error at fixed $R$ by the same comparison. A change to root
frames costs at most a fixed factor per undifferentiated end
in coefficient norm and a polynomial in path length for two
derivatives, by the product rule and orthogonality. More precisely
one can compare in Euclidean fibre norms before the fixed
conversion to coordinate sums.

With $\E\zeta_a\bar\zeta_b=\delta_{ab}$ use independent pairs
and $\xi=\zeta-K\bar\zeta/2$. Anticommutation gives
$\E\xi_a\xi_b=(K_{ab}-K_{ba})/2$. Expanding products gives the
Gaussian rule since only matched pairs survive. Thus at noise
radius one the exit costs at most $1+\|K\|_{\rm row}/2$ per
generator. Increase $\kappa$ for the finitely many lengths to
put this below $\kappa/4$. For elementary lengths the mean
costs less than $\kappa/4$ including the output radius by taking
$s_0$ large in Lemma~\ref{in:prop}. This leaves a strict margin
under small changes of the links. In a shorter first packet
only a bounded number of input legs is used.
\end{proof}

\subsection{One scalar per site}\label{lo:vac}

For a step $i$ to $i+1$ put $V=|\Lambda_{i+1}|$ and write
$j_G(0)$ for the density of normalized Haar measure in orthonormal
exponential coordinates at zero. Let $p_e(1)$ be the logarithm
of $(b_i/2\pi)^{g/2}\int e^{-b_i E_e(1,v)}\,dv$.
Write $A_i^0=D_i^0+3Q_0^*Q_0$ with $Q_0=\sqrt{27}\mathsf Q(1)$,
including the signs. Define
\begin{equation}\label{lo:factor}
 \mathfrak f_{i,T}=
 \left[(2\pi/b_i)^{120g} j_G(0)^{244}
           e^{-4p_e(1)}(z_i/3)^{2g}\right]^V
 (\det L_i)^{-1/2}\exp\{\tfrac12\Tr\log A_i^0\}.
\end{equation}
Here the real Hessian includes colour. Use one fixed choice
of trees. The period and spin signs are denoted together by $T$.

\begin{lemma}\label{lo:flat}
The factor \eqref{lo:factor} is the integral at one of the
quadratic terms with the free entering precision, the Haar
densities and pin normalizers at one, and zero output spinor.
There are real $f_i$ independent of $T$ such that
\[
 |V^{-1}\log\mathfrak f_{i,T}-f_i|\le Ce^{-c n_{i+1}} .
\]
\end{lemma}
\begin{proof}
Clearing one tree removes $80$ of the $324$ bonds per cell.
At each leaf this is Haar translation and integration of a
gauge of mass one. Each of the remaining $244$ bonds gives
$j_G(0)(2\pi/b_i)^{g/2}$, with the determinant of the slot
form still to be taken. The four pin normalizers remove four
Gaussian powers. For the spin pin, translation to zero and
extraction of the top coefficient give
$\int e^{-3\eta^{\mathsf T}C\eta/(2z_i)}d\eta=(3/z_i)^{2g}$
per output site. Its normalizer is the reciprocal. The factor
$z_i$ cancels in the precision added at zero output, leaving
$3Q_0^*Q_0$. Its sum with $D_i^0$ has strictly positive
Hermitian part by the one-step argument in Lemma~\ref{lo:section}.
The normalized Pfaffian is positive by the argument for
\eqref{lo:pivot}, so equals the displayed square root. The
trace of the principal logarithm is real by
$\gamma_5$-hermiticity.

In cell coordinates both matrices in the determinants are
translation invariant. Their symbols are uniformly bounded
and strictly accretive on a common smaller strip, by Lemma \avn{ind:free}
of \cite{Averaging} and the one-step bounds just proved. The trace
logarithms are analytic and bounded there, as follows by using
a contour in the right half-plane enclosing their numerical
ranges. Replace each momentum average by the normalized integral
over the real zone to define $f_i$. The surviving nonconstant
Fourier coefficients of an average have indices $(k_\mu n_{i+1,\mu})$
with $k\ne0$. A spin sign adds only a phase. Shifting contours
bounds their sum by $Ce^{-c n_{i+1}}$. All powers of $b_i$
in the elementary normalization are common to the grids.
\end{proof}

\subsection{Keeping a measurable read fixed}\label{lo:freeze}

We give the derivative estimate used with the local products
below. The test on a product will be an absolute integral of
undifferentiated majorants. In particular a price that occurs
in it is evaluated under the integral.

At the last step in original Haar variables a pin for a fixed
branch contributes
\[
 k_e(Y_e\mid X)=
 e^{-b_{j-1} f_e(X,Y_e)}
       \bigg/\int e^{-b_{j-1} f_e(X,v)}\,dv .
\]
By Lemma \avn{ind:pins} of \cite{Averaging}, at fixed $X$ its first two
derivatives in the last link are bounded by $C b^a k_e$,
$a=1,2$. This also follows by differentiating the numerator.
Branch probabilities use only $X$. For an absolute bound
the same branch can be retained before averaging. By
Lemma~\ref{lo:collar} the derivatives of a mask factor use
the indicator of its transition region in place of that factor.
Both estimates apply at fixed physical links, even with a
measurable event in all earlier variables. We give the change
of variables when a real product measure has already been put
into the integral.

Take independent Euclidean slots $z_\nu$ of bounded dimensions
with densities
\begin{equation}\label{lo:cutgauss}
 d\pi_\nu=c_\nu e^{-|z_\nu|^2/2}
              \phi(z_\nu/T)\,dz_\nu,\qquad T=b^{1/32}.
\end{equation}
Here $\phi$ is a smooth radial cutoff, one on the unit ball
and zero off the ball of radius two, with $0\le\phi\le1$,
and $c_\nu$ normalizes the density. Define the positive measure
$\pi_\nu^+$ by adding to the density
$c_\nu e^{-|z_\nu|^2/2}\one_{\{T\le|z_\nu|\le2T\}}$.
Its mass is at most $1+C e^{-T^2/4}$ by a Gaussian tail bound.
Densities and their first two ordinary derivatives in $z_\nu$
are bounded by this enlarged density times $C(1+T)^2$.
The enlargement can be used just at the hit slots.

In the tree gauges write the actual good slots in a product as
\begin{equation}\label{lo:real}
 x_\nu=\exp\big(b^{-1/2}(Bz)_\nu\big)d_\nu(Y).
\end{equation}
Here $B=B(Y)$ is a real matrix that is triangular by levels, with
symmetric diagonal blocks, $c_R I\le B_{aa}\le C_R I$. Its absolute
row and column sums and those of the first two derivatives
in unit directions are bounded by $C_R$. A symmetric positive
matrix is the case of one block. The group elements
$d_\nu$ have the same derivative bounds. A fixed smooth chart
of a slot of several bonds works as well. Bad slots can instead
be independent physical Haar variables. Keep separate all Haar
gauge and filling variables. A smooth factor of an integrand
can use $x,Y,z$ as distinct arguments. When it is differentiated
with $x$ fixed, $Y,z$ are its remaining arguments. Measurable
factors are functions only of $x$ and of the other independent
variables, apart from $z$. For instance keep the original
link variables specifying a repair, not the new links as
additional integration variables.

\begin{lemma}\label{lo:hits}
Suppose a product reads the physical slots $I$ and a list $J$
of independent slots including $I$ and all columns of $B$
used in \eqref{lo:real} on $I$. Suppose all its output reads
are included, with a total of at most $m$ scalar coordinates,
including the slots and the other variables it uses.
Keep all $x_I$ fixed. For derivatives through order two of the
integral use the same absolute integral with $\pi^+$ on $J$,
and a sum of majorants of the smooth integrand and its partial
derivatives through order two in $Y,z$ at fixed $x$.
A multiplicative allowance $C_R b^6(1+m)^{12}$ suffices.
The assertion applies coefficient by coefficient and after
pairing with an arbitrary bounded measurable array on the
held variables. It requires local domination for the indicated
integrals in the changed coordinates. On a finite product
bounded smooth factors with bounded derivatives and bounded
measurable factors suffice.
\end{lemma}
\begin{proof}
Make the change to $x_I,z_{J\setminus I}$. The inverse and the
Jacobian against Haar measure are
\begin{align*}
 z_I&=B_{II}^{-1}\big(\sqrt b\,u_I-
                 B_{I,J\setminus I}z_{J\setminus I}\big),
 &u_\nu&=\log(x_\nu d_\nu^{-1}),\\
 J_I&=b^{\dim(z_I)/2}(\det B_{II})^{-1}
             \prod_{\nu\in I}j_G(u_\nu)^{-1}.
\end{align*}
The logarithms are in a fixed interior ball since
$|u_\nu|\le 2C_R T/\sqrt b$. The diagonal blocks of the
principal matrix have the same lower floor by extension by zero.
Solve in the order of the levels. Each right side costs at most the
norm of the data plus $C_R$ times the sum of the previous solutions.
The number of levels is bounded at fixed $R$. So
$\|B_{II}^{-1}\|\le C_R$ for every $I$, and the determinant is positive. Differentiating
$B_{II}z_I=\sqrt b\,u_I-B_{I,J\setminus I}z_{J\setminus I}$
twice gives bounds $C_R\sqrt b(1+m)^2$ on both derivatives
in Euclidean norm, using $|z|_\infty\le2T$ on the support.
The logarithmic Jacobian derivatives cost $C_R(1+m)^2$ by
$\partial\log\det A=\Tr(A^{-1}\partial A)$ and
$\partial A^{-1}=-A^{-1}(\partial A)A^{-1}$.
Extend the density by zero beyond the coordinate patch. The
cutoffs and their first two derivatives vanish at their outer
walls. Thus differentiation under the integral acts at fixed
$x_I$, including on the density and Jacobian just computed.
For two hits there are at most $(2+2m)^2$ terms from picking
slots and Jacobian factors, with the partial derivatives of
the integrand counted in their sum. The displayed allowance
bounds all products by \eqref{lo:cutgauss}. Return to $z$
in each absolute integral. This proves the assertion including
the case of the entire torus in $I$.
\end{proof}

In particular, if a majorant contains a factor $\prod g_Z(x)$,
Lemma~\ref{lo:hits} integrates exactly this product once.
Cauchy's inequality between the price and the differentiated
density would require an estimate on its square. The matrix
in the change of variables refers to the whole read of the
term. Only the locations where a slot was actually changed
need appear in its price.

\subsection{Two derivatives on a finite grid}\label{lo:finite}

We prove the stationary comparison first on tori with a
polynomial bound on the number of slots. The torus can grow faster than any power of $\log b$.
This also covers an entering tree that is too long for
a fixed number of blocks.

Use the notation of \eqref{lo:coeff} and the smooth matrix
$\mathcal D_i^{\rm s}$ of Lemma~\ref{lo:section}. Its third
derivative will be used only to estimate the variation of
its second derivative.
For a polynomial depending on parameters use
\[
 |f|_{a,*}=\sum_I a^{|I|}\sup |f_I| .
\]
The supremum is over the specified parameters and may include
the unit directions. For the higher term in \eqref{lo:coeff}
it suffices in the next lemma that on the finite grids in question
the sums over all sites and derivatives through order two in this
stronger convention be at most $C_R N^2/b$, at leg radius
$2\kappa$. In the link derivatives sum over individual bonds.
Here $N=1+|\Lambda_i|$.

\begin{lemma}\label{lo:small}
Put $\delta_*=10^{-5}$. Assume the preceding bounds,
including \eqref{lo:coeff} with the indicated smooth part.
For $N\le b^{\delta_*}$ the normalized restricted integral
on the entire grid has the comparison \eqref{in:stationary}
through order two in unit directions, with the displaced
Hessian there. Its error in the sum of coefficient suprema is
at most
\begin{equation}\label{lo:smallerror}
 C_R N^{100} b^{-1/3} U(F) .
\end{equation}
The displaced probability can be chosen common to all
coefficients and directions. Its displacements in the root
frames are at most $C_R N^4 b^{-1/2+1/32}$. On measurable
arrays of pointwise coefficient norm at most one the value of
the operation has pointwise coefficient norm at most $C_R$.
For short initial packets use the bare reading of bounded degree
in the derivative estimate, and allow $e^{C_R N}$ for the last
value bound.
\end{lemma}

\begin{proof}
We give the details since a weak convergence assertion about the
slots does not give an estimate on this class of readings.

\emph{The link coordinates.}
Clear the cell trees from the bottom up. A gauge fixed at the
centres at one level acts trivially above it. Lift later gauges
constantly to descendants. The Haar factors of the eliminated
gauges have mass one, as in Lemma~\ref{lo:flat}, and their
adjoint actions have determinant one in the odd integral.
Use the logarithms of the slots relative to each successive
copy. The change is triangular and the only Haar densities
are $j_G$ of these logarithms. In this paragraph write $v$ for
their joint list, $v_{\rm c}=v_{\rm c}(Y)$ for its classical
stationary value, and $\mathcal E$ for \eqref{lo:class}.

On the mask support all slot logarithms have size at most
$C_Rv_0$. The straight segments from the stationary list in
these coordinates stay in the larger classical charts, by
the bounded number of levels and the bound on the chord of
a product. On these segments
\begin{equation}\label{lo:convex}
 c_R I\le\mathcal E_{vv}\le C_R I,\qquad
 \mathcal E(v,Y)-\mathcal E(v_{\rm c},Y)\ge c_R|v-v_{\rm c}|_2^2 .
\end{equation}
Here is one verification of the uniform lower bound. At the
stationary list complete squares in the second differential,
at the lowest level first. The diagonal blocks are the Hessians
in the single-step slots. Eliminating a block gives the Hessian
of the next minimum by implicit differentiation. Each block
has a fixed positive floor by (\avn{ind:freeid}), Lemma \avn{ind:chartS} and Proposition
\avn{ind:stat}(a),(e) of \cite{Averaging}. In the noise variables at the
critical point it is $1+\mathsf B_z$ with
$\|\mathsf B_z\|<1/2$, and the change and its inverse are
bounded. The changes in the square completion subtract the
derivative of each minimum on the varying parent. They and
their inverses have bounded operator norms by the row and column
bounds and fixed depth. This proves the floor at the centre.
The third derivative sums of the classical law in Section \avn{sec:indJ}
of \cite{Averaging} and the bounded range of the coordinate changes
give a perturbation at most $C_R v_0$ in row and column norms
along the segments. Decrease $v_0$. The second assertion follows
by integration. The same argument bounds the derivatives of
$\mathcal E$ through order five with one argument fixed, since
the pins have bounded derivatives in the small chart.

Write $H=\mathcal E_{vv}(v_{\rm c},Y)$ and set
\begin{equation}\label{lo:move}
 v=v_{\rm c}+b^{-1/2}H^{-1/2}u,\qquad T=b^{1/32}.
\end{equation}
Retain a smooth cutoff $0\le\varphi\le1$ in $|u|_2/T$, equal
to one through one and zero from two on. The real square root
and its inverse have bounded operator norms with two derivatives
along bounded output directions. For example integrate
$(H+t)^{-1}t^{-1/2}/\pi$ from zero to infinity for $H^{-1/2}$.
Each derivative inserts a bounded derivative of $H$ between
resolvents of norm at most $(c_R+t)^{-1}$. The bounds on $H$
follow from the last paragraph and Lemma~\ref{lo:section}.
The change \eqref{lo:move} stays inside the plateau of every
mask on the retained ball. In the coordinates at the root write
$Z_u$ for the bottom links, $Z_0=X$. They and the intermediate
links differ from their stationary values through two derivatives
by at most
\begin{equation}\label{lo:zchange}
 C_R N^4 b^{-1/2}(1+|u|_2)
\end{equation}
per bond. Indeed before changes of frame use the bounded
first two derivatives in \eqref{lo:move} and the smooth exponential
and copy, with $C_R$ ancestors. A frame path has length at most
$C N$. Telescoping the path, with two product rules, costs at most
$C_R N^3$ times the maximum difference of the three jets.
This argument applies also when the unit directions are given
in the output frame. Directions and tangent comparisons can be
taken by left translation, using ordered derivatives. In two
parameters use successively left translated curves, keeping
their order in the product rule.

\emph{Removal of the tail.}
Take out the scalar at the stationary list, including the Haar
and pin factors, and $(2\pi/b)^{\dim(v)/2}(\det H)^{-1/2}$.
Also take out the normalized Gaussian body and external spin
exponential obtained at that list with $\mathcal D_i^{\rm s}$.
The absolute logarithm of the spin body is at most $C_R N$.
Indeed the only pivot is \eqref{lo:schur}, whose norm and inverse
norm are bounded. Its Pfaffian has modulus the square root of
the modulus of the determinant, apart from the fixed $C$
normalization. Derivatives of its logarithm are traces of products
with at most two differentiated factors by determinant
differentiation. This argument uses only a local choice of the
logarithm. The external exponential and its inverse have norm
at most $e^{C_R N}$ in pointwise coefficient sum, by
submultiplicativity. The same bounds with a polynomial factor
apply to two derivatives.

For the complement of $\varphi$, differentiate at fixed
\emph{physical} slot links. Then the entering reading, density
and all intermediate cutoffs are fixed. Only the last pins and
last smooth tests, the cutoff in \eqref{lo:move} and the
extracted factors can be hit. An indicator on the output is
omitted on its domain of evaluation. On the support of every
term all the upper face constraints on integrated links are
strict by Lemma~\ref{lo:collar}. Use Proposition \avn{ind:K} of
\cite{Averaging} for the pin derivatives and the absolute test
derivatives from Lemma~\ref{lo:collar}. The cost in addition
to the undifferentiated exponential bound is a polynomial in
$b,N$. A derivative of a vanishing mask is bounded with that
mask dropped and its closed support retained. There are at most
$C_RN$ pins and slot factors. The differences $b_l-b$ in
the link cost are $O_R(1)$ per site. The scalar remainder and
the pin and Haar normalizers cost at most $C_R N\log b$ in
the logarithm. For the spin integral one can bound the full
exponential before extraction by $e^{C_R N}$ at fixed leg
radius, by the coefficient sums and the real orthogonal
transports. Extracting the top coefficient costs at most
$e^{C_R N}$. Bounding the sum of coefficient suprema for
this tail by the number of coefficients times the pointwise
bound costs another $e^{C_R N}$. By \eqref{lo:convex} the
tail after extraction, with both derivatives, is bounded by
\[
 \exp\{C_R N\log b-c_R T^2\} U(F).
\]
The normalized Gaussian power and the volume of the bounded
slot patch are included in this estimate. It is smaller than
$b^{-m}U(F)$ for any fixed $m$ above its floor. The argument
also applies with $F=1$ and to a bounded measurable input for
values.

\emph{Inside the ball.}
After \eqref{lo:move} the reference measure is standard
Gaussian multiplied by $\varphi$ and divided by its mass. That
mass is $1+O(\exp(C_R N-cT^2))$ by integrating $e^{|u|^2/4}$.
It is independent of $Y$. The following estimates include the
first two derivatives at fixed $u$ and a supremum over its ball.
The scalar exponent left after extraction of $|u|^2/2$ has
absolute size at most
\begin{equation}\label{lo:remain}
 C_R N^{20} b^{-1/2}(1+T)^3 .
\end{equation}
For the leading term use the integral Taylor remainder of
$\mathcal E$ of degree two about $v_{\rm c}$. Each of its three
increments retains $b^{-1/2}$ under differentiation. The two
further derivatives of the third derivative are bounded by
the order-five sums. For $g_i$ one needs care with the last
derivative. If only two derivatives of $g_i$ are bounded,
the difference of its two second derivatives can cost
$C_R N^{10}$ instead of \eqref{lo:remain}. Keep this term
separately as a scalar, denoted by $B_{12}(u)$. The value and
first derivative estimates use just the second derivative.
For all other scalar terms through order two one uses a
bounded third derivative per site. For the pin normalizer
translate the unique minimum of the pin cost to the identity.
The cost and its first three parameter derivatives vanish to
second order in the integration variable. A fixed positive
quadratic lower bound and the scaling by $\sqrt{b_l}$ give
bounded derivatives of the normalized integral with its
Gaussian power removed. Its lower bound follows by integrating
the ball of radius $1/\sqrt{b_l}$. Outside the coordinate
neighbourhood compactness gives a fixed positive excess.
This also proves the asserted logarithmic bounds. Terms
$(b_l-b)E_e$ and the Haar Jacobian have ordinary bounded
derivatives. For the powers of $N$ in \eqref{lo:remain} one
can sum at most $C_RN$ anchored rows and allow $C_RN^3$
for each of at most five directions or increments.

Use the \emph{same} spin translation at every $u$, namely
that at $u=0$. Perform the intermediate Gaussian compositions
first. Their only dependence on the slots is in the product
$Q$, and their normalization is fixed by the $z_l$.
The difference of the two quadratic exponents after translation
has coefficient sum with two derivatives bounded by
\eqref{lo:remain}, with radius $\kappa$ for external legs and
one for noise pairs. Indeed use the third derivative of
$\mathcal D_i^{\rm s}$ on the path from $0$ to $u$, the
$O_R(1/b)$ bound for the other quadratic through two derivatives,
and \eqref{lo:zchange}. Each matrix has at most $C_R N^2$
entries. The change of a root path with two derivatives costs
at most $C_R N^3$, and the rows in the substitution and their
derivatives cost at most $C_R N^3$ each in these frames.
These bounds, or summation of the differentiated rows before
return to the frames, fit the exponent $20$. For instance two
directional derivatives on an entry difference use at most
three row arguments with total frame cost $C_RN^9$, and there
are two substituted generators. For the higher part a product
of $k$ substituted generators costs at most $(\kappa/2)^k$
before hits, by Lemma~\ref{lo:section}. In the sum of entry
suprema this uses the absolute flat displacement majorants
and the small error in those same majorants. For a returned
path count a fixed fibre conversion per end in the exit margin.
Two hits cost a further $C_RN^{10}(1+k)^2$, including changes
of coordinates. The spare leg radius absorbs the polynomial in
$k$. This gives $C_RN^{12}/b$ from the higher term.
At a short bare start it is zero.

Write $W_u$ for the remaining exponential, with the scalar and
odd changes just estimated. In the coefficient norm, $W_u-1$
and its first two derivatives cost at most a constant times
\eqref{lo:remain}, except for the summand $B_{12} W_u$ in
the second derivative, with sign included in $B_{12}$. This
follows by the series and the product rule since
\eqref{lo:remain} tends to zero. Integrating independent pairs
has norm one. With $\mathbb E$ including the normalized cut
Gaussian and the pairs, the desired quotient up to the tail is
\begin{equation}\label{lo:ratio}
 \frac{\E W_u F_u}{\E W_u},\qquad
 F_u=F(Z_u,M\lambda+\zeta-K\bar\zeta/2).
\end{equation}
The denominator differs from one by less than $1/2$ in norm
and its inverse is bounded by two. Tail restoration follows
from the inverse identity and two product rules, since all jets
of the retained quotient have at most polynomial cost.

The jets of $F_u$ cost $C_R N^{15}U(F)$ by the same leg count.
At order zero and one,
$F_u-F_0$ costs $C_R N^{20} b^{-1/2}(1+T)U(F)$ by integration
along the segment in $u$, using derivatives through two.
For the second derivative the same estimate holds after
retaining the term with two link derivatives on $F$ at $Z_u$,
acting on the two stationary directions. Indeed replacing each
of the two varying directions by the stationary one uses
\eqref{lo:zchange} and the bound on $F''$. The term in which
$B_{12}$ occurs in the quotient is
\[
 (\E W_u)^{-1}\E\left[B_{12} W_u
 \left(F_u-\frac{\E W_u F_u}{\E W_u}\right)\right],
\]
with the sign of the hit included. In the part
with $W_u=1$ and $F_u=F_0$, the subtraction of $\E F_0$
gives zero because $B_{12}$ is scalar and $F_0$ depends on the
pairs alone. The errors just bounded therefore pay for
$C_RN^{10}$. All other differentiated terms with $W_u-1$ or a
derivative of $W_u$ have \eqref{lo:remain} as a factor.
Combining the bounds costs at most
$C_R N^{100}b^{-1/2}(1+T)^3 U(F)$, which proves
\eqref{lo:smallerror}. The required probability is the image
of the cut standard Gaussian under $u\mapsto Z_u$.
For measurable coefficients at order zero, take their pointwise
sum before the Gaussian expectation. The strict exit bound
applies to each tuple. At a short start without this margin
there are only $C_R N$ generators, giving the stated exponential
alternative.
\end{proof}

\subsection{Transfer from a finite grid}\label{lo:transfer}

\begin{lemma}\label{lo:box}
Assume the coefficient hypotheses of Lemma~\ref{lo:small}
and the common local presentation and estimates of
Lemma~\ref{lo:root} below. Then the conclusion of
Lemma~\ref{in:local}\textup{(c)} holds, using
$\mathcal D_i^{\rm s}=D_i^{\rm cl}$ in the stationary kernels.
Use common expressions on cylinders with unchanged short
periods as in Lemma~\ref{lo:cut}. At a shorter bare start
take the bare reading on its small chart.
\end{lemma}

\begin{proof}
First we specify the local comparison used for the stationary
kernels. Take identical fields in a box of radius $m$ in
output units. Measure distances on the unchanged circles
with their common signs. On its inner quarter the values
and derivatives through order two of the section agree to
$C_R e^{-cm}$ in rows on the common arguments. Omitted
arguments pay the same distance to leave the common box.
For the extra derivative of agreement beyond
Lemma~\ref{lo:section}, take a difference quotient of the first
derivative at step $t=e^{-c_1m}$ on a single common bond.
Use twice the agreement bound divided by $t$ and the third
derivative bound times $C_Rt$. Take $c_1$ smaller than half
the agreement rate. This argument uses a fixed larger classical
domain and is valid also on the boundary of the quiet domain.
Sum over at most $C_R(1+m)^8$ common bond pairs. The same
argument applies to the smooth spin matrices by
\eqref{fw:core}, \eqref{lo:schur} and the differentiated
inverse identity, since all third derivative rows are bounded.
The centre for the comparison is the first argument of
a row. Extra spin ends inside the box cost at most another
$C_R(1+m)^4$. A reduction of rate absorbs these powers.
The row estimates hold also for the sum of entry suprema
at a smaller rate. Indeed a fixed number of indices within
distance $h$ costs a polynomial in $1+h$, and each entry
has the full row bound times the exponential of minus its
diameter times the rate. For the undifferentiated mean use
the sharper flat displacement estimates and a uniformly
small perturbation at fixed $R$ as in Lemma~\ref{lo:section}.
Coordinate paths with ends well inside the common box are
taken there. Two derivatives of their products cost only
a polynomial in the radius.

Put $P_0=1+L+p$. If $p>b^{\delta_*/10}$ the preliminary
bound \eqref{lo:pre} with $b^{A'}\le p^{10A'/\delta_*}$
suffices for an old long term. Otherwise put
$m=\lceil A_R P_0\rceil$ with a sufficiently large fixed
$A_R$. The whole $D=0$ read, with all its paths back to the
root and the original input region, lies inside the box
of radius $m/16$ in the corresponding units. The same is
true for the $D=0$ terms on any torus agreeing on the box
of radius $m$. Keep every period shorter than $16m$.
On every other axis use an even period between $8m$ and
$16m$, matching the partitions in the common box. One can
finish a partition into intervals of lengths in $[h,2h]$
in any remaining length $d\ge h$ by dividing it into
$\lfloor d/h\rfloor$ nearly equal intervals for length $d$.
Use a multiple of the fixed mesh spacing if required.
The periods at lower levels are the corresponding multiples.
No change is needed on a direction already covered. The
smaller grid has
\[
 N\le C_R(1+m)^4\le b^{\delta_*}
\]
at entrance, above the final floor. The same proof works if
the given grid already has this bound.

Pull the given output back to this grid by coordinate folds
as in Lemma~\ref{lo:return}, fixing the common box. This
preserves the quiet inequality. A first derivative of a
pulled back link has norm at most one in unit directions
and a second mixed derivative in translated coordinates
is bounded by a fixed constant. This follows by differentiating
the identity, a constant, or inversion. Similarly a reading
on the common entering region can be used on the smaller
grid by pulling its field back to the original torus by folds
fixing the read, using the same ordered legs in the read.
The two pullbacks need not be inverse off the read. All
paths used to define its input frames are unchanged. The
norm of this reading is at most $C_R(1+m)^C U(F)$ by the
product rule along those paths. In particular no repeated
spin tuple occurs. For a general measurable read only the
value bound is used.

The sum of the $D=0$ terms is identical including its
derivatives, by equality of the local formulas in the common
variables. Differentiate in these variables before restricting
to the closed chart. On the smaller torus this sum equals
the entire restricted image minus the $D>0$ terms. The latter
cost $C_R b^{-30}P_0^{A'}e^{\epsilon_b p}U(F)$ before
pullback by Lemma~\ref{lo:root}. Any frame conversion and
pullback costs here are polynomial in $P_0$. By
Lemma~\ref{lo:small}, the entire image has norm at most
$C_R(1+m)^C U(F)$ since the chain rule costs a fixed power of
$N$, using the strict leg margin, and the error has
\eqref{lo:smallerror}. This proves the claimed polynomial
bound for long input after adding the $D>0$ terms on the
original grid. At $p=0$ the error on the smaller grid is at
most $C_R(1+L)^C b^{-1/3} U(F)$.

We detail the return of the leading expression for a core.
Terms in the stationary substitution using an end outside
the inner quarter cost $C_R(1+m)^C e^{-cm}U(F)$, using
the row estimate from the inner sixteenth. For the other
terms the same bound applies to the changes of $M,K$ and
the two jets of $X$ in the chain rule. To see this for an
arbitrary tuple, telescope the product of its substitutions,
identifying the independent pairs inside the box. For $k$
legs there are at most $(1+k)^3$ choices of a replacement
and two hits. All remaining factors have the strict leg
margin and the sum of absolute contracted coefficients is
bounded by the sum before contracting. The same computation
works at bounded degree in the short case. The stationary
arguments of $F,F'$ can be changed by interpolating the
links of their common read in the larger field. The change
is bounded by the same error by the fundamental theorem of
calculus and $U(F)$. In fact there is a fixed face margin
by Lemma~\ref{lo:collar}. The link edits before return to
root frames are exponentially small and a face has four
links. For the bare reading use the margin to $v_*$.
The path product rules preserve the bound at a smaller rate.

For the term containing $F''$ do the following instead.
In the stationary field of the original torus replace the
links out to radius $m/8$ by the actual displaced links
from \eqref{lo:move} on the smaller torus. Make the replacement
in the common cell gauges, including all the paths of the
read, before returning to the root frames. On the changed
links the distance is at most
\[
 C_R(1+m)^C\big(e^{-cm}+b^{-1/2+1/32}\big).
\]
This follows from \eqref{lo:zchange} and stationary agreement.
Faces crossing the edge of the edited region have the same
margin argument as the interior. The resulting probability
is the image of the one in Lemma~\ref{lo:small}, hence has
mass one. Its argument of $F''$ agrees exactly in the given
read. The tangent vectors are translated at that argument.
The comparison of their coefficients uses only the two
stationary first derivatives already estimated. Increasing
$A_R$ makes the displayed bound at most $b^{-1/4}$ on the
core and the exponential errors at most $b^{-1}$ times
$U(F)$ after the norm factors. The argument requires no
modulus of continuity of $F''$.

Finally on a core input the actual terms with $D>0$ cost
at most $C_R b^{-30}(1+L)^{A'}U(F)$ with an exponential
in $D$. The long norm, directions, leg weights and agreement
cost at most
\[
 C_\rho(1+L+D)^C
 \exp\{C(\mathsf u+\mathsf a+\gamma)(L+D)\}.
\]
For agreement use twice the bound up to the last read and
zero thereafter. For a nonembedded expression use the path
to the failed identification. Choosing the three rates
sufficiently small relative to the retained rate and $1/C_L$
leaves $C_R b^{-8}U(F)$. If the core covers the torus the
same terms can be added to its error. For a constant input
use the exact identity $\mathcal A_{ij}1=1$, or remove the
constant first. This proves the lemma.
\end{proof}

\subsection{A comparison before the insertion}\label{lo:comparison}

We use the strengths, regular actions and common lifts of
Theorem~\ref{fw:main}, and the value estimates of
Lemma~\ref{mk:cut} for the same representatives. Use the
latter cover convention throughout, including its conflicts
and common random variables. In this subsection $n$ counts
output rough blocks. We describe the additional estimate
at $n=0$. It concerns a product integral before normalization,
without an inserted function. In particular it can be tested
on the two empty densities. One must keep price factors also
when a coefficient is omitted.

\paragraph{Products.}
Take the full and the masked packet with their own entering
densities. At an old list allow one specified member to be
vacant. Keep its exact cluster list, conflicts, and its prices
in place of its coefficient. Use this convention even for a
zero coefficient. The test for a vacancy is needed on the full
side alone. Integrate lower spins by one fixed translation and
independent pairs as in \eqref{lo:schur}, including the difference
of the actual quadratic from the reference quadratic in the
integrand. Any reference with invertible pivot can be used here.
The translation formula is a polynomial identity with that
difference left in the exponential, by completing the square
in the reference only.

Here are precise specifications for a representation of these
integrals. Use auxiliary blocks of side $l$ comparable to
$\log b$, taking one period on a shorter axis. We can take
$L/l$ a large fixed constant. A support $S$ is a connected set
of these blocks. Use $d(S)=l |S|$. Include the real variables,
all link and spin reads, conflicts, paths and comparison witnesses
in the supports. Any fixed enlargement in this definition is made
before measuring $d$. Each block has at most $C_R(1+l)^4$
coordinates in the real change of variables. Embedded
expressions are identical as local formulas through order
two on neighbourhoods of the evaluation points, with
the seam convention of Lemma~\ref{mk:cut}. This includes boxes
containing whole common short circles. On nonembedded supports
retain the walk to the first failed identification.

Apart from a common invertible factor and separate scalar
constants independent of $Y$, unchanged on making a vacancy,
the representation of each density is
\begin{equation}\label{lo:gas}
 \sum_{\mathcal P\ {\rm disjoint}}
       \int \prod_{P\in\mathcal P} A_P\,d\Pi .
\end{equation}
Here $P$ has support $S_P$ and $d_P=d(S_P)$.
$d\Pi$ is product integration of \eqref{lo:cutgauss},
independent pairs and independent auxiliary variables, including
Haar variables for physical changes. Allow different internal
summands with a common support. Use absolute sums over them.
A component can replace some reference slots of \eqref{lo:real}
by raw Haar slots on its support. All other physical slots
are given by \eqref{lo:real}. A replacement leaves all
independent variables in place, using a dummy integral
of mass one for any unused variable. A decision concerning a slot
is local to its block with a fixed margin. With a vacancy
use additional components carrying nonempty disjoint portions
of its required list, whose union has to be that list.
They contain the projections of their portions. Conflicts
with the vacant support are imposed there. The support of a
portion can be split at the prescribed old blocks, treating
the resulting components separately. Thus no weight for
connecting prescribed blocks to each other is required.
All exclusions other than disjointness are resolved inside
the components or by the specified vacancy at its read.

The identity is an identity of measures in the original
real slots with the indicated odd substitution still available.
Thus projection to any real slots uses the same terms.
In the ordinary read keep the repaired arguments on the full
side. On the restricted side use the actual ones. A common
term uses identical arguments and substitutions, including the
draw at the bare level. Components present on only one side,
or where an argument is changed on just one side, are called
exceptional. This convention includes changes of scalar factors
after their common part has been subtracted.

For a component let $a_P$ be an upper bound obtained as
follows. Hold all its physical arguments fixed as in
Lemma~\ref{lo:hits}. Write its integrand as measurable
factors of those arguments and smooth factors of the remaining
arguments. Take absolute values of the measurable factors,
including prices. For the smooth product include majorants for
its partial derivatives of orders $k=0,1,2$ in $Y,z$ at fixed
physical arguments, multiplied by $b^{-A k}$, $A$ fixed.
Use the sum over partial derivative indices and coefficient
sum at $2\kappa$, with pair radius one. Allow orthonormal
changes of endpoint frames here and in the substitution
majorants below. Integrate the resulting
nonnegative functions against the product with $\pi^+$ on their
supports. Take the supremum in the external data inside the
sum over spin coefficients but outside the positive integrals.
Allow a separate majorant per monomial.
In particular no supremum in the held links replaces their
integration. A primitive smooth pin can use its positive value
as majorant up to constants by Section~\ref{lo:freeze}.
At a differentiated cutoff use the closed transition annulus.
Use bounded integrands on each finite grid or the local domination
in Lemma~\ref{lo:hits}.

\begin{lemma}[Comparison of unmarked products]\label{lo:cut}
For the two packet integrals just defined there are
representations \eqref{lo:gas} and constants $a,\chi,\xi>0$,
$A<\infty$, with the following bounds for the elementary lengths
and, without a vacancy and with the original bare integrand, for
shorter bare starts. They hold at every quiet output, for all
the signs and exteriors of Lemma~\ref{in:local}, in the order
of Section~\ref{lo:masks}, with simultaneous choices for the
flow and cover. The length rate $a$ and the power $A$ can
be chosen before $C_L$.
\begin{equation}\label{lo:activities}
 \sup_x\sum_{S_P\ni x}
   e^{a d_P+10|S_P|+\chi b e_P+\chi b_i q_P}a_P
       \le C_R b^{-\xi}.
\end{equation}
Here $x$ is an auxiliary block, $e_P$ indicates an exceptional
component without a vacancy, and $q_P$ counts prescribed old
blocks in the portion carried by $P$, zero for ordinary components.
Use the sum over possible old lists at their projections, or
hold their positions fixed. For prescribed portions the bound
can be used separately at each first required block, with that
block fixed and all choices of the rest summed. Common terms
are counted once. The physical maps and substitution paths
off a component are independent of its presence.
In \eqref{lo:real} use the bounds of
Lemma~\ref{lo:hits} and range at most $l$ for $d,B$.
The substitution for one entering generator has a sum of
pointwise absolute path majorants, uniform in all slots
and component choices, at most $\kappa/2$, with the factor
$e^{a d}$ on paths of length $d$ in output units, including
their reads with a margin $O(l)$ free. Include first and second
partial derivatives as for $a_P$. For short bare starts allow
$C_R\kappa$ per generator, using bounded degree for a uniform exit.

Use also the following coefficient convention on the unmarked
entering action. On the grids $N\le b^{\delta_*}$ of
Lemma~\ref{lo:small}, the part of the full regular action of
degree at least four, with its first two derivatives, has total
bound $C_R N^2/b$ in $|\cdot|_{2\kappa,*}$, summing the
differentiated bonds. Use the flow bounds at $\kappa_f$.
All common lifts in the product and action bounds are used
also in boxes with unchanged short axes. At one use the
bounds also against common expressions on the infinite
lattice, with summable incident tails at the same rates.
\end{lemma}

The cost of a smooth derivative in this test is local to a
factor before the integration. The test has neither a derivative
of a retained measure nor a stationary approximation to one.
In the application of \eqref{lo:activities} one needs an
exponential in $b$ only for a difference or a prescribed
old price. For example a component supported on a fluctuation
of size $b^{-1/2+1/32}$ need not have this cost if it is
common to the two calculations.

\subsection{From the product comparison to local kernels}

\begin{lemma}\label{lo:root}
At $n=0$ the difference of the two
logarithms, modulo a scalar, is bounded in incident sums at
$2\kappa$ by $Ce^{-cb}$, including derivatives through order
two. With one retained region the first line of
\eqref{in:removal} holds with its two derivatives. There is a
common local presentation of the restricted one-region operation
with the following preliminary bound through order two, for
$P_0=1+L+p$,
\begin{equation}\label{lo:pre}
 C_R b^{A'} P_0^{A'} e^{\epsilon_b p},\qquad
 \epsilon_b=o_b(1).
\end{equation}
The bound is on the absolute sum with a weight $e^{a'D}$,
$a'>0$. For $D>0$ one can replace $b^{A'}$ by $b^{-30}$
after lowering $a'$ and increasing $C_L$. Here $D$ and the
projection convention are those of Lemma~\ref{in:local}.
The same estimates apply with the sum of coefficient suprema
on both sides for input size $U(F)$.
\end{lemma}

\begin{proof}
\emph{No insertion.}
For disjoint supports the integrals in \eqref{lo:gas} factor
since both the real laws and the pairs are independent and
the factors have even total parity. For integrated weights
$w(P)$ the logarithm is the sum over ordered lists of $k\ge1$
components with factor $1/k!$, product of weights and multiplier
\[
 \sum_{\mathcal G\ {\rm connected}}
      \prod_{uv\in\mathcal G}(-\one_{S_u\cap S_v\ne\varnothing}).
\]
Indeed expanding the product of $1-\one_{S_u\cap S_v\ne\varnothing}$
and partitioning graphs by connected components exponentiates
this formula, including repetitions. The absolute multiplier
is at most the number of spanning trees of the intersection
graph. Order its edges and classify connected subgraphs by
the tree obtained by adding available edges in order unless
they close a cycle. Each class contains its tree and all
subsets of the additional edges later than every edge on the
tree path between their ends. Their alternating sums have
absolute value zero or one.

Here and below discard half the available length rate and
retain $e^{4|S_P|}$ in the weights for the summation. Put
$\eta=C_R b^{-\xi}$. For a rooted tree the sum over branches,
without its root weight, is at most $\exp(2\eta |S_{\rm root}|)$.
At bounded depth the proposed bound for the descendants of a
child is absorbed by $e^{|S_{\rm child}|}$. Sum its possible
first intersections over the root support and exponentiate
with the factorial for the children. The assertion follows
by induction and passage to the limit. This proves convergence
also with a factor two on every component for large $b$.
Exponentiation proves equality with the integral by absolute
convergence. The same argument bounds the sum incident to a
given block by rooting at an occurrence there.

A derivative of order $k\le2$ of one occurrence is bounded by
Lemma~\ref{lo:hits} and $b^{2A}$ times its majorant. In a
product of $h$ occurrences, distribute at most two hits among
them. The loss is bounded by
\begin{equation}\label{lo:loss}
 C_R b^{C(1+A)}(1+\textstyle\sum d_P)^{C}
\end{equation}
since a block contains at most $C_R(1+l)^4$ coordinates.
There is no such factor to the power $h$. The same holds
when summing the two differentiated locations. The polynomial
is absorbed by a further part of the length weight.
This proves termwise differentiation, including denominator
terms. Common clusters cancel in the difference. Each survivor
has an exceptional occurrence, giving $e^{-\chi b}$ before
\eqref{lo:loss}. Since the diameter is bounded by $C\sum d_P$,
this proves the first assertion after centring the scalar at
one on each support. A choice of branch of the scalar logarithm
can be avoided by using the logarithms given by the convergent
series. Their real scalar parts are the logarithms of the moduli.
Take real scalar parts for the two positive bodies.

\emph{A retained region.}
Join the entering reads into a single root, with the specified
old forest, including all decisions of a vacant member. Its
projection with fixed collars occupies a set $B_0$ of at most
$C_R(1+p/l)$ auxiliary blocks. In terms of distance in sites,
a doubled walk through the old tree, cut into pieces of length
$RL/4$, meets at most $C(1+p/(RL))$ output blocks after
projection and a fixed enlargement. A single piece lies in
a cube of side less than $L$ apart from the fixed margins.
On a short axis there can only be fewer blocks. This gives
the coefficient $C$ independent of $R$ in the geometric
bound, since an old core of radius $200L_i$ projects
inside $L/4$ at sufficiently large $R$. At a short bare start
use its actual bounded read or the walks of
Lemma~\ref{lo:return}, with a separate allowance for their
lengths.

First prescribe the substitution paths of all legs in the input
monomial. Add these paths to the root. Use the shorter paths
together, keeping a collar of radius a fixed multiple of $l$.
For paths of length at least $l$ add at most $C(1+d/l)$ blocks
for length $d$. Call the resulting root $B$. In a disjoint
family collect at the root \emph{all} components meeting $B$,
including those required by a vacancy. Integrate this part
with the reading once, using the same variables. The
remaining sum is the gas avoiding the enlarged root. Dividing
by the unmarked gas contributes the exponential of minus the
log clusters meeting the enlarged root, by the first part of
the proof. Expand this last exponential, keeping the supports
of all the clusters, including those cancelled in forming a
difference on two charts. This is precisely the coefficient
of a single square-zero letter in the logarithm. For example
for a vacant member the product at the root contains its
prices, and the function paired there is its coefficient
divided by that product. Use zero on a zero price. There is
no division by a rough body.

In the real integral at the root hold \emph{all} physical
slots used in the root and its collected components. The
columns in \eqref{lo:real} for those slots are among the
independent variables of this enlarged root, with one extra
margin for the read. In particular a rough decision, a draw
and a measurable array stay fixed in the differentiations.
Apply Lemma~\ref{lo:hits} before estimating the product.
The resulting positive integral of majorants of disjoint
components factors after bounding the array. Extra independent
slots in the root cost at most
$\exp(C_R l^4 e^{-T^2/4}|B|)$ by \eqref{lo:cutgauss}.
Log clusters of the denominator have separate copies.
The arguments leading to \eqref{lo:loss} apply with
$l|B|+\sum d_P$ in place of $\sum d_P$, and a further
$(1+k)^2$ for $k$ substituted legs. A return to root frames
adds a polynomial in the read distances for two hits.
Frame changes at undifferentiated ends are included in the
substitution bound. Compute supports before changing the
coordinate frames of a coefficient. These changes and their
inverses cancel in the original local function. The radius
for estimating their derivatives is bounded by the furthest
end in that support. Partial derivatives on the substitution
are estimated at the same time as those on a smooth factor.
Thus the integrated bound uses just the weights of
\eqref{lo:activities}, also for a vacancy extending through
an arbitrarily long uncharged region.

Sum the exponential of the excluded clusters first. Its cost
is at most $\exp(C\eta(|B|+\sum |S_P|))$ for the collected
components, by the incident estimate. Absorb their part of
this exponential by $e^{|S_P|}$. The sum over the collected
components costs at most $\exp(C\eta |B|)$ by dropping
disjointness in the positive majorant and retaining the
factorial. For prescribed portions choose the first remaining
required block, sum over the components there, and repeat.
The old blocks are different and one price per block is
retained. This costs at most $C_R^q e^{-\chi b_i q}$.
Any choice of the old lists included in the bound is made
at this stage. The old tree can also be walked first, with
at most $C^{1+p/L_i}$ choices of its subsets, by doubling
its edges. These costs use only $e^{o_b(1)p}$ and a fixed
reduction of $\chi$.

Path selection must be summable over
supports even with a pointwise bound on the array. Group
paths shorter than $l$ in the original collar. For the rest,
at each starting generator the row sum with a reduced rate
costs at most $\kappa e^{-a l/2}/2$. In a monomial use the
absolute row sums for the unselected legs. For a fixed set
of escaping generators take the sum of the input coefficients
containing it with their original leg weights, bounded by the
array size. Sum over possible sets of starting generators
in the original read. There are at most $C_R l^4 |B_0|$
available. The cost is at most
\[
 C_R\exp(C_R l^4 e^{-a l/4}|B_0|).
\]
Indeed expand the product of $1+C_R e^{-a l/4}$ over these
generators, using a spare fraction of the path weight for the
enlarged root and the polynomial loss. The factor $(1+k)^2$
is absorbed by the spare $2^{-k}$, with another fixed factor
per escape if necessary. This estimate sums actual paths
after the starting sites are chosen. For the stronger input
norm one can sum per tuple first. All losses on $B_0$ together
are at most $C_R e^{\epsilon_b p}$ with $\epsilon_b\to0$.
At a short start the same proof uses bounded degree. For
arbitrary degree on a short grid allow $e^{C_R|\Lambda_i|}$
from the number of generators and the row bound.

Only terms meeting an exception can survive the subtraction
of the two ordinary operations. A vacancy has $q\ge1$ and
occurs on just one side. Since $b_i=b+O_R(1)$, both estimates
give the first line of \eqref{in:removal}, decreasing the
exponent for $1+q$ and for the polynomial losses.
For the restricted integral alone the proof so far gives
\eqref{lo:pre}.

To specify $D$, add the path lengths of the escapes and
the $d_P$ in the collected and excluded components, with
multiplicity. Use zero below $L$ and this sum otherwise.
A fixed rescaling of the threshold can be absorbed in $C_L$.
The total tree length and furthest read are bounded by
$C(L(1+q)+p/R+D)$, since each new piece attaches to the root
or to a preceding piece. A path to a failed identification
is included. With $D=0$ a core returns inside the $200L$
core, taking the free collars small compared with $L$.
This also holds for $p/R<L/C$ with $C$ large. Reserve a
fixed fraction of the remaining length exponent for $D$.
On $D>0$ this pays $b^{A'+30}$ by the choice of $C_L$.
The constants in the powers in \eqref{lo:loss} count only
two hits. They can be fixed before this choice.
\end{proof}

\subsection{The local estimate with a common comparison}\label{lo:end}

\begin{proposition}\label{lo:result}
On the common range of Theorem~\ref{fw:main} and
Lemma~\ref{mk:cut}, Lemma~\ref{in:local} holds with the history convention
of Lemma~\ref{lo:collar}. Use the regular multiplier on
$K\le v_0$ and count $n$ only in a prescribed output cover.
Use the actual bare insertion before the first average.
For $s<s_0$ from the bare level require only the one-region
regular estimates and the restricted calculation on this
insertion. Use the rough and several-group assertions for
the elementary lengths. The scalar assertion
\eqref{in:scalar} needs only Theorem~\ref{fw:main}.
\end{proposition}

\begin{proof}
Use Lemmas~\ref{lo:positive} and \ref{lo:return} for the
body and scalar. At zero the two actions agree on quiet
fields. At any later level end a packet there, taking
$s=s_0$ when possible and starting at zero otherwise.
Lemma~\ref{lo:root} applies to the two entering densities
themselves. Hence its log difference is the difference of
the actions at this level, with the opposite sign and a
scalar constant. The weight in \eqref{lo:activities} pays
for $e^{\mu\operatorname{diam}S}$ on the union of a connected
list, for small $\mu$. Its majorants are summed over degrees,
so the sum of the separate incidence bounds in
\eqref{MX:norm} is allowed. Root at any differentiated bond
or leg for a row. A term which differs on matching data
meets the edge of the common chart, so part of its weight
pays for the distance to that edge. This applies in particular
to the lift at one. The logarithm can be represented by even
gauge invariant terms by taking the invariant projections on
the supports if necessary, allowing for the fixed cost per
leg of changing orthonormal coordinates.

Here are the regular bounds used in this argument. For the
full scalar remainder use (\avn{ind:smoothnorm}) and Lemma \avn{ind:taylorS} of \cite{Averaging}
on the larger regular chart. These give a bounded value per
root, an exponentially decreasing first derivative and a
second derivative decreasing exponentially in the greatest
distance of its two arguments from the root. To get agreement
of the derivatives at one, take first and mixed second
differences in bonds inside half a common box of radius $h$.
The value agreement gives $C t^{-2}e^{-ch}$, and the uniform
third derivative bound gives error $Ct$. Use $t=e^{-ch/3}$
for large $h$ and sum over the bonds in that half. The
outer bonds have the row bound. The same proof works in the
interior with a fixed margin. Root sums cost only a polynomial
in the diameter since there are at most $C(1+h)^4$ sites
within distance $h$. For $D^{\rm cl},E,V$ use
\eqref{fw:core} directly. Differentiating the paths returning
the legs costs at most a polynomial in the diameter and degree
for two hits, with a fixed factor per leg. Use the larger
flow radius. The terms of $\mathcal L$ have the separate
support estimate \eqref{fw:long}, so the same reasoning as
in Lemma~\ref{lo:return} applies with marked bonds and to
agreement. In particular these terms contribute at most
$C b_i^{-7}$.

Add the corresponding, exponentially small, restricted
corrections from Lemma~\ref{lo:root}. Centring their scalar
at one costs at most twice the bound. This proves (a)
and \eqref{lo:coeff} through order two. For the smooth
quadratic take $D_i^{\rm cl}$, with its higher derivatives
from Theorem~\ref{fw:main}. Its distance to $D_i^\circ$
through order two is $C/b_i$ in rows. At one it is exactly
the signed free periodization by \eqref{fw:curved}.
For the stronger finite-grid sum used in Lemma~\ref{lo:small}
add to the last bound in Lemma~\ref{lo:cut} the incident
errors summed over sites, at most $C N e^{-cb_i}$.
The bound for $z_l$ is in \eqref{fw:drift} and the sentence
following it. This verifies all the coefficient hypotheses
on the entering domain. That domain suffices since every
elementary restricted packet enters at $K<v_0/4$ by
Lemma~\ref{lo:collar}.

For (b) the regular difference, including the fixed-variable
derivatives, is Lemma~\ref{lo:root}. One retained read can
be the union of three reads at distances $O_R(L)$ by taking
one root containing their fixed collars. For the prescribed
output use \eqref{mk:roughkernel} and \eqref{mk:geometry}.
Those estimates use the same vacancy and the same division
of the entering coefficient by its prices. For the full
regular cumulants with growth, including $D>0$, use
Lemma~\ref{mk:cut}\textup{(b)} with $n=q=0$. Its estimates
are on a joint measure and include the witnesses. The two
presentations of the regular integral serve different purposes.
The value estimate with growth tests the full integral,
and the differentiated estimate tests the difference on
the same entering array. Neither requires identifying
summands in two different cuts of a cumulant.

On a bounded number of blocks take the whole entering torus
as one read. Its tree has length $O_R(L)$. At positive $n$
use the unit array in the kernel convention of
Lemma~\ref{mk:cut}. At regular output Lemma~\ref{lo:root}
applies also to this read. The extra $e^{C_R|\Lambda_i|}$
allowance absorbs in particular the number of monomials if
one takes separate suprema. With the aspect ratio bound
$|\Lambda_i|\le C_R(1+L)^4$ the last value assertion of
Lemma~\ref{lo:small} gives the required restricted bound.
On other shapes use the local calculation keeping the short
circles. Finally Lemmas~\ref{lo:section}, \ref{lo:small}
and \ref{lo:box} give (c).
\end{proof}

\paragraph{Subdivisions.}
The conditional relation for $\mathcal A$ in
Section~\ref{S:mx-input} is exact at any cut at least
$s_0$ below the output. Indeed, by Lemma~\ref{lo:collar}
only quiet arguments at that cut have nonzero mass. There
$P^\circ$ is invertible and cancels before the next integration.
Thus Proposition~\ref{in:hist} and Lemma~\ref{in:matrix}
apply with the following initial convention. For $j<s_0$
use just the regular comparison from zero, with the two
rows and scalar of Lemma~\ref{lo:return}. For $j\ge s_0$,
given a string length $s\ge s_0$, write
$j=h+ks$, $s_0\le h<s+s_0$. Split $h$ into elementary
lengths by taking off $s_0$ while the remainder is at least
$2s_0$. This takes boundedly many packets at fixed $s$.
The estimates in Proposition~\ref{in:hist} give
$E_h\le C_s e^{-\tau b_h}$ and $\mathsf r_h\le C_s$ on
the large grids in Lemma~\ref{MX:diff}, using the initial
bounds of Lemma~\ref{in:matrix}. On small grids use the
value inequalities there from the first crossing. This
starts \eqref{MX:E} without a rough estimate at levels
$0<j<s_0$. The fixed-packet application in
Proposition~\ref{in:first} uses elementary lengths. The
scalar application is Proposition~\ref{in:last} under
its remaining hypotheses.

\section{Comparison with one mask at every step}\label{pr:start}

We prove Lemma~\ref{lo:cut} with a real factor triangular by
levels in \eqref{lo:real}. At a bare start shorter than the
elementary length use the actual integrand without a vacancy,
as in Proposition~\ref{lo:result}. There are two different sums
in this comparison. Removing a test in the last packet costs a
fixed large deviation. Removing a test many levels back produces
a perturbation of the entering action. Its constant with no legs
can be discarded. Its constant with two legs has to be estimated.

Use the groups and admissible grids of Section~\ref{ct:section},
with Theorem~\ref{fw:main}, the transports of
Section~\ref{fw:rule} and the compatibility of
Lemma~\ref{ct:canonical}. Use all the reflected and permuted
trees in Lemma~\ref{lo:collar}, by multiplication. The tests
use a common width. Take the strict bottom margin there to be
$v_{\rm a}/4$. At a short start use the bare action with the
actual draw. All estimates below are uniform in the level,
initial strength, admitted volume, signs, matched local data,
prescriptions in the free-column estimates and auxiliary draws.
As in Lemma~\ref{ct:charge}, a probability estimate inside a
collar is uniform in the exterior of the collar. The action
being integrated is the torus action. We use $R=3^{j-i}$,
$b=b_j$, $b_i=b+O_R(1)$ and put $l=\lceil D_0\log b\rceil$.
Use auxiliary blocks with interval lengths in $[l,3l]$, or the
whole shorter circle. In a comparison keep the tilings, cell
trees and meshes matched on the common part, including the ones
below the displayed grids.

We spell out the volume convention. Summing \eqref{fw:drift}
gives $b_{j-t}\ge b_j+\delta_G t/2-C$ above a fixed floor.
Since $C_T\delta_G/2>4\log3$, all packet entrances of
sufficient age $t$ satisfy the volume bound at their level.
Take the induction and comparison lengths at least this large.
At intermediate levels the volume bound holds up to a fixed
factor. Use Proposition~\ref{fw:mchain} there. The classical
estimates need no upper bound on the volume.
In the proof of \eqref{fw:ext} and Section~\ref{ct:positive}
the capped errors summed with this factor still cost
$O(e^{-c b^2})$, by $e^{C_T b-c' b^2}=O(e^{-c b^2})$
for $0<c<c'$.

\subsection{Bounds carried at the entrance}\label{pr:entrance}

We give details of a strengthening for unmarked coefficients.
For a supported polynomial $f$ put
\[
 [f]_{*,d}=\sum_I d^{|I|}\sup|f_I|.
\]
Use site coordinates, with the indicated support including the
reads of the coefficient. Frame conversions will be included
in the bounds for individual rows. A bound on
$\sup\sum_I d^{|I|}|f_I|$ alone does not imply this bound.
For example take $m$ coefficients of one degree with disjoint
smooth bumps of height one on a real interval. The two sums,
without the common degree weight, are $1$ and $m$.

Here is the induction used for the full density. We specify its
parameters in some detail so that losses in taking derivatives
or in changing blocks do not accumulate. Use a fixed leg radius
$d$ sufficiently large for the substitutions below, allowing a
fixed multiple of $2\kappa$ for changes of frames. In the
estimates for a selected coefficient or path use absolute values
before summing. A bound per block is a sum over all labels whose
support contains the block. For a support of $k$ auxiliary blocks
use the factor
\[
 b^{\tau(k-K_0)_+}.
\]
Here $\tau>0$ is small and $K_0$ is a large fixed integer.
Count a witness on the lift also in this size, subdividing
its walk into pieces of length $l$ if necessary. The following
bounds are used on $K\le v_0$ and, for derivatives, on a
slightly larger chart. Take the repair strictly inside this
chart by the choice of mesh.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item\label{pr:low}
Modulo a number, the log body and the quadratic of $\log P$
are sums of functions on connected sets of at most $K_0$
blocks and a tail. The tail, with the block factor, costs
$b^{-20}$ per block in $[\cdot]_{*,d}$ through two derivatives,
summing over differentiated coordinates. The short sum can
be used as a whole when differencing or differentiating it.
\item\label{pr:high}
The terms of degree $m\ge4$ in $\log P$ have summed value bound
$b^{-1/20}$ per block with the block factor and with the additional
factor
\begin{equation}\label{pr:power}
 b^{h(m)},\qquad h(m)=\min(m/20,H).
\end{equation}
Use $[\cdot]_{*,d}$ degree by degree. After two or fewer
derivatives the same bound with a loss $b^{P}$ holds with
half the block exponent. We take $H>P+10$.
\item\label{pr:tag}
For the cover use the bound of Section~\ref{ct:reads} for
each fixed tag, with $[\cdot]_{*,d}$ on the coefficient
\emph{after} division by the prices. Sum over supports with
$e^{u p_0}$, $p_0$ the old tree length. The bound is
$\Theta_b^{n/2}$ for $n$ tagged blocks. Here the supremum
includes the field and the draws. This assertion uses values only.
\end{enumerate}
Use common local formulas throughout. In (i) no small bound for
the separate short summands is required. In (ii) the derivative
bound will follow at the exit, without using it at the entrance.

We describe the choices. Distinguish the lengths $[s_f,2s_f)$
of the flow from the lengths $[s_0,2s_0)$ for the final
comparison. Compose the former for any length above $s_f$,
adding a remainder to the last piece.
Use Lemma~\ref{ct:substitution}, with a strict
margin for every fixed fibre conversion. We may make the mean
row at an elementary exit at most $C R^{-3/2}$ and the noise
row relative to $d$ at most $1/8$. Use the same choices with
the $2\kappa$ exit and $\kappa/2$ entrance bound of
Lemma~\ref{lo:cut}. Use a larger flow radius as in
Section~\ref{lo:start}. Use $d=4c_f\kappa$, increasing
$s_f$ then $\kappa$ to keep the strict exit bound even
from $2\kappa$ to $d$, with endpoint conversions. Include
the radius of the proof of \eqref{MX:maj} in this choice.
Fix the small domains, the masks and
the flow constants as in Sections~\ref{fw:consts},
\ref{ct:jets} and~\ref{lo:masks}. Fix $C_{\rm f}$ before $C_L$.
Use $s_f$ for the minimum in the collar construction. Fix
the ratio $v_{\rm a}/v_0$ before $s_f$. Use the order of
Section~\ref{ct:jets} through the flow constants, then choose
the marked block scale and the small spatial weights, then
$s_0$ and the longer lengths. We justify the estimates at
these later lengths without changing the small domains.

Here are conventions on numerical factors in choosing the lengths.
A walk of $k$ old blocks, including a fixed enlargement, projects
into at most $C_0(1+k/R)$ auxiliary blocks, with the enlargement
for the new chart. Indeed walk a spanning tree twice in pieces
of $Rl/4$ sites. Each piece and its projected margin meet a
bounded number of blocks, since $l_i/l\le2$. A path of length
$D$ in final sites adds at most $C_0(1+D/l)$ blocks.
Use $C_0$ large enough also for the fixed enlargements in the
intersection graph. No factor in $C_0$ depends on a packet
length. Choose a small $\tau$ so that the fixed short
overheads $100 C_0\tau$ are below $1/100$. Take a fixed
integer $P$ large for the polynomial losses of two derivatives,
then $H>P+10$, then $K_0$ with $\tau K_0>100(P+H+100)$.
Increase the minimum projection ratio so that
$C_0(1+k/R)\le 2C_0+k/1000$ and
$C_0 K_0/R<1$. The induction itself can use one larger fixed
length $s_c$ and all shorter bare starts, as in
Section~\ref{ct:reads}. Take $D_0$ large for the exponential
truncations and the positive estimates below. Take $C_L/D_0$
large for the length losses in Lemma~\ref{lo:root}.
The marked tree rate can be $u=u_0/C_L$ for a sufficiently
small fixed $u_0>0$, by the sums in Lemma~\ref{ct:gas}.
Use a projection ratio large enough also that $u R D_0$
exceeds every fixed multiple of $\tau$ needed below.
Only the ratio $C_L/D_0$ enters this last choice. It can
be fixed numerically in advance. The length used for (iii)
must in addition exceed the age for the old price.
Finally increase the side and strength floors for the finitely
many lengths in use. We give the further choices for transporting
the difference in Section~\ref{pr:stability}.
In a ball truncation complete by the coordinate folds of
Lemma~\ref{lo:box} to a fixed even box enclosing twice the
ball. Retain axes shorter than this box with their signs.
Record the whole interval needed to decide this alternative.
If the axis ends before the interval, the path making that
return belongs to the read. Thus even a decision about a
short period is local.

\subsection{A local reference integral}\label{pr:reference}

Clear the trees and keep the original Haar gauges as in
Section~\ref{ct:jets}. The independent raw group slots $v$
below $Y$ do not depend on $Y$. Write $v^*$ for their classical
values. Use
\begin{equation}\label{pr:chart}
 v_\nu=\exp\{b^{-1/2}(Bz)_\nu\}d_\nu(Y)
\end{equation}
with the measures of \eqref{lo:cutgauss}. Here $d_\nu$ denotes
a group element. The truncations $d_\nu,B$ have read range
at most $l/100$, including their columns. We use the triangular
factor of Lemma~\ref{ct:hessian}. Its diagonal blocks are
symmetric positive, one per level. Symmetrize their truncations
by averaging with the transpose. The error in the centre and
the absolute rows and columns is at most $C_R b^{-J}$, for
a fixed $J>100(P+H+100)$, by that lemma with an increased
$D_0$. The same construction gives bounded rows for two
directional derivatives. Indeed the one-step Hessian has these
bounds by the order-four estimates of Section~\avn{sec:indJ} of \cite{Averaging}
and Lemma~\ref{fw:centre}. Differentiating the contour
resolvent inserts its first or second derivative between
resolvents. Exponential rows and columns persist by the
conjugation estimate in Lemma~\ref{ct:hessian}. The products
in the triangular factor use at most three differentiated
chains and the distance convention in that lemma. A fold
copies each direction with bounded coefficients. In particular
the values of the truncated matrices and their first two
derivatives have the bounds of Section~\ref{lo:freeze}.

The proof of Lemma~\ref{lo:hits} works verbatim
with this triangular factor after the following observation.
Every principal matrix is triangular by levels, with positive
diagonal compressions of lower bound $c_R$. Its inverse has
operator norm at most $C_R$, by substitution through at most
$\log_3 R$ diagonal equations. Its determinant is positive.
These are the two uses of symmetry in the change to held slots.
The triangular choice uses only one-step spectral intervals
in fixing $D_0$.

Take the stationary reference of Lemma~\ref{ct:substitution}
with its local entries cut at a small fixed fraction of $l$.
The estimates of Lemma~\ref{ct:input}(iii) apply with $l$ in
the truncations, since only the classical rows and the pins
are cut here. For a long string keep the intermediate
quadratics and their Schur differences. Equivalently, insert
the next direct quadratic and compensate by the difference
after each Gaussian translation. All these operations are
identities on polynomials. In the series of
Lemma~\ref{ct:substitution} use absolute entry suprema on the
paths, first collecting the transported free product. The
error rows there can still be made small in this norm. In fact
a bound $\epsilon e^{-cD}$ on each lifted entry at distance $D$
sums at half rate for fixed $R$, and each difference of
transports in a product costs $C_R(1+D)^2 v_0$ before summation
at the elementary length. For longer strings use the elementary
series successively. Two derivatives of the series replace
at most two factors in a product of $h$ errors, costing
$C_R(1+h)^2 2^{-(h-2)_+}$ in the reduced rows, by taking
the original error norm below $1/2$. A differentiated local
entry costs at most $C_R(1+l)^C$ when summing coordinate
indices by the classical derivative bounds and the size of
the read. These bounds include derivatives of coordinate
transports, by differentiating their paths. Thus with the
discount $b^{-A k}$ at derivative order $k$, for example
$A=20$, the strict exit margins persist. A concatenation
through several scales has the sum of the scaled lengths.
The read margins sum geometrically. At every step a free
noise pair has radius one. For a short bare start the bound
is $C_R d$ and the incoming degree is bounded.

We record the locality of the factors taken out of the integral.
This is necessary for using the same construction at the next
entrance. Besides constants and the value of the short scalar
at $d_\nu$, these factors include the Haar and pin constants,
$\det B$, the odd pivots and the last external quadratic.
For an odd pivot $H_1$ use $\frac14\Tr\log(H_1^*H_1)$
for the log modulus of its Pfaffian. For a real diagonal
block use $\Tr\log B_{aa}$. The external quadratic is a
Schur complement. For each of these formulas there is a
short sum and a series of terms on walks, the latter of
incident size $b^{-J/4}$ with two derivatives and block
weight $b^{10\tau k}$, by enlarging $D_0$ as follows.

For an elementary pivot the spectral interval of $H_1^*H_1$
is contained in $[c_R,C_R]$ by the inverse bound. The matrix
has bounded exponential rows and columns. Take a contour
around the interval in the right half-plane. For the resolvent
of this matrix, or of $B_{aa}$, form an approximate inverse
$W$ row by row, compressing the matrix to a ball of radius
$l/8$ and cutting the inverse row at $l/16$. The compression
has the same spectral bounds. Conjugation by a small exponential
of distance gives a uniform exponential bound on its resolvent,
including two derivatives by the inverse identity. Thus for the
resolvent equation $W(z-D)=1+E$ each row of $E$ costs
$C_R(1+l)^C e^{-cl}$, also after two hits. This follows by
multiplying the omitted row tail by $z-D$, since the retained
part cannot reach the compression boundary. Here $D$ is the
matrix on the contour and the original truncations are taken
small enough for this assertion. Sum
$\sum_{h\ge0}(-E)^h W$ and integrate against
$\log z/(2\pi i)$ on the contour. The first term is short.
Each further multiplication visits at most a fixed number
of new blocks and pays the displayed error. A diagonal sum
rooted at any visited block costs at most $C_R(1+l)^4(h+1)$
times the row and column product bounds. For elementary spin
pivots in a long string do this in the units of that elementary
output, before projecting. One can truncate the stationary
fields at their own steps and compose those local maps, with
total margin at most $l/100$ in final units. The external
quadratic uses the inverse series already estimated, cutting
its walks at $l/10$. This proves the assertions. There is
no choice of a Pfaffian logarithm in the real scalar formula.
The log modulus of a product adds, and the full body is
positive by Theorem~\ref{fw:main}.

\paragraph{The scalar on the chart.}
Use the short scalar in \ref{pr:low} and all the ordinary
pins. Include the local Haar Jacobians. Remove the value at
$z=0$ and add $|z|^2/2$ to the logarithm. The resulting
function is a sum of short functions bounded by
$C_R(1+l)^C b^{-1/2} (1+T)^3$ per block, $T=b^{1/32}$.
Here and below a short function at the output occupies a
bounded number of blocks independent of $K_0$, by projection.
We justify this bound without a uniform estimate on the
individual short summands at entrance.

Order is immaterial in the following localization. Write $u$
for the list of left logarithms relative to $d_\nu$ and $J_0$
for the short log integrand. Use
\begin{equation}\label{pr:gradient}
 J_0(u)-J_0(0)=\sum_a u_a\int_0^1\partial_a J_0(tu)\,dt .
\end{equation}
Each derivative uses only short summands containing $a$.
Collect its whole sum. By \eqref{fw:reg}, \eqref{fw:regb},
\ref{pr:low} and the pin bounds in the proof of
Lemma~\ref{ct:input}, its value at zero is $O_R(1)$.
Indeed the leading gradient vanishes at $v^*$, its change
costs $C_R b^{1-J}$ and all strength differences are bounded.
Its differential along the segment differs from the row of
$-b\mathcal E_{vv}(v^*)$ by at most
$C_R(1+b\|u\|_\infty)$ in absolute sum, using left coordinates
at the two origins. This uses the third derivative of the
classical cost, the second derivatives of the remainder and
the tail estimate in \ref{pr:low}. The Haar terms have bounded
derivatives. Put $u=b^{-1/2}Bz$ and collect the linear and
quadratic terms at their first noise index. The quadratic
coefficient after addition of the Gaussian is $O_R(1/b)$
in rows by the factor identity. The integrated remainder
in \eqref{pr:gradient} has the asserted bound since
$\|u\|_\infty\le C_R T/\sqrt b$.

Here is a version of the grouping with only two derivatives
of the old short sum. Telescope $J_0$ from zero by switching
one slot at a time. Average over the orders, using independent
uniform ranks. Only relative ranks in the read of an increment
matter. From each increment subtract the corresponding increment
of the quadratic polynomial with Hessian $-b\mathcal E_{vv}(v^*)$,
locally truncated. For this truncation use the stationary
Hessian evaluated on the folded box at its first index,
cut the second index and symmetrize, with the same margins as
for $B$. The error is $C_R b^{-J}$ in rows by the Hessian
agreement in Lemma~\ref{ct:hessian}. Its two derivatives are
bounded by the classical order-four estimates. The preceding
gradient bounds, applied on the single-slot segments, give
the same size for the remainders. Keep the subtractions there
as functions of the physical logarithms. Add the polynomial
back in $z$ and combine with the Gaussian. The two partial
derivatives of each increment at fixed physical slots cost
at most $C_R b^2(1+l)^C$, by the two-derivative bounds on
the whole short sum at the intermediate arguments. Those
arguments are in the chart with slack, even with an arbitrary
subset switched. For the old scalar use the original
exponential of the tail separately. Thus the small bound
holds with the derivative discounts. The order average
uses local formulas common on embedded supports.

Collect the short quadratic at each pair of ends. Its difference
on the chart from the stationary quadratic has the bound
$C_R(1+l)^C(T/\sqrt b+1/b)$ per block before substitution,
by \eqref{fw:regb}, the classical first derivative rows and
\ref{pr:low}. This calculation includes the spin pins as in
Lemma~\ref{ct:input}(iii). The partial derivative bounds follow
by the same collection or by holding the bottom argument fixed.
Old terms of degree at least four can always be held fixed.
On changing slots keep the scalar difference of the short
sums as one exponent per connected changed region, with its
actual sign. At fixed physical links the old scalar values
are fixed. No separate Lipschitz estimate on a rough edit
is involved.

\subsection{Three costs on a prescribed set}\label{pr:prices}

We use a smooth partition on raw slots. Let $t=b^{1/40}$.
On each auxiliary block $x$ let $T_x$ be a product of smooth
radial functions of $\sqrt b\log(v_\nu d_\nu^{-1})/t$,
one up to radius $1/2$, zero from radius one, between zero
and one, extended by zero. Insert $T_x+(1-T_x)$ at each
block. For the set $F$ where the second term is taken retain
the physical slots $v'_F$ in Haar measure and insert dummy
Haar densities $a_x(v_x)$ of mass one supported within
the half balls. Use a smooth bump in the quarter ball per
slot, normalized by Haar invariance. Its derivatives through
two hits can be bounded by $C_R b^{2k}$ times a normalized
larger bump at each hit slot. This follows by scaling in
the exponential coordinates. Keep the other dummy factors
unchanged. Use $v'=v$ off $F$.

Apply \eqref{pr:chart} to the \emph{entire} reference list $v$.
All its physical slots are within $t/\sqrt b$ of their centres
on the unexpanded product. The inverse has absolute rows
bounded by $C_R$ by Lemma~\ref{ct:hessian} and its inverse
series. Thus $|z_\nu|\le C_Rt<T$ on this product. In replacing
Lebesgue measure by \eqref{lo:cutgauss} divide by
$c_\nu e^{-|z_\nu|^2/2}$ only. The unexpanded product
therefore gives the exact measure, with a constant determinant
in $z$. In particular there is no boundary between two
principal determinants. Unused physical and auxiliary variables
can always be retained with probability mass one.

Write $f=|F|$. Allow also $n$ restored output blocks in the
calculation of a cover, with $W=Y^A$, $V=Y^\natural$ as in
Section~\ref{ct:change}. For a regular calculation use
$W=V=Y$, $n=0$. Keep the likelihood \eqref{ct:likelihood}
with the present tests. Use the short scalar difference only
in $H^0$, keeping the old scalar tails for expansion. Their
omission costs at most $C_R b^{-10}(n+f)$ in either direction
in the logarithm, since only tails incident to a change or
its repair occur. At a bare start use the Wilson body.
Here is the needed extension of Lemma~\ref{ct:charge}.

\begin{lemma}\label{pr:charge}
Allow up to two derivatives on the smooth factors at fixed
physical arguments, with the discounts above. At a differentiated
failure test retain the closed outer event beginning at the
half radius. Take the measures $\pi^+$ in place of $\pi$
on the read. In \eqref{ct:charged} one may then use the bound
\begin{equation}\label{pr:three}
 \prod_{Z\in A}g_Z\,
 \exp\{C_R(1+l)^C(n+f)-c_R b^{1/40} f_1
                   -c_R b_i q-c_R b e\}.
\end{equation}
Here $f_1$ counts failures outside a fixed enlargement of
the restorations. At $n=0$, $e=1$ is permitted if one
specified mask test is outside its inner plateau, including
a transition, or if an intermediate face constraint fails.
Take $e=0$ otherwise. At $n=0$ one can charge $q$ specified
old rough blocks even below the age for the old price, provided
the stationary bottom has the strict $v_{\rm a}$ margin.
On an initial use of the bare integrand without a cover take
$q=0$.
\end{lemma}

\begin{proof}
In the proof of Lemma~\ref{ct:shrink}, the divergence estimate
before the final choice of radius gives
$C\exp(-c b h^2)+C(1+\log b)^4 e^{-c b}$ for a displacement
greater than $h$ at the target. This follows by Markov's
inequality for the exponential moment there, retaining the
complement of the fixed balls in (B). Use first
$h=b^{-1/2+1/48}$, then any sufficiently small fixed $h_R>0$.
In the second application take $h_R$ so that $C_R h_R$
is below the neighbourhood in Lemma~\ref{lo:collar} and
below the old face margin after conversion from slots.
The same successive conditioning and completion as in
Lemma~\ref{ct:shrink} works with this choice. Indeed the
displacements to be continued by zero on each successive
grid are at most $C_R h_R+C_R e^{-cH'}$ for the box radius
$H'$ there, by the section rows. Take $h_R$ small for all
these finitely many inequalities. The enlarged boxes fit
within $l/4$ in final sites by increasing $D_0$.
This proves the two conditional bounds $e^{-b^{1/40}}$
and $e^{-c_R b}$, respectively, after the union over
$C_R(1+l)^4$ slots. The second applies to a failed plateau
because all the tests near a stationary history are one,
and to a face constraint by the strict margin. It applies
to the witnesses in a specified old block by the bottom
margin. A bounded colouring of the projected old blocks
with these boxes suffices, with the bound allowed to depend
on $R$. At $n>0$ use the old price of Lemma~\ref{ct:input}(i)
at the induction length.

We explain the measure comparison for the smooth Gaussian
cutoff. Use a product with normalized $\pi^+$ at the slots
in the near read, and $\pi$ elsewhere. The cost of the
normalization is at most $\exp(C_R(1+l)^4(n+f)e^{-T^2/4})$.
In Lemma~\ref{ct:insert} use this product both for the
comparison and for the reference scalar law with its small
exponent. The proof uses only the product tails and the
uniform scalar bounds, which hold through $2T$. In particular
conditioning on the near read leaves the distant test
coordinates unchanged. On returning to physical variables
there is an extra cutoff density bounded by two per near
slot and by one elsewhere, after cancelling the constant
normalizers in the ratio. On all successes it is exactly
one. This proves the same numerator upper and denominator
lower comparisons as in \eqref{ct:ratio}. Use the larger
bumps at the hit dummy slots, still of mass one. The only
nonconstant pin derivatives at fixed raw slots act on
the last output or its smooth reference. The logarithmic
bounds of \cite[Proposition \avn{ind:K}]{Averaging} apply to their
positive local factors, also after branch averaging.
Closed annuli replace the differentiated smooth tests.
The additional polynomial counts are absorbed in
\eqref{pr:three}.

For the avoidance argument use independent uniform random
variables for the soft tests, with success probability $T_x$
at fixed physical data. The same bounded neighbour induction
in Lemma~\ref{ct:charge} gives its factor
$(1-2p)^{-C_R(n+f)}$. The exterior weight in \eqref{ct:ratio}
deletes the fixed neighbourhoods of all failures, including
the witnesses being charged. Its oscillation on a block costs
$O_R((1+l)^4)$. The separated failures give their first
conditional bound in the numerator, the old blocks their
second or the old price, and the additional test its fixed
tolerance bound. Apply H\"older with powers three to these
three events under the resulting probability. The single
product of prices has already been used in restoring the
positive density. This proves \eqref{pr:three}.
\end{proof}

\subsection{Summing the products}\label{pr:sum}

In this subsection the entering density is first $P_i$ on
both sides. Write $I_j$ for the result with just the tests
between $i$ and $j$. On this side we can insert the indicator
that the old comparison list is empty, by Lemma~\ref{lo:collar}.
For a short start use the identity range of the bare filling
instead. In particular we can keep the cover convention on
both sides, including its arguments in any ordinary reading.
At $i=0$ a comparison using a vacant cover member uses the
cover of Section~\ref{ct:cover}. A comparison with the
unaveraged bare insertion uses the original random integrand
instead.

The body of $I_j$ is positive. In the history integral
at zero external generators the fixed-link weight is
nonnegative by \eqref{lo:pivot}. Inserting the earlier
tests can only decrease it and gives the strictly positive
body in Lemma~\ref{lo:positive}.

\begin{lemma}\label{pr:one}
The bounds \ref{pr:low} to~\ref{pr:tag} hold at all levels.
For $P_j$ and $I_j$ there are products as in
Lemma~\ref{lo:cut}, with the conventions of
Section~\ref{pr:start}. The conclusions about the logarithm and retained
kernels in Lemma~\ref{lo:root} apply to this pair.
\end{lemma}

\begin{proof}
At zero use the grouped powers at the end of
Lemma~\ref{lo:return} and the restoration differences in
Section~\ref{ct:cover}. All entries of a grouped power have
uniform absolute majorants before taking a product. Thus the
same proof gives the coefficient suprema in \ref{pr:tag}.
The Wilson factor is the price product and the higher
logarithm vanishes. For \ref{pr:low} split the quadratic
walks at $l/10$.

Suppose the bounds hold at entrance. Use the change of
Section~\ref{pr:reference}. In the notation of
Lemma~\ref{ct:gas}, use the scalar and spin increments
of that section, and $T_x-1$ on the blocks not in $F$.
Keep the short scalar changes and the prices together in
$H^0$. Use the exact old list on the actual slots, with
every old coefficient divided by its prices. Include a
vacant tag in forming the list, supplying just its prices
in $H^0$. Use only its local portions in the product.
The short quadratic changes on $F$ and on restorations
cost at most $\exp(C_R(1+l)^4(f+n))$ for short
substitutions. Indeed each row has bounded absolute sum
even in entry suprema by \eqref{fw:core}, summing over
centres at a smaller rate, and the quadratic tail in
\ref{pr:low} is small. Outside the regular range use
the repaired field and the old coefficients or the bare
grouped series. Raw pin transports are orthogonal. Long
substitutions on these changes are expanded with their
walks. For higher terms on changed slots one may take
the term at the repaired configuration directly, with
the same bounds as at the unchanged configuration.
The reference exponent contains only the short scalar and
the stationary quadratic. An old scalar tail, for instance,
can be written as its value on the chart plus its difference
on the changed field.

For $n=0$ group the blocks of $F$ first, joining their
fixed enlarged neighbourhoods when they touch. Include
the margins for all the mask tests, all the lower face
tests and the old cluster decisions. In the absence of
a change all these tests pass on the whole Gaussian
domain, by the strict margins and $2C_RT/\sqrt b=o(1)$.
For each group $D$ let $M_D$ be the product of its tests
and the indicator of an empty old list there. Assign each
affected test just once. On the $I_j$ side write
\begin{equation}\label{pr:tel}
 M_D=1+\sum_{a}(m_a-1)\prod_{a'<a}m_{a'},
\end{equation}
where $m_a$ are the individual tests in this product.
A local order or an average over orders suffices. Lower
face indicators are at fixed physical links, and the
output indicator is dropped on the domain of evaluation.
If the old list is nonempty we may instead keep this
group on the full side only. It has an old witness.
The same is true for a changed entering repair in an
ordinary reading. For the bare filling the draw is common
and the arguments agree wherever the mask passes.
A differentiated summand of \eqref{pr:tel} still requires
a failed inner test, including its closed boundary.
The number of choices, also for two hits, is polynomial
in the size of $D$ and $l$. This gives the indicator $e$
of \eqref{pr:three} for every part distinguishing the two
products. If there is a prescribed portion, charge all its
blocks by $q$ instead. A changed argument that also affects
another factor belongs to the same connected part.

Expand the other even exponents by their exponential series.
Give each occurrence its whole projected read with the
substitution paths and comparison walks. Include the
neighbourhoods deciding the physical arguments of that
occurrence. Group by intersection, exactly as in the
factorization in Lemma~\ref{ct:gas}. A selected change
which reads two failure groups joins them. All other
choices can be made separately, since conflicts of old
members are precisely intersections of their tags.
In particular a vacancy spanning two groups imposes the
specified portions there, without joining them. The
factorials split by interleaving the occurrences.
This gives \eqref{lo:gas} before integrating the held
variables, with the same substitutions on both sides.
The logarithm uses the second connected expansion of
Lemma~\ref{ct:insert}. In this second expansion different
occurrences have separate integration copies.

\paragraph{Absolute sums.}
Here are quantitative details including the induction on
coefficient suprema. Temporarily give a degree $m$ the
additional weight \eqref{pr:power}, counting also noise
generators before contraction. The weight is submultiplicative
and can only decrease on contraction. At a change keep its
entire nonsmall short polynomial exponential together in
ordinary leg norm, then allow $b^H$ for the result, once
per changed region. This convention is valid also for a
product of several such polynomials. No exponential of
$b^H$ is taken.

Give each ordinary small object on $k$ blocks the auxiliary
weight $b^{8\tau k}e^{40k}$. Use bounds with the discounts
for up to two hits. One can sum the jets with factorial
denominators, since then the product rule is submultiplicative.
For large $b$ the following are bounds per incident block.
\begin{itemize}[nosep]
\item The short scalar and quadratic increments cost at most
$b^{-1/5}$ in total. Indeed $T^3/\sqrt b=b^{-13/32}$,
a quadratic costs at most the additional $b^{1/10}$ and
the number of sites in each fixed enlargement is
$C_R(1+l)^4$. Old scalar and quadratic tails cost at most
$b^{-10}$. For an old set of $k'$ blocks use
\[
 8\tau k\le 16\tau C_0+
                   \tfrac14\tau(k'-K_0)_+
\]
before escapes, by the projection choices. At a given
output block one can root the old sum at one of $C R^4$
old blocks meeting its fixed enlargement. This count
includes short axes.
\item The sum for the old higher occurrences is at most
$C_R b^{-1/20+16\tau C_0+o(1)}$. Indeed
$b^{h(m)}/b_i^{h(m)}\le 1+O_R(1/b)$ even at unbounded
degree. The substitution costs less than one relative to
the original weight for every leg. Keep the original
coefficient supremum separately for each monomial.
The projection count and the preceding inequality now
apply.
\item An escape of length $D\ge l/10$ pays
$C_R e^{-cD}$ in the reduced row sum. The weight on the
new blocks consumes at most half of this exponent by
the choice of $D_0$. One can charge $b^{-J/8}$ for an
escape by reducing the truncation fraction in the
earlier constructions first and increasing $D_0$.
For incidence on the escape sum over starting blocks
within $C(1+D/l)$ block steps, using another fraction
of the rate. For $m$ legs, distinguishing a nonempty
escape costs at most $C_R m 2^{1-m}$ times its reduced
row bound relative to the old weight. This estimate
sums paths for each fixed monomial, so that no count
of monomials is needed. For a changed short exponential
use this estimate on its generating quadratic terms,
expanding only the ones with an escape.
\item Remote $T_x-1$ cost $e^{-c_Rt^2}$ per block in a
joint integral, up to reducing $c_R$. A failure requires
a noise of size $c_R t$ on the enlargement. Select
disjoint enlargements greedily as in Lemma~\ref{ct:insert}.
This proof covers the hit annuli and the enlarged
Gaussian densities. Within the fixed near regions
allow all subsets at cost $2^{C_R(n+f)}$.
\end{itemize}
For instance choose $\tau$ small enough that all the small
object sums are at most $b^{-1/25}$ above their floors.
The constants in the $o(1)$ here account only for logarithms,
fixed multipliers and the $e^{40k}$ allowance, decreasing
the spare block exponent where necessary.

We detail the use of \eqref{pr:three} with this count.
First prescribe the failure blocks and the old lists.
The number of possible old blocks is at most $C_R(f+n)$
since $L/l$ is fixed. Retain the event for \emph{all}
the old blocks on these lists. At the induction length
use the price also near restorations. At $n=0$ the
alternative in Lemma~\ref{pr:charge} suffices. Absorb
$\Theta_{b_i}^{1/2}$ per old block and the weight
$b^{C_R\tau}$ for its collar by half this price.
For a tag of length $p_0$ the remaining projections use
at most $C(1+p_0/(Rl))$ blocks per walk in addition
to the collars. The large projection ratio leaves
$e^{-u p_0/2}$ for summing the choices. Starting at
the first unassigned old block specify the tag by a
doubled tree walk and a subset of its vertices, at cost
$C^{1+p_0/L_i}$. This sums against a quarter of the
rate. For projections extending beyond the collar keep
the remaining exponential on their extra block count,
as in Section~\ref{ct:reads}. It pays the $C^k$ possible
projected trees through a given block and leaves a
small incident sum, also if rooted away from the tag.
For the shorter projections sum the supports with
\ref{pr:tag} before moving to the next old block.
No partition factorial for the old list occurs.
Selecting prescribed portions of that list costs at most
two per block. These estimates apply also starting at
a specified required block.

The near likelihood and all its differentiated majorants
are positive measures. The scalar bound in
Lemma~\ref{pr:charge} is uniform in the external arguments
after division by the prescribed output prices.
The other estimates just given are sums of absolute
coefficient majorants uniform in the slots on this
measure. Thus one may take the external supremum
\emph{inside} the coefficient sum after integration.
Only the scalar measure is estimated by changing
density. For example with one prescribed cluster and
a thin remote read its price is in this measure, and
only the cluster, its collar and the failures occur in
\eqref{pr:three}. Extending the read by $p$ sites adds
at most $C_R(1+p/(Rl))$ blocks to the fixed root for
the small attachments. This argument does not take a
supremum over the price or charge the remote read in
the likelihood.

The near costs other than at restorations are absorbed
by $\exp(-c_R b^{1/40} f_1)$, retaining a smaller
exponent. The power of $1+l$ in \eqref{pr:three} need only be four
in the exponential. The deleted volumes, changes of
oscillation and the number of candidate slots are at
most $C_R(1+l)^4(n+f)$. Each differentiated choice adds
a polynomial outside that exponential. The omitted
scalar tail costs $O_R(b^{-10}(n+f))$. All other near
costs above are bounded by $\exp(C_R(1+l)^4(n+f))$,
including the fixed powers of $b$ per changed block.
There are at most $C_R n$ possible near failures.
For $n=0$ this leaves an exponentially small cost in
$b$ for a distinction and in $b_i q$ for a vacancy,
and an additional small cost per failure. This is where
it matters that $T_x$ and the mask are different tests.

For the two remaining tree sums apply the depth induction
of Lemma~\ref{ct:insert} first to the objects just counted
and then to the gas of their disjoint unions. Namely, a
small child can be rooted at an intersection with a
parent of $k$ blocks at cost $k b^{-1/25}$ after its
descendants have been summed, with an inessential fixed
factor. The exponential of this bound is absorbed by
$e^k$ at the parent. For the prescribed output clusters
use the discount $\exp(-C'_R(1+l)^4|Z|)/g_Z$ of
Lemma~\ref{ct:gas}. Increase $C'_R$ so their sum at
an incident block is small as well. Each prescribed
cluster occupies distinct blocks and all its mandatory
collars have size $O_R(|Z|)$. The factor $e^{40k}$
covers both sums, root choices, and $e^{10k}$ on
the final components. Absolute convergence proves
the expansions by exponentiation. These estimates
also justify all bounds with two partial hits before
integration. For integrated derivatives use
Lemma~\ref{lo:hits} on each occurrence. The loss for
two derivatives of a log term is at most
\begin{equation}\label{pr:poly}
 C_R b^{12+2A}(1+l+\textstyle\sum k)^C .
\end{equation}
Indeed at most two occurrences are hit. The number
of coordinates of one is at most $C_R(1+l)^4 k$.
The polynomial includes summation over their indices.
Extra masses of $\pi^+$ contribute at most
$\exp(C_R(1+l)^4 e^{-T^2/4}\sum k)$. They fit in
the same spare exponential. One can take $P=100$
for these losses with $A=20$.

\paragraph{Return of the entrance bounds.}
For a cover undo the discounts at the prescribed coefficient
of \eqref{ct:log}. The walk estimate for $t$ in the proof
of Lemma~\ref{ct:gas} costs at most $C L n+C l\sum k$
in sites. This follows also by breaking the auxiliary
walk into pieces of length $L/4$, charging the initial
pieces to the prescribed blocks. Thus a sufficiently
small $u_0$ gives \ref{pr:tag}, since
$C_R(1+l)^4=o(\log^5 b)$.
By Lemma~\ref{ct:canonical} this fixes a presentation
for use at every subsequent entrance. The estimates
of Lemma~\ref{ct:gas} use only its tag sums and majorants
and therefore apply with this choice.

For the regular logarithm the incident sum with
$b^{4\tau k}$ is $O_R(b^{-1/25})$ before
\eqref{pr:poly}, with the weight \eqref{pr:power}
on the surviving degree. The size here may count
the sum of sizes before union. All terms on more
than $K_0$ blocks therefore satisfy the tail bound
in \ref{pr:low} even after differentiation. Add the
extracted factors of Section~\ref{pr:reference}.
Old short scalar terms at the new centre remain short
by projection. This proves \ref{pr:low}.

For \ref{pr:high} the extra loss $b^{16\tau C_0}$
at a single vertex must be avoided. Terms with at
least two small objects have bound $O_R(b^{-2/25})$.
Indeed one may multiply each small object by
$c b^{1/25}$ before both tree sums, for a sufficiently
small $c$, and then remove these multipliers. A
failure or test difference by itself costs less than
any power. A single scalar or quadratic cannot give
four legs. For a single old higher term with no escape
the output block factor is at most the input factor,
by $k\le C_0(1+k'/R)$ and $K_0>4C_0$. At least
four legs must take the mean. If its relative cost
is $p\le C R^{-1.46}$ and the remaining noise costs
at most $1/4$, the relative cost for $m$ old legs
is at most
\[
 \binom m4 p^4(p+1/4)^{m-4}\le C p^4 .
\]
For a composed substitution take the product of the
elementary means and sum the exits as in
Lemma~\ref{ct:substitution}. The bound with exponent
$1.46$ follows by the elementary choice, allowing
fixed frame conversions. The count of old incident
blocks is $C R^4$ with an absolute $C$. Thus the
linear contribution is at most $b^{-1/20}/4$ on
increasing the induction length. An escape has the
additional small factor already proved. This closes
the value induction. The derivative assertion follows
from \eqref{pr:poly} with the spare power in $P$.
All estimates used for the step required only the
old values in \ref{pr:high} and \ref{pr:tag}.
For the shorter bare starts there are no old higher
terms, and one uses the actual bare integrand as in
Lemma~\ref{ct:input}.

The blocks and paths are kept throughout these operations.
In particular the short sum in \ref{pr:low} counts the
support of an occurrence before collecting at a coordinate.
Truncations by folding, compression and order averaging
are common local formulas. If an identification fails,
the term retains the path to the first failure. Embedded
terms on unchanged signed circles have exactly the same
integrands after the seam changes. This proves the
assertions for the current packet, with $a$ any sufficiently
small multiple of $\tau/D_0$ in \eqref{lo:activities}.
\end{proof}

\begin{corollary}\label{pr:coeff}
The full regular action satisfies the coefficient assertion
of Lemma~\ref{lo:cut}.
\end{corollary}
\begin{proof}
For $m\ge20H$ use \ref{pr:high} after differentiation.
The sum per block costs at most $b^{P-H-1/20}$.
For the finitely many smaller degrees use
\eqref{fw:core} and \eqref{fw:long}. At one core centre
the tuple with its differentiated links at maximum
distance $h$ has bound $C_m b^{-1}e^{-\nu h}$,
with at most $C_m(1+h)^{4(m+2)}$ choices through
two hits. Frame changes cost only another polynomial
and a fixed degree constant. For a long term on $U$
the count is at most $C_m(1+L_i|U|)^{4(m+2)}$,
absorbed by half its length weight. Summing over
centres and blocks gives $C_R N/b$, which suffices.
The argument for rows retains a smaller exponential
in the distances. In the high degrees use the diameter
bound $C l k$ and decrease the block rate, taking
the site exponent small enough also on $k\le K_0$.
For these finitely many block sizes one can spend
$b^{(H-P)/2}$ on this weight.
For the smaller degrees at one use the agreement part of
\eqref{fw:core} on the common cube together with the row
bound, taking their geometric mean before counting tuples.
For \eqref{fw:long} use the common reads in
clause~\ref{fw:l-lift} of Theorem~\ref{fw:main}.
On a cylinder the exact decomposition used in the product
is always that of Lemma~\ref{pr:one}. The fixed-degree
count uses only the numerical bounds on each grid.
\end{proof}

\paragraph{Common expressions at one.}
Here is the lift convention also for the later iterations.
Fix the rooted tilings on the lift. Use the expression for
each exact connected read, including its path and decision
margins, from any admitted embedding with the same local
data. Omit a read with no such embedding. The choice may
be made per block set, since after including the margins
all internal labels on that set are decided there. This
follows inductively by keeping the complete projected input
reads, also in the folds, scalar subtractions and changes
of root. Keep any common short circles in this rule.
There are at most $C^k$ block sets of size $k$ at one
block, by doubling a tree. For each set bound its absolute
sum on one realizing torus. The spare $b^{\tau k}$ in
the product sums pays this count, decreasing the rate.
For a tail with a threshold $K_0$ spend half the spare
block rate above the threshold and allow a fixed factor
$C^{2K_0}$ below twice the threshold. A failed comparison
retains the walk from the root to the failure, hence the
incident tail beyond distance $h$ costs $C_R e^{-c h}$
times the incident bound at a reduced rate. This construction
requires no volume estimate for integration on the lift.

\subsection{The map on an entering difference}\label{pr:map}

Write $\mathcal T F=I_j[F]/I_j$ for the current masked
integration starting with the full $P_i$. For a sum $U$
of even local terms put
\[
 \mathcal B(U)=\log(I_j[\exp U]/I_j).
\]
In this notation take the log of the quotient of integrals.
All scalar constants can be taken out first. We record three
details about applying Lemma~\ref{pr:one} over longer strings.

\begin{lemma}\label{pr:long}
For any fixed sufficiently large length $s$, the following
assertions hold above floors depending on $s$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The difference $\log I_j-\log P_j$, centred in
degree zero, has integrated incident bounds $C_R e^{-c_* b}$
through two derivatives, retaining a positive fraction of
the length weight in Lemma~\ref{pr:one}. Here $c_*>0$
can be fixed before $s$.
\item The operator $\mathcal T$ has the comparison of
Lemma~\ref{lo:box}, with the first two derivatives and
displaced Hessian. For the leading operator use the classical
history with all $z_l=1$, the product of its spin means
and the sum of its transported noises. Its errors on a core
are $C_R(1+L)^C b^{-1/4}$ times the unweighted two-derivative
norm. The long and preliminary bounds of Lemmas~\ref{lo:box}
and~\ref{lo:root} hold for the same operation.
\item Suppose $U$ is a sum with one core per site of
radius $200L_i$, with coefficient sum of suprema at
$2\kappa$ bounded by $E$ at each root. Allow also terms
rooted there of length $p\ge 30L_i$ with summed bound $E$
including $e^{w p}$, for fixed small $w>0$. Use site
coordinates or the frames of \eqref{MX:core}. For $R$
sufficiently large for $w$, $E\le b^{-10}$, the part of
$\mathcal B(U)$ beyond $\mathcal T U$ has integrated
incident bounds $C_R b^{P+10}E^2$ with two derivatives,
including a fixed fraction of the length weight of
Lemma~\ref{pr:one}. Its series keeps the common reads.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) we need one fixed-tolerance event with an exponent
independent of $s$. For a specified old witness use (P2)
once at its own age for $s\ge r_0$. For a mask witness
use the one-step fixed-tolerance estimate in the proof
of Lemma~\ref{pr:charge} at the \emph{actual} parent.
Here are details of the localization. Around the test take
a patch including its fixed reads and the $8H'$ enlargement
of Lemma~\ref{ct:shrink} in parent units. Continue upwards,
at each step taking all ancestors and another such enlargement,
including the fixed tree margins. In final units this costs
at most $C H'$ by geometric summation, inside the deletion
used in \eqref{ct:ratio}. Start downwards at the quiet top.
At each step continue the current parent patch by folds.
Take a fixed tolerance small enough for success in every
tree. Use groups of $s_f$ descents, fixed before $s$.
Starting with $K\le v_0$, compare the next $s_f$ images
with the classical descent of the folded parent on success.
The difference on the inner patches is at most
$C_{3^{s_f}}(h+e^{-cH'})$ by the section rows and agreement,
where $h$ is the fixed one-step tolerance. The classical
bottom has $K<v_0/4$ and all intermediate fields are
strictly inside $K<v_*$. Thus the calculation restarts
with $K\le v_0$ on the next patch. The same proof works
on a last shorter group. Conditional on the younger fields,
the one-step exception costs $e^{-c b_l}$ per slot before
testing the slots on that step. There are $C_R(1+l)^4$
slots in these patches. The union bound gives the assertion
with a fixed exponent, since $b_l=b+O_R(1)$.
Use this bound on the one distinguished test in the
connected logarithm, sharing by H\"older as in
Lemma~\ref{pr:charge}. All other failures pay the shrinking
cost. Common terms cancel, and \eqref{pr:poly} is absorbed
by decreasing the fixed exponent.

For (ii) use the proof of Lemma~\ref{lo:small} with
Corollary~\ref{pr:coeff} and the full entrance. At a long
fixed length local convexity at the stationary point
suffices. Indeed the contribution outside a sufficiently
small fixed neighbourhood in sup norm costs $e^{-c_R b}$
on $N\le b^{10^{-5}}$, by the fixed-tolerance proof of
Lemma~\ref{pr:charge} and \eqref{lo:vol}. One can equally
use \eqref{ct:price} and \ref{pr:tag} for that absolute
bound. The normalization at the stationary point differs
from the true full body by at most $\exp(C_R N\log b)$
in either direction by \eqref{fw:eps}, \eqref{fw:reg}
and stationarity. Indeed the leading costs agree by
\eqref{lo:class}, the strength differences are $O_R(1)$,
and each Gaussian determinant and pin normalization costs
at most $C_R\log b$ per slot.
Inside this neighbourhood \eqref{lo:convex} follows by
the same Hessian factorization and continuity. Consequently
the Gaussian tail proof there applies. The stationary
spin translations at $z_l=1$ compose exactly by
\eqref{fw:Dcl}. Their combined noise uses independent
pairs per elementary interval as in
Lemma~\ref{ct:substitution}. The sum of their relative
exit costs is bounded by $\sum_{k\ge1}8^{-k}$.
The changes of the actual pins are $O_R(1/b)$ in the
remaining exponent through two derivatives. Thus all
bounds in \eqref{lo:remain} to~\eqref{lo:ratio} apply.
The fold and splice of Lemma~\ref{lo:box} use only this
finite result and the preliminary bound. For an arbitrary
root project it to its ancestor. Its offset in that cell
is allowed in the stationary rows, and adds at most two
to distances in output units.

For (iii) multiply $U$ by a complex parameter $t$.
Drop \eqref{pr:power} throughout. Use ordinary leg weights,
with the exit margin from $2\kappa$ to $d$ of
Section~\ref{pr:entrance}.
Use the exponential series in the same product, keeping
its summands on the actual repaired slots. On mask support
this is exact. The projection count in Lemma~\ref{pr:one}
costs at most $C_R(1+l)^4$ possible roots per block and
a fixed power less than $b^{1/2}$ on the projected core.
For a long tree use $C(1+p/(Rl))$ blocks, spending at
most $wp/2$ on their weights by increasing $R$. The same
escape estimate applies. Thus the additional object sum
is small on $|t|\le b^{-3}/E$. The derivative bound on
the integrated log there is $C_R b^P$ by \eqref{pr:poly}.
Cauchy's coefficient formula on each label and the
geometric sum from order two give (iii). The coefficient
of $t$ is $\mathcal T U$ by differentiation. This proof
uses no derivatives of $U$.
\end{proof}

\subsection{Transport of the earlier tests}\label{pr:stability}

Put $U_i=\log P_i^\circ-\log P_i$ on quiet arguments,
subtracting its scalar at one. In particular $U_0=0$.
Here $P^\circ$ has one mask at every step. The sign of $U$
is the opposite of that in \ref{MX:input}(ii). Positivity
in Lemma~\ref{lo:positive} fixes the scalar logarithm.
Modulo a number the exact recursion is
\begin{equation}\label{pr:rec}
 U_j=\log I_j-\log P_j+\mathcal B(U_i).
\end{equation}
Indeed the mask in $I_j$ forces the entering argument to
be quiet. In this section use this equation over a fixed
long interval. The length will be chosen after $c_*$ of
Lemma~\ref{pr:long}. There are $R^4$ old roots per new
root. A bound for a single marked function without the
appropriate powers of $R$ would not suffice here.

\paragraph{The norm.}
Use one root $x$ per term and take the supremum over
roots after collecting the core there. For a core use
\eqref{MX:core} at radius $2\kappa$ with rates
$0<\gamma<\mathsf a/20$ and small direction radius $\rho'$.
We can use the coefficients in site frames, with signed
seams, taking all directions on the original links.
We use the full sum of coefficient suprema. A change to
coordinate paths based at $x$ in a calculation is included
in the row allowances. Take $W$ to be the supremum per
root of the sum on long terms with weight $e^{w p}$ and
the unweighted two-derivative norm $U(F)$ of
Section~\ref{in:strengthening} at the same leg radius.
Use actual connected trees with the root included.
A core reads within $200L_i$ and a long term can be
required to have $p\ge30L_i$, moving shorter trees to
the core. All fixed collars count in these conventions.

Use $H_4$ for the core norm in degrees at least four,
$S$ for the scalar norm after centring each term at one.
In the quadratic at each root subtract its value at one
returned on coordinate transports between the two ends.
Indeed each coefficient in colour there is a multiple
of the invariant tensor by simplicity. Use both orientations
with equal weights, with opposite paths on reversal.
For displacement ties use equal shares. These rules give
the original coefficient at one, with the sign included
in undoing and restoring a seam. Denote the remaining
core norm by $K_2$. For the flat subtractions collect
the whole matrix at the first end, retaining the usual
factor $1/2$ in the quadratic. Use
\[
 J=\sup_x\sum_y e^{4\mathsf a d(x,y)}|D_{xy}| ,
 \qquad T=\sup_x\left|\sum_{d(x,y)<n_i/4}
                         D_{xy}^{\rm loc}\right|,
\]
where $D$ denotes this flat difference and the superscript
undoes the seams. Fixed fibre and leg factors can be
included in both norms. Use the maximum distance throughout.
In splitting a new core project to within $40L_j$ before
changing the flat roots. This is possible by the projection
count in Lemma~\ref{lo:root}, taking the free collars small
against $L$ and cutting the additional length at a sufficiently
small fixed multiple of $L$. The remaining terms use their
paid lengths. In particular the returned paths and both
ends still fit the core. Path derivatives cost
$C(1+d)^2 e^{2\gamma d}$ and agreement costs at most
$2e^{\mathsf a d}$, covered by the flat weight.
Terms are gauge invariant by the local change of variables,
as in Lemma~\ref{ct:gas}. One may group whole fibres in
each walk. The frames used for a fold are pulled back with
the fold. Centre only after forming the scalar sum at a
root. Write $E=H_4+J+K_2+S+W$.

\begin{lemma}\label{pr:mass}
After the level of the bare mesh, for $E$ sufficiently
small,
\begin{equation}\label{pr:eliminate}
 T\le C(H_4+W)+C(b_i^{-1}+e^{-c n_i}+E)E .
\end{equation}
The constants may depend on the rates and the leg radius.
\end{lemma}
\begin{proof}
At one use the whole quadratic of $U_i$ temporarily.
At $3^i$ divisible by the bare mesh, translations on
this grid lift to translations of the mesh. The inversion
of all four axes preserves it. These statements hold
for the masks by the product over trees. On spinors
inversion acts by $\Gamma$ up to a sign, since it
reverses every $\gamma_\mu$ and preserves $C$.
Lift the inversion at the row origin, changing seams by
signs. Thus the short displacement sum of the whole
quadratic commutes with $\Gamma$. The contribution of
long terms is at most $C W$. Indeed for incidence at
a given leg sum over roots within $C(1+p)$, using
half the tree weight. The same argument, using the leg
weights for cores, gives the incident norm
\eqref{MX:norm} at a smaller radius and rate for all
positive degrees at one, with bound $CE$. Here in
evaluating a coefficient at one we need retain only
its legs as support. In particular a scalar rooted
far away never enters the rotation estimate.

Apply the relative rotation of \eqref{MX:gen} and \eqref{MX:dlog}
to the full density written relative to the restricted
one, with initial logarithm $-U_i$ modulo its scalar.
At one the restricted density has index zero by
\eqref{MX:exact}. Both densities return at
$\alpha=\pi/\hv$ by Proposition~\ref{P:chiral} and
Theorem~\ref{IX:T}. We give the linear approximation
needed in the two-leg part. In the generator replace the
restricted action by the free quadratic $D_i^0$ with signed
periodization, put $a_i=1$, and drop the nonlinear term.
The error on the rotated logarithm in positive degrees
is at most $C(b_i^{-1}+E)E$. Indeed the perturbation of
the generator coefficients has norm $C(b_i^{-1}+E)$
by \eqref{fw:regb}, \eqref{fw:curved} and the incident
bounds just proved. The free quadratic has bounded rows
independently of the leg radius. Use the shrinking radius
argument following \eqref{MX:maj}, starting below
$2\kappa$ with a fixed spare ratio. It gives
$\dot W_z\le CE$ there, where $W_z$ in that equation
is the rotating logarithm norm. For the difference from
the free evolution use half this radius. The linear
transport term is absorbed by the same negative radius
derivative, and the two source terms are bounded by
$C(b_i^{-1}+E)\dot W_z+C\dot W_z^2$. Integration proves
the error. This use of the argument requires only initial
smallness, since the differential inequality for
$\dot W_z$ is linear while $\dot W_z\le1$.
The contribution of initial degrees above two in the
free evolution is bounded by $C(H_4+W)$ in the same way.

On a quadratic the free linear evolution acts by
substitution of $e^{i\alpha\Gamma(1-D_i^0)}$ at both
ends, modulo constants, by \eqref{MX:X}. Its row sum
on the lift is $e^{i\alpha\Gamma}$ by
Lemma~\ref{in:prop}. The error of multiplying short
displacement sums instead of matrices is $Ce^{-c n_i}E$.
In fact one of the three displacements must have length
at least $n_i/12$ in any missed or wrongly returned
product. Use the exponential rows, also for the matrix
exponential by its series. Translation invariance of the
whole quadratic identifies the sums at different first
ends. Hence its two chiral diagonal parts return multiplied
by $e^{\pm 2\pi i/\hv}$ within the preceding errors.
The off-diagonal parts vanish by inversion. Since
$\hv\ge2$, division by $2\sin(\pi/\hv)$ and restoration
of the long error prove \eqref{pr:eliminate}.
\end{proof}

\paragraph{The real descent over many levels.}
We supply the near-marginal estimate for a scalar.
Fix $0<\epsilon<1/100$. For a fine root take its successive
ancestors as roots. Put the descending links at each end
in coordinate frames based at the corresponding root.
Write $Z$ for the resulting bottom field. For a tangent
vector $h$ put $|h|_\gamma=\sup_e e^{-\gamma d(e,x)}|h_e|$
at its own level. Use the same norm for the distances of
links from one. For sufficiently large side floor the
classical descent satisfies
\begin{equation}\label{pr:real}
 |Z-1|_\gamma+
 \sup_{|h|_\gamma,|h'|_\gamma\le1}
 (|Z'[h]|_\gamma+|Z''[h,h']|_\gamma)
 \le C_\epsilon R^{-2+\epsilon}.
\end{equation}
Constants here include the fixed rates. The estimate
is uniform in the offset of the fine root. We prove it
also for $\gamma/2$.

For a fixed large ratio $r$, the first derivative at
one in these frames costs $C_\gamma r^{-2}$ on an
embedded ball. Indeed the outgoing path, the link and
the return path enclose at most $C(1+d)^2$ faces within
$C(1+d)$ fine sites, for a link at distance $d$.
Sum the curl rows of \cite[Lemma \avn{ind:free}(b)]{Averaging} against
the weighted direction. The bound before the output
weight is $C r^{-2}(1+d)^2 e^{C\gamma(1+d)/r}$.
The same bound times the maximum parent chord holds
for the linearization on parent potentials in the
parent coordinate frame, by commuting paths through
faces, with a further fixed polynomial in $1+d$.
For the nonlinear face itself use the linearization
argument of Lemma~\ref{ct:class}, \eqref{ct:frame},
with this fixed ratio. It gives
\[
 K_{\rm bottom}\le C r^{-2}K_{\rm top}
                         +C_r K_{\rm top}^2 .
\]
For the derivative, outside a fixed ball use the crude
bound $C_r(1+d)^C e^{C\gamma d/r}$ from the section
rows and paths. For the second derivative the same
bound with $2C\gamma$ holds. These include paths
across a cut of a short axis. Inside the ball cut
the parent arguments on a larger ball, using derivative
agreement from Lemma~\ref{lo:section}, and interpolate
the framed links there to one as in \eqref{in:onehit}.
The extra rotation at the root has value one in the
parent root frame. Equivalently lift the change of
parent frame constantly to descendants. The error in
the derivative can be made arbitrarily small for this
fixed $r$ by taking the chord small and the floor large.
The estimates are uniform for smaller sufficiently
small rates in the crude rows.

Choose $r$ so large that the first derivative and
face multipliers just obtained are below
$r^{-2+\epsilon/2}$ on some small chord neighbourhood.
The classical descent reaches this neighbourhood after
a bounded number of steps by \eqref{ct:size}. Add the
remainder modulo $\log_3 r$ to this initial group. Use
bounded rows on it, taking its minimum ratio above $4C$
so the output weight absorbs the growth of two directions.
Framing between groups does not change the composition,
since the gauge at the intermediate root is one.
If $p=r^{-2+\epsilon/2}$, the second derivative of $m$
successive small groups costs at most
$C_r\sum_{k=0}^{m-1}p^{m-1-k}p^{2k}$ by the chain rule.
For the value bound use the current face bound times
$C(1+d)^2$ on embedded paths. At a seam outside the
embedded ball use the bounded chord and
$e^{-\gamma n_i/4}$, where $n_i=R n_j$.
This proves \eqref{pr:real}. In particular the small
domain of the original masks need not be decreased
after choosing $\epsilon$.

Here are consequences for a core scalar $f$ of unit
norm, centred at one. Its first derivative at one
is zero by constant colour conjugation. In the two
derivatives of $f(Z)$ use the displaced convention of
Lemma~\ref{pr:long}. Then the value and both derivatives
cost at most
\begin{equation}\label{pr:twice}
 C_\epsilon R^{-4+3\epsilon}.
\end{equation}
To verify the estimate on $f$ and $f'$ at $Z$, fold
at $m=\lceil A_1\log R\rceil$ in bottom units.
On that box the actual links are within
$C_\epsilon(1+m)^2R^{-2+\epsilon}$ of one.
Interpolate the logarithms of the folded links to
zero. The entire path is quiet for large $R$, and
its length in $|\cdot|_\gamma$ is
$C_\epsilon R^{-2+\epsilon}$ by the polynomial
path bound and the weight. Two derivatives at unit
scale cost a constant depending on $\rho'$.
For values use the agreement bound $e^{-\mathsf a m}$.
For $f'$ tested on $Z'$ or $Z''$ cut the direction
outside $m/2$, using \eqref{pr:real} at $\gamma/2$
for the discarded tail. On the common directions
take a difference quotient of step $e^{-\mathsf a m/3}$
in the direction normalized in $|\cdot|_\gamma$.
The actual sup displacement is at most
$e^{-\mathsf a m/3+\gamma m/2}$, within the strict
margin. The quotient error from agreement and both
Taylor errors are $O_{\rho'}(e^{-\mathsf a m/3})$.
Take $A_1$ sufficiently large for all these errors.
Thus the first derivative of $f$ on these directions
has one gain from the field and one from the direction.
The displaced $f''$ needs only its norm and the two
gains from \eqref{pr:real}. This proves
\eqref{pr:twice}. For a pair coefficient vanishing at
one, the same argument using only its first derivative
gives $C_\epsilon R^{-2+\epsilon}$ for its value.
Its composed derivatives have at least one such gain
by \eqref{pr:real}. These arguments apply to each
coefficient divided by its norm, with the old leg weight
retained. To use framed $Z$ in the displaced term one
can frame the actual displaced links first in
\eqref{lo:move}. The path derivatives differ from
their stationary values by the bound \eqref{lo:zchange}
with a polynomial in the read radius. The argument
of the second derivative is still the actual one.

\begin{lemma}\label{pr:matrix}
For any sufficiently small $\epsilon>0$ there are rates
in the preceding norms such that for all sufficiently
large fixed $R=3^s$ the linear operation $\mathcal T$
of Lemma~\ref{pr:long}, with the output scalar centred,
obeys the following estimates. A term $o(1)E$ can be
added to each right side, tending to zero as the two
floors increase for this $R$.
\begin{align*}
 H_4'&\le C_\epsilon R^{-1}H_4,\\
 J'&\le C(1+s)^4 J+C_R(H_4+T),\\
 K_2'&\le C_\epsilon R^{-1/2} K_2+C_R(H_4+J),\\
 S'&\le C_\epsilon R^{4\epsilon} S+C_R(H_4+J+K_2),\\
 W'&\le o(1) E .
\end{align*}
\end{lemma}
\begin{proof}
Use the short and long split in Lemma~\ref{lo:box}.
Choose $w$ small against its remaining length rate and
$1/C_L$, and $\mathsf a,\gamma$ small against $w$.
The additional weights on an error on a core cost
$C_R(1+L)^C\exp(C(\mathsf a+\gamma)L)$, using twice
the value up to the last read for agreement. One may
include changing a flat root here. There are at most
$C_R(1+L)^4$ possible old roots for a given new end.
Take the rates so small that the error still tends to
zero. For an old long term the estimate before weighting
is polynomial in $1+L+p$ times $e^{o_b(1)p}$ with
the additional length paid. Projection spends at most
half the old $w p$, exactly by the walk count in the
last part of Lemma~\ref{in:matrix}. To sum over displaced
roots insert the additional count $C_R(1+p+D+L)^4$,
absorbed by the spare exponents. On a long output
use the actual projected walk, charging the rounding
when leaving the core to the additional length or the
old walk. Thus old long terms cost $o(1)E$, and new
long terms from cores have the small tail of
Lemma~\ref{lo:box}. These estimates handle $W'$.

We give details of the stationary bounds, keeping
$\rho'$ fixed. The mean from a fine generator at
distance $d$ from the old root to the last spinors
costs $R^{-1.46}$ in exponential rows, by composition
of the elementary estimates with their strict margins.
With up to two derivatives it costs at most
\begin{equation}\label{pr:exit}
 C_\epsilon (1+s)^2 R^{-1.46}
              (1+d)^C e^{C\gamma d}
\end{equation}
at a smaller fixed row rate. For the noise exit omit
$R^{-1.46}$, with the undifferentiated relative noise
cost at most $1/4$. To see this make the intermediate
frame changes in \eqref{pr:real}, rotating both ends
of each intermediate contraction inversely. For each
elementary interval the differentiated row is bounded
by a fixed constant times $(1+d')^C e^{C\gamma d'}$
at starting distance $d'$ on its grid. This follows
from the differentiated inverse and mean rows of
Lemma~\ref{lo:section}, the product rule on the frame
paths and the bounds on the two intermediate variations
in \eqref{pr:real}. Bounded initial pieces use the
crude section rows. A site reached on the chain has
$d'\le d+C+\sum h_a$, with $h_a$ the successive mean
displacements in their own parent units. Spend a fixed
fraction of the spare row rate on the polynomial and
the exponential of the displacements. At most two
elementary rows lose their strict estimate, and the
ratios there are bounded by the fixed elementary
maximum. There are at most $(1+s)^2$ choices of hits.
Sum the noise exits with the geometric bounds on
preceding means. This proves \eqref{pr:exit}. Choose
$\gamma$ sufficiently small against $\mathsf a$ also
for the constant in that formula.

For a term of $m$ legs with at least four survivors,
distinguish four means. Undifferentiated remaining factors
cost at most $1/2$ relative to their old weight. Two
hits and the choices of survivors therefore cost at most
\[
 C_\epsilon(1+s)^4 R^{-4\cdot1.46}
                      (1+m)^6 2^{-(m-6)_+}.
\]
Indeed the new leg radius weight uses just the greatest
old distance divided by $R$, up to a constant and the
row weights. The factors depending on $d$ in
\eqref{pr:exit} fit the remaining old leg weight.
Hits on the input use \eqref{pr:real}, with the actual
displaced second derivative. The same calculation
on a curved pair uses two means and one real gain
$C_\epsilon R^{-2+\epsilon}$, by the estimate after
\eqref{pr:twice}. At one its leading pair vanishes.
A scalar gives only a scalar and uses \eqref{pr:twice}.

For the agreement part let the outputs agree to $h$
in sites about the projected root. For $h\le B_1\log R$
use twice the value estimates. Beyond this distance
the following crude bound for the value difference
suffices, relative to the input norm,
\[
 C R^B e^{-c h}+C e^{-\mathsf a R h/C}.
\]
Here $B,c$ can be fixed before $B_1,\mathsf a,\gamma$.
Indeed use the proof of \eqref{in:agree}, retaining legs
out to $Rh/C$ and cutting their paths inside the
common chart. For the section use the $C^s$ product
of rows of Lemma~\ref{lo:section}. For the mean and
noise use the same product of the elementary agreement
bounds, telescoping at the first different factor.
Summing a choice of level and the possible changed
links costs at most $C^s(1+h)^C$ at a decreased rate.
On the inner old box splice the small link differences
into the first field. For large $R$ and $B_1$ the
bottom margin suffices. Apply the old first derivative
on this edit, then old agreement on the identical box.
For the sum over tuples with remote legs spend half
the old leg exponent instead. Polynomial factors from
frame paths fit the same bounds. This comparison uses
only values. Choose $B_1$ large for a bound $R^{-8}$
after weighting on the second interval, then
$\mathsf a B_1<\epsilon$. The first interval costs at
most $R^\epsilon$. Sum now over the $R^4$ old roots,
giving the three claimed diagonal bounds for $H_4,K_2,S$.
For the contributions to other rows bounded by $C_R$,
the same estimates suffice with any number of survivors.
In extracting a flat pair one may use $12\mathsf a$
on the new leg distances at fixed large $R$, since
$12/R<1/2$. Thus summation from old roots to a fixed
new end and the return of the flat subtraction cost
$C_R$. Indeed the number of projected roots at distance
$h$ is at most $C(1+h)^4$, and the separation of the
ends is at most twice the largest distance. The same
argument includes an off-centre pair of the input.
The stationary approximation is used for estimates
only. All subtractions are made on the actual compact
output, so no derivative of an infinite-range error
is given an agreement weight beyond its compact read.

It remains to estimate $J'$ from $J$. At one the
leading image is the quadratic with rows $M_u,M_v$
from the two ends. Undo signs locally. At a first end
$u$ subtract the row $M_u$ from the second row.
For $d(u,v)<n_i/4$ the subtracted part sums to the
row mass, of size at most $T$. Longer displacements
cost $C_R e^{-c n_i}J$ at a smaller rate. For the
difference, telescope on the shortest path. The
one-bond bound in \eqref{fw:rows} gives
\[
 C(1+s)^4 R^{-5/2} d(u,v)
                    e^{C\mathsf a d(u,v)/R}
\]
in the weighted row about $u/R$, using the signed
periodization of the free rows. The same proof follows
by one difference in \eqref{in:mean}, as in
Lemma~\ref{fw:free}. The first row costs $C R^{-3/2}$.
For a fixed new first end sum its exponentially decreasing
bound over $u$, using at most $C R^4$ after saving
part of the row exponent. The old weight pays for
the displayed distance factor. This gives
$C(1+s)^4 J+C_R T$ as asserted. At the identity
no link derivative of a pair contributes. Recombining
the matrix and its skew transpose costs a fixed
factor, using the same calculation with the ends
exchanged. This completes the proof.
\end{proof}

\begin{proposition}\label{pr:finish}
Lemma~\ref{lo:cut} holds with the conventions of
Section~\ref{pr:start} and the cover of Section~\ref{ct:cover}.
The conclusion of
Proposition~\ref{lo:result} follows on its stated range.
\end{proposition}
\begin{proof}
Let $\delta=\delta_G/2$. Choose
$0<\sigma<c_*/4$ and $\epsilon$ so small that
$6\epsilon\log3<\sigma\delta/2$.
Use the orders in Sections~\ref{pr:entrance}
and~\ref{pr:stability}. In particular take $w$
a sufficiently small fixed multiple of $1/C_L$,
before choosing $\mathsf a,\gamma$ for the agreement
estimate. Take $R=3^s$ large enough for
Lemma~\ref{pr:matrix} and
$C_\epsilon R^{4\epsilon}+C(1+s)^4<R^{5\epsilon}/2$.
For this length weight the five coordinates in their
displayed order by $1,\delta',\ldots,(\delta')^4$.
After using \eqref{pr:eliminate}, all entries above
the diagonal tend to zero with the two inverse floors
and $E$, except for a possible entry from $W$.
To handle that entry give $W$ weight $(\delta')^{-1}$
instead. Take $\delta'$ small enough to put the sum
of the weighted off-diagonal entries from the bounded
part of each column below $R^{5\epsilon}/4$.
Now raise both floors and impose a sufficiently small
upper bound on $E$ for the other entries. Write
$E^\sharp$ for the resulting weighted sum.

In \eqref{pr:rec} use Lemma~\ref{pr:long} for the
source and the nonlinear error. An incident bound
with the length weight gives the required presentation
by rooting each log cluster at a site of its union,
retaining the union, and centring its scalar. One can
share it equally among all such sites. For a core
the conversion costs at most a fixed power of $b$,
including all flat projections, two directions and
agreement up to the last read. For longer reads the
extra tree, path and derivative weights fit the
remaining length rate by the choice of $w$ and the
smaller rates. Thus, while $E^\sharp_i\le e^{-\sigma b_i}$,
\begin{equation}\label{pr:step}
 E^\sharp_j\le R^{6\epsilon}E^\sharp_i+
                        C_R e^{-2\sigma b_j}.
\end{equation}
Indeed the quadratic error times any fixed power of
$b$ is $o(1)E^\sharp_i$. All linear presentations
are obtained by applying the actual short or long
kernels to the old terms. The estimates used in
choosing the weights have not changed those kernels.

Start each residue class modulo $s$ at a level
between $s$ and $2s-1$, taking $s$ beyond the mesh
depth. Use the bare start for all levels below $2s$.
The fixed exponent in Lemma~\ref{pr:long}(i) applies
also there by the one-step patch proof, since no old
list is needed. This proves the initial bound.
By \eqref{fw:drift},
$b_{j-ks}\ge b_j+\delta ks-C$ at a sufficiently high
floor. The sum of the iterated right sides of
\eqref{pr:step}, including the initial term with its
source bound, is at most
\[
 C_R e^{-2\sigma b_j}
 \sum_{k\ge0}\exp\{(6\epsilon\log3-2\sigma\delta)ks\}.
\]
It is below $e^{-\sigma b_j}$ on raising the floor.
Induction therefore proves the bound at every level.
This use of the drift allows its initial transient.

Finally in the product for $I_j$ insert $\exp U_i$
with the old scalar constant outside. Evaluate it at
the repaired arguments, identical to the actual ones
on the support of the mask. On expansion retain the
mask at each failure group, using \eqref{pr:tel} when
comparing terms without an old insertion. Every new
occurrence costs at most $C_R b^3 e^{-\sigma b_i}$
in the small object sum by the argument of
Lemma~\ref{pr:long}(iii). Since its arguments are
physical, no derivative acts on it. For this final
application only values and the old tree weight $w$
are used. The required projection condition is
$R w D_0>C\tau$, and the projected old core fits
a fixed enlargement for $R>C C_L/D_0$.
These are fixed numerical lower bounds on the
elementary ratios, independent of the later choices
$\sigma,\epsilon,\mathsf a,\gamma,s$. Take them
in the elementary choice in Section~\ref{pr:entrance}.
The small fraction of $\tau/D_0$ for $a$ and the
power $A$ are thus fixed before the marked block cut.
The unused exponential on a distinction or prescribed
portion gives \eqref{lo:activities} for some $\chi,\xi>0$,
using the minimum over the fixed elementary lengths
and short bare starts. A vacancy occurs only in the
full product and uses exactly the representatives
of Lemma~\ref{pr:one}.

All projections, including centring at one, use the
original local labels. The short sum defining $T$
enters only the estimate. Thus the lift rule after
Corollary~\ref{pr:coeff} applies also here. For the
classical rows use actual periodizations.

For Proposition~\ref{lo:result} use Lemmas~\ref{lo:hits}
and~\ref{lo:root} with the principal inverse bound in
Section~\ref{pr:reference}. Use Lemma~\ref{lo:box}
with the localization of Lemma~\ref{pr:long}(ii) for
the longer elementary lengths, now with the restricted
entrance. On the small grids its log differs by a
constant and $O_R(N^2 e^{-c b})$ through two derivatives
by Lemma~\ref{lo:root}. This changes neither the tail
nor the stationary estimate there. The actual bare start
uses no vacant tag. This gives the asserted conclusion.

For the choice of comparison lengths in Lemma~\ref{in:matrix}
use \eqref{pr:real} to~\eqref{pr:exit} before summing roots.
With $\epsilon<1/100$ the three diagonal powers for the high,
curved and scalar terms are at most
$C_\epsilon(1+s)^4 R^{-5.83},C_\epsilon(1+s)^4 R^{-4.90}$
and $C_\epsilon R^{-3.96}$ respectively. Thus $s_0$ can
be increased for that lemma at fixed small domain.
\end{proof}

\section{Changing the cutoff on a torus}\label{pt:section}

Write $q=q_0$. We use the mesh \emph{vertices} as insertion points. The cells assigned to them consist of the sites at coordinate distances at most $(q-1)/2$. Give a face one quarter of its weight at each vertex. Thus the sum $W_z$ in a cell has the full symmetry about $z$ and $\sum_z W_z=W$. Seams are read in local spin frames.

Lemma~\ref{pt:comparison} gives the finite estimates for changing the lattice. Its proof is in Sections~\ref{cm:path} and~\ref{rd:start}. We first take the limit with lattice symmetries. Section~\ref{wl:charges} obtains the rotations from the resulting fields.

The method of carrying a whole finite space by invertible matrices is due to \cite{OpenAI}. For the gauge field it is used in \cite{One}. Here the matrices include the columns of the equations, even for a comparison of empty words.

\subsection{Operators and multiplication}

We specify the sense of lattice field in Proposition~\ref{P:fields}(f). On the density it is a differential operator of bounded support. At disjoint supports one can take its transpose on $1$ for the integrated word. In particular one must distinguish the row of a total derivative from the row of multiplication by its transpose on $1$.

\begin{lemma}\label{pt:operators}
Put $a=\lambda+C^{-1}\partial/2$, with left derivatives. The entries of $a$ anticommute. Conjugation by $\mathcal R_0^\alpha$ sends $a$ to $e^{i\alpha\gamma_5}a$ and $\partial$ to $e^{-i\alpha\gamma_5^{\mathsf T}}\partial$. For a polynomial $f$,
\begin{equation}\label{pt:transpose}
 \int f(a)P\,d\lambda=\int (e^{\mathsf H/4}f)(\lambda)P\,d\lambda .
\end{equation}
This substitution factors on mutually disjoint supports. The insertion $K=\sum_i\partial_i a_i$ at a site has integral zero. If $U$ is a monomial in $a,\partial$ having $p$ letters $a$ and $l$ derivatives at that site, then
\[
 \int U K P\,d\lambda=(p-l)\int UP\,d\lambda .
\]
\end{lemma}
\begin{proof}
The canonical anticommutators give $[\mathsf H,\lambda]=-2C^{-1}\partial$. Hence $a=e^{-\mathsf H/4}\lambda e^{\mathsf H/4}$. Conjugate the substitution and the derivatives, using \eqref{CH:C}. The integral kills every total derivative. Move the remaining heat factor to $f$ by Lemma~\ref{CH:L2}. Since the generator is a sum over sites, this gives the assertion on disjoint supports. Finally $[K,a_i]=-a_i$ and $[K,\partial_i]=\partial_i$ at the site. Commute $K$ to the left.
\end{proof}

For example $\int\lambda_i\lambda_j K P=\int(2\lambda_i\lambda_j-(C^{-1})_{ij})P$, by writing $\lambda=a-C^{-1}\partial/2$ and integrating the derivatives. In a quadratic density $P$, $P^{-1}\partial_i(\lambda_iP)=1+\lambda_i(CD\lambda)_i$ for a single $i$. The right hand side generally has unbounded range. Even at trivial links restrict the free symbol to $(p,\pi,0,0)$. The Wilson kernel minus one has scalar part $2-\cos p$ and squared modulus $5-4\cos p$. The vector part of the overlap symbol contains $i\sin p/\sqrt{5-4\cos p}$, which is not a Laurent polynomial. Its square has poles at $e^{ip}=2,1/2$. Thus division by the density does not give a bounded range prescription. Also $O$ in \eqref{e:O} cannot be a multiplication operator. Its second derivative term is nonzero on a suitable quadratic monomial. Formula~\eqref{pt:transpose} gives the local prescription for its separated words.

\subsection{The columns at the initial level}\label{pt:bare}

Use the splitting of $\mathsf E_D$ by free jets, in each parity. Here and below the mesh level means the initial level with the possible centres restricted to the mesh. Write $\eta=D^0_0\psi$ for the constant source and $\alpha=d^*d\mathsf a'$ for the affine link source. A slope of the latter is read by a first difference. Impose the divergence relation on the slopes. For a smaller space of allowed affine sources restrict all the following linear functions to that space.

\begin{lemma}\label{pt:jets}
There are local gauge invariant operators $W_i$ indexed by a homogeneous basis of the physical and equation columns through $D$. They preserve the flag in the following sense. The span through each weight is stable under the signed permutations with their spin lifts, the finite chiral rotation and the antilinear conjugation $\mathsf K'$ of Lemma~\ref{L:sym}(ii). The unit is $W_1$. At weight three the two scalar operators are $O$ and its mirror. One can use
\begin{equation}\label{pt:actioncolumn}
 q^{-4}(\beta W_z-c_q)
\end{equation}
for the curvature norm at weight four, with a constant $c_q$. An equation column integrates to zero with insertions of disjoint supports. At cap four all equation columns may be taken at the single site $z$, with spin derivatives only.

At quiet links the multiplier of a column, obtained by applying it to the density and dividing by that density, has bounded growth and exponential tails as in \eqref{e:mark-quiet}. Its free row is the basis vector plus higher weights and $o(1)$ as $\beta,n_0\to\infty$. The higher entries at the free limit of an equation column are equation entries.
\end{lemma}

\begin{proof}
\emph{Linear coordinates.} Work first with the free equations. Use curvature differences and spinor differences of order $j$, of weights $2+j,3/2+j$. The highest homogeneous degree of a lattice difference is its ordinary derivative. The leading equations are closure and zero divergence for the curvature, and the Weyl equations for the spinors. In spin indices the independent components are the separately symmetric ones of types $(j+2,j),(j+1,j)$ and their mirrors. Indeed a trace between two indices in a two-dimensional spin space is an alternating contraction. Contraction of a derivative with the field gives an equation, and traces between two symmetric derivative pairs reduce to the Laplacian by commuting derivatives. The Laplacian vanishes by applying the opposite Weyl operator, or $dd^*+d^*d$, to the equations. Conversely the separately symmetric components satisfy these contractions identically.

Passing to lattice polynomials introduces no further leading equation. The free overlap symbol is analytic at zero with linear part $i\gamma\cdot p$. On polynomials its terms beyond the linear part lower degree by at least two. The Dirac operator is onto polynomials since its square is the Laplacian, which is onto by integrating twice in the first variable and iterating on the decreasing degrees in the other variables. For links take a potential for a closed homogeneous two-form by contraction with the radial vector divided by degree plus two. The equation for a correction is $d^*dA=f$ with $d^*f=0$ in the top remaining degree. This compatibility follows also for the lattice residual from the lattice divergence identity. Solve componentwise Poisson first. The divergence is harmonic. For harmonic $p$ of degree $j$ the vector
\[
 xp-\frac{|x|^2\nabla p}{2j+2}
\]
is harmonic and has divergence $(4+j-j/(j+1))p$. Thus we can set the divergence to zero. Correct downwards in degree. This argument applies with prescribed sources, using the prescribed term on the right at its degree. It supplies linear coordinates by differences, dual on the leading degree and zero on smaller degrees. The same construction for the remaining factors of a source monomial uses local differences for $\eta$ to leading order, namely the linear Dirac stencil. For the selected source below we use the full equation.

\emph{Physical columns.} Take invariant tensors in the symmetric algebra of the even letters and the exterior algebra of the odd ones, with one adjoint index on each letter. Use a basis of the range of Haar averaging in each degree. This also gives invariant lifts of any invariant quotient, by averaging a linear lift. In the actual stencils take differences of the orthogonal Lie algebra projections of $\sqrt\beta(X_p-1)$, and of $a$, with all letters transported to $z$ along bounded paths. Wick order the linear stencils before covariantizing. More precisely, subtract all internal pairings with the free lattice covariance, with the exterior signs and with alternating signs by number of pairs. For $a$ the covariance is $((D^0_0)^{-1}-1/2)C^{-1}$ by \eqref{pt:transpose}. The inverse here is the infinite lattice Fourier integral. Its singularity is at most $C/|p|$ since the free symbol vanishes only at zero and has invertible linear part on the unit sphere. The gauge potential covariance on transverse coordinates is bounded by $C/|p|^2$, by the symbol of $d^*d$. Both are integrable. The spin covariance pairs opposite chiralities by \eqref{e:GW}. Thus the subtractions have the same charge. On a shifted Gaussian the mean of the ordered stencil is the product of its means, by cancellation of the two choices for each internal pair. For $a$ in the multiplier the mean is $\psi-\eta/2$, by applying $\partial$ to the shifted density before taking the mean. The shift by $\eta$ raises weight. The coincident spin covariance of $a$ is zero since its symbol is odd. Hence the scalar columns have exactly the form \eqref{e:O}. For \eqref{pt:actioncolumn} choose $c_q$ equal to the Gaussian mean of the cell sum of squared curls. Constant curl gives $q^4$ times its squared norm. This justifies the replacement, including its unit entry.

\emph{Equations.} Select one source in each basis tensor containing a source. Lift the other letters by ordered stencils as above. A spin source in a remaining factor can be represented by the corresponding projected derivative of $a$. To insert the selected spin source put a left derivative, contracted by $C^{-1}$, outside the remaining operator applied to the density. Choose its sign by moving the selected source to the first slot and using $\partial P=-(CD\lambda)P$. For a link use $-\beta^{-1/2}$ times a left invariant derivative of the remaining expression times the density, with a smooth cutoff inside the derivative. The cutoff is one if all nearby chords are below $v_0/4$ and zero if any exceeds $v_0/2$. Include all mesh cubes incident on the differentiated bond and all cells that can read it in the filling. On this support the filling leaves the bond unchanged and the other filled links do not depend on it. For slopes take the corresponding linear combination at neighboring bonds, putting the parallel transports inside the derivatives. These prescriptions integrate to zero by translation invariance of Haar measure and Berezin integration. The support assertion at four follows since the least weight with a link source is $3+3/2$ and the only spin source products through four are $\psi\eta$.

For the free row, shift by the background and integrate by parts in the fluctuation. In a real Gaussian of precision $H$ this says
\[
 \E\{(H(x+u))_i V(x+u)-\partial_i V(x+u)\}
 =(Hu)_i\,\E V(x+u).
\]
For a spin derivative apply the left product rule to the whole remaining multiplier times the Gaussian. The terms with the derivative of the multiplier cancel the contractions with the fluctuation, leaving the selected source times the mean of that multiplier, with the exterior sign of its slot. This holds also for repeated sources. For links the identity is on the transverse quotient, since the linear curvature stencils kill gradients. The leading row is consequently the desired tensor. Conjugation of a spin derivative uses the inverse transpose in Lemma~\ref{pt:operators}, the charge of the corresponding Dirac source. Choose lifts of the tensors, including the choice of slot, by averaging over the finite symmetries, with conjugation understood over the reals. Equivariance on the leading spaces makes their leading symbols unchanged. The sign relations for conjugation follow directly from $B=C\gamma_5$, $\bar\gamma_\mu B=B\gamma_\mu$ and $B^{\mathsf T}\bar C B=C$ as in Lemma~\ref{L:sym}(ii). These matrix identities use no limiting fields.

\emph{Uniformity.} On the filled links Lemma~\ref{IX:box} gives a uniform lower bound for the square of $\gamma_5(D_{\rm W}-1)$. Its free square is $1+2\sum_{\mu<\nu}(1-\cos p_\mu)(1-\cos p_\nu)$. Expand its inverse square root about a common upper bound. The remainder after degree $l$ is $Ce^{-cl}$ in operator norm since the normalized complement has norm strictly below one. A fixed number of local derivatives costs a polynomial in $l$, by the product rule. A term of degree $l$ has range $O(1+l)$. For a derivative at a bond both ends must be within this range of the bond. For a spin derivative one end is fixed. Counting sites and summing the series gives exponential tails for legs, changes of links and period errors. This is the locality argument of \cite{HJL}. The scaled link derivative of the gauge action is bounded by a constant times the sum of nearby scaled chords. Its action on a transport costs $O(\beta^{-1/2})$. Derivatives of the cutoff are supported at scaled chords of order $\sqrt\beta$. These bounds give \eqref{e:mark-quiet} with fixed sufficiently large growth, uniformly in the exterior. On any fixed ball in the free test the Taylor errors tend to zero by expansion in $\beta^{-1/2}$, with polynomial Gaussian majorants. One may first cut the series at range $l$. Background derivatives of bounded order cost only powers of $l$ from the polynomial backgrounds, and the free moments of the scaled chords are bounded by the moments of the four linear link variables. The Gaussian probability of a cut on the ball of radius $l$ is at most $C(1+l)^4 e^{-c\beta}$ for the fixed small chord cutoff. Equivalently take the test radius of order $\log\beta$, with a smooth cut on the outer chart. These estimates justify the free rows and removal of the cuts.
\end{proof}

\subsection{Colour}\label{pt:colour}

Use the Chevalley involution $\iota$ of \cite[Lemma~\avn{qk:L:chevalley}]{Averaging}. On $\mathfrak g$ its orthogonal action $d\iota$ conjugates the transports. Its determinant occurs four times in the Berezin integral. The filling and the link kernel of Section~\ref{S:lattice} respect this symmetry. Include it in the finite group when lifting the bare tensors. Averaging a lift and its conjugate preserves the leading row and exact divergences, since the free law, the weight cut and the source ideal are invariant.

Every colour-even invariant trilinear form is a multiple of the bracket tensor. For $b:\Lambda^2\mathfrak g\to\mathfrak g$ the bracket, Jacobi and invariance give
\[
 \sum_i [e_i,u]\wedge[e_i,v]=b^*b(u\wedge v)
\]
in an orthonormal real basis, by pairing with $x\wedge y$. Hence the positive Casimir on $\ker b$ is twice its positive value on the adjoint. An intertwiner to the adjoint kills that kernel. Alternating any two slots therefore gives a multiple of the bracket tensor, necessarily the full alternation. The remainder is symmetric. Its diagonal is odd under the involution by conjugating into a Cartan subalgebra. Polarization proves the claim.

\subsection{A finite comparison of lattices}

Here are precise finite estimates for the change of cutoff. A \emph{run} consists of a density with its normalized averaging kernels, and the insertions through the specified caps. Write $Z(x)$ for its integral on $\ell x$ and $[\,\cdot\,]_x$ for integration divided by $Z(x_0)^{|x|/|x_0|}$. Write $\langle\,\cdot\,\rangle_x$ for division by $Z(x)$ when positive. The ordinary run starts from the density of Section~\ref{S:lattice}. We use the following specifications for a family of runs. All word identities include mesh translations and the finite actions on ordered products, also when an insertion in the variation formula is present. The same kernels can be used at all translates of the averaging grid by mesh vectors.

\begin{enumerate}[label=(\roman*),nosep]
\item The marks obey Theorem~\ref{T:insert}(v) to (xi), with the extra support weight of Lemma~\ref{mk:book} for long output terms, and with $b_j$
 comparable to $1+\log(1/u_j)$ for $u_j$ sufficiently small. The quiet exponential of Proposition~\ref{P:flow}(i) has bounded coefficient norm per site. The symmetries about mesh points and the reality of Lemma~\ref{pt:jets} hold, including equivariance of the centred kernels and rows for geometric symmetries, the colour involution and reality. The transports agree upon enlarging the growth for products or varying a row cap. In particular the centred free spin and reflection conventions are the same. The reference cube has four minus signs.
\item The columns of Lemma~\ref{pt:jets}, or on an interpolation columns with the same leading rows, symmetries and disjoint divergence identities, enter as full marks of bounded norm. Products enter by the partition formula \eqref{e:fl-join} at unit spacing, with the two-period estimate of (x), also for singles. These entrance estimates are multilinear in the coefficients, with the bound for a basis vector set equal to a fixed constant. At overlapping supports take the indicated ordered product. The operators at a point have a common finite range for fixed caps. The two degree-three scalars and a real invariant column $F$ with leading symbol the curvature norm are included. At the ordinary start $F$ is \eqref{pt:actioncolumn}. The flag of physical columns has the free finite symmetry matrices. At each differentiable point of a path the derivative of a divided word of separated physical columns at fixed coefficients, including the empty word, is
\begin{equation}\label{pt:variation}
 \sum_z [H_z^\circ \textstyle\prod_i Y_i]_x+
 \sum_i [Y_1\cdots \dot Y_i\cdots Y_m]_x,\qquad
 H_z^\circ=H_z-[H_z]_{x_0}1 .
\end{equation}
Here $H_z$ denotes one real invariant variation of the density per cell, modulo a field independent scalar times the density. The ordered columns act on this variation, and the centring is by the same reference mean as in \eqref{pt:variation}. The dots on columns are local insertions. At the fine endpoint a column that is pulled back can use the draws of the filling in a bounded neighbourhood, inside the joint integral. They have the same entrance estimates, including products. A divergence at distance $t$ in links from such an insertion costs at most $Ce^{-ct}$ times the product of the bare coefficient norms in a word with otherwise disjoint supports. For local operators this error is zero. The undifferentiated words, including the empty integral, are continuous and piecewise continuously differentiable in the parameter. The insertion integrals with $H$ and dotted columns are piecewise continuous up to the ends of each piece. All these estimates hold before taking the integral in the path parameter.
\item For site counts $V_j=|\Lambda_j|$ there are real $E_j$ independent of shape and signs, with
\begin{equation}\label{pt:return}
 |E_{j+1}-E_j|\le C3^{-4j}\log(2+b_j).
\end{equation}
Set $p^*(Y)=p_j(Y^\natural)\exp(-E_j V_0)$ at a common auxiliary draw. Integrals that involve $Y^\natural$ or the prices include the mean over this draw of the whole integrand. A side shorter than the block length is one interval. On bounded terminal lattices above the side floor, for any specified disjoint clusters $\mathcal Z$ with $l$ blocks,
\begin{equation}\label{pt:majorant}
 \int_{\mathcal Z\ \mathrm{present}}p^*(Y)\prod_{Z\in\mathcal Z}g_Z(Y)\,dY
 \le C(2+b_j)^K e^{-\gamma b_j l}.
\end{equation}
This includes the empty family. On four-minus boxes with $b_j$ bounded there is a set of quiet links on which $\int P_j(Y,\lambda)\,d\lambda\ge c p_j(Y)$ and $\int_{\rm set}p^*\,dY\ge c$. The link marginal is nonnegative. The constants in these terminal assertions may depend on the bound on the number of sites, and those in the lower bound on the strength bound.
\end{enumerate}

In the next lemma $s_G=\delta_G/\log3$. The comparison uses only the following scalar test on two four-minus cubes. Choose a fixed small ternary length $a$ and put
\[
 g=\log Z(a x_0)-3^{-4}\log Z(3a x_0),\qquad
 \Delta F=\langle F\rangle_{a x_0}-\langle F\rangle_{3a x_0}.
\]
A superscript $\circ$ always centres at $x_0$. Write $\theta_0$ for the antilinear reflection with the reflected point at the larger coordinate, as in Section~\ref{S:pf-frames}. With $e$ a fixed small positive number rounded to the mesh, set
\[
 M(F)^2=\big|[(\theta_0F^\circ)(e e_0)F^\circ(0)]_{x_0}\big| .
\]

\begin{lemma}[Finite comparison]\label{pt:comparison}
There is a real $k_G$ such that, with $f(b)=b-k_G\log b$, the ordinary runs satisfy
\[
 |f(b_j)-f(\beta)+j\delta_G|\le C
\]
through the first crossing of a fixed large strength. Put $L=\exp(f(\beta)/s_G)$. For fixed finite caps and counts, finitely many shapes and signs, bounded $p$ and $\ell/L$ in a compact positive interval, the ordinary runs and the following paths satisfy (i) to (iii). For ordinary runs (i) and (iii) also hold uniformly on the moving cubes and stops of \eqref{e:last}, with the same $E_j$ as on the reference. Use all sufficiently small fixed $e$, then some fixed $a$, including the two test cubes in the family. For some $\nu>0$,
\begin{equation}\label{pt:scalar}
 M(F)\le C|\Delta F|,\qquad
 \int |\dot g|\,dt\le
 \begin{cases}
 C(|\Delta\beta|^\nu+\ell^{-\nu})&\text{on a strength interval},\\
 C\ell^{-\nu}&\text{on a change of grid}.
 \end{cases}
\end{equation}
Strength intervals have length $|\Delta\beta|\le1/2$. A change of grid of ratio $w=3,5$ has bounded parameter length. It compares the ordinary fine run $(w\ell,\beta)$ with an ordinary coarse run $(\ell,\beta')$, with
\begin{equation}\label{pt:shift}
 f(\beta')-f(\beta)+s_G\log w
 =\begin{cases}O(\log\beta/\beta^2)&w=3,\\ o(1)&w=5.\end{cases}
\end{equation}
The path uses coarse sites. Its coarse end is the ordinary run. At the fine end the empty integral agrees up to a common factor per site, and separated words equal those of bounded local insertions at the corresponding fine sites with the same factor. These insertions have the entrance estimates of (ii) on the fine lattice and respect the finite symmetries. All errors are uniform on the indicated ranges. The choices of paths may depend on the finite test set.
\end{lemma}

\begin{proposition}\label{pt:last}
Lemma~\ref{pt:comparison} implies the assertion on $u_B$ and \eqref{e:last}. On each fixed shape at any sufficiently small fixed terminal unit, bounded stars have bounded divided integrals. On four-minus tori the empty divided integrals are bounded below by a positive constant. These last two assertions hold throughout the comparisons.
\end{proposition}
\begin{proof}
The function $f$ has derivative between $1/2$ and $2$ eventually. Thus $L$ is continuous and strictly increasing there. At the first crossing, Proposition~\ref{P:flow}(iii) bounds the overshoot. The estimate on $f$ gives
\[
 f(b_j)=s_G\log(1/u_j)-s_G\log(\ell/L)+O(1).
\]
In particular a crossing of $B$ requires $u_j\ge c_B>0$. For small $u_j$ the strength is comparable to $1+\log(1/u_j)$.

Fix an upper bound on $V_j$. Berezin integration on that lattice is bounded in the coefficient norm by a constant depending only on this bound and $G$. The exponential of the terms with legs costs at most $e^{CV_j}$ by submultiplicativity. Each quiet multiplier costs at most $C(2+b_j)^K$ times its norm by compactness of $G$ and \eqref{e:mark-quiet}. In each term of the star the disjoint factors, replaced or unreplaced, charge a cluster only once. Apply \eqref{e:mark-rough}, dropping the tree, and then \eqref{pt:majorant}. This costs at most
\[
 C(2+b_j)^K \exp\{l(\log^5 b_j-\gamma b_j)\}\prod_i\norm{\mathbf G_i}
\]
in units $e^{E_jV_0}$. There are boundedly many families and assignments, since the lattice is bounded. This proves the absolute upper bound. On a four-minus box at bounded strength (iii) gives the corresponding lower bound by integration on the quiet set. At the ordinary start the sign used here also follows from Lemma~\ref{L:sign} with no insertions.

Take a common stop $J$ with $u_J$ in a sufficiently small fixed compact interval, clearing all the finitely many periods. This proves the fixed-shape assertions since $E_J$ cancels. For $\mathcal N_a$ take the stop $j$ in \eqref{e:last}, with $m_0$ large enough that $j\le J$. Its site count is bounded by $(2m_0r)^4$. By \eqref{pt:return}
\[
 V_0(\mathcal N_a)|E_j-E_J|
 \le C V_j(\mathcal N_a)\sum_{i=0}^{J-j}3^{-4i}\log(2+b_{j+i})
 \le C_{m_0,r}\log(2+b_j).
\]
Here $b_{j+i}\le C b_j$ by the strength estimate. Exponentiate and use $2+b_j\le C_{m_0,r}(1+\log(1/a))$. This proves \eqref{e:last}, including a stop at the initial level.
\end{proof}

\subsection{A norm and a projection before removing the cutoff}\label{pt:norms}

Use the runs of Lemma~\ref{pt:comparison}. We state the order of choices for all the estimates below. Fix the compact range of sizes, counts, weights, and a finite set of tori. Include the reference. Enlarge the caps by at least one for differences and through four for the action. Include extra points for tests and centres. Fix a loss $0<\delta<1/16$. Choose the growth for products by adding the individual growths, and use the largest cap in \eqref{e:mark-norm} also for smaller projections. Take the slack $\eps$ in Theorem~\ref{T:insert} small enough that all finite multiples used below are smaller than $\delta$. Fix $0<\eta_{\rm g}<\eps/(100m)$ for $m$ places, allowing for the joins and changes of periods in the growth bound. Choose the packet ratio $r=3^s$ large, then the number $n$ of spacings in a pair test large, then the strength and side floors large. Take the test distance small enough for these floors. Include any additional fixed boxes for \eqref{pt:scalar}, stopping earlier there as necessary. Take $\ell$ large last. Constants may depend on these choices. They are uniform in the lattice, positions at the stated clearances, signs, path parameter and level in the indicated range. The mark bounds are uniform in the exterior. We integrate the last lattice without conditioning on any exterior.

Write $v=3^j$ in fine links, $u=v/\ell$ in torus units. Consecutive packet ends have ratio $r$. A stop $v_*$ is a packet end comparable with $\ell$, with $v_*/\ell$ sufficiently small. It may be moved earlier by a fixed number of packets. Denote by $\mathcal B_d$ the space of bare physical columns of the parity in question through $d$, including the unit in even parity. Add the equation columns for the full list. We identify combinations at different points by translation.

\begin{lemma}\label{pt:carry}
For any fixed number of points there is a translated grid in which all are good at every packet. In such a grid the full list through $d\ge3$ at a point, carried to $v$, has an invertible row matrix $C_v$ in $\mathsf E_d$. Denote by $H_v$ the carried list multiplied on the right by $C_v^{-1}$. Then
\begin{equation}\label{pt:propagate}
 \begin{gathered}
 \norm{H_v}\le C r^\eps,\qquad
 \mathcal T H_v=H_{rv} A_v,\qquad
 A_v=(1+N_j)r^{-w}+O_r(\tau_j),\\
 \norm{C_v C_{v'}^{-1}}\le C(v'/v)^{d+\delta}\quad(v\le v').
 \end{gathered}
\end{equation}
The cost of forward transport of any star is bounded by a constant times its cost. After $k$ packets it is a number plus terms of cost at most $C2^{-k}$ times the original cost.
\end{lemma}
\begin{proof}
In one coordinate a point excludes at most $2c_1 r/q+2$ of the $r/q$ shifts at the first packet, and at most $2c_1r+2$ of the $r$ new digits at a later packet. Choose $c_1\le1/(8m)$ for $m$ points and $r>16mq$. Choose the digits from low to high, separately in each coordinate. Each new digit leaves all earlier cells fixed.

A shift by a multiple of $q$ preserves the filling mesh. Translate the initial fields and draws and use the translated centres to label each later lattice. Relative offsets in every kernel stay fixed. Moving a seam back multiplies the spinors on a strip by the seam sign. Both the site permutation and these signs have determinant one on four spins per colour. Haar and Berezin integrals are unchanged. This gives the same estimates on the shifted grid, with the signs on lifted insertions carried along.

At entrance the row matrix is triangular with diagonal one up to $o(1)$. Its inverse is bounded. If $\norm{H_v}\le C r^\eps$, the first equation in \eqref{e:fl-row} gives the formula for $A_v=\mathsf c_{j+s}(\mathcal T H_v)$. Since $N_j$ raises weight strictly, the inverse of $1+N_j$ is a finite geometric sum. Thus $\norm{A_v^{-1}}\le r^{d+\delta}$, taking the original slack small, then $r$ large and $\tau_j$ small. Now $C_{rv}=A_v C_v$, and
\[
 \norm{H_{rv}-\mathsf S_{j+s}}
 \le r^{-d-1+\eps}\norm{H_v}\,\norm{A_v^{-1}}\le 1 .
\]
This closes the induction and gives the ordered inverse product.

For arbitrary stars split off the numbers in Theorem~\ref{T:insert}(vi). A scalar cannot join by \eqref{e:fl-join}. In a term still active after $k$ steps the number of joins and terminations by numbers together is at most $2m$. At all other steps some active line contracts by at least a factor $1/4$. There are at most $C_m(1+k)^{2m}$ choices of exceptional times and partitions. This gives the assertion on active terms. Sum over the last active time for the numbers.
\end{proof}

We will repeatedly use the following consequence. If the distances of different groups are at least $D$ links and at $w\le v\le D$ their individual costs are at most $M_i(v/w)^K$, the cost at $v$ of terms with a join between groups is at most
\begin{equation}\label{pt:join}
 C\prod_i M_i\sum_{w\le v}(v/w)^{mK}e^{-cD/w}
 \le C' e^{-c'D/v}\prod_i M_i .
\end{equation}
Indeed, use \eqref{e:fl-join} at the first such join, and Lemma~\ref{pt:carry} subsequently. Rounding distances in a packet costs a fixed factor. Entrance joins satisfy the same estimate. Terms with several simultaneous joins are included. Each sum over scales in this section runs over packet ends.

\begin{lemma}[A short pair]\label{pt:pair}
Put $y=C_v b$ for bare coefficients $b$, $\widehat y=n^{-w}y$. Take the quotient by the rows of the bare equation columns, represented with zero source coordinates. Write $U_{v,z}$ for the resulting map on $\mathcal B_d$ when the point has residue $z$ in the grid of spacing $v$. On the reference cube the word of two fields at displacement $nv\xi$ in links, $1\le|\xi|\le 8$, is
\begin{equation}\label{pt:pairtest}
 \Free(p(\xi)p'(0))+O(\zeta)|p|\,|p'|,\qquad
 p=U_{v,0}Y,\quad p'=U_{v,0}Y' .
\end{equation}
Here $\zeta$ can be made arbitrarily small by the choices above. Moreover $U_{v,z}U_{v,0}^{-1}=1+O(\zeta)$ for every good residue. The same word estimate, with the product of the sizes, holds for finitely many points in a compact set of distinct scaled positions.
\end{lemma}
\begin{proof}
First use full rows at their actual good residues. By \eqref{pt:propagate} and \eqref{pt:join} the earlier joins cost at most $C n^{md}e^{-cn}\prod|\widehat y_i|$ for $m$ fields, and the unjoined star at $v$ costs $C n^{md}\prod|\widehat y_i|$. Carry the star $k$ more packets. The surviving nonscalar terms cost at most $C2^{-k}$ times this last bound. Thus by Proposition~\ref{pt:last} its reference word differs from its free mean at $v$ by at most
\[
 C n^{md}\big(2^{-k}+\textstyle\sum_{l<k}\tau_{j+ls}(C_n)\big)\prod|\widehat y_i| .
\]
Indeed the scalar has the same value in both evaluations, and we telescope the free means by Theorem~\ref{T:insert}(xi). The centres of the stars have bounded diameter at every one of these steps. For this estimate fix one terminal range for the reference before increasing $n,k$ and the floors of the test. Use the weaker original floors after the extra packets. Thus the constant multiplying $2^{-k}$ is fixed. By \eqref{e:fl-free} the remaining error is $O(n^{-1+\eps})$ times the product of scaled sizes. If a larger cap is used there, its extra terms cost $C_r n^{-1/2}|\widehat y_i|$ by the row bound and parity. Choose $n$, then $k$, then the floors. This proves the estimate with error $\zeta_0\prod|\widehat y_i|$, using the physical parts.

The free pair matrix $M_\xi$ is invertible. At $2e_0$ compose with $\theta_0$. In each free particle sector the form is the squared norm of the polarized wave function with a strictly positive heat factor, by Fourier transformation of the free propagators. For spinors at separation $t e_0$, $t>0$, the matrix is $\gamma_0 C^{-1}/(2\pi^2 t^3)$ before reflection. Reversal of the order gives the exterior determinant. Equivalently $r_0\mathsf K'$ differs from reversal by $i^l(-1)^{l(l-1)/2}=i^{l^2}$ on $l$ spinors, constant within each parity. For curvature the transverse modes give the two helicities, since the curl annihilates longitudinal modes. A zero wave function vanishes on independent momenta and colours. Rescale each momentum independently to separate derivative orders. For a null momentum $u\otimes v$ the spinor and curvature polarizations are $u,v,u^2,v^2$ respectively. The real positive cone, where the two spinors are conjugate in Minkowski coordinates, determines the complex polynomial by expanding in real and imaginary parts. The powers of independent spinors span each symmetric power by polarization. Hence the tensor is zero on the symmetric and exterior spaces of the jets of Lemma~\ref{pt:jets}. This also holds after restriction to invariants. The vacuum term tests the unit. Rotations and dilation now give invertibility, with bounded inverse on compact annuli.

Take a divergence combination and arbitrary full rows at a translate with the same residue. The word vanishes for $n$ larger than twice the supports. Hence $|\widehat y_{\rm phys}|\le C\zeta_0|\widehat y|$ for equation combinations. By dimension and invertibility the space of their rows is a graph of norm $O(\zeta_0)$ over the source coordinates. Each class has exactly one lift with zero source coordinates. The corresponding change of bare columns leaves all disjoint words unchanged. This proves the quotient assertion at actual residues.

Here are details of the comparison of residues. Put $E_z=U_{v,z}U_{v,0}^{-1}-1$ and $D=\max\norm{E_z}$. At a common displacement read a pair in two grids. The bare word is independent of the grids. For $D\le1$ the expression
\[
 E_z^{\mathsf T}M_\xi+M_\xi E_{z'}
\]
therefore depends, up to $O(D^2+\zeta_0)$, only on the displacement. For $z=z'$ compare with $0,0$. The expression is then small on a mesh of step $1/n$ in the annulus. Bounded derivatives of $M_\xi$ give the bound $C(D^2+\zeta_0+D/n)$ on the inner annulus $2\le|\xi|\le6$. Substitute this estimate for the first term. Invert $M_\xi$. Thus $E_{z'}-E_z$ depends to that accuracy only on $z'-z$ modulo $v$, since two pairs with that difference can be realized with the same displacement in the inner annulus. For each difference $b$ fix one such value $l(b)$. A common good grid for three points with successive differences $b,b$ gives $l(2b)=2l(b)+O(D^2+\zeta_0+D/n)$. Maximize over $b$, then compare each good residue with zero. This gives
\[
 D\le C_0(D^2+\zeta_0+D/n).
\]
Initially $D=0$. In scaled rows one step has matrix $r^{-w}+O_r(n^{-1}+n^d\tau_j)$ since all off-diagonal free terms raise weight. On the quotient the extra graph error is $O_r(\zeta_0)$. Thus $D\le2C_0\zeta_0$ implies at the next step $D'\le C_r(\zeta_0+n^{-1}+n^d\tau_j)<1/(4C_0)$. The displayed quadratic bound gives $D'\le2C_0\zeta_0$ for $n\ge4C_0$. This proves the claim, decreasing $\zeta_0$ as necessary.
\end{proof}

\paragraph{The fixed norm.}
At one small fixed separation $e$ on the reference cube use
\begin{equation}\label{pt:gram}
 |Y|_*^2=[(\theta_0Y)(e e_0)Y(0)]_{x_0}.
\end{equation}
It is Hermitian by conjugation, reflection about the midpoint and reversal. It is positive definite by Lemma~\ref{pt:pair}, since the centred rows intertwine the geometric reflection and conjugation. Use $n\le e\ell/v<rn$ in the test, either rescaling the rows by this ratio or using the compact annulus enlarged by $r$. The grid argument still uses its original inner annulus. In particular $|Y|_*$ is uniformly equivalent to the quotient row size at that stop in every good grid. For fixed $n$ the scaling of the rows only changes the constants. The same equivalence holds a bounded number of packets earlier by \eqref{pt:propagate} and bounded forward transport on the full space and on its quotient. We can average the squared norm over the finite symmetries. Indeed all the reflected axis tests have these bounds, and the chiral rotation preserves the pair by the charge rule and reversal. Use the averaged norm when choosing bases, retaining \eqref{pt:gram} for the number $M(F)$.

It follows that a bare physical field through $d$ of norm one has bare coefficients at most $C\ell^{d+\delta}$, and, after adding bare divergences, marks bounded by
\begin{equation}\label{pt:size}
 C(\ell/v)^{d+\delta},\qquad 1\le v\le v_* .
\end{equation}
Indeed choose a minimal full lift at the stop and pull it back. Projection onto the physical bare coefficients removes precisely the added divergences. On another fixed shape compare on a common lift by Theorem~\ref{T:insert}(x). The first discrepancy at $w$ costs $C(\ell/w)^{d+\delta}e^{-c\ell/w}$, and each such term has bounded forward transport. This summable error preserves \eqref{pt:size}. For several fields with minimum separation $h$ in torus units take one grid for all of them and use \eqref{pt:join} up to $v\asymp h\ell$. Then Lemma~\ref{pt:carry} and Proposition~\ref{pt:last} give
\begin{equation}\label{pt:wordbound}
 |[\textstyle\prod_iY_i]_x|\le C h^{-\sum_i d_i-\delta}\prod_i|Y_i|_*
\end{equation}
by using smaller individual losses. We take $h\le1$ and supports disjoint. The unit alone costs one in the mark norm. Norms from different fixed choices, including different caps on a common subspace, are equivalent. Apply \eqref{pt:wordbound} with the test pair of the second choice to bound its norm by the first, then interchange the two. In particular a finite choice used to define the norm need not anticipate later enlargements of the counts or caps.

\begin{lemma}[Projection by partners]\label{pt:fit}
Consider a group $P$ within $C_0 h$ of $x$, $1/\ell\le h\ll1$. Suppose in each grid good for its places and $x$ its cost at a common cell of spacing $v_0\asymp h\ell$ is at most $M$, and at $v\le v_0$ at most $CM(v_0/v)^K$. Use the same bounds before a first difference of periods, and for the separate factors in a first join, with product of their bounds at most the indicated cost bound. Then the fit $Q$ of $P$ through parity cap $d$ at $x$ by fixed partners on the reference cube satisfies
\begin{equation}\label{pt:fiterror}
 |[(P-Q)W]_x|\le C_W M h^{d+1-\delta}
\end{equation}
on every prescribed torus. Here the subscript denotes the shape, $W$ consists of bounded fields at fixed positive mutual clearance and clearance from the group, and $C_W$ is uniform at such clearances. One may average the fit over the finite symmetries. For a single initial mark of cost one there is, in each grid good also for the chosen partners and their finite images, a lift of the fit by bare equations for which the residual at every packet end $v\le v_*$ has norm at most $Cv^{-d-1+\delta}$.
\end{lemma}
\begin{proof}
Choose the grid also good for the spectators and the fixed partners. Increase $v_0$ by a bounded factor so all positions fall in the cell of $x$, using its margin at the last packet. Use a packet output for this first common cell, taking one more packet if necessary. At this stage the terms may still be stars. Split each factor into its multiplier and its rough part. The product of pure multipliers is one multiplier by \eqref{e:fl-density}. Its growth is the sum of the growths, and the trees rooted at the common point can be united. The difference and leg bounds follow by telescoping a product. The terms with a pure rough factor which do not join a spectator cost at most $C_r e^{-\gamma'b_j}$ times their original cost at the next step by Theorem~\ref{T:insert}(ix). Repeat the split. For any fixed $L>d+2$ increase the floor so that this factor including the splitting costs is at most $r^{-L}$. Thus at ratios $w=v/v_0$ single marks of size at most $CMw^{-L}$ enter, with the same bound for the remaining stars. This replacement is made on the actual density before applying the next kernel, so the multiplication identity holds also in the presence of spectators.

First suppose $d\ge3$. For one incoming mark subtract $H_v$ times its row, leaving $R$ with row zero. At the next step subtract $H_{rv}\mathsf c_{j+s}(\mathcal TR)$. The norm of what remains is bounded by
\[
 \big(r^{-d-1+\eps}+(\norm{H_{rv}}+\norm{\mathsf S_{j+s}})\tau_j\big)\norm R
 \le r^{-p}\norm R,\qquad p=d+1-\delta .
\]
Pull all subtractions back to bare columns, through the last stop, including the unit. For a mark entering at ratio $w$ its remainder at $t\ge w$ is the current residual minus the future subtractions read at $t$. By \eqref{pt:propagate} this costs at most
\[
 CM w^{-L}(t/w)^{-p}
 \left(1+\sum_{l>t}(l/t)^{d+\delta-p}\right).
\]
The exponent is $-1+2\delta<0$. At $t<w$ the pulled back mark costs $CMw^{-L}(w/t)^{d+\delta}$. Summing both ranges gives $CMt^{-p}$ after absorption and polynomial growth before it. For even $d<3$ take the scalar increments instead, using the contraction $Cr^{-3+\eps}$ of Theorem~\ref{T:insert}(vi). For odd $d<3$ take zero. The cap $7/2$ has just one odd weight since a spinor needs a curvature and three spinors have weight $9/2$. There is no invariant linear letter. Thus $N_j=0$ there. Combining the two bounds of \eqref{e:fl-row} gives $Cr^{-7/2+3\eps}$ for the full norm of one step, enough for $p\le7/2-\delta$.

We give the period estimate for this multiplication. Write $A$ for the split at a common place followed by multiplication of the pure multipliers. It fixes singles. Work linearly on presented stars. Keep the witnesses and collars of the factors and use the sum of their tree lengths for the united tree. The core is the product of the cores. All terms are gauge invariant. With $J_N$ of Lemma~\ref{mk:period} the difference at a packet is
\[
 J_N A\mathcal T-A'\mathcal T'J_{rN}
 =(J_N A-A'J_N)\mathcal T+A'(J_N\mathcal T-\mathcal T'J_{rN}).
\]
In the second term use \eqref{mk:comm} before multiplication, changing one factor at a time. In the first term the split commutes with restriction. So does multiplication of cores, since pullback and setting legs to zero preserve products. For $N\le C_*L$ both sides drop all long terms. Otherwise the cores fit. If the sum of the long lengths $t_i$ is at most $N/16$, the union passes the chart test exactly when every factor passes. For a discrepancy we can therefore spend
\[
 e^{-4w\sum t_i}\le e^{-wN/4}.
\]
Indeed the norm needs at most $\prod e^{2wt_i}$, the growth exponents add and one long term supplies $b^{-7}$. Lemma~\ref{mk:book} leaves the displayed factor after these costs, also on the comparison paths by \ref{cm:step}(c). Thus the first term costs at most $C_r e^{-cN}$ times the incoming star cost.

At the first multiplication this cost before the exponential is $O_r(M)$. At later ones only stars still carrying a pure rough factor need multiplication after transport. Their incoming cost is $O_r(M(v/v_0)^{-L})$. On the signed sum of singles restriction is linear. After a difference, sum the new singles by bounded transport and the surviving stars by the same geometric decay until the first outside join. There use (viii) and continue without further splitting. Only the packet of the difference uses extra growth.

Call this grid-dependent subtraction $Q'$.
 At $v\ge v_0$ apply the first difference of periods to the signed residual, of cost $CM(v/v_0)^{-p}$. A tree too long for (x) already costs $Ce^{-c\ell/v}$ by (viii). Before $v_0$ use the polynomial bound on both terms separately. A first join with a spectator at either stage adds at most $(1+\ell/v)^{K'}e^{-c\ell/v}$, by \eqref{pt:size} and (viii). For a first difference without a join the other groups can also be bounded by this polynomial and all later transport is bounded. Thus the total error, including the term with no join at the stop, is at most
\[
 CM\left(h^p+\sum_{v<v_0}(v_0/v)^K(1+\ell/v)^{K'} e^{-c\ell/v}
 +\sum_{v\ge v_0}(v/v_0)^{-p}(1+\ell/v)^{K'}e^{-c\ell/v}\right)
 \le C' M h^p .
\]
For the last inequality substitute $v_0\asymp h\ell$ and sum powers times $e^{-c\ell/v}$. The same argument on the reference with one partner uses the same $Q'$.

Choose a basis of physical partners at the displacement of \eqref{pt:gram}. Solve for the field $Q$ giving exactly the pairs of $P$ there. The inverse pair matrix in unit coordinates is bounded, so $|Q-Q'|_*\le CMh^p$ modulo equations. By \eqref{pt:wordbound} the change costs this order in all required words. For one initial mark take $v_0=1$ without splitting. Lift the change as in \eqref{pt:size}. Its cost at $v$ is at most $C\ell^{-p}(\ell/v)^{d+\delta}\le Cv^{-p}$. All transformed tests give the same bounds, so their finite average does also.
\end{proof}

\subsection{Derivatives and compactness}\label{pt:compact}

A unit field $Y\in\mathcal B_k$ satisfies \eqref{pt:size}. Its mesh difference
\[
 \nabla_\mu^\ell Y=\frac\ell q(Y(\cdot+q e_\mu)-Y)
\]
has an entrance bound $C\ell^{k+1+\delta}$. Lemma~\ref{pt:fit} through $k+1$ gives a field $D_\mu^\ell Y$ with error $O(\ell^{-1+2\delta})$ in words at fixed clearances. The unit has zero difference. We claim
\begin{equation}\label{pt:diff}
 |D_\mu^\ell Y|_*\le C |Y|_* .
\end{equation}
In fact, average its pairing with each partner of the enlarged list against a nonnegative smooth bump of integral one about the test displacement. The averaged matrix is uniformly invertible in unit coordinates. To see this, use one packet end in Lemma~\ref{pt:pair} throughout the bump. Choose the bump radius in scaled coordinates so the free matrix varies by less than one quarter of its smallest singular value at the centre. Choose the short test error smaller than another quarter. The Riemann weights have sum tending to one. This proves the assertion since the centred coordinates are independent of position. In the average replace $D_\mu^\ell$ by $\nabla_\mu^\ell$ and sum by parts on the mesh. The backward difference of the bump is bounded, so \eqref{pt:wordbound} bounds the average by $C|Y|_*$, proving \eqref{pt:diff}.

Consequently divided words in bounded bases have uniformly bounded first mesh differences on compact separated configurations. They are equicontinuous there up to mesh rounding by summing differences along coordinate paths. They have subsequential locally uniform limits, simultaneously with the bounded matrices \eqref{pt:diff} for any finite set of caps. For a countable exhaustion take a diagonal subsequence. Integration by parts against arbitrary smooth tests off the diagonals shows that the limiting matrices give the distributional derivatives there. Their words are continuous, so the words are continuously differentiable. Reapply the argument with each target as input to get smoothness. Pair separation by \eqref{pt:gram} determines all derivative matrices uniquely once the words are specified. This argument does not difference an error term. Mesh translation invariance gives translations in the limit, using local lifts for spinors. The chiral identity holds in words by conjugation of the ordered operators and invariance of the Berezin integral under $\mathcal R_0^{\pi/\hv}$, by Propositions~\ref{P:chiral}, \ref{P:index} and Lemma~\ref{CH:L2}. The geometric invariances follow by change of variables, since $R=i\gamma_5\gamma_\mu$ has $R^{\mathsf T}CR=C$ and conjugates precisely $\gamma_\mu$ to its negative. On the path these are the symmetries in (i).

For a cluster of fields of total weight $k$ at $x+h v_i$ as in Proposition~\ref{P:fields}(d), use \eqref{pt:size} and \eqref{pt:join} at spacing comparable to $h\ell$. They give the hypotheses of Lemma~\ref{pt:fit} with $M=Ch^{-k-\delta}$ for fixed $h$ and sufficiently fine lattices. Indeed before the first internal join there is only the product bound. At the first join the sum in \eqref{pt:join} pays the earlier polynomial growth, and later transport is bounded. The same argument applies before a first exterior join. Equations may be removed since the supports are disjoint. Passing to a word limit in the partner equations gives one smooth fit at distinct offsets, on all tori and locally in the size, with error $Ch^{d+1-k-2\delta}$. Take the partner displacements fixed for each output cap. A smooth radial cutoff equal to one for $h\max_i|v_i|$ less than a quarter of the displacement and zero above half the displacement extends the formula by zero. One can use the Euclidean norm of the tuple in place of the maximum. Changing the partner system to any other fixed separating system costs the same error, by testing the first fit against the second system. Hence a single choice works for every loss, also when the estimates are derived with different packets. The empty product is assigned the unit. We denote this finite-symmetry fit by $\pi_d^0$.

\paragraph{Frames before continuous rotations.}
On each limiting list and for each finite cap $D$, there are flag-preserving maps $R_h$ to the free list, $h\downarrow0$, intertwining the finite symmetries, with $R_h1=1$, such that in their coordinates words at $hy_i$ on the reference cube tend to free words for any fixed finite count on compact separated tuples. Also $h R_h\partial R_h^{-1}\to\partial^{\Free}$ with the target cap enlarged by one.

Here are details on compatibility of the coordinates. Use the full cap in Lemma~\ref{pt:pair}. Its scaled rows of bare columns through $k$ form a graph over weights at most $k$ of slope $O_r(1/n)+o(1)$, uniformly in the number of packets, with $o(1)$ made small by raising the floors at fixed $n$. This holds at entrance by triangularity. If the slope is $b\le1$, the lower block of the image on this graph has least singular value at least $r^{-k}-2e'$, and the upper weight part has norm at most $r^{-k-1}b+2e'$, where $e'=C_r/n+O_{r,n}(\tau_j)$. Taking the ratio proves the assertion. On passing to the quotient subtract equations of this same smaller cap to kill the source part through $k$. This is possible with bounded inverse in row units since the full equation graph has small physical projection and the smaller flag has small upper part. More explicitly a unit vector in the smaller equation space has source projection through $k$ of norm at least $1-O(b+\zeta_0)$, and dimensions agree. Removing the remaining higher sources now changes the physical coordinates by $O(b+\zeta_0)$. Thus the physical flags tend to the free flags.

At fixed small $h$ use $n\le h\ell/v<rn$, with the actual ratio for scaling. The maps on bounded bases and their inverses are bounded at this fixed $h$, by equivalence of the pair norms. Pass to a subsequence in these finite matrices. The lattice rotations and conjugation intertwine at the centre. For the chiral action the scaled single packet has leading diagonal $r^{-w}$, but no product estimate for its commutator is needed. Indeed on the full carried list write the rotated mark as $G'$ and the original one as $G$. At a quiet field apply Lemma~\ref{L:sc-chiral}, whose proof uses only the one-level density, the free covariance and the intertwining of Lemma~\ref{CH:L5}. The error in scaled rows is $o(1)n^D(|\widehat y|+|\widehat y'|)$ at fixed $n$. The source shift raises weight, so the substitution is the free rotation plus $O(1/n)$. Absorb the term with $|\widehat y'|$ and take the quotient. Thus the physical maps intertwine up to an error tending to zero in their own coordinates. The same holds for an additional colour involution if imposed on the rules, by exact equivariance. Project the successive orthogonal differences of the image flag onto the corresponding free grades. Their sum is $1+o(1)$. Average the corrected map over the finite group, as real maps for the antilinear symmetries. Each conjugate is complex linear and the average is still invertible, fixes $1$ and preserves the flag. Choose $n$ increasing sufficiently slowly as $h\downarrow0$ by taking successive smaller thresholds for any countable compact exhaustion. This proves the word assertion by Lemma~\ref{pt:pair}. For the derivative, pair $hR_h\partial R_h^{-1}$ against free coordinates with a fixed bump off zero. Move the derivative to the bump before taking the limit. The matrices on the left multiplying its entries converge to an invertible averaged free pair. This proves the derivative assertion.

\subsection{One scalar test for a change of lattice}\label{pt:change}

We give the comparison argument with the cell derivative in \eqref{pt:variation}. On a strength interval take $H_z=-W_z/2$. For a fixed product $Y$ of physical insertions independent of $\beta$, differentiation of the finite integral gives
\begin{equation}\label{pt:derivative}
 \partial_\beta[Y]_x=-\tfrac12\sum_{z\in\ell x}[(W_z-[W_z]_{x_0})Y]_x .
\end{equation}
Indeed the number of summands is $(\ell/q)^4|x|$ and the divisor has the exponent $|x|/|x_0|$. The filling is independent of $\beta$. The physical operators commute with multiplication by $W_z$, since their only derivatives are spin derivatives. The boundedness of the finite integrands and their derivatives on compact intervals justifies differentiation under both integrals. For moving insertions add their derivatives. The same quotient rule applies if a derivative acts on a filling law inside the integral. It then inserts the differentiated law together with the operator at that draw.

\begin{lemma}\label{pt:invariant}
Through four the physical columns fixed by the chiral group and the signed permutations are spanned by $1,F$. Through three the two nontrivial scalar characters are the bilinears in \eqref{e:O} and its mirror, counted with multiplicity.
\end{lemma}
\begin{proof}
An invariant with one adjoint letter is zero. The only invariant bilinear form is the metric, by simplicity. Two equal spinor chiralities have charge $\pm2$, nonzero modulo $2\hv$ also for $\hv=2$. Opposite chiralities give a vector, and one derivative on it can contract to a scalar only by taking the trace, which is a Dirac equation on the differentiated letter. Indeed a matrix fixed by sign changes is diagonal and permutations equate the entries. For two curvatures, independent sign changes force identical unordered planes, and permutations equate all coefficients. The same argument excludes a pseudoscalar under the full group. The undifferentiated same-chirality pair uses the alternating form in two dimensions, one for each chirality.
\end{proof}

We write $t$ for the parameter on an interval of the comparison and $v$ for a spacing in links. Centre $H$ and $F$ by the reference mean. The centred insertions have bounded entrance cost, by Lemma~\ref{pt:carry} and Proposition~\ref{pt:last}. Apply Lemma~\ref{pt:fit} with $d=4$ to $H^\circ$, and use the finite average. By Lemma~\ref{pt:invariant} its fit is
\[
 Q=b1+\alpha F^\circ,\qquad |b|\le C\ell^{-5+\delta},
\]
the bound following by taking the reference mean of the error. The identity for the empty word in \eqref{pt:variation} on the two test boxes gives
\[
 \dot g=(\ell/q)^4 |a x_0|\,\Delta H,\qquad
 |\Delta H-\alpha\Delta F|\le C\ell^{-5+\delta}.
\]
For this estimate the lower bounds on the two test masses in Proposition~\ref{pt:last} suffice. By \eqref{pt:scalar}, and equivalence of $M(F)$ and $|F^\circ|_*$,
\begin{equation}\label{pt:amplitude}
 |Q|_*\le C\ell^{-4} D(t),\qquad
 D(t)=|\dot g(t)|+\ell^{-1+\delta}.
\end{equation}
No division by the mass on the torus being compared occurs.

For a chosen good grid lift the fit as in the last assertion of Lemma~\ref{pt:fit}, using the finitely many transformed partners in that grid. Lift the physical part by the minimal row at the stop as in \eqref{pt:size}. The two lifts differ only by bare equations. Thus before contacts, modulo those equations, $H^\circ$ is a sum of two terms with costs at $v$
\begin{equation}\label{pt:two}
 C v^{-5+\delta},\qquad
 C\ell^{-4} D(t)(\ell/v)^{4+\delta}.
\end{equation}
This also holds on the other periods. For the first term the first period discrepancy costs $Cw^{-5+\delta}e^{-c\ell/w}$ at $w\le v$. Its sum is at most $Cv^{-5+\delta}$. For the second term use \eqref{pt:size}. All discarded bare equation coefficients are bounded by a fixed power of $\ell$, independently of $D(t)$. Indeed the earlier projection construction with a unit entrance bound uses bounded bare coefficients, and $|Q|_*$ is bounded independently by fitting against the partners, using \eqref{pt:join}. Alternatively apply the bounded forward estimate to the initial subtraction. The inverse in \eqref{pt:propagate} then gives a polynomial bound for the second lift. This observation allows an exponentially small error off contact in (ii).

\begin{lemma}[Changing a basis]\label{pt:connection}
For each weight $k$ there is a linear map $U_k(t):\mathcal B_k\to\mathcal B_k$, common to the prescribed tori, commuting with the finite symmetries and conjugation. Move each initial basis column of weight $k$ by the equation $b'=-U_k(t)b$ on its bare coefficients in $\mathcal B_k$, and keep the unit fixed. At separated configurations the resulting words satisfy
\begin{equation}\label{pt:wordder}
 \left|\frac d{dt}[\textstyle\prod_i Y_i(t)]_x\right|
 \le C\big(D(t)+\ell^{-1+5\delta}\big)\prod_i |Y_i(t)|_* .
\end{equation}
One family of maps works for each finite collection of compact separated configurations.
\end{lemma}
\begin{proof}
Take disjoint balls of one fixed radius $\rho$ in torus units about the insertions, less than a quarter of every test clearance including those for the norms. Away from them use \eqref{pt:two} at $v\asymp\ell$, with a constant small against $\rho$. Earlier joins with any field are bounded by \eqref{pt:join} applied to the two terms separately with their polynomial earlier growth. Thus each cell contributes at most $C_\rho\ell^{-4}D(t)$ times the product of the norms, including the first term of \eqref{pt:two}. The same estimate with no fields holds for the empty word. Sum over the cells.

For $Y$ of norm one through $k$ project
\begin{equation}\label{pt:map}
 \dot Y(x)+\sum_{|z-x|\le\rho\ell} H_z^\circ Y(x)
\end{equation}
through $k$ by fixed partners, with coordinates here in links. The dot means variation at fixed coefficients. Use full cells indexed by their centres. For centres within $C_0\log\ell$ keep the original insertions. The bare coefficients of the field cost $C\ell^{k+\delta}$. Up to absorption at spacing $O(1+\log\ell)$ the cost of each product is at most $C\ell^{k+\delta}$, by (ii) and Lemma~\ref{pt:carry}. The same bound holds for the dot. With $h=C(1+\log\ell)/\ell$ in Lemma~\ref{pt:fit}, the sum of the errors is at most
\[
 C(1+\log\ell)^{k+5}\ell^{-1+2\delta}\le C'\ell^{-1+3\delta}.
\]
For the remaining cells set $h=t_0/\ell$ on a dyadic shell at distances $[t_0,2t_0)$ in links. Use \eqref{pt:two} and \eqref{pt:size} at $v\asymp t_0$. The equations added to the columns vanish off the supports. For the error allowed in (ii), first fix $C_0$ so large that the exponential beats the polynomial coefficient bounds times $\ell^6$. Include the spectator lifts in those bounds. Thus this change costs at most $C\ell^{-2}$ in the sum, also against the determining partners. Earlier joins cost at most a constant times the product of the two sizes at $v$, by \eqref{pt:join}. Hence Lemma~\ref{pt:fit} gives the shell error
\[
 C t_0^4\big(t_0^{-5+\delta}+\ell^{-4}D(t)h^{-4-\delta}\big)
 h^{-k-\delta}h^{k+1-\delta}
 \le C\big(\ell^{-1+\delta}h^{-\delta}+D(t)h^{1-3\delta}\big).
\]
For the first term use $h\ge1/\ell$ and at most $C\log\ell$ shells. The second is geometric. This proves the desired estimate with the fit of \eqref{pt:map} as $U_kY$. For $1$ use zero, treating all cells as far from it. This choice is needed only on the column carried from $1$.

The projection is linear. Average it over the finite actions on its input and output, transforming also the tests. The preceding proof is uniform under these changes since we may include the transformed tori and signs. The projected local variation is equivariant in words by differentiating the symmetry identities, with the far sum invariant under the corresponding change of variables. Equivalently average the whole differentiated identity with one map for each transformed test. Thus the same error bounds hold. At fixed cutoff the partner inverse and the finite insertion integrals are bounded and piecewise continuous on each closed path piece, so the linear equations have unique absolutely continuous solutions, by the iterated integral series. The coefficient derivatives cancel the displayed fits by multilinearity. This proves \eqref{pt:wordder}.
\end{proof}

\paragraph{Comparison on a finite set of tests.}
Use an initial basis adapted to the flag and orthonormal in the averaged version of \eqref{pt:gram}, with the unit fixed. The equation for each weight acts on the whole corresponding lower space. Within a weight it commutes with the symmetries. Thus reflection of a moved column is the move of its reflection. Apply \eqref{pt:wordder} to each squared norm and sum over the finite actions. Gronwall's inequality gives a bounded norm at every time since $\int D(t)\,dt$ is bounded. Apply \eqref{pt:wordder} also to pairs of columns of different initial weights. The Gram matrix at the end differs from its initial value by at most
\begin{equation}\label{pt:cost}
 C\big(\ell^{-1+5\delta}+\textstyle\int D(t)\,dt\big).
\end{equation}
This avoids any assumption that the equations on successive caps are restrictions of one another. For a small bound in \eqref{pt:cost}, subtract projections on earlier grades and take the positive inverse square root of each remaining Gram block. These operations preserve the group action, fix the unit and cost at most the same order, since $(1+X)^{-1/2}=1+O(\norm X)$ for $\norm X<1/2$. For a longer strength interval subdivide, or use the bounded endpoint word estimates when the asserted error is bounded below.

At the fine end of a grid change project each pulled back local column through its own initial cap $k$. Before projection its bare cost is at most $C\ell^{k+\delta}$ by the inverse bound. The fit error is $C\ell^{-1+2\delta}$ against bounded fine partners. To bound its fit $Q$, use the decomposition into fit and residual at both ends of the pair defining the norm. The original pair is bounded by the endpoint identity. The residual costs at most
\[
 C\ell^{k+\delta} v^{-k-1+\delta}
 \le C\ell^{-1+2\delta}(\ell/v)^{k+1}
\]
up to the stop by Lemma~\ref{pt:fit}. The equation lifts integrate to zero at this clearance. A first join of two residuals costs $C\ell^{-2+4\delta}$ after summation by \eqref{pt:join}. Thus $|Q|_*^2\le C+C\ell^{-1+2\delta}|Q|_*$, proving boundedness. Expand a general word in the same way, using the product bounds at the first join. The endpoint error remains $O(\ell^{-1+2\delta})$. The pair matrix is then invertible, so the projected columns form a basis by equality of the dimensions. Round positions on the common coarser mesh, using \eqref{pt:diff} to remove this convention.

Consequently for some $\nu'>0$ the differences of the divided tensors including the empty word, up to isometries of the flag preserving $1$ and the finite symmetries, are bounded by
\begin{equation}\label{pt:modulus}
 C\ell^{-\nu'}\quad\text{at the matched grids},\qquad
 C\big(|\Delta\beta|^{\nu'}+\ell^{-\nu'}\big)\quad\text{at equal depth}.
\end{equation}
Take for example $\nu'=\min(\nu,1-5\delta)/2$. If a different fixed positive pair norm is specified on a lower cap, include its partners in the comparisons. The same error then holds on that cap in its own norm, by equivalence and the finite block operations just used.

\subsection{The limits of the tensors}\label{pt:limits}

Fix a finite collection of words and compact sets of separated points. Include the empty words and all partners for the norms. For each grade use the orthogonal complement of preceding grades in a fixed averaged pair form for that cap. This makes the choices of bases consistent when the cap is increased. The unit has norm one. On each complement the remaining choice is a compact matrix group. Indeed finite symmetry representations on the quotient are fixed, and an intertwiner between equivalent unitary realizations can be made isometric by its polar factor, also for antilinear symmetries. The change from a single form at the largest cap to these choices has bounded condition number by norm equivalence. The projection and inverse square root argument after \eqref{pt:cost} applies block by block with these prescribed forms.

For each allowed exponent $p$ choose the strengths $b_i(c,p)$ by
\[
 f(b_i)=s_G\log(3^i5^p/c).
\]
There is a unique large solution and $b_i\asymp i$ locally uniformly in $c$. Start at depth $I>i$ and descend by the matched threes of \eqref{pt:shift}. At depth $j$ the change of the logarithmic size from one step is $O(\log j/j^2)$. Their sum from $j=i$ up is $O((1+\log i)/i)$, keeping all sizes inside a slightly enlarged compact interval when $i$ is large. This also proves the estimate inductively up to any first exit. Sum the first errors of \eqref{pt:modulus} along this chain. They cost at most $C3^{-i\nu'}$. The final strength differs from $b_i$ by at most $C(1+\log i)/i$, since $f'\ge1/2$. Apply the second estimate of \eqref{pt:modulus} once, at that depth. This proves the Cauchy property modulo the compact group. Equicontinuity and boundedness give a limit on the compact configurations. Equivalently one can use sup norms of tensors with isometric actions and minimize over the group. The triangle inequality then follows by composing the isometries.

A bounded number of matched fives reduces any admissible $p$ to the least exponent under consideration clearing the denominators of the finite family. The accumulated strength discrepancy tends to zero by \eqref{pt:shift}. The equal-depth estimate proves that the limits agree. It gives continuity of the limiting orbit in $c$ and convergence for all $\ell/L(\beta)\to c$, locally uniformly at separate points. For the empty word there is no change of basis. Thus the first assertion of Proposition~\ref{P:partition} follows, with positivity for four minus signs by Proposition~\ref{pt:last}.

\paragraph{Simultaneous representatives.}
Exhaust the shapes, signs, caps and compact separated configurations by finite tests, using dense sets of positions. Every finite family fits some fixed exponent of five. Its limit restricts to the previously obtained orbit on every subfamily by the comparison of fives. Choose a realization of the larger orbit matching the earlier representative by extending a change of the earlier grades by the identity. This gives a common realization. Two such realizations are related by one element of the product of the compact grade groups, by the finite intersection property. Position continuity extends the result from the dense sets.

We give details for continuity in the parameter. On a compact interval and at fixed cap use the same short tests throughout. A continuous curve of orbits under a compact matrix group on countably many tensors has a continuous lift. To prove it, induct on the dimension and then the number of components of the group. Near a nonfixed value project to a finite collection with nonfixed value $x$. Its orbit is a compact submanifold, by the constant rank theorem applied to the group modulo the stabilizer. The normal map $(y,v)\mapsto y+v$ has invertible derivative at $(y,0)$, and compactness gives a common neighborhood with a unique nearest point. Indeed two distinct minimizers at distances tending to zero would converge on a subsequence to the same point and violate local injectivity. Require this nearest point to be $x$. The remaining group is the proper stabilizer. The resulting quotient has the original local topology, since rotating convergent representatives to the slice and taking a convergent subsequence of the rotations proves continuity of the inverse. Induction gives local lifts. On each interval of nonfixed values concatenate by a locally finite subdivision and constant rotations at the joins. At a fixed orbit every lift tends to the same point by compactness of the group. This proves the assertion. The topology used here is that of a countable product with the sum of the truncated invariant distances weighted by $2^{-i}$.

For countably many grades let $K_i$ be the compact group on grade $i$. Lift successively from orbits modulo $\prod_{i\ge j}K_i$ to orbits modulo $\prod_{i>j}K_i$. At this step the acting group is just $K_j$. To apply the preceding argument, embed the latter orbit space (modulo the tail) in a product of tensor spaces. On every finite set of coordinates take all tensor moments of its translates by the tail, with probability Haar measure, in real coordinates. This embedding is $K_j$-equivariant. The moments determine the orbit since polynomial approximation on a compact box determines the measure and its support is the full projected orbit. Alternatively the maxima of a continuous function are limits of its positive power means after adding a constant. Compactness identifies the topology on the preimage of our curve. Indeed each finite projection is bounded and a limit of representatives over converging parameters has the prescribed orbit on every finite projection. The finite intersection property gives the full orbit. Compatible lifts thus determine a continuous representative in every finite projection. To use this argument on a compact size interval choose the pair distances separately for each grade. On adjoining intervals match the endpoint bases by constant invertible changes preserving the flag and finite actions. This gives continuous representatives on $(0,\infty)$.

On the lattice first choose bases for the same forms. Approximate the continuous orbit representatives by isometries on successively larger finite tests. Convergence to the orbits is uniform on compact size intervals by \eqref{pt:modulus} and the comparison at the exact strengths. Restrict each test set to the shapes that fit the prescribed exponent of five. A diagonal choice gives convergence on every admissible test. Apply the continuous changes of bases just described as necessary. This constructs the injections in Proposition~\ref{P:fields}(f), fixing $1$ and mapping each step of the flag onto the corresponding bare physical span. At fixed target size $c$ and fixed bound on the exponents of five the cutoff can be indexed by $\beta$ alone. Indeed choose the allowed $\ell$ nearest to $cL(\beta)$ in logarithmic distance. Distinct such units have logarithmic separation bounded below by a positive number, since the differences belong to finitely many translates of $(\log3)\Z$. Thus the choice is eventually the given $\ell$ on every converging sequence in this range. On varying the target size we use the notation $\mathsf C_{\ell,\beta}$. No choice reads the torus on which the word is evaluated.

\subsection{The normalized insertion and its contacts}\label{pt:contacts}

For the ordinary run set $L_z=\beta(W_z-[W_z]_{x_0})$ and take
\begin{equation}\label{pt:M}
 M_{\ell,\beta}=\left([(\theta_0 L)(e e_0)L(0)]_{x_0}\right)^{1/2},\qquad A=L/M_{\ell,\beta}.
\end{equation}
Here the separation is fixed at each $\ell$ and rounded to the mesh. One can use a single continuous positive normalization on all size ranges. For example cover the logarithmic size line by intervals of length two centred at the integers and take a continuous partition of unity by the piecewise linear tents. At each centre choose a test distance valid on the closed interval. Average the squares in \eqref{pt:M} with the tent weights. At a fixed cutoff extend each square by taking the maximum of its real part and $\ell^{-10}$, also using this floor if the displacement rounds to zero. The integrals are continuous in $\beta$ at fixed $\ell$ by finite integration. The divisor is positive since the free four-minus Pfaffian is nonzero and links near the identity have the same strict sign by continuity and Lemma~\ref{L:sign}. The floors are inactive on compact size ranges for large $\ell$. In fact
\begin{equation}\label{pt:Mlower}
 M_{\ell,\beta}\ge c\ell^{-4-\delta}.
\end{equation}
The coefficient of \eqref{pt:actioncolumn} in $L$ is exactly $q^4$, unchanged by centring or by adding bare equations. Apply the bare coefficient bound preceding \eqref{pt:size} at cap four. All the local norms in use are equivalent. Thus $A$ is bounded and bounded away from zero in physical coordinates. On any sequence take a convergent subsequence of its coefficients. Its limit $B$ is nonzero, centred, real and invariant, common to all admissible tori. The convergence of words applies also with any bounded converging columns. This proves \ref{I:action}(ii).

In this normalization the insertion formula for the empty word and the integrated estimate on a strength interval $I$ of length at most $1/2$ read
\begin{equation}\label{pt:measure}
\begin{gathered}
 \partial_\beta[1]_x=-|x|\,\omega_{\ell,\beta}[A]_x,\qquad
 \omega_{\ell,\beta}=(\ell/q)^4 M_{\ell,\beta}/(2\beta),\\
 \int_I\omega_{\ell,\beta}\,d\beta\le C(|I|^\nu+\ell^{-\nu}).
\end{gathered}
\end{equation}
Indeed \eqref{pt:derivative} and translation give the equality. For a single pair distance $M_{\ell,\beta}=q^4 M(F)$ and $g'=-\ell^4|a x_0|\Delta F/(2\beta)$. Apply \eqref{pt:scalar}. For the continuous normalization sum the bounds for the finitely many distances in the compact range, restricting $I$ to the interval where each tent is positive and allowing a different $a$ at each distance. The root of the weighted mean of the squares is at most the sum of the positive roots. This argument also applies when $[1]_x=0$.

Put $Y=O+\mirror O$. On the mirror-even scalar line of its charge pair choose a nonzero continuous real normalization $U$ and take $U^\ell=a_{\ell,\beta}Y$ converging to it. The line is one-dimensional by Lemma~\ref{pt:invariant} and the exchange by the mirror, including when $\hv=2$. These choices can be made in the preceding bases, with $|U^\ell|_*$ bounded on compact size intervals. At a nonzero mesh displacement $z-x$ one can use \eqref{pt:size} for $A_z$ even against $U^\ell(x)$ at the nearest mesh site. The only equations subtracted at four are spin derivatives at $z$, and there are none at three. At $z=x$ use the original $L_zY(x)$, in this order. The two operators commute. Its normalized cost is at most $C\ell^{7+2\delta}$ by \eqref{pt:Mlower}, the bare bound on $U^\ell$ and the entrance product estimate.

Project $A_zU^\ell(x)$ through three at $x$, with the finite average. At $t_0\le |z-x|<2t_0$ links put $h=t_0/\ell$, using $t_0=1$ also for coincidence. By \eqref{pt:join} and the preceding bounds the cost at absorption is at most $Ch^{-7-2\delta}$ with polynomial earlier growth. For $h$ below a fixed threshold Lemma~\ref{pt:fit} gives error $C_r h^{-7-2\delta}h^{4-\delta}$ in the word with the other endpoint at separation $r$. The fit is defined without this endpoint. Sum over a shell about either point, truncating by the prescribed ball. The sum commutes with every signed permutation about the centre. It preserves the charge pair, so the resulting field is a number times $U^\ell$, the same at both points by mesh translations. There are at most $Ct_0^4$ cells. After multiplication by $(q/\ell)^4$ the error per shell is therefore
\[
 C_r h^{1-3\delta}.
\]
The dyadic sum through $\sigma\ell$ is at most $C_r(\sigma+\ell^{-1})^{1/2}$. Use the actual mesh centres for the balls. For $\sigma$ exceeding the fixed fit threshold freeze the fitted sum at that threshold. The additional terms have fixed positive clearance and bounded sum by \eqref{pt:wordbound}. Twice the weighted fitted coefficient gives $m_{\ell,\beta}(\sigma)$ in \ref{I:action}(iii), independent of $r$. This proof uses $r$ below the injectivity radius and $\sigma\le r/4$, so that the other endpoint stays clear. The constants are uniform on compact size intervals. Only separated convergence, not differentiation of $a_{\ell,\beta}$, is needed.

\subsection{Units and continuity}

The frames of Section~\ref{pt:compact} and the fit $\pi_d^0$ give the currents and the spin action by Section~\ref{wl:charges}. We now use the covariant fit of Section~\ref{pt:turns}.

Compare units $\ell$ and $\ell'=b\ell$ for fixed $b\in3^\Z5^\Z$ clearing the periods in both conventions. Indeed a fixed $b=3^k5^m$ shifts the two exponents by fixed integers. Choose the power of five large enough for both finite sets of shapes and let the power of three tend to infinity. The limits in Section~\ref{pt:limits} are independent of this choice. At common points the bare spaces coincide. The norms on each cap are equivalent uniformly along the comparison. Indeed take a common early packet end for both tests. The full row comparison changes by a bounded amount on normalized lifts by the first-period sum following \eqref{pt:size}. Equivalently apply \eqref{pt:wordbound} on the other reference cube with its fixed changed separation and divide by its positive divided mass, then interchange the cubes. Thus along a subsequence the change of bases has an invertible limit on every cap. The volume multiplier from the old divisor to the new one for shape $x$ in the new units is $T(c;b x_0)^{-|x|/|x_0|}$. The derivative changes by a factor $b$ by the coordinate change. Hence conservation is preserved and the unique current line of Lemma~\ref{pt:current} is carried to itself. Fluxes change by nonzero factors by change of variables on the sphere. The scalar kernel line is consequently preserved, also for $\hv=2$. This proves Proposition~\ref{P:fields}(c) for the stated $b$, and the mirror has the same factor. For two reference pairs in different units this permits a common nonzero field factor squared in the change of units in the proof of Proposition~\ref{P:ub-one}. It is absorbed into $\mathsf n_1$ in \eqref{e:ub-transport}.

In continuous local coordinates the derivative matrices are continuous by \eqref{pt:diff} and the partner tests. The rank-one kernel of the two current candidates has a continuous local generator by a nonzero minor. Its fluxes are continuous by fixed spheres and partner inversion. The nonzero mixed coefficient is continuous by testing on a nonzero gradient of a scalar in the kernel of $\Ybar$, itself continuous by the same rank argument. The symmetric sum divided by $2\aconst$ therefore gives continuous $T$, independent of the choice of generator since numerator and denominator scale together. Its moments give continuous rotation matrices. The expansion estimates with cap zero for the mirror-even scalar pair alone and with a distant $T$ are uniform on compact ranges by \eqref{pt:fiterror}, finite covers and boundedness of these matrices. This proves \ref{I:action}(i). Taking $U=S+\bar S$ in Section~\ref{pt:contacts} finishes the insertion assertion.

\section{A change of grid with one adjoint spinor}\label{cm:path}

We deduce Lemma~\ref{pt:comparison} from the local estimate of
Lemma~\ref{cm:step}.
We use the two link kernels, their local charge inequalities, and
the minimum of their quadratic energy from Lemma~\avn{pa:kin} and the
construction of Proposition~\avn{pa:start} of \cite{Averaging}. We also use the
pure gauge part of the change of scale in Proposition~\onen{prop:shift} of \cite{One}.
The estimates after insertion of a spinor density are specified
separately. We use the common auxiliary draws, supports, growths, restricted
sources and comparison of lifts of Theorem~\ref{mk:imp}.

Fix the widths $w=3,5$ first. All local bounds in this section
are uniform in the volume, signs, links outside the indicated
sets, width and path parameter. Norms of spin matrices include
the colour indices. Our blocks have centre $wx$ at a coarse site
$x$. Use the mean in Section~\ref{fw:rule} on the filled fine links in
the first spinor average. The same proof applies for width five.
Any two shortest paths differ by a bounded number of face exchanges,
so their transports lie in the ball of strict convexity for small
enough chords. The mean there satisfies $\sum_i\log(U_i U^{-1})=0$.
Include the seam sign on the lift, with one orthogonal transport
per site as in \eqref{CH:Q}.

\subsection{A Gaussian on the common lattice}

Let $U$ be the filled fine field. Let $T$ send a spinor to
its parallel copies multiplied by $w^{-2}$ on the block.
Write $P=TT^*$ and $D=D(U)$. Thus $T^*T=1$. For
\[
 h=1/w,\qquad d=(1-h)/2,\qquad c=h/d,\qquad H=D+cP
\]
use the Gaussian pin of mean $\sqrt h\,T^*\lambda$ and covariance
$dC^{-1}$. At width three this is \eqref{CH:K} before the scalar
change by $\sqrt{z_0}$. Define
\begin{equation}\label{cm:compression}
 A=d^{-1}(1-cT^*H^{-1}T),\qquad
 l=\tfrac12\Tr\log H+\tfrac12\Tr_{\rm coarse}\log(dI).
\end{equation}
Indeed the integral of the unnormalized pin is
$d^{-n_c/2}$ for $n_c$ coarse Grassmann variables.

\begin{lemma}\label{cm:pivot}
For sufficiently small fine faces, $\Re H\ge c_*I$, where
$\Re H=(H+H^*)/2$. The integral over the fine spinors with the
pin at $\eta$ is
\[
 \exp(l-\eta^{\mathsf T}CA\eta/2).
\]
The operator $A$ satisfies \eqref{e:GW} and has the index of $D$.
\end{lemma}
\begin{proof}
At trivial links decompose into coarse momenta. On each fibre
$\Re D=D^*D/2$ by \eqref{e:GW}. By \eqref{IX:free} only the
constant wave at momentum zero can be in its kernel. That wave
is in the range of $T$. Compactness of the momentum torus gives
a strict bound. The bound persists by the box argument of
Lemma~\ref{IX:box}. Indeed the partial sums in \eqref{IX:series}
and the block transports have fixed range at fixed truncation,
and in the tree frame on a fixed box they tend uniformly to their
trivial values with the face bound. The proof by cutoffs there
uses no particular value of the block width.

Completing the square with fine block $CH$ gives the Schur
complement $CA$ and the two normalizing ratios
$\Pf(CH)/\Pf(C)$ and $\Pf(C)/\Pf(C/d)$ on the respective spaces.
The first ratio has the logarithm in \eqref{cm:compression} by
continuation from one through $(1-s)I+sH$. The determinant is
real by $\gamma_5$-Hermiticity and nonzero on this segment.
The trace of the principal logarithm is real by conjugate pairing.
The transpose and $\gamma_5$ identities pass to the Schur
complement since $T$ is real and acts trivially on spin.

Put $L=\sqrt h\,H^{-1}T/d$. Then
\[
 DL=\sqrt h\,TA,\qquad \sqrt h\,T^*L=1-dA .
\]
In $L^*(D+D^*)L=L^*D^*DL$ these give
$A+A^*=(h+2d)A^*A=A^*A$. Also $L$ and $\sqrt h\,T^*$
identify the kernels. Indeed for $D\psi=0$,
$H\psi=cT T^*\psi$ gives $L\sqrt h\,T^*\psi=\psi$ and
$A T^*\psi=0$. Both kernels are chiral and the projection
commutes with $\gamma_5$.
\end{proof}

Let $V$ be a coarse field. Call the pair compatible at tolerance
$\rho$ if the fine and coarse faces have distances at most $\rho$
from one and each coarse bond is within $\rho$ of the straight
fine transport between its ends. The frames at the roots are
common. Write $D_c=D(V)$ and set
\begin{equation}\label{cm:polar}
 R_t=(1-t)(A-1)+t(D_c-1),\qquad
 D_t=1+R_t(R_t^*R_t)^{-1/2},\qquad 0\le t\le1 .
\end{equation}

\begin{lemma}\label{cm:free}
At trivial links $R_t^*R_t$ has a uniform strictly positive
lower bound. The only zero of $D_t(p)$ is at $p=0$, with
$D_t(p)=i\gamma\cdot p+O(|p|^2)$. On compatible pairs at
sufficiently small tolerance the polar factor exists, $D_t$
satisfies \eqref{e:GW} and its index equals that of $D$.
Also $\Re D_t+c' T_1T_1^*\ge c''I$ for every fixed $c'>0$,
where $T_1$ is the isometry for the next width three on $V$.
\end{lemma}
\begin{proof}
At nonzero coarse momentum $p$ the Schur formula gives
$A^{-1}=d+hT^*D^{-1}T$. For example multiply this equality
by $A$ using $D^{-1}-H^{-1}=cD^{-1}PH^{-1}$.
By \eqref{IX:free}
\[
 D(k)^{-1}=\tfrac12-i\gamma\cdot q(k),\qquad
 q_\nu(k)=\frac{\sin k_\nu}{2(\omega_k+\sum_\mu(1-\cos k_\mu)-1)} .
\]
Thus $A^{-1}$ has the same scalar part and vector
\[
 Q(p)=h\sum_{wk=p\bmod 2\pi}q(k)
          \prod_\mu\left(\frac{\sin(p_\mu/2)}
                            {w\sin(k_\mu/2)}\right)^2 .
\]
These weights are the squared Fourier coefficients of the
normalized block constant, by summing the geometric series.
Use the limiting ratios at zero. For $0<p_\nu<\pi$, with the
other aliases fixed, order the absolute angles in the $\nu$
coordinate. The numerators before division by $w$ are
$p_\nu,2\pi-p_\nu,2\pi+p_\nu,\ldots,(w-1)\pi+p_\nu$.
Signs alternate starting with plus. Apart from common factors
the magnitudes are proportional to
\[
 \frac{\cot(|k_\nu|/2)}{\omega_k+\sum_\mu(1-\cos k_\mu)-1}.
\]
The denominator is positive and nondecreasing by \eqref{IX:free}.
The numerator strictly decreases. At least one choice of the
other aliases has positive weight. Hence $Q_\nu$ has the sign
of $\sin p_\nu$ when nonzero sine occurs, by reflection also
for negative $p_\nu$. It vanishes at the two reflection points
by pairing. The vector part of $A-1$ is
$i\gamma\cdot Q/(1/4+|Q|^2)$. Consequently $R_t$ has the
form $a+i\gamma\cdot v$ with $a,v$ real and $v\ne0$ away from
the corners. Its square modulus is $a^2+|v|^2$.
At every nonzero corner both unitaries are $1$. At zero they
are $-1$ by Lemma~\ref{cm:pivot}. The principal alias gives
$Q=p/|p|^2+O(|p|)$ near zero and the other aliases are bounded
there. Thus both unitaries have the same linear term and so
does the polar factor. This proves both free gap assertions,
using the constant-wave argument of Lemma~\ref{cm:pivot}
for the next pin.

For the first gap approximate $H^{-1}$ in norm by polynomials,
using $\|1-\epsilon H\|^2\le1-2\epsilon c_*+\epsilon^2\|H\|^2<1$
for fixed small $\epsilon$. On fixed boxes take the fine tree
frame and its restriction to the roots. By compatibility all
coarse bonds there tend to one with $\rho$. Apply the same box
argument, then approximate the inverse square root on the
resulting positive interval and repeat for the next pin. The
unitary factor respects the two adjoint symmetries by uniqueness
of the polar decomposition, using also its left positive form.
Unitarity now gives \eqref{e:GW}. By \eqref{CH:ind} the index
is continuous and integral. Use $t=0$.
\end{proof}

\begin{lemma}\label{cm:local}
The kernels in \eqref{cm:compression} and \eqref{cm:polar},
including the summands of $l$ obtained by taking diagonal
traces, have exponentially summable rows of local terms. A
term reads a connected set containing its endpoints. The weight
is exponential in the length of a tree covering that set. The
same holds after one $t$ derivative and any fixed number of
link derivatives in the small charts. A changed link or seam
must be reached by a term contributing to a difference.
\end{lemma}
\begin{proof}
Use the series argument of \cite{HJL} in the following form.
For the finite range contraction $h$ of \eqref{IX:series} group
a fixed number $k$ of factors. The sum of entry suprema of
$h^k$ in a row or column is at most
$C(1+k)^4(99/100)^k$. Choose it below $1/4$ and keep all
intermediate sites between groups. Each group reads a bounded
ball, paid for by decreasing the exponential rate. This gives
the assertion for $D$. Products concatenate the trees and
multiply the row and column bounds, taking sums of suprema.

When iterating the argument on an infinite range
kernel $K$ with $\|K\|\le a<1$, bounds on entries of $K^k$
alone need not bound the individual presentations. First
truncate the presentation of $K$ at tree length $M$. The
discarded part has row and column costs $Ce^{-cM}$ at rate
zero. The truncated operator has norm at most $(1+a)/2$.
In $K^k$ keep the product with no discarded factors as one
entry per endpoint, reading the whole ball of radius $kM$.
It costs at most $C(1+kM)^4((1+a)/2)^k$. All other products
cost at most $k C_1^k e^{-cM}$ by telescoping. Choose $M$ a
sufficiently large multiple of $k$, then $k$ large, then a
positive rate small enough to keep the combined cost below
$1/2$. On a lift the same proof uses lifted endpoints and
periodic data. It applies to $1-\epsilon H$ and
$1-R_t^*R_t/C$ for large $C$. The series for the inverse,
logarithm and inverse square root have bounded coefficients
after the constant rescalings. In a differentiated series
keep each differentiated group separately. At each fixed
order its cost is bounded by the product rule on the previous
presentations. The polynomial counting choices of groups is
summable against the geometric decay. This proves the assertions
also for differences by keeping only terms that reach the change.
\end{proof}

\subsection{The link variables and the endpoint maps}

Use the plain normalized pin $k_\beta$ of \cite[(\avn{eq:kernel})]{Averaging} of
width $w$, with Ba{\l}aban's link averages and the noise
specified there. Use the reverse kernel $M_\beta(X\mid Y)$ of the
construction of Lemma~\avn{pa:kin} of \cite{Averaging}. In the reverse kernel use the
internal Wilson cost in each cell at strength $\epsilon_1\beta$
and, for each crossing $v$ above $e$, the cost
$\epsilon_1\beta\,\operatorname{avg}|A v B-Y_e|^2/2$.
Here $A,B$ are the two shortest arms in their respective cells,
averaged independently over coordinate orders. Normalize each
crossing at fixed interiors and each interior separately.
With the small fixed $\epsilon_1$ in that lemma use the link weight
\begin{equation}\label{cm:links}
 (e^{-\beta W(X)/2}k_\beta(Y\mid X))^{1-t}
 M_\beta(X\mid Y)^t e^{-B W(Y)/2}.
\end{equation}
Write $\chi(t)$ for the kinetic number at the quadratic minimum
in the fine variables in units of $\beta$, excluding the $B$ term.
Thus
\begin{equation}\label{cm:kin}
 \chi(0)=1,\quad\chi(1)=0,\quad
 1/2\le-\chi'(t)\le w^2,\quad b=\beta\chi(t)+B .
\end{equation}
We shall work in $|b/\beta-1|\le1/8$ with $B\ge0$ on this
interval. Indeed $1-t+B/\beta\ge 3/8$ there. The inequalities
for the slots in the proof of Lemma~\avn{pa:kin} of \cite{Averaging} control
both the fine faces and the discrepancies of every pin word from
$Y$ by a fixed local sum of the nonnegative energies, after
squaring the distances. For the reverse kernel this uses the
internal faces and crossing excesses to control the slots in
the copy gauge, then the coarse faces to control the faces of
the copy. We use this observation also at $t=1$.

Here is a choice of compatible pair that leaves the fine filling
fixed. Let $U=\Phi_\omega X$ and $S_e$ the straight word on $U$
over $e$. On each unoriented bond choose $V_e=Y_e$ with a
smooth cutoff probability in the squared distance from $S_e$
to $Y_e$, equal to one through distance $q^{-2}$ and zero from
$2q^{-2}$ on. Otherwise take $V_e=S_e$. Use independent draws
and the inverse in reverse orientation. For large $q$ the
transition lies in the normal chart. Every face of $V$ has
distance at most $Cq^{-2}$, by comparison with the $w^2$ fine
faces. On the first interval multiply \eqref{cm:links} by
\begin{equation}\label{cm:weight}
 \exp\{(1-t)l-\tfrac12\eta^{\mathsf T}CD_t\eta\}.
\end{equation}
Average the whole expression in the draws. The links of
\eqref{cm:links} are always the original links.

Keep $t=1$ for the following intervals. Use \eqref{cm:weight}
with $D_t$ replaced by the overlap on the field described below.
Mark every closed coarse mesh cube failing the original test
on $Y$ or containing a bond where the second choice for $V$
was used. Outside these cubes $V=Y$.
\begin{enumerate}[nosep]
\item Starting with $V$, force each marked cube independently
with probability $\tau$. Keep the other closed cubes. Keep
all mesh edges, and fill the remaining cells in order of dimension
with the auxiliary laws of Lemma~\ref{re:solver}.
\item Keep the marked cubes forced. On mesh edges outside the
kept cubes change each bond independently from $V$ to $Y$
with probability $\tau$. Fill again from these data with the
auxiliary laws.
\item Release each marked cube passing the original test on
$Y$ independently with probability $\tau$, using the auxiliary
laws on the remaining cells.
\item In three successive intervals, one in each dimension
$2,3,4$, change the solver in each unkept cell of that dimension
independently to the original one with probability $\tau$.
\end{enumerate}
Each time $\tau$ goes from zero to one. Use the extension in
Lemma~\avn{lem:fil-mesh} of \cite{Averaging} with larger constants until the solvers
are changed. More explicitly, start with the larger bound on
the kept faces. On a kept cell the coordinate tree gives distance
$C/q$ for links in its frame by commuting the steps. On an
unkept edge no constraint is required, since it is a tree. At
each higher dimension choose the extension constants for the
larger of the previous bounds and the original ones. This is
the induction in the construction following Proposition~\ref{mk:centre}. At a change of solver the
boundary already meets the original bounds, since every kept
cube passes the original test and every edge has its value in $Y$.
The auxiliary laws have smooth densities in the boundary links,
and the original solvers fill only cells of cubes that fail the
original test. Choose $q$ after these finitely
many constants and the tolerance in Lemma~\ref{cm:free}, then
the original small face threshold and finally the smaller chart
and comparison thresholds. Use the independent frame averages
and colour symmetrization of Sections~\ref{mk:sec} and
\ref{pt:colour}. All fills have bounded range. The two laws at
a junction agree, including the junction where the mesh edges
have all been restored. Every effective switch has a failed
coarse test, a nearby failed fine test or a large mismatch with
an original straight transport. In fact in the absence of a
nearby fine failure $U=X$ on that word. Each witness thus costs
a fixed positive local energy in the slot inequalities.

\begin{proposition}\label{cm:ends}
For every parameter the visible density obtained by integrating
$X$ obeys the finite chiral identity with contact one and has
nonnegative link marginal. At $(t,B)=(0,0)$ integration gives
the ordinary fine integral. At the last endpoint it gives the
ordinary coarse integral of strength $B$. A separated product
of physical columns of Lemma~\ref{pt:jets} on $Y,\eta$ at the
first endpoint pulls back to a product of bounded range fine
operators. The pullback commutes with the finite symmetries.
\end{proposition}
\begin{proof}
For each draw use Lemmas~\ref{cm:free}, \ref{L:contact} and
Theorem~\ref{IX:T}, on the switching intervals directly on
the final filled field of that draw. Positivity follows from
Lemma~\ref{L:sign} at $m=0$ with the normalization by $\Pf C$,
and $e^{(1-t)l}>0$. At the first end undo the Schur integration
of Lemma~\ref{cm:pivot} and integrate the two normalized pins.
At the last end integrate the crossings first and then the
internal cells. These equalities include every site constant.

For a physical column use the shifted letters
$a=\eta+C^{-1}\partial_\eta/2$. Take its transpose on $1$
as in \eqref{pt:transpose}. The Gaussian integral replaces
each $a$ by $\sqrt h\,T^*a_{\rm fine}$ in the operator
prescription. To see this, a pair under \eqref{pt:transpose}
has subtraction $C^{-1}/2$. The noise adds $dC^{-1}$, leaving
subtraction $hC^{-1}/2$, precisely that for the projected fine
letters. All disjoint pairings follow by expanding the two
finite heat polynomials. Integrate the link coefficients with
the factors of $k_\beta$ meeting the column. These factors and
the noise variables separate for disjoint columns. On the fine
side keep any filling draws inside the decorated integral.
The enlarged support is bounded because the two pins and the
filled transports have bounded range. Lemma~\ref{pt:operators}
and the covariance of the choices give the asserted intertwining.
\end{proof}

\subsection{The derivative as a sum over cells}

Use $F=q^{-4}(bW_z-c_q)$ on the visible lattice. For the other
physical columns use the stencils of Lemma~\ref{pt:jets} with
the scaled links at $b$ and Wick constants of the free visible
law. Take the free link precision from the quadratic minimum
of \eqref{cm:links}, normalized by $b$, and the free spin
symbol of Lemma~\ref{cm:free}. On the switching intervals the
free law is the ordinary one. For a link divergence allow the
cutoff inside the derivative to test the original fine faces
and pin discrepancies as well as the coarse faces, with a fixed
enlargement including all dependent tests. On the support of
this cutoff all incident choices use the original links and
keep the incident cubes. In particular a change of the
differentiated bond changes no boundary datum in an extension.
The divergence operates before the hidden integration. At the
ordinary end one may drop the extra cutoff on equation columns,
whose disjoint words are zero.

The free precision is uniformly comparable on transverse
potentials to the curl precision. For the lower bound use the
slot inequalities and minimize. For the upper bound use the
copy. Its inverse on transverse potentials has order $|p|^{-2}$
and retains this bound after a fixed number of parameter
derivatives in $(t,B/\beta)$. Indeed the hidden Hessian has a
uniform gap, so its Schur form has bounded analytic momentum
derivatives. Its constant and linear terms vanish by the upper
bound, also after parameter differentiation. Differentiate the
inverse on the transverse space. For spinors use the simple
pole and uniform slope of Lemma~\ref{cm:free}. Thus the free
subtractions are smooth in these parameters by dominated
integration. This also justifies the leading free coordinates
in Lemma~\ref{pt:jets} here. The free gauge corrections on
polynomials use only the leading curl form, fixed by
\eqref{cm:kin}, and the exact gradient kernel. Integrating a
hidden Gaussian at fixed visible field gives this Schur form
also when a visible derivative stands outside the integral.

\begin{lemma}\label{cm:derivative}
The divided variations are \eqref{pt:variation}. The derivative
in $B$ at fixed time has density $-W_z/2$. The derivative in
interval time at fixed $B$ has an invariant cell density $J_z$.
Up to constants the coefficient of the curvature norm in its
free row is $-q^4\beta\chi'(t)/(2b)$ on the first interval and
zero on the other intervals. The other invariant term through
four is a spin equation. A spin or link divergence placed to
the left of the varied density integrates to zero against
physical columns of disjoint support.
\end{lemma}
\begin{proof}
For the first interval differentiate the logarithm of
\eqref{cm:links} and the scalar $(1-t)l$. Use the actual
normalized kernels. Share each term equally among its incident
cells, using the diagonal trace for $l$. For the quadratic
variation the following division among cells preserves the
symmetry separately. Write $U_t=D_t-1$ and let $P_z$ be the
site projection in the cell. Set
\[
 B_z=\tfrac12(P_z\dot D_t+\dot D_tP_z),\qquad
 A_z=\tfrac12(B_z-U_tB_z^*U_t).
\]
Then $\sum_z A_z=\dot D_t$ by differentiating unitarity.
Each summand obeys the transpose and $\gamma_5$ symmetries
and $U_t^*A_z+A_z^*U_t=0$. It is the derivative at zero of
the polar factor of $U_t+sB_z$, by expansion of the inverse
square root. The index on that arc is constant by \eqref{CH:ind}.
Differentiate Lemma~\ref{L:contact} on this arc. This proves
invariance of the insertion $-\eta^{\mathsf T}CA_z\eta/2$
acting by multiplication on the Gaussian density. Its tails
are summable by Lemma~\ref{cm:local}. On a switching interval
differentiate the product law by fixing each Bernoulli variable
first to one, then to zero, and subtracting the full densities.
The change has the witness above. The sign of the derivative
is with respect to the stated order of the switch. Each
difference separately obeys the finite identity. All cell
assignments can be averaged over the signed permutations.
This defines $J_z$.

Apply the ordered operators to the differentiated density.
Integration by parts proves the assertion for divergences,
also when the differentiated density contains legs in the
support of the divergence. No derivative is commuted through
that density. Differentiation of a column gives its own local
term. At fixed periods and strengths the operations are
justified by bounded integrands on each closed parameter piece,
using the gaps, positivity of the link pin normalizers and the
finite Bernoulli products. The divided identity follows since
the number of cells is $(\ell/q)^4|x|$ and the reference power
is $|x|/|x_0|$. Cell means on the reference agree by translation.
Where the denominator is used its positivity is also proved
below.

In the free calculation the determinant share and the spin
variation at fixed scaled potentials see only trivial links.
The leading link variation is the partial time derivative of
the quadratic cost, with the pin minima subtracted. For a
normalized pin this follows by completing its free square,
which leaves a determinant independent of the linear shift.
The conditional Gaussian mean of a quadratic form is its value
at the conditional minimum plus a constant. Its derivative
there agrees, after summation, with the derivative of the
minimum since the slot gradient vanishes. On a constant curl
the slot solution is translation invariant up to a gradient
by uniqueness in the tree frame. Each invariant local payment
therefore gives the per-site value times the cell volume.
Equivalently apply Lemma~\avn{ind:coeflem} of \cite{Averaging} to the minimized
quadratic form and its derivative. This gives the stated
coefficient, including the minus sign from the exponential.
All switches are idle on the free chart. Lemma~\ref{pt:invariant}
gives the assertion modulo equations. An invariant source
through weight four has one spinor and one constant Dirac
source. Their two scalar pairings are exchanged by reflection,
leaving the line of $\sum_i\partial_i a_i$.
\end{proof}

\subsection{The contribution of the spinor to the clock}\label{cm:clock}

Use the coefficient of Lemma~\avn{ind:coeflem} of \cite{Averaging}. Write $T_0$ for
a unit algebra element, $iQ$ for the eigenvalues of $\ad T_0$,
and $C_G=\sum Q^2$ with multiplicities. Use the link field
\[
 B_\mu(x;z)=\exp(z(x_1(e_\mu)_2-x_2(e_\mu)_1)T_0/2)
\]
formally through order two. The coefficient of a scalar action
is the second derivative in $z$ per site. On this field the
classical inverse image of an ordinary step of width $w$ is
$B(z/w^2)$ up to gauge. Indeed pin words for opposite offsets
give opposite phases relative to the straight word, by reversal
of the offsets and reflection of the paths. Their average has
positive Hermitian part and vanishing skew part near zero. Thus
the pin is minimized. Its excess has zero first derivatives.
The force of the invariant link cost commutes with $T_0$ by
constant gauge invariance and is constant by magnetic translations.
Inversion of all axes preserves the background and reverses
the force, hence the force vanishes. In the tree section the
slot Hessian is invertible, so the stationary solution is unique
order by order. These arguments are those for width three in
\cite[Section~\avn{sec:indO}]{Averaging}. The mean transport in a spin block is
along the chord in this background, since the two opposite
orders of a shortest path have opposite areas relative to the
chord.

The classical spin operator starts at the free overlap or at the
zero noise value of the visible operator of Section~\ref{cm:path}
on the classical hidden minimum. Here zero noise refers to
the links only. Normalize the classical contact to one as in
\eqref{cm:compression}. Iterate the Schur formula on the
successive classical backgrounds. For a step let $\kappa_i$
denote the coefficient of $l$ in \eqref{cm:compression} per
output site, summing the charges.

\begin{lemma}\label{cm:jet}
The three magnetic coefficients of the classical spin operator
converge geometrically in exponentially weighted row sums to
common limits for the starts above. The free symbols have a
common strip of analyticity, only the simple zero at the origin
on the real zone and uniformly gapped penalized inverses for
a single step.
\end{lemma}
\begin{proof}
At the path start the hidden minimum on $B(z)$ is covariant
under magnetic translations by the coarse lattice, by
uniqueness in the section up to gauge. Its first two derivatives
in the frame based at a root are bounded by a polynomial in
the distance to the root. In fact the first solves the flat
slot equation with data linear in the coordinates. The second
solves it with quadratic data by the product rule. The inverse
has exponential rows by the finite range Hessian bound of
Lemma~\avn{pa:kin} of \cite{Averaging}. This proves the assertion about the
input coefficients by Lemma~\ref{cm:local}. The same argument
works for the ordinary start by \eqref{IX:series}. Simultaneous
root translations with the magnetic gauge changes reduce
kernels on a charge space to sums of the shifts
\[
 (S_u f)(x)=e^{iQz(x_1u_2-x_2u_1)/2}f(x+u).
\]
The coefficients can act on a whole charge space since the
kernel commutes with $\exp(tT_0)$.

Here are details of the free convergence used also at the
terminal lattice. For a product $R$ of widths, the pin has
mean map $Q_R=R^{-1/2}T_R^*$, where $T_R$ is the constant
isometry, and noise $(1-1/R)/2$. This follows by composing the
means and adding the covariances. For the initial symbol $D_0$
write $k_l=(p+2\pi l)/R$, $|l_\mu|\le(R-1)/2$ and
$F_l=\prod_\mu\sin(Rk_{l,\mu}/2)/(R\sin(k_{l,\mu}/2))$.
Then
\begin{equation}\label{cm:aliases}
 D_R^{-1}=(1-1/R)/2+R^{-1}\sum_l F_l^2D_0(k_l)^{-1}.
\end{equation}
Use the same argument as in Lemma~\ref{mk:flat}. In a small
complex strip $|F_l|\le C\prod_\mu(1+|l_\mu|)^{-1}$.
The noncentral rescaled inverses are bounded by $C/(1+|l|)$,
by the simple real zero and perturbation by $O(|\Im p|/R)$.
Near zero split off the term $A^{-1}$ with
$A=R D_0(p/R)/F_0^2$. Invert as $A(1+BA)^{-1}$ with the
bounded analytic remainder $B$. Elsewhere the inverse on the
real zone has Hermitian part $1/2$, and the bounds on a strip
allow a uniform narrowing. To take the limit on
$0<|l|\le\sqrt R$, replace each denominator $R\sin(k_{l,\mu}/2)$
by $(p_\mu+2\pi l_\mu)/2$ with relative error $O(R^{-1})$,
and $R^{-1}D_0(k_l)^{-1}$ by $(i\gamma\cdot(p+2\pi l))^{-1}$
with absolute error $O(R^{-1})$. The tail of squared filters
is $O(R^{-1/2})$. Compare $A$ separately at $l=0$.
This proves the claimed convergence by contour displacement.
Compactness, including the limit, gives the one-step penalized
gap as in Lemma~\ref{cm:pivot}.

For a packet of ratio $R$ let $M,\widetilde M$ be the two
conditional linear maps from the last spinor to the first,
for the operator and its adjoint. At a fine offset $u$ the
symbol for $M$ is
\[
 R^{-5/2}\sum_l e^{ik_l\cdot u} F_l D_0(k_l)^{-1}D_R(p).
\]
Here $D_0$ may be any incoming free symbol. This is the cross
covariance times the coarse precision. The principal pole cancels
by the factorization just given. After removing $R^{-3/2}$
the other terms on $|l|\asymp2^j$ sum to at most
$C2^{-j}(1+j)^4$. Thus each row has exponential sum
$CR^{-3/2}$ in coarse distance from its block, also for
$\widetilde M$.

For order $a=1,2$ the linear map on the top input coefficient
$K$ in a packet is exactly
\[
 R^{-2a}\widetilde M^* K M .
\]
Indeed vary the Schur complement at fixed pins. The variations
of the two stationary substitutions disappear by their equations,
and the fine curvature parameter is $z/R^2$. At order $a$ no
magnetic product derivative can act on this term. The norm
is at most $C R^{1-2a}$, counting $R^4$ fine offsets at the
left. For an output exponential weight take its exponent
smaller than that of the mean maps. The weight needed on $K$
is then at most the same exponent divided by $R$, up to a
bounded factor. At fixed $R$ the remaining terms are Lipschitz
on bounded sets of the lower coefficients at slightly larger
rates. To see this multiply $S_uS_v$ and differentiate the
phase $e^{iQz(u_1v_2-u_2v_1)/2}$. Only fixed powers of lengths
are lost. Inverses are differentiated by multiplying the
identity for the inverse, with free inverse factors bounded
on a strip by the penalized gap. Use decreasing rates at orders
zero, one and two. Fix a ternary $R$ making both top norms
less than $1/2$. At each order the affine recursion therefore
has a unique limiting fixed point for this packet. Iterating
the difference from that point sums a geometric sequence
against the geometrically converging lower data. This argument
applies in each residue class of levels with the same limiting
map. It proves the lemma.
\end{proof}

\begin{lemma}\label{cm:charge}
There is a continuous function $e$ of the three classical spin
coefficients on the compact closure just obtained such that,
for a step of width $w$ from $D_f$ to $D_c$,
\begin{equation}\label{cm:tel}
 \kappa_i=e(D_f)-e(D_c)-\frac{C_G}{12\pi^2}\log w .
\end{equation}
For ternary steps $\kappa_i$ converges geometrically to
$-C_G\log(3)/(12\pi^2)$.
\end{lemma}
\begin{proof}
Work first on one charge, with multiplicity one at zero field,
or take the trace over its multiplicity throughout. Write
$\mathfrak t$ for the integral of the symbol trace with measure
$d^4p/(2\pi)^4$. Products of shifts give, through degree two,
\[
 F*G=FG-\tfrac{iQz}2(F_1G_2-F_2G_1)
 -\tfrac{Q^2z^2}8(F_{11}G_{22}-2F_{12}G_{12}+F_{22}G_{11}),
\]
where subscripts are momentum derivatives. In a trace of two
factors the corrections integrate to zero by parts. On a cell
with several sites use parallel frames to its centre, so
translations between cells use the coarse shifts. Trace per
cell is the sum of diagonal traces at its sites.

For invertible constant coefficient put
$\mathcal L(K)=\tfrac14\mathfrak t\log(K^\dagger*K)$, with the symbol
\(\dagger\) denoting adjunction. Its derivative in a parameter
$s$ is $\tfrac12\Re\mathfrak t(K^{-1}*\partial_s K)$ by cyclicity,
using the resolvent integral of the logarithm. This calculation
is valid coefficientwise since the constant term of $K^\dagger*K$
is uniformly positive at each fixed regulator. Unit triangular
multipliers leave $\mathcal L$ unchanged by integration of the
derivative along the segment from one. Define
$E_D(m)=\partial_z^2\mathcal L(D+m)|_{z=0}$ in own site units.

Put $Q_0=\sqrt h\,T^*$, $\alpha=1/d$. The joint matrix is
\[
 K=\begin{pmatrix} D_f+\alpha Q_0^*Q_0&-\alpha Q_0^*\\
                    -\alpha Q_0&\alpha I\end{pmatrix}
 =U_1\operatorname{diag}(D_f,\alpha I)V_1
 =U_2\operatorname{diag}(H,D_c)V_2 ,
\]
where the triangular multipliers are obtained by eliminating
the second and first blocks respectively. In particular $V_1$
has lower block $-Q_0$, $V_2$ upper block $-H^{-1}\alpha Q_0^*$,
and the left multipliers have the opposite blocks with the
factors in reverse order, $Q_0$ and $Q_0^*$ exchanged. Use
$mI$ in the first diagonalization and $m\operatorname{diag}(I,wI)$
in the second. In the first coordinates the second regulator is
$mW$ with
\[
 W=U_1^{-1}U_2\operatorname{diag}(I,wI)V_2V_1^{-1}.
\]
At zero field and momentum the low space is the fine constants
with second component zero. The compression of $W$ there is
one. Indeed $V_1^{-1}$ gives $(x,Q_0x)$, and $V_2$ kills
its first component since $D_fx=0$. The left argument is the
same for $D_f^*$. Now $w\|Q_0x\|^2=\|x\|^2$ on constants.

Interpolate these regulators by $m(I+s(W-I))$ in the first
coordinates. Put $v=(|p|^2+m^2)^{1/2}$ near zero. The low
block is $i\gamma\cdot p/w+m+O(v^2)$ in an orthonormal
constant frame, the mixed blocks are $O(v)$ and the high
block is uniformly invertible for small $m$. The linear term
follows by putting the low plane wave into the cell frame.
The changes of its vectors are killed on the two sides at
zero. Block inversion gives for the inverse $G$ at $z=0$
the bound $C/v$ on the low block and $C$ on the other blocks.
Each momentum derivative costs $v^{-1}$ by the same Schur
formula. At degree $a$ the bounds are $C v^{-1-2a}$ and
$C v^{-2a}$ respectively, with the same derivative cost.
Indeed in solving $K_m*G=1$ the outer ordinary inverse costs
at most $v^{-1}$, and a product correction of order $k\ge1$
uses $k$ derivatives on $G$ of lower order, with $1+k\le2k$.
For a high row the outer inverse is bounded. Use $G*K_m=1$
for high columns. Off zero all estimates are bounded.
Since the low block of $W-I$ is $O(|p|)$ at order zero,
the change in $\partial_z^2\mathcal L$ is bounded by
$Cm(1+\int_{|p|<1}v^{-4}\,d^4p)=o(1)$. The fine cell
multiplicity $w^4$ cancels the two derivatives of the
argument $z/w^2$. The gapped block tends to its unregulated
value. Hence $\kappa_i=\lim_{m\downarrow0}(E_{D_f}(m)-E_{D_c}(wm))$
on this charge.

Finally $E_D'(m)=\tfrac12\Re\partial_z^2\mathfrak t(D+m)^{-1}$.
At degree two the part of order $v^{-5}$ is obtained with
$i\gamma\cdot p+m$ alone. Indeed a symbol coefficient of
positive degree $a$ costs one more inverse instead of $2a$
powers of $v^{-1}$. Replacing the linear symbol by its quadratic
remainder between two inverses gains a power, also after
differentiation since its derivatives of order $j$ cost
$O(v^{2-j})$. The inverse recursion just used thus bounds
the error by $Cv^{-4}$. For the linear symbol multiply by
$m-i\gamma\cdot p$. The square denominator is $u+zS$,
$u=|p|^2+m^2$, $S=-iQ\gamma_1\gamma_2$. Odd spin traces vanish.
The first correction of its inverse is $-Su^{-2}$, and
the second is
\[
 S^2u^{-3}+Q^2\{-u^{-3}+2(p_1^2+p_2^2)u^{-4}\}
\]
by the displayed product. Here $S^2=Q^2$. Extending the leading
integral to $\R^4$ costs $O(1)$. Radial integration gives
$\int u^{-3}\,d^4p/(2\pi)^4=1/(32\pi^2 m^2)$, and integration
of $\partial_{p_i}(p_i u^{-3})$ gives
$\int(p_1^2+p_2^2)u^{-4}=\tfrac13\int u^{-3}$. With four spin
components, the factor $1/2$ and the second derivative,
\[
 E_D'(m)=Q^2/(12\pi^2 m)+O(1+|\log m|).
\]
The integrable remainder is uniform. Thus the finite part after
subtracting the logarithm is continuous by uniform convergence.
Sum these finite parts to define $e$. This proves \eqref{cm:tel}.
The local gapped trace itself converges geometrically by
Lemma~\ref{cm:jet} and the inverse differentiation formula.
\end{proof}

\subsection{A local estimate for the comparison}

We specify the remaining estimate on the averaging integral.
A prefix consists of successive integrations while the incoming
strength is above a fixed floor. Include the output of the last
such step. Use the true normalized kernels on the visible
lattice. At the fine end the initial hidden integration uses
the plain pin and \eqref{cm:compression}. Its classical data
are those of an extra step. For width three the two choices
of transport agree on the small chart. A scalar rescaling of
the outgoing spinor, including its Jacobian, is made at a
hidden step when normalizing the slope. In particular compare
the width-three endpoint with the ordinary step in the same
$\sqrt{z_0}$ coordinates. The operators and derivatives of
Section~\ref{cm:path} act before this change of variables.
All site constants are retained.

Here is notation for measuring a regular step. Write $\mathsf C_i$
for the classical link minimum, normalized to kinetic number one,
and $D_i^{\rm cl}$ for the successive Schur complements on the
minimizing histories. At the visible start minimize the leading
link cost of \eqref{cm:links}, including the subtraction of the
crossing minima, and divide by $b$ of \eqref{cm:kin}. Use
$W/2$ for the ordinary start. Set $s_i=1/b_i$. Subtract from
$g_i$ its order zero value $g_i^0$. This is obtained by
Gaussian integration on the successive minima, transporting
the previous $g^0$ by evaluation there and removing the constant
and the kinetic coefficient at each step. Include the pin
normalizers and minus the spin log body in this operation.
Start with zero before any integration. Thus in the notation
of \eqref{fw:reg} take as regular coordinates $x_i$ the
corrections $g_i-g_i^0,E_i,V_i,a_i-1$ including the corresponding
long terms, with the scalar at one removed. Use a fixed smaller
regular domain and fixed smaller positive rates in the norms
of Section~\ref{fw:norms}. Measure scalar differences through
four derivatives, pair and higher differences through two.
Allow a common Banach space of presentations controlling these
norms, with equivalent choices of norm independent of level.
The slope has been divided out. The constant pair coefficient
can be included as a function of the remaining coordinates.
Use $\mathsf j_i^g$ for the classical gauge increment of
Theorem~\avn{ind:run} of \cite{Averaging}, and $j_i=\mathsf j_i^g-\kappa_i$.
The negative sign is because $l$ occurs in the log of the weight.
At first order in the inverse strength a perturbation of the
minimum is evaluated at the old minimizer, as its first variation
in the slots vanishes.

\begin{lemma}\label{cm:shares}
The classical minimum has covariant site shares $\mathsf C_{i,x}$,
zero at the trivial field, with $|b_i\mathsf C_{i,x}|\le C\mathsf x_x^2$
on quiet links. If two fields agree within the distance $R$ of $x$, the values
of $b_i\mathsf C_{i,x}$ differ by at most $Ce^{-cR}$ times the larger
$\mathsf x_x^2$. Let $L_i=\lceil C_L\log b_i\rceil$. There are bounded
single marks $G_{i,x}$, pure multipliers evaluated on the common
repair, which equal $b_i\mathsf C_{i,x}$ on all tori whose sides are at
most $L_i$. Their error under the restriction of Lemma~\ref{mk:period}
is $Ce^{-\omega n}$ on a common ball of radius $n$, for small enough
$\omega$.
\end{lemma}
\begin{proof}
Use the laws of Theorem~\avn{ind:run} and Proposition~\avn{pa:start} of \cite{Averaging}.
Use shares on the periodic lift, obtained by taking limits on
larger covers in the agreement bound (\avn{ind:normR}) of \cite{Averaging}. They sum to
the given minimum on one period. Indeed the solution of the
slot equations repeats by uniqueness, so the action on a cover
is multiplied by its degree. Normalize at one.

Put $\xi=\sup_p e^{-\nu d(x,p)/1000}|\log Y_p|$ with the
rate $\nu$ of Lemma~\avn{ind:taylorS} there. By (\avn{ind:tay2}) there a share is its
flat Hessian on the cut tree logarithms divided by two, up to
$C\xi^3$. Those logarithms at distance $l$ cost
$C(1+l)e^{\nu l/1000}\xi$ by commuting coordinate steps.
Thus the share costs $C\xi^2$. For fields agreeing to distance
$R$ let $\xi$ be the larger size. If $\xi\ge e^{-\lambda R/4}$
the agreement bound $Ce^{-\lambda R}$ costs at most
$C e^{-\lambda R/2}\xi^2$. Otherwise, for large $R$, both
cuts in that proof start beyond $R/2$, since their radii are
$30\nu^{-1}\log(1/\xi_Y)$ or larger on the lift and
$\lambda\ge\nu$. The logarithms agree through $R/2-O(1)$.
The Hessian tails cost $Ce^{-cR}\xi^2$ and so do the cubic
errors. The case $\xi=0$ follows by the size bound.
Choose $\mu_1\le\nu/1000$. Multiplication by $b_i$ gives
the two estimates for the shares.

A share reads all links, so it is not itself a core on a large torus.
If all sides are at most $L_i$ put $G_{i,x}=b_i\mathsf C_{i,x}$. Otherwise
let $d=\lfloor L_i/4\rfloor$ and let $G_{i,x}(Y)$ be the value of
$b_i\mathsf C_{i,x}$ at the field obtained from $Y$ on $Q_d(x)$ by
reflection: on the lift, in each coordinate relative to $x$, take the
periodic triangular wave with values in $[-d,d]$ that is the identity
there, and pull $Y$ back, with the inverse link on a reversed step.
A face is pulled back to a face, up to orientation and conjugation, so
the field stays quiet. The map fixes $x$ and does not increase
distances, so $\mathsf x_x$ grows by at most a constant factor.
Gauge transformations are pulled back to gauge transformations.
Averaging over the symmetries that fix $x$ gives covariance.

In both cases $G_{i,x}$ reads links within $aL$ of $x$. It is a core
with no longer terms, no legs and no rough part. Two fields that agree
to distance $R$ give arguments that agree to $R-O(1)$. So the two
estimates above are the tests in \eqref{e:mark-quiet}, with spare
exponential rate and growth two.

Consider the restriction of Lemma~\ref{mk:period}, with $n$ at most one
eighth of the shortest sides. If both readings are reflected and
$d+1<n/3$ they coincide. In the other cases the two arguments agree to
$n/3-O(1)$: if only one reading is reflected, the other torus has sides
at most $L_i$, so $n\le L_i/8$. The fold in the restriction
increases $\mathsf x_x$ by at most a constant factor. So the value of the
difference is at most $Ce^{-cn}$ times the size bound. For its
agreement test to $R$ take the smaller of this bound and the sum of
the two agreement bounds at $R-O(1)$. Their geometric mean pays both
exponentials.
\end{proof}

\begin{lemma}[The regular bounds and the retained integrations]\label{cm:step}
Use the ordinary densities and all fixed parameters of
\eqref{cm:links} to~\eqref{cm:weight} on the indicated strip, all
signs and translated grids, and mesh-compatible periods of either
parity in the volume range of Section~\ref{fw:list}, above the side
and strength floors. Define the strengths $b_i$ and the rescalings
by the probes \eqref{rd:probe}. They are continuous along the
closed pieces of the path and agree at its junctions and with the
ordinary run at the coarse endpoint. Local estimates hold for every
exterior. Constants are independent of the periods, prefix,
parameters and strengths, except on explicitly fixed grids.
The starting strength is $\beta$ ordinarily and $b+O(1)$ on the
path. At the fine endpoint it is
$\beta+\mathsf j^{g,(w)}-\kappa^{(w)}+O(\beta^{-1})$
with the first-step coefficients of width $w$.

\begin{enumerate}[label=\textup{(\alph*)}]
\item The regular bounds \eqref{fw:eps} to~\eqref{fw:curved}, the
drift and rescaling bounds \eqref{fw:drift} hold, also at the
comparison fills. In \eqref{fw:eps} there is a shape-independent
starting constant with the same period error for the hidden
integration. The classical kernel at flat fields is the signed
periodization of its lift, and the classical terms in
\eqref{fw:core} are full exponential sums. The first slot chart is
about the moving quadratic minimum of \eqref{cm:links}. In the
compact representatives the kinetic number of the scalar remainder
and the slope of the pair remainder are $O(b_i^{-3})$.
On a fixed grid $N$ write the regular density as
\begin{equation}\label{cm:finite}
 P_i=e^{E_i^{\rm vol}V_0-b_i\mathsf C_i}\,\mathcal B_i,\qquad
 E_i^{\rm vol}=d_0+\sum_{k=1}^i81^{-k}d_k ,
\end{equation}
with the numbers $d_l=d_l(\infty)$ of \eqref{rd:eps}. Here $d_0=0$
ordinarily. The remainders $\mathcal B_i$ are bounded and
equicontinuous near the central flat fields at fixed $N$ in
coefficient norm.

\item There are bounded numbers $j_i,m_i,n_i$, independent of the
initial strength at fixed classical start, with
\[
 b_{i+1}-b_i=j_i+m_i/b_i+n_i/b_i^2+O(b_i^{-3}) .
\]
They converge, with errors $C\theta^i$ for some $0<\theta<1$, to
limits common to all starts. On an ordinary run the differential
for a unit increase of the initial strength satisfies
$|\dot b_i|\le2$ and \eqref{rd:dot}. For two endpoints of a change
of grid at a level $j$ of order $\log\beta$ the remainders
satisfy \eqref{rd:earlyamp}.

\item The retained estimates of Lemma~\ref{mk:cut} and the free
packet bounds of Lemmas~\ref{mk:flat} and~\ref{mk:jets} hold
with the indicated free starts, common representatives across
caps and growths and the finite symmetries. At a hidden start
require the initial cover and empty-group bounds of
Proposition~\ref{mk:initial} after integrating the slots of
\eqref{cm:links}, with the actual joint weight. On a fixed grid
$m_i/p_i$ at the repaired field is between positive constants
after a common normalization of $m_i$. At bounded strength and
bounded volume the individual prices are bounded. Use the
blocks and tags of Section~\ref{mk:sec} with a whole direction
as one interval when shorter than the block length.
Take the link marginal
of the visible averaging to commute with spin integration.
At entrance the columns, their derivatives in time and $B/\beta$,
$J_z$ modulo constants, and the pulled back physical insertions
have the product and common-lift bounds of specification
\textup{(ii)} of Section~\ref{pt:section}. This includes the
joint differentiated density. The regular rows approach their
free readings, including that of Lemma~\ref{cm:derivative}.
Use the common repair at every level. After $q\mid3^i$ the
averaged law is translation invariant in local frames.
\end{enumerate}
Choose the density rates, the leg radius large enough for
Lemma~\ref{L:sc-chiral} and the fermion integrations below,
and $\gamma>0$ before the mark packet. Choose the finite counts,
caps, growths and losses, then the sufficiently large packet
ratio, then the side and strength floors. The estimates hold
on prefixes ending on any bounded grid and on all
their earlier levels. The floors for the local estimates are
independent of the bound on the last volume.
\end{lemma}

The proof is in Sections~\ref{rd:start} to~\ref{re:start}.
It uses Sections~\ref{cm:path} and~\ref{cm:clock} up to this
point and none of the conclusions drawn from the lemma below.

\begin{proposition}\label{cm:clockbound}
There is a number $k_G$ independent of the path and shape for
which $f(t)=t-k_G\log t$ satisfies
\[
 f(b_i)=f(b_0)-i\delta_G+O(1),\qquad
 \delta_G=\frac{3C_G}{8\pi^2}\log3 .
\]
For ordinary starts there are numbers $m_i$ independent of
$\beta$ such that
\begin{equation}\label{cm:second}
 b_{i+1}-b_i=j_i+m_i/b_i+O(b_i^{-2}),\qquad
 |j_i+\delta_G|+|m_i+k_G\delta_G|\le C\theta_1^i,\quad
 0<\theta_1<1 .
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\avn{ind:drift} of \cite{Averaging} and Lemma~\ref{cm:charge},
$j_i=-\delta_G+O(\theta_1^i)$. Lemma~\ref{cm:step}(b) gives
bounded increments, and decrements between $\delta_G/2$ and
$2\delta_G$ after a fixed number of steps. In particular,
for $l\le i$,
\begin{equation}\label{cm:age}
 b_i+c(i-l)-C\le b_l\le b_i+C(i-l).
\end{equation}
Let $m_\infty$ be the common limit of the $m_i$ and put
$k_G=-m_\infty/\delta_G$. This proves \eqref{cm:second}.
In the increment of $f$ the coefficient of $1/b_i$ is
$m_i-k_Gj_i$. It is $O(\theta_1^i)$, since its limit is
$m_\infty+k_G\delta_G=0$. Sum this term and the remaining
$O(b_i^{-2})$ using \eqref{cm:age}. The proof includes the
step across the floor.
\end{proof}

\subsection{Absolute normalization at the last lattice}\label{cm:last}

In this subsection we use Lemma~\ref{cm:step}. Write $N$ for
the vector of terminal sides, $V=\prod N_\mu$, $g_0=\dim G$,
$\iota=1$ for $G=\SU(2)$ and zero otherwise. Set
\[
 P_N=(3V-1)g_0/2,\qquad H_N(b)=b^{-P_N}(\log b)^\iota .
\]
Constants with subscript $N$ are uniform on bounded sets of
these grids, in the prefix, parameters and signs, with the side
floor understood. Use the average in the common auxiliary
variables for all integrals involving a repair.

\begin{lemma}\label{cm:prices}
With $E_i=E_i^{\rm vol}$ in \eqref{cm:finite},
\eqref{pt:return} and \eqref{pt:majorant} hold. At fixed $N$
the total absolute contribution of nonempty lists with bounded
stars, in units $\exp(E_iV_0)$, is $O_N(e^{-\gamma_1 b_i})$.
Here $\gamma_1>0$ can be chosen independently of the mark
packet and the grid.
\end{lemma}
\begin{proof}
Use \eqref{fw:eps} and the initial constant. With $n=\min N_\mu$
the error in the log body at one per last site is at most
$C\sum_{l=0}^i81^l e^{-\gamma 3^l n}\le C'e^{-\gamma' n}$.
The increment of the subtraction is $81^{-i-1}d_{i+1}$,
giving \eqref{pt:return} by \eqref{cm:age}. On the whole regular
domain, including every repair, put $b=b_i$. Then
\begin{equation}\label{cm:body}
 e^{-E_iV_0}p_i(Y)\asymp_N e^{-b\mathsf C_i(Y)},\qquad
 cW(Y)\le\mathsf C_i(Y)\le CW(Y).
\end{equation}
The first statement follows from \eqref{fw:regb}. For the
second use (S3) with the volume error of Proposition~\ref{fw:mchain} for the
classical recursion, including its initial step in Proposition~\avn{pa:start}
of \cite{Averaging}. Indeed take the strength to infinity first at each fixed

depth. Repeat the field on a cover with all periods multiplied
by $m$. The stationary solution repeats by the slot equations
and uniqueness on the small chart. The minimum thus multiplies
by $m^4$. Divide by $m^4$. The error is then at most $C|N|e^{-cmn}$. Let $m$ tend to infinity to remove
the period error. This uses the regular threshold with $K\le\rho$.
Equivalently the lower bound follows by summing Proposition~\avn{ind:falling}
of \cite{Averaging} on full periods, then adding over the levels with the
initial slot bound of Section~\ref{cm:path}.

The empty product is now bounded. For the full list use
Lemma~\ref{mk:cut}(a). At least a fixed fraction of the $l$
blocks give distinct rough places, with at most $C_N$ choices
for the witnesses. Divide the comparison density by its common
normalization and by $\exp(E_iV_0)$. Its repaired part is bounded
by $C_N$ and comparable with $p^*$. Thus the integral for the
empty list is at most $C_N$, and all nonempty lists together
cost at most $C_N e^{-c b}$ times the total integral. Absorb
this last term for $b$ sufficiently large depending on $N$.
The bound for a full list follows with $e^{-c b l}$ by the
same witness estimate. At these strengths we can also require
the block length to exceed all the sides. Then a specified
nonempty list present is the full list. For the remaining bounded
strengths use the individual price bounds and enlarge $C_N$.
This proves \eqref{pt:majorant}. Apply \eqref{e:mark-rough} to
exact lists as in the proof of Proposition~\ref{pt:last}.
The factors $(2+b)^K e^{l\log^5 b}$ are absorbed by decreasing
the exponent by a fixed fraction.
\end{proof}

\begin{lemma}\label{cm:mean}
On four-minus grids, as $b=b_i\to\infty$ at fixed $N$,
\begin{align}
 e^{-E_iV_0}Z&\asymp_N H_N(b),&
 \langle b\mathsf C_i(Y^\natural)\rangle&=P_N+o_N(1).
 \label{cm:moment}
\end{align}
Every bounded star has bounded normalized integral. For the
mean one may also integrate just the quiet region with density
$e^{-t\mathsf C_i}\mathcal B_i$ at any $t\asymp b$, using
$t$ in the observable. All limits are uniform over these runs.
\end{lemma}
\begin{proof}
On a central flat field choose the tree gauge of
Lemma~\ref{wl:grid}. The adjoint seam transports are trivial.
By \eqref{fw:curved} and Lemma~\ref{cm:jet} the free pair
matrix there has least singular value at least $c_N$. Its
normalized Pfaffian is positive by the real symmetry and the
circle relation, as in Lemma~\ref{L:sign}. Indeed the nonreal
eigenvalues pair, and the only possible real eigenvalue is
two. The path of matrices $(1-u)I+uD$ is nonsingular. The
pair correction and all higher vertices cost $O_N(1/b)$.
By \eqref{cm:body} and equicontinuity, the integrated amplitude
$\int\mathcal B_i\,d\lambda$ is bounded below by $c_N$ in fixed
neighbourhoods of these orbits. It is bounded above throughout.
Lemmas~\ref{wl:four} and~\ref{wl:grid} apply verbatim on a
rectangle, since the tree with ordered axis paths still leaves
four seam variables and $3(V-1)$ other links. With
\eqref{cm:body} and Lemma~\ref{cm:prices} they prove the first
estimate and localization to those neighbourhoods. Every fixed
power of $1+tW$ is allowed in absolute upper bounds, by changing
the exponential constant. This proves the star bound by
\eqref{e:mark-quiet}, since the scaled chords on a quiet field
are bounded by $C\sqrt{bW}$.

For the second assertion work near any central tuple. Use the
logarithms $y$ of the other links after division by the seam
copy, and $X$ of the four holonomies after removal of their
central factors. Put $A=\mathsf C_i$ and
\[
 Q=|y|^2+\sum_{\mu<\nu}|[X_\mu,X_\nu]|^2,\qquad
 \mathcal D=\tfrac12 y\cdot\partial_y+\tfrac14 X\cdot\partial_X .
\]
Then $c_N Q\le A\le C_N Q$ by the two cited chart proofs.
All derivatives needed below through order seven are uniformly
bounded at fixed $N$ by the classical bound (L3) of Section~\avn{ss:laws}
and Theorem~\avn{ind:run} of \cite{Averaging}, with Proposition~\avn{pa:start} there for the
hidden minimum. The smooth Jacobian and the integrated amplitude may
be frozen at the centre with error $o_N(H_N(t))$ in both
integrals, by localization and the moment bounds.

For rank greater than one scale $y=t^{-1/2}u$, $X=t^{-1/4}v$.
The majorant $C_N e^{-c_N Q(u,v)}$ is integrable on the whole
space. In fact the annulus estimate in Lemma~\ref{wl:four}
on shells of radius $R\ge1$ costs $C R^{4g_0}(R^4)^{-g_0-\delta}$.
On bounded sets $tA$ equals the part of weighted degree one
of the Taylor polynomial in $(u,v)$ up to $o_N(1)$. All lower
terms vanish by the upper bound under this same dilation.
From every sequence extract a converging subsequence of the
coefficients. The limit $A_*$ satisfies the two bounds by $Q$
and $\mathcal D A_*=A_*$. The integral of $e^{-sA_*}$ on the
whole space equals $s^{-P_N}$ times its value at one by change
of variables. Differentiation at one gives the asserted ratio
for every subsequence.

For $\SU(2)$ we show $\mathcal D A-A=o_N(Q)$ at zero. Write
$X=r\theta$, $|\theta|=1$, and $D(\theta)^2=\sum|[\theta_\mu,
\theta_\nu]|^2$. Taylor expansion gives
\[
 A=r^4 a(r,\theta)+r^2 y\cdot b(r,\theta)
       +y^{\mathsf T}H(y,X)y.
\]
Indeed $A(0,X)\le C_Nr^4D^2$ and
$|\partial_y A(0,X)|\le C_N r^2D$ by nonnegativity and bounded
second derivatives, testing both signs at distance $r^2D$.
Taylor's integral remainders give bounded derivatives through
order three of $a,b$. On the commuting set $a$ and its first
angular derivatives vanish, and $b$ vanishes, for every $r$.
The same vanishing holds for their radial derivatives. The
distance on the sphere to this set is at most $C D$. To see
this, project onto the largest vector and renormalize, using that
the bracket is a multiple of the vector product. Hence
$|\partial_r a|\le C_N D^2$ and $|\partial_r b|\le C_N D$.
Applying $\mathcal D$ proves the error bound, also for the
quadratic remainder since $\mathcal D H=O_N(|y|+r)$.
Integrate the divergence of the vector field of $\mathcal D$
times $e^{-tA}$ and a smooth cutoff equal to one near zero.
The cutoff derivative costs $o_N(H_N(t))$ by localization,
and $t(\mathcal D A-A)$ gives that same error by the moment
bound. The divergence of the field is $P_N$. This proves the
ratio also in this case. The rough contribution with the
repaired action is exponentially small by Lemma~\ref{cm:prices}
and \eqref{cm:body}.
\end{proof}

\subsection{Positivity with a strength floor independent of the last unit}

There is an order issue for fixed physical boxes. A proof at
$b\ge B(N)$ alone would require a relation between $B(N)$ and
$\log N$. We give the following estimate for the terminal grids
of a finite family of shapes in Section~\ref{S:tori-def}.

\begin{lemma}\label{cm:frozen}
Fix a finite set of shapes and the range of $p$. On the four-minus
grids of this family, for all sufficiently large side and strength
floors, there are the quiet sets in specification \textup{(iii)}
of Section~\ref{pt:section}. Here the floors are independent of
the upper bounds on $b_i$ and $V$. The constants in the conclusion
may depend on these upper bounds. The assertion holds also on any
fixed finite list of extra grids at sufficiently large strength
depending on that list.
\end{lemma}
\begin{proof}
The last assertion follows from the proof of Lemma~\ref{cm:mean}.
For fixed shapes at bounded strength the initial depth tends
to infinity by \eqref{cm:age}, so $q\mid 3^i$ in the range
needed. At the trivial field the full polynomial is invariant
under translations in local frames, coordinate reflections,
colour and the finite chiral rotation by
Proposition~\ref{cm:ends} and Lemma~\ref{CH:L5}, whose
intertwining identity on the algebra can be exponentiated.
We prove a lower bound at this field by integrating just the
spinors. All estimates until the last integral are uniform
in the number of sites. They require no exterior.

Write the spinor as $\sqrt{a_i}\psi$. This restores contact
one by \eqref{CH:conj}, with a Jacobian bounded above and below
by $\exp(\pm CV)$ in the sense of two-sided bounds. Remove the
positive body. The exponent is
\[
 -\tfrac12\psi^{\mathsf T}C(D+E)\psi-U ,
\]
where $D$ is the signed periodization of the free operator,
$U$ has degrees at least four. Use the exponential row norm
with weight $e^{\mu |x-y|}$ for $E$, and for $U$ the sum of
absolute coefficients per site with weight
$e^{\mu\operatorname{diam}}\kappa_{\rm in}^{\deg}$. Use shortest
distances on the box. Denote the two sizes by $u,v$. By
\eqref{fw:core}, \eqref{fw:long} and \eqref{fw:regb},
$u+v\le C/b_i$ for small fixed $\mu$ and $\kappa_{\rm in}$ below
the incoming leg radius by a fixed factor. Indeed the diameter
is at most twice the read radius or $CL_i|U'|$ on a long
support $U'$, and a leg can be fixed by counting its possible
positions with part of the exponential and leg weights.

Choose a large fixed power $R$ of three. Repeat the normalized
free pin of width $R$ in \eqref{cm:compression} while the sides
are divisible and the new least side is at least $n_0$. The
free reference advances by \eqref{cm:aliases}. The symmetries
persist. For the chiral rotation compose ternary steps with
$z=1$. For translations and reflections use centred blocks.
The terminal sides after these operations are bounded by some
$m_1$. Indeed the original sides are $3^k$ times a vector from
a fixed finite set of integer vectors, by clearing denominators.
The integer $k$ remaining is bounded in terms of $n_0,R$ and
this set. No divisibility by an even integer is used.

\paragraph{Integration of higher terms.}
We give the bounds on the logarithm of the normalized Grassmann
integral used below. Suppose the substitution has a mean matrix
of exponential row sum $a$ in output units and its noise
covariance has row sum $C_R$ with this exponential, and entries
of the form $\langle f_x,g_y\rangle$ with vector norms at most
$C$ independent of $R$. Distances from a fine site to an output
site are measured after dividing the fine coordinates by $R$,
on the common torus. In an integral with $e^{-U}$ take the
connected expansion of its logarithm. Each term with $l$ vertices
in this expansion comes with $1/l!$. We record its justification
and bounds.

Give the different monomials independent labels and multiply
the covariance between distinct labels by symmetric variables
$t_{ab}$, initially one. For a polynomial in these variables
start with the partition into singletons. Lower all entries
between different components together from one towards zero.
The fundamental theorem of calculus gives the value at zero
and the sum of integrals of the single edge derivatives.
After a derivative join its two components and freeze the
entries between them at the current parameter. Continue on
the remaining entries. Thus each forest occurs with parameters
integrated over the unit cube, by uniting the ordered simplices.
Between two vertices the final entry is the minimum along the
path, zero if disconnected, one on the diagonal. It is a Gram
matrix of unit vectors, being the integral of the equivalence
matrices after deleting edges below the integration variable.
Wick's pairing formula shows that a derivative selects a pair
and its covariance. The remaining Wick Pfaffian on $k$ legs
is bounded by $C^k$. Tensor the Gram vectors with those of
the forest and use the determinant bound on exterior products
and $\Pf^2=\det$. The result factors over trees since vertices
are even. Expansion of the exponential of the tree sum recovers
all forests with the required factorials, proving the assertion
about the logarithm as a power series.

The output diameter is bounded by the sum of input diameters
in output units, edge distances and distances on mean legs.
Fix a root translate and sum the other translates from the
leaves, using a row sum per tree edge. There are $R^4$ fine
translates per output site. A vertex of degree $k$ with $d$
incident edges costs at most
\[
 k^d(C+a\kappa_{\rm in})^k
\]
up to a fixed factor per edge, by choosing the paired legs and
then mean or noise on each remaining leg. Choose $\kappa_{\rm in}$
large and $a$ small so the parenthesis is at most $\kappa_{\rm in}/2$.
Then $2^{-k}k^d\le C_1^d d!$ for $d\ge1$. For $l\ge2$ the
number of trees with valencies $d_j$ is
$(l-2)!/\prod_j(d_j-1)!$, by the sequence obtained on deleting
the least leaf successively. The remaining sum over valencies
costs at most $C_2^l$ since $\sum d_j=2l-2$ and
$\prod d_j\le 2^{\sum d_j}$. Thus all terms with $l\ge2$
cost $C_R v^2$ for $v$ sufficiently small depending on $R$.
This proves convergence, hence the exponential identity by
analytic continuation from zero on each finite lattice.
For one vertex the terms with at least four mean legs cost
$C R^4 a^4 v$ by reserving four legs and using the remaining
geometric slack. The pair and the scalar cost $C_Rv$. These
bounds concern the scalar per output site and the pair in
row norm, since a translation invariant quadratic coefficient
has row sum bounded by a fixed multiple of its sum per site.

Apply this calculation after exact integration of the quadratic
part. For $E=0$ the mean has $a\le CR^{-3/2}$ by
Lemma~\ref{cm:jet}. The conditional covariance, suppressing
$C^{-1}$, is
\[
 (D+cTT^*)^{-1}=D^{-1}-M D_R^{-1}\widetilde M^* .
\]
This is the block inverse identity, with the two means of
Lemma~\ref{cm:jet}. Its Gram bound follows by factoring the
Fourier matrices of the two inverse symbols through their
absolute singular values split equally. The squared norms
cost at most the discrete average of $C/|p|$, bounded on
four-minus boxes. Indeed the cell about each momentum lies
inside a ball of radius $C|p|$ about zero, so the summand
is bounded by a constant times the cell average of $1/|p|$.
Use the row bounds on the means. The covariance has row sum
$C_R$ with a fixed small exponential in output units. In the
alias representation of this identity the terms with a pole
cancel. In the principal block subtract
\[
 R^{-1}F_0^2D(p/R)^{-1}D_R(p)D(p/R)^{-1}
\]
from $D(p/R)^{-1}$ and use $D_R=(A^{-1}+B)^{-1}$
of Lemma~\ref{cm:jet}. The remainder contains only $B$ and
bounded analytic factors. Mixed entries use a cancelled inverse
on just one side. Thus a common strip suffices, with constants
depending on $R$ for the row sums. For $u$ small at fixed $R$
the inverse series changes both row sums by $C_Ru$, and the
Gram bound by a bounded amount since a matrix of small row
and column sums has small operator norm. Choose $u$ small
enough to retain $a\le 2CR^{-3/2}$. The body from this
quadratic integration has modulus between $e^{-C_RV}$ and
$e^{C_RV}$ by the singular value bounds for the penalized
matrix and the pin normalizer. The expansion therefore gives
\begin{equation}\label{cm:irrelevant}
 v'\le CR^{-2}v+C_Rv^2,\qquad
 \|E'-(\mathcal S_R(D+E)-D_R)\|_\mu\le C_R v ,
\end{equation}
where $\mathcal S_R$ denotes the quadratic Schur operation.

\paragraph{The mass.}
Use the shortest displacement lift of $E$ with the seam signs
undone, splitting ties equally with the corresponding signs.
Write $m=E(0)$ and $L=\nabla E(0)$ for its symbol and first
derivatives at zero. The lift preserves reflections and colour,
so $m$ is scalar. Indeed the adjoint of the simple algebra is
irreducible over $\mathbb C$, and the four spin reflections
generate the full matrix algebra by the Clifford relations.
For $n$ the current shortest side we claim
\begin{equation}\label{cm:mass}
 |m|\le C(v+u/n^2).
\end{equation}
Put $s=\exp(i\pi\gamma_5/\hv)$ and $c_s=(1-s^{-2})/2$.
By \eqref{CH:conj} the rotation substitutes $s\psi$ and then
contracts with covariance $c_s C^{-1}$. For the Gaussian
this sends $D+E$ to
\[
 B(1+c_s B)^{-1},\qquad B=s(D+E)s .
\]
This follows by completing the square, or adding covariances
first and continuing in $B$. At $E=0$ the result is $D$ by
$\{D^{-1}-1/2,\gamma_5\}=0$ wherever the inverse exists.
In particular $(1+c_s sDs)^{-1}=1-c_s D$ is bounded with
exponential rows. For small $u$ the inverse series applies.
The conditional noise and means in this calculation have
bounded exponential rows by the same square completion
(the mean on the substituted variable before multiplication
by $s$ is $(1+c_sB)^{-1}$ and the covariance is this matrix
times $c_s C^{-1}$). The tree proof above, with $R=1$ and
a smaller output leg radius so $C+a\kappa_{\rm out}\le
\kappa_{\rm in}/2$, bounds the additional pair by $Cv$. This use
does not change the input radius at any step.

By invariance, $B(1+c_s B)^{-1}-(D+E)$ is consequently
$O(v)$ at allowed momenta. Form this function with the lifted
$E$ and the infinite free symbol. Its derivatives through two
are $O(u)$ on the real zone since it vanishes identically for
$E=0$. Average at the sixteen choices $p_\mu=\pm\pi/N_\mu$
on this box. The value at zero is
$(s^2-1)m+O(|m|^2)$, with error $O(u/n^2)$ in replacing it
by that average. Both eigenvalues of $s^2-1$ are nonzero.
Absorption proves \eqref{cm:mass}.

\paragraph{The slope and the rest.}
With $n'=n/R$ one has
\begin{align}
 |L'-L|&\le C_R(|m|+v+u e^{-c n'}),\label{cm:slope}\\
 u'&\le(C/R+C_Ru)u+C_R(|m|+|L|+v).\label{cm:rest}
\end{align}
First perform the Schur calculation on the lift. Its difference
from the reference has exponential sums $C_Ru$ at rate $2\mu$
in output units by the inverse series above, choosing $\mu$
small at the outset. Periodization gives the exact finite
difference since it commutes with products and inversion of
the penalized kernel. Lifting back by shortest displacements
changes its slope by $O(C_Ru e^{-c n'})$. If $m=0$, at zero
momentum the stationary substitutions on both sides on constants
are exactly $R^{-3/2}$ per fine site. Differentiate the
stationary quadratic form. The derivative of either substitution
drops out. In the cell frame the penalty has zero derivative
in momentum. The constant-to-constant derivative of the fine
matrix is its symbol derivative divided by $R$, since the
derivatives of the plane-wave vectors are multiplied by zero.
The factors give $R^4R^{-3}/R=1$. Removing $m$ first costs
$C_R|m|$ by the inverse identity. This proves \eqref{cm:slope}
using \eqref{cm:irrelevant}.

The nonlinear remainder in the quadratic operation costs
$C_Ru^2$ by the same series. Subtract $m+\sum L_\nu\sin p_\nu$
in the linear term, at cost $C_R(|m|+|L|)$, and call the
remainder $E_2$. The linear image has symbol
\[
 R^{-1}D_R(p)\sum_l F_l^2D(k_l)^{-1}E_2(k_l)
                   D(k_l)^{-1}D_R(p).
\]
This is differentiation of \eqref{cm:aliases}. On the strip
of width $2\mu$ in coarse momenta the middle three factors
for $l\ne0$ cost $Cu$ by the quadratic zero and the inverse
bounds of Lemma~\ref{cm:jet}. Indeed $|\Im k_l|\le 2\mu/R$
so derivatives of $E_2$ there cost $Cu$. For $l=0$ the
outer $D_R$ factors cancel both poles with cost at most $CR$
on each side, and $E_2(p/R)=O(u/R^2)$. The squared filters
sum absolutely with a uniform bound. Contour displacement
gives $Cu/R$ at rate $\mu$, proving \eqref{cm:rest}.

Choose $R$ large, then the leg radius large, then $n_0$ large,
then the initial perturbation small. In the small ball
$v'\le v/2$ and the coefficient of $u$ in \eqref{cm:rest}
is at most $1/2$. Over any prefix
$\sum(n^{-2}+e^{-c n'})\le C_R/n_0^2$. Summing
\eqref{cm:slope} with \eqref{cm:mass} bounds the maximum
slope by $C_R(u_0+v_0)+C_R n_0^{-2}\max u$, with subscripts
zero denoting the start of this spin integration. Substitute
in \eqref{cm:rest} and absorb. The bound
$\max(u+v)\le C_R(u_0+v_0)$ keeps the induction in the ball.
Finally on sides at most $m_1$ the free integral has modulus
at least $c_{m_1}$ by the free gap at the allowed momenta.
Continuity of this finite polynomial gives half that bound
for a sufficiently large starting strength. The removed bodies
have product of modulus at least $e^{-C_R V}$ since the volumes
decrease geometrically. The pins integrate to one. Positivity
of the original marginal follows at all levels by
Proposition~\ref{cm:ends}, Lemma~\ref{L:sign} and the normalized
spin kernels with nonnegative link averaging. Thus the modulus
bound at one is a positive lower bound relative to $p_i(1)$.
At bounded strength and volume, equicontinuity in
\eqref{cm:finite} gives a fixed quiet ball with half this
relative lower bound. Its $p^*$ mass is bounded below by
\eqref{cm:body} and Haar measure. This proves the lemma.
\end{proof}

\subsection{Response on two fixed terminal cubes}

Write $g_{j,n}$ for the log difference in Lemma~\ref{pt:comparison}
on four-minus cubes with initial sides $n3^j,3n3^j$. Use $n$
from a fixed finite set and put $A_G=40g_0/81$.

\begin{lemma}\label{cm:response}
At large $b_j$, uniformly at fixed $n$,
\begin{equation}\label{cm:g}
 g_{j,n}=A_G\log b_j+\tfrac{80}{81}\iota\log\log b_j+O_n(1).
\end{equation}
On an ordinary strength interval of length $T\le1/2$ on which the
two terminal strengths stay sufficiently large, the two values of
$g_{j,n}$ at its ends differ by at most
\begin{equation}\label{cm:ordresponse}
 C_n(T+e^{-\gamma_2D}),
\end{equation}
where $D$ is the minimum of the strength $b_j$ over the interval.
Here $\gamma_2>0$ can be fixed before the choice of mark packet.
For two endpoints of a change of grid at a level $j$ of order
$\log\beta$, with all strengths comparable to $\beta$ and
$\Delta_j=b_j-b'_j$,
\begin{equation}\label{cm:responseeq}
 g_{j,n}-g'_{j,n}
 =\big(A_G+o_n(1)\big)\log(b_j/b'_j)
 +O_n(\theta_3^j+\beta^{-2}|\Delta_j|+\beta^{-3}),
\end{equation}
where $0<\theta_3<1$ and $o_n(1)\to0$ as $\beta\to\infty$.
\end{lemma}
\begin{proof}
The volume terms in \eqref{cm:finite} cancel exactly.
Apply \eqref{cm:moment} on both grids. This proves \eqref{cm:g}.
Removing all nonempty lists costs $O_n(e^{-\gamma_2b_j})$
in the logarithms by Lemmas~\ref{cm:prices} and~\ref{cm:mean}.
The quiet integration domain is independent of the strength,
since absence of all rough places is independent of the block
division.

For the ordinary interval differentiate the quiet integrals.
The volume factors cancel from the difference of the two cubes.
The derivative of the remaining integrand after spin integration
is bounded in absolute value by
\[
 C_N e^{-c b_j W(Y)}(1+W(Y))
\]
by \eqref{rd:dot}, $|\dot b_j|\le2$ and \eqref{cm:body}, since
the classical action on an ordinary run is independent of the
initial strength. On these grids Lemma~\ref{wl:grid} gives an
integral at most $C_N H_N(b_j)$ and Lemma~\ref{cm:mean} gives a
lower bound $c_N H_N(b_j)$ for the quiet denominator, decreasing
the constant for the discarded lists. Integrate the bounded
logarithmic derivative over the interval. This proves
\eqref{cm:ordresponse}.

For a change of grid keep the first amplitude and classical
action in the quiet integrals and
vary just the strength from $b'_j$ to $b_j$. Differentiating
with respect to log strength gives minus the mean in
Lemma~\ref{cm:mean}. Hence the difference of the two derivatives
is $-P_{(n,n,n,n)}+P_{(3n,3n,3n,3n)}/81+o_n(1)=A_G+o_n(1)$.
The mean at frozen amplitude is that of Lemma~\ref{cm:mean} at
all intermediate strengths. Changing the amplitude at $b'_j$
costs $O_n(\theta_2^j+\beta^{-2}|\Delta_j|+\beta^{-3})$ by
\eqref{rd:earlyamp}, the integral bound of Lemma~\ref{wl:grid}
and the lower bound of Lemma~\ref{cm:mean}. For the two classical
actions one has
\[
 |\mathsf C_j-\mathsf C'_j|\le C \theta^j W .
\]
For different starts use Theorem~\avn{ind:run} of \cite{Averaging} on the
two laws, with Lemma~\ref{rd:periods}. Representatives of the
difference have norm (\avn{ind:normR}) at most $C\theta^j$, increasing
$\theta<1$ if necessary.
The additive constants cancel by normalization at one.
On covers use the size estimate in the proof of
Lemma~\ref{cm:shares}, retaining this norm as a factor.
Sum the squared local sizes over one period. The result is
at most $CW$ since the exponential kernel has bounded sum.
Passing to covers removes the finite side error in (\avn{ind:tay2}) of
\cite{Averaging}. For identical starts the actions coincide.
Changing the classical exponent therefore costs at most the integral of
$C_n \theta^j b'_j W e^{-cb'_j W}$ before division, by the
mean value theorem. This proves \eqref{cm:responseeq} with
$\theta_3$ the larger of $\theta$ and $\theta_2$. The lists
removed at the start cost $O_n(e^{-\gamma_2c\beta})$.
\end{proof}

\subsection{Detection by the difference of two cubes}\label{cm:detect}

We continue to use Lemma~\ref{cm:step}. All constants below are
uniform on the strength intervals, the closed pieces of the
path and the prescribed compact range of sizes, for the stated
signs and compatible lattices. The local estimates are uniform
in the exterior. Only the terminal integrals use a whole torus.
Fix the geometric choices of Section~\ref{cm:path}, the rates
and the leg radius of Lemmas~\ref{cm:step} and~\ref{cm:frozen}.
Take the finite shapes, caps, counts and growths as in
Section~\ref{pt:norms}. Use $\gamma_2$ from Lemma~\ref{cm:response}
and choose
\[
 C_*>100(1+\delta_G^{-1}),\qquad
 K_*>4/\gamma_2,\qquad
 0<\varepsilon_*<1/32,\qquad \varepsilon_* C_* K_*\log3<1/4 .
\]
The rate can be decreased before this choice. Use smaller
losses $\eps$ in Theorem~\ref{T:insert} and then choose $\eta_{\rm g}$. Choose $r=3^s$ sufficiently
large, the side floors large, then the strength floors large.
We specify the further finite choices of terminal sides and
strengths below. The initial strength tends to infinity last.

We spell out which parts of Section~\ref{pt:norms} are used.
The proof of Theorem~\ref{mk:imp} with Lemma~\ref{cm:step}(c) gives the
packet estimates with the common lift of Lemma~\ref{mk:period}.
In particular the proof of Lemma~\ref{pt:carry} applies on
any prefix on which these estimates hold. Equations
\eqref{pt:return}, \eqref{pt:majorant} and the lower bound of
Lemma~\ref{cm:frozen} give the fixed-shape conclusion of
Proposition~\ref{pt:last} as soon as a common terminal unit
has strength in a sufficiently high compact interval. Its
proof only cancels the volume terms on those shapes. Under
that condition the proof of Lemma~\ref{pt:pair} and the norm
comparison following \eqref{pt:gram} use no estimate on a
variation. We will first work without this condition, using
only Lemma~\ref{cm:mean} on the two test cubes.

Use a centred grid and packet ends $h,j$ (multiples of $s$).
On the pair of cubes of sides $n3^j,3n3^j$ let
$\Delta_{j,n}$ be the difference of normalized means at
one centre. For a mark at level $h\le j$ set
\[
 D_{j,h}(G)=(n3^{j-h})^4\Delta_{j,n}G .
\]
The notation for $G$ includes its two representatives. They
are carried to the indicated level if initially specified on
an earlier one. The following estimates use $n$ in a fixed
finite set, sufficiently large, and $b_j$ sufficiently high
depending on that set. A base cube for the rows can be the
larger test cube, or any four-minus cube of side at least
$n3^j$ with the same grid and available prefix.

\begin{lemma}\label{cm:pull}
Modulo constants there are pairs $U_h$ of normalized images of
the bare pair $(F,K)$, $K=\sum_i\partial_i a_i$ at the centre,
with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Their norms on the base are at most $C r^\eps$ with
arbitrarily small preliminary slack $\eps$. Their matrix of
bare coefficients has norm at most $C3^{(4+\varepsilon_*)h}$. For
$h\le l$ the forward matrix modulo constants costs at most
$3^{-(4-\varepsilon_*)(l-h)}$ and its inverse at most $3^{(4+\varepsilon_*)(l-h)}$.
\item Let $G$ be a real invariant single mark of bounded norm
at $h$ with the initial common-lift bound of
Lemma~\ref{cm:step}(c) or Lemma~\ref{cm:shares}. Invariance here includes the finite
rotation on the inserted density. For any packet horizon
$J\ge j$ on the base there are two coefficients $d$, chosen
once through $J$, such that
\begin{equation}\label{cm:fast}
 |d|\le C_r,\qquad
 |D_{j,h}(G-U_hd)|\le C_{n,r}3^{-(1-\varepsilon_*)(j-h)}.
\end{equation}
At $h=0$ the coefficient of $F$ in this subtraction for
$J_z$ of Lemma~\ref{cm:derivative} is
$-q^4\beta\chi'(t)/(2b)+o_r(1)$ on the first interval and
$o_r(1)$ thereafter. Here the error is uniformly small as
the base side and strength floors increase at fixed $r$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use cap four. Subtract the unit entry of the row after each
operation. This convention is linear and leaves every
difference of means unchanged, provided the same constant
is used on all periods. The nonconstant invariant coordinates
are the curvature norm and the spin equation, by
Lemma~\ref{pt:invariant} and the last paragraph of the proof
of Lemma~\ref{cm:derivative}. Normalize the second coordinate
by $K$. The remaining entries of an invariant mark with unit
entry removed are $o_r(1)$ times its norm. Indeed geometric
symmetries are exact. Lemma~\ref{L:sc-chiral} applies to the
multiplier by the density identity at quiet fields. Its proof
uses the free contact, here one, with an $O(1/b_i)$ change
allowed by \eqref{fw:regb} and Lemma~\ref{cm:step}(a).
At weight three the constant substitution has no invariant
scalar. The correction involving the constant Dirac source
raises that weight to four, so contributes only the same
small error. At weight four average the diagonal substitution
over the finite rotation group. These estimates use the
bounded inverse of $1-\mathsf s$ on the nonfixed characters
of the induced action. They apply at every step since the
kernels intertwine on the full algebra by Lemma~\ref{CH:L5}.
For the action multiplier at a later level use its value
on the common repair also on rough fields. This commutes
with the spin rotation.

Normalize by the two indicated rows to define $U_h$ on the
base. The entrance matrix is $I+o_r(1)$ by Lemma~\ref{pt:jets}
in these coordinates. At a step from $h$ to $h+s$, assuming
$\|U_h\|\le C r^\eps$, the two rows of the image give
\[
 \mathcal T U_h=U_{h+s}A_h\bmod 1,\qquad
 A_h=r^{-4}I+o_r(1)
\]
by \eqref{e:fl-row}. The norm of $A_h$ is at most $r^{-4+\varepsilon_*}$
and its inverse costs at most $r^{4+\varepsilon_*}$. The second bound
of \eqref{e:fl-row} after multiplication by the inverse costs
at most $C r^{-1+2\eps+\varepsilon_*}$. The section applied to the
remaining rows costs at most $C' r^\eps$ because these rows
are the two normalized ones up to $o_r(1)$. In this last
estimate one can first use the bound on the incoming $U_h$
and bounded one-step transport at fixed $r$. This closes the
induction with a fixed enlarged constant. The bare and matrix
bounds follow by multiplication.

Remove the two coordinates and the unit from $G$ in this
basis. From a residual $R_l$ with these three coordinates
zero, the two new coordinates after a step cost
$o_r(1)\|R_l\|$ by the first inequality of \eqref{e:fl-row}.
Remove them again. The new norm is bounded by
\[
 (r^{-5+\eps}+o_r(1))\|R_l\|\le r^{-5+\varepsilon_*}\|R_l\|
\]
by the second inequality. Pull the two-coordinate payments
back to $h$ by the inverse matrices. At $l$ the future
payments cost at most a constant times
\[
 3^{-(5-\varepsilon_*)(l-h)}
 \sum_{k\ge1}r^{(-1+2\varepsilon_*)k}.
\]
This gives $d$ and the same decay for the signed remainder
at $l$ modulo constants. The pullback after the entrance is
$o_r(1)$ by the bound on the new coordinates. This proves
the coefficient assertion from Lemma~\ref{cm:derivative}.

For precision concerning periods, read $U_h$ elsewhere by
the same bare combinations and the same unit subtractions.
At $h$ their disagreement with the restriction from the base
costs at most
\[
 C_r\sum_{l\le h}3^{(4+\varepsilon_*)(h-l)}
                  e^{-c n3^{j-l}}\le C_r'e^{-c' n3^{j-h}} .
\]
Indeed commute restriction past one step at a time by
\eqref{mk:comm}, including the entrance comparison. The
earlier mark costs the inverse product, while a discrepancy
has bounded subsequent transport by Lemma~\ref{pt:carry}.
The restriction preserves constants. From $h$ onwards use
the signed residual on the base in this same commutator.
The target growth is increased once at the first discrepancy.
Besides the last residual, the cost at $j$ is at most
\[
 C_r\sum_{h\le l\le j}3^{-(5-\varepsilon_*)(l-h)}
                         e^{-c n3^{j-l}}
 \le C_{r,n}3^{-(5-\varepsilon_*)(j-h)} .
\]
Apply the bounded normalized integration of Lemma~\ref{cm:mean}
and multiply by $(n3^{j-h})^4$. This proves \eqref{cm:fast}.
\end{proof}

\begin{lemma}\label{cm:signal}
On the test cubes, for all sufficiently large $j$,
\begin{equation}\label{cm:nonzero}
 c_n3^{-\varepsilon_* j}\le |D_{j,0}(F)|\le C_n3^{\varepsilon_* j}.
\end{equation}
If a second pair on the same base has sides $n'3^k,3n'3^k$,
$k\ge j$, in the same range of estimates, then
\begin{equation}\label{cm:relative}
 |D_{k,0}(F)|\le C_{n,n'}3^{\varepsilon_*(k-j)}|D_{j,0}(F)|.
\end{equation}
When the base is the reference cube with the norm test available
at spacing $3^{l_*}$ as in \eqref{pt:gram} and $l_*\ge j$,
\begin{equation}\label{cm:distance}
 M(F)\le C_{n,r}3^{(4-\varepsilon_*)(j-l_*)}|\Delta_{j,n} F|.
\end{equation}
\end{lemma}
\begin{proof}
Fix $n$ above the preliminary side floors. Choose an integer
$m$ large at fixed $n,r$, and put $h=j-ms$ with $q\mid 3^h$.
Use as $G$ the mark $G_{h,x}$ of Lemma~\ref{cm:shares} at one
site, averaged over the symmetries at that site. When
$3nr^m\le L_h$ it is the share of $b_h\mathsf C_h$ on the two cubes
below. The original integral on links passing the smaller
face test everywhere is translation invariant. Its complement
has exponentially small absolute contribution at fixed sides
by Lemma~\ref{cm:prices} and \eqref{cm:body}. Thus no placement
of the auxiliary mesh affects the following leading term.
Translation and Lemma~\ref{cm:mean} at the two sides
$nr^m,3nr^m$ give
\[
 D_{j,h}(G)=P_{(nr^m,\ldots,nr^m)}
              -81^{-1}P_{(3nr^m,\ldots,3nr^m)}+o_{n,m}(1)
            =-A_G+o_{n,m}(1).
\]
The error from \eqref{cm:fast} is at most
$C_{n,r}r^{-m(1-\varepsilon_*)}$ with constant independent of $m$,
since the integrations there are at $n,3n$ and the share
bounds are local. Choose $m$ to make this less than $A_G/4$,
then the strength floor for the last display, for
$3nr^m\le L_h$ and for all earlier
uses. The choices are simultaneous on a finite set of $n$.
Write the resulting $U_hd$ as the carried image of
$a_h F+c_h K$ modulo a common constant. Equation
\eqref{pt:transpose} and the divergence identity give
\begin{equation}\label{cm:lower}
 |a_h\Delta_{j,n}F|\ge A_G/(2(nr^m)^4),\qquad
 |a_h|+|c_h|\le C_r3^{(4+\varepsilon_*)h}.
\end{equation}
This proves the lower bound. For the upper bound transport
$F$ in the normalized basis to $j$. At the last scale its
size modulo common constants is $C_r3^{-(4-\varepsilon_*)j}$ also
on the two cubes, by the restriction estimate for $U_j$.
Use Lemma~\ref{cm:mean}. In the same way transport $U_hd$
to $k$, with cost at most $C_r3^{-(4-\varepsilon_*)(k-h)}$.
Multiply by $(n'3^k)^4$ and use \eqref{cm:lower} to obtain
\eqref{cm:relative}.

For the reference transport $U_hd$ to $l_*$. Its mean after
removal of the common constant costs at most
$C_r3^{-(4-\varepsilon_*)(l_*-h)}$ by bounded forward transport and
the reference terminal bound. Subtract this mean too. The
quotient row size at this stop is at most the same bound
up to a fixed factor. The upper estimate for \eqref{pt:gram}
therefore gives
$|a_h|M(F)\le C3^{-(4-\varepsilon_*)(l_*-h)}$, since $K$ has zero
mean and zero disjoint words. Apply \eqref{cm:lower} again.
\end{proof}

\subsection{A matched path and its two endpoints}

\begin{proposition}\label{cm:matched}
There is a piecewise continuously differentiable choice of $B$
on the intervals of Section~\ref{cm:path}, starting at zero,
with $B/\beta$ and its one-sided derivatives bounded, such
that $b_0=\beta+O(1)$ throughout. On any sufficiently small
fixed ternary test obtained below, $\int|\dot g|\le C\ell^{-\nu}$
for some $\nu>0$. Its final value $\beta'=B$ satisfies
\eqref{pt:shift}.
\end{proposition}
\begin{proof}
Write $x_{0,1}$ for the side of $x_0$. Choose a preliminary
$a_*=3^{-A}$, $A$ a large multiple of $s$, and write
\[
 a_*\ell x_{0,1}=n3^J,\qquad J\in s\mathbb N .
\]
By clearing denominators and retaining enough ternary digits
in $n$, the possible $n$ belong to a fixed finite set above
the required floors, independent of $A$. Allow $3n$ too.
Make the choices of $m$ and the high strength threshold for
Lemma~\ref{cm:signal} with this set before fixing $A$. We
assume $w\ell/L(\beta)$ in the prescribed compact range, enlarged
by a fixed factor wherever needed. At $B=0,t=0$,
$b_0=\beta+O(1)$ by Lemma~\ref{cm:step}(a). By
Proposition~\ref{cm:clockbound},
\[
 f(b_J)=s_G\log(1/a_*)+O_n(1),
 \qquad s_G=\delta_G/\log3 .
\]
Indeed if the prefix stopped earlier, the bounded overshoot
and the same clock at the first crossing would contradict
this lower bound for $f(b_0)-J\delta_G$. Thus by increasing
$A$ the initial $b_J$ is in a compact interval with arbitrarily
large lower endpoint.

Use the larger of the two cubes as base for now. Solve the
single equation that $g_{J,n}$ be constant at its starting
value. Its partial derivatives on a piece in the time variable
$t$ and the strength variable $B$ are
\begin{equation}\label{cm:partials}
 \partial_t g_{j,n}=q^{-4}D_{j,0}(J_z),\qquad
 \partial_B g_{j,n}=-(2b)^{-1}D_{j,0}(F)
\end{equation}
for $j=J$ or any earlier test. This is the undivided
calculation of Lemma~\ref{cm:derivative}, using the number of
cells on each cube. Translation by $q$ is sufficient.
By \eqref{cm:nonzero} the second derivative displayed here
is nonzero. The finite integrals are continuously differentiable
on each piece, so the implicit function theorem gives the
branch and its speed
\[
 B'=\frac{2b}{q^4}\frac{D_{J,0}(J_z)}{D_{J,0}(F)} .
\]
At the initial boundary the finite integrals extend to both
signs of $B$ locally by compactness. By Lemma~\ref{cm:pull}
and \eqref{cm:nonzero},
\[
 B'/\beta=
 \begin{cases}-\chi'(t)&\text{on the first interval},\\
 0&\text{on the other intervals}\end{cases}
       +o_r(1)+O_{n,r}(3^{-(1-2\varepsilon_*)J}).
\]
Make the combined error smaller than $1/32$ divided by the
total parameter length. Thus $B$ increases initially and stays
positive thereafter, and $|b/\beta-1|\le1/32$ by
\eqref{cm:kin}. This rules out an exit through the parameter
bound.

More precisely choose a lower barrier for $b_J$ exceeding
all preceding strength requirements by more than the constant
in \eqref{cm:age}. Choose $A$ so the initial lower bound for
$g_{J,n}$ in \eqref{cm:g} exceeds the upper bound at that
barrier. Choose a finite upper barrier so its lower bound
exceeds every initial upper bound. Both choices are possible
since $A_G>0$. Throughout the closed band the entire prefix
stays above its floors by \eqref{cm:age}. Continuity of the
extractions thus prevents a first loss of the prefix. At
a first crossing the estimates apply up to that step,
including its output. Neither barrier can be met by constancy
of $g_{J,n}$. Bounded speed gives a limit at any finite end
of continuation, and the same implicit equation restarts
there, on the next piece at a junction. This proves existence
over the full bounded parameter interval.

In the resulting band $f(b_J)$ is bounded, so
$f(b_0)=J\delta_G+O(1)=f(\beta)+O(1)$ and $b_0=\beta+O(1)$.
For any $j\le J$ above the lower depth of
Lemma~\ref{cm:signal}, use the same subtraction through $J$
for $J_z$. Write its coefficient on $F$ as $\alpha$ and
discard $K$ by the divergence identity. Equations
\eqref{cm:fast} and \eqref{cm:partials} give
\begin{equation}\label{cm:earlier}
 \left|\frac{B'}{2b}-\frac{\alpha}{q^4}\right|
 \le C_{n,r}3^{-(1-2\varepsilon_*)J},\qquad
 |\dot g_{j,n}|\le C_{n,r}
 \big(3^{-(1-\varepsilon_*)j}+3^{\varepsilon_* j-(1-2\varepsilon_*)J}\big).
\end{equation}
Here the subtraction was made on the base of the large test.
A smaller pair has its own prefix through $j$, which suffices
for the restriction in Lemma~\ref{cm:pull}. Taking
$j=J-ls$ for any fixed $l\ge0$ proves the integral assertion
for $a=a_*r^{-l}$.

\paragraph{An early measurement.}
Choose $j$ the next packet end above $C_1\log\beta$ with $C_1$
large. By \eqref{cm:earlier} the absolute difference of the
endpoint tests is $O_n(\beta^{-6})$. Their strengths at all
these early levels are $\beta+O(1+j)$ by bounded increments.
Lemma~\ref{cm:response}, using
$|\log(b_j/b'_j)|\ge c|\Delta_j|/\beta$, gives
\[
 |\Delta_j|\le C_n\beta\big(\theta_3^j+\beta^{-3}+\beta^{-6}\big)
                 +C_n\beta^{-1}|\Delta_j| .
\]
Take $C_1$ large enough that $\theta_3^j\le\beta^{-6}$. Absorb
the last term. Consequently
\begin{equation}\label{cm:early}
 |b_j-b'_j|\le C_n\beta^{-2}.
\end{equation}
At width three the first endpoint can be replaced in
\eqref{cm:early} by the ordinary fine strength one step ahead.
Indeed the hidden fine start and the first ordinary output have
identical stationary coefficients by Lemma~\ref{rd:formal},
including the site constants and the contact. Their strengths
differ by $O(\beta^{-3})$ by Lemma~\ref{cm:step}(b), and the
functions \eqref{rd:exp} at corresponding later levels are the same.
Iterating $|\Delta_{l+1}|\le(1+C\beta^{-2})|\Delta_l|+C\beta^{-3}$
for this pair gives $O((1+j)\beta^{-3})$ at the level $j$.
This replacement
compares regular strengths. The equality of the original
integrals follows separately from Proposition~\ref{cm:ends}.

\paragraph{Conversion to a change of unit.}
For ordinary strength $t=\beta+O(1)$ denote its level $i$
strength by $x_i(t)$ in this paragraph. Summing
\eqref{cm:second} for $i\le j+1$ gives
\[
 f(x_i(t))= f(t)-i\delta_G+
 \sum_{k<i}(j_k+\delta_G)
 +t^{-1}\sum_{k<i}(m_k-k_Gj_k)+O((1+i)/\beta^2).
\]
Indeed $|1/x_k-1/t|\le C(k+1)/\beta^2$ and the coefficients
of these differences are summable with that linear weight.
For width three subtract at $(\beta,j+1)$ and $(\beta',j)$.
The last terms of both sums decay geometrically, and changing
the initial reciprocal costs $O(\beta^{-2})$. Together with
\eqref{cm:early} this proves the first line of \eqref{pt:shift}.

For width five put a tilde on the increments from the fine
endpoint after the hidden integration. The extra first
increment is $j^{(5)}=\mathsf j^{g,(5)}-\kappa^{(5)}$.
Summing the first order expansion, \eqref{cm:early} gives
\[
 f(\beta')-f(\beta)=j^{(5)}
         +\sum_{k\ge0}(\widetilde j_k-j_k)+O((1+j)/\beta).
\]
The tails converge geometrically by Lemma~\ref{cm:jet},
Lemma~\ref{cm:charge} and Theorem~\avn{ind:run} of \cite{Averaging}.
In the gauge part the right hand constant is
$-11C_G\log(5)/(24\pi^2)$ by the calculation of $d_5$ in the
proof of Proposition~\onen{prop:shift} of \cite{One}. The hidden classical
minimum and the plain normalized pin are exactly those in
that calculation, since the spin log body is of order one.
In the spin part telescope \eqref{cm:tel} before taking the
limit. The incoming finite parts coincide and the two final
finite parts have a common limit by continuity. Thus the
subtracted sum of the $\kappa$'s is $-C_G\log(5)/(12\pi^2)$.
The difference is $-s_G\log5$, as required.
\end{proof}

\subsection{The strength interval and the finite comparison}

\begin{theorem}\label{cm:conclusion}
Lemma~\ref{pt:comparison} holds for
the stated finite families, with the common restriction of
Lemma~\ref{mk:period}. The second coefficient is the number
defined in the proof of Proposition~\ref{cm:clockbound}.
\end{theorem}
\begin{proof}
Use Proposition~\ref{cm:clockbound} first on the ordinary
run. By Proposition~\ref{cm:matched} its initial estimate
$f(b_0)=f(\beta)+O(1)$ holds along the path too. Consequently
\[
 f(b_i)=s_G\log(1/u_i)+O(1)
\]
up to first crossing with a bounded overshoot. This gives the
required comparison of strengths at small units and availability
of all sufficiently early stops, as in the proof of
Proposition~\ref{pt:last}. Use the same extractions in every
volume, including the moving cubes in \eqref{e:last}. The
four-minus lower bound at bounded strength for the prescribed
boxes is Lemma~\ref{cm:frozen}. A moving cube has sides
$2\cdot3^k5^p$ at its compatible stops, so the same proof
applies with the finite base vectors for these sides. This
proves (iii) by Lemma~\ref{cm:prices}. In particular for the
reference we may fix one common small terminal range, where
the strength is bounded above and sufficiently large. This
range is chosen after the band for the preliminary $a_*$.
The reference bound is uniform there.

The proof of Theorem~\ref{mk:imp} with Lemma~\ref{cm:step} gives (i) and
the mark estimates of (ii). For a derivative in the path
time set
\[
 H_z=J_z-B'W_z/2
\]
and centre on the reference, discarding field independent
terms. The term $B'W_z$ has bounded entrance cost because
$|B'|\le C\beta$ and $b\asymp\beta$. The derivative of each
physical column obeys the same bound by the parameter
estimates in Section~\ref{cm:path}. For a strength interval
use $H_z=-W_z/2$ and differentiate the bare coefficients.
The identities follow from Lemma~\ref{cm:derivative} and
\eqref{pt:derivative}, with the differentiated density inside
the operators. The support assertion for divergences uses
total derivatives on this density. The symmetries and endpoint
words are those of Proposition~\ref{cm:ends}. Integrating out
the hidden variables at a fixed parameter preserves the mesh
translations. On each closed piece the differentiated finite
integrals are continuous up to the ends by the bounded integral
argument of Lemma~\ref{cm:derivative}. This proves (ii).

Now choose the pair test of Section~\ref{pt:norms}. Increase
its spacing in links at the test stop, the subsequent number
of packets and its strength and side requirements in the
order of Lemma~\ref{pt:pair}, keeping the reference terminal
range just fixed. Choose any sufficiently small fixed $e$.
The resulting norm stop $3^{l_*}$ is comparable to $\ell$.
Take $a=a_*r^{-l}$ with $l$ fixed large enough that its test
depth $k=J-ls$ is at most $l_*$, with the reference cube large
enough for the common lifts. Increase $l$ further for any
required fixed lower bound on $b_k$. The test grids still
end on the same $n,3n$. Thus \eqref{cm:distance} gives the
first estimate of \eqref{pt:scalar}. The second one for the
grid follows by \eqref{cm:earlier}. In these choices the
reference terminal unit can be much smaller than $a_*$.
There is no requirement of a uniform terminal constant as
$e$ decreases.

It remains to bound the total variation of $g_{k,n}$ on an
ordinary strength interval. Parametrize it in increasing
strength $t$ and write $T$ for its length, $0<T\le1/2$.
The reference and the two test cubes are fixed throughout
the interval. Denote its left strength by $\beta$. By
\eqref{pt:derivative},
\begin{equation}\label{cm:ordinary}
 \frac{d g_{j,n}}{dt}=-\frac{D_{j,0}(F)}{2t}
\end{equation}
at every test depth in use. The right side never vanishes by
\eqref{cm:nonzero}. In particular the variation at one such
depth equals its absolute endpoint difference.

First take $T$ small enough that $B=K_*\log(1/T)$ exceeds the
fixed upper bound of $b_k$ and all strength thresholds by a
large fixed constant, allowing for packet rounding. Suppose
$B\le\beta/2$. Take $j$ the last packet end before the first
crossing of $B$ on the run from $\beta$. By \eqref{cm:age}
and the bounded increments,
\[
 B\le b_j(\beta)\le B+C_r,\qquad k-j\le C_* B+C_r.
\]
Also $j$ tends to infinity with $\beta$. Throughout the
interval $b_j(t)\ge B-C$ by
the bounded error of the clock and monotonicity of $f$ at large
strength. Apply the same estimate up to a first exit to see that
the whole prefix is available.
Thus \eqref{cm:relative} and \eqref{cm:ordinary} compare the
two absolute speeds. Integrate and use the fixed sign at $j$,
then Lemma~\ref{cm:response}, to obtain
\[
 \int |d g_{k,n}|
 \le C_{n,r}3^{\varepsilon_*(k-j)}
       |g_{j,n}(\beta+T)-g_{j,n}(\beta)|
 \le C\,3^{\varepsilon_* C_*B}(T+e^{-\gamma_2B})
 \le C T^{3/4}.
\]
For $B>\beta/2$ use $k\le C_* B+C$ by the clock and
\eqref{cm:nonzero} directly in \eqref{cm:ordinary}. This
gives the same last bound. For the remaining lengths subdivide
into a bounded number of intervals of the preceding size,
keeping the same cubes. The constants are uniform on the
slightly enlarged compact range of $\ell/L(t)$. The zero
length interval is immediate. This proves \eqref{pt:scalar}
with any sufficiently small common positive $\nu$, and
\eqref{pt:shift} is Proposition~\ref{cm:matched}.
\end{proof}

\section{The stationary calculation for the comparison}\label{rd:start}

We prove Lemma~\ref{cm:step} in this section and the next.
We use two coefficients in the inverse strength at a change of
grid and a first variation at a change of ordinary strength.
Lemma~\ref{rd:local} concerns the passage from a stationary
calculation to an integral. Its proof is in Section~\ref{re:start}.
Lemma~\ref{cm:step} is deduced in Section~\ref{rd:conclusion}.

Use the group, representation, signs and path of
Section~\ref{cm:path}. Write $T$ for a torus with its spin signs,
$n$ for its least period. A constant at fixed $T$ may depend on
an upper bound on its sides. All local bounds are independent
of level, periods, signs, cell origins, free region and prescribed
exterior where an exterior is allowed. We use the volume range
of Section~\ref{fw:list} with either parity. We specify below
where to impose this range. A subscript $p$ on a bound allows
dependence on the fixed number of integrations in a packet.

\subsection{The two minima}\label{rd:centres}

In the tree section of Proposition~\avn{pa:start} of \cite{Averaging}, write
$v$ for the hidden slots relative to the copy. Write $\Phi(v,Y)$
for the leading negative log of \eqref{cm:links} divided by
$\beta$, including $(B/\beta)W(Y)/2$. In a normalized factor
with cost $f$ use $f-\min f$. In particular subtract the
crossing minimum at the current interiors. Put
\[
 d=d(Y),\qquad \Phi_v(d,Y)=0,\qquad H=\Phi_{vv}(d,Y),
 \qquad \mathsf C_0(Y)=(\beta/b)\Phi(d,Y).
\]
Here $d$ denotes slots. The spin operator at this minimum is
$D_t$ evaluated on the minimizing links and $Y$. At the switches
take $D(Y)$. In both formulas use the original links on the
small chart.

\begin{lemma}\label{rd:min}
This classical start has kinetic number one. The slot covariance
$H^{-1}$, derivatives of $d$, rows of the spin operator and
diagonal shares of $(1-t)l$ at $d$ have exponential bounds at
every fixed derivative order. They have the corresponding
agreement estimates on a smaller chart. This includes one
derivative in $t$ or $B/\beta$ on each piece. The classical
kernel satisfies \eqref{fw:curved} with the full signed sum.
\end{lemma}
\begin{proof}
The copy inequalities of Lemma~\avn{pa:kin} of \cite{Averaging} give a
positive lower bound on the flat slot Hessian for both costs.
Their convex combination has the same lower bound. The upper
bound and range are fixed. On the small chart the same bounds
hold with a factor two by Proposition~\avn{pa:start} there. For a
matrix with these bounds expand in $1-H/C$ with $C$ larger
than the upper bound. Power $k$ has range $O(1+k)$ and norm
at most $(1-c/C)^k$. Summing a row costs $O((1+k)^4)$.
This also proves the inverse bound for the Hessian averaged
on a segment of nearby configurations.

In the tree frame the force at the copy is $O(K(Y))$ in
supremum norm by commuting the steps of each word of fixed
length. Invert the Hessian there and iterate with the quadratic
Taylor remainder of the force on a ball of radius $C_1K(Y)$.
Take $C_1$ twice the product of the force and inverse bounds,
then decrease the chart radius. The Lipschitz constant is at
most $1/2$. This gives uniqueness by convexity and size
$O(K(Y))$. Thus all original tests pass and the choice of
$Y_e$ has probability one near the stationary history. Take
the comparison threshold inside this chart. Where data agree
on a ball, restrict the averaged Hessian to the interior and
put the slot differences at its boundary on the right hand
side. The inverse bound proves agreement. For $\partial$ a link
or parameter derivative,
\begin{equation}\label{rd:moving}
 \partial d=-H^{-1}\Phi_{v\partial},\qquad
 \partial H=\Phi_{vv\partial}+\Phi_{vvv}[\partial d],\qquad
 \partial(\Phi(d,Y))=\Phi_\partial(d,Y).
\end{equation}
Partials on the right are at the minimum. Iterate, using
$\partial H^{-1}=-H^{-1}(\partial H)H^{-1}$. In a product
either the path to a changed factor leaves half the ball
or the factor has agreement on half the ball. This proves
the derivative bounds. The kinetic number follows from
\eqref{cm:kin}.

Apply Lemma~\ref{cm:local} to the spin functions. In the frame
at the first endpoint of a read of tree length $m$, the links
differ from flat readings by $O((1+m)^2K(Y))$, including the
slot displacement. Comparison with the shortest transport
uses at most $C(1+m)^2$ faces. Use the derivative bound when
this quantity times $K(Y)$ is within the chart, and the value
bound otherwise. The exponential sum pays for the polynomial.
Each product on a periodic lift groups paths by final
displacement with the character of the seam crossings. The
inverse and polar series converge there by the same bounds.
This proves the assertion also for nontrivial flat holonomy.
\end{proof}

For the ordinary step use $\Phi=\mathsf C_i+\sum E_e$ with
strength $b_i$. Use the domains with margin in
Proposition~\avn{ind:stat} of \cite{Averaging}.

\begin{lemma}\label{rd:periods}
The classical conclusions \eqref{fw:curved}, \eqref{fw:rows}
and Lemma~\ref{fw:classlim} hold for these starts with common
limits. In the latter assertion one can take any fixed finite
number of derivatives on a smaller domain and at a smaller rate.
\end{lemma}
\begin{proof}
The scalar assertion is Theorem~\avn{ind:run} of \cite{Averaging} with Proposition~\avn{pa:start}
there. For higher orders use the scalar argument of
Section~\ref{fw:norms}. To get convergence through order $k$
bound through $k+2$ first. On the interior domain a function
of size $u$ with second derivative bounded by $M$ has first
derivative at most $2u/h+Mh$. Use $h=\sqrt u$ for small $u$.
Take the geometric mean with the exponential bound before
summing the polynomial number of tuples at each distance.
Iterate for finitely many orders. Equation~\eqref{rd:moving}
gives the assertion for the centres.

For free spinors use Lemmas~\ref{cm:free} and~\ref{cm:jet}.
The inverse has scalar part $1/2$ and vector part by the polar
formula for $a+i\gamma\cdot v$. In Lemma~\ref{fw:free} one
may keep the entire principal alias together. Its inverse is
$r F_0^{-2}D_i^0(p/r)$, analytic near zero with linear term
$i\gamma\cdot p$. The other aliases and contact are analytic
and bounded by \eqref{cm:aliases}. Thus the cancellation at
zero in \eqref{fw:Mk} and in the conditional covariance holds
also at the first step. In fact for
$(D_j^0)^{-1}=r^{-1}F_0^2 a+B$, $a=D_i^0(p/r)^{-1}$,
one has $a-r^{-1}F_0^2 aD_j^0a=aD_j^0B$.
The shell and contour bounds of Lemma~\ref{fw:free}(b)
now give the same estimates.

Apply Lemma~\ref{fw:curvedA} and \eqref{fw:resolv} starting
from Lemma~\ref{rd:min}. The coefficient of the old curvature
bound is at most $C r^4 r^{-3}r^{-2}=C/r$ before the error
which tends to zero with the chart radius. For order $k\ge1$
the term with $k$ derivatives on the old pair has bound
$C_k r^{1-2k}+o(1)$ by the proof of Lemma~\ref{fw:subst}.
For $k>5$ use $\nu/(2k+2)$ in the last growing exponential
of Lemma~\ref{fw:centre}(b), as in Section~\ref{fw:norms}.
The remaining terms use lower orders. Take $r$ large first.
For two starts use the exact identity
\[
 A^{-1}-\bar A^{-1}=-\bar A^{-1}(A-\bar A)A^{-1}.
\]
With common centres the difference of Schur complements is
the old pair difference between the two conditional means,
one from each system. Lemma~\ref{fw:twoleg} uses the first
difference bound once on each side and so holds for this
product. The mass and slope of the difference vanish.
Changing centres separately costs $C_r\theta^i$ by the scalar
estimate and one spare derivative. Iterate the contraction
as in Lemma~\ref{fw:classlim}, first at the orders there,
then interpolate. A one-step shift gives the Cauchy assertion.

For the link induction use the subsection on conventions in
the proof of the comparison at a common last grid in \cite{One}.
The cells about $3x$ partition every side $3N$. Reflect
interval directions only in a completion. Retain the periods
of circular directions. The period $4\mathsf r'$ of the
auxiliary cut is used only across a cut. At side $2L+1$ use
$L-1$ in place of $L$ at an end link. The hidden cells have
the same partition property since $w$ is odd. In a direction
of sign $\epsilon$ the condition is $e^{iNp}=\epsilon$.
Each frequency has three antecedents modulo $2\pi$ at the
preceding scale and $w$ at the hidden scale. All row bounds
pass by absolute summation of lifts. For a block partition
use a single circle for a shorter direction. A layer in a
circular direction already exhausted adds no sites. This
preserves the volume and degree bounds.
\end{proof}

\subsection{The constant spinor and its variation}\label{rd:ward}

Write $U=\exp(i\pi\gamma_5/\hv)$, $c_a=a(U^2-1)/2$.
By Proposition~\ref{cm:ends}, the initial rotation is exact
before or after the hidden integral. More explicitly, with
the draws held fixed, the starting Gaussian has the identity
by Lemmas~\ref{cm:pivot}, \ref{cm:free}, \ref{L:contact} and
Theorem~\ref{IX:T}. At a switch use the overlap on the
resulting field. The scalar factors are inert. The same holds
under averaging and under differences of the two settings of
one switch. A rescaling as in \eqref{fw:scale} multiplies the
contact by $z$. Thus the hidden initial contact after division
of the slope is $z$, and by Lemma~\ref{CH:L5}
\begin{equation}\label{rd:contact}
 a_{i+1}-1=(z_i-1)+z_i(a_i-1)/3 .
\end{equation}
The sign and upper bound for the initial spin integral follow
draw by draw from Lemma~\ref{L:sign}, $\|D_t\|\le2$ and
$|l|\le C|\Lambda_0|$ by Lemma~\ref{cm:local}. A normalized
subsequent pin integrates to one even before averaging. Thus
the link marginal commutes with all subsequent integrations.

We use row sums with an exponential weight in the diameter of
the legs at trivial links, summing with a leg fixed, and with
the leg radius of \eqref{fw:core}. Denote this norm by $|\cdot|_d$
at a sufficiently small fixed rate. A site bound with a weight
in the largest distance from the site gives this bound at a
smaller rate and radius, by summing the site and choosing the
fixed leg. A bound \eqref{fw:long} gives the same conclusion
since a read has diameter at most $C L|U|$ for a connected set
of blocks $U$.

\begin{lemma}\label{rd:mass}
At one, suppose the log has pair $D^0+E$, higher part $V$,
and contact $a$, with
$|E|_d+|V|_d+|a-1|\le u$ small. Use the full signed free
kernel for $D^0$. For translation invariant data on the lift
with the finite symmetries write $\mu$ for the zero momentum
of $E$. Then $|\mu|\le C|V|_d$. For two such data with common
free kernel, denoting subtraction by $\Delta$,
\begin{equation}\label{rd:dm}
 |\Delta\mu|\le C|\Delta V|_d+
 C u\big(|\Delta E|_d+|\Delta a|\big).
\end{equation}
The estimate holds for the differential as well. With different
free kernels add $Cu|\Delta D^0|_d$. The estimates hold modulo
$O(\varepsilon)$ if the quadratic Ward equations hold with
errors bounded by $\varepsilon$ in rows, including the variation
for the differential assertion.
\end{lemma}
\begin{proof}
Put $D=D^0+E$. By \eqref{fw:ward} the equation is
\[
 D=U\{D(1+c_a D)^{-1}+T(D,a,V)\}U .
\]
At $E=0$, $a=1$ the inverse is bounded in exponential rows
by \eqref{fw:freeward}, including at zero. Use the inverse
series for the perturbation. The noise covariance is
$c_a(1+D c_a)^{-1}C^{-1}$ and the mean matrix before rotation
is $(1+c_a D)^{-1}$. The extra pair $T$ is analytic in the
three arguments in a fixed small ball and vanishes at $V=0$.
Here are bounds justifying this use of analyticity. Use the
forest expansion in the proof of Lemma~\ref{cm:frozen}, with
the covariance just displayed. It has a Gram representation
of bounded size by using a row and a coordinate vector. The
interpolation tensors these vectors with unit vectors. A term
with $k$ vertices uses $k-1$ tree edges, each summed by its
row bound, and two unpaired ends. Absorb the choices at a
vertex of degree $m$ with $d$ incident edges by
$m^{d+2}2^{-m}\le C^{d+1}d!$. This is available by increasing
the input leg radius. The tree count
$(k-2)!/\prod(d_i-1)!$ for $k\ge2$ and the exponential
factorial give a bound $(C|V|_d)^k$ in absolute rows.
The single vertex has the same bound directly. These bounds
hold on a complex neighbourhood, using the inverse series
there. Differentiation in $V$ costs a constant, and
differentiation in $D,a$ costs $C|V|_d$ by Cauchy's formula.
They justify taking the lift limit term by term.

Colour and the four spin reflections make $\mu$ scalar.
At momentum zero the free term vanishes. Restrict to
$\gamma_5=1$ and put $u_+=e^{2\pi i/\hv}$. The left side
after moving the Gaussian term is
\[
 (1-u_+)\mu+u_+\frac{(c_a)_+\mu^2}{1+(c_a)_+\mu}.
\]
Since $|1-u_+|>0$, absorb the quadratic error. On subtraction
its cost is $Cu|\Delta\mu|+Cu^2|\Delta a|$. This proves the
lemma. In particular the degree $k$ coefficient of a formal
series at the free Gaussian has mass determined by the degree
$k$ higher part and lower coefficients only.
\end{proof}

One can use this argument on periodic auxiliary tori. For
example, suppose the translation invariant site presentations
on the lift describe the action on a periodic cube of side $N$
within $\varepsilon$ in rows, using periodic sums. Then the
error in the lift equation at zero is $C(\varepsilon+e^{-cN})$.
Indeed products that fail to lift contain a path of length at
least $N/2$ from the root or a vertex of comparable diameter,
or their total length exceeds $N/2$. Retain half the weight
in the preceding tree sum for this test. The inverse can be
periodized before taking differences by uniqueness. This
argument also applies to a periodic approximation of a formal
series, coefficient by coefficient. For the actual identity
one uses the full action with all indices. No zero momentum
is inserted in an antiperiodic Fourier grid.

For a finite translation invariant torus of arbitrary signs
one has the following related estimate. In each row sum
only displacements shorter than $n/4$, undoing seam signs.
Write $\mathfrak m$ for this operation. If two rows have
exponential bounds at rate $\lambda$, then
\[
 |\mathfrak m(AB)-\mathfrak m(A)\mathfrak m(B)|
 \le C e^{-\lambda n/8}|A|_d |B|_d .
\]
Indeed the terms with both steps shorter than $n/8$
correspond exactly with common signs. In each remaining
term use the weight on a longer step. The same argument
holds for the free reference, with
$|\mathfrak m(D^0)|\le Ce^{-c n}$ by its full signed
sum and the vanishing of the symbol at zero. Subtract
\eqref{fw:freeward} before applying $\mathfrak m$. In
the difference of Gaussian terms use
\[
 \begin{aligned}
 D(1+c_aD)^{-1}-D^0(1+c_1D^0)^{-1}
 &=(1+Dc_a)^{-1}E(1+c_1D^0)^{-1}\\
 &\quad -(1+Dc_a)^{-1}D(c_a-c_1)D^0(1+c_1D^0)^{-1}.
 \end{aligned}
\]
Thus each multiplicative error has the factor $u$.
The truncated inverse can be replaced by the inverse
of the truncated sum with error $Ce^{-cn}$ by applying
the product estimate to an inverse and its matrix.
Reflections still force $\mathfrak m(E)$ to be scalar.
The same one-chirality division gives
$|\mathfrak m(E)|\le C(|V|_d+u e^{-cn})$.
Here translation invariance is imposed on the full
averaged coefficients. In the finite initial string
with only mesh translations the projected mass estimate
is needed only for the formal coefficients, for which
the original tests are idle.

\subsection{A finite expansion and the stable linear terms}\label{rd:jets}

We specify the coefficients used below. The expansion parameter
at a step is $s=1/b_i$. At the hidden step use $1/b$, holding
$t,B/\beta$ fixed, so the noise factor there includes
$(b/\beta)^{1/2}$. Write $y=\sqrt s$. A series in $s$ below
is taken through degree two unless an order is specified.
All projections of coefficients are taken on the lift.

In the tree section at the minimum put
$v=\exp(yM\xi)d$ in group coordinates, with $MM^{\mathsf T}$
the inverse Hessian in the units of $b_i$. Use the analogous
factor at the hidden step. Keep the exact Haar Jacobian. In a
spin integration complete the square with the classical operator
at the stationary links and unit $z$, using
Lemma~\ref{fw:spin}. Use independent Wick variables also for
the noise of this square. In the already compressed hidden
integrand retain $(1-t)l$ and the visible pair, without
another spin determinant. Pull out the leading minimum,
the two Gaussian laws, the stationary spin pair and the
field dependent factors of order zero. The latter include
the old scalar at the minimum, the logarithms of all
normalizations and the Jacobian, including $\det M$.
Retain separately all constants, also those proportional to
$\log b_i$.

For a link normalization apply this prescription to its own
integral first. At the hidden step these include every reverse
crossing at fixed interiors, the internal integral and the
forward pin. Their powers in the log are those of
\eqref{cm:links}. On the small chart the leading minima
are isolated in the tree section with a uniform Hessian gap
by Lemma~\avn{pa:kin} and Proposition~\avn{pa:start} of \cite{Averaging}. The
ordinary normalized factors here are those of Proposition~\avn{ind:K}
of \cite{Averaging}. In a fixed packet with first strength $b_h$, the negative
log contains in particular
\begin{equation}\label{rd:pin}
 \sum_{h\le l<j}(b_l-b_h)\sum_e E_e(X_l,X_{l+1,e}).
\end{equation}
Keep its value at the minimum in the constant order if the
strength differences have constant terms. The expression can
be nonzero. For example the linearized residual is
$QP Y-Y=-\mathsf a^{-1}H_{l+1}Y$ in the notation of
Proposition~\avn{ind:transS} of \cite{Averaging}. A nonconstant transverse
Fourier mode has nonzero residual. Its pin cost has positive
quadratic part. On a constant curl the residual is zero, so
the kinetic coefficient of this contribution vanishes.

Write $W(y)$ for the remaining negative log, with zero
constant term, in the common variables. Its contribution
through order four in $y$ is
\begin{equation}\label{rd:cumul}
 [\,\sum_{m=1}^4(-1)^{m+1}
     \langle W(y);\ldots;W(y)\rangle_c/m!\,]_{\le4}.
\end{equation}
Here brackets truncate the polynomial, and $\langle\cdot\rangle_c$
is the joint cumulant of the independent Gaussian and Wick
laws. This identity follows by expanding minus the log of the
normalized exponential. Odd coefficients vanish under
$(y,\xi)\mapsto(-y,-\xi)$. Taylor expansion of the leading
cost uses derivatives through six because of $y^{-2}$.
In particular the covariance of the cubic and linear terms
is included with negative sign. The linear terms include the
force from the spin log body.

Use the following normalization recursively. Before a step
write the formal action, apart from the scalar at one, as
\begin{equation}\label{rd:model}
 {\cal A}_i(b)=b\mathsf C_i+g_i^0+
 \tfrac12\lambda^{\mathsf T}CD_i^{\rm cl}\lambda
 +b^{-1}F_i^1+b^{-2}F_i^2 .
\end{equation}
The contact is written $a_i^{\rm f}(b)$ with constant term one.
Extract the kinetic number of the scalar at the output and the
coefficient of $i\gamma\cdot p$ in the pair before division.
Denote these by
\begin{equation}\label{rd:exp}
 B_i(b)=b+j_i+m_i/b+n_i/b^2,\qquad
 Z_i(b)=1+\zeta_i/b+\zeta'_i/b^2 .
\end{equation}
Apply \eqref{fw:scale} with $Z_i$, giving $+2\dim G\log Z_i$
per site in the log density, and use \eqref{rd:contact}.
Subtract the scalar at one on each period, recording the
increment of its log density per output site as
\[
 d_i^{\rm f}(T,b)=\lambda_i\log b+
        d_i^0(T)+b^{-1}d_i^1(T)+b^{-2}d_i^2(T).
\]
In this notation $i$ is the entering level.
Subtract $B_i\mathsf C_{i+1}$, then reexpand corrections in
$1/B_i$. Thus $1/b=1/B_i+j_i/B_i^2+O(B_i^{-3})$.
Use the same rules with index $-1$ for the hidden calculation,
starting with the factors of Section~\ref{cm:path}. At the
ordinary start all corrections and the initial constant vanish.
The powers of $b$ in the Gaussian changes depend only on the
number of variables and the pin powers, so $\lambda_i$ is
independent of the period and signs.

\begin{lemma}\label{rd:formal}
The coefficients in \eqref{rd:model}, other than $b$, and
those in \eqref{rd:exp} after removal of $b$ are bounded.
This includes the contact coefficients, the three $d_i^k$
and the hidden data. The site bounds hold with any prescribed
finite number of derivatives and a positive exponential rate.
The coefficients of the ordinary integrations have common
limits with errors $C\theta^i$, $0<\theta<1$, on comparing
the different starts, including a shift by one step. For the
site increments
\begin{equation}\label{rd:winding}
 |d_i^k(T)-d_i^k(\infty)|\le C e^{-c n_{i+1}} .
\end{equation}
Differences of the left hand expressions before taking
absolute values have both factors $C\theta^i e^{-c n_{i+1}}$
at decreased rates. The leading increments are
$j_i=\mathsf j_i^g-\kappa_i$. At the fine endpoint
$j_{-1}=\mathsf j^{g,(w)}-\kappa^{(w)}$. For $w=3$ the
whole stationary calculation there is the first ordinary one.
At the coarse end the hidden integration gives the ordinary
start identically.
\end{lemma}
\begin{proof}
At each fixed depth the calculation is finite. It also gives
the Taylor coefficients of the small-chart integral on any
fixed torus. To see this, cut the standard noises at
$|\xi|\le b^{1/16}$ per slot. Outside, within a sufficiently
small chart, the quadratic lower bound gives a smaller
Gaussian tail times a polynomial at each fixed order. Inside,
Taylor's formula with integral remainder and the Gaussian
moments justify every fixed order. The spin algebra is finite
on this torus. The leading pivot has positive body by
Lemma~\ref{fw:spin} or \ref{cm:pivot}. Thus one can divide
series. This also proves composition of the calculation.
Indeed take a neighbourhood of the common minimum with
successive stationary slots interior to their charts, and
integrate in stages. Changing the neighbourhood away from
that minimum changes no coefficient. Uniqueness of the
coefficients proves the composition law with the scalar
constants included. Real link cutoffs do not change the
spin identity. Hence the formal coefficients obey
\eqref{fw:ward} by Lemma~\ref{CH:L5} and the calculation
of Section~\ref{rd:ward}.

Here is the local bound for each operation. An order $a$ in
$y$ has at most $a$ positive-order vertices in the cumulant.
In a Wick pairing giving a connected term keep a spanning
tree. Each edge consists of a covariance or a sum over
a common noise index of two exponentially bounded rows.
Sum the translates of the vertices from the leaves, using
these rows. All extra edges cost their supremum. The distance
from a root to an external argument is bounded by the sum of
the edge and vertex diameters. A vertex with exponential
radius pays an exponential in its diameter at half the rate.
There are finitely many leg choices at each of these orders.
Indeed a positive-order variation of the classical spin action
has at most two legs and a single old coefficient cannot gain
legs. Inducting in $a$, the spin degree at order $a>0$ is
at most $2a$. Derivatives differentiate one factor at a time.
For determinants use a diagonal logarithm as in
Lemma~\ref{fw:spin}, or the real positive Hessian series in
Lemma~\ref{rd:min}. For agreement of rooted sums, a tree
leaving half the common ball pays for that distance, and a
changed local factor inside has agreement on half the ball.
These estimates also apply to differences by telescoping
one factor at a time. In particular the cost of one operation
on smooth bounded data is bounded, allowing finitely many
extra derivatives and a fixed rate loss. This applies to the
inhomogeneous terms below. For transport of the unknown
coefficient itself we give estimates at unchanged rates.

First consider order zero. The scalar transported from an
earlier level is evaluated at the minimum. On the lift this
preserves the kinetic number, by the constant-curl calculation
in Proposition~\avn{ind:transS} of \cite{Averaging}. The new contribution is
the gauge determinant with the normalized pins and Haar
factors, minus the logarithm of the spin pivot. This proves
the formulas for $j_i$ by Lemma~\ref{cm:charge} and the
definition of $\mathsf j_i^g$. In particular there is no
dependence on the old zero-kinetic scalar in these numbers.
At width three the smooth pins agree with the plain factors
near the minimum and both spin transports agree there.
The pivot of Lemma~\ref{cm:pivot} includes exactly the
normalization of the ordinary noise. At the last end use
Proposition~\ref{cm:ends}.

We describe the linear operation on the undetermined
coefficient of order $k=1,2$ in $s$. Suppose the lower
coefficients have been fixed. An entering variation $F$ of
that order has just the following image before projection,
at the same order.
\begin{equation}\label{rd:wick}
 {\cal T}_{hi}F=\E_\chi F(\widehat X,\mathsf M\eta+\chi),
 \qquad \E_\chi\chi\chi^{\mathsf T}=\mathsf A^{-1}C^{-1}.
\end{equation}
Here a packet from $h$ to $i$ uses the classical mean and
pivot of \eqref{fw:rows}. For one step this follows from
\eqref{rd:cumul}, since every additional vertex has positive
order. For a packet include also the variations of its inner
pins and slope factors. These are the derivatives at the
classical data of \eqref{rd:pin} and of the joint Gaussian,
respectively. In particular they have no four-leg part.
Division by the outgoing slope changes only the pair and
the site constant at this order. Reexpanding the order $k$
term leaves its leading multiplier one. Reexpansion of
lower orders at order $k$ never uses the order $k$ increment.
All other sources have bounded size by the preceding rooted
estimate applied to lower orders. At order zero the scalar
uses just the scalar part of \eqref{rd:wick}.

We give quantitative details of the contraction used here
and below. Use (\avn{ind:normR}) of \cite{Averaging} for scalars, with $R=5$,
and \eqref{fw:core} for spin coefficients. One can take
agreement first for values only at a stronger rate, using
(\avn{ind:interp}) there for the derivatives through two. For spin
coefficients one can also estimate agreement directly by
using one more derivative for changing the argument in the
common ball. Take site representatives with equivalent
redistributions allowed as in (\avn{ind:normR}). For a pair collect
its first leg at the root, retaining both orders with the
factor $1/2$. For the transmitted higher part collect the
old anchors over an output site. Write $G,P,Q$ for scalar,
pair and higher parts, and $c,\alpha,\mu$ for kinetic number,
slope and mass. For each small $\delta>0$ one can choose a
fixed sufficiently large packet length $p$ such that
\begin{align}
 [({\cal T}F)_Q]&\le\delta[Q],\notag\\
 [({\cal T}F)_P]&\le\delta[P]+
         C_p(|\mu(P)|+|\alpha(P)|+[Q]),\notag\\
 |\alpha(({\cal T}F)_P)-\alpha(P)|
   &\le C_p(|\mu(P)|+[Q]),\label{rd:tri}\\
 \|({\cal T}F)_G\|&\le\delta\|G\|+
           C_p(|c(G)|+[P]+[Q]),\notag\\
 |c(({\cal T}F)_G)-c(G)|&\le C_p([P]+[Q]).\notag
\end{align}
Remove the scalar at one in these norms. For the scalar
diagonal iterate Proposition~\avn{ind:transS} of \cite{Averaging} at zero
noise, subtracting $c(G)\mathsf C_h$ first. Anchor the pair at its first leg.
At one on the lift it is translation invariant, with the finite
symmetries and reality preserved by each Gaussian integration.
For zero mass and slope the coefficient of $[P]$ is bounded by
$C(1+p)^8 3^{-p}+C_p/\Xi+o(1)$ by
Lemmas~\ref{fw:twoleg} and~\ref{fw:subst}. The same bound
in a row based at the outgoing first leg follows by summing
the first mean down its column, with cost $Cr^4 r^{-3/2}$,
and the second along its row. For the slope use
\eqref{fw:Mk}. At zero the nonprincipal amplitudes vanish,
so their products have zero first derivative. The principal
amplitude at a fine offset is $r^{-3/2}$ at zero. The old
linear term is evaluated at $p_{\rm mom}/r$, hence has
multiplier $r^4r^{-3}/r=1$. Differentiating an amplitude
instead costs $C_p|\mu(P)|$.

On two periods compare each row to the common lift in the
matching frames. The last term of \eqref{fw:twolegb} costs
$C_p e^{-c n_h}[P]$ for the shorter period $n_h$.
Take the side floor large enough to absorb it in $\delta$.

For degree $m\ge4$ the part without contraction costs
$C r^4(Cr^{-3/2})^m$ in values by Lemma~\ref{fw:subst}.
Terms with internal pairs have at least two legs without
the output radius. The Wick Pfaffian on $k$ such legs is
at most $C_p^k$ by the row bound and the determinant inequality.
Thus for terms with $l$ outgoing legs one has the factor
\[
 r^4 \binom{m}{l}(Cr^{-3/2})^l(C_p/\kappa)^{m-l}.
\]
This gives an arbitrarily small bound for $l\ge4$ after
summing in $l$, also at twice the output radius. Derivatives
on kernels cost at most $C_{p,k}(1+m)^{2k}$ for $k$
derivatives with a corresponding fixed number of factors
removed. The polynomial is summable against the geometric
reserve. Derivatives all on the entering vertex have the
factor of Lemma~\ref{fw:subst}. Take $\Xi$ sufficiently
large after the leg radius, then the domain small.
The scalar contractions of pairs and higher parts use
the same proof with $l=0$. To pass to sums of suprema
on the scalar output, fix a tuple of link derivatives
of the entering vertex before taking the supremum.
There are at most $C_k(1+d)^{4k}$ tuples of order $k$
within distance $d$. Keep the sum over spin labels inside
the supremum. The factor for the tuples is absorbed by
half the entering rate, since distances are divided by
$r$ and the growing exponential in Lemma~\ref{fw:centre}
can use $\nu/(4k+4)$. There is no such polynomial in
the number of spin labels.
Agreement uses the radius
$2R$ in the proof of Lemma~\ref{fw:subst} for large $R$.
For bounded $R$ give the agreement seminorm a sufficiently
small fixed multiplier after the packet is chosen.
Equivalently use successively the value and agreement
inequalities in that proof. This proves \eqref{rd:tri}.
The argument extends to any fixed higher derivative order
as in Lemma~\ref{rd:periods}. In the scalar norm the new
highest derivative has diagonal coefficient
$C_k r^{4-2k}+o(1)$ by the gauge identity in
Proposition~\avn{ind:transS} of \cite{Averaging}. The same estimates hold
for $p-1$ by increasing $p$.

For a fixed packet, Lemma~\ref{rd:mass} bounds the entering
mass at order $k$ by $C[Q]$ plus lower-order terms. This
follows first on periodic tori at fixed depth and then on
the lift by the rooted bounds. Each intermediate slope
payment depends linearly only on that mass and the higher
coefficients, apart from known sources. Indeed the mass
of a pair after one transport is $3\mu(P)$, the slope of
a normalized entering pair is zero, and varying the
rescaling of the free pair adds no mass. Thus these payments
cost $C_p[Q]$ plus bounded sources over the whole packet.
The kinetic payments in the same way cost $C_p([P]+[Q])$
plus sources, since the scalar part alone has kinetic number
zero and the leading pin variations have zero coefficient
by \eqref{rd:pin}. Consequently the projected linear estimate
is triangular in the order $Q,P,G$. Its diagonal coefficients
are at most $\delta$. The contact has diagonal $3^{-p}$
by \eqref{rd:contact}. Give successive components sufficiently
small positive relative weights to make the total diagonal
and off-diagonal cost less than $1/2$. This argument for
order zero uses just $G$. It gives boundedness by induction
in the order, bounding lower orders with the extra derivatives
and larger rates needed for the next source. The number of
such choices is finite. At fixed degree there is no need
for a one-step estimate on arbitrary spin degree.

For convergence compare two sets of these recursions.
At a common order transport the difference by the first
centres. In the second term change the centres in a
\emph{bounded smooth coefficient}. The fundamental theorem
of calculus, one higher derivative and
Lemma~\ref{rd:periods} give $C_p\theta^i$ at a smaller
rate. For agreement, interpolate that size with the two
agreement bounds. The same argument with the inverse
identity applies to the Wick factors. At a fixed order
the linear map from the higher coefficient to the mass
uses just the free covariance in Lemma~\ref{rd:mass},
so its change has the same bound. The other sources are
differences of lower-order terms, bounded geometrically
by induction. Iterate the triangular estimate, increasing
$\theta<1$ to absorb a geometric convolution. This proves
convergence for the coefficients and their payments. It
uses no continuity in operator norm of composition on a
ball with a last derivative.

Finally all site increments at one are rooted sums as
above. Agreement on a ball of radius $n_{i+1}/4$ gives
\eqref{rd:winding}. Use the geometric mean of that estimate
and geometric convergence for the difference assertion.
\end{proof}

\subsection{Two integrals in the same variables}\label{rd:subtraction}

Use the scalar norm of the last proof with orders six through
twelve adjoined with successive small multipliers, and the
spin norm through twelve, agreement of values at a stronger
rate and the resulting agreement through two. Use sums of
suprema for scalar derivatives as in (\avn{ind:normR}) of \cite{Averaging}.
Denote the sum by $\|\cdot\|_{\rm r}$. Use fixed smaller
rates than for the formal coefficients. In \eqref{rd:wick}
replace $\widehat X$ in the argument of $F$ by the bottom
of the full link chart with uncut centre and factor. Average
over independent $\xi$ restricted to $|\xi_\nu|\le b^{1/16}$
with their normalized Gaussian laws. Keep the spin substitution
at the minimum. Call this operator $\mathcal T^b$. Remove
the result at one from the scalar norm. Keep the constant
per output site before removal.

\begin{lemma}\label{rd:shift}
For lengths $p,p-1$ as above, \eqref{rd:tri} holds for
$\mathcal T^b$ with additional error $o(1)\|F\|_{\rm r}$
on each line. Also
$|\mu((\mathcal T^b F)_P)-r\mu(P)|\le C_p[Q]+o(1)\|F\|_{\rm r}$.
The constant costs $C_p\|F\|_{\rm r}$ with period error
$C_p e^{-c n_i}\|F\|_{\rm r}$.
\end{lemma}
\begin{proof}
At fixed noises the link map and its derivatives differ from
the classical map by rows $O_p(b^{-7/16})$ by the product
rule in the exponential coordinates of Lemma~\ref{ct:hessian}.
Use the full Hessian factor there. Its higher derivatives
follow by differentiating the triangular factors. At fixed
packet length all inverse gaps are fixed. Use the paths of
Lemma~\avn{ind:chartS}(d) of \cite{Averaging} to transport the noises in the
frame of the anchor. This preserves their law. Differentiation
inserts generators along paths of length $O_p(1+d)$ at
distance $d$. The resulting polynomials are paid by the
incoming exponential weight. In the highest derivative of
the composition use the gauge identity at the displaced
field, subtracting the gradient of the same gauge parameter
as for the centre. The change of that gradient is bounded by
$O_p(b^{-7/16})$ times the parameter. A frame change acts
also on the spin legs. The factors from choosing them are
absorbed by the reserve in \eqref{rd:tri}. Thus the top
derivative uses the old top derivative at its displaced
argument with the same diagonal bound up to $o(1)$. The
lower derivatives are controlled as before. At the scalar
Hessian and the pair in values one can instead subtract
the evaluations using one spare derivative. This gives the
stated errors for $c,\mu,\alpha$, since moments through two
are bounded at a smaller rate. For agreement couple the same
noises in the common ball. In the inner ball of the proof
of Proposition~\avn{ind:transS} of \cite{Averaging} the extra error from the
factor times noise has the same exponential bound as the
centre with constant $C_p b^{-7/16}$, by the inverse identity.
At one use a common ball of radius $n_i/4$ for the estimate
of the constant.
\end{proof}

On a common probability space let $\langle\cdot\rangle$
include the Wick contractions. For two remaining actions
$W_0,W_1$ put $W_t=W_0+t(W_1-W_0)$ in this paragraph.
For a logarithm defined by an absolutely convergent cumulant
series in a neighbourhood of the segment, or in positive
formal degree, one has
\begin{equation}\label{rd:diff}
 -\log\langle e^{-W_1}\rangle+\log\langle e^{-W_0}\rangle
 =\int_0^1\sum_{m\ge1}\frac{(-1)^{m+1}}{(m-1)!}
 \langle W_1-W_0;W_t;\ldots;W_t\rangle_c\,dt .
\end{equation}
Indeed differentiate the power series and integrate.
For a real finite integral the derivative is the normalized
expectation wherever the body stays positive. The first
argument includes the change of chart and Jacobian. For
$M$ use the inverse difference under the contour for the
square root. For a normalized link pin the variation of its
negative log at fixed physical slots is
\[
 \partial(b f)-\E_{\rm pin}\partial(b f).
\]
For a spin pivot it is $-\tfrac12\Tr H^{-1}\partial H$ in
the negative log, with the variance normalization of
\eqref{cm:compression} if that variance varies. For the
conditional inverse use the two-sided identity in
Lemma~\ref{rd:periods}. In moving variables add the
derivative of the argument by \eqref{rd:moving}. On a
Bernoulli interval take the difference with one draw fixed
as in Lemma~\ref{cm:derivative}.

For example on fixed periods, after taking the Gaussian
factors out, the difference between the logarithms for
two ordinary strengths in the same smooth formal family,
minus their degree-four difference, costs
$C_T|b-b'|\min(b,b')^{-4}$ for comparable strengths on a
fixed packet with smooth cutoffs. Use an even smooth cutoff
in the physical chart equal to one on a smaller chart.
Derivatives of the cutoff cost a polynomial times a
Gaussian tail. On the interior Taylor's remainder for
the $y$ derivative through degree four costs $C_T |y|^5$
after integration, by parity and bounded sixth derivatives
of the normalized integral. These follow by differentiating
the divided cubic remainder in the action, using two more
derivatives of the cost and the Gaussian bound in the proof
of Lemma~\ref{rd:formal}. Multiply by $|dy/db|=b^{-3/2}/2$
and integrate. The same calculation in \eqref{rd:diff}
gives the difference for a fixed number of cumulants locally
by the rooted bound.

\begin{lemma}\label{rd:score}
Let $I$ consist of $m$ raw slots of the full chart of a
fixed packet, $m\le C_p(1+\log b)^4$. Let $d_I$ be their
centres, $\Sigma=(MM^{\mathsf T})_{II}$, in orthonormal
real coordinates. Use the unconditioned Gaussian marginal
at these slots. Multiply by a smooth product cutoff in the
displacements supported inside the log charts and equal
to one on fixed smaller balls. Let $F$ of those slots and
the external field have $k$ bounded derivatives on the
support, in coefficient norm, $0\le k\le12$. Give those
derivatives, including the function itself, common bound
$B$. Then in any specified $k$ external link directions
the cost of differentiating the marginal expectation in
$b$ with $F,d_I,\Sigma$ frozen as functions of $b$ is
\[
 C_{p,k}(1+m)^{C_k}B/b .
\]
For a marginal normalized after the cutoff the bound is
the same. If $F$ itself varies, add the expectation of its
partial derivative, with the same external differentiation.
\end{lemma}
\begin{proof}
At fixed physical displacements $v$ the density in the
tangent spaces before the cutoff is
\[
 h_b(v)=(b/2\pi)^{M_0/2}(\det\Sigma)^{-1/2}
             e^{-b v^{\mathsf T}\Sigma^{-1}v/2},
 \qquad M_0=m\dim G.
\]
By the two spectral bounds of Lemma~\ref{ct:hessian},
applied to vectors extended by zero, the spectrum of
$\Sigma$ stays in $[c_p,C_p]$. Differentiating produces
the score $(M_0-b v^{\mathsf T}\Sigma^{-1}v)/(2b)$.
The $k$ link derivatives of $\Sigma$ are bounded in
operator norm by the differentiated factor bounds.
A derivative of $\log h_b$ costs at most
$C_{p,k}(M_0+b|v|^2)$ by the trace and inverse identities,
and a derivative of the score has the additional factor
$1/b$. Each derivative of $F(\exp(v)d_I,Y)$ costs at
most a polynomial in $m$ times $B$, by the chain rule.
Integrate, using
$\E(b|v|^2)^l\le C_{p,l}(1+M_0)^l$, obtained by diagonalizing
the covariance. The lost mass is at most $C_p m e^{-c_p b}$
by the one-slot Gaussian tail. Thus the normalizer is at
least $1/2$ and satisfies the derivative bounds just proved
with $B=1$. The quotient rule proves the last assertion.
\end{proof}

This calculation permits a last derivative on a compact
vertex. For example a vertex of size $O(b^{-3})$ has
an additional score cost $o(b^{-3})$ on this marginal.
Small translations alone do not give a small operator
norm on the last derivative. On a circle take
$F_N(x)=N^{-k}\sin(Nx)$, $k\ge1$, and let $Z$ be a
standard normal. The $C^k$ norms are bounded, whereas
$\E F_N(x+Z/N)=e^{-1/2}F_N(x)$ by the Gaussian integral.
The difference in the last derivative has supremum
$1-e^{-1/2}$. This is the reason for retaining the
displaced argument in Lemma~\ref{rd:shift}.

\subsection{A remainder estimate for one regular output}\label{rd:remainder}

Use a fixed integer $p$ for \eqref{rd:tri} and
Lemma~\ref{rd:shift}. The following specifications are for
the unmarked integration only. A dot is used on the ordinary
run only. It means the differential for a unit increase of
the initial strength, including all earlier pin changes.
Use the algebra of pairs $(x,\dot x)$ with product
$(xy,\dot x y+x\dot y)$ and norm $|x|+|\dot x|$. For a
function the norm is the sum of the two indicated norms.
Use a zero second component where dots are absent. Bounds
on a representation of a differential concern the differential
of the sum. They require no differentiation of block divisions.

Normalize the negative log by subtracting its value at one
and zero generators. The remainder $R_i$ is the result minus
\eqref{rd:model} at $b_i$. Write it as $F_i+L_i$ where
$\mathcal A_i(b_i)+F_i$ has compact site reads as in
Section~\ref{ct:jets} and $L_i$ has the connected reads and
common expressions of \eqref{fw:long}. Use $\|F_i\|_{\rm r}$
and $\{L_i\}$ separately. In particular $F_i$ itself can
contain a negative tail. Normalize the scalar of each
part separately at one. In the compact representation take
reads within $L_i^{\rm f}=\lceil C_{\rm f}\log b_i\rceil$
sites, with identical formulas on embedded reads. In the
connected norm use blocks of this scale and a fixed positive
rate. The constants $C_{\rm f}$ and the rate are the
density constants, independent of the subsequent marked
packet. Use the finite symmetries for the
site sums on the lift. Put $k_q=\log_3 q$. For $i<k_q$
use only the available mesh symmetries for the remainders
and keep the supremum over the origins in the agreement
test. Use translation covariant compact representatives
from $k_q$ onwards. For a pair use the row representation
of \eqref{rd:tri}. An initial integral for the next lemma
starts before any hidden integration or at the bare ordinary
density and ends by level $k_q+p+1$.

Here are the comparison data for a packet $h$ to $j$ of
length $p$ or $p-1$, $h\ge k_q$. Start at $\bar b_h=b_h$,
iterate $\bar b_{l+1}=B_l(\bar b_l)$,
$\bar z_l=Z_l(\bar b_l)$, and put
\[
 e_l=b_l-\bar b_l,\qquad f_l=z_l-\bar z_l,\qquad
 D=\|F_h\|_{\rm r}+\sum_{h\le l<j}(|e_l|+|f_l|).
\]
Use $b=b_h$ in bounds. The outgoing rescaling may be
prescribed. Define $I_l$ as the sum of the pin costs at level
$l$ on the classical packet history, and $J_l$ as the
derivative in $z_l$ of the negative log of the joint spin
integral there at all $z=1$. Include the normalizing constants.
Thus $I_l$ is scalar with $c(I_l)=0$, and $J_l$ has just
scalar and pair terms. The pair has mass zero and slope $-1$.
Indeed the inverse of a free step is multiplied by $z_l$,
and the residue of the principal pole is preserved by all
following steps, by \eqref{cm:aliases}. These functions cost
$C_p$ at every fixed order, by the finite inverse and
determinant formulas. Use the comparison expression
\begin{equation}\label{rd:reference}
 \mathcal A_j(\bar b_j)+\mathcal T^b_{hj} F_h+
                 \sum_{h\le l<j}(e_l I_l+f_l J_l).
\end{equation}
Act with $\mathcal T^b$ on the two entries separately, freezing
its parameters. At an initial integral use just the first
term, starting the formal recursion at the bare parameter,
including the hidden step when present, and add the pin and
rescaling variations from the subsequent steps, including
the hidden rescaling variation if present. Use $\bar b_0=\beta$
ordinarily and $\bar b_0=B_{-1}(b)$, $\bar z_{-1}=Z_{-1}(b)$
with the $b$ of \eqref{cm:kin} on the path. In the latter
case add $|f_{-1}|$ to the sum defining $D$. At entrance
omit the incoming $F_h$ in $D$ and use $b=\beta$ in bounds.
The predicted log constant per site above the incoming
constant is the sum
$\sum_{l=h}^{j-1}81^{j-1-l}d_l^{\rm f}(T,\bar b_l)$
minus the value per site at one of the linear terms in
\eqref{rd:reference}. Include the hidden increment in
the same convention. Remove those values from the action.

\begin{lemma}[Localization of the remainder]\label{rd:local}
Use the actual packet integrals at every regular output in
the smaller domains above, including all comparison fills. Take the
margins and packet lengths of Section~\ref{re:order}.
Assume $D\le K b^{-3}$ for a fixed $K$. At earlier outputs
assume the regular decompositions just specified with
$\|F_i\|_{\rm r}\le K b_i^{-3}$, $\{L_i\}\le b_i^{-7}$.
For initial integrals omit the latter decomposition
conditions. Take the true parameters on the earlier prefix
with the drift \eqref{fw:drift}, $z_l=1+O(1/b_l)$ and
$|\dot b_l|\le2$, $|\dot z_l|\le C/b_l^2$ where applicable.
The output body is positive. Subtract \eqref{rd:reference}
from the normalized negative log, and the predicted increment
from the log constant per site. The first difference has
a site part $A$ and a connected part $L$, the second a
number $d(T)$, with
\begin{equation}\label{rd:tail}
 \|A\|_{\rm r}+|d(\infty)|+
 \sup_T e^{c n_j}|d(T)-d(\infty)|
 \le C_p b^{-3}+o_K(1)b^{-3},\qquad
 \{L\}\le \tfrac12 b^{-7}.
\end{equation}
Here $C_p,c>0$ are independent of $K$, and $o_K(1)$ tends
to zero as $b$ tends to infinity for fixed $K$.
The sum of the reference action and $A$ has compact reads
and $L$ has common connected reads as specified above.
The estimates include the differential on ordinary runs.
One can take the bounds at twice the output leg radius for
the errors and the linear spin images, with the input
at its original radius. In the displayed identities the
differential of the frozen linear expression means just
its prescribed second entry.
\end{lemma}

The proof is in Section~\ref{re:start}.

The content of the estimate is local in the output. It
does not involve extraction, stability over a sequence of
packets, marked regions or any spin-integrated denominator.
To locate the remainder, consider first the terms of the
regular chart with at most a fixed number of vertices. For
the smooth model all terms of degree through five are
accounted for by \eqref{rd:cumul} and parity. The order-six
remainder costs $C_p b^{-3}$ by Taylor expansion using
eight extra derivatives of the leading action. In a
differentiated term use \eqref{rd:diff} and differentiate
the same Taylor formula. In particular the constant dimension
terms from the Gaussian scaling differentiate to multiples
of $\dot b/b$. A single insertion of the incoming error with
no other vertex gives the displaced expectation of
Lemma~\ref{rd:shift}. A pin variation has leading insertion
$I_l$ since the link normalizer after subtraction of its
minimum has logarithmic derivative $O(1/b)$.
A rescaling has leading insertion $J_l$ by differentiation
of the Gaussian. All these statements for Taylor coefficients
follow before estimating any infinite sum. An output with
one link of chord between the comparison threshold and the
regular radius can have incident rough faces. Thus the
reference for a regular output must use that output itself
in the letter-free integral of Section~\ref{ct:cover}.
One cannot discard the histories failing a test at a lower
level by declaring the top list empty.

\subsection{Continuous projections and iteration}\label{rd:iteration}

We give the proof under Lemma~\ref{rd:local}. To avoid
discontinuous choices of coefficients at a change of block
size use the following finite probes. At each output use
periodic cubes with side $N$ a multiple of $q$, between
$u$ and $2u$, where $u$ is the preceding strength or the
hidden $b$ at entrance. Average with weights proportional
to $\varphi(N/u)$ for a fixed smooth nonnegative function
supported in $(1,2)$ and positive on $[5/4,7/4]$. The
denominator is at least $c u/q$ at large $u$, and the
sum of the absolute derivatives of the weights is $O(1/u)$
by differentiation. These probes lie in the volume range
at every earlier level by the drift, on increasing the floor.

For the scalar use the coefficient of $p_1^2$ in the $22$
entry of the Hessian of the sum at one, in one unit colour
direction. That is the sum of the displacement coefficients
times $-x_1^2/2$. For the pair take the linear coefficient
in direction one projected on $i\gamma_1$ by normalized
trace. Use the Fourier convention of \eqref{IX:free}.
Average rows and take displacements of length below $N/4$.
Denote the probes by $c_u,\alpha_u$. On compact cores they
differ from $c,\alpha$ by $Ce^{-cu}$ times the corresponding
norms. Indeed the inner derivatives agree by interpolation
of agreement, and the outer derivatives have exponential
tails, paying for the two moments. Use Lemma~\avn{ind:coeflem} of
\cite{Averaging} for the scalar identification. For a connected
term the probe costs at most $C(1+L)^C\{L_i\}$, by summing
through the block of the differentiated leg or link and
using the exponential weight for the diameter. Both bounds
hold for the differentiated probes, using the weight
derivative bound and its zero sum.

At the output $j$ take the one-step predictions
$u'=B_{j-1}(b_{j-1})$, $v'=Z_{j-1}(b_{j-1})$, with the
entrance convention at $j=0$. Use the actual action at
trial rescaling $v'$. Let $R$ be this action less
$\mathcal A_j(u')$, with scalar constants removed. Set
\begin{equation}\label{rd:probe}
 b_j=u'+c_u(R_G),\qquad
 z_{j-1}=v'(1+\alpha_u(R_P)).
\end{equation}
The pair is expressed as an operator, with $C$ stripped
off. Use $b_0=\beta$ and no initial rescaling ordinarily.
The probes use actual normalized integrals on finite grids.
They are continuous along each closed path piece and agree
at junctions. Indeed the choices of the physical kernels
there have the same law. At the coarse endpoint $R=0$
in the initial calculation, so subsequent probes agree
with the ordinary ones. For scalar derivatives near one at
the hidden output one may need to avoid differentiating a
measurable filling. The body before rescaling on the first
interval is the integral of \eqref{cm:links} times
$\exp((1-t)l)$, which uses only fine links in $l$.
On later intervals the spin factor has body one.
At subsequent outputs the top spin pin evaluated at zero
uses the old links only. Thus the scalar derivatives in
the probe are ordinary derivatives of the last link factors.
The pair probe uses no link derivatives. Bounded integration
on each fixed system proves the continuity. For ordinary
differentiation in the strength of a healed pin, write
each of the two branch sums of Proposition~\avn{ind:K} of
\cite{Averaging} as an integral of $u^b$ times the indicated
product of ordinary factors, using product one in the
denominator. The derivative of a power inserts $\log u$
where $u>0$, with the product defined as zero at $u=0$.
Ordinary factors have bounded logarithmic strength
derivatives by the normalized pin formula following
\eqref{rd:diff}. The branch with no change gives a lower
bound $e^{-C b}$ for each sum. For $-\log u>2C+2$ use
$u^b|\log u|\le C' e^{-(C+1)b}$ for $b$ large. The
ordinary factors there cost only a fixed polynomial in
$b$. Elsewhere $|\log u|$ is bounded by a constant by
the bounded branch weights. This proves differentiation
under the integrals and a bounded logarithmic derivative
per cluster. Two additional top derivatives cost a fixed
polynomial by the same argument applied to the ordinary
factors. This justifies the ordinary probe differentials.

The following estimates explain why it suffices to probe
the output from the last step even when estimating it by
a longer packet. Write
\[
 t_i=b_{i+1}-B_i(b_i),\qquad v_i=z_i-Z_i(b_i),\qquad
 A_i=a_i-a_i^{\rm f}(b_i).
\]
These symbols, including the errors below, use both entries
on the ordinary run. Temporarily allow all errors at earlier
outputs to cost $K b_i^{-3}$, with separate constants for
the components. On any fixed packet, $e_l,f_l=O_p(K b^{-3})$
by \eqref{rd:exp}, including the derivatives. Use a possibly
larger $K$ in Lemma~\ref{rd:local}. We use $\mathcal E$
for a quantity bounded by $(C_p+o_K(1))b^{-3}$, allowing
fixed multiples independent of $K$. For the trial at a
new output the last $f$ is $O_p(K b^{-5})$. Consequently
\eqref{rd:tail} first gives $|t_{j-1}|+|v_{j-1}|\le
C_p(1+K)b^{-3}$. Changing the rescaling by this much
costs the same order in the action at the original radius,
by \eqref{fw:scale} and the doubled radius. One may now
apply the lemma at the resulting rescaling. The difference
of the two model scalars under a change of argument $e$
is $e\mathsf C_j+O_p(b^{-2}|e|)$, and that of the two
model pairs and higher terms costs $O_p(b^{-2}|e|)$.
Thus
\begin{equation}\label{rd:zero}
 |c((F_j)_G)|+|\alpha((F_j)_P)|\le \mathcal E .
\end{equation}
Indeed \eqref{rd:probe} subtracts the two moments of $R$,
the pair being divided by $1+\alpha_u(R_P)$. The slope
of the model differs from one in the probe by $O(e^{-cu})$.
The long error in a moment is $O(b^{-7}(1+\log b)^C)$.
For a differential of the weights, the common lift term
cancels. This proves \eqref{rd:zero} also for dots. If a
rescaling is applied to the trial representation instead,
its connected bound has the factor $1/2$ in \eqref{rd:tail}
as slack. The ratio $b_j/b$ is $1+O_p(1/b)$.

At each previous level $h\ge k_q$ apply Lemma~\ref{rd:mass}
on a periodic probe cube to the full action and subtract
the formal equation through order two. The latter has
remainder $C b^{-3}$ by analytic expansion in that lemma.
The long part costs $O(b^{-7}(1+\log b)^C)$ in rows at
a smaller rate. For the differential use the derivative
of the same equation. The terms from changes of the first
derivative of the analytic map are bounded by a constant
times the value error times the size $O(b^{-2})$ of
the model differential. Therefore
\begin{equation}\label{rd:massremainder}
 |\mu((F_h)_P)|\le C[(F_h)_Q]+\mathcal E .
\end{equation}
Here terms bounded by $C_p K b^{-4}$ are included in
$\mathcal E$. This is the use of chirality in the iteration.

Take $h=j-p$, and evaluate both outputs $i=j-1,j$ from $h$.
The two representations of an old output need not coincide.
The moments of their compact parts differ by at most
$\mathcal E$, by applying the same probes to the actual
sum and using the connected bounds. Write $P_h^*,Q_h^*$
for the pair and higher norms of $F_h$, and $G_h^*$ for
its scalar norm. Apply $c,\alpha$ to \eqref{rd:reference},
using \eqref{rd:zero}, \eqref{rd:massremainder},
Lemma~\ref{rd:shift} and the moments of $I_l,J_l$. This gives
\begin{align}
 \left|\sum_{h\le l<i} f_l\right|
     &\le C_p Q_h^*+\mathcal E,\notag\\
 |e_i|&\le C_p(P_h^*+Q_h^*+\sum_{h\le l<i}|f_l|)
                 +\mathcal E .\label{rd:payments}
\end{align}
Subtract the consecutive sums in the first line.
Since $f_l-v_l=O_p(Kb^{-5})$ and
$e_{l+1}-e_l-t_l=O_p(Kb^{-5})$, the new slope payment
is bounded by $C_p Q_h^*+\mathcal E$. The new kinetic
payment is bounded by the second line for the two outputs.
In particular these bounds involve no earlier scalar norm.
This is why it is useful to take both lengths from the same
input.

Finally subtract $\mathcal A_j(b_j)$ from \eqref{rd:reference}.
The component estimates are
\begin{align*}
 Q_j^*&\le\delta Q_h^*+\mathcal E,\\
 P_j^*&\le\delta P_h^*+C_p(Q_h^*+\sum_{h\le l<j}|f_l|)
                         +\mathcal E,\\
 G_j^*&\le\delta G_h^*+
 C_p(P_h^*+Q_h^*+|e_j|+\sum_{h\le l<j}(|e_l|+|f_l|))
                         +\mathcal E .
\end{align*}
Use \eqref{rd:contact} for
$|A_j|\le(1/3+O(b^{-1}))|A_{j-1}|+C|v_{j-1}|+\mathcal E$.
Take $\delta<1/8$. For the
initial finite string apply the initial version of the
lemma successively with the previously obtained bounds.
It gives fixed constants in units $b^{-3}$, independently
of later induction constants. Choose bounds in those units
first for $Q^*$, then $v$, then $P^*$, then $t$, then
$G^*$ and the contact. At each choice take four times
the sum of the source bounds and the initial bounds plus
one. All inner $f_l$ in the pair inequality are controlled
by the already chosen $v$ bound, and the $e_l$ in the last
one by the $t$ bound, summing at most $p$ increments.
Fix $K$ above all resulting finite packet bounds. Increase
the floor to make the $o_K(1)$ terms smaller than one and
all ratios $(b_j/b_h)^3$ less than two. This closes the
induction. The preliminary drift follows at the same time
from Lemma~\ref{rd:formal} and Lemma~\ref{cm:charge}.
It gives \eqref{cm:age}, since all sufficiently late steps
decrease by at least $\delta_G/2$.
For the ordinary strength,
\[
 |\dot b_{i+1}-\dot b_i|\le C b_i^{-2},\qquad
 |\dot z_i|\le C b_i^{-2}.
\]
Indeed these are \eqref{rd:exp} and the bounds on the
payments. Starting with $\dot b_0=1$, sum using
\eqref{cm:age} to get $|\dot b_j-1|\le C/b_j<1/2$ after
a final increase of the floor. This verifies the temporary
bound used for the dots.

\subsection{Constants and amplitudes}\label{rd:amplitude}

Let $d_{i+1}(T)=\epsilon_{i+1}(T)-81\epsilon_i(T)$,
using the log body per current site at one and corresponding
periods at both levels. At a hidden start put $d_0(T)=\epsilon_0(T)$.
In the ordinary case set $d_0(T)=0$.
We claim
\begin{equation}\label{rd:eps}
 d_{i+1}(T)=d_i^{\rm f}(T,b_i)+r_i(T),\qquad
 |r_i(\infty)|+e^{c n_{i+1}}|r_i(T)-r_i(\infty)|\le C b_i^{-3},
\end{equation}
including dots and with the same convention at the hidden
step. Indeed evaluate both output constants from $h$ as in
\eqref{rd:payments}. Their incoming constants cancel upon
subtracting 81 times the earlier per-site expression. Each
linear term costs $C_p b_h^{-3}$ with period error
$C_p b_h^{-3}e^{-c n_j}$ by Lemma~\ref{rd:shift} and the
classical estimates on $I_l,J_l$. The same is true of the
remainders by \eqref{rd:tail}. All predicted increments
but the last cancel. Changing its strength from $\bar b_i$
to $b_i$ costs $C_p b_i^{-4}$, and the logarithmic term
is independent of the period. For the other terms use
\eqref{rd:winding}. The short initial lengths use the same
subtraction from entrance. This proves \eqref{rd:eps}.
Use $d_l=d_l(\infty)$ in \eqref{cm:finite}. In particular
$|d_l|\le C\log b_l$ and \eqref{fw:eps} holds.

The resulting amplitude has a real log body. In the whole
Grassmann algebra choose its log with this scalar part.
On a fixed final grid $N$ it equals
\begin{equation}\label{rd:amplog}
 \log\mathcal B_j
 =|\Lambda_j|\sum_{l=0}^j81^{j-l}
      (d_l(T)-d_l(\infty))
       -(\mathcal A_j(b_j)-b_j\mathsf C_j)-F_j-L_j .
\end{equation}
The first sum is uniformly bounded by
$C\sum_{a\ge0}81^a e^{-c3^a n_j}$, also with a dot.
The compact combined core after removal of $b_j\mathsf C_j$
has bounded values and first derivatives by
Lemma~\ref{rd:formal} and the error bounds. The long terms
have the same bounds by \eqref{fw:long}. This proves
boundedness and equicontinuity, and for ordinary strengths
\begin{equation}\label{rd:dot}
 |\dot{\mathcal B}_j|_\kappa\le C_N .
\end{equation}
Here the dot on a volume-subtracted quantity uses the
pointwise pair convention of Section~\ref{rd:remainder}.
In particular the second entry assigned to $d_l(\infty)$
need not be obtained by differentiating a choice of
representatives across block sizes. At a given strength
subtract an affine function with the prescribed value and
derivative there. Its contribution cancels exactly in the
two-cube ratio, for the values and the derivatives.
The terms of the formal action of order zero have
zero derivative and the derivative of the inverse strength
is $O(b_j^{-2})$. For exponentiation use submultiplicativity
and the integral of the derivative of the exponential.

For two grid endpoints at $j$ of order $\log\beta$, with
all strengths comparable to $\beta$ and
$\Delta_i=b_i-b_i'$, we have
\begin{equation}\label{rd:earlyamp}
 |\mathcal B_j-\mathcal B_j'|_\kappa
 \le C_N(\theta_2^j+\beta^{-2}|\Delta_j|+\beta^{-3}),
 \qquad 0<\theta_2<1 .
\end{equation}
In fact \eqref{rd:exp} and the payment bounds give
\[
 |\Delta_i|\le(1+C\beta^{-2})|\Delta_{i+1}|
                 +C(\theta^i+\beta^{-3})
\]
by moving the Lipschitz error to the left. Thus
$|\Delta_{j-a}|\le C(|\Delta_j|+\theta^{j-a}
+a\beta^{-3})$. In \eqref{rd:amplog} the difference of the
site corrections of age $a$ before multiplication by $81^a$
costs
\[
 Ce^{-c3^a n_j}
 \left(\theta^{j-1-a}+\beta^{-2}|\Delta_{j-1-a}|
                         +\beta^{-3}\right)
\]
for $a<j$, by \eqref{rd:winding} and \eqref{rd:eps}. The
age $j$ costs $Ce^{-c3^j n_j}$ by itself. Sum with the
weights and apply Lemma~\ref{rd:formal} at the last level.
Exponentiate to obtain \eqref{rd:earlyamp}. Here the absolute
third-order error is used only for the grid change.
For the ordinary interval \eqref{rd:dot} gives a bound
proportional to the interval length however small it is.

\subsection{The retained integrations at the hidden end}\label{rd:entrance}

We separate the dependence on the regular estimate. For the
retained calculation suppose the unmarked regular bounds
\eqref{fw:reg} to~\eqref{fw:curved} with compact combined
cores, common connected terms, \eqref{fw:eps} and the
drift \eqref{fw:drift} have been obtained as in
Section~\ref{rd:iteration}. The regular calculation is made
on the domain with margin for the smaller comparison test,
including the repaired fields. We use the tag convention of
Section~\ref{ct:cover} throughout.

\begin{lemma}\label{rd:positive}
There is a comparison chain with the local price estimates
of Lemma~\ref{ct:input}(i). On a fixed grid $m_i/p_i$ on
the repair lies between positive constants after multiplication
of $m_i$ by a scalar independent of the output. Individual
prices are bounded at bounded strength and volume.
\end{lemma}
\begin{proof}
Use the joint positive factors \eqref{cm:links} for the
hidden start. Omit a factor with its normalizer when an
argument is absent. At $t=1$ integrate the reverse kernel
first on complete columns. The conditional comparison
on partial columns uses the same joint factors as before.
Let $\widetilde b_0$ be the kinetic number of the smooth
positive action in Proposition~\avn{pa:start} of \cite{Averaging}.
Multiply this density by
$\exp(-(b_0-\widetilde b_0)W(Y)/2)$. The coefficient is
bounded by Lemma~\ref{rd:formal} and \eqref{rd:probe}.
On the ordinary run use the Wilson density without adjustment.
At each step multiply by the factor of \eqref{fw:m}, choosing
$c_{l+1}$ to bring the new smooth number to $b_{l+1}$.
Its coefficient in that number is exactly one.

We detail the uniformity in this use of
Proposition~\ref{fw:mchain}. At the hidden step the smooth
remainder acquires
$(b_0-\widetilde b_0)(W/2-\mathsf C_0)$, a bounded source
of coefficient zero. The initial charge comparisons on
a fixed cube change in their logarithms by $O(1)$ per site
there. Normalizing by the strength makes this smaller than
the fixed tolerance. For the conditional hidden law given
$Y$ the extra factor cancels. The output force changes by
a bounded finite-range force. In a band exchange the four
copies of each additional face cancel as in the proof of
Proposition~\ref{fw:mchain}. The difference between log
density and smooth action is unchanged at this step. Thus
Proposition~\avn{pa:start} of \cite{Averaging} gives the starting hypotheses
for that proof, with a bounded initial remainder. The
subsequent source recursion there and \eqref{fw:mdrift}
give bounded $c_{l+1}$ by \eqref{fw:drift}. More precisely
choose a bound larger by two than the sum of the uniform
increment and the classical gauge increment bounds, including
the initial adjustment. Take the floor so the errors depending
on that bound in the smooth recursion are below one. Induction
gives this same bound at every step.

For exchange use the proof of \eqref{fw:ext} with the band
in Section~\ref{ct:positive}. The hidden exchange at the
last descent is that of Proposition~\avn{pa:start} of \cite{Averaging},
with error at distance $d$ bounded by a polynomial in
$\beta$ times $e^{-cd}$ per changed slot. Summing this over
the band costs at most $C k L^4\beta^C e^{-c d/2}$ for a
band about $k$ blocks. At earlier depths multiply distances
by $3$ at each step as in \eqref{fw:ext}. The cap error
$e^{-c b_i^2}$ per site is summable in the volume range.
The extension of $\log(p_i/m_i)$ follows from
Section~\ref{ct:positive}, since the leading minimum is
identical. In particular a change of $k$ links costs $Ck$.
Normalizing at one and taking $k$ equal to the number of
links proves the fixed-grid assertion. For an individual
price use the bound $C b_i$ on the force of the last
positive factor, on partial systems too. At entrance the
force is a conditional mean of the derivative of the joint
log density, bounded by $C\beta$ by Proposition~\avn{pa:start}
there. Change each edited bond along a shortest arc.
The bound on the log price is $C b_i|\Lambda_i|$.

For the initial prices use the restricted positive ratio in
Section~\ref{ct:prices} also at the hidden step. The two
scalar hypotheses there now follow from (P1) and exchange.
Lemma~\ref{ct:normalized} gives the integral bound. For an
older insertion at age at least $r_0$ use (P2) conditional
on the output at that age. The conditional estimate of
Lemma~\ref{ct:shrink} for ordinary descents uses precisely
these scalar estimates and (B),(S),(D), hence applies here.
For the final hidden descent use Lemma~\avn{pa:hidden} of \cite{Averaging}
to place the slots throughout the four inner radii of
that proof inside the fixed tolerance balls with error
$C(1+H)^4e^{-c\beta}$, $H=\lceil A\log\beta\rceil$.
Here the completion is taken in the chart of
Lemma~\ref{rd:min}. With the other slots held fixed the
negative log on the inner two radii is $\beta\Phi$ plus
the normalizers after subtraction of their minima and the
Haar factors. Their first two derivatives are bounded by
the normalized pin estimates in Proposition~\avn{pa:start} there.
The Hessian is at least $c\beta$ and has fixed range.
At the centre the force is bounded except within fixed
range of the boundary where it is $O(\beta)$.
For $w_i=e^{-\sigma d(i,0)}$ and slot displacement $u$,
conjugation by $w^{1/2}$ changes the Hessian by at most
$C\sigma\beta$. Hence the tilted cost
$J_\delta=J-\delta\beta\sum w_i|u_i|^2$ satisfies
\[
 \sum_i w_i u_i\cdot\partial_i J_\delta
    \ge c'\beta\sum_i w_i|u_i|^2-C
\]
for small fixed $\sigma,\delta\ge0$ with $\sigma>0$
and large $A$. This uses
$\beta\sum_{\rm boundary}w_i\le C$ and Young's inequality.
The outward flux of $(w_i u_i)$ on the product of balls
is nonnegative. Integration by parts bounds the mean of
$\beta\sum w_i|u_i|^2$ by $C$ under every such tilt.
Integrating in $\delta$ gives the probability
$C e^{-c\beta^{1/24}}$ for $|u_0|>\beta^{-1/2+1/48}$.
The fixed-depth Lipschitz bound on the centres propagates
the preceding deviations with a constant depending on the
length. A union bound over the slots of a block proves
the shrinking test of Lemma~\ref{ct:input}, since $1/48<1/32$.
This argument needs no power of an old price at short age.
\end{proof}

\begin{lemma}\label{rd:cut}
Under the regular hypotheses above, the retained integrations,
free laws and entrances of Lemma~\ref{cm:step}(c) hold in the
volume range of Section~\ref{rd:start}.
\end{lemma}
\begin{proof}
For the free links, the initial Schur Hessian on transverse
potentials is comparable to the curl Hessian as proved before
Lemma~\ref{cm:derivative}. The Hessian is analytic in a
common momentum strip by Lemma~\ref{rd:min}. Its quadratic
part is the curl form with coefficient one by gauge invariance,
reflections, permutations and \eqref{cm:kin}. Thus the
hypotheses of Lemma~\avn{ind:free} of \cite{Averaging} for the free recursion
are those verified in Proposition~\avn{pa:start} of \cite{Averaging}. The spin strip,
principal pole and mean bounds are Lemma~\ref{rd:periods}.
The $L^1$ bound on the inverse spin symbol follows by
integrating $C/|p|$ in four dimensions. These are the
inputs to Lemma~\ref{mk:flat}, including the Gram bound
for the conditional covariance by subtracting the two
mean rows. For the asymptotics used there the remainder
after removal of the homogeneous continuum term has
derivatives of order $k$ bounded by $C_k |p|^{1-k}$ for
the curl covariance and $C_k |p|^{-k}$ for the inverse
spin symbol. This follows by Taylor expansion of the direct
symbols, inversion on the transverse subspace and
differentiation on dyadic annuli. On an annulus of radius
$u$ a difference of order $k$ supplies $u^k$. Fourier
integration by parts $M$ times gives respectively
$C_M u^{5+k}(1+uN)^{-M}$ and
$C_M u^{4+k}(1+uN)^{-M}$. Sum for $M>5+k$.
For Lemma~\ref{mk:jets} the downward polynomial correction
uses only the principal differential operators and bounded
higher jets. The source pullbacks are unchanged because
all visible means use the same ternary pins. In particular
use precisely the affine sources \eqref{mk:sources}.
This proves the free assertions for the new starts.

For the ordinary retained steps, apply the proof of
Theorem~\ref{ct:conclusion}. Its regular input is specified
at the start of Section~\ref{ct:jets}. Lemma~\ref{rd:positive}
gives (i) there, Lemmas~\ref{rd:min}, \ref{rd:periods} and
the regular bounds give (ii),(iii) by the Taylor and
elementary inverse arguments of Lemma~\ref{ct:input}.
The unmarked induction in Lemma~\ref{ct:gas} also needs
starting lengths below the old face age. We give the
calculation for the hidden integral alone and for that
integral followed by any of the fixed short lengths.
Keep the entire joint law down to the original links in
each such calculation.

Append the hidden cell trees to the raw Haar coordinates.
The extra integral is of bounded multiplicity per bottom
site. Its quadratic factor can be put last in the descending
triangular change of Lemma~\ref{ct:hessian}. Indeed for a
visible displacement $u$ and hidden displacement $v$ the
second variation splits into
\[
 (\beta/b)(v-d_Yu)^{\mathsf T}H(v-d_Yu)
               +u^{\mathsf T}\mathsf C_0''u .
\]
This is completion of the square by \eqref{rd:moving}.
At fixed short length both factors and their inverses
have bounded exponential rows and columns in their
respective slot spaces. For the scaled comparison
\eqref{ct:station}, the hidden stationary displacement
in the copy gauge vanishes on flat data. Its derivative
rows are exponential by \eqref{rd:moving}. In the anchor
frame its linear part on links within distance $m$ costs
at most $C(1+m)$ times the maximum chord there, by summing
faces along the coordinate paths. In the outer shells use
the same tree cutoff as in Lemma~\ref{ct:class}, summing
$C(1+m)^C e^{-c m}$ times the local face bound until the
frame leaves the small chart. Beyond the cut this sum
with the face factor replaced by one is bounded by the
same estimate at a smaller rate, since the scaled size
at the anchor dominates $\sqrt b$ times the cutoff threshold
times $e^{-\mu_1 m}$ up to a polynomial. Take $\mu_1$
smaller than the row rate. This proves the additional
scaled estimate on composing with \eqref{ct:station}.
At bounded scaled data Taylor's formula then gives the
linear stationary reading.

On the product chart of \eqref{ct:chart} all hidden tests
are idle. The stationary value of $(1-t)l$ is a scalar
reference, the change is $O_r(b^{-7/16})$ per site, and
the same estimate applies to the spin matrix relative to
its stationary reading by Lemma~\ref{cm:local}. For the
joint scalar log the constant and first derivatives of
the leading cost after subtraction at its minimum are
zero. The quadratic is cancelled by the product Gaussian.
The cubic costs $C_r b^{-1/2}T^3$ per site, $T=b^{1/16}$,
by the third derivative row sums. The changes of the other
normalizations cost $C_r b^{-1/2}T$ after removing their
scalar values. This is the small incident estimate of
\eqref{ct:incident}. Take the truncations in
Lemma~\ref{ct:input} with the hidden factor included.
Keep each discarded walk with its full read. For the initial
overlap series one must group fixed powers as in
Proposition~\ref{mk:initial}. A ball of radius $l$ in four
dimensions can meet order $(l/L)^4$ blocks. A connected
walk through fixed balls uses only $C(1+l/L)$, by splitting
it at lengths $L/4$. Lemma~\ref{cm:local} gives such
presentations also for the logarithm and polar factor.
Consequently all tails crossing a fixed fraction of $L$
have the incident estimate there by increasing $C_L$.
There is no replacement of the free symbol by a polynomial
in the exact density.

On failed blocks or restorations use the full positive
weight \eqref{cm:links} in numerator and denominator of
\eqref{ct:likelihood}, with no old price product. The
bounded initial Wilson adjustment belongs to $U$ there.
The changed short spin and log-body terms have absolute
cost at most $\exp(C_r L^4(n+f))$ since each must visit a
changed read, and the row sums per changed site are bounded.
This includes changes of independent filling variables.
Sample them once in a joint term. Far changes retain their
walk. The crossing normalizers in the positive density
remain in the likelihood, so no determinant over a failed
region is estimated by a small-field series. The proof
of Lemma~\ref{ct:charge} now uses precisely the two scalar
properties and the shrinking estimate just proved, with
$q=0$ in \eqref{ct:charged} in its notation for old blocks.
The calculation of Lemma~\ref{ct:gas} gives
\[
 \sum_{\text{one fixed tag}} e^{u t(S)}
             |B_S|_\kappa
 \le \exp(C_r L^4 n)\prod_{Z\ {\rm in\ tag}}g_Z
\]
in the majorant convention of that lemma. When there is
no visible step, the external spin variables are unchanged
apart from the initial scalar normalization. No inverse on
these variables is required. This proves the initial
empty-group bound. The remaining induction with a fixed
length above the old age and the changes of length are
exactly Lemmas~\ref{ct:canonical}, \ref{ct:gas} and
\ref{ct:slots}. The latter uses the ordinary law on the
product chart and the lower covariance bound on the
independent slots. The additional triangular factor above
has that bound. All changes of exterior use the free band
of Lemma~\ref{rd:positive}.

\paragraph{Ordered insertions.}
Attach a square-zero letter to each labelled column. Apply
the operators to each draw of the density in their given
order before integrating any of the draws. For derivatives
of a Bernoulli law give the two integrals with that choice
fixed their opposite signs. Do not divide by either
probability. The logarithm \eqref{ct:log} gives the
connected insertions and exponentiation gives the partition
formula by Lemma~\ref{ct:canonical}. In particular a
derivative acting on a coefficient of a later operator is
kept in the joint calculation.

Here are the bounds needed to retain these insertions.
At fixed count and degree, expansion by the product rule
on the passing chart gives a sum of terms with a bounded
number of differentiated factors per place. The derivatives
of the spin kernels and $l$ have summable walks by
Lemma~\ref{cm:local}. If a spin derivative acts on the
density it fixes one end of such a row. For a link
divergence the incident choices are idle on the enlarged
cutoff of Section~\ref{cm:path}. Thus only derivatives of
smooth words at the chosen link occur, including in the
varied density. The scaled first link derivative of a pin
cost or plaquette action is bounded by a fixed sum of
scaled discrepancies and chords. Indeed the first
derivative of a squared distance vanishes at coincidence,
and after subtracting a crossing minimum the first
derivative is the difference of two derivatives at the
actual and minimizing crossing. In the smooth chart the
latter difference is bounded by the distance to that
crossing times a bounded mixed Hessian. The normalized
log factors after subtraction of minima have bounded
derivatives. A cost with $k\ge2$ scaled derivatives has
bound $C_k b^{1-k/2}$. The same estimates apply with
a parameter derivative at fixed links, since the first
interval varies the coefficients of the two normalized
logs. For $J_z$ itself subtract the field independent
normalizations. The undifferentiated costs are bounded by
a constant times one plus squares of the scaled sizes.
For the terms from $(1-t)l$ and $\dot D_t$ use the
diagonal shares and the rooted products in
Lemma~\ref{cm:derivative}. For a cutoff derivative use
boundedness on the transition region. The free subtraction
coefficients and their parameter derivatives are bounded
by the integrable symbol estimates before that lemma.
On a switching interval the two fixed readings agree
unless a local test fails, by the witness in
Section~\ref{cm:path}. This treats $J_z$ also in products.

More explicitly a scaled discrepancy at distance $m$ from
a place $x$ on the short chart has every fixed moment
bounded in root mean power by
$C_r e^{C\mu_1 m}(1+\mathsf x_x)$.
For the deterministic part use the scaled centre estimate
above, summing its derivative rows against the exponentially
weighted chords. For the random part use the bounded rows
of the factor and the individual Gaussian moments.
Take $\mu_1$ sufficiently small for the fixed product
degrees. H\"older's inequality and summation of the walks
then give $\prod_x C_r(1+\mathsf x_x)^{g_x}$, with separate
exponents at repeated places. For agreement use the
difference of the two scaled centres and the same noises.
A difference through a kernel has to reach the boundary
by Lemma~\ref{cm:local}. A derivative on a local stencil
costs at most a fixed polynomial in the sizes just bounded.
This gives $C_r(2+\max\mathsf x_x)^K e^{-cR}$ times the
growth bound for agreement to $R$. The leg test is the
walk tail. Increase the logarithmic delay in
\eqref{e:mark-quiet} to absorb the polynomial.

Off the passing chart or in a restored region a fixed
product costs at worst $C_r b^{C_m}$ times the summable
walk bound. For the link normalizers this follows by
differentiating the integral of the original pin, bounding
each derivative by a power of $\beta$ times that same
integral on the compact group. Do this before taking
powers of the normalizer. This bound is absorbed by
$\exp(C_r L^4 n)$ at a nonempty tag or by the failure
exponential in \eqref{ct:charged}. In a chart test
difference use the Gaussian tail of Lemma~\ref{ct:insert}.
A differentiated choice with zero probability is estimated
on its fixed draw using the same witness. Thus the proof of
Lemma~\ref{ct:gas} applies with these finitely many rooted
factors. In the regular term of zero added length the
correction to the product-chart cumulant has a power gain
$b^{-\zeta}$ by that lemma. In this application the roots
are bounded stencils with exponentially summable walks.
One may first retain the part of each walk up to a small
fixed fraction of $L$ and sum longer walks with their full
length. The latter cost an arbitrarily high inverse power
by increasing $C_L$. No shrinkage of a visible spin letter
is needed at this entrance since there are only boundedly
many such letters.

For the join estimate truncate each rooted reading on the
independent chart to radius $R$ by cutting its walks and
factor rows. The $L^m$ error for a fixed number $m$ of
places is $C_r e^{-cR}$ times growth, by the preceding
moment argument. For two groups of places separated by
more than $3R$ the truncated cumulant across the split
is zero by independence. A longest edge of a shortest
joining tree gives such a split with $R$ at least a fixed
fraction of the tree length up to rounding. Indeed a
shorter cross edge would shorten the tree. This proves
exponential decay for the chart cumulant. For lengths
through $C_m L$ the power gain on the correction supplies
the same estimate at a smaller rate. For larger lengths
use the paid supports of Lemma~\ref{ct:gas} as in
Lemma~\ref{mk:book}. These estimates prove the two
core tests and \eqref{e:mark-rough}, including the
reserves for restriction. For common balls larger than
$C_*L$ use the first missed read as in
Lemma~\ref{mk:period}. On smaller balls the preceding
agreement argument uses the same draws, with the power
gain covering all errors through $C_*L$. Taking the smaller
of the agreement and size errors, or their geometric mean,
leaves a positive rate for the restricted core tests.
This is the entrance form of \eqref{mk:comm}.

On fixed balls at bounded scaled sizes, the product-chart
readings tend to the Gaussian readings by Taylor expansion,
with the same polynomial majorants. First truncate the
walks and then use the moment and agreement bounds to
remove the truncations. Polynomial background derivatives
of the free test are justified as in Lemma~\ref{mk:read}
by differentiating the translated finite Gaussian density.
The conditional link mean and covariance are those of
the completed square displayed above. Applying the
outer visible derivative to this integral gives the
Schur precision in the equation row. The spin noise
subtraction and the physical rows follow from
Lemma~\ref{pt:jets}. For the parameter row the quadratic
mean is the value at $d$ plus a constant. Its sum has
coefficient $-q^4\beta\chi'(t)/(2b)$ by
\eqref{rd:moving} and Lemma~\ref{cm:derivative}.
All effective switches have zero regular row in the
limit. A divergence on the left integrates to zero
against disjoint physical operators by integration by
parts on the entire varied density. For a commutation
with a distant rooted kernel only walks reaching that
support enter, of cost $C e^{-ct}$ at distance $t$.

At the fine endpoint use Proposition~\ref{cm:ends} before
the scalar rescaling. The pullback of a bounded physical
stencil uses the original fine filling draws and the
finitely many incident plain pins. At quiet fine links
the pin modes are within $C$ times the local chord bound
of the straight words by the smooth mean equation.
Displacements from those modes multiplied by $\sqrt\beta$
have bounded moments, by the positive quadratic lower
bound in the normal chart and the fixed excess off it
in Lemma~\avn{pa:kin} of \cite{Averaging}. The remaining scaled coarse
plaquettes are bounded by a finite sum of these variables
and scaled fine chords, by concatenating the straight
words. Thus the same growth tests apply. At failed fine
tests the polynomial bound is absorbed in the initial
tag estimate of Proposition~\ref{mk:initial}. In
taking mixed differences on its walks, retain each
incident draw in the same factor as the stencil.
A walk of length $m$ encounters at most $1+C m/L$
separated clusters up to fixed margins, so the factor
$3^{1+C m/L}$ from the differences fits a decreased
exponential rate. This is exactly the tag calculation
in Section~\ref{ct:cover}. It proves the product and
period assertions also on the fine side.

Finally the scalar kernels have no spin arguments. The
average over complete fibres, frames and independent
cell choices commutes with the finite symmetries by
Section~\ref{pt:colour} and Proposition~\ref{cm:ends}.
After $q\mid 3^i$ each visible unit translation comes
from a mesh translation, also on the hidden grid.
The averaged law therefore has the claimed translations
in local frames. Neither a change of row cap nor of
growth changes the coefficient of a labelled monomial
in \eqref{ct:log}. This proves the common representative
assertion as in Lemma~\ref{ct:canonical}.
\end{proof}

\subsection{The choices and the conclusion}\label{rd:conclusion}

\begin{proof}[Proof of Lemma~\ref{cm:step}]
Use the order of Section~\ref{re:order}. First fix the widths, group
data, smooth orders and rates, truncation constant and working rates.
Choose elementary lengths for \eqref{rd:tri}, then the leg radius
also large for Lemma~\ref{L:sc-chiral} and the finite spin
integrations, the derivative multipliers, the original mesh, the
domains and the comparison mesh with the stated margins. Fix the
positive constants of Proposition~\ref{fw:mchain}, the density
block constant and the connected rates before the final choice of
$p$ in \eqref{re:ratio}. Take the density error bounds in the order
following \eqref{rd:payments}. Fix the positive decay exponents
for the prices and Lemma~\ref{cm:response} here, before the marked
packet. For the latter use the order preceding
Lemma~\ref{ct:input}, fixing the counts, caps and growths,
the losses and rates, then the large packet ratio, and
finally increasing the side and strength floors.

Lemma~\ref{rd:local} holds by Proposition~\ref{re:statement}.
The iteration in Section~\ref{rd:iteration} gives \eqref{fw:regb}
with the full exponential classical kernels subtracted, the
$O(b_i^{-3})$ bounds on the two moments by \eqref{rd:zero} and
the contact bound by \eqref{rd:contact}.
Equations \eqref{rd:eps} and \eqref{rd:amplog} give the
required period and continuity estimates. This proves (a).
Equation \eqref{rd:exp}, the bounds on the payments and
Lemma~\ref{rd:formal} give (b), with \eqref{rd:dot} and
\eqref{rd:earlyamp} proved in Section~\ref{rd:amplitude}.
Lemmas~\ref{rd:positive} and~\ref{rd:cut} give (c).

For precision about grids, require
$|\Lambda_i|\le e^{C_T b_i}$ on the integrations.
At fixed terminal sides and growing strength this is
automatic. For shapes in the finite families at unit
$u_i$, the logarithm of the site count is at most
$4\log(1/u_i)+C$. The clock gives
$b_i=s_G\log(1/u_i)+O(1+\log(2+\log(1/u_i)))$ at
small units after matching. Since $C_T s_G>4$, one
can choose the terminal units sufficiently small for
these families. At the preliminary barrier the terminal
test sides $n,3n$ are fixed before the lower barrier,
which can be increased to cover them. The moving cubes
at their indicated stops have bounded site counts by
Proposition~\ref{pt:last}. Take their strength threshold
accordingly. In every case the earlier grids fit by
\eqref{cm:age}, since the log site count increases by
$\log81$ per age and $C_T\delta_G/2>\log81$.
These choices affect the use of the terminal estimates
only. The local constants are independent of the upper
bound on the last grid.
\end{proof}

\section{Locality of the comparison remainder}\label{re:start}

Use the adjoint of a compact connected simply connected simple
group and the metric of Section~\ref{pt:section}. All the
constants below are uniform in the admissible volume of
Section~\ref{rd:start}, either parity, signs, lattice, level,
origins, path parameters and the exterior in every allowed
system. A local comparison of two tori uses frames on their
common lift. Auxiliary repairs of arguments may be fixed
arbitrarily. The draws in a density are integrated jointly.

\begin{proposition}\label{re:statement}
Lemma~\ref{rd:local} holds for the ordinary densities and for
every parameter of the path of Section~\ref{cm:path}.
\end{proposition}

The proof occupies this section. It ends after
Lemma~\ref{re:model}.

\subsection{The auxiliary solvers}\label{re:switch}

\begin{lemma}\label{re:solver}
The auxiliary solvers can have smooth probability densities
in the free interior links relative to product Haar measure,
with bounded derivatives of every fixed order in the boundary
links. Their supports, including the supports of the derivatives,
satisfy the extension bounds with enlarged group constants.
\end{lemma}
\begin{proof}
Proceed in dimensions two, three and four. Use the extension
in the proof of Lemma~\avn{lem:fil-mesh} of \cite{Averaging} as in
Section~\ref{cm:path}. The boundary data obey closed bounds
on face chords and on the existence of frames with link
distances at most $C/q$ on the boundary cells. These sets
are compact by projection. For each such boundary take one
extension. Give the bounds for the new cell slack, for example
by doubling the positive constants in $C/q$ and $C/q^2$.
Keeping the same frame, the enlarged bounds persist on the
product of small open neighbourhoods of the boundary and of
the new links. Take a finite subcover in the boundary, a
smooth partition of unity subordinate to it on a neighbourhood
of the compact set, and for each member a smooth probability
density supported inside the corresponding interior
neighbourhood. Use the partition as mixing weights. Average
over the gauges, cell symmetries and colour involution,
transforming both arguments. The bounds concern the existence
of frames and are invariant. Compactness gives the derivative
bounds at fixed $q$. The enlarged constants for one dimension
are used in choosing the next. This only requires the original
choice of a sufficiently large mesh after the finitely many
extension constants.
\end{proof}

We verify the junctions of the switching intervals. When the edges
have been restored every kept cell has the
original links of $Y$, since a cube with a second choice
was marked. After the release the kept cubes are exactly those
that pass the original test. In the last three intervals the
solvers change in increasing dimension, so every
original solver gets its original boundary bounds. The
final law is precisely the original filling. The two sides
of each junction agree. Every effective Bernoulli variation
has the witness in Section~\ref{cm:path}, and the last
three intervals require a cube that fails the original test. On
the regular chart all switches are idle. In particular
the free rows do not depend on the switching parameters. On the
regular domain of $Y$ the visible links enter the filling
through the links copied from $Y$, the smooth choice probabilities
and the auxiliary densities. Take the free interior links of the
auxiliary cells as integration variables, and fix the fine links, their
filling and the discrete choices. Then a word $S_e$ is fixed, and the
links $V_e=Y_e$, the restored edges and the links of released cubes are
the identity map on their bonds.

\subsection{Order of choices and the stationary changes}\label{re:order}

Here and below the smaller domains in Section~\ref{rd:remainder}
have the following margins. Use an upper bound on $K$ small
compared with the regular radius of the positive theory as in
Lemma~\ref{ct:shrink}. Use $\widehat K$ for the descending
domains, with the slack for folds of Section~\ref{fw:norms}.
The stationary images, their sufficiently small slot
neighbourhoods and the folds used on them lie in the interior
domains of the bounds applied to them. To see that the choices
can be simultaneous, the zero-noise step contracts
$\widehat K$ by $\vartheta+O(\widehat K)$, by
Lemma~\ref{fw:centre} and Proposition~\avn{ind:stat} of \cite{Averaging}.
A reflection costs at most the fixed comparison factor
between $K$ and $\widehat K$. Use the larger classical
domains for folds, take the regular radius small for the
original tests and then choose the comparison mesh and threshold
so its repairs lie in a quarter of the regular radius. At
the bottom of a sufficiently long packet the bound is below
$v_{\rm a}/4$ in the notation of Section~\ref{mk:sec}. Bounded
initial lengths from the bare integral only require the original
tests to be idle on the chart. This follows also for the hidden
minimum from Lemma~\ref{rd:min}. No test on the output at
$v_{\rm a}$ is imposed when estimating its regular logarithm.

We specify the constants for the localization. Numerical
exponents below are chosen with slack. Put $P=1000$ and
$k_*=10^6$. In top units use
\[
 J=\lceil A\log b\rceil,\qquad
 L=L_j^{\rm f}=\lceil C_{\rm f}\log b_j\rceil .
\]
At a trial output use the trial strength, or the predicted
strength if the trial has only a prescribed rescaling.
Neighbouring strengths in these formulas are comparable with
ratio tending to one. One may fix the blocks using the entering
strength and transfer to the indicated scale as described
below. At entrance the expansion uses the strength in
\eqref{cm:kin}, comparable to $\beta$.

Choose the group data, widths and the finite orders of the
smooth estimates first. Take the classical and free rates
of Lemmas~\ref{rd:periods}, \ref{ct:hessian} and the smooth
coefficient rates of Lemma~\ref{rd:formal} with room for
derivatives and agreement. We can use orders through $26$,
taking the finitely many higher orders required in that lemma
first. All estimates for smooth expressions below use some
fixed smaller rate $a>0$. For the microscopic spin terms
include the walk rates of Lemma~\ref{cm:local} and
Proposition~\ref{mk:initial}. Mesh neighbourhoods of fixed
size can be counted in the margins at the strength floor.

For precision about this uniform choice of rates, a derivative
of an inverse inserts $-H^{-1}(\partial H)H^{-1}$.
The same statement under a resolvent contour applies to an
inverse square root. The spectral bounds in Lemmas~\ref{fw:spin}
and~\ref{ct:hessian} hold on the small charts here by
Lemma~\ref{rd:periods}, using the pin on the principal alias
near zero and the free gap off zero. Conjugation by
$\exp(\sigma d(\cdot,x))$ with small $\sigma$ gives the
resolvent bounds of Lemma~\ref{ct:hessian} also for the
strictly accretive spin pivots. In any differentiated product
the distance along a path to an argument is bounded by the
sum of the factor distances in top units plus bounded cell
margins. Each step at depth $l$ costs $3^{-l}$ times its
own distances. Distribute the weight along the path, sum
the remaining indices from the leaves, and use the largest
of the finitely many marked distances. For agreement of a
product, a changed factor either lies beyond half the common
radius or has that much agreement radius left. Changes of
its arguments on the inside use one spare derivative and
the same convolution. For inverses use the resolvent identity
on a common inner box with the two row tails on its boundary,
as in Lemma~\ref{ct:hessian}. Expanding the products along
all the levels before this split loses a fixed factor in
the rate, independently of the number of levels. The
prefactors may depend on that number. These arguments apply
also to products starting at the hidden minimum by
\eqref{rd:moving}. Agreement of smooth derivatives can
equivalently be obtained by (\avn{ind:interp}) of \cite{Averaging} with extra
orders on the larger domain.

Choose $A$ large enough that all smooth truncations below
within $J$, including at fixed fractions of $J$, have errors
$O_p(b^{-10P})$ at a smaller rate. Only a fixed number of
successive truncations is needed. Fix a geometric constant
$C_0$ so that any connected product of at most $k_*$ short
reads below has radius at most $C_0J$, also after rooting
at any leg. For instance one may take $10^5(k_*+1)$ for
reads of radius $100J$. Choose the agreement rate $\lambda$
and the derivative rate $\nu$ in $\|\cdot\|_{\rm r}$
so small, in this order, that
\begin{equation}\label{re:bill}
 100 C_0 A\lambda<1/100,\qquad
 \nu<\lambda/100 .
\end{equation}
Use a stronger agreement rate for values than for the two
differentiated agreements. We use (\avn{ind:normR}) of \cite{Averaging} and
\eqref{fw:core} with the extra orders of
Section~\ref{rd:subtraction}. For the incoming scalar, the
value and the first two orders on the inner domains follow
from Lemma~\avn{ind:taylorS} of \cite{Averaging}, with its interpolation proof
on the smaller domains. The field-independent values at one
are kept separately.

Choose elementary lengths $s_0$ through $2s_0-1$ sufficiently
large for the diagonal estimates of \eqref{rd:tri} at these
rates, then $\kappa$ large for the internal contractions,
then the derivative multipliers, the original mesh and
thresholds, and the domains and comparison thresholds above.
Use strict inequalities for the elementary estimates.
Choose the positive constants of Lemma~\ref{rd:positive}
and Section~\ref{ct:positive} and then $C_{\rm f}$ large
for the bands in Lemmas~\ref{ct:charge} and~\ref{ct:shrink},
with $L>10^4 C_0J$. Use the smaller scale of
\eqref{fw:ext} inside these bands. The constant in the
one-step radius $H$ of Lemma~\ref{ct:shrink} is independent
of packet length, since the enlargements sum geometrically.

Use $u=8\omega>0$ for the connected rate. In the two tree
sums reserve a rate $v$ which exceeds $u$ by a sufficiently
large fixed geometric factor. Take $v C_{\rm f}$ so small
that the charge $e^{v L k}$ for the bounded number $k$
of blocks covering a short read, with all the fixed
enlargements below, is at most $b^{1/100}$. The same
choices apply to the unmarked tags, with rate $u$.
Take $p$ sufficiently large that for $r=3^{p-1}$
\begin{equation}\label{re:ratio}
 p-1\ge r_0,\qquad L_h^{\rm f}/r<J/1000,\qquad
 c_1urJ>20P\log b,\qquad c_1ur>10v .
\end{equation}
Here $c_1$ is any sufficiently small absolute constant for
the walk conversions in Section~\ref{ct:reads}, including
the margins and the divisions below. Require also the
bottom margin at $v_{\rm a}$ and the lengths for
\eqref{rd:tri}. The inequalities then apply to both packet
lengths. Finally choose the component bounds of
Section~\ref{rd:iteration}, $K$, the side floor and the
strength floor. In particular the last floor may depend
on $K$. The constants denoted by $C_p$ below may depend
on the fixed initial lengths through $k_q+p+1$ and on
the earlier geometric and norm choices, independently of $K$.

Here is why the late increase of $p$ is allowed. At zero
noise the diagonal maps on scalars, pairs and higher terms
are respectively evaluation at the minimum, substitution of
the means, and Gaussian substitution followed by projection
to degrees at least four. They compose exactly, since the
minimum is common and a substitution cannot increase degree.
Zero kinetic number and the joint zero mass and slope
conditions are preserved by the calculations of
\eqref{rd:tri}. Split either length into the elementary
lengths. On zero moments each diagonal therefore has a
product of contractions. For the higher terms the same
argument uses the doubled radius only at the last piece.
Moment terms can be subtracted at the start with cost $C_p$.
For the noisy substitution orders below twelve differ from
the stationary ones by $O_p(b^{-7/16})$ using one spare
derivative and the row bounds, with an $o_p(1)$ bound for
agreement by the inner-ball comparison of Lemma~\ref{rd:shift}.
In order twelve the term with twelve derivatives on the old
coefficient uses a tensor power of the section differential.
Modulo gradients this differential composes by covariance.
The gauge identity of Section~\avn{sec:indK} of \cite{Averaging} replaces any
discarded gradient by lower derivatives, including rotations
of the legs. Use the same gradient parameters on the displaced
links. The error in the rows is $O_p(b^{-7/16})$ as in
Lemma~\ref{rd:shift}. Hence the coefficient of the old top
derivative is bounded by the product of the elementary
diagonal bounds plus $o_p(1)$, also when that derivative is
evaluated at the displaced point. All lower order terms in
the differentiated substitution can be compared with their
stationary values using order twelve. The agreement seminorm
uses at most two derivatives. This proves the required order
of choices without a smallness requirement on $C_p\rho$.

\subsection{A finite change of variables}\label{re:chart}

Use the raw Haar slots of Section~\ref{ct:jets}. In particular
the old field and all intermediate fields at fixed slots are
independent of the output links. For the link factor use
the triangular $M$ of Lemma~\ref{ct:hessian}, with the hidden
piece of Lemma~\ref{rd:cut} at entrance. The latter piece
uses only the Hessian completion \eqref{rd:moving}. Denote
the stationary raw links by $d$. Use hats for local truncations.
Our reference law uses
\begin{equation}\label{re:map}
 v_i=\exp\big(y(\widehat M\xi)_i\big)\widehat d_i,
 \qquad y=b^{-1/2}.
\end{equation}
Here and in the stationary calculation use $b$ of
\eqref{cm:kin} on an initial hidden string. For powers in
bounds this makes only a fixed change. Take the centre and
the rows by reflection within $J$ and restriction to the
inner quarter as in Lemma~\ref{ct:hessian}. Keep short
circles whole. The block triangular form and its diagonal
blocks can be cut separately. The errors for all derivatives
through thirteen have the bound chosen above by the path
estimates of Section~\ref{re:order}. In particular the
inverse has bounded rows and columns, by the inverse series
about the uncut factor.

For spinors use independent Grassmann variables $\chi_l$
of covariance $C^{-1}$ as in Lemma~\ref{fw:spin}. At the
stationary history and unit rescalings the change from all
integrated spinors to these variables has the form
\[
 \lambda_l=R_l\eta+\sum_{i\ge l}N_{li}\chi_i .
\]
In this formula $R_l$ is a product of successive means and
$N_{li}$ a product up to $i$ followed by the inverse square
root of the pivot with $C$ stripped off. The diagonal
blocks are precisely these square roots of inverses.
This follows by successive translations in
\eqref{fw:lam}. The hidden quadratic already acts on the
visible spinor. With no further step use that spinor itself.
Cut the rows of these \emph{products} as in \eqref{re:map}
and use the resulting triangular change exactly, keeping
its Berezin determinant. For $h$ at the bottom of either
long length we have, in absolute rows including the fixed
frame allowances,
\begin{equation}\label{re:legs}
 2\kappa |\widehat R_h|_{\rm row}
       +\sum_i|\widehat N_{hi}|_{\rm row}<\kappa/2 .
\end{equation}
Indeed an elementary mean costs less than $1/8$ by
\eqref{fw:rows}, the elementary total noise row is bounded
by a fixed constant by Lemma~\ref{fw:spin}, and the geometric
sum is absorbed in the choice of $\kappa$. The cut changes
these bounds by $O_p(b^{-10P})$. The other rows need only
a fixed bound, since the pins and bare spin factors are
quadratic. Derivatives of order $l\le12$ can replace at
most $l$ rows by rows costing $C_p$, with at most
$C_l(1+m)^l$ choices on $m$ legs. The strict reserve in
\eqref{re:legs} absorbs this factor. Integration of an
independent monomial costs at most one by the Pfaffian bound
of Lemma~\ref{fw:spin}.

We give the determinant localization for both changes. Each
diagonal block is the cut of $G(1)$ where $G(t)$ is the
inverse square root of $(1-t)1+tH$ for the corresponding
Hessian or pivot $H$. Constant strength factors may first
be removed. Cut the path including its derivative and cut
$G(t)^{-1}$ separately, obtaining $B(t)$ and $D(t)$.
Then $B(0)=1$ and $B(t)D(t)=1+E(t)$ with $E$ of range
at most $4J$ and row and column costs $O_p(b^{-10P})$,
including differentiated costs. Use
\begin{equation}\label{re:det}
 \log\det B(1)=\int_0^1\sum_{m\ge0}
       \Tr\{D(t)(-E(t))^m B'(t)\}\,dt .
\end{equation}
This follows by inversion and differentiation on the path.
Keep $m=0$ at the diagonal site. A term with $m\ge1$
has a walk through at most $C(m+1)$ blocks, with an
incident sum at most $C_p L^C(1+m)^C(C_p b^{-10P})^m$.
Indeed start at any of the factors meeting the block and
use both row and column sums, counting the possible starts
in that block. This pays the weight $e^{v L k}$ after
decreasing $v$. The uncut logarithm and the $m=0$ term
differ per diagonal site by $O_p(b^{-10P})$ at a smaller
smooth rate by the same product estimate. Use the ordinary
determinant for real slots and its reciprocal for odd slots.
The link determinant is positive by the path. The spin
blocks obey the real symmetry in the proof of Lemma~\ref{fw:pf}, preserved
by taking whole fibres in a row cut. Their determinants
are positive by the same continuation.

In the new variables subtract the standard quadratic of
each noise and take out the stationary output scalar and
pair. In the pair one may use the compact matrix obtained
by setting the noises to zero in the cut stationary
quadratic. The differences from the unit noise form and the
mixed coefficients are $O_p(b^{-10P})$ for the smooth
stationary data, since the uncut change completes the square.
All such differences stay in the exponent. For real slots
use the Haar Jacobian in the logarithm chart and the
dimension factor $y$ for each real coordinate. In particular
neither determinant in \eqref{re:det} replaces a Jacobian
of a failed physical slot.

\subsection{Divisions and common expressions}\label{re:divisions}

We specify the convention for all connected bounds. Average
the representations, after the absolute estimates, over
auxiliary input divisions. For a tag keep its own output
data fixed. For a regular log the sum is independent of
the auxiliary divisions. We give the averaging argument
of Section~\ref{mt:divisions}
since a uniformly translated division with one exceptional
interval need not have the same local law on different
periods.

In an axis of period $N>100l$ and spacing $l$, take $d=2$
or $3$ distinguished intervals of lengths $l+a_i$, with
$a_i$ uniform residues modulo $l$ conditioned on
$\sum a_i=N\bmod l$. Between them distribute the remaining
intervals of length $l$ as evenly as possible. Translate
uniformly and use three times the average for two minus
twice the average for three. The variation is at most five.
For a window of length below $N/10$ this is precisely
uniform translation of the infinite division. Indeed
subtract the infinite mean at every centre. The sum over
each full unaffected ordinary interval vanishes. Assign
to each exceptional interval enough whole ordinary intervals
on both sides to cover the affected centres. These groups
can be disjoint. Each residual sum depends only on one
residue with uniform marginal, and $3\cdot2-2\cdot3=0$.
For $N\le100l$ use ordinary translated divisions of that
circle. Take products in the axes. This argument applies
to an auxiliary repair mesh as well. The original mesh is
kept fixed.

On every grid include straight segments from the anchor
in each direction of length $100(l+d)$ for a window of
diameter $d$ with margins. Thus when the window test fails
a segment witnesses that period. This convention is
independent of the ambient periods. It enlarges the block
count by at most a fixed factor since the window lies on
a connected read. For an old read project
this length by $1/r$. To express averaged connected terms
on any fixed output blocks take all blocks meeting their
enlarged walks, joining consecutive blocks. Each old block
with its margin meets a bounded number of comparable blocks.
The same bound holds in reverse for incidence. Use the
reserve between $v$ and $u$ for these fixed conversions.
On embedded supports one may group by the anchored read
and its translated relative divisions before integrating
the averaging law. Sum the majorants over divisions by
their total variation and then over the supports. This is
a bounded cost per new sum. In the next operation use the
resulting coefficients directly. For a compact term only
the projected short old connected terms can require this
division average. Their old windows pass whenever the
output core cube embeds by \eqref{re:ratio}. Average also
over the finite symmetries in the allowed frames. Gauge
changes rotate the independent noises at their base sites,
preserving the laws and the fibre cuts. These conventions
give the mesh symmetries up to $k_q$ and translations
thereafter.

\subsection{The logarithm with failed tests}\label{re:discard}

We prove a localization estimate before identifying any
coefficients of the stationary expansion. A dot always uses
the pair convention of Section~\ref{rd:remainder}. In a
representation of a derivative freeze the auxiliary divisions,
cut lengths, and auxiliary repairs. One may fix the auxiliary
scales at the strength in question, also in a neighbourhood
of a change of integer part. All identities to be differentiated
are identities of the integrals or their first variations at
that strength.

\begin{lemma}\label{re:localize}
Use the earlier regular decompositions of Lemma~\ref{rd:local}.
At a regular output the body is positive. Up to the entering
constant the negative logarithm is a sum of the extracted
stationary terms of Section~\ref{re:chart}, the first $k_*$
cumulants of a short exponent as in \eqref{rd:cumul} with
$4$ replaced by $k_*$ and without truncating powers of $y$,
and a connected term of norm at most $b^{-20}$. Include the
short determinant terms and the product law normalizations
among the extracted terms. The first two parts have compact
reads. The connected bound holds before subtraction at one,
at radius $2\kappa$, with the derivatives in
Proposition~\ref{re:statement}. The expressions are common on
embedded reads. The short exponent is the regular action in
the cut changes of variables with only the omissions specified
below.
\end{lemma}

\begin{proof}
We first describe the input to the expansion. From the list of
Theorem~\ref{fw:main} the regular information at an earlier end
is \ref{fw:l-reg} with the compact combined cores, the regular
agreement in \ref{fw:l-lift}, and the more precise remainders
in the hypothesis. The classical estimates
\ref{fw:l-cl}, \ref{fw:l-kernel} are those of
Lemma~\ref{rd:periods}. For the positive run use
\ref{fw:l-chain}, \ref{fw:l-ext} and the old face price in
\ref{fw:l-price} as in Lemma~\ref{rd:positive}. Only the
earlier regular bodies enter the proof of that lemma for
the lower likelihood. Indeed the positive kernels through
the proposed output can be completed by the last bounded
Wilson correction in \eqref{fw:m}, taking the predicted
strength if necessary. The last correction cancels at fixed
output. The hypotheses of Proposition~\ref{fw:mchain}
follow from the drift and the bounded adjustment by
\eqref{fw:mdrift}, also at the hidden start as in
Lemma~\ref{rd:positive}. The extension of $\log(p_h/m_h)$
in Section~\ref{ct:positive} uses exactly the cancellation
of the common classical part at $h$. The old regular
corrections there are bounded independently of $K$ once
$K b^{-3}\le1$. At an initial string use the bare positive
weight, including \eqref{cm:links} if present. Thus the
proofs of Lemmas~\ref{ct:shrink}, \ref{ct:insert}
and~\ref{ct:charge} use no conclusion at the new end.
The hidden box calculation used here is the last paragraph
of the proof of Lemma~\ref{rd:positive}.

\paragraph{Short terms.}
For each independent real vector use the standard Gaussian
times a smooth radial factor equal to one through $T/2$ and
zero from $T=b^{1/16}$ on, normalized to mass one. Use scaled
copies of a fixed smooth function between zero and one.
The log of the removed mass factor is $O(e^{-cT^2})$ per
slot, also with a dot. Use $t_b=b^{1/32}$. For a block $x$
let $T_x$ be a product of smooth tests on the raw links,
equal to one through displacement $t_b/\sqrt b$ from
$\widehat d$ and zero beyond twice that distance, in logarithm
coordinates. Use smooth probability densities on Haar slots
supported through $t_b/(2\sqrt b)$ for the dummies.
The inverse row bound ensures that a configuration with all
$T_x$ nonzero belongs to the region of unit tapers.

Project the old connected terms with their collars, including
any witnesses of identifications. Keep a term short if its
projected walk, including margins before the coordinate change,
has length at most $J$. Since a doubled walk costs at most
$C L_h^{\rm f}|U|/r$ in top units, up to a fixed margin, the
other terms have $L_h^{\rm f}|U|\ge c rJ$ and meet at most
$C(1+L_h^{\rm f}|U|/(rL))$ blocks with the new margins. Use
\eqref{re:ratio} and the old weight in \eqref{fw:long}.
Their incident sum with $e^{vLk}$ for $k$ enlarged blocks
is at most $b^{-8P}$, also for the entries with derivatives.
There are at most $C_p L^4$ incident old anchors per block.
The short ones together cost $C_p L^C b^{-7}$ before the
new weights. The order of supremum in this argument is
that of \eqref{fw:long}. A polynomial in the old support
size can be absorbed by a fraction of the old weight.
On the initial integral use the grouped walks of
Proposition~\ref{mk:initial} and Lemma~\ref{cm:local}.
Retain as short those through length $J$, with their bounded
stencil margins. The others have the same $b^{-8P}$ bound
by the choice of $A$. In the scalar hidden factor this
applies to $(1-t)l$. The original link factors themselves
have bounded range. For a regular output the reference
argument is $Y$, even at a block failing the comparison
face test.

Here are details on subtraction inside a compact read.
On the long lengths let $H_h$ be the combined compact action
and let $S_h$ be \eqref{rd:model} cut within $J$ in bottom
units by folding each smooth site expression and restricting
its legs, with whole short circles. Use interior fractions
of $J$ to fold before restricting. In the regular calculation
write
\begin{equation}\label{re:old}
 H_h=S_h+U_h,\qquad
 U_h=F_h+(\mathcal A_h-S_h).
\end{equation}
Scalar values at one are subtracted in both equations.
The smooth difference on the right costs $O_p(b^{-9P})$
in the working rates, including a dot. Indeed the omitted
legs and derivative tuples have exponential tails, and
for the inner tuples use agreement with a spare order
as in Section~\ref{re:order}. The powers of $b$ and the
number of inner tuples fit the unused exponential. A folded
direction of length comparable to $J$ or shorter can simply
be kept whole. For smooth classical scalar terms one can
use their stationary site values, transporting the previous
shares and adding the pin costs as in the proof of
Theorem~\avn{ind:run} of \cite{Averaging}. Higher site orders obey the
proof of Proposition~\avn{ind:transS} of \cite{Averaging}
at zero noise, with $\nu/(2l+2)$ for order $l$, as in
Lemma~\ref{rd:periods}. Equivalently apply the chain rule
to each share. The leading coefficient over ratio $R$ is
$C_l R^{4-2l}+o(1)$, by the gauge identity and the row
bound of Lemma~\ref{fw:centre}. Other terms use lower
site orders and the section derivatives from the total
action. Induction in the order gives the bounds.

We explain a convention that avoids any requirement that
two equivalent site presentations cancel site by site.
In positive degrees root $U_h$ at an entering leg, distributing
over its legs, and use the sum at that leg. It is compact
by the left side of \eqref{re:old}. Its derivatives cost
$C_p(K+1)b^{-3}$ by the right side, since the exponential
distance to the fixed leg sums over old centres. For the
scalar take out its whole stationary value at the cut
centre. For the increment change the raw slots one at a
time from this centre to \eqref{re:map} and telescope.
One difference reads only the union of the old compact
reads meeting that slot, by the left side of \eqref{re:old}.
Each difference through twelve derivatives and with the
explicit old dot costs
\begin{equation}\label{re:smallold}
 C_p(1+L)^C(K+1)b^{-3}.
\end{equation}
For values integrate the force in the changed slot. For
a specified nonempty derivative tuple in the raw links
bound the two derivatives of the sum individually by the
right side, summing the exponential distance from one
specified argument. Only tuples in the indicated union
are needed. Differentiate the maps to the two arguments
after this estimate. Intermediate hybrid configurations
are in the same slot neighbourhood. One may average the
orders by independent continuous priorities, since only
the relative order in each read occurs. The priorities
are averaged in defining the summands. This proves
\eqref{re:smallold} without using order thirteen of $F_h$.
The stationary value itself is a sum of compact reads
by the left side. In estimates it will always be combined
with its first cumulant.

Use the actual short scalar and odd exponents on the reference
chart, with the preceding cuts, and the changes of
Section~\ref{re:chart}. Take out the scalar at the centre
and the stationary classical pair there at unit rescalings.
For the short smooth leading scalar combine the linear
terms at each raw index and the quadratic terms at their
first index. The uncut gradient is zero and the uncut
Hessian in the noises is the identity. Their cut errors
after multiplication by $b$ are $O_p(b^{-8P})$. The
remaining smooth contributions have incident size at most
\begin{equation}\label{re:inc}
 C_p(1+L)^C\big(b^{-1/2}T^3+b^{-1/2}T+b^{-1}
                         +(K+1)b^{-3}\big)
\end{equation}
before block weights. Indeed Taylor's integral remainder
on the leading term uses three displacements and a factor
$b$. Pin offsets are bounded on this fixed packet. Pin
normalizers with the minimum removed have bounded varying
parts by Proposition~\avn{ind:stat} of \cite{Averaging} and the normalized
calculation below. The smooth spin variation uses one
displacement or $z_l-1$. Use \eqref{re:legs} on the other
terms. The same calculation works for the hidden piece by
the triangular square completion and the idle tests in the
proof of Lemma~\ref{rd:cut}. The resulting sum of short
terms in the negative log will be denoted by $W_<$. Each
reads within $100J$ in top units. All estimates in this
paragraph also hold for external derivatives at fixed
noises by differentiating the cancellations before the
bounds. A bound for the zeroth and first derivatives of
a compact scalar increment suffices for \eqref{re:inc}.
On changes to unrestricted slots use the actual compact
sums at the repaired field as in \eqref{ct:raw}, without
using the smooth proxy there. The explicit dot of the
compact scalar change is bounded on the whole changed
set by $C_p L^4(n+|F|)$, where $n$ counts restored blocks
and $F$ denotes failed blocks below. Indeed sum the
agreement bound of $\dot{\mathcal A}_h+\dot F_h$ over
distance from the changed links, using a separate
constant bound at distance zero. This estimate is made
on the difference before taking its absolute value.

\paragraph{The earlier tags and their first variations.}
In the ordinary run we need the strength variation of the
unmarked tags. We derive it here. Use the algebra of
Section~\ref{ct:cover}, and take both entries in the
ordinary run. At each earlier output with a specified tag
$A$ of $n$ blocks we use the bound
\begin{equation}\label{re:tag}
 \sum_S e^{u t(S)}
   \sup\frac{|B_S|_\kappa+|\dot B_S|_\kappa}
                 {\prod_{Z\in A}g_Z}
     \le \exp\{n\log^5 b_i/2\}.
\end{equation}
The supremum uses the given tag positions and ranges over
the remaining data of that support. The denominator is a
positive majorant at the current strength. Neither it nor
any auxiliary comparison law is differentiated. In the
identity for an old member divided by a price, put the
inverse of the same frozen price on both entries. Work
with the density divided by its common incoming constant.
This division cancels from all nonempty coefficients of
\eqref{ct:log}, also in pairs.

At the bare start this estimate follows from the start in
Section~\ref{ct:cover}. An ordinary dot there differentiates
just the scalar restoration ratio and costs $C L^4 n$.
At a hidden start or in a short initial string compute from
the original integral, as in the proof of Lemma~\ref{rd:cut}.
In the induction for tags take a fixed length $p$ above
the old price age and start from the bare integral through
$k_q+p+1$. Thus a subsequent bottom has its earlier regular
bounds. The canonical sum for each tag, including its
variation, is independent of this length by the finite
coefficient identity of Lemma~\ref{ct:canonical}. To prove
\eqref{re:tag} it suffices to use the earlier regular
bounds and the same estimate at the bottom. We give the
simultaneous estimates for the empty and nonempty tags.

Use the decomposition in the proof of Lemma~\ref{ct:gas}
with $F$ the blocks of actual failure. Insert $1-T_x$ on
the actual failure slots and a normalized dummy at each
of their reference slots. On the other blocks insert
$1+(T_x-1)$. For a restoration use the field $V$ of
Section~\ref{ct:cover} for the reference. For the regular
calculation take $V=Y$ and no restorations. Keep the near
scalar changes of \eqref{ct:likelihood} together, with all
the old prices. The far changes just estimated cost at most
$C_p b^{-8P}(n+|F|)$ in the logarithm before expansion.
The old positive degrees change at cost
$\exp(C_p L^4(n+|F|))$ by the row bounds and
\eqref{re:legs}, with distant increments expanded. No such
cost is charged for unchanged blocks. Indeed each changed
read meets an edit, with the bounded filling margin, and
at each incident site the short quadratic and higher
coefficient sums are bounded. On a bare string the changed
spin factors, and the hidden scalar $l$, use the grouped
walk estimates instead.

The bound \eqref{ct:net} applies in this expansion.
Each free box is taken about the relevant
ancestor in the $L/2$ neighbourhood of the changed set.
The exterior success tests start beyond $3L/4$. The
reference denominator of \eqref{ct:ratio} uses the
avoidance estimate before conditioning on any neighbouring
successful slots. Smooth tests have the same estimate by
introducing independent uniforms. The tapers are at most
one in the numerator and one on the passing denominator.
Their normalizations cancel in the ratio. Thus the proof
of Lemma~\ref{ct:charge} gives, before summing old members,
the additional factors
\[
 \exp\{-c b^{1/40}f_1-c' b_h k\}
\]
with decreased constants, where $f_1$ counts failures away
from restorations and $k$ counts the specified old rough
blocks. The hidden initial calculation needs only the first
factor. The second follows by applying the price to the
actual old list, including tags to be varied. The separated
fraction and Cauchy-Schwarz in that proof concern events
only. The insertion estimate of Lemma~\ref{ct:insert}
uses the real scalar terms in \eqref{re:inc}. Powers of
$L$ are absorbed in the small incidence bound.

For each old tag divide by its prices once and apply
\eqref{re:tag}. The second exponential pays for
$\exp(k\log^5 b_h/2)$, including near restorations.
The support sum is the scan of Section~\ref{ct:trees}.
In detail, start a walk at the first uncovered old block,
use its doubled tree to specify the tag and mark a subset
of the vertices. At length $l$ this costs at most
$C^{1+l/L_h^{\rm f}}$. Use a fraction of $ul$ for this
count and the projection estimate of Section~\ref{ct:reads}
for the rest. With a specified long projected tree of $m$
blocks one retains $e^{-c u r Lm}$, which pays its $C^m$
choices and $e^{vLm}$ by \eqref{re:ratio}. Short projections
stay in a fixed enlargement of the failure. The choices
of subsets of the candidate old blocks cost at most
$2^{C_p |F|}$. These estimates take the supremum after
fixing the enlarged supports and before summing them.
They bound even choices incident at a remote block by
starting the doubled walk there. The other short tests near
changes have at most $2^{C(n+|F|)}$ choices. Away from
these changes each selected reference test difference has
a factor $e^{-c_p t_b^2}$ by the disjoint selection in
Lemma~\ref{ct:insert}. This proves the value majorant
\eqref{ct:net}, with no group indices and with
$e^{C_p L^4 n}$ for the restored blocks. It applies as well
when one old member is replaced by its second entry.

\paragraph{Differentiation on a connected part.}
We localize the fixed-slot change of Section~\ref{mt:packet}
to avoid a volume cost for the strength derivative. In one
occurrence of one connected integral let $I$ consist of
\emph{all} reference raw slots used by its reads. Include
passing slots read by any measurable member, all decisions
of the lower repairs, all short changes used in a likelihood
and both arguments of a difference. Include the actual
additional slots of $F$ as independent Haar coordinates.
Let $D$ contain all independent real noise indices used,
including all columns of $\widehat M$ in the rows $I$.
One may enlarge these sets by the supports of the selected
increments. On a union of $m$ enlarged blocks, both sizes
are at most $C_p L^4m$. Put
\[
 B=\widehat M_{I,D},\qquad B^+=B^{\mathsf T}
                      (BB^{\mathsf T})^{-1}.
\]
All singular values on the row space are bounded above
and below by fixed positive constants. This follows by
extension by zero in the full matrix and the inverse bound.
For a varying link or strength write
$w_i=y^{-1}\log(v_i\widehat d_i^{-1})$. Transport the real
variables $z=\xi_D$ by the vector field
\begin{equation}\label{re:hold}
 V(z)=B^+\big(\partial w|_{v}- (\partial B)z\big),
                 \qquad w=Bz .
\end{equation}
Thus the reference links in $I$ are fixed, since $BB^+=1$.
The additional physical variables also stay fixed. This
argument applies separately to each occurrence, including
repetitions in the logarithm.

On the taper support all logarithms have fixed chart slack.
One can extend the vector field by a smooth cutoff outside
a larger such neighbourhood. Its local flow gives the
change of variables by the ordinary change of variables
formula. Equivalently, on smooth factors the derivative is
$\partial+V\cdot\nabla_z$, and on the product density one
adds $\operatorname{div}_z(V\,\cdot\,)$. The same formula
holds with bounded measurable functions of $v_I$ by the
flow, since they are constant on it. In particular $X_h$,
the tests on old rough faces, the repair, the old coefficient
arguments and the frozen prices have no link derivative.
The only ordinary strength derivative there is the explicit
second entry of the old density or member. For the identity
in pairs one can first differentiate the true finite
integral at physical links. Its differentiability follows
from the normalized pins and the finite Grassmann integral
as in Section~\ref{rd:iteration}. Insert the earlier
representations of its two entries at those links. Applying
\eqref{re:hold} to the auxiliary chart is the product rule
for this identity. This requires no pointwise variation of
a chosen splitting as the strength changes.

Here are quantitative bounds for this argument. At fixed
$z$, external derivatives of $B,B^+$ through thirteen cost
$C_p(1+|D|)^C$ by the inverse identity. In $w$ at fixed
$v$ each derivative of the chart costs at most a factor
$C_p b$ by the smooth logarithm, also after $z$ derivatives
at $w=Bz$. Consequently one application of the transport
or density rule costs at most $C_p b^3(1+|D|)^C$ in these
coefficients per derivative, by the product rule. The
Gaussian derivative gives a coordinate, bounded by $T$.
At most thirteen tapers can have a derivative. Bound each
of these by a constant times the untapered Gaussian on
the same ball, keeping its normalization bound. The proof
of Lemma~\ref{ct:insert} still works with these product
laws. Indeed the disjoint tails have the same estimate,
and in the cancellation of Lemma~\ref{ct:charge} the
modified tapers are bounded above by one up to a fixed
factor and the denominator can use the same laws.
A differentiated dummy is bounded by a polynomial times
a normalized smooth enlarged dummy still inside the success
region. A derivative of a failure or of a test difference
requires a slot of size at least $t_b/\sqrt b$. One may
majorize by the hard failure at that threshold in the
numerator of \eqref{ct:ratio}. The test is evaluated in
the same physical variables.

At fixed raw links a top derivative of a positive factor
costs a polynomial times that factor. For the mixed derivative
use Proposition~\avn{ind:K} of \cite{Averaging}. In either branch sum
one strength derivative inserts $\log u$ in $u^b$ and
bounded log derivatives of ordinary pins. On
$-\log u>C$ use $u^b|\log u|\le C'e^{-Cb/2}$ with $C$
large compared with the keep-branch lower exponent.
The other factors and up to twelve output derivatives cost
only fixed powers of $b$ there. On the complement $|\log u|$
is bounded. This proves the same relative estimate for
mixed derivatives by division of positive sums. For
\eqref{cm:links} differentiate the positive integrals
before taking their powers. At the hidden output the
first interval uses the fine links at fixed values and
smooth choice probabilities in $Y$. Along the
switches all original tests on $Y$ pass with slack.
A differentiated local probability can be replaced by
bounded absolute weights on its alternatives. For the
auxiliary densities of Lemma~\ref{re:solver} use bounded
derivatives on the allowed fibres and Haar volume one
on each affected fibre. A derivative in a link that is copied from $Y$
is a link derivative of the kernels at this bond. It marks a factor of a
walk that reaches the bond, and Lemma~\ref{cm:local} keeps the
length bound. Dependence of later draws is
included by keeping their interior links fixed as integration
variables. Only a bounded number of factors per derivative
is affected. At the final solver changes all cells are
kept on this domain. After any visible step the entire
hidden argument is among the fixed raw links.

The unchanged small increments, if differentiated at fixed
physical slots, can lose their small factor. At most thirteen
of them do so. Their derivatives use only the old jets,
the map and the explicit Gaussian costs. A far old term
keeps its weight by the old derivative bounds. A far
microscopic walk retains its length with marked factors by
Lemma~\ref{cm:local}. For the ordinary dot with no link
directions one may also dilate just the $D$ coordinates by
the square root of the strength ratio. This keeps all
raw readings fixed and costs a polynomial in $|D|$.
In particular there is no score of the whole lattice.

For use in the sums, a bound for all losses is
$C_p b^{500}(1+L+m)^C$, counting the number of objects
in $m$ with multiplicities. To see the power explicitly,
a derivative on a Gaussian, test, or dummy costs at most
$b^4$ up to constants and dimension polynomials by
\eqref{re:hold} and scaling. The pin estimates cost at
most $b^4$ per derivative, using cumulants of differentiated
costs in each normalized factor. An exposed short action
or its derivative before cancellation costs at most $C_p b^2$
times a polynomial in the read size, including the Gaussian
quadratic. Allow $b^{10}$ per differentiation for exposure,
choice of a marked increment in place of its small bound,
and the scalar and odd product rules. These bounds multiply
over at most thirteen differentiations. Derivatives on
unchanged exponential factors keep their original exponential
times this polynomial. This gives the displayed allowance,
including mixed orders, with room to spare. Link tuples are
summed only in the original reads since the integral in
its independent variables uses no other links. This adds
only $(C_p L^4m)^{12}$. All changes above are on each
finite integral, on compact supports with the indicated
integrable bounds.

\paragraph{The two connected sums.}
Use a parameter $z$, $|z|\le b^{1/100}$, on $W_<$,
after forming the physical likelihood. The unchanged
increments $e^{-z W_{<,i}}-1$ have incident sum below
$b^{-1/8}$ with the enlarged weights by \eqref{re:inc}.
This parameter does not enter the use of the positive
reference law in Lemma~\ref{ct:insert}, which is a bound
on the near likelihood against the product measure.
Expand also the omitted far increments. Keep a factor
$b^{4P}$ on one specified far increment, remote test
difference or far failure. Their bounds still tend to zero
with the enlarged weights. This applies to every failure
or test difference in an empty-tag term, distinguishing
a failure first if present.

Group intersecting reads, then take the exclusion logarithm
with a separate integral for each occurrence, as in
Lemma~\ref{ct:gas}. The factorization there applies because
\eqref{re:map} and the spin changes have finite reads.
Charge a restoration the discount
$e^{-C'_p L^4|Z|}/g_Z$ with $C'_p$ larger than the
constant in \eqref{ct:net} by two. The two rooted bounds
in Lemma~\ref{ct:insert} now apply, retaining a fixed
exponential in the sum of enlarged sizes and counts.
This pays every polynomial in $m$, including the choice of
a distinguished occurrence. Equivalently one can mark up
to thirteen factors in the rooted trees, replacing their
small majorants by the differentiated bounds above and
charging the lost powers to $b^{500}$. Undo the discounts
for a fixed nonempty tag. The resulting bound is at most
$C_p b^{500}(1+L)^C\exp(C'_p L^4 n)\prod g_Z$ with a
possible increase of $C'_p$. This proves \eqref{re:tag}
at large strength and closes its induction.

For the empty tag all distinguished terms cost at most
$C_p(1+L)^C b^{500-4P}$ in the connected norm.
With none distinguished the calculation is exactly the log
of the product expectation of $e^{-zW_<}$. Cauchy's bound
above $k_*$ costs $2C_p(1+L)^C b^{500-k_*/100}$.
The remaining cumulants have radius at most $C_0J$ since
disjoint independent variables give zero. The real symmetry
in the proof of Lemma~\ref{fw:pf} fixes the body of the log series,
by applying it in each copy before contraction. Exponentiation
and the positive stationary normalization give a positive
body. The support conventions for the common expressions
are those of Section~\ref{re:divisions}. This proves the lemma.
\end{proof}

\subsection{The displaced term at the last derivative}\label{re:shift}

For the remaining estimates keep scalar constants at one
as separate sums of shares. A bound on shares means the
bound per anchor, including the value at one, before
subtracting that value. When using the scalar norm after
subtraction include the factor $\rho^{-2}$ in its agreement
test. All constants below can depend on these fixed radii.

\begin{lemma}\label{re:first}
Combine the stationary scalar of $U_h$ in \eqref{re:old}
with its first cumulant in Lemma~\ref{re:localize}.
The result, including the positive degrees of that cumulant,
differs from $\mathcal T^b_{hj}F_h$ by at most
\[
 C_p(1+K)b^{-3-1/4}
\]
in $\|\cdot\|_{\rm r}$ and in scalar shares at one.
The differences of the latter between common periods have
an additional factor $e^{-c n_j}$ on comparison with the
lift. Take the prescribed frozen second entry on
$\mathcal T^b_{hj}F_h$. Every other cumulant containing
$U_h$, and every term containing a projected old connected
term, costs $o_K(1)b^{-3}$ with the same conventions.
\end{lemma}

\begin{proof}
First consider fixed finite reads in the cut chart.
For a product on the real coordinates $D$ of
\eqref{re:hold}, the change from $b$ to $b'$ in the scale
of \eqref{re:map} can be made by replacing
$\xi_D$ by $(b'/b)^{1/2}\xi_D$ in the new integral.
The physical arguments are then fixed. The Gaussian
derivative, before the tapers, is multiplication by
\begin{equation}\label{re:score}
 \frac{\dot b}{2b}\big(\dim_{\R} D-|\xi_D|^2\big).
\end{equation}
Here $\dim_{\R}D$ counts real components. The integral of
the absolute derivative of the normalized tapers is at
most $C_p |D|e^{-cT^2}/b$, since each differentiated
taper is supported beyond $T/2$ before normalization.
The score has first absolute moment at most $C_p |D|/b$.
This is the product-coordinate version of
Lemma~\ref{rd:score}. All external derivatives can be
taken after this dilation. Neither $D$ nor the score
depends on the external links. At fixed initial path
parameters the ordinary classical $d,M$ and stationary
spin changes have no strength variation. In particular if
the twelve derivatives all land on the same entering
vertex, the scale derivative uses only these twelve
derivatives. Explicit $b$ dependence, including any
explicit noise dependence outside the physical arguments,
is differentiated as well.

To make this estimate on one scalar insertion, write its
mean as the stationary scalar and the mean of its
telescoped differences from that value as in
\eqref{re:smallold}. The scale derivative of the stationary
argument is zero. Thus \eqref{re:score} costs
$C_p(1+L)^C (1+K)b^{-4}$ per anchor also for the scalar.
In positive degrees use the first entering leg as anchor.
A choice of a new first output leg for a pair is bounded
by summing the possible anchors in the read. The same
argument in each block of the moment formula
\[
 \langle W_1;\ldots;W_k\rangle_c
   =\sum_{\pi}(-1)^{|\pi|-1}(|\pi|-1)!
      \prod_{D'\in\pi}\Big\langle\prod_{i\in D'}W_i\Big\rangle
\]
uses a separate dilation of the union of the real reads
in that block. A scale derivative on a smooth vertex in
these coordinates costs at most its bound in
\eqref{re:inc} times a constant. Indeed at fixed physical
slots the quadratic cancellation differentiates with both
the factor $b$ and $|\xi|^2$ scaled by the same ratio.
The divided cubic remainder is multiplied by that ratio.
A pin offset has derivative $O_p(b^{-2}+K b^{-3})$
by \eqref{rd:exp} and the packet hypotheses. The normalized
pin estimate is given below.

The number of cumulants under consideration is fixed.
In one with $k\ge2$ the stationary scalar alone has zero
cumulant. Each occurrence of $U_h$ therefore costs
\eqref{re:smallold} with all indicated derivatives.
Every further factor has at least a $b^{-1/4}$ gain by
\eqref{re:inc} at large strength. A short old connected
term costs $C_p(1+L)^C b^{-7}$. At a fixed anchor there
are only polynomially many choices in $L$ for the other
centres and derivative tuples, since a nonzero cumulant
has connected independent reads. Sums over old connected
labels use their incident norm. Leg sums precede the
supremum, with the polynomial losses for choosing a leg
absorbed by \eqref{re:legs}. All read weights, including
agreement, cost less than $b^{1/50}$ by \eqref{re:bill}.
For agreement a compact expression is identical once its
read embeds and matches. Below that distance use twice
the size. For the division average use
Section~\ref{re:divisions}, with the old window divided
by $r$. In particular all these terms are bounded by
$C_{p,K} b^{-3-1/8}$ with a spare exponential for the
value at one. This proves the assertion on mixed terms.

It remains to change the first mean itself. First replace
the smooth taper by the normalized hard cut $|\xi_i|\le T$.
On a finite read the variation distance is at most
$C_p |D| e^{-cT^2}$ by telescoping the product. Use the
same stationary subtraction for the scalar. Next restore
the uncut stationary spin changes. Multilinearity and
\eqref{re:legs} give the cut error times a bounded
geometric sum. For the outgoing pair at a specified first
leg, sum the row tails over possible old anchors. These
tails are bounded by $C_p e^{-a d}$ at distance $d$ from
the projected old read, at a decreased $a>0$. This sums
also after taking the supremum of individual link tuples.
The same argument applies to the explicit second entry.
There is no need to compare the product measures on all
slots of the torus.

We give the estimate for changing the real chart in detail.
A small translation estimate on the last derivative of
$U_h$ would be invalid. Interpolate the cut and uncut rows
linearly, writing $M_s$ for the result, and join corresponding
centres by short geodesics $d_s$, $0\le s\le1$.
The matrices $M_s^{-1}$ have bounded absolute rows and
columns uniformly in $s$ by the inverse series. A velocity
of one raw row $i$ in this interpolation, in left
coordinates, has bound $C_p b^{-9P}$ including up to
twelve external derivatives and one noise derivative,
with exponential sums from $i$ for the differentiated
arguments. Indeed use the cut error on the differentiated
factor in the product rule and $|\xi_i|\le T$ on each
undifferentiated noise. The ordinary rows and derivatives
of the maps have bound $C_p$ with those weights.

For a scalar use the derivative along the interpolation
of the \emph{whole} compact sum. Root it at the slot $i$
of its velocity. For spin terms use first the old leg
representation above. Differentiate in the external links
at fixed noises. Whenever at most twelve old derivatives
occur, one specified old argument or leg sums over all
old centres by \eqref{re:old}. Moreover only old arguments
within $C L_h^{\rm f}$ in bottom units of the changed
read can occur by compactness. Here the map from raw links
to bottom links has a bounded margin in top units, which
is included in this count. Thus the sums at the root cost
at most
\begin{equation}\label{re:velocity}
 C_p(1+L)^C b^{-9P}(1+K)b^{-3}
\end{equation}
before weights. Derivatives of the rows carry the
exponential weights to external links. Taking suprema
before summing external tuples costs only a polynomial in
the radius at each distance, since the number of tuples
of order $l$ through distance $d$ is at most
$C_l(1+d)^{4l}$. One can keep any sufficiently small fixed
fraction of the row rate. Spin labels are summed at fixed
links.

In the term with thirteen old derivatives, commute the
differentiation in the velocity direction to the outside
of the old tensor. Commutators of left derivatives have
order at most twelve and satisfy \eqref{re:velocity}.
The remaining operation is a directional derivative in
raw slot $i$ of an old tensor with twelve specified
arguments. Its action inside the expectation can be
transferred to the density and coefficients. In fact put
$u_i=y(M_s\xi)_i$ and let $J_i$ be the left-trivialized
derivative of the exponential at $u_i$. For a unit vector
$e$ in this slot use the noise vector
\[
 Z=y^{-1}M_s^{-1}\iota_i J_i^{-1}e ,
\]
where $\iota_i$ inserts in slot $i$. It moves just that
raw slot in direction $e$. Its sum of absolute components
is at most $C_p\sqrt b$, as is the sum of their individual
first derivatives in the corresponding coordinates.
The same bounds hold with the supremum inside the sum,
by the column bound and smoothness of $J_i^{-1}$. Integrate
by parts on the product of balls. The Gaussian derivative
costs at most $C_p\sqrt b\,T$. Boundary terms have total
cost at most $C_p\sqrt b(1+T)^C e^{-T^2/2}$ by the same
column sum and the one-slot surface integral. Differentiating
a velocity or any of the twelve row factors in a noise
keeps the cut gain. The tensor left over has order twelve,
so its sum for fixed arguments is bounded by the right
side of \eqref{re:old}. Restrict the tuple to the
neighbourhood of $i$ \emph{before} integration by parts,
since outside that neighbourhood the original derivative
vanishes. The result is bounded by \eqref{re:velocity}
times $C_p b^2$, with the same external weights.
The integration by parts is valid for continuous twelfth
derivatives. For example smooth on the finite collection
of raw coordinates of each compact summand inside the
chart slack, prove the identity and pass to the limit in
the formula with only twelve derivatives. All restrictions
to a read can be made before smoothing. Convergence on
each fixed torus suffices for this identity.

For agreement through order two compare the interpolation
integrands themselves. In a common ball larger than
$10C_0J$, couple the hard-cut noises on the inner half.
At the root the entire old compact read is common.
A change of its arguments or of a row costs $C_p e^{-a'R}$
for agreement radius $R$ by the path comparisons in
Section~\ref{re:order}, including the tails of the
unmatched noise columns. For the changed arguments use
the next old derivative, interpolating small edits inside
the common patch and leaving the exterior fixed. They lie
within the regular slack. In the scalar case use the
local derivative of the compact sum at the velocity
slot, which is common there. Terms rooted at an external
leg first use the row tail if the old read lies outside
the inner half. Combine this estimate with the size
estimate by their geometric mean. On shorter balls use
\eqref{re:bill}. This proves the claimed small error with
agreement, including for scalar shares of the change
at one. The argument applies unchanged to the explicit
old dot. Finally remove $\mathcal A_h-S_h$ by its smooth
cut bound and Lemma~\ref{rd:shift}, or just by the
undifferenced row sums for that smooth insertion. The
uncut spin substitution has the covariance and mean of
\eqref{rd:wick} by successive completion of the square.
Thus the remaining term is exactly the two prescribed
entries of $\mathcal T^b_{hj} F_h$. The only scale
derivative charged on this insertion was \eqref{re:score}
on its cut mean.
\end{proof}

\subsection{The smooth coefficients and the two responses}\label{re:smooth}

\begin{lemma}\label{re:model}
In the first two parts of Lemma~\ref{re:localize} omit
$U_h$ and the old connected terms. Subtract
$\mathcal A_j(\bar b_j)$ and the two linear responses of
\eqref{rd:reference}, with the scalar constants of
Section~\ref{rd:remainder}. The remaining site norm and
the size of its constant per site are bounded by
\begin{equation}\label{re:smoothbound}
 C_p b^{-3}+C_p(1+K)^2 b^{-3-1/8}.
\end{equation}
The constant after subtraction of its lift value has the
same bound times $C_p e^{-c n_j}$. These bounds hold also
in pairs, at radius $2\kappa$.
\end{lemma}

\begin{proof}
We detail the treatment of normalizations. Let $s$ be the
strength in one link or cell integral with cost $f$,
minimum $f_*$ and real slot dimension $d$. On the small
chart used here
\begin{equation}\label{re:pin}
 \log\int e^{-s f(v)}\,dv
   =-s f_*-\tfrac d2\log s+
     h_0+h_1s^{-1}+h_2s^{-2}+h_3s^{-3}+O_p(s^{-4}).
\end{equation}
The remainder has the same order under $s\partial_s$ and
under the finitely many link derivatives used below. To
verify this, take orthonormal exponential coordinates at
the minimum, using the Hessian factor and $s^{-1/2}$
for scaling. The Hessian gap, uniqueness and a fixed
excess outside the chart hold by Proposition~\avn{ind:stat} of \cite{Averaging} and
Lemma~\avn{pa:kin} of \cite{Averaging}, on the interior chart for the
forward and reverse factors. In an internal cell integral
remove the cell tree before applying this assertion.
The crossing minimum depends on the interiors, and its
value is removed before differentiation. With a smooth
physical cutoff, the outside error and all its derivatives
are exponentially small by compactness. In scaled variables
$z$ the cost after removal of its minimum is
\[
 \int_0^1(1-t)f''(t s^{-1/2}H^{-1/2}z)
        [H^{-1/2}z,H^{-1/2}z]\,dt ,
\]
in coordinates at the minimum, with Hessian $H$ there.
It is bounded below by $c|z|^2$ on the support. Taylor
expand the density including the Haar factor in $s^{-1/2}$
through order seven. The derivatives through eight,
including the external derivatives, have a polynomial
majorant times $e^{-c|z|^2}$ by this formula. Apply the
same expansion to its scaled derivative, or differentiate
the Taylor remainder with one more order. Odd coefficients
integrate to zero by $z\mapsto-z$. The leading integral
is bounded away from zero, so taking the log gives
\eqref{re:pin}. In particular for a normalized pin the
derivative of the negative log is $f-f_*+O_p(1/s)$
and its next derivative is $O_p(s^{-2})$. These assertions
include the link derivatives. On the hidden step the
powers outside the normalized integrals multiply these
logarithms. The leading part is exactly the cost with
the moving minima subtracted in Lemma~\ref{rd:min}.

First set $e_l=f_l=0$ in the packet notation. Use $y$
as in \eqref{re:map} and expand the predictions recursively
by \eqref{rd:exp}. In particular
$\bar b_l-b$ is bounded and analytic in $y^2$ near zero
for a fixed ordinary packet. At hidden entrance use
$\bar b_0-b$ for the first visible offset. This convention
retains the full value of \eqref{rd:pin} in the stationary
scalar. In every logarithm of a strength first separate
$\log b$ and expand the remaining logarithm. At fixed
hidden ratios also separate the constant $\log(\beta/b)$.
The normalization of \eqref{CH:K} and the rescaling in
\eqref{fw:scale} are included before expanding.

Subtract the zero, first and second Taylor coefficients
in the raw displacements of the leading action. Keep the
zero coefficient in the extracted action. Drop the residual
linear and quadratic cut errors only in this estimate.
Their bounds and those on the cut stationary odd form
were proved in Lemma~\ref{re:localize}. In any of its
finitely many short moments these errors cost
$C_p (1+L)^C b^{-8P}$, also with the dot, since they
have only fixed negative powers of $y$ and their cancellation
holds identically in the external links. The smooth
remaining leading cost is a sum of terms of the form
\begin{equation}\label{re:cubic}
 \frac y2\int_0^1(1-t)^2
    \Phi'''(t y\widehat M\xi)
           [\widehat M\xi,\widehat M\xi,\widehat M\xi]\,dt
\end{equation}
in raw coordinates at the cut centre. Here $\Phi$ includes
the cut leading action in units of $b$. In particular the
hidden component has multiplier $\beta/b$. The exponent
left for the cumulants starts in degree one in $y$.
The other factors are smooth functions of $y\widehat M\xi$,
of $y^2$ and of the spinors in the stationary substitution,
using \eqref{re:pin} for pin normalizers.

Expand through degree \emph{six} in $y$. This retains a
bounded coefficient at order six before estimating the
Taylor error. For any fixed moment and any external tuple
of length at most twelve its error on the cut reads is
bounded per tuple of centres by
\[
 C_p |y|^7(1+L)^C .
\]
Indeed seven derivatives of \eqref{re:cubic} use at most
ten derivatives of the cost, and adding twelve link
derivatives and one spare order is allowed by the smooth
bounds of Section~\ref{re:order}. In each differentiated
term only a bounded number of rows, variables or their
entries occur, apart from sums over the finite reads.
A bounded-degree polynomial in the real noises has bounded
moments term by term under the even product tapers. In
particular a product of $d$ entries of $\widehat M\xi$
has absolute expectation at most $C_{p,d}$ by the row
bounds and H\"older's inequality. The noises at different
spin degrees use the unit monomial bound. This proves the
error estimate by the integral remainder, also after
$y\partial_y$ by using one more smooth order. On the
ordinary run multiply this derivative by $-\dot b/(2b)$.
Differentiating the tapers costs a polynomial times
$e^{-cT^2}$ on the finite reads. Cut lengths and folding
rules are fixed during the expansion. The dimension terms
with $\log b$ differentiate exactly to their multiples of
$\dot b/b$.

A nonzero cumulant has a connected intersection graph
of its read sets of independent variables. Root at a
centre, or at the first leg for a pair. The count of
remaining centres in the read, the link tuple count and
the number of origins per site are bounded by a polynomial
in $1+L$ for fixed $p,k_*$. By \eqref{re:bill} even
the agreement bound for these Taylor errors is
$O_p(b^{-3-1/4})$ with room for a further small exponential
in the radius. In taking the low coefficients one may use
the full Gaussian moments, with the same error by the
one-coordinate tail and the product moment formula.
Odd powers vanish already at the cut. Indeed after removing
the dimension factors, each term is unchanged under
$(y,\xi)\mapsto(-y,-\xi)$. The group arguments, the
Haar factors and the predictions are unchanged. The
substitution for the spinors is independent of $y$,
including the legs going to the output. The rule therefore
holds coefficient by coefficient in the external
Grassmann algebra, also for repeated copies in a moment
partition. The score \eqref{re:score} is even as well.

For the coefficients through six, return to the uncut
stationary data. We recall the summation justifying this
step, since estimating the sixth coefficient by its total
read size would leave a power of $\log b$. A coefficient
through this order has at most six positive-order vertices,
of bounded spin degree by Lemma~\ref{rd:formal}.
Use the ordinary Gaussian pairings and their Grassmann
counterparts. The latter follow by expanding the source
identity of Lemma~\ref{ct:substitution}. In the cumulant
only connected pairings remain. For a pairing with $l$
components the sum of the partition coefficients over
partitions of these components is $[x^l]\log(e^x)$ times
$l!$. Moving even vertices with their external factors
does not change that count. Keep a spanning tree of the
pairing. Each of its lines is a contraction of two
exponential rows in a common index. Sum successively from
the leaves using the row and column bounds. Extra lines
use uniform entry bounds. Distances to all differentiated
arguments, legs or changed factors are bounded by sums
of the vertex diameters and line lengths with fixed cell
margins. Thus the per-anchor bound is $C_p$ at a fixed
positive rate, including the external derivatives. For
agreement use the half-ball argument of
Section~\ref{re:order}. A cut difference inserts a row
or vertex difference of size $O_p(b^{-8P})$ at a
decreased rate. This follows by telescoping each product,
including the changes of the centres in the smooth
vertices. The same proof applies to extracted terms
without pairings, using \eqref{re:det}. These estimates
apply to values per anchor before any subtraction at one.
They allow any of the equivalent scalar distributions
of Section~\ref{rd:jets}.

Through degree four the resulting sum is precisely the
stationary calculation \eqref{rd:cumul}, with its extracted
terms. Indeed every omitted higher cumulant has minimum
degree above four. At each fixed torus the composition
identity of Lemma~\ref{rd:formal} identifies the total
through that degree with the expansion of
$\mathcal A_j(\bar b_j)$ and the sum of predicted log
increments, including $81^{j-1-l}$ copies per site of
the increment at $l$. This is an equality of sums,
so it also holds for their normalized actions independently
of the choice of site representatives. For the estimates
of what remains use the rooted sixth coefficient just
bounded. The difference between the predicted expressions
and their degree-four expansions has the same order by
\eqref{rd:exp}, the smooth bounds and \eqref{rd:winding}.
Thus the error for the predictions alone is $C_p b^{-3}$,
independent of $K$. Taking one derivative on the ordinary
run uses the same identity in the variable $b$.

Now put the variations back. The stationary changes of
variables are the same for both calculations. The change
of each ordinary pin in the negative log on the chart is
\[
 e_l E_e(X_l,X_{l+1,e})+O_p(|e_l|/b),
\]
with the corresponding bound in pairs, by \eqref{re:pin}.
Replacing the displayed cost by its stationary value
costs $C_p |e_l|(b^{-7/16}+b^{-8P})$ on the cut support,
including the derivatives. The remaining stationary sum
is $e_l I_l$. For a rescaling write the joint spin cost
including minus the log normalization as $Q(z)$ at the
given physical slots, before the stationary substitution.
By \eqref{CH:K} and \eqref{fw:scale} it is a sum of
smooth local quadratics and scalars near $z=1$. At a
hidden rescaling include the visible pair and its scalar
Jacobian. Taylor's formula gives, on the cut reads,
\[
 Q(\bar z+f)-Q(\bar z)
   =\sum_l f_l\partial_l Q(1)\big|_{\rm stationary}
       +O_p\big((b^{-7/16}+b^{-1})\sum_l |f_l|
                     +(\sum_l |f_l|)^2\big)
\]
per local contribution, with the cut errors as above.
Here the formulas first use real entries. In pairs the
same estimates follow by differentiating the integral
remainders, since $\dot{\bar z}=O_p(b^{-2})$ and
$|\dot y|\le y/b$. The mean of the leading spin insertion
is $f_l J_l$. In fact differentiating the finite Gaussian
integral at unit rescalings and dividing by it gives
exactly the conditional mean of the differentiated
negative log. The integrated pivot is invertible and its
body normalization is positive by Lemma~\ref{fw:spin}.
This identity includes the contraction of two internal
legs and the normalization derivative. Taking the cut
changes back to the full ones here costs
$O_p(b^{-8P}\sum_l |f_l|)$ by the row argument above.

These first means together with any terms taken outside
the cumulant give the whole linear response to leading
order. Every further occurrence of a change has either
another change or a remaining small vertex. More explicitly,
telescope the multilinear cumulant in its arguments as
in \eqref{rd:diff}. For order at least two, after the
first changed argument, every other argument has bound
\eqref{re:inc} on the interpolation segment. A deterministic
extracted scalar or external polynomial alone has zero
cumulant with another vertex. With the polynomial counts
and weights of \eqref{re:bill}, the cost beyond the
displayed linear terms is at most
$C_p(1+K)^2 b^{-3-1/8}$. This bound uses the smallness
of $K b^{-3}$ in every extra factor. For the finitely
many cut errors and Taylor remainders use a common ball
at one of radius $n_j/4$. When this is shorter than the
read the spare power of $b$ pays $e^{c n_j}$ for sufficiently
small fixed $c>0$. On larger balls use exact agreement
for the compact terms and the exponential estimates for
the uncut differences. For the sixth coefficient the tree
estimate itself gives the exponential. This proves the
constant assertion and \eqref{re:smoothbound}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{re:statement}]
For the ordinary bare output with no integration cut
the overlap walks of Proposition~\ref{mk:initial} at
$J$. The removed tail costs $O(b^{-8P})$ in both
norms by the walk estimate in Lemma~\ref{re:localize}.
Take its negative in the site error. There is no scalar
increment.

In Lemma~\ref{re:localize} use the first two parts for
the compact action. Subtract \eqref{rd:reference} from
their sum. Lemmas~\ref{re:first} and~\ref{re:model} give
the site bound in \eqref{rd:tail}. The omitted last part
after subtraction at one costs at most $2b^{-20}$.
The scalar at one enters the log increment with a minus
sign.

For this last part distribute each constant equally among
the sites of its support and use the division average of
Section~\ref{re:divisions}. In comparing with a larger
cube, terms not common through radius $n_j/4$ have
$L|U|\ge c' n_j$, including division witnesses. Half the
reserved rate pays $e^{c n_j}$. Average over the original
mesh origins in computing the per-site mean, since the
periods contain whole mesh cells. For all the remainders
one can define the reference mean on a largest admitted
compatible cube, using the common smaller radius if necessary.
Its side is at least a fixed fraction of every admitted
least side by the volume ceiling. Thus the same estimates
hold with that choice of $d(\infty)$ in both entries.
This proves \eqref{rd:tail}.
\end{proof}

\section{Wilson's gluino and the choice of mass}\label{wl:wilson}

We use the Wilson prescription of Curci and Veneziano
\cite{CurciVeneziano}, with one adjoint Majorana fermion. The comparison
will use the same lattice at the two ends. The bare strengths at the
ends are allowed to differ. The finite estimate needed for this
comparison is Lemma~\ref{wl:prefix}. Its proof starts in
Section~\ref{px:density} and uses the averaging estimates of
Section~\ref{mt:start}. Section~\ref{wl:final} then gives
Proposition~\ref{P:wilson}. The group is compact, simply connected
and simple. Use the Wilson chord of a faithful unitary representation,
with its metric at the identity. Put $g=\dim G$.

\subsection{The path and its derivative}

Use the parameters $w=(t,b,m)$, $0\le t\le1$, $b>0$ and $m$ real.
For a fixed draw put
\begin{equation}\label{wl:path}
 D_t=(1-t)D(\Phi_\omega X)+tD_{\rm W}(X),\qquad
 P_{w,\omega}=\exp\{-bW/2-\lambda^{\mathsf T}C(D_t+m)\lambda/2\}.
\end{equation}
Write $I_x$ for integration on a specified torus, including the mean
over the draw. For the moment $x$ denotes the torus itself.
Use the three site bilinears
\[
 M_y=\tfrac12(\lambda^{\mathsf T}C\lambda)_y,\quad
 P_y=\tfrac12(\lambda^{\mathsf T}C\gamma_5\lambda)_y,\quad
 A_{\nu,y}=\tfrac12(\lambda^{\mathsf T}C\gamma_\nu\gamma_5\lambda)_y .
\]
The letter $P$ with a site subscript denotes the pseudoscalar.
Partition the sites into cells of side $q_0$ centred at mesh
vertices $z$. There are no ties since $q_0$ is odd.
Sum $M_y$ on this cell to define $M_z^{\rm c}$. Put
\[
 F_z=\tfrac12\sum_{y\text{ in cell }z}\lambda_y^{\mathsf T}C
 \sum_u\big(D_{\rm W}(X)-D(\Phi_\omega X)\big)_{yu}\lambda_u .
\]
Put $W_z^{\rm c}=bW_z/2$, assigning a quarter of each square to
each vertex and summing over the same cell. With $H$ any product
of fixed multiplication operators, differentiation gives
\begin{equation}\label{wl:diff}
 \frac{d}{dt}I_x(H)=-\sum_z I_x\big((F_z+(\log b)' W_z^{\rm c}
                      +m'M_z^{\rm c})H\big).
\end{equation}
Indeed the finite Grassmann exponential is a polynomial and the
matrices are bounded on the compact link space. In particular the
integrand for $F_z$ contains $\E_\omega(F_zP_{w,\omega})$.
The two means cannot be separated. For commuting quadratic monomials
$U,V$ on disjoint generators and a fair sign $s$,
$\E e^{ts(U+V)}=1+t^2UV$, although $\E s(U+V)=0$.

One may use local differential operators on densities as representatives.
For separated supports first transpose them onto $1$. In particular
with $a=\lambda+C^{-1}\partial_\lambda/2$, multiplication by
$f(\lambda)$ conjugated by $e^{-\mathsf H/4}$ is $f(a)$, by
$[\mathsf H,\lambda]=-2C^{-1}\partial_\lambda$.
In the integral this inserts $(e^{\mathsf H/4}f)(\lambda)$ by
Berezin integration by parts. For $P$ and $A_\nu$ the correction
is proportional to $\tr\gamma_5$ or $\tr\gamma_\nu\gamma_5$,
hence vanishes. Derivatives on different sites give no cross term.
Consequently, at $t=m=0$, for $x\ne y$,
\begin{equation}\label{wl:zero}
 I(P_x A_{\nu,y})=0 .
\end{equation}
In fact the two halves of $P(a)$ have charges $\pm2$ under
$\mathcal R_0^{\pi/\hv}$, while $A_\nu(a)$ is neutral. Use
Propositions~\ref{P:chiral} and~\ref{P:index} and invariance of
the integral, since $\tr\gamma_5=0$.

For any $w$ the cell equation is the density insertion
\[
 K_z P_{w,\omega}=\sum_{y\text{ in cell }z,i}
     \partial_{y,i}(\lambda_{y,i}P_{w,\omega}) .
\]
Here $i$ combines spin and colour. As a multiplier on the joint
space this is the number of generators in the cell plus
$\sum_y\lambda_y^{\mathsf T}(C(D_t+m)\lambda)_y$.
The plus sign follows from the left product rule.
Against $H$, summing $K_z$ over $z$ inserts the sum of the operators
$\lambda_{y,i}\partial_{y,i}$ on $H$. A constant removed from a
logarithmic derivative thus affects only the volume factor, while a
multiple of the equation gives contacts at the external fields.

\begin{lemma}\label{wl:rows}
Under the signed lattice symmetries and the reality of
Lemma~\ref{L:sym}, the real invariant rows through four, modulo
numbers, are the mass, the squared curvature and the kinetic equation.
The columns $M^{\rm c},W^{\rm c},K$ at tree level have independent rows
in this space. The pseudoscalar and the axial vector each occur once
through three.
\end{lemma}
\begin{proof}
There is no invariant linear letter, and only the metric contracts a
pair of adjoint indices. In the spin bilinears $C\gamma_i$ and
$C[\gamma_i,\gamma_j]$ are symmetric, so give zero at a single
site. The six remaining antisymmetric matrices give $M,P,A_i$.
Conjugating the Clifford matrices by $i\gamma_5\gamma_j$ shows that
$P$ changes sign under every reflection and $A_i$ under those with
$j\ne i$. With one derivative the matrix must transform as a true
vector. In the Clifford basis this leaves only $\gamma_i$, paired
with $\partial_i$ and summed with equal coefficients by permutations.
With two curvatures, independent axis reflections require the same
unordered pair of indices and permutations equate the coefficients.
An affine gauge source alone has no invariant colour, and pairing it
with any letter exceeds four. The spin source paired with a gluino
gives exactly the kinetic equation. Evaluate successively on constant
spinors, on a constant curl in the scaled potential, and on a spinor
with arbitrary constant Dirac source. The diagonal factors are the
cell volume times nonzero normalization constants, since the Dirac
slope is one. Internal contractions change only the number in these
quadratic tests. Reality follows from $B=C\gamma_5$ as in
Lemma~\ref{L:sym}. The gap to the next possible weight is one.
For instance the invariant
$\lambda^{\mathsf T}C[\gamma_i,\gamma_j]\ad(F_{ij})\lambda$
has weight five. The spin matrix is symmetric and the colour matrix
skew, so it need not vanish.
\end{proof}

\subsection{Bounds before the first integration}

At zero links in a potential chart write $w_p=\sum_i(1-\cos p_i)$,
$\omega_p^2=1+2\sum_{i<j}(1-\cos p_i)(1-\cos p_j)$. The massless
free symbol is
\begin{equation}\label{wl:free}
 D_t(p)=(1-t)\left(1+\frac{w_p-1}{\omega_p}\right)+t w_p
 +i\gamma\cdot\sin p\left(\frac{1-t}{\omega_p}+t\right).
\end{equation}
This follows by squaring $\gamma_5(D_{\rm W}-1)$.
The vector factor is positive. At a corner with $l>0$ components
equal to $\pi$ the scalar is $2(1-t)+2lt$.
At zero the scalar is $|p|^2/2+O(|p|^4)$ and the vector is
$p+O(|p|^3)$. At any other point the scalar is positive since
$\omega_p^2=(w_p-1)^2+\sum\sin^2p_i$. Compactness gives
$\Re D_t(p)\ge c w_p$ and $|D_t(p)|\ge c|p|$ on the fundamental
cube, uniformly in $t$.

For one common quiet field $Z$ with sufficiently small faces and
$\Phi_\omega Z=Z$, these inequalities give a uniform bound for
the quadratic form used to integrate the fine gluino. In the following
calculation $Q=\sqrt{27}\,\mathsf Q$ at tree level, so
$QQ^*=1/3$. For any $\alpha$ in a fixed compact subinterval
of $(0,\infty)$,
\begin{equation}\label{wl:pivot}
 \Re(D_t(Z)+m+\alpha Q^*Q)\ge c_0>0
\end{equation}
when $|m|$ is small. Indeed at trivial links the Fourier estimate and
the block inequality
$\|v\|^2\le C(\sum_i\|\nabla_i v\|^2+\|Qv\|^2)$ imply this.
The latter follows by writing each value as its block mean plus
differences along paths in the block. To localize, take real cutoffs
$\sum_l\chi_l^2=1$ on cubes of side $R$, with bounded multiplicity
and Lipschitz constant $C/R$, obtained by normalizing overlapping
translates of a tent. For the real part of the matrix the insertion
of these cutoffs on both sides costs $O(R^{-2})$ by
$1-\sum_l\chi_l(x)\chi_l(y)=\sum_l(\chi_l(x)-\chi_l(y))^2/2$.
The second absolute row and column moments are bounded by
\eqref{IX:series} and Lemma~\ref{IX:box}, as in \cite{HJL}.
Truncate that series at range $R$ with error $Ce^{-cR}$.
In a tree gauge on an enlarged cube each link is within
$C_R\max_p|1-Z_p|$ of one by filling its tree loop with plaquettes.
The truncated expression and the block transports thus change by
$C_R\max_p|1-Z_p|$. Choose $R$ first and then the face threshold.
For short periods apply the estimate on the periodic lift to a
cutoff of a repeated vector with the prescribed signs. Divide by
the number of copies and let the cutoff box grow. The exponential
tail makes the boundary error per copy tend to zero.

For an invertible accretive $D$ the averaged matrix
$D'=(QD^{-1}Q^*+\alpha^{-1})^{-1}$ satisfies
$\Re D'\ge\alpha^{-1}D'^*D'$ by multiplying the real part of
its inverse on both sides. The Schur complement under
\eqref{wl:pivot} gives the extension to zero modes by adding a
positive scalar and taking its limit. With the normalization
\eqref{CH:K} the exact constant mode recursion at trivial links is
\[
 \mu'=\left(\frac{z_j}{3\mu}+\frac{z_j}{3}\right)^{-1}
       =\frac{3\mu}{z_j(1+\mu)} .
\]
Only the constant fine mode has nonzero block mean at zero coarse
momentum. In particular the linear factor at tree level is three.

\paragraph{A joint insertion on altered cells.}
Fix a draw. Suppose the two link fields in \eqref{wl:path} agree
with a common reference $Z$ outside $s$ mesh cubes enlarged by a
fixed collar, and the reference and filled links have small faces.
Then
\[
 \sum_{x,y}\big|(D_t-D_t(Z))_{xy}\big|\le C s .
\]
Indeed the $l$th summand of \eqref{IX:series} has range $O(1+l)$,
norm $Cq^l$, $q<1$, and cancels unless its paths meet the changed
set. There are at most $Cs(1+l)^4$ starting points and
$C(1+l)^4$ endpoints per start. The Wilson hops are of range one.
For $F_z$ one start lies in a prescribed cell and the absolute
row sum, even with a small exponential weight in the distance,
is bounded by a constant. These estimates are independent of
the volume, signs, draw and exterior links. In the coefficient norm
of \eqref{e:mark-quiet} the exponential of the quadratic difference
therefore costs at most $\exp(C\kappa^2s)$, with one insertion of
$F_z$ at most $C\kappa^2\exp(C\kappa^2s)$. This uses
submultiplicativity before taking the mean over the draws.
In particular the Gaussian inverse in \eqref{wl:pivot} is used
only at the common reference. An estimate for the top coefficient
alone would not even bound a pair of bilinears. The product of
all generators except four integrates to zero, but multiplying it
by the missing four gives a nonzero integral.

\subsection{The link volume on a fixed terminal cube}\label{wl:linkvolume}

Write $q=1$ for $G=\SU(2)$ and $q=0$ otherwise. All constants
in this subsection may depend on $G$, its chord and the fixed side
$N$. For a group element put $d(U)=\operatorname{dist}(U,1)$
in the invariant metric. This is comparable with $|1-U|$ on the
compact group by faithfulness and the positive quadratic part at $1$.

\begin{lemma}\label{wl:four}
Let $b\to\infty$. For four independent Haar variables $U_i$ put
$W_4=\sum_{i<j}d(U_iU_jU_i^{-1}U_j^{-1})^2$. Then
\[
 \int e^{-bW_4}\,dU\asymp b^{-g}(\log b)^q .
\]
The complement of any fixed neighbourhood of $Z(G)^4$ has
integral $o(b^{-g}(\log b)^q)$.
\end{lemma}
\begin{proof}
First describe a chart at a commuting tuple $a$. The same chart
argument applies to four algebra elements and the sum of squared
brackets. Let $\mathfrak k$ be the common infinitesimal centralizer,
$k=\dim\mathfrak k$, $z=\dim Z(\mathfrak k)$.
The commuting normal maps $D_i=\operatorname{Ad}(a_i)-1$ on
$\mathfrak k^\perp$ have no common kernel. Use
$D_i=\ad(a_i)$ in the algebra. For left increments the differential
of the commutators has entries $D_i u_j-D_j u_i$.
On every common complex eigenspace this is exterior multiplication
by a nonzero four-vector, with kernel its span. Thus the kernel on
$(\mathfrak k^\perp)^4$ is exactly the tangent to conjugation.

Take simultaneous conjugation parameters in $\mathfrak k^\perp$,
increments $X_i\in\mathfrak k$, and a complementary variable $y$
of dimension $3(g-k)$ transverse to the orbit in
$(\mathfrak k^\perp)^4$. Use $\exp(X_i+y_i)a_i$ before conjugation,
or $a_i+X_i+y_i$ in the algebra. These are coordinates with bounded
positive Jacobian on a small chart by the differential just described.
Omit conjugation by invariance. At $y=0$ the commutator logarithms
lie in $\mathfrak k$ and have norms comparable with $|[X_i,X_j]|$.
Indeed compare $\exp(e^{\ad X_i}X_j)$ with $\exp X_j$ in a small
chart and use
$(e^{\ad X_i}-1)X_j=(1+O(|X_i|))[X_i,X_j]$.
The perpendicular components of the outputs bound $|y|$ from
below up to a constant. Their linearization at zero is injective
in $y$, and on shrinking the chart the derivative differs from it
by less than half its least singular value. All outputs change by
$O(|y|)$. Thus on this chart the action is comparable with
\[
 |y|^2+\sum_{i<j}|[X_i,X_j]|^2 .
\]

For a proper centralizer $g-k\ge2z$, strictly if $G$ has rank
greater than one. In fact its centre acts faithfully on the
complement, since an element acting trivially would be central
in $\mathfrak g$. The commuting skew operators require at least
$z$ rotation planes. In equality these have independent weights.
The derived algebra of $\mathfrak k$ then acts trivially there,
since it commutes with all those rotations and their skew
commutant is abelian. It would be an ideal of $\mathfrak g$,
so is zero. The $z$ weight planes and $\mathfrak k$ now exhaust
the algebra. Brackets of distinct planes vanish by weight addition
and independence. Each plane and its internal brackets therefore
generate an ideal commuting with the others, by Jacobi. Simplicity
leaves just one plane and one centralizer direction. This is the
three-dimensional compact simple algebra, with simply connected
group $\SU(2)$.

Prove the corresponding order $b^{-g}(\log b)^q$ in a fixed
algebra ball by induction on the dimension of the simple algebra.
On the annulus $1/2\le |X|\le1$ every commuting tuple has proper
centralizer. Cover the zero set by finitely many of the charts.
The complement is exponentially small. A compact Lie algebra is
the orthogonal sum of its centre and simple ideals, by taking
orthogonal complements of ideals in the invariant metric.
Integration in $y$ and the smaller simple factors thus costs at most
\[
 C b^{-3(g-k)/2-(k-z)}(1+\log b)^C .
\]
In dimension three one has $k=z=1$ on this zero set, with no
logarithmic factor. A smaller chart in the interior gives the
matching $b^{-3}$ lower bound. In larger dimension the strict
inequality absorbs logarithms to give $O(b^{-g-\delta})$ for
some $\delta>0$. On a dyadic shell of radius $u$ use parameter
$bu^4$ and Jacobian $u^{4g}$. Down to $u\asymp b^{-1/4}$ the
bounds sum geometrically in larger dimension. In dimension three
there are order $\log b$ comparable contributions. The inner
ball has integral comparable to $b^{-g}$ in all cases.

Return to the group. At central tuples the algebra ball estimate
applies. All other commuting tuples have proper centralizer.
On the compact set outside the given neighbourhood use the finite
chart bound again. In dimension three a proper centralizer with
$k=0$ has the still smaller bound $O(b^{-9/2})$.
This proves both assertions, including at commuting tuples that
do not lie in a common torus.
\end{proof}

\begin{lemma}\label{wl:grid}
On the periodic link grid of side $N$,
\[
 \int e^{-bW(Y)}\,dY\asymp_N b^{-(3N^4-1)g/2}(\log b)^q .
\]
Outside any fixed neighbourhood of the gauge orbits of flat
connections with central holonomies the integral has smaller order.
\end{lemma}
\begin{proof}
Fix a spanning tree rooted at the origin using the paths to the
vertices in $[0,N-1]^4$ that take the coordinate directions in
order. Fix its links to one by site gauges. Haar invariance, applied
from the root out, leaves independent Haar variables on the
$3N^4+1$ remaining links. Four of them are the closing links on
the four axes. Write $U_i$ for these holonomies. In the field
with identity links off the seams and $U_i$ on seam $i$, write
$V_e$ for the value at $e$. Use $H_e=Y_e V_e^{-1}$ on the
remaining $3(N^4-1)$ links. This substitution also preserves
conditional Haar measure.

The action is comparable, with constants depending on $N$, to
$W_4(U)+\sum_e d(H_e)^2$. For the upper bound replace each link
by $V_e$ in each square using the triangle inequality and invariance
of the distance. The resulting squares are trivial or commutators.
Conversely the tree path to the start of $e$, then $e$, then the
reverse tree path from its endpoint is a based loop representing
the same winding as $V_e$. The loop after appending the inverse
axis winding has a closed lift in $\Z^4$. Adjacent coordinate
steps can be interchanged by one square and inverse steps erased.
Hence its holonomy is a product of conjugated plaquettes and
their inverses, of bounded length at fixed $N$. The same holds
for a commutator of two axis windings. Squaring the distance bound
and summing proves the comparison. Integrate each $H_e$ in a
chart at the identity for a factor comparable to $b^{-g/2}$,
and apply Lemma~\ref{wl:four}. A fixed displacement of any $H_e$
has exponential cost. This gives the concentration as well.
\end{proof}

\subsection{A finite estimate for the interpolating densities}\label{wl:finite}

We specify the mass test. Fix a small positive ternary rational $\xi$,
and an even integer $n$ large enough that $n\xi$ is integral.
For $J$ a multiple of a packet length $s$, write
$r=3^s$, $\Lambda=3^J$. Let $U$ be the reference cube scaled to
side $n\Lambda$ in links, with four antiperiodic signs, and let $3U$
have triple that side and the same signs. Take the two sites
$0,\xi n\Lambda e_\nu$, in the order $P,A_\nu$. They lie on the
mesh for $J$ large. The test is
\begin{equation}\label{wl:test}
 I_U(P_0 A_{\nu,\xi n\Lambda e_\nu})=0 .
\end{equation}
An axial component transverse to the displacement would give zero
for every mass by reflection of its own axis. The same obstruction
applies at half a period in the longitudinal direction since the
bilinears are periodic. A single cube at each strength will fix the
mass for every other volume.

For a torus $x$ let $V_x$ be its number of fine sites and set
\[
 [H]_x=I_x(H)I_U(1)^{-V_x/V_U}.
\]
We use this only where $I_U(1)>0$. A family of tests consists of
finitely many tori with sides comparable to $\Lambda$, any signs,
a finite cap and number of fields, and a positive lower bound on
their mutual distances in units $\Lambda$. As in
Section~\ref{S:tori-def}, only compatible grids are used.
In particular each grid admits the first $J-C$ ternary steps,
with $C$ fixed for the family. Constants indexed by the family
may depend on these bounds, including $C$. The sites for local
fields are mesh vertices. Distances and displacements of nearby
points use the common lift.

Here and below $\mu_i$ is the scalar constant of the true quadratic
kernel, in the normalization of \eqref{CH:K}. One possible finite
prescription, which we use, is to take the negative logarithm at
trivial links on an auxiliary periodic cube of side $n3^{2i}$ at
packet end $i$ (side in fine links),
subtract the value at zero gluino, restrict the quadratic form to a
constant gluino and divide by the number of sites at that level.
Its coefficient on $M$ is $\mu_i$. This definition requires a
nonzero constant term of the density at the specified links. The
logarithm after dividing by that term is a finite polynomial.
A packet end survives when $|\mu_i|\le e$ and the strength $b_i$
is above the floor. Include $i=0$, $\mu_0=m$, $b_0=b$.
At zero use the bare mass. Take $n$ divisible by $q_0$.
Use one choice of strengths and averaging parameters on every
prefix, independent of the eventual stop and of the physical tori.

We state the estimate in local coordinates. We give details on these
coordinates to distinguish a bound on one inserted cell from an
estimate on an integrated derivative.

\paragraph{Scalar coordinates.}
Carry a cell at the centre of its packets. Use the four insertions
$F_z$, $M_z^{\rm c}$, $W_z^{\rm c}$ and $K_z$ as full marks modulo numbers.
Use the norm \eqref{e:mark-norm} on the remainder and fixed Euclidean
norms on the three rows of Lemma~\ref{wl:rows}. Write $(x_i,y_i)$
for the three coordinates and the remainder in a bounded splitting,
and
\[
 (x_{i+s},y_{i+s})=(A_i x_i+B_i y_i,\ C_i x_i+D_i y_i).
\]
It suffices to take these maps on spaces containing the carried
insertions. At the entrance use $M^{\rm c},W^{\rm c},K$ as the
section of the three coordinates, in that order. Write $h_G(u)$ for
the norm modulo numbers of the carried cell $G$ at the packet end
$3^i\le u<3^{i+s}$, using the test cube $U$ with the cell centred.
At $i=0$ use the entrance norm, with the scaled gauge field
and the rough prices. The scalar
coordinates, their subtraction and the resulting velocities use this
one prescription independently of the family.

\paragraph{The local subtraction estimate.}
Use a common filtered space of bounded-support multiplication
representatives, with the unit, $P,A_\nu$, and the physical columns
of Proposition~\ref{P:fields}(f) at the overlap end, transposed on
$1$. Take a basis indexed by the physical list, with its filtration.
Use fixed representatives independent of $w$ and the draw,
with a support bound depending only on the cap. Write $|H|_w$ for a
continuous Hilbert norm on this space. A centered insertion means
\[
 [G_z;H]_x=[G_z H]_x-[G_z]_U[H]_x .
\]
For $G=F,M^{\rm c},W^{\rm c},K$ or a bounded linear combination,
let $u$ be one plus the distance in links from $z$ to the nearest
field in $H=\prod H_i$, capped at $\Lambda$ and equal to $\Lambda$
for the empty word. The estimate, with $0<\eta<1/40$, is as follows.
If $u\ge\Lambda/\log\Lambda$,
\begin{equation}\label{wl:far}
 |[G_z;H]_x|\le C\Lambda^\eta h_G(u)\prod_i |H_i|_w .
\end{equation}
Otherwise there is a single nearest field $H_i$ for large $J$.
For $H_i$ in the orthogonal summand of weight $k$ there is a
linear replacement $D_{G,z-x_i}H_i$ through $k$, independent of
the torus, the signs and the other fields, such that
\begin{equation}\label{wl:near}
 \left|[G_z;H]_x-[H_1\cdots D_{G,z-x_i}H_i\cdots H_m]_x\right|
 \le C\Lambda^\eta h_G(u)
       (\Lambda/u)^k (u/\Lambda)^{k+1}\prod_i |H_i|_w .
\end{equation}
Here $x_i$ is the fine site of $H_i$. It suffices in
\eqref{wl:far}, \eqref{wl:near} to use the majorant
\[
 h_G^*(u)=\max_{1\le v\le u}(v/u)^{6}h_G(v)
\]
in place of $h_G(u)$. This retains contributions from earlier joins.
The packet distance in this formula is measured in links.
Require the representatives, norms and replacements at fixed cap
to work simultaneously for all families, with constants allowed to
depend on the family. Use compatible restrictions of the filtered
spaces and norms on increasing the cap.
Require replacements continuous in the parameters, real linear
in real insertions, equivariant under the signed symmetries and
conjugation, with zero replacement for a unit field.
The factor $(u/\Lambda)^{k+1}$ is the gain required on the
remainder of a joined mark. It concerns the full word, including the
part of the integral with rough links.

\paragraph{The terminal test.}
Let $N=n3^h$ at level $j=J-h$, where $h$ is a fixed nonnegative
multiple of $s$. At this level use the site polynomials $P,A_\nu$
of that grid. Write $Q_N=N^6 P_0 A_{\nu,\xi N e_\nu}$.
The following convention specifies a flat comparison on $U$.
After removal of an extensive factor $e^{E_j V_U}$, write the
quiet density as $p^*(Y)$ times its Grassmann exponential with
constant one. Put $a_N=\int_{\rm quiet}p^*(Y)\,dY>0$.
Use the analogous notation on $3U$ at $h=0$, with $N=3n$.
For a translation invariant symbol $D_N$ on this grid put
$G_N=\exp(-\lambda^{\mathsf T}CD_N\lambda/2)$ with four minus
signs. The coefficient comparison to be deduced is
\begin{equation}\label{wl:flat}
 \begin{split}
 &a_N^{-1}\int_{\rm rough}
     |e^{-E_j V_U}P_j(Y,\cdot)|_\kappa\,dY=o_N(1),\\
 &a_N^{-1}\int_{\rm quiet}
     |e^{-E_j V_U}P_j(Y,\cdot)-p^*(Y)G_N^{Y}|_\kappa\,dY=o_N(1).
 \end{split}
\end{equation}
Here $G_N^{Y}$ is the same Gaussian in a site gauge depending on $Y$.
One may use any orthogonal colour frame at each site since both
insertions are invariant. The estimate concerns all coefficients
in the chosen frames. These are fixed-side estimates. The errors
tend to zero at fixed $h$ in the following sense. Given a tolerance,
take the floor sufficiently high and then $J$ sufficiently large.
In particular they need no factor uniform in $N$.
The symbols are of the form $d+i\gamma\cdot v$ with real even $d$
and real odd $v$. We use bounds independent of $h$.
\begin{equation}\label{wl:symbol}
 \begin{gathered}
 \|D_N\|_{C^5}\le C,\qquad |D_N(p)|\ge c|p|
       \quad(p\text{ on the four-minus grid}),\\
 D_N(p)=\mu_j+i\gamma\cdot p+
 O(|p|^2+|\mu_j|\,|p|)+o_N(1).
 \end{gathered}
\end{equation}
The smooth symbols are periodic on the Brillouin torus. Norms on
Clifford vectors mean the common singular value.

\begin{lemma}[Finite estimates on a surviving prefix]\label{wl:prefix}
For \eqref{wl:path} there is a common prescription as above with
the following properties. Choose $\eta$ as
above, then a sufficiently large fixed $r=3^s$, then $\xi$ small,
$n$ large as above, $e>0$ sufficiently small with $ne<1$, and
finally a sufficiently high floor $B$. The estimates on scalar
coordinates, masses and the two test cubes have constants independent
of the floor and of any upper bound on $b_J$, unless specified.
The estimates on other words are for $B\le b_J\le B'$ with any
fixed $B'$, and $J$ sufficiently large for that band and family.
\begin{enumerate}[label=(\roman*),nosep]
\item At every extraction used here the constant term is nonzero.
The strengths and masses are continuous on the closed surviving
prefixes, with differentiable dependence on the bare mass.
The next packet is defined also at a boundary, up to and including
the first step out. There are $d_+,d_->0$ and a strictly increasing
unbounded $f$ on the high range, independent of $B$, with
\begin{equation}\label{wl:clock}
 \begin{gathered}
 d_-\le b_i-b_{i+s}\le d_+,\qquad
 |f(b_i)+i\log3-\log L(b)|\le C_0,\\
 \mu_{i+s}=r\mu_i(1+O_r(|\mu_i|))+O_r(1/b_i).
 \end{gathered}
\end{equation}
The clock bound includes the crossing, with $f$ defined to $B-d_+$.
At $t=m=0$ one has $|\mu_i|\le C/b_i$ also on the first step out.
For the tangent in $m$ at fixed $b,t$, put $v_i=\partial_m\mu_i$.
There are nonnegative $H_i$, $H_0=0$, with
\begin{equation}\label{wl:tangent}
 |v_{i+s}-rv_i|\le\epsilon_0 r(|v_i|+H_i),\qquad
 H_{i+s}\le r^{1/2}H_i+C_r |v_i|.
\end{equation}
Here $C_r$ is fixed before $e,B$, and $\epsilon_0$ can be made
arbitrarily small at fixed $r$ by decreasing $e$ and increasing $B$.
\item The scalar splittings above are continuous, with uniformly
bounded entrance norms for the four insertions and
\begin{equation}\label{wl:split}
 \begin{gathered}
 \|A_i\|\le C_r,\qquad \|A_i^{-1}\|\le r^{4+\eta/8},\\
 \|D_i\|+\|C_i\|\le r^{-5+\eta/8},\qquad
 \|B_i\|\le\epsilon_0 .
 \end{gathered}
\end{equation}
For $M^{\rm c}$ one has $h_{M^{\rm c}}(u)\le C u^{-3+\eta}$.
The local estimates \eqref{wl:far}, \eqref{wl:near} hold on
every family, for the joint insertion in \eqref{wl:diff}.
The representatives have the finite symmetry actions of the lists
with the chiral group omitted, and the norm is invariant under
them and the reversing reflections. The unit has bounded norm.
For each cap, at some fixed separation $0<d<n/2$ in units
$\Lambda$ on $U$, rounded to the mesh, on each parity,
\begin{equation}\label{wl:gram}
 |[\textstyle\prod_i H_i]_x|\le C\prod_i |H_i|_w,\qquad
 |[(\theta_0 H)(d\Lambda e_0)H(0)]_U|\ge c|H|_w^2 .
\end{equation}
Here the reflection uses the sign for the larger coordinate.
At weight three use the actual $P,A_\nu$ above. The bounds
in \eqref{wl:gram} may depend on the cap and strength band.
\item At the terminal tests just specified use $E_j$ independent
of the torus and signs. On quiet fields, with $D=b_j$,
\begin{equation}\label{wl:terminal}
 p^*(Y)\le C_N e^{-c_N D W(Y)},\qquad
 p^*(Y)\ge c_N e^{-C_N D W(Y)}
 \quad\text{near the central flat orbits}.
\end{equation}
The upper bound holds everywhere on the quiet set and the lower
bound on a fixed neighbourhood. The Grassmann exponent has norm
at most $C_N$. For each $\delta>0$ there is a fixed neighbourhood
of the central flat orbits where, in suitable site gauges,
it differs by at most $\delta$ in coefficient norm from the
exponent of $G_N$ for a common symbol satisfying \eqref{wl:symbol},
once $B,J$ are large enough. For the expansion
\eqref{e:fl-density} require the bound \eqref{e:mark-rough} on
the unmarked factors and, for prescribed disjoint clusters of
$l\ge1$ blocks in total, the estimate
\[
 \int_{\mathrm{clusters\ present}} e^{-E_j V_x}
 p_j(Y^\natural)\prod_{Z} g_Z(Y)\,dY
 \le C_N D^{C_N} e^{-c_N D l}.
\]
The product is over the prescribed clusters. The exponent at
the healed field has the same $C_N$ bound.
\item On $U$ there are continuous positive
multipliers $y_P,y_A$ such that $y_P P,y_A A_\nu$ have norms
bounded above and below on each fixed band. Denote by $\Phi$ the
pair \eqref{wl:test} multiplied by $y_Py_A/I_U(1)$.
At fixed $b,t$, in the local coordinate $z=\mu_J$, the absolute
values of the first two derivatives of $\Phi$ are at most $C_n$.
It suffices for these derivative bounds to hold on $|z|\le e/2$.
At the restart $j=J-h$ there are positive $d_h$ with
$C_n^{-1}3^{-\eta h}\le d_h\le C_n3^{\eta h}$ such that
\begin{equation}\label{wl:restart}
 \left|\Phi-d_h
  \frac{\int P_j Q_N\,dY\,d\lambda}{\int P_j\,dY\,d\lambda}\right|
 \le C_n3^{-h/2}+o_N(1).
\end{equation}
Here $C_n$ is independent of $h,B,B',J$. All estimates are uniform
in the compatible lattices, in $0\le t\le1$ and in the indicated
surviving parameters. Local mark norms take the supremum over the
exterior as in \eqref{e:mark-quiet}, \eqref{e:mark-rough}. Terminal
estimates are integrated estimates on tori.
\end{enumerate}
\end{lemma}

\subsection{Recovering the mass from a pair}

We first verify the symbol estimates for free averaging at arbitrary
depth. This gives one explicit choice of comparison kernel if the
local comparison is made to the free massive averages.

\begin{lemma}\label{wl:aliases}
With $z_i=1$ at trivial links, let $L_*=3^j$, $j\ge1$, and
$a=(1-L_*^{-1})/2$. The $j$-fold free average starting from
\eqref{wl:free} with mass $m=\mu/(L_*(1-a\mu))$ satisfies
\eqref{wl:symbol} with constant $\mu$, without the error $o_N(1)$,
uniformly for small $|\mu|$, all $j,t$ and all sides.
\end{lemma}
\begin{proof}
The inverse symbol at $p$ is
\[
 a+\frac1{L_*}\sum_{\ell\bmod L_*}
 w_\ell(p)(D_t(k)+m)^{-1},\quad
 k=(p+2\pi\ell)/L_* ,
\]
where
\[
 w_\ell=\prod_i
 \left(\frac{\sin((p_i+2\pi\ell_i)/2)}
 {L_*\sin(k_i/2)}\right)^2 .
\]
Indeed the iterated mean is the mean over the full block with
field factor $L_*^{3/2}$. The normalized Fourier modes supply
$L_*^{-2}$, and squaring gives the prefactor. The noises sum to
$\sum_{i=1}^j3^{-i}=a$. Use the continuous extension at a zero mode.
Choose symmetric representatives for $\ell$ and $|p_i|\le\pi$.
For $\ell\ne0$ the inverse in the sum costs $C L_*/|\ell|$
by \eqref{wl:free}, since $L_*|m|$ is small. Its $p$ derivatives
through order five have the same bound by the inverse rule.
The weights with these derivatives cost
$C\prod_i(1+|\ell_i|)^{-2}$ by the sine formula, removing the
singularity for $\ell_i=0$. Thus the sum except the central term,
including $a$, is bounded in $C^5$. Call it $E$. At $m=0$ its
real part is at least $a$. Its change costs $C L_*|m|$ by the
inverse difference identity. Away from a fixed ball about zero
the central term obeys these estimates too, with constants depending
on the ball. Hence the full inverse symbol there has real part at
least $1/6$ for small enough $|\mu|$.

Near zero put $T=L_*(D_t(p/L_*)+m)$. The symbol itself is
$T(w_0+ET)^{-1}$. Choose the ball small, then $|\mu|$ small,
so the matrix inverted here is within $1/2$ of one.
This gives uniform derivatives also in this ball. The value at
zero is $L_*m/(1+aL_*m)=\mu$ since the other weights vanish.
At $\mu=0$ the linear term is $i\gamma\cdot p$. Its change is
$O(|\mu|)$ by the same estimates with one mass derivative in
$L_*m$. For $p\ne0$ the complete inverse costs $C/|p|$,
since near zero $|\sin(p/L_*)|\ge c|p|/L_*$. The sum is
periodic by relabelling, and addition and inversion preserve
the real scalar and imaginary Clifford vector form with the
stated parities. This proves the bounds.
\end{proof}

The rest of the comparison uses
Lemma~\ref{wl:prefix}. We pass from local bounds to integrated
ones and give a sufficient coefficient bound for the derivatives.

\begin{lemma}\label{wl:sufficient}
Lemma~\ref{wl:prefix}(iii) implies \eqref{wl:flat} and, at $J$
for the two test sides $N=n,3n$, the positive bounds
\begin{equation}\label{wl:volume}
 e^{-E_J V_x}I_x(1)\asymp_n
 b_J^{-(3N^4-1)g/2}(\log b_J)^q .
\end{equation}

For the derivative clause of Lemma~\ref{wl:prefix}(iv) it suffices
that the two terminal densities obtained with $1$ and with
$y_Py_A P_0 A_{\nu,\xi n\Lambda e_\nu}$, divided by a common
positive factor $D(z)$, have integrated coefficient norms bounded
by $C_n$ through two $z$ derivatives on $|z|\le e/2$, and
$I_U(1)/D(z)\ge c_n>0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{wl:grid} and \eqref{wl:terminal},
$a_N\asymp_N b_j^{-(3N^4-1)g/2}(\log b_j)^q$ and the quiet
scalar mass off any fixed neighbourhood of the central flat
orbits is $o_N(a_N)$. All such orbits are quiet. In particular
the power in the cluster bound can be increased to include the
factor $a_N$ on its right.
With $N$ fixed there are at most $C_N$ families. For each use
\eqref{e:mark-rough} once on each factor. Disjointness counts
each cluster once. Submultiplicativity bounds the total by
\[
 C_N a_N b_j^{C_N}\sum_{l\ge1}
      \exp\{l(\log^5 b_j-c b_j)\}=o_N(a_N).
\]
On the quiet set use $|e^A-e^B|_\kappa\le
|A-B|_\kappa e^{|A|_\kappa+|B|_\kappa}$ and then let
$\delta\downarrow0$. The coefficient norms in two colour gauges
are equivalent at fixed $N$ by compactness. This proves
\eqref{wl:flat}. To deduce \eqref{wl:volume}, integrate this
estimate over the gluino. Each pair of opposite Fourier modes
gives a factor $(d^2+|v|^2)^2$ per colour in the normalized
Pfaffian. Indeed in real sine and cosine coordinates the square
is the product of the two determinants, and the sign of the
polynomial square root is fixed at $d=1,v=0$. A self-paired
mode gives $d^2$. Thus \eqref{wl:symbol} gives upper and strictly
positive lower bounds at fixed $N$, since no momentum is zero.
Finally Berezin integration is bounded on
the coefficient space at fixed $n$. Differentiating a quotient
$u/v$ twice gives $u''/v-(2u'v'+uv'')/v^2+2u(v')^2/v^3$.
This proves the last assertion for densities twice differentiable
in integrated norm.
\end{proof}

\begin{lemma}\label{wl:inverse}
Throughout a surviving prefix ending at $l$, at packet ends
$i\le l$,
\begin{equation}\label{wl:reverse}
 |\mu_i|\le C_r/b_i+e(2/r)^{(l-i)/s},\qquad
 3^{i(1-\eta)}\le\partial_m\mu_i\le3^{i(1+\eta)} .
\end{equation}
If
$\log L(b)-J\log3>f(B)+C_0$ and $b>B$,
the masses reaching $J$ form a closed interval and $\mu_J$ maps
it increasingly onto $[-e,e]$.
\end{lemma}
\begin{proof}
Choose $r>8$, then $e$ small enough that the relative error
in \eqref{wl:clock} is at most $1/4$. Back substitution costs
at most $2/r$ per packet. Since
$1/b_{i+ks}\le(1+kd_+/B)/b_i$, the errors sum to $C_r/b_i$.
For the derivative choose $M\ge1$ with
$\sqrt r M+C_r\le r^{1-\eta}M$. Choose $\epsilon_0$ so that
$[1-\epsilon_0(1+M),1+\epsilon_0(1+M)]\subset
[r^{-\eta},r^\eta]$. Then $H_i\le Mv_i$ and
$r^{1-\eta}v_i\le v_{i+s}\le r^{1+\eta}v_i$ by induction from
$v_0=1$. This also applies to the step out.

A first crossing below $B$ by level $J$ contradicts
\eqref{wl:clock} at that crossing. Start with $[-e,e]$.
At the ends of an interval for level $i$, $\mu_i=\pm e$.
The next value has the same sign and magnitude greater than
$2e$, by increasing $B$ after $e$. The strictly positive derivative
therefore cuts out exactly one closed subinterval for $i+s$, with
both end values attained. Induction proves the assertion.
\end{proof}

\begin{lemma}\label{wl:signal}
Take $h$ as in Lemma~\ref{wl:prefix}(iv), $R=3^h$. For sufficiently
large $R$, followed by sufficiently large $B,J$, the real function
$\Phi$ satisfies
\begin{equation}\label{wl:signalbound}
 \sgn(z)\Phi\ge c_n R^{-\eta}|z|-C_n R^{-1/5+\eta}-o_N(1),
 \qquad 0<|z|\le e .
\end{equation}
The constants are independent of $R,B,B',J$. In particular one
fixed $R$ and then one fixed floor suffice for the following statement.
Whenever $[-e,e]$ is covered as in Lemma~\ref{wl:inverse}, with
terminal strengths in the specified band, the test has exactly
one zero. At that zero its derivative in $z$ is positive.
\end{lemma}
\begin{proof}
Reality follows by applying the multiplicative conjugation in
Lemma~\ref{L:sym} to both bilinears. Put $M=N\mu_{J-h}$, $N=nR$.
Backwards iteration with the actual factors $1+O_r(|\mu_i|)$ gives
\begin{equation}\label{wl:rescale}
 M=nz(1+O_r(e))+O_N(1/B).
\end{equation}
Indeed \eqref{wl:reverse} bounds the sum of $|\mu_i|$ on this
segment by $C_r e+C_r h/B$. The product of the inverse factors
is between the exponentials of plus and minus a constant times this
sum. In particular $|M|\le2ne$ in the limit. Take $ne<1/3$.

At fixed $N$ insertion of $1$ or $Q_N$ and integration in
$\lambda$ are bounded functionals of the coefficient array.
Both are invariant under the site gauges. By \eqref{wl:flat} the
ratio in \eqref{wl:restart} equals the normalized free pair for
$D_N$ up to $o_N(1)$. The denominator bound at fixed $N$ follows
from the Fourier mode calculation in Lemma~\ref{wl:sufficient}.

On the unit cube denote by $\Delta_M$ the Green function of
$-\partial^2+M^2$ with four minus signs. Its Fourier momenta are
$k\in 2\pi(\Z+1/2)^4$. At $x=\pm\xi e_\nu$ the propagator in
units of the side satisfies
\begin{equation}\label{wl:fourier}
 \sum_{k\ {\rm mod}\ 2\pi N} e^{ik\cdot x}D_N(k/N)^{-1}/N
  =(M-\gamma\cdot\partial)\Delta_M(x)+O_\xi(N^{-1/5})+o_N(1).
\end{equation}
In fact for $|k|\le 2H$, $H=N^{1/5}$, the inverse difference
identity and \eqref{wl:symbol} cost $C/N+o_N(1)$ per mode,
since $|k|$ is bounded below and both scaled inverses cost
$C/|k|$. On a smooth dyadic shell $|k|\asymp L\ge H$ the
$l$th difference of the cut off scaled inverse is bounded by
$C_l L^{-1-l}$ through $l=4$. This follows by differentiating the
inverse, or by the inverse difference identity and the product rule
on the grid. Each positive difference of order $i$ of $ND_N(k/N)$
costs $C_i N^{1-i}\le C'_i L^{1-i}$. Use a periodic last cutoff
off the central ball when $L$ is comparable to $N$.
Four summations by parts give $C L^{-1}|1-e^{2\pi i\xi}|^{-4}$
per shell. There is no edge term since $N\xi$ is integral. The same
bound holds on the continuum shells, whose sum defines the kernel
off the diagonal, as is seen also by inserting a Gaussian cutoff
and removing it. The total is $O_\xi(H^{-1}+H^4/N)$.

For the free pair the disconnected contractions vanish. The diagonal
propagator is scalar by momentum reversal and both Clifford traces
vanish. The two cross contractions give minus one half the spin
trace times $g$, by twice differentiating
$\log\Pf(CD)=\tfrac12\log\det(CD)$ locally, or by the Grassmann
product rule. The kernel $\Delta_M$ is even. With the order in
\eqref{wl:test}, the trace at $x=\xi e_\nu$ is
\[
 \tr\big(\gamma_5(M+\gamma\cdot\partial)\Delta_M(x)
       \gamma_\nu\gamma_5(M-\gamma\cdot\partial)\Delta_M(x)\big)
 =8M\Delta_M(x)\partial_\nu\Delta_M(x).
\]
Indeed the two terms linear in the derivative add, and the other
traces have an odd number of vector matrices. The two factors $N^3$
in \eqref{wl:fourier} relative to site units give precisely $N^6$.

Uniformly for $|M|\le1$,
\[
 \Delta_M(x)=(4\pi^2\xi^2)^{-1}+O(1+|\log\xi|),\qquad
 \partial_\nu\Delta_M(x)=-(2\pi^2\xi^3)^{-1}+O(1+\xi^{-1}).
\]
For heat time at least one sum the Fourier series, which has
a fixed gap. Below one sum the translates of
$(4\pi t)^{-2}e^{-|x|^2/(4t)}$ with the seam signs and factor
$e^{-tM^2}$. The translates away from zero have integrable bounds
with one derivative for $|x|<1/4$. In the central term removing the
mass costs at most $t$ times the kernel, giving the two errors by
integration. The massless integral from zero to infinity gives
the displayed main terms. Hence for $\xi$ small the normalized
pair has the sign of $M$ with magnitude at least $c g|M|\xi^{-5}$,
up to the additive error of \eqref{wl:fourier}. Use
\eqref{wl:rescale}, allowing the additive error also when the two
masses have opposite signs. Multiplying by $d_h$ proves
\eqref{wl:signalbound}.

To prove uniqueness let $a=R^{-1/10}<e/4$.
Since $2\eta<1/10$, first $R$, then $B,J$ can be chosen so that
the right side of \eqref{wl:signalbound} is at least
$c'_n R^{-\eta}|z|$ for $|z|\ge a$. The secant from $-a$ to $a$
therefore has slope at least $c'_n R^{-\eta}$. By the second
derivative bound the slope anywhere on $[-a,a]$ differs from it
by at most $2C_n a$. Take $R$ large enough that this is less
than half the lower bound. There is exactly one zero, by the signs
at $\pm a$ and strict increase between them.
\end{proof}

\subsection{The density needed on the Wilson path}\label{px:density}

Use the group, metric and cell convention of
Sections~\ref{pt:section} and~\ref{wl:wilson}. We take from the
gauge calculation the level-zero conditional face bound of
Theorem~\avn{ind:main}(X) of \cite{Averaging}, the flat link mean and its interior
estimates as in Lemmas~\ref{mk:flat} and~\ref{mk:jets}, and the
cell filling of Section~\ref{mk:sec}. At each bare strength
$b$ use the ordinary run of Lemma~\ref{cm:step} with the probes
\eqref{rd:probe}, as in Lemma~\ref{pt:comparison}. Fix the probe
rule throughout, independently of the Wilson volumes and insertions.
Use its strengths $\bar b_l$ in the link pins and its $z_l$ as
trial spinor normalizations. By Lemma~\ref{cm:step}(a) these
parameters vary continuously with $b$ and obey \eqref{fw:drift}.
The adjusted spinor numbers depend on $b,t$ alone. All pins
are fixed under differentiation in $m$.
In \eqref{CH:Q} use the same transports as on the ordinary run.
On small chords take the group mean of all shortest paths,
minimizing the sum of squared distances. Indeed the paths differ
by a bounded product of conjugated faces. In a common normal ball
the Hessian of the sum is positive by continuity from coincidence,
and outside a slightly larger ball the sum exceeds its value at
the first path. This gives a unique analytic, equivariant choice.
Off this chart mix smoothly into the uniform path choice, with
the same rule on all lifts. The comparison below concerns the
joint integral in \eqref{wl:path}. We prove Lemma~\ref{px:step} in
Section~\ref{mt:start} by simultaneous induction with the mass
readings. The proof of Lemma~\ref{px:tangent} is used only through
the packet end already constructed.

\paragraph{Strength labels.}
Put $f(y)=(y-k_G\log y)/s_G$, with the constants of
Lemma~\ref{pt:comparison}. Use as the strength coordinate
\begin{equation}\label{px:time}
 b_i=f^{-1}(f(b)-i\log3).
\end{equation}
Use the increasing branch throughout. The labels of the ordinary
pins differ from these by $O(1)$ through the first crossing, by that
lemma and the mean value theorem. In particular the pins are
available through a step out of a sufficiently high floor by running
the ordinary rule to a lower fixed floor. Since
$1/(2s_G)\le f'\le 2/s_G$ there, the packet drops in
\eqref{px:time} are between $s_G\log r/2$ and $2s_G\log r$.
The second bound of \eqref{wl:clock} holds with zero error.
Using these labels in an estimate of the density requires control of
the scalar part of the true integral in these units.

\paragraph{Free propagation.}
Write $D^0_{i,t}$ for the result of $i$ free massless steps on
\eqref{wl:free}, with $z_l=1$. For a translation invariant matrix
$T$ write $\mathcal S_R(T)$ for the Schur complement for $R=3^a$,
with mean $Q$ of entries $R^{-5/2}$ in each cell and noise
$A_R=(1-R^{-1})/2$. Thus
\begin{equation}\label{px:schur}
 \mathcal S_R(T)=A_R^{-1}
 - A_R^{-2} Q(T+A_R^{-1}Q^*Q)^{\!-1}Q^*
\end{equation}
for $R>1$. The formula follows by completing the square in the
fine variables. The means and noises compose by \eqref{CH:K}.
On constants, for $T(0)=a_0 I$, this gives
\begin{equation}\label{px:mobius}
 F_R(a_0)=R a_0/(1+A_R R a_0).
\end{equation}
Indeed the constants and their perpendicular complements are
preserved in both directions, and $QQ^*=R^{-1}$. These formulas
include $a_0=0$.

\begin{lemma}\label{px:free}
Lemmas~\ref{mk:flat} and~\ref{mk:jets} hold with $D^0_{i,t}$
in the free law and equations, uniformly in $t$. In addition, if
$M$ is the conditional spinor mean at ratio $R$, then its first
fine differences, in the exponential row norm of
Lemma~\ref{mk:flat}(a), cost
$C R^{-5/2}(1+\log R)^4$ even across a cell wall.
\end{lemma}
\begin{proof}
The scalar part of the inverse at level zero is at least a positive
constant, by \eqref{wl:free} and the quadratic zero of its real
part. It stays bounded below since the new real part is at least
$A_R$. At level zero the direct symbol is analytic on a fixed
strip by the lower bound $\omega_p\ge1$ on the real torus.
In the proof of Lemma~\ref{wl:aliases} at mass zero the noncentral
inverses have the same bounds on a sufficiently narrow complex strip.
Indeed a displacement of size $\sigma/R$ costs $C\sigma/R$ in
the direct matrix against the lower bound $c|l|/R$ in alias $l\ne0$.
Use the analytic squares of the sine quotients. In the central ball
use the factored direct matrix of that proof. Off it the positive
lower bound on the real part of the inverse and the uniform strip
bound on its derivatives give a common narrower strip. This gives
bounded exponential rows, the uniform linear part and the lower
bound $c|p|$ at every starting level. Also
$\Re D^0_{i,t}\ge c(D^0_{i,t})^*D^0_{i,t}$.
For a fixed ratio the pinned precision is thus invertible, by
the block inequality in the proof of \eqref{wl:pivot}.
This replaces the equality for its Hermitian part in
Lemma~\ref{mk:flat}.

In the formula there for $M$ at a fine offset $u$, a difference
inserts $e^{ik_\mu}-1$, $k=(p+2\pi l)/R$, even at a wall if
the output frame is kept fixed. This costs $C(1+|l|)/R$ on the
strip. After cancellation of the central pole the bound is
$CR^{-5/2}\sum_l\prod_\mu(1+|l_\mu|)^{-1}$. Shift the contour
as in that lemma. The remaining Gram and covariance arguments
there use only the symbol bounds just proved. For
Lemma~\ref{mk:jets}, $D^0_{i,t} M=Q^*D^0_{i+a,t}$ still holds.
The source in a cell is constant, and $M$ on constants is
$R^{-3/2}$ by the pinned solve. The polynomial argument and interior
estimates therefore apply with the same powers.
\end{proof}

\paragraph{A local estimate with no mass derivatives.}
Here are the precise density bounds used below. At quiet output
write $p_i=P_i(Y,0)$ and take the negative logarithm after division
by $p_i$. Denote the quadratic kernel by $D_i$ and the terms of
degree at least four by $V_i$. For $i>0$ read $T_i$ at one on
two periodic cubes as follows. Average the rows by translation,
use displacements in the centred period box, sharing ties equally,
and interpolate the lifted coefficients linearly in the output
side between the two successive even sizes bracketing $b_i$.
At zero take $T_0=D_t+m$ at one.
A row bound includes the columns and an exponential in the
displacement. Write $a_i$ and $\ell_i$ for the constant and the
coefficient of $i\gamma\cdot p$ in $T_i$. These are real scalars
and exhaust the first jet by the Clifford calculation of
Lemma~\ref{wl:rows}. Put
\[
 L_i^{\rm f}=\ell_i/(1-A_{3^i}a_i)^2.
\]
Periodization uses the signs on every translate.
For a kernel $T$ write $[T]_Y$ for this sum with transports along
coordinate paths, averaged over the orders of the axes. We write
$V^{\rm sites}_i$ for the number of sites at level $i$.

Use Lemma~\ref{mk:cut} with the following limiting convention.
At fixed packet ratio the small error in the local Gaussian
comparison tends to zero as the strength and output side tend to
infinity and the maximum of the entering absolute masses tends to
zero. The flat spinor law is that of Lemma~\ref{px:free}. In a
longer packet include all its interior packet ends in the maximum.
Use matched block systems on common charts, the same presentations
under increase of caps or growth and the same underlying kernels
for all subdivisions. At fixed $r$ the cut radius used to evaluate
a row may be rounded by linear interpolation between consecutive
radii. This leaves the estimates of Lemma~\ref{mk:read} unchanged
by linearity. For a continuous choice one can use a radius below
both cutoffs there, for instance the minimum of half their unrounded
lengths.

\paragraph{Choice of the last spinor normalization in a packet.}
Write $j=i+s$. At fixed $b,t$ take the bare mass $m_i^*(t)$
at which $\mu_i=0$ on the interval reaching $i$, starting at
$m_0^*=0$. For the trial output use the ordinary spinor numbers
within this packet. At that bare mass put
$p_j^{\rm lin}(t)=\ell_j^{\rm tr}(t,m_i^*(t))$,
the slope of the trial $T_j$.
Use the trial numbers except for the last one, which is multiplied
by
\begin{equation}\label{px:choice}
 \rho_j(t)=p_j^{\rm lin}(t)/p_j^{\rm lin}(0).
\end{equation}
Both readings use the previous choices in their own runs. This
prescription requires only finite integrations. We prove below
that it is defined. At $t=0$ it leaves every ordinary pin unchanged.

\begin{lemma}[Stability of the integral with exposed regions]\label{px:step}
For the prescribed pins, uniformly in $0\le t\le1$, the following
hold through an entering prefix of \eqref{wl:path} with
$b_l\ge B$, $|\mu_l|\le e$ at its packet ends. Include the
output of the next packet. Require the preceding changes
$|\rho_l-1|\le b_l^{-1/2}$. For the next output use the trial
pin in (b) and for positivity and continuity of its readings,
and require (a) to~(c) for the chosen pin if its change also
obeys this bound. The order is that of
Section~\ref{mk:sec} for four letters and rows through five, then $r$,
the side floor, $e$ small and $B$ large. All local bounds are
uniform in the level, volume, signs, compatible origins and allowed
exteriors. The output side is above the side floor. Additional fixed
tests may require higher side and strength floors and smaller
entering masses on the packets they use.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The regular body is positive. The true integral with variables
retained satisfies the estimates of Lemma~\ref{mk:cut}(a) to~(d)
with the preceding convention. Use the same estimates for any
fixed multiple of the packet length on its domain. The positive
comparison, up to a field-independent positive factor on each
torus, can be chosen with
$|\log(m_i(Y)/p_i(Y))|\le C V^{\rm sites}_i$
at quiet $Y$, and $g_Z\le\exp(C b_i |Z| L_i^4)$ where $|Z|$
counts blocks and $L_i=\lceil C_L\log b_i\rceil$.
For some real $E_i$ common to all sizes and signs,
\begin{equation}\label{px:body}
 c b_i W-C V^{\rm sites}_i
 \le E_i V_x-\log p_i\le C b_i W+C V^{\rm sites}_i
\end{equation}
on the quiet domain, with $V_x$ the fine site count.
\item The lifted kernels have bounded exponential rows.
At quiet $Y$ of maximum chord $v$,
in the incident coefficient sums of \eqref{MX:norm},
\[
 \|V_i\|\le C_r/b_i,\qquad
 \|D_i-[T_i]_Y\|\le C_r(b_i^{-1}+v^\sigma),\qquad \sigma>0.
\]
For $i$ entering a packet the trial coefficient satisfies
\begin{equation}\label{px:defect}
 \|T^{\rm tr}_{i+s}-\mathcal S_r(T_i)\|_{\rm row}\le C_r/b_i .
\end{equation}
Here the estimate is required only when the entering kernel is in
a fixed small $C^2$ neighbourhood of $D^0_{i,t}$ in momentum space.
\item The finite integrations of bounded local coefficients and
the regular readings at fixed trivial links are continuous in
$(t,b,m)$, also at the boundary. Use continuous ordinary pin
parameters with ordinary $z_i=1+O(1/b_i)$. For the retained representations
one can use fixed block and support conventions locally in $b$,
with continuous linear images on the carried columns in these
conventions. In an overlap of conventions the regular multipliers
at quiet arguments agree.
\end{enumerate}
\end{lemma}

The pin in \eqref{px:defect} is evaluated at $z_l=1$.
This is a bound on the error of a quadratic Schur calculation over
one packet. In particular no derivative of that error occurs below.
The following deductions use Lemma~\ref{px:step} for positive depth.

\begin{lemma}\label{px:shape}
Let $T_i^*(u)$ be the symbol of Lemma~\ref{wl:aliases} with
constant $u$, and put $T_0^*(u)=D_t+u$. For large $r$,
$|ru|$ sufficiently small and $\Delta$ sufficiently small in
$C^2$, with $\Delta(0)=\partial\Delta(0)=0$, one has
\begin{equation}\label{px:gain}
 \|\mathcal S_r(T_i^*(u)+\Delta)-T_{i+s}^*(F_r(u))\|_{C^2}
 \le (C/r)\|\Delta\|_{C^2}
\end{equation}
with $C$ independent of $i,t,r$. The allowed neighbourhood can
depend on $r$. For $T$ near $D^0_{i,t}$ with constant $u$ and
slope $\ell$, the new slope is $\ell/(1+A_r r u)^2$.
\end{lemma}
\begin{proof}
Composition gives $\mathcal S_r(T_i^*(u))=T_{i+s}^*(F_r(u))$
since $A_{rL}=A_r+A_L/r$. The pinned solves exist throughout a
neighbourhood by Lemma~\ref{px:free} and the inverse series at
fixed $r$. In particular on a smaller neighbourhood the Schur map
is $C_r$-Lipschitz in $C^2$. In the cell Fourier representation
this follows by differentiating the finite matrix inverse in
\eqref{px:schur}, with the alias evaluations and changes of
frame bounded through two derivatives by constants depending on $r$.

Write $T_*=T_i^*(u)$ and $T=T_*+\Delta$.
For $k=(p+2\pi l)/r$, $l\ne0$, the two inverses cost $C/|k|$
by Lemma~\ref{wl:aliases} and $|\Delta(k)|\le C\|\Delta\|_{C^2}|k|^2$.
Here $r$ is odd and the symmetric aliases stay in the momentum cube.
The same bounds hold for $l=0$ outside a fixed ball in $p$,
using the linear part of \eqref{wl:free} when $i=0$.
Each $p$ derivative through two costs at most an additional
$C/(r|k|)$ on the inverse bounds and on the displayed bound
for $\Delta$, by Taylor's formula. Hence
\[
 \|T(k)^{-1}-T_*(k)^{-1}\|_{C^2(p)}
 =\|T(k)^{-1}\Delta(k)T_*(k)^{-1}\|_{C^2(p)}
 \le C\|\Delta\|_{C^2}.
\]
The weights in Lemma~\ref{wl:aliases} are summable with two
derivatives. Thus off the ball the two coarse inverse symbols
differ by $C\|\Delta\|_{C^2}/r$. Invert about the bounded
direct tree symbol to obtain the same estimate there.

On the ball write the direct symbol as
$H(w_0+E H)^{-1}$ with $H=rT(p/r)$ and $E$ the noise plus
the noncentral sum. This formula also follows by eliminating
the noncentral aliases first, so needs no inverse of $H$.
The change in $E$ costs $C\|\Delta\|_{C^2}/r$ by the preceding
argument and so does that in $H$ by the vanishing jet.
Both matrices are bounded in $C^2$. Take the radius and $|ru|$
small so the denominator is within $1/2$ of one.
This proves \eqref{px:gain}. At zero $w_0=1$, $E=A_r$ and
both have zero derivative, since each noncentral weight has a
double zero. Differentiating gives the slope formula also for a
general nearby $T$. In particular the slope of $T_i^*(u)$ is
$(1-A_{3^i}u)^2$.
\end{proof}

\begin{lemma}\label{px:mass}
The extraction in Section~\ref{wl:finite} gives the two assertions
about mass values in Lemma~\ref{wl:prefix}(i), including the step
out. At fixed terminal side one may use the symbol in
Lemma~\ref{wl:aliases} with $\mu=\mu_j$ in the flat comparison
of Lemma~\ref{wl:prefix}(iii).
\end{lemma}
\begin{proof}
We use Lemma~\ref{px:tangent} below only on packets for which
the changes already obey the bound in Lemma~\ref{px:step}.
Its proof uses (a) to~(c) on these packets, independently of the
present lemma. In particular the mass derivative $v_i$ is positive.
We first derive a useful consequence on any interval reaching $i$,
for a fixed history of the pins independent of $m$. Namely,
\begin{equation}\label{px:lipschitz}
 \|T_i(m)-T_i(m')\|_{C^2}\le C_r|\mu_i(m)-\mu_i(m')|.
\end{equation}
For $i=0$ this holds directly. On either cube defining $T_i$, extract
the quadratic part at one of the sum of the insertions
$U_i(x)$ in \eqref{px:sum}. This gives the bare derivative of
the true quadratic kernel. The cost per summand modulo numbers
is at most $C_r v_i$ by \eqref{px:cone}, \eqref{px:true} and
\eqref{px:compare}, whose proofs include every sufficiently large periodic
cube. The sum of its absolute quadratic coefficients weighted by
one plus the squared distance of the legs is at most $C_r v_i$.
Indeed the core tail in \eqref{e:mark-quiet} is exponential at
one. In the longer terms the distance is bounded by
$C(L_i+t(U))$, absorbed by the tree weight and $b_i^{-7}$.
After translation averaging, division by the site count therefore
bounds the first two momentum derivatives as well as the value.
Integrate in $m$ and take the same convex combination.
This proves \eqref{px:lipschitz}. Periodization preserves the
constant, so $|a_i-\mu_i|\le C_r/b_i$ by (b) on the auxiliary cube.

Proceed by induction on the packets simultaneously for all $t$.
At entrance $a_0=m$, $\ell_0=1$ and $T_0=T_0^*(m)$. Suppose
the masses reaching $i$ form an interval mapped increasingly
onto $[-e,e]$ by $\mu_i$. Keep
$q_i=\|T_i-T_i^*(a_i)\|_{C^2}$ in a small fixed ball. Take
$e$ small and $B$ large after this ball and $r$. Then
\eqref{px:defect} applies, since
$\|T_i^*(a_i)-D^0_{i,t}\|_{C^2}\le C|a_i|$ by the proof
of Lemma~\ref{wl:aliases}. At $m_i^*(t)$ one has $a_i=O_r(1/b_i)$,
so Lemma~\ref{px:shape} gives
\begin{equation}\label{px:trial}
 p_j^{\rm lin}(t)=\ell_i(t,m_i^*(t))+O_r(1/b_i).
\end{equation}
These slopes are bounded away from zero. We claim that the
right sides at $t$ and zero differ by $O_r(1/b_i)$ with no
accumulation. This is immediate for $i=0$. For $i>0$ put
$l=i-s$. By the preceding mass recursion
$|\mu_l(m_i^*(t))|\le C_r/b_l$. Also
$|\mu_i(m_l^*(t))|\le C_r/b_l$, so this latter bare mass is
in the interval for $i$. At $m_l^*(t)$ the finite slope reading
after the change is \emph{exactly} $p_i^{\rm lin}(0)$.
Indeed multiplying the final $z$ by $\rho$ substitutes
$\lambda/\sqrt\rho$ in the output, apart from a positive scalar,
by \eqref{CH:K}. This identity holds for both cubes in the reading.
Use \eqref{px:lipschitz} to move to $m_i^*(t)$, and do the same
at $t=0$. This proves the claim. In this argument the preceding
recursion at input mass coordinate zero has error bounded by the
trial constant times two, since scaling divides that output mass
by $\rho_i$. Thus the constant in the claim is independent of
earlier bounds on $b_l|\rho_l-1|$.

It follows that $|\rho_j-1|\le C_r/b_i\le b_j^{-1/2}$. This
licenses the new packet. By the same scaling,
\eqref{px:defect} holds for $T_j$ with an enlarged fixed constant.
Using \eqref{px:mobius} gives
\[
 a_j=F_r(a_i)+O_r(1/b_i),\qquad
 \mu_j=F_r(\mu_i)+O_r(1/b_i).
\]
The two endpoints therefore map past $\pm2e$ with the respective
signs. By Lemma~\ref{px:tangent} on the enlarged prefix, the
derivative is positive throughout, including the step out.
This proves the interval assertion at $j$ if the strength survives.
The interior root is continuous by strict monotonicity, continuity
and the strict endpoint inequalities, beginning with $m_0^*=0$.
All choices in \eqref{px:choice} are thus continuous even at a
strength boundary. These constructions use no future stop.

At $t=m=0$ the trial and adjusted kernels are the ordinary
ones. By \eqref{mt:ordinary}, proved below from
Lemma~\ref{cm:step}(a) on the two cubes defining $T_j$,
and by \eqref{mt:T},
\[
 |a_j|+|\mu_j|+|\ell_j-1|\le C_r/b_j .
\]
This holds also at the first crossing. Increase $B$ so the
massless point survives every allowed step.

By \eqref{px:lipschitz} and the comparison of slopes at the roots,
$\ell_j(t,m_j^*(t))=1+o(1)$ at surviving ends.

To close the ball estimate we need this last comparison also at
nonzero terminal mass. For $l\le i$ at packet ends,
\begin{equation}\label{px:back}
 |\mu_l|\le C_r/b_l+e(2/r)^{(i-l)/s}.
\end{equation}
Indeed $|\mu_l|\le(2/r)|\mu_{l+s}|+C_r/b_l$, and the sum
converges since $b_l/b_{l+ks}\le1+kd_+/B$.
By Lemma~\ref{px:shape} and
$1-A_{rL}F_r(a)=(1-A_La)/(1+A_r r a)$ the normalized slope
$L^{\rm f}$ has zero tree increment. Its true increment costs
$C_r/b_l$ by the adjusted defect. Go back $k$ packets from $i$
or to zero, whichever comes first. At depth zero the normalized
slope equals one. Otherwise \eqref{px:lipschitz} and \eqref{px:back}
put it within $o(1)+C_r e(2/r)^k$ of one there. The last $k$
increments cost at most $C_r k/b_i$. Taking first $k$ sufficiently
large and then the strength sufficiently high proves
$L_i^{\rm f}=1+o(1)$ uniformly on all prefixes obtained so far.

Subtract $i\gamma\cdot\sin p$ times the slope difference from
$T_i-T_i^*(a_i)$. This costs at most $C|L_i^{\rm f}-1|$.
Use \eqref{px:gain} on the remaining difference and the
fixed-ratio Lipschitz bound on the subtraction. The output tree
symbol changes by $O_r(1/b_i)$ on replacing $F_r(a_i)$ by $a_j$.
Consequently
\[
 q_j\le (C/r)q_i+C_r(|L_i^{\rm f}-1|+1/b_i).
\]
Choose $r$ so $C/r<1/2$, then the ball inside both neighbourhoods
used above and the floor so the last term costs less than half
its radius. This closes the induction and gives, including the
first exit,
\begin{equation}\label{px:atone}
 \|T_j-T_j^*(\mu_j)\|_{C^2}=o(1)\qquad(b_j\to\infty).
\end{equation}
All small errors here are uniform in $t$ and in the prefix length.

Near a central flat orbit a site gauge makes every adjoint link
close to one. Indeed fix a spanning tree and use the central
holonomies on the remaining cycles at the orbit. At fixed side
there are finitely many links. Truncate the lifted paths at a
fixed length using the uniform exponential rows, then shrink the
neighbourhood. Apply (b) and \eqref{px:atone} on this finite grid.
This gives the exponent comparison with any prescribed accuracy,
including the terms of degree at least four. The bounds independent
of the restart side are those of Lemma~\ref{wl:aliases}.
\end{proof}

\begin{lemma}\label{px:terminal}
Lemma~\ref{px:step} implies Lemma~\ref{wl:prefix}(iii).
On $U$ at level $J$ the integral of a bounded star divided by
$I_U(1)$ costs at most $C_n$ times its cost, uniformly in the upper
strength. The bound holds also with absolute coefficient norms
before Berezin integration. On every fixed family and fixed band
the corresponding upper bound holds with the divisor of
Section~\ref{wl:finite} at any common stop a bounded number of
steps before $J$, above the required side floor.
\end{lemma}
\begin{proof}
For a bounded grid of side at most $N$, put $D=b_j$.
Equation~\eqref{px:body} gives \eqref{wl:terminal}. Part (b)
bounds the exponent by $C_N$ also on the repaired field. Use
Lemma~\ref{px:mass} for its approximation. To estimate the prices,
let $P_*$ be the positive integral in Lemma~\ref{mk:cut}(a) in
units $e^{E_jV_x}$. The part without clusters costs at most
$C_N$ by (a). The fraction with a cluster is at most
$C_N e^{-cD}$ by a union over the witnesses. For sufficiently
large $D$ this gives $P_*\le 2C_N$. If $L_j>N$, a nonempty list
is one cluster on one block. Part (a) therefore bounds the integral
with its price by $C_N e^{-cD}$. More generally on an exact list
choose a witness per block. A face witnesses at most a bounded
number of blocks by the fixed enlargement. Sum the prescribed-place
estimate over the choices, at fixed $N$, to obtain
$C_N e^{-c'D l}$ on $l$ blocks. For a sublist with the remaining
prices omitted, it suffices to consider $L_j\le N$. Then $D$ is
bounded in terms of $N$ and the pointwise price bound in (a)
suffices, increasing $C_N$. This last argument also covers the
bounded range excluded in bounding $P_*$. Apply Lemma~\ref{mk:book}
to the unmarked cover. These are the required bounds.

For a quiet star on $U$, the product of growth factors is at most
$C_n(1+\sqrt{D W})^K$. Absorb this polynomial into half the
Gaussian exponent. Lemma~\ref{wl:grid} gives the same upper power
and logarithm as in \eqref{wl:volume}. With a comparison cluster
one can use $C_n(1+D)^K$ instead. This includes a failed smaller
test on the quiet domain. The separate cover members, including
replacements, charge each cluster once. The loss
$\exp(l\log^5D)$ is absorbed by the price estimate. The count
of covers is bounded at fixed side, with the internal label sums
already in \eqref{e:mark-rough}. The lower bound of
Lemma~\ref{wl:sufficient} now proves the assertion. The same
argument gives an absolute upper bound at the earlier common
stop in units $e^{E_j V_x}$.

To compare the divisor, use a new four-minus cube of fine side
$n3^{i+s}$ at each pair $i,i+s$ of successive packet ends.
It has sides $nr,n$ respectively after averaging. Use the
fixed-side argument above at these two sizes, taking $B$ after
both sizes. Equations~\eqref{px:atone} and \eqref{wl:symbol} apply
at both stops, including bounded depths as $b_i$ grows.
At depth zero use \eqref{wl:free} with the mass, whose vector
part controls small nonzero momenta and whose scalar part stays
positive outside a ball. Both estimates evaluate the same partition
function since all kernels have integral one. Taking logarithms as
in \eqref{wl:volume} and subtracting gives
\begin{equation}\label{px:return}
 |E_{i+s}-E_i|\le C_{n,r}3^{-4i}(1+\log b_i).
\end{equation}
Thus $V_U|E_j-E_J|\le C$ on the fixed band at any common earlier
packet stop a bounded number of packets away. Use
\eqref{wl:volume} at $J$ to conclude. No lower bound at the
earlier stop on the physical torus is needed.
\end{proof}

\subsection{One cell and a sum over all cells}\label{px:cells}

We use the support and growth conventions of
Section~\ref{mk:sec}, including multiplicities. In this subsection
write $\|\cdot\|_0$ for the mark norm modulo numbers.
A representative of this quotient is obtained by subtracting the
body at trivial links. Its norm is at most twice the quotient norm.
All bounds on local insertions take the supremum over the allowed
exterior. The costs of sums over positions below are sums of norms
until positions with a common parent are explicitly combined.

\begin{lemma}\label{px:entrance}
At the entrance the four insertions of Section~\ref{wl:finite}
have bounded costs. On $U$, for $G=\sum g_l G_l$ in the order
$F,M^{\rm c},W^{\rm c},K$, one has
\begin{equation}\label{px:lower}
 c|g|\le \|G\|_0\le C|g|.
\end{equation}
For any fixed cap there are physical multiplication columns
independent of $t,b,m$, and auxiliary equation columns, with the
following properties. In a basis depending on the parameters their
full marks have bounded entrance cost, with invertible triangular
limiting rows as in Lemma~\ref{pt:jets}. This includes the unit,
$P,A_\nu$ with their original normalizations. Products, also with the
four cell insertions, have the entrance estimates in (ii) before
Lemma~\ref{pt:comparison}, without the chiral symmetry requirement.
For a bare equation acting on a cell insertion at distance $u$
the extra contact has entrance cost $Ce^{-cu}$ outside the fixed
stencils, with the two places retained.
\end{lemma}
\begin{proof}
Use Proposition~\ref{mk:initial}. The counterpart of
\eqref{mk:bareexp} has the matrix
\[
 (1-t)\{D(\Phi_\omega Y)-D(V)\}
             +t\{D_{\rm W}(Y)-D_{\rm W}(V)\}.
\]
The mass cancels. The second difference is supported at the edited
bonds and costs $C\kappa^2$ per bond. The first has the grouped
walk expansion in that proposition. Thus the same prices work.
A bilinear with one end specified, including $F_z$ at fixed draw,
has the convergent walk bound there with that end fixed instead of
the changed factor. For $K_z$ use the plus sign of
Section~\ref{wl:wilson}. A fixed number of differentiated links
or legs in a walk costs only a fixed polynomial in its length.
For links this follows by choosing the differentiated groups of
the product, keeping the geometric bound on the others. For the
link equations keep the smooth cutoff of Lemma~\ref{pt:jets}
inside the derivative. On its support all cells reading the
differentiated bond are kept. A derivative of the Wilson weight
divided by $\sqrt b$ costs a sum of nearby scaled chords. Each
scaled plaquette or difference in a fixed stencil costs at most
a fixed power of the growth, with the exponent chosen before
the packet. On a rough block the loss is at most a fixed power of
$b$ per inserted stencil.

Here are details of the product convention. Introduce separate
letters of square zero for the insertions. Put the multiplication
columns, including the path insertion, outside the ordered
equation operators applied to the joint density, before the mean
in the filling. A link divergence is evaluated on its cutoff chart.
Use the product rule there and for the spin derivatives throughout.
In particular two divergences on a Gaussian include the term in
which a derivative removes a leg created by the first divergence.
Derivatives hitting another factor are recorded with both labels.
For the difference between an ordinary multiplier on
the original and the repaired links telescope its reads, assigning
the first changed read to its cluster. A product of unchanged
multipliers can be taken outside the remaining cover. In the
changed terms unite supports in conflict as in
Proposition~\ref{mk:initial}, with the assigned clusters and
the derivative hits included. Disjoint components use independent
draws. Equivalently take the coefficient of a set of letters in the
regular logarithm or in one residual cover member, as in
Lemma~\ref{mk:book}. This gives exactly the partition identity.
A scalar letter factors out. Only the fixed stencils, walks, and
the meeting of their supports with the cover are additional reads.
A component with $l$ rough blocks costs at most
\[
 C b^C\exp(C_\kappa L^4 l+C L l)\prod_Z g_Z
\]
after a small exponential weight on its tree, by the geometric
walk sum and the exponential factorial in
Proposition~\ref{mk:initial}. For $l>0$ this fits half the
exponent $l\log^5 b$ for large $b$. For $l=0$ a connection must
be made by an actual stencil or walk. Sum walks beyond the core
with their exponential weight, leaving $b^{-7}$ by increasing
$C_L$. The same argument pays the distance to a differentiated
end and the distance to a failed identification on a common
chart. At a short period the discarded rough terms in
Lemma~\ref{mk:period} cost $O(\exp(-\tfrac12\log^5 b))$
in the rough norm. These estimates justify the entrance claims,
including the stated contact bound. In particular the estimate
uses the derivative of the entire joint weight.

For physical columns choose the linear differences dual to the
independent symmetric jets in Lemma~\ref{pt:jets}. Use the same
covariantized differences at all parameters, with all indices
transported to the centre before contraction. Use a basis of the
invariant tensors of these letters in each weight. Use the squared
curl stencil in weight four and keep the cell payment $W^{\rm c}$
as a separate insertion. Fix the bare span of ordinary products
of the projected letters before inserting the powers of $\sqrt b$.
Replacing $\lambda$ by $a$ and transposing on $1$ adds only
internal contractions. Choose a common transport for each occurrence
of the same site in a spin stencil, so a coincident contraction
removes the two transports by orthogonality. The same property
holds for the fixed Wick subtractions in the jet indices. For
equivariance one can use one joint choice of paths for a product,
average over a finite symmetric collection of choices and use
its marginal on every subproduct. The lower tensors are therefore
in the preceding spans. This gives the product choice in
Lemma~\ref{pt:jets} after transposition at the overlap end.
Lemma~\ref{px:exchange} below treats the optional replacement
\eqref{pt:actioncolumn} there.
At a general $t$ Wick order the products with the free law
of $D^0_{0,t}$ and the free curl law. This is an invertible change
inside the fixed flag. It removes all internal pairings, since a
pair can be selected either in the ordering or in the expectation,
with opposite signs. Lift an equation column by placing one
derivative outside the remaining ordered expression as in
Lemma~\ref{pt:jets}. The free integrations by parts there leave
the tested source. The polynomial coordinates have the same
leading equations by Lemma~\ref{px:free}. Thus the matrix at
entrance is identity plus higher weights, up to terms tending to
zero with $|m|,1/b$ and the inverse side. Uniformity follows by
truncating the walk expansion, then using bounded moments on the
fixed chart. These operators are exact divergences at every mass.
The bases and real structures can be chosen equivariantly by
averaging the linear lifts. The signs are those of
Lemma~\ref{L:sym}. In weight three the two traces in the argument
of \eqref{wl:zero} vanish also for the scalar part of the free
covariance at every $t$. Thus $P,A_\nu$ require no subtraction.

For the lower bound of \eqref{px:lower} use the quiet multiplier.
At trivial links sum the translated cell multipliers and inspect
their quadratic Fourier matrices per site. Up to fixed factors these
are $D_{\rm W}-D$, $1$, zero and $D_t+m$. A small cell norm gives
a uniformly small sum per site by translation and the absolute
coefficient norm. The three nonzero symbols are independent.
At zero first remove the constant, the derivative at zero then
removes $D_t$, and a corner with two components $\pi$ detects
$D_{\rm W}-D$. The bound is uniform by compactness and the
density of the momentum grids, or by taking a convergent sequence
of unit coefficient vectors. The coefficient of $W^{\rm c}$ is
detected by changing one bond in the cell by $\exp(X/\sqrt b)$
for a fixed nonzero $X\in\mathfrak g$ and comparing bodies.
The chord has positive quadratic part, all other bodies are
constant and the growth stays bounded. This proves the lemma.
\end{proof}

\paragraph{Packet estimates.}
By Lemmas~\ref{px:step} and~\ref{px:free}, the proof of
Theorem~\ref{mk:imp} gives Theorem~\ref{T:insert}(v) to (xi) for these runs, with the
limiting convention of Section~\ref{px:density}. Indeed the cover
estimates and the commutator use only the retained kernels. In
Lemmas~\ref{mk:lim} and~\ref{mk:small} the free row law uses
the conditional mean, the Gram bound and the polynomial reproduction
of Lemma~\ref{px:free}. The same is true of the two projections of
a cross covariance in Proposition~\ref{mk:separated}. The exact
chiral relation is not required in these three arguments.

We shall use the following extension through three. At an
\emph{arbitrary} offset, modulo numbers, write $c$ for the entire
row of undifferentiated spin pairs. For the next packet let $S$
be the section with that offset. Then
\begin{equation}\label{px:all}
 |c'\mathcal T-r^{-3}c|\le\tau,\qquad
 \|(1-Sc')\mathcal T\|_0\le r^{-4+\delta},\qquad
 \|c\|+\|S\|_0\le C(1+\log r)^C .
\end{equation}
Here and below a bound on a map uses the induced norm.
$\delta>0$ can be made arbitrarily small before choosing $r$,
and $\tau\to0$ in the joint limit just specified at fixed $r$.
For the first bound in \eqref{px:all}, constants pull back
exactly at every offset in \eqref{mk:prop}. For the second, in
\eqref{mk:stencils} only the two spin slots need the expansion
of their means. Replace each mean within $H=O(\log r)$ by its
value at the place. By Lemma~\ref{px:free} the cost on the pair
is $Cr^{-4}(1+\log r)^C$. The curl pair already costs this much
and the linear curl is absent. The resulting sections are
quadratics of the mean at the place multiplied in each slot by
$r^{3/2}$, with the transports, Wick subtraction and row inversion
of Lemma~\ref{mk:small}. They have the indicated bounds since
the normalized constant spinor mean is the identity. This proves
\eqref{px:all}, including the two locality tests by
\eqref{mk:spare}. In particular evaluation of the quadratic
coefficient on constants at one differs from $c'$ on these sections
by $o(1)$, by the proof of Lemma~\ref{mk:flatread}.

\begin{lemma}\label{px:split}
The scalar splitting satisfies \eqref{wl:split}, and
$h_{M^{\rm c}}(u)\le C u^{-3+\eta}$.
\end{lemma}
\begin{proof}
Use the invariant centred chart and the three nonconstant rows of
Lemma~\ref{wl:rows}. At entrance use the three specified columns.
Their row matrix has uniformly bounded inverse by that lemma and
Lemma~\ref{px:entrance}. Use its inverse for the entrance
coordinates. At later ends use the actual row and the centred
section of (vii), modulo the unit. Average the section over the
stabilizer. The residual estimate is preserved by this averaging,
using the equivariant reading. The incoming remainder always has
row zero. Hence the upper right block costs $O(\tau)$, and the
lower two blocks together cost at most
$C(1+\log r)^C r^{-5+\delta}$ by \eqref{e:fl-row}.
The leading matrix on the three rows is $(1+N_i)r^{-w}$,
composed at entrance with the initial row matrix.
Its inverse costs $Cr^{4+C\delta}$ by the finite geometric
series for the strictly raising matrix. Take $\delta$ sufficiently
small against $\eta$, then $r$ large. The perturbation costs
$C_r\tau$, giving the required bounds by the inverse series.
The one-mark contraction modulo numbers gives the assertion for
$M^{\rm c}$ by iteration.

For continuity use the interpolated rows and sections, with
truncations interpolated in the same manner. On the space spanned
by the carried columns the regular multiplier is the ratio at quiet
arguments and is independent of choices of cover. Thus the slow
coordinates and the condition of zero terminal row are common
on overlapping support conventions. Locally the remainders are
continuous by Lemma~\ref{px:step}(c).

For a fixed last cube the finite-size error in $\tau$ need only
be small once. To obtain the arbitrary upper right tolerance in
\eqref{wl:split}, reserve a factor four in the inverse and lower
block estimates by taking the losses smaller and $r$ larger.
At fixed $r$ take $n$ large, $e$ small and $B$ large so that
$2r^{4+\eta/8}\|B_i\|\le1/4$. Pull back the terminal zero row
along the given prefix, writing $x_i=S_i y_i$. With $S_J=0$ use
\[
 S_i=(A_i-S_{i+s}C_i)^{-1}(S_{i+s}D_i-B_i).
\]
If $\|S_{i+s}\|\le1$, the inverse costs at most $2\|A_i^{-1}\|$
by the inverse series and the product bound $r^{-1+\eta/4}$.
Hence $\|S_i\|\le1$. Use coordinates $x_i-S_i y_i,y_i$.
Their blocks are $A_i-S_{i+s}C_i,0,C_i,D_i+C_iS_i$. They
obey \eqref{wl:split} with zero upper right block and the
original entrance section is unchanged. This is a bounded
splitting on the same three-dimensional section. Equivalently
read the final row of the transported input and multiply by the
inverse final row matrix of the three transported section columns.
This follows by iterating the invertible first block. This
description gives continuity on the carried columns across changes
of support convention. The terminal row, the norm $h_G$ and every
pin are unchanged. The same construction ends at the last available
end for a shorter prefix.
\end{proof}

\paragraph{The uniform insertion.}
For a fixed input torus with centred grid, let $U_i(x)$ be the sum
of the transported $M_y$ for the $3^{4i}$ descendants $y$ of the
site $x$ at level $i$. Use $M_y$ itself, without an initial sum over
mesh cells. It multiplies every term of the density and has zero
rough replacement. Its centre can be any site. For brevity let
$i'=i+s$. At each packet
\begin{equation}\label{px:sum}
 U_{i'}(x)=\sum_{y\mapsto x}\mathcal T_i U_i(y).
\end{equation}
The sum over all $x$ inserts $-\partial_m$ on the density. This
follows by differentiation at level zero and the fixed pins.
Above the first packet the true regular multiplier is covariant
under unit translations on the new grid, since $q_0$ divides $r$.
In particular the row of $U_i(x)$ modulo constants through three
is a multiple $a_i^{T} M$ of the scalar mass row on a cube $T$
with equal signs. Use the local frame at $x$ and absorb seam signs.
The same is true at zero by the formula for $M$. One can take
the row of the actual regular multiplier, independently of any
particular decomposition of its rough part.

\begin{lemma}\label{px:tangent}
On the cubes $U$, on the auxiliary periodic cubes and on periodic
cubes of any output side above the side floor,
including their earlier levels, the following hold with
$0<\delta<\eta/20$ and $K_r$ independent of the length and
strength range. We have
\begin{equation}\label{px:cone}
 a_i^T>0,\quad
 r^{1-\delta}\le a_{i'}^T/a_i^T\le r^{1+\delta},\qquad
 \sup_x\|U_i(x)\|_0\le K_r a_i^T .
\end{equation}
Moreover $v_i=\partial_m\mu_i>0$ and
\begin{equation}\label{px:v}
 v_{i'}=r(1+o(1))v_i,\qquad
 C_r^{-1}v_i\le a_i^U\le C_r v_i .
\end{equation}
In the first assertion of \eqref{px:v} the error tends to zero
at fixed sufficiently large $r,n$ as $e\downarrow0$, $B\to\infty$.
The comparison to $U$ uses $i\le J$. The tangent assertion
includes a first step out.
\end{lemma}
\begin{proof}
Here we require only Lemma~\ref{px:step} for the chosen packets
up to the end in use. In particular this proof is independent
of Lemma~\ref{px:mass} and the terminal integral.
The initial coefficient is one. Use \eqref{px:all} with a smaller
loss than $\delta$. If the norm bound holds up to $i$, then the
next coefficient is
$r a_i^T+O(r^4\tau K_r a_i^T)$. For the norm, add the section
bounds on each son separately. Its ratio to $r a_i^T$ is at most
\[
 C(1+\log r)^C(1+r^3\tau K_r)
                     +r^{-1+\delta}K_r .
\]
Choose $K_r$ four times the first polynomial bound, increased for
the entrance, then the floors and $e$. This proves
\eqref{px:cone}. The leading coefficient
is common to the sons. Their sections can have different offsets.

Let $d_i^T$ be the quadratic coefficient on constant spinors of
the regular multiplier of $U_i(0)$ at one on a periodic cube.
On the auxiliary cube $\mathcal A_i$ of fine side $n3^{2i}$,
\begin{equation}\label{px:true}
 v_i=d_i^{\mathcal A_i}.
\end{equation}
Indeed the regular multiplier of the sum is the negative logarithmic
derivative. Translation and division by the site count give exactly
this reading, with the subtracted body affecting only degree zero.
The logarithm exists by Lemma~\ref{px:step}. Its coefficients are
smooth in $m$ since the bare Grassmann polynomial has finite degree
at fixed lattice. By \eqref{px:all} and its section calculation,
$|d_i^T/a_i^T-1|\le C(1+\log r)^C r^{-1+\delta}+o(1)$.
This gives a positive lower bound. We give the improvement to a
vanishing relative error on $\mathcal A_i$ since a fixed $O(1/r)$ error
cannot be decreased by raising the strength.

Take a last string of $k$ packets, $R=r^k$, with $k$ fixed.
Compute the regular multiplier directly in this string.
For an arbitrary incoming mark at any offset the quadratic
coefficient at one differs from $R^{-3}c$ by at most
\begin{equation}\label{px:string}
 (C R^{-4+\delta}+o_R(1))\|\mathbf G\|_0 .
\end{equation}
Here the little error is in the joint limit of
Section~\ref{px:density}. To see this, the size expansion in
\eqref{px:all} works at ratio $R$ with a polynomial in $\log R$
absorbed in the loss. Its outgoing section gives the same coefficient
at one as in its row up to $o_R(1)$. Its incoming row equals the
original reading, using the same physical multiplier and cut,
or differs by $o_R(1)$ by Lemma~\ref{mk:read}. The larger onset
and smaller rough prefactor allow the original presentation.
This proves \eqref{px:string}. Since both calculations have the
same incoming density and the same true quiet output, division
there gives the identical regular multiplier.

Apply this to the $R^4$ ancestors of the final site. At fixed $k$
the successive row factors give
$a_i^T=R(1+o_R(1))a_{i-ks}^T$. Thus
$|d_i^T/a_i^T-1|\le C K_r R^{-1+\delta}+o_R(1)$.
For $i\to\infty$ the output side of $\mathcal A_i$ tends to infinity.
Take the joint limit first and then $k\to\infty$. This proves
$d_i^{\mathcal A_i}/a_i^{\mathcal A_i}\to1$ in this case.

We record the comparison of rows at equal depth on different
cubes. If $N$ is their shorter output side, then
\begin{equation}\label{px:compare}
 |a_i^T-a_i^{T'}|\le C_r e^{-c N}a_i^T .
\end{equation}
Compare each ancestor on a chart about its own site, in the
same frame for the two cubes. At an output with side $N_l$
take radius $N_l/32$. When passing to a son its centre moves
at most $r$ in the incoming units. Two restrictions with this
change of centre agree within a quarter of the smaller radius.
The leg and agreement tests bound the core error in size by
$C_r e^{-cN_l}$ with one extra growth allowance, as in
Lemma~\ref{mk:period}. Long or rough terms crossing the cuts
are paid by the spare tree weight of Lemma~\ref{mk:book}.
For radii of order $L_l$ or less their full norms already cost
$C_r b_l^{-\xi}$ for images, by that lemma. The initial $M_y$
has neither kind of term. For the core locality norm use the
stronger test \eqref{mk:spare} and interpolate with the size
error. Equivalently restrict each son about the parent and then
shrink the common region by a fixed fraction for this estimate.
Thus the first discrepancy, by \eqref{mk:comm} and
\eqref{px:sum}, costs at most
$C_r e^{-cN_l}a_l^T$ per site modulo numbers. On subsequent
steps use the bounded quotient map including the sum over sons,
of norm at most $C_r$ per packet. Since
$N_l=r^{(i-l)/s}N$, the series of relative costs is bounded by
$\sum_{p\ge0} C_r^{p+1}e^{-c r^p N}\le C'_r e^{-c'N}$.
The final row restriction obeys the same estimate by
Lemma~\ref{mk:read}. This proves \eqref{px:compare}.

For bounded $i$ both auxiliary sides are fixed. Use
Lemma~\ref{px:bounded} below with the actual frozen spinor numbers.
They tend to one, since $|\rho_l-1|\le b_l^{-1/2}$.
As $m\to0$, $b\to\infty$ the derivative at one tends to
the free derivative $3^i$ by \eqref{px:mobius}. The same
applies to the step out on the next auxiliary side.
At unbounded $i$ use \eqref{px:compare} between $\mathcal A_i,\mathcal A_{i'}$
at depth $i$, then the row recursion on $\mathcal A_{i'}$, and
\eqref{px:true} at both ends. Together with the bounded-depth
case this proves the first assertion of \eqref{px:v} by the
sequence criterion. The uniform comparison to $U$ follows from
\eqref{px:compare} and the fixed one-packet error. Increase $n$
initially so the latter comparison factors lie between $1/2$ and
$2$. Thus \eqref{wl:tangent} holds with $H_i=0$.
\end{proof}

\subsection{Integration at fixed depth and fixed side}\label{px:fixed}

\begin{lemma}\label{px:bounded}
Fix the depth $i$ and the final torus $T$, with the full history
of compatible grids and any signs. Let the link strengths be
between $c b$ and $C b$, and let the spinor numbers be sufficiently
close to one. Hold all these parameters fixed in the mass
derivatives. At trivial final links divide the density by the integral
of the Wilson link weight and the link pins alone, with the same
last links. Write the result as $\mathcal P$ and the free pinned
spinor integral with these spinor numbers as $\mathcal P_0$.
For $|\!m|\le m_{i,T}$ with $m_{i,T}>0$ small and for large $b$,
\[
 \sum_{k=0}^2 |\partial_m^k(\mathcal P-\mathcal P_0)|_\kappa
 \le C_{i,T}/b .
\]
The same bound holds for the difference of their negative
logarithms after division of each by its own body. The constants
are uniform in $t$ and signs. This lemma is independent of
Lemma~\ref{px:step}.
\end{lemma}
\begin{proof}
The assertion at depth zero is exact. Integrate first with the
positive link weight in the statement, normalized to probability.
At all levels below $i$ fix one tree per ternary cell, rooted
at its centre, setting the links of the tree to one. Start with
the last free level. Its gauge values at the sites prescribe
those at the centres one level down. The remaining values there
are determined by the tree links. Each change has Jacobian one
by successive left and right invariance of Haar measure. The
removed variables are independent Haar factors, since the last
frame is fixed and the spinor integral, including the draws, is
covariant. Thus the remaining measure before the weight is product
Haar. Global conjugation still acts on the entire system.

Use the excess $E_e$ of the link pin in Proposition~\avn{ind:K} of
\cite{Averaging}, on the small chart where the pin is unaltered.
For a coarse edge with value $v$ and any of its words $W_e$,
\[
 |v-W_e|^2\le C(E_e+W_{\rm loc}),
\]
where $W_{\rm loc}$ is the sum of squared chords on the two cells
and between them. Indeed the trial choice of one word in the
mean square costs at most $CW_{\rm loc}$ by filling the bounded
loops between words by faces. Add the excess and retain the
specified word, of fixed positive weight. At a minimum with
zero bare action and zero excesses every level is flat and every
coarse link equals its straight transport. In the chosen gauges
if the coarse links are one, all fine links are one. For links
inside a cell use its tree and flatness. For links between cells
continue between the two centres and compare with the straight
transport inside their union. Work on the lift for a seam.

Outside any fixed small neighbourhood of this history the link
integral is exponentially small up to a power of $b$. Indeed a
fixed lower bound on a bare chord has this cost. If the bare
chords tend to zero and the successive excesses on the small
charts tend to zero, the word inequality implies successively
that all chords tend to zero, and then that all links tend to
one in the tree gauges. Thus on the complement either a bare
chord or an excess before leaving these charts exceeds a fixed
tolerance. Globally each link density costs at most a power of
$b$ by the normalized pin formula, also after the mixture over
the repairs. For each branch integrate within distance $b^{-1/2}$
of the minimizer to bound the normalizing inverse, using the
bounded second derivatives of the mean square.

Write $x$ for the Lie algebra coordinates of the free links
remaining in the chart. There the sum of the bare action in
strength-one units and all excesses is comparable to $|x|^2$.
For the upper bound use smoothness and vanishing to second order.
For the lower bound take a null vector of the Hessian. Its bare
curl vanishes. The word inequality linearized by dividing by the
square of the displacement implies that each next bond is the
sum along a straight path, hence its curl again vanishes. Starting
at the fixed final field the tree argument for additive links
gives zero at all levels. This proves positive definiteness.

The normalizing integral of each pin in excess coordinates is
comparable to $b^{-\dim G/2}$ on this chart. At coincident words
the minimum is unique with positive Hessian by the faithful
chord. Both the quadratic bounds near the minimum and separation
away from it persist on a small neighbourhood by compactness.
Thus, for $d$ free real coordinates and $p$ the total number of
real output link coordinates of the pins, the link integral
is at least $c_{i,T} b^{(p-d)/2}$ by integrating on
$|x|\le b^{-1/2}$. Its second moment numerator on the chart
is at most
\[
 C_{i,T} b^{p/2}\int_{\mathbb R^d}|x|^2e^{-c_{i,T}b|x|^2}\,dx
 \le C'_{i,T} b^{(p-d)/2-1}.
\]
Take the chart to be a conjugation invariant ball. The integral
of $x$ on it vanishes exactly. Each component would be fixed by
the adjoint action and the Lie algebra has zero centre.

The spinor coefficient functions and their first two mass
derivatives are bounded everywhere on this finite system. On
the ball the fillings are idle and the group means are analytic.
The gap of the overlap square and the convergent expansion of
Lemma~\ref{pt:jets} give bounded second derivatives in $x$,
uniformly in $t$. Taylor's formula, the vanishing first moment
and the preceding estimates give the claimed bound including
the contribution outside the ball. At $m=0$, $z_l=1$ the free
pinned body is positive. Each successive pivot has positive
Hermitian part by Lemma~\ref{px:free} and the pin inequality,
and hence stays invertible on the segment to the identity.
Reality along this segment and the orientation of the normalized
Gaussian fix its sign. Compactness in $t$ and continuity give a
positive lower bound for small masses and the stated neighbourhood
of the spinor numbers. The bound on $\mathcal P-\mathcal P_0$
then gives the same conclusion for the true body. The finite
logarithm with constant term removed is a polynomial in the
remaining coefficients divided by powers of the body.
Differentiating this finite expression proves the last assertion.
\end{proof}

\subsection{Two derivatives and the restart of the longitudinal test}
\label{px:twice}

Here $T$ is $U$ or a periodic auxiliary cube used through its
extraction level. All estimates use the same frozen pins. We give
the details of the connected calculation because two derivatives
of an extensive scalar need not be bounded on the final scale.

Put $X=P$ or $A_\nu$ at the two respective sites in
\eqref{wl:test}. Both sites are centres through $J$. Write
$X_i$ for the singly transported mark on $U$, and denote its
coefficient on $X$ in the row through three by $b_i(X)$, unrelated
to the strength $b_i$. Use site frames centred at the insertion
to read the coefficient of the same bilinear on constant
spinors at trivial links. Denote the latter coefficient by $l_i(X)$.
Use the representatives of displacements in the centred period
box and average the two lifts at ties, with the signs on the legs.
This is a bounded linear reading on the quotient by constants.
The finite symmetries fix the lines in question under the individual
reflections, by Lemma~\ref{wl:rows}. For $0<\delta<\eta/20$
the proof of \eqref{px:cone} without the sum over sons gives
\begin{equation}\label{px:bil}
 \begin{gathered}
 b_0(X)=1,\qquad
 r^{-3-\delta}\le b_{i+s}(X)/b_i(X)\le r^{-3+\delta},
 \\
 \|X_i\|\le K_r b_i(X),\qquad
 \tfrac12 b_i(X)\le l_i(X)\le 2 b_i(X).
 \end{gathered}
\end{equation}
In fact the body at one vanishes by reflection and the final
comparison uses the one-packet error following \eqref{px:true}.
A tie in the section calculation costs $C_r e^{-cn}$ by the
exponential mean rows. The same bounds apply starting with the site
multiplier at any later level. A site polynomial in the spinors
alone multiplies the density on every field, so its entrance there
is the pair consisting of that polynomial and zero.

\paragraph{The differentiated arrays.}
Use two distinct commuting square-zero letters $u_1,u_2$, and,
on $U$, letters $p,a$ of the same kind. At the entrance multiply
the joint weight by
\begin{equation}\label{px:letters}
 (1+pP_0)(1+a A_{\nu,\xi n\Lambda e_\nu})
 \exp\left(-(u_1+u_2)\sum_y M_y\right).
\end{equation}
At level $i$ keep the coefficients in the regular logarithm
and the coefficients in individual residual members, as in
Lemma~\ref{mk:cut}. Call the resulting marks connected coefficients.
For the coefficient of $u_1u_2$ there is no factorial. The use of
the same point twice is included. The regular multiplier at a quiet
argument is the corresponding coefficient of the logarithm of the
ratio to the undecorated density at that argument. This follows
by exponentiating the regular series and using the partition rule
of Lemma~\ref{mk:book}, inductively on the packets. In particular
at one there is no derivative of a chosen presentation of a mark.

In these calculations a number in a connected coefficient can
always be separated. Indeed for letters with product $u_I$, adding
$k u_I$ to the regular logarithm multiplies the entire decorated
density by $1+k u_I$, also on rough fields. The factor commutes
with further integration. All higher connected coefficients are
unchanged. After full integration use the logarithm of the
normalized generating function on $U$. Its coefficient in $pa$
as a function of the mass is the normalized pair, since both
one-point functions vanish by reflection at every mass.
Thus pure mass numbers and numbers with just one external letter
can be discarded here. A number with both external letters must
be retained.

\begin{lemma}\label{px:connected}
Put $A_i=a_i^T$ as in \eqref{px:cone}. For $k=1,2$ let $L_{i,k}$
be the cost modulo numbers per site of the connected coefficient
with $k$ mass letters. For $k=0,1,2$ let $L_{i,k}(X)$ be the total
such cost with one additional external letter $X$. Then
\begin{equation}\label{px:cost}
 L_{i,k}\le C_r A_i^k,\qquad
 L_{i,k}(X)\le C_r b_i(X) A_i^k .
\end{equation}
With both external letters the full cost, numbers included, is
at most
\begin{equation}\label{px:both}
 C_r b_i(P)b_i(A_\nu) A_i^k
       \exp(-c \xi n 3^{J-i}),\qquad k=0,1,2.
\end{equation}
Constants are independent of $n$ above the chosen floor with
$\xi n$ sufficiently large. For the periodic cubes use only
the first estimate.
\end{lemma}
\begin{proof}
Here is the precise summation in $L_{i,k}$. Keep one place for
each letter projected to grid $i$. For one mass first sum all
descendants as in \eqref{px:sum}. For two masses propagate the
joined terms separately, sorting by the projected positions, with
multiplicity. Take the supremum over the first position of the
sum over the other, and include the weight $e^{\alpha d}$ for
their distance $d$ on grid $i$. Use either label as first, taking
the larger bound. With one external letter sum all the mass
positions, using $d$ equal to the diameter including the fixed
external position. With both external letters use the same diameter
including both and retain the weight until the end. Thus the
weighted costs dominate the costs in the statement, with
\eqref{px:both} obtained by dropping the weight. Take $\alpha>0$
smaller than a fixed fraction of the join rate. Choose $r$ large
after fixing the maximum of four letters, the growth exponents
for their joins and the rates.

To pass one packet apply the partition rule to the connected
coefficients, indexed now by disjoint nonempty sublists of letters.
The coefficient in the new logarithm or one new cover member is
the sum over partitions of the letters of the single part
$\mathbf N$ joining the old coefficients of the parts of the
partition. This follows by substituting products of letters for
single letters in the rule, or by comparing their exponential
series. A letter occurring twice kills a product. Initially the
regular logarithm in \eqref{px:letters} is linear, with no rough
replacement. Thus all connected costs of order at least two
start at zero.

In a term with at least two parts,
\[
 d_{\rm out}\le C+\sum_I d_I/r+C T
\]
where $T$ is the joining length in output units in
\eqref{e:fl-join}. Indeed follow the joining tree and cross an
identified input inside its own diameter. Hence the cost of the
term is at most $C_r$ times the product of its input costs, with
the stated weights. For detail, fix the position of one root,
or start at an external position. Choose a tree on the at most
four parts with edges between labelled sites, of total distance
at most twice the joining length plus a constant, by touring the
tree with identifications. In each succeeding part use the meeting
site as its first position. At distance $d$ from the preceding
site there are at most $C r^4(1+d)^4$ choices for its fine
position, and $e^{-c d}$ remains for this sum. If the part has
a fixed external position and the edge arrives at a mass site,
the sum over the whole part without any edge restriction is
already bounded by its weighted cost. The other positions in
each part have been summed in the input costs. There are at most
$r^4$ choices of the first root over a given output site for a
pure mass term. All these factors fit $C_r$. This also proves
the bound in the presence of a seam, since the site counts on a
torus are bounded by those on the lift.

For a single old connected coefficient modulo numbers the
contraction in (vi) is at most $r^{-3+\delta}$, using a smaller
initial loss. The ratio of exponential weights is bounded by
$e^{C\alpha}$ since $d_{\rm out}\le d_{\rm in}/r+C$.
Thus the propagation factors can be taken to be
$r^{1+2\delta}$ per site for a pure mass coefficient and
$r^{-3+2\delta}$ with one external position. With both external
positions use the full norm. The factor is then bounded by
\[
 C_r'\exp\{-\alpha(r-1)\xi n\},
\]
since $d_{\rm in}\ge r\xi n$ on every entering level.
Numbers produced in this last case can be stored with the same
positions. They propagate unchanged and do not join. Choose $n$
large enough that this factor is below $r^{-8}$.

For the pure single mass and the single external letter the
assertions are \eqref{px:cone} and \eqref{px:bil}. Divide the
weighted costs for all other sublists by the products in
\eqref{px:cost}, \eqref{px:both} without the exponential.
The singleton propagation ratios are at most
\[
 r^{-1+4\delta},\qquad r^{-1+4\delta},\qquad
 r^{-2+2\delta}
\]
respectively, by the lower bounds on the one-letter factors.
For the second ratio the worst case is one mass letter.
Every join uses only shorter sublists, with product of the same
normalizing factors at the entering level. The ratio of these
factors between consecutive levels is bounded by $C_r$. Induction
on the number of letters and summation of a geometric series
prove all the claims.
\end{proof}

\begin{lemma}\label{px:derivatives}
With
\begin{equation}\label{px:y}
 y_X=n^3/l_J(X),\qquad X=P,A_\nu,
\end{equation}
the first and second derivatives in Lemma~\ref{wl:prefix}(iv)
are bounded by $C_n$.
\end{lemma}
\begin{proof}
On the periodic auxiliary cube extract the quadratic coefficient at
one on constants from the connected coefficient of two mass letters,
divide by the number of sites, and use \eqref{px:cost}. This gives
\[
 |\partial_m^2\mu_J|\le C_r v_J^2 .
\]
Indeed summation of the site bound cancels the division exactly,
and numbers have zero quadratic coefficient. Similarly the
coefficient with one external letter at one gives
$|\partial_m^k l_J(X)|\le C_r b_J(X)v_J^k$ for $k=1,2$.
The coefficient of the external letter in the regular logarithm is
the singly transported multiplier, so these are derivatives of the
reading itself. The cut on the lifts for $l_J$ is fixed.
In particular the $y_X$ are continuous and positive by
\eqref{px:bil} and finite integration, and
$|\partial_m^k y_X|\le C_r y_X v_J^k$ by the inverse rule.

For the normalized pair take the coefficient with both external
letters in the logarithm after full integration. With $k$ mass
letters this is its $k$th bare derivative. First separate the
numbers as above. In forming the integral, each partition of
the remaining letters contributes a star, and the logarithm
takes products of at most four such integrals. The pure mass
costs now incur at most $n^4$ per part for the first position.
Apply Lemma~\ref{px:terminal} to each star. The resulting
absolute bound is $C_n b_J(P)b_J(A_\nu)v_J^k$, including $k=0$.
The potentially extensive scalar derivatives from all preceding
levels have disappeared before this use of absolute values.
Consequently $|\partial_m^k\Phi|\le C_n v_J^k$ for $k=1,2$.
Use $\partial_z=v_J^{-1}\partial_m$ and
\[
 \partial_z^2\Phi=v_J^{-2}\partial_m^2\Phi
                 -v_J^{-3}(\partial_m^2\mu_J)\partial_m\Phi
\]
to finish. These estimates use only values of the packet kernels.
\end{proof}

\begin{lemma}\label{px:restart}
The multipliers \eqref{px:y} give \eqref{wl:restart}.
\end{lemma}
\begin{proof}
Set $j=J-h$, $R=3^h$. For each $X$ run the site polynomial from
$j$ and write $\widetilde X_i,\widetilde b_i(X)$ for this second
trajectory and its row, $i\ge j$. Choose the positive number
$c_X=b_J(X)/\widetilde b_J(X)$. The mark
$Z_i=X_i-c_X\widetilde X_i$ has zero final row. On these
symmetry lines there is neither a unit nor a second row through
three. The section estimate and the first inequality of
\eqref{px:all} give
\begin{equation}\label{px:fast}
 \|Z_i\|\le C_r (3^{i-j})^{-4+2\delta}\|Z_j\|,
 \qquad
 \|Z_j\|\le C_r b_J(X) R^{3+\delta}.
\end{equation}
For the first inequality split off the row with the centred section
at every end. In these coordinates the row map is
$r^{-3}+O_r(\tau)$ with remainder entry $O_r(\tau)$,
and both entries into the remainder cost at most
$C(1+\log r)^C r^{-4+\delta}$. Pull back the final zero row
by the graph recursion of Lemma~\ref{wl:fast}. The inverse costs
at most $2r^3$, so the graphs have norm at most one for large $r$
and small $\tau$. Their forward costs are at most $r^{-4+2\delta}$.
For the second inequality use \eqref{px:bil} on both trajectories.

Divide each external mark by its own $b_J(X)$. At an end with
$S=3^{J-i}$ the two ordinary sizes are at most $C_r S^{3+\delta}$
and the difference has size at most
$C_r R^{-1+3\delta} S^{4-2\delta}$.
Joins of the original pair up to $j$ cost at most
$C_r R^{6+2\delta}e^{-c\xi nR}$ after division, by
\eqref{px:both} at $k=0$. A joined pair has bounded forward cost
including its numbers, by Lemma~\ref{pt:carry} or the geometric
sum of (vi). For joins after $j$ telescope the two factors and use
\eqref{e:fl-join}. Their total cost is bounded by
\[
 C_r R^{-1+3\delta}\sum_{S=1,r,\ldots,R}
                  S^8 e^{-c\xi n S/r}.
\]
The unjoined difference at $J$ has the same power bound without
the sum. Apply Lemma~\ref{px:terminal} and restore the factors
in \eqref{px:y}. This gives \eqref{wl:restart} with error at most
$C_n R^{-1/2}$ and
\[
 d_h=\frac{y_Py_A c_P c_{A_\nu}}{(nR)^6}.
\]
The two bounds on $d_h$ follow from \eqref{px:bil} and
$2\delta<\eta$. In particular no absolute integral estimate
on the cube of side $nR$ with a constant independent of $R$
was used.
\end{proof}

\subsection{Subtraction on a common grid}\label{px:words}

It remains to relate the cost of one insertion measured at the
centre of a cell to its cost in a word. A grid centring that
insertion need not be good for all the spectators. We use a pair
test through weight five at the distance of the first approach.
This extra weight gives the sixth power in $h_G^*$.

\paragraph{Choice of scales.}
In the original choice of $r$ include the estimates through cap
five for two fields and the four-letter estimates of
Section~\ref{px:twice}. Choose the losses in these estimates
below $\eta/100$. Take $\xi$ small as in Lemma~\ref{wl:signal},
then $n$ large with $n\xi$ integral, $n$ even and divisible by
$q_0$. Choose $e$ small after $n$, then $B$ large. All requirements
on $e,B$ for the fixed scalar and derivative tests above have this
order. The side chosen for any specified upper right block error
in Lemma~\ref{px:split} is taken before $e,B$.

For words fix a band, cap, finite list of tori, counts and
clearances as in Section~\ref{wl:finite}. Write $v$ for a spacing
in links, $v=3^i$. We may use packets of a larger ratio $r_1$
which is a power of $r$, starting at zero. Increase $r_1$ and
decrease the loss $\delta$ for this family so all losses below
sum to less than $\eta/2$, in particular $10\delta<\eta$.
Take the larger packet through a stop $v_*$ comparable to
$\Lambda$, with $v_*/\Lambda$ sufficiently small. The required
floors and smallness then hold, even for the extra fixed number
of packets in a pair test. Indeed \eqref{px:time} gives
$b_i\ge B+c(J-i)$ and \eqref{px:back} bounds the masses.
We can decrease the ratio $v_*/\Lambda$ by a fixed factor each time
a higher floor is needed. The origins are translated by multiples
of $q_0$. We take $J$ large last. In bounds by $C$ on words these
fixed choices are understood. There is no change of the original
scalar prescription.

\begin{lemma}\label{px:pairs}
In each parity there is a continuous invariant norm on the bare
physical flag for which \eqref{wl:gram} holds. At any good grid,
a unit field through $k$ has a lift by bare equations with cost
at most
\begin{equation}\label{px:size}
 C(\Lambda/v)^{k+\delta},\qquad 1\le v\le v_* .
\end{equation}
The bound is for the full mark. A corresponding norm at a shorter
scale $v$ can be defined on $U$ by a reflected pair at $Dv$ links
for a sufficiently large fixed integer $D$, whenever $v\le v_*$
and $v$ is divisible by $q_0$. A unit vector in this norm has a
lift of cost at most $C(v/w)^{k+\delta}$ at $1\le w\le v$.
One can use the same pair to compare two packet ratios at a common
end.
\end{lemma}
\begin{proof}
Apply the proof of Lemma~\ref{pt:carry} with
Lemma~\ref{px:entrance} and the packet estimates of
Section~\ref{px:cells}. The inverse row cost over a ratio $v/w$
is at most $C(v/w)^{k+\delta}$. The proof uses only the ordered
products of the inverse matrices and the remainder estimate of
\eqref{e:fl-row}. The proof for stars uses (vi) and (viii).
In particular the bounded forward cost and \eqref{pt:join} hold.
At each digit we may avoid the cell walls for all prescribed points
as in that lemma.

The free comparison in Lemma~\ref{pt:pair} can be
made with arbitrarily small error here. For a fixed packet ratio
first fix a stop on $U$ above the floors for bounded forward
transport. Its integral divided by $I_U(1)$ costs a fixed constant
by Lemma~\ref{px:terminal}. For the two-field test choose $D$
large, then $k'$ more packets so that
$C D^{2k}2^{-k'}$ is small. Take the tested spacing small enough
that there are these packets before the fixed stop and that
\eqref{mk:law} on their bounded configurations has error small
compared to $D^{-2k}/k'$. The remaining active terms after
$k'$ packets have bounded transport to the fixed stop. This gives
the comparison of the pair to the free form in scaled rows,
using Proposition~\ref{mk:separated} for the free pair. The scalar
term is read exactly since $[1]_U=1$. No positivity of the
interacting density on general links enters.

The inverse free pairing, the equation graph and the comparison of
residues in Lemma~\ref{pt:pair} now apply. In fact every support
of a bare equation is separated from the other stencil in these
tests. Full rows at any good residue are invertible, so testing
equations against a full partner forces their physical projection
to be small in scaled rows. Their dimension then gives the graph
over the source rows. The small solution of the quadratic inequality
for the residue differences in that lemma starts from the identical
entrance lists. Its induction uses only the strict weight increase
of $N_i$, translation of disjoint words and a common good shift
for three points. Thus the scaled row quotient is uniformly
equivalent to the norm of the reflected pair in every good grid.
The reversing sign in the question gives the positive free form
in the proof of that lemma. By choosing the error below half its
least eigenvalue the interacting form is positive definite.
It is Hermitian by conjugation and the midpoint reflection,
which preserves the mesh since the displacement is a mesh vector.
Average over the finite signed symmetries and conjugation.
All these pair norms are equivalent by the same argument on the
transformed axes. For two packet ratios choose $D$ large enough
for both and move the latest test earlier for both. Their actual
pair is identical. This proves the shorter-scale assertion by
killing the source rows there and pulling back the full lift.

For the fixed norm take a sufficiently small fixed displacement
$d\Lambda$ rounded to the mesh. Place the pair using an end for
which its distance in the end units belongs to $[D,r_1D+1]$.
The compact-annulus version of the same estimate applies. It gives
\eqref{px:size} on $U$ by pulling back the lift. The norm of the
bare coefficients in the bounded entrance basis of
Lemma~\ref{px:entrance} is at most $C\Lambda^{k+\delta}$.
For a different period use \eqref{mk:comm} and telescope at the
first discrepancy. The cost at $w$ is bounded by
$C(\Lambda/w)^{k+\delta}e^{-c\Lambda/w}$ on a common lift,
and the subsequent propagation is bounded. This proves the same
upper bound by summing the series. With several fields at fixed
clearance the first join costs only a bounded sum by
\eqref{pt:join}. Use Lemma~\ref{px:terminal} at the common stop.
This proves the word bound and hence equivalence of norms obtained
from any two fixed admissible pairs, by testing each pair with
vectors bounded in the other norm. The same proof works for
different fixed caps on a common subspace.

The pair distances used to define the norm can be fixed for each
cap before choosing spectators. Indeed for $U$ alone (at every
fixed earlier stop) the constants for the last integral can be
taken independent of the upper band. For sufficiently high $b_J$
use the fixed-side proof of Lemma~\ref{px:terminal} directly at
that stop with divisor $I_U(1)$. The remaining strengths lie in
one fixed band. For the two special lines of \eqref{px:y} use
the original ratio and an earlier end at bounded distance from
$J$. By \eqref{px:bil} the norm of $X$ is comparable to $l_J(X)$
there, since the scalar and source rows of these types below or
at three are absent except for $X$ itself. This gives the required
two-sided norm bound for $y_X X$.

To impose compatibility on the whole flag, give the unit norm one.
At each new grade take the orthogonal complement of the previous
space in its new averaged pair form, use that form on the
complement and retain the old norm on the old space. This is
equivalent to the new form by the preceding equivalence and a
finite induction. Every choice is invariant and continuous by
finite integration and the positive lower bounds. The reflection
bound for the original nonaveraged pair at that cap survives
the equivalence. For $k=0$ the lift is just the unit.
\end{proof}

\begin{lemma}\label{px:move}
Put $H=h_G^*(u)$ for the insertion $G$ in
Section~\ref{wl:finite} and $G^\circ=G-[G]_U$. At a spacing
$v\asymp u$ below the pair floors, in any common good grid
of the larger ratio, there is a lift of $G^\circ$ by bare
equations of cap five such that its costs at $w\le v$ are at most
\begin{equation}\label{px:moved}
 C H\Lambda^{2\delta}(v/w)^7 .
\end{equation}
One may decrease $v/u$ by any fixed factor, with a change in $C$.
At later usable spacings the cost is bounded by
$C H\Lambda^{2\delta}$. The bounds also hold on the other
periods. The coefficients of the added equations in entrance units
cost at most $C\Lambda^C |g|$.
\end{lemma}
\begin{proof}
Use first a common end $v$ of the two ratios, divisible by the
mesh, with the pair of Lemma~\ref{px:pairs} through five at
displacement $Dv$ on $U$. Choose $v$ a fixed small multiple of
$u$ up to rounding by a packet. For bounded $u$ use the entrance
directly. By \eqref{px:lower},
\begin{equation}\label{px:floor}
 H\ge c u^{-6}|g|.
\end{equation}
On the centred grid of the original ratio the cost of $G^\circ$
at $w\le v$ is at most $C H(u/w)^6$, including its number.
Indeed the reference expectation of the carried mark is zero.
Any representative modulo numbers has divided expectation bounded
by $C$ times its cost, by forward transport to $J$ and
Lemma~\ref{px:terminal}. This bounds the number to be restored.

Take physical partners of unit shorter-scale norm through five at
$Dv$ along one axis. They too are centred at every step to $v$.
Use their lifts of Lemma~\ref{px:pairs}. Earlier joins have total
cost at most
\[
 C H\sum_{w\le v}(v/w)^{12}e^{-cDv/w}\le C' H .
\]
The unjoined cost at $v$ is at most $CH$. A partner divergence
hitting $G$ has at most a polynomial cost in $v$ times
$|g|e^{-cDv}$ by Lemma~\ref{px:entrance}, absorbed by
\eqref{px:floor}. Thus every such actual pairing of $G^\circ$
is bounded by $C H$.

Now change to the desired good grid, first on $U$. Up to $v$
subtract the full list through five, with the successive pullbacks
in Lemma~\ref{pt:fit}, ending at $v$. The initial insertion has
norm $C|g|$ by the centred expectation bound. This gives a
combination $Q'$ of physical and equation columns with residual
cost at $w\le v$ at most $C|g|w^{-6+\delta}$. Explicitly, a
zero-row remainder contracts after subtraction at the next end by
$r_1^{-6+\delta}$, and future subtractions cost a relative geometric
sum with ratio $r_1^{-1+2\delta}$. This also bounds the bare
coefficients of $Q'$ by $C|g|$. The partners just used are good
in this grid because their displacement is a multiple of $v$.
Pairing the residual with them costs $C|g|v^{-6+\delta}$ by
the same first-join sum, allowing a factor $(v/w)^{12}$.
It follows that the physical class of $Q'$ has shorter-scale
norm at most
\[
 C(H+|g|v^{-6+\delta})\le C H\Lambda^\delta ,
\]
by the inverse pair matrix. Lift this class by the shorter-scale
bound in Lemma~\ref{px:pairs}. Add the lifted class to the
residual. The result differs from $G^\circ$ only by equations.
This proves \eqref{px:moved} on $U$, as well as the polynomial
bound on the equation coefficients, since $H\le C|g|$ by (vi).
Bounded forward transport gives the later bound.

For another period apply \eqref{mk:comm} to this signed expression
on the common lift. Up to $v$ the discrepancy at $w$ costs
\[
 C H\Lambda^{2\delta}(v/w)^7 e^{-c\Lambda/w}.
\]
The entrance discrepancy costs $C |g|\Lambda^C e^{-c\Lambda}$.
For later steps drop $(v/w)^7$. The sums are bounded by
$C H\Lambda^{2\delta}$ using \eqref{px:floor} and the bounded
forward cost. This proves the assertion. The entire comparison
used the original $h_G$ only for a centred cell on $U$.
\end{proof}

\begin{lemma}\label{px:replace}
With the norms of Lemma~\ref{px:pairs}, the estimates
\eqref{wl:far} and \eqref{wl:near} hold with $h_G^*$.
\end{lemma}
\begin{proof}
Normalize all the spectators to one. We may suppose $|g|>0$.
Use a common good grid for the insertion, the fields and the
finite set of partners used for the projection. All estimates hold
on adding any fixed finite number of partners by choosing the
larger ratio for that test. The prescribed partner distances and
the smaller norms do not change, by Lemma~\ref{px:pairs}.

For $u\ge C_0\log\Lambda$ add the equations of
Lemmas~\ref{px:pairs} and~\ref{px:move}. On expanding the
operators under the integral, a total derivative at a disjoint
stencil integrates to zero unless it differentiates the multiplier
$G$. In the latter case the cost is bounded by
$C|g|\Lambda^K e^{-cu}$ for a fixed $K$ by
Lemma~\ref{px:entrance}, bounded forward transport and the
terminal bound. In this argument the other differentiated columns
are bounded in bare coefficient units. The estimate covers several
derivatives hitting the same walk by spending half the exponent.
A divergence added at $G$ with no $G$ multiplier left gives zero
exactly. By \eqref{px:floor}, increasing $C_0$ makes this error at
most $C H\Lambda^{-2}$, also on testing against the fixed
partners. For bounded-support columns in the far case the contact
is absent altogether.

If $u\ge\Lambda/\log\Lambda$, take $v$ in
Lemma~\ref{px:move} smaller than the minimum separation by a
fixed factor. For the empty word take $u=\Lambda$. The product
bound at $v$ is
$C H\Lambda^{2\delta}(\Lambda/v)^K$, with a fixed exponent
depending on the family. Sum the earlier joins using
\eqref{pt:join}, with the earlier polynomial growth of
\eqref{px:size}, \eqref{px:moved}. This costs the same order.
Carry the resulting stars to the common stop and apply
Lemma~\ref{px:terminal}. Since $\Lambda/v\le C\log\Lambda$
this proves \eqref{wl:far}.

For the near case let $x_i$ be the nearest centre and let $k$ be
its weight in the orthogonal decomposition. First suppose $k>0$.
Project the actual product $G_z^\circ H_i(x_i)$ on the reference
cube onto the physical columns through $k$ at $x_i$, by matching
all its words with the fixed reflected partners of this cap.
Use the mesh translate of this system at every centre. The
pair matrix is invertible by \eqref{wl:gram}. The resulting map
uses no other field or period.

To estimate its error, first take $u\ge C_0\log\Lambda$.
At $v\asymp u$ the group has cost
\[
 M=C H\Lambda^{2\delta}(\Lambda/u)^{k+\delta}.
\]
Indeed use the product bound there and sum the earlier joins
using the factor $e^{-cu/w}$ at a first join up to $v$.
For earlier scales the costs have at most a fixed polynomial
increase in $v/w$. This includes separate factors before a first
join. In a bounded number of further packets the centres are in
one common cell by goodness at $x_i$. This costs a fixed factor
since $u<\Lambda/\log\Lambda$. Apply the proof of
Lemma~\ref{pt:fit} there with $h=u/\Lambda$.
For precision, pure multipliers at the common place form one
multiplier with summed growth, and terms with a rough replacement
still separate cost $r_1^{-L}$ per additional packet before
absorption, for fixed $L>k+2$ by (ix) and the choice of the
stop. Pull back the successive full row subtractions to that
stop. After absorption the residual at $w$ costs
$CM(w/u)^{-k-1+\delta}$. A first join with a spectator or a
difference of periods uses this signed residual and costs in
addition at most $C(1+\Lambda/w)^K e^{-c\Lambda/w}$.
Before absorption use the earlier polynomial bounds instead.
The resulting geometric sums and the unjoined terminal term
are at most $CMh^{k+1-\delta}$. Equations in the subtracted
list integrate to zero against the distant partners and spectators.
The change from this subtraction to the prescribed partner fit
costs the same by the inverse pair matrix and the word bound.
The preceding contact errors enter both the words and that
matrix solve with bounded factors. Thus the total is at most
\[
 C H\Lambda^{2\delta}(\Lambda/u)^{k+\delta}
                     (u/\Lambda)^{k+1-\delta}+CH\Lambda^{-2},
\]
which gives \eqref{wl:near}.

For $u<C_0\log\Lambda$ keep the original product, including
coincidences, at cost $C|g|\Lambda^{k+\delta}$. Carry it to
a common cell at spacing comparable to $u$, with bounded
forward cost. Apply the same projection estimate. The ratio of
the resulting bound to $H u/\Lambda$ is at most
$C\Lambda^{2\delta} u^{k+6}$ by \eqref{px:floor}. This fits
$C\Lambda^\eta$ for large $J$. In particular no division by
the distance of overlapping stencils is involved.

If $k=0$, remove the unit field. The other points, if any, are
at fixed clearance from $z$ for large $J$. Use \eqref{wl:far}
with their new distance $u'\asymp\Lambda$, retaining the bound
$C\Lambda^{3\delta} h_G^*(u')$ since the ratio $\Lambda/u'$
is bounded. On the original centred run, (vi) gives
$h_G(w)\le C(w/u)^{-3+\delta} h_G(u)$ for $w\ge u$ by packet
rounding. Splitting the maximum at $u$ therefore gives
$h_G^*(u')\le C(u/u')^{3-\delta}H$. This proves the required
bound with zero replacement.

Finally average each projected map over the finite actions on its
input, displacement and output, conjugating scalars for the
antilinear maps. The same estimates hold for the transformed
tests. The simultaneous symmetry actions and reversal preserve the
norm. The insertion is even, so no permutation sign is introduced
in moving it past the fields. The averaged map is equivariant,
real linear in the insertion, and continuous by finite integration
and the continuous inverse of the partner matrix. Its restrictions
on earlier orthogonal summands are retained as the cap is increased.
This proves the lemma.
\end{proof}

\begin{lemma}\label{px:exchange}
At $t=m=0$ the physical multiplication flag of
Lemma~\ref{px:entrance} may be used for the transposed
representatives of Proposition~\ref{P:fields}(f). The change
from a list using \eqref{pt:actioncolumn} can be made filtered,
fixing the unit, commuting with the lattice actions and preserving
all the limits of separated words.
\end{lemma}
\begin{proof}
Call the two lists the cell list and the product list. Work first
with the operators of Lemma~\ref{pt:jets} on both lists, with the
same convention for the physical letters and exterior signs.
Their leading rows and finite actions agree. On disjoint supports
their words are precisely the words of the transposes on $1$ by
\eqref{pt:transpose}. This also applies to mixed words. The
proof of Lemma~\ref{px:pairs} applies directly to each operator
list, using Lemma~\ref{pt:jets} and the entrance product estimates
of Lemma~\ref{pt:comparison} for the cell list. For the product
list, the only changed column uses a fixed product of stencils,
so its entrance and contact estimates are those of
Lemma~\ref{px:entrance}. Equivalently the two lists can be
carried with their own equations. Their mixed words at fixed
clearance are bounded by the product of their pair norms.
Indeed each lifted factor has \eqref{px:size} on a common good
grid and all first joins have the estimate \eqref{pt:join}.

For each weight $k>0$ take the orthogonal increment of the cell
list in its invariant pair norm. Fit a unit vector of this
increment against the fixed partners of the product list through
$k$. Its fitted norm is bounded by the inverse pair bound and
the mixed estimate. Its bare coefficients in the bounded basis
of the cell list cost at most $C\Lambda^{k+\delta}$ by the
inverse transport in Lemma~\ref{px:pairs}. Thus
Lemma~\ref{pt:fit} at $h=1/\Lambda$, applied in the product
list to this single input, bounds its replacement error by
$C\Lambda^{-1+2\delta}$ against arbitrary bounded separated
spectators of either list. In this application the input is
the original local operator. No equation is needed at its
position until fitting. The proof of the fit needs only the lift
bounds for the spectators, so the mixed estimate suffices.
Average the map over the finite symmetries on the operators,
including the chiral rotation at this endpoint, and use the
identity on the unit. Sum on the orthogonal increments.

It follows by telescoping that the difference of every fixed
word on bounded vectors tends to zero. In particular this holds
for a common reflected pair through the cap. Its lower bound
on the cell list and upper bound on the product list give a
uniform lower bound on the map. Equality of dimensions gives a
filtered isomorphism. The same argument applies if the product
stencils are changed within the choices of Lemma~\ref{pt:jets}.
At weight three we can keep identical operators on the common
subspace. After transposition this includes $P,A_\nu$.

To fix this change at a given overlap strength independently of
the physical lattice, take the last packet end of \eqref{px:time}
above a fixed sufficiently high floor and use its reference cube
for all fits. The ratio $L(b)/\Lambda$ then ranges in a compact
positive interval. Along any compatible family with lengths
comparable to $L(b)$ the clearance and period hypotheses are
unchanged after adjusting the fixed constants. The given overlap
representatives of each fixed field have bounded pair norms by
their convergent reflected words and Proposition~\ref{P:partition}
for the divisor, as in Proposition~\ref{wl:conditional}.
Thus the fitted representatives have the same limits. The fits
on earlier increments are kept on increasing the cap.
\end{proof}

\begin{proposition}\label{px:conclusion}
Lemma~\ref{px:step} implies Lemma~\ref{wl:prefix} with the
conventions of Sections~\ref{mk:sec} and~\ref{pt:bare} and the
choice of physical columns in Lemma~\ref{px:entrance}.
\end{proposition}
\begin{proof}
Use \eqref{px:time}, Lemmas~\ref{px:mass} and~\ref{px:tangent}
for (i). For (ii) use Lemmas~\ref{px:split}, \ref{px:pairs}
and~\ref{px:replace}. Lemma~\ref{px:terminal} proves (iii).
Equations~\eqref{px:bil}, \eqref{px:y} and
Lemmas~\ref{px:derivatives}, \ref{px:restart}, \ref{px:pairs}
prove (iv). The extra choices for a family affect neither the
mass extraction nor the scalar velocities. The conclusions for
Wilson's gluino now follow by Proposition~\ref{wl:conditional}
and Corollary~\ref{wl:both}.
\end{proof}

\subsection{Transport on the surviving interval}\label{wl:transport}

We first remove the three scalar coordinates at once. We work at
fixed $J$. All constants in estimates of words below can depend on
the family and the fixed strength band. The scalar equations are
independent of that family.

\begin{lemma}\label{wl:fast}
There are continuous real $a_M,a_W,a_K$, bounded independently of
the length of the prefix, for which
\begin{equation}\label{wl:fastmark}
 G=F-a_M M^{\rm c}-a_W W^{\rm c}-a_K K,\qquad
 h_G^*(u)\le C u^{-5+\eta}\quad(1\le u\le\Lambda).
\end{equation}
\end{lemma}
\begin{proof}
At $J$ impose $x_J=0$ in the scalar coordinates. Pull this condition
back as a graph $x_i=S_i y_i$. The recursion is
\[
 S_i=(A_i-S_{i+s}C_i)^{-1}(S_{i+s}D_i-B_i).
\]
If $\|S_{i+s}\|\le1$, then
$\|A_i^{-1}S_{i+s}C_i\|\le r^{-1+\eta/4}$.
For $r$ large the inverse in the recursion costs at most
$2r^{4+\eta/8}$. The bound
$2r^{-1+\eta/4}+2r^{4+\eta/8}\epsilon_0<1$ gives induction
from $S_J=0$. On the graph the next remainder costs at most
$r^{-5+\eta/8}$ times the present one. Take $(a_M,a_W,a_K)$ to
be $x_0(F)-S_0 y_0(F)$, since the three entrance columns have zero
remainder. This gives the bound at packet ends and then for all $u$
by changing the constant by a power of $r$. Taking the maximum in
$h_G^*$ preserves this bound. All inversions are on real coordinates
and separated from singularity.
\end{proof}

Let $w$ vary along
\begin{equation}\label{wl:ode}
 \frac{dm}{dt}=-a_M,\qquad \frac{d\log b}{dt}=-a_W .
\end{equation}
The equations exist locally in either direction by continuity.
The path is taken only through the open region of surviving parameters.
We also use a second path, variation of $m$ at fixed $b,t$.
Write $l$ for the parameter on either path and $\rho=5,3$
respectively.

\begin{lemma}\label{wl:transportlemma}
There is a linear equation $dH/dl=\mathcal L_w H$ on the
representatives preserving the unit, filtration, lattice symmetries
and reversing reflections. Along its solutions,
\begin{equation}\label{wl:integrated}
 \left|\frac d{dl}[H_1\cdots H_k]_x\right|
 \le C\Lambda^{4-\rho+4\eta}\prod_i |H_i|_w .
\end{equation}
The same estimate holds for the empty word. Over any segment of length
$D$ with $D\Lambda^{4-\rho+4\eta}\le1$, both transport and its
inverse are bounded between the respective norms by a constant
independent of $J$.
\end{lemma}
\begin{proof}
At fixed representatives use \eqref{wl:diff} and differentiate
the divisor. Translation by a mesh period preserves the empty
insertion on $U$, since seams can be moved by spin signs. The numbers
of cells have ratio $V_x/V_U$. Hence the result is minus the sum
of centered insertions. The insertion in the first case is $G+a_K K$,
and in the second $M^{\rm c}$. On the first path $K$ contributes
only if the cell meets a support, by the equation identity.
There use \eqref{wl:near} at bounded $u$, where $h_K(u)$ is
bounded by the entrance and fixed-packet bounds. Equivalently
one can project the differentiated local representatives there.

For the remaining insertion $H'$ we have
$h_{H'}^*(u)\le C u^{-\rho+\eta}$ by
Lemma~\ref{wl:fast} or Lemma~\ref{wl:prefix}(ii).
Summing \eqref{wl:far} over at most $C\Lambda^4$ cells costs
at most
$C\Lambda^{4-\rho+2\eta}(\log\Lambda)^\rho$ times the product of
norms. For each field sum the replacements in \eqref{wl:near} over
all displacements with $u<\Lambda/\log\Lambda$, including the
equation contacts in the first case. These displacements form
identical sets at every mesh vertex on every torus for large $J$.
They define $\mathcal L_w$, with the plus sign to cancel the
derivative of the weight. Use the orthogonal splitting of the
filtration at $w$, and extend by linearity. The replacement on
each summand lies in its own cap, so this is a filtered map.
The sums commute with the symmetries by equivariance of the
replacements and of the balls. For a field in the summand of
weight $k_i$ and a dyadic shell of radius $u$, the error factor is
\[
 C\Lambda^\eta u^4 u^{-\rho+\eta}
 (\Lambda/u)^{k_i}(u/\Lambda)^{k_i+1}
 = C\Lambda^{-1+\eta}u^{5-\rho+\eta}.
\]
Summing the shells proves \eqref{wl:integrated}. Orthogonal
projection costs one and there are only finitely many summands.
The multipliers in this proof are differentiated only through the
linear equation, since the representatives are fixed.

The equation has continuous coefficients on each finite path.
Apply the estimate to the reflected pair of one solution on $U$.
Call its value $q(l)$. By \eqref{wl:gram},
$|q'|\le C\Lambda^{4-\rho+4\eta}|q|$.
A nonzero solution never vanishes, and the same lower bound shows
that its pair never vanishes. Integrating the logarithmic bound in
both directions and applying both sides of \eqref{wl:gram} proves
the norm bounds. This argument needs no sign for a Wilson
Pfaffian at general links.
\end{proof}

\subsection{Choosing one pair of bare strengths}\label{wl:choice}

Denote the Wilson strength by $v$. We now fix the constants used
at all strengths. First choose $\eta,r,\xi,n,e$ in the order
of Lemma~\ref{wl:prefix}, imposing the restrictions in the proofs
of Lemmas~\ref{wl:inverse}, \ref{wl:signal} and~\ref{wl:fast}.
Choose $R$ for Lemma~\ref{wl:signal} and then $B$ sufficiently
large for its error and for those lemmas. In particular require
$C/B<e/2$ in Lemma~\ref{wl:prefix}(i) at the massless end.
The lower floor $B$ is also used when comparing paths that
end at different masses. The next constants are fixed before $v$.

Define the adjacent difference
\[
 g_U=\log I_U(1)-81^{-1}\log I_{3U}(1)
     =-81^{-1}\log[1]_{3U}.
\]
By \eqref{wl:volume},
\begin{equation}\label{wl:adj}
 |g_U-\mathcal G(b_J)|\le C_n,\qquad
 \mathcal G(y)=\frac{40g}{81}\log y+\frac{80q}{81}\log\log y .
\end{equation}
The extensive factors cancel, since $V_{3U}=81V_U$.
For the power of $b_J$ the difference is
$-(3n^4-1)g/2+(243n^4-1)g/162=40g/81$.
This calculation uses the same strength coordinate on both tori.

Choose $B_1>B$ with $f(B_1)>f(B)+2C_0+1$, and choose
$B_m>B_1$ with $\mathcal G(B_m)>\mathcal G(B_1)+2C_n+2$.
Choose $B_a>B_m$ with
$f(B_a)>f(B_m)+2C_0+\log r+1$.
Finally take $B_2>B_a$ with
$\mathcal G(B_2)>\mathcal G(B_a)+2C_n+2$.
Allow an enlarged fixed upper bound $B'$ with
$f(B')>f(B_2)+2C_0+1$. These choices use unboundedness only.
Set
\begin{equation}\label{wl:J}
 J=\max\{j\in s\mathbb N_0:
       \log L(v)-j\log3\ge f(B_m)+C_0\}.
\end{equation}
Then $J\to\infty$. At $t=1,b=v$ Lemma~\ref{wl:inverse}
gives the interval of masses, and every mass in it has
$B_m\le b_J\le B_a$ by \eqref{wl:clock} and maximality in
\eqref{wl:J}. Thus there is a unique $m_c(v)$ in this interval
satisfying \eqref{wl:test}. By \eqref{wl:reverse} it obeys
\[
 |m_c(v)|\le C/v+e(2/r)^{J/s}\le C'/v,
\]
since $v\le B_a+d_+J/s$. This is the interval for the fixed
stopping rule, irrespective of the shapes to be compared.

\begin{lemma}\label{wl:exit}
For all sufficiently large $v$ a solution of \eqref{wl:ode} from
$(1,v,m_c(v))$ continues down to $t=0$, with $B_1<b_J<B_2$
and $|\mu_J|<e$. At its endpoint $(0,\beta,m_*)$,
\[
 |m_*|\le C\Lambda^{-2+5\eta},\qquad |\beta-v|=O(J+1).
\]
\end{lemma}
\begin{proof}
Work up to a first boundary. No earlier mass can be on the
boundary since the next packet would exceed $2e$. Strengths
at earlier ends exceed $b_J$ by \eqref{wl:clock}.
On the segment reached, Lemma~\ref{wl:transportlemma} gives a
change $O(\Lambda^{-1+4\eta})$ of $[1]_{3U}$. By \eqref{wl:adj}
this number is bounded below on the fixed band, so $g_U$ changes
by $o(1)$. The margins in the choices of $B_m,B_a,B_2$ exclude
both strength boundaries.

Transport the two normalized bilinears from the starting point.
Through weight three each of their symmetry classes occurs once,
by Lemma~\ref{wl:rows}. Thus at any later point they are scalar
multiples of the normalized bilinears there. These scalars are
bounded above and away from zero by the two norm bounds of
Lemma~\ref{wl:transportlemma} and Lemma~\ref{wl:prefix}(iv).
Their pair starts at zero. Consequently
\begin{equation}\label{wl:smallphi}
 |\Phi|\le C\Lambda^{-1+4\eta}
\end{equation}
throughout, excluding the mass boundary by
Lemma~\ref{wl:signal}. These estimates apply also at a limit
point. At each finite $J$ the real velocities in $(\log b,m)$
are bounded, and $b$ stays comparable to $v$. A finite endpoint
strictly inside the region permits local continuation by Peano's
theorem. This proves existence to $t=0$. The crude strength
bound follows by summing the packet drops at the two ends.

At $t=0$ keep $\beta$ fixed. Since $b_J>B_1$,
$\log L(\beta)-J\log3>f(B)+C_0$.
The mass interval for this strength reaches $J$ with
$B\le b_J\le B'$ for every mass in it by \eqref{wl:clock}.
It contains zero by the massless estimate applied successively.
There \eqref{wl:zero} holds exactly. Both $m_*$ and zero have
$|\mu_J|<R^{-1/10}$ by \eqref{wl:smallphi} and the sign bound,
for large $J$. The secant estimate of Lemma~\ref{wl:signal}
gives a fixed strictly positive lower bound on $\partial_z\Phi$
throughout the intervening segment. Thus the change of $\mu_J$
is at most $C\Lambda^{-1+4\eta}$. Use \eqref{wl:reverse}
to obtain the stated bound on $m_*$.
\end{proof}

\subsection{The limits}\label{wl:final}

\begin{proposition}\label{wl:conditional}
For each large Wilson strength $v$
use \eqref{wl:J}, \eqref{wl:test} and fix any one of the paths
of Lemma~\ref{wl:exit}. Put $L_{\rm W}(v)=L(\beta)$ for its
overlap endpoint. Then $L_{\rm W}(v)\to\infty$.
For $\ell/L_{\rm W}(v)\to c\in(0,\infty)$ the limits of
Propositions~\ref{P:partition} and~\ref{P:fields}(b) are the same
for Wilson's gluino at $(v,m_c(v))$. The field identifications can
be taken filtered, independent of the torus, preserving the unit
and intertwining the signed lattice symmetries and reversing
reflections.
\end{proposition}
\begin{proof}
The scalar prescription for the path uses $v$ only. It works at
each large $v$ without inverting a matching function across a
change of $J$. Since $\log b$ has bounded velocity,
$\beta\to\infty$. By \eqref{wl:clock} and the fixed band,
$L(\beta)/\Lambda$ is bounded above and below. Thus the same
holds for $\ell/\Lambda$. There are only finitely many possibilities
for the latter ratio since $\ell=3^i5^p$ with bounded $p$.
All prescribed fixed shapes therefore give families of the stated
kind. One may work successively on subsequences of constant ratio.

Start at $(0,\beta,0)$ and transport first to $(0,\beta,m_*)$
and then to $(1,v,m_c(v))$ along the reversed path. The lengths
are at most $C\Lambda^{-2+5\eta}$ and one, respectively. By
Lemma~\ref{wl:transportlemma} the cost for a product of bounded
fields in the initial norms, including the empty product, is
\begin{equation}\label{wl:cost}
 C\big(\Lambda^{-2+5\eta}\Lambda^{1+4\eta}
                 +\Lambda^{-1+4\eta}\big)=o(1)
\end{equation}
in the normalization by $U$. The linear maps are invertible by
the reverse equations. The construction of the replacements only
uses the chosen fields through the cap of the replaced summand.
One may use the same maps for all smaller caps by restriction.
For increasing caps, fix the construction successively on each
new quotient by choosing a complement to the preceding summands
and retaining the previous replacements there. Indeed the estimates
on the smaller summands already hold with arbitrary fixed spectators.
Equivalently use a common increasing sequence of finite caps and
the orthogonal splitting of one compatible norm on the flag.
For the limit it suffices to use caps increasing by a diagonal
choice, since any finite set of word tests has the same scalar
path.

Let $V$ be the lattice of shape $x_0$ in units $\ell$.
On the overlap side, $I_U(1)/I_V(1)^{V_U/V_V}$ tends to a positive
number by Proposition~\ref{P:partition}, since $U$ has a fixed
shape on this subsequence and four minus signs. The same is true
of the reciprocal raised to $V_V/V_U$, namely $[1]_V$.
It follows from \eqref{wl:cost} that the Wilson value of $[1]_V$
has the same positive limit. Thus passage to the divisor of
Section~\ref{S:tori-def} is continuous at both ends. No division
by a periodic partition function is required.

The overlap representatives $\mathsf C_\beta A$ of a fixed field
have bounded initial norms by \eqref{wl:gram} on their reflected
pairs and the convergence on $U$ in Proposition~\ref{P:fields}.
Here the reflected representatives are taken with the lattice
action as in Lemma~\ref{L:sym}. The distance $d\Lambda$
corresponds to a fixed nonzero distance on each subsequence.
Apply \eqref{wl:cost} to these fields. This gives exactly the
claimed limits at the original points, since all possible ratios
have the same answer after changing divisor. At the Wilson end
take lattice walls at the midpoints between successive mesh
planes. Since $q_0$ is odd, they lie halfway between site planes,
as required by Lemma~\ref{L:layers}. Reflection preserves the mesh.
In a cell test the widths $3^{-k}\ell$ are multiples of $q_0$
for sufficiently large compatible lattices. The origin of the
grid may be rounded to such a midpoint. A field with fixed positive
clearance and bounded support at each cap stays in the specified
half for large $\ell$. The two signs of the reversing reflection
differ by parity and the transport commutes with both.
\end{proof}

\subsection{Coverage of the sizes}\label{wl:coverage}

\begin{corollary}\label{wl:both}
Every overlap sequence with
$\ell/L(\beta)\to c>0$ admits Wilson strengths $v\to\infty$
with $\ell/L_{\rm W}(v)\to c$ on the same lattices.
Two choices of paths in Proposition~\ref{wl:conditional} give
lengths with ratio tending to one.
\end{corollary}
\begin{proof}
\emph{A forward comparison.}
Start at $(0,\beta,0)$ with $J$ chosen by \eqref{wl:J} using
$\beta$ in place of $v$. The same band argument applies since
the initial mass survives and \eqref{wl:zero} holds.
Equations \eqref{wl:ode} reach $(1,v,m')$ with strength in
the interior band at $J$. At this fixed $v$, let $m_J^*$ be
the unique Wilson root for that stop. The entire interval is
available by the same clock margins as at the end of
Lemma~\ref{wl:exit}. That proof, now using $m_J^*$ in place
of zero at the final end, gives
$|m'-m_J^*|\le C\Lambda^{-2+5\eta}$. Hence \eqref{wl:cost}
holds between the initial overlap point and $(1,v,m_J^*)$.
The velocities imply $v\to\infty$.

\emph{Two stops at one Wilson strength.}
Write $J'$ for the stop actually prescribed at $v$. Both
$\log L(v)-J\log3$ and $\log L(v)-J'\log3$ lie in a fixed
compact interval by \eqref{wl:clock}. Thus $|J-J'|$ is bounded.
Let $j\le k$ be the two stops in increasing order. Denote their
test cubes by $U_j,U_k$ and roots by $m_j^*,m_k^*$.
The larger stop's root is in the smaller interval, by the common
prefix prescription. At the larger root there is a comparison
\eqref{wl:cost} with a massless overlap point in units $3^k$,
either the forward comparison above or the backward one in
Proposition~\ref{wl:conditional}.

We spell out the comparison of normalizations. At this root the
ratio
\[
 I_{U_j}(1)\, I_{U_k}(1)^{-V_{U_j}/V_{U_k}}
\]
is bounded above and away from zero. Indeed it is so on the
overlap side by Proposition~\ref{P:partition} and compactness of
the size range, and the empty comparison has error $o(1)$.
To apply Proposition~\ref{P:partition} to cubes of sides that are
fixed multiples of $3^k$, one may use a common unit $5^p3^k$
clearing the reference denominator, and divide the shapes by
$5^p$. The reference powers cancel. By the lower bound of
\eqref{wl:gram} at $k$ and its upper bound at $j$ on the
same reflected pair, a representative bounded in the $j$ norm
is bounded in the $k$ norm. The two distances in these units
have bounded positive ratio. On the two lines of $P,A_\nu$
we use exactly the same polynomials. Carry the $j$-normalized
pair on $U_j$ back by the comparison for $k$. The inverse norm
bound applies, and the overlap value is zero by
\eqref{wl:zero} and the one-copy property in Lemma~\ref{wl:rows}.
Thus $|\Phi_j(m_k^*)|\le C(3^j)^{-1+4\eta}$, where $\Phi_j$
denotes the test with stop $j$. Lemmas~\ref{wl:signal}
and~\ref{wl:inverse} give
\[
 |m_j^*-m_k^*|\le C(3^j)^{-2+5\eta}.
\]
The mass segment between them is in the $j$ interval, where
the enlarged band is valid. Lemma~\ref{wl:transportlemma}
therefore compares the empty words to $o(1)$ for every fixed
shape with divisor $U_j$. This also holds with divisor $U_k$
by the positive bound just proved.

\emph{Determining the size.}
We show that the two overlap endpoints must have asymptotically
equal lengths. For $a>0$ let $G(a)$ be the limiting adjacent
difference on antiperiodic sides $n\ell,3n\ell$ when
$\ell/L(\beta)\to a$. It exists and is continuous by
Proposition~\ref{P:partition}, since the divisor cancels.
Moreover $G(a)\to+\infty$ as $a\downarrow0$. To see this take
$\ell=3^J$ with $J$ a packet end and choose $L(\beta)=3^J/a$.
For each fixed sufficiently small $a$ the run at zero mass
survives by Lemma~\ref{wl:inverse} and the massless bound.
Its terminal strength satisfies
$|f(b_J)+\log a|\le C_0$, so is bounded for fixed $a$ and
tends uniformly to infinity as $a\downarrow0$.
Now use \eqref{wl:adj} with the same $C_n$ for all these bands.
If the reference requires an extra factor $5^p$ in the unit,
use the shapes $n/5^p,3n/5^p$ at size $5^p a$. They give the
same $G(a)$ by evaluating both on common compatible grids.

Take a subsequence on which $3^k$ divided by each overlap length
tends to $a_1,a_2$ respectively. Both are positive and finite by
the bands. For every $d=3^l5^p$, $l\in\Z$, $p\ge0$, compare
the adjacent differences on sides $nd3^k,3nd3^k$. These are
fixed shapes on this subsequence. The compared divided masses
have positive limits, so the preceding empty comparisons give
$G(da_1)=G(da_2)$. The set of such $d$ is dense in the positive
axis since $\log5/\log3$ is irrational. Indeed the multiples of
an irrational number modulo one have arbitrarily small nonzero
spacings by the pigeonhole principle, and positive multiples of
such a step give arbitrarily fine nets on the circle.
By continuity the equality holds for every $d>0$. If $a_1\ne a_2$,
iteration of the smaller ratio contradicts divergence at zero.
Thus $a_1=a_2$. The same argument, with a single Wilson root,
compares any two backward paths. This proves both assertions.
\end{proof}

\section{Integration on the path to Wilson's operator}\label{mt:start}

Use the ordinary run fixed in Section~\ref{px:density}. Its
strengths $\bar b_l$ satisfy $\bar b_l=b_l+O(1)$ with $b_l$
from \eqref{px:time}. In \eqref{fw:m} take $c_{l+1}$ as in
Lemma~\ref{rd:positive}. Subtract the smooth coefficient before
the face factor from $\bar b_{l+1}$. This gives the required
coefficient since $c(W/2)=1$. The corrections are bounded by
that lemma and depend on the bare strength alone. Throughout this
section the colour representation of the spinors is the adjoint.
The estimates are uniform in $t$, the initial strength, the level,
the periods above the side floor, the signs and origins and the
prescribed exterior columns. We use the constants for the group
and the metric of Section~\ref{S:setting} in the norms of Section~\ref{fw:secA}.

\subsection{The positive measure}\label{mt:links}

We need two extensions of the argument of Section~\ref{ct:positive}.
The periods used for a mass reading need have no relation to
the periods of the system in which that mass will be used.

\begin{lemma}\label{mt:positive}
Use the small face tolerances of Lemma~\ref{ct:input}, decreased
by fixed group factors if necessary. On the quiet domain, including
the repaired arguments used there,
\[
 \log m_h+\bar b_h\mathsf C_h
\]
has oscillation at most $Ck$ for changes of $k$ links and at most
$C|\Lambda_h|$ in all. The two positive ratio estimates in
Section~\ref{ct:prices}, the old face estimate and the small box
estimate of Lemma~\ref{ct:input}(i) hold without an upper bound
on the periods. The local price satisfies
$\log g_Z\le C b_h L_h^4 |Z|$.
\end{lemma}
\begin{proof}
Summing \eqref{fw:drift} gives
$\bar b_{l'}-\bar b_l\ge\delta_G(l-l')/2-C$ for $l'<l$.
The transient is summable and the inverse strength error
costs at most half the drop above the floor. Thus
Proposition~\ref{fw:mchain} applies to $\bar b_l$. Here we
use (S) through (X) of \cite[Theorem \avn{ind:main}]{Averaging} in their original
range, including the extension to odd sides in \cite[Section \onen{tw:comparison}]{One}.
The local correction $c_l W/2$ obeys the same proof on these sides.
Indeed its derivatives are bounded per incident link and the
four copies of each face cancel in exchange as in the proof of
Proposition~\ref{fw:mchain}. The old face assertion follows by
conditioning at the fixed age in Section~\ref{ct:positive}.
An edit of a single output link costs $Cb_h$ in log weight,
also for a partial system, by the last pin
\cite[Proposition \avn{ind:K}]{Averaging}. This proves the price bound.
At zero use locality of $W$.

Here are details about the volume factor in (E). Write $b=b_h$,
$L=L_h$. In the uses in \eqref{ct:resample} and \eqref{ct:ratio}
one changes the output in a union of $k$ blocks, with a free
margin of width at least $aL$ for a fixed $a>0$. The two systems
agree over the change and margin. We can start with the value
of the quiet completion throughout the interior. Indeed for
two arbitrary values take the quotient of their ratios to
this third value, with the same exterior. Use the grid of the
completion on the common region. We claim an error at most
$k b^{-10}$ in
the logarithm. Take $M=\lceil b^{30}\rceil$. In axes longer than
$4M$ divide the circle into intervals of lengths in $[M,2M]$.
Translate the divisions independently and uniformly. Omit edits
within $3L$ of a division. The expected number omitted is at most
$CkL^5/M$, so fix divisions attaining this bound. The omission
costs at most $Cb kL^5/M$ in either system.

Perform the remaining edits one rectangle at a time, starting
at the completable value. Around the edits of one rectangle use
a separating band between distances $a'L$ and $2a'L$,
$0<a'<\min(a/4,1/4)$. No earlier edit meets it. Keep whole short
axes and reflect the quiet completion in the ends of the enlarged
intervals, as in the completion argument of \cite[Section \avn{sec:indH}]{Averaging}.
The resulting torus contains the inside and band and has at most
$CM^4$ sites. If all axes are kept and the inside exhausts the free
system the ratios coincide. Otherwise (E) bounds the log cross
ratio by $Cb M^4 e^{-c a'L}$. The volume here counts the sites of
the completion. There are at most $CkL^4$ nonempty rectangles.
This proves the claim for $C_L$ large. The same proof compares
with absent columns beyond the margin. Inequalities between positive
products persist on integrating the two exteriors separately.
Thus the proof of Lemma~\ref{ct:normalized} applies. In
Lemma~\ref{ct:shrink} the change already fits in a box of side
$O(H)$ with whole short axes. Use (E) directly with $v\le CH^4$
at the older level, reflecting the comparison configuration,
in place of \eqref{fw:ext}. All later estimates there are conditional
on exterior values or concern that box.

For the oscillation assertion, (S),(D) give the volume estimate
directly. For two quiet fields $X,X'$ differing on $k$ links use
the same divisions with omission bound $Ck L/M$, counting also
edits within a fixed extra width of the cut strips. First compare
each retained piece separately from $X$. Its log ratio in the
presence of all earlier pieces differs by at most
$CbM^4e^{-cL}$ by the band argument. The same additivity, with
error $Ck e^{-c'L}$, holds for any sum with exponential agreement
on quiet fields. Indeed at each anchor retain the nearest piece
and bound the influence of the others by agreement at their nearest
distance, summing the tails beyond $L$ from edited sites.

For this last argument the pieces must preserve the quiet domain.
At a seam a face of the spliced field may be large. Apply the
filling of \cite[Lemma \avn{lem:fil-mesh}]{Averaging} with a second fixed mesh whose
identity threshold exceeds both original face bounds and whose
image lies in $K\le\rho/4$. This is the reason for the slack
in the tolerances. Only mesh cubes touching a bad face can change,
and each such face meets an edited link within fixed distance
of the new seam. The sum of the numbers of extra changes is
$O(k L/M)$. Use these repaired pieces throughout. They are still
separated by more than $4L$ and their union agrees with $X'$
except for $O(k L/M)$ links. The resulting costs are $O(b kL/M)$
by the single link estimate for $m_h$ and by agreement at the
two regular endpoints for $\bar b_h\mathsf C_h$.

For one piece reflect $X$ with padding at least $L$, keeping
the short circles, and insert the piece only in the original
rectangle. This gives two regular fields on at most $CM^4$ sites.
Use (E) for the ratio and exponential agreement for the change
of classical action, with errors bounded by $Cb M^4 e^{-cL}$
after decreasing $c$. For the latter bound sum first inside
the padding to half its depth, then the two tails from the edits.
On this torus (D1) costs at most $CM^4e^{-c b}$ after a constant
is removed. The smooth remainder costs $C$ per edit by (S) and
(\avn{ind:smoothnorm}) of \cite{Averaging}, summing agreement over distances. Adding
over at most $k$ pieces proves the assertion.
\end{proof}

Consequently a regular negative log with scalar part
$\bar b_h\mathsf C_h+g_h$ plus a long term as in \eqref{fw:regb}
has the extension required in Lemma~\ref{ct:input}(i) if
$\|g_h\|$ is bounded. Use the infimum construction of
Section~\ref{ct:positive}. The link pins and $U$ there stay
unchanged throughout the interpolation.

\subsection{The moving quadratic form}\label{mt:move}

At zero the scalar action is $b W/2$. In a quiet chart
the starting matrix is $(1-t)D+tD_W+m$. The series
\eqref{IX:series} gives the regular bounds on $D$ through every
fixed order. In a differentiated power of length $n$ one has
at most $C_q(1+n)^q$ choices of differentiated factors. The
undifferentiated strings have the geometric bound of that series,
and the polynomial number of possible sites within range $C n$
is absorbed by decreasing its rate. The Wilson term has range
one. Since $T_\mu^{\mathsf T}=T_\mu^*$, transposition reverses
the sign of $T_\mu-T_\mu^*$ and fixes $T_\mu+T_\mu^*$.
Thus $\gamma_\mu^{\mathsf T}=-C\gamma_\mu C^{-1}$ gives
$D_W^{\mathsf T}=CD_WC^{-1}$. Taking the adjoint reverses the
same sign, so $D_W^\dagger=\gamma_5D_W\gamma_5$. By \eqref{e:GW}
both identities hold for the interpolation with real $m$. On arbitrary links use the
draws in \eqref{wl:path} inside the exponential. The proof of
Proposition~\ref{mk:initial} applies to the difference from the
repair. Multiply the overlap differences by $1-t$, add the
Wilson hops at changed bonds with coefficient $t$ and cancel
the mass. The new hops have a bounded absolute incident sum per
changed site. Their exponential costs $e^{Ck}$ on $k$ sites,
within the allowance there. This also gives the start for
Lemma~\ref{px:entrance}. There is no sign requirement on this
difference.

Write $K_{l,t}$ for \eqref{fw:Dcl} started at the quiet massless
interpolation, with all $z=1$. Denote classical descent from $j$
to $i$ by $X^*_{i:j}$ and substitution of this field by
$\mathcal T_{i:j}$. All intermediate matrices in a stationary
elimination use this same history. A first jet below is the pair
of coefficients at $1$ on the infinite lattice in
Lemma~\ref{wl:rows}. Denote the covariant symmetric difference
there by $\mathsf s$, with symbol $i\sum_\mu\gamma_\mu\sin p_\mu$.

\begin{lemma}\label{mt:pivot}
There is an elementary length $s_0$ with the following properties.
Use strings of lengths $s_0$ through $2s_0-1$, allowing shorter
initial and final portions for bounded estimates. Start $A_0=K_{0,t}+m$.
At a string end propagate by stationary Gaussian integration with
the given spinor pins and allow addition of $u I+w\mathsf s$.
If the first jets at the ends stay within $\delta$ of $(0,1)$
and the changes of the pins and the additions are at most $\delta$,
then for sufficiently small $\delta$ the following hold.
\begin{enumerate}[nosep]
\item Each one-step precision on the eliminated spinors has
Hermitian part at least $c I$. The stationary matrices have
bounded \eqref{fw:core} rows, without a support restriction,
also through order eight at a smaller fixed rate. They sum from
the lift with the prescribed signs. The row difference from
transport of their flat value is $O(v^\sigma)$ at maximum chord
$v$.
\item In the row and derivative estimates, at successive string
ends, with $a,\ell$ the entering jet,
\begin{equation}\label{mt:contract}
 [A'-K'_{t}]\le\tfrac12[A-K_t]+
 C_{s_0}(|a|+|\ell-1|+\max|z_l-1|+|u|+|w|).
\end{equation}
Here and below equivalent norms with fixed weights on the
derivative orders are allowed. In particular $[K_{i,t}-K_{i,0}]
\le C\theta^i$ for some $\theta<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
At the free point use Lemma~\ref{px:free}. For precision, put
$Q=\sqrt{27}\mathsf Q$. On the lift and on every signed quotient
\[
 \Re\langle f,(D^0_{i,t}+3Q^*Q)f\rangle
 \ge c\|\nabla f\|_2^2+3\|Qf\|_2^2\ge c'\|f\|_2^2 .
\]
The first inequality uses the symbol lower bound and the second
uses the cell Poincar\'e inequality in \eqref{wl:pivot}. In the
alias calculation of Lemma~\ref{fw:free} the inverse of the
central \emph{vector part} should be used only near zero.
At $l=1$, $p=(\pi,0,0,0)$ that vector vanishes. The direct
matrix argument of Lemma~\ref{px:free} avoids the division.

For the curved inequality localize the free inequality with a
square partition of unity of diameter $d$ and bounded overlap,
obtained by translating and normalizing tent functions. The
error is bounded by
$C\sup_x\sum_y |A(x,y)|\min(1,|x-y|^2/d^2)$ and the same
bound for the pin, by expanding the square differences of the
cutoffs. In a tree frame on the doubled box each path of length
$O(d)$ has transport within $Cd^2v$ of one. Use the lift first,
then test on many copies of a signed period box and divide by
the copy count, losing only boundary tails. Choose $d$ large
then the regular radius and the row perturbation small.
This preserves $c'/2$, including a small negative constant term.

Here are the details of the induction underlying that perturbation
argument. For $K_t$ the proof of Lemma~\ref{fw:curvedA} uses
the free inverse and difference bounds, the centre estimates
of Lemma~\ref{fw:centre} and the transported product error
preceding \eqref{fw:resolv}. They hold by Lemma~\ref{px:free}
and the path estimate above. Accretivity of the unpinned
massless matrix follows initially from \eqref{wl:free} on flat
fields and, on curved fields, from the unitary polar factor and
the positive Wilson Laplacian. It passes by the inverse argument
of Lemma~\ref{fw:curvedA}. Thus the same induction gives the
bounds for $K_t$. For a perturbation use the conclusion at
entrance and continue for at most $2s_0$ steps by the inverse
identity \eqref{fw:resolv}. These finitely many inversions and
all the conditional means are continuous in exponential rows.
The preceding localization applies at each step. Exponential
rows for the inverse follow also by conjugating by
$e^{\epsilon d(x,x_0)}$, which changes the precision by
$O(\epsilon)$ in operator norm. Uniqueness gives the assertion
on quotients.

Differentiate the Schur complement in its entering quadratic.
The derivative is substitution of the conditional mean on the
two legs, by stationarity in the eliminated variables. Integrate
this identity along the straight segment. For zero constant
and slope the two differences in the proof of
Lemma~\ref{fw:twoleg} cost
$C(1+\log R)^8/R$ after summation over the $R^4$ preimages,
$R=3^{s_0},\ldots,3^{2s_0-1}$ a power of three. The error
in replacing a lifted matrix by its transported flat value
is controlled by the frame argument in that proof. More explicitly,
on a box of radius $d$ interpolate the tree logarithms cut off
between $d$ and $2d$ as in \cite[Lemma \avn{ind:taylorS}]{Averaging}.
The cost is $C(1+d)^C v N_1$ plus $Ce^{-c d}N_0$ by agreement,
also for legs outside the box. Take $d$ proportional to
$1+|\log v|$, reducing the exponent for the row weight.
For the lifted matrices the argument is made before periodization.
This gives both the asserted power and the small error needed
in the zero order estimate.

For order $q\ge1$ use \eqref{fw:substb}. Its leading factor is
$C_q R^{1-2q}+\varepsilon$. The same differentiation works
through eight, replacing the loss $\nu/24$ in the centre
estimate by $\nu/48$ as in Section~\ref{fw:norms}.
The gauge identity replaces a gradient acting on an argument
by terms of strictly lower link order, including rotations of
the legs. The polynomial of degree at most $2q$ in the argument
distances is absorbed by the unused half rate. Agreement follows
as in Lemma~\ref{fw:subst}, comparing inside twice the requested
radius in fine units. For small radii use the value bounds,
and for large radii absorb the extra exponential. One may weight
the agreement seminorm by a further small fixed factor. For
orders one and two the interpolation inside the box costs
$C_R\rho$ times the next derivative. Choose the rate first
within the free and classical rates, then $s_0$ large, the
weights of successive orders sufficiently small, then the
regular radius and perturbation sufficiently small. This gives
\eqref{mt:contract} by splitting off $a I+(\ell-1)\mathsf s$
and varying the finitely many pins. The estimates close by
iteration. For the last assertion differentiate the massless
recursion in $t$. Its flat derivative has zero first jet at
every level by \eqref{px:schur}. The same contraction at each
$K_t$ and integration over $t$ prove the assertion.
\end{proof}
\subsection{Local estimates for longer strings}\label{mt:rates}

We record details on the order of the locality constants.
We use two types of bounds. The first are for the classical
sections, the lifted stationary matrices, and the derivatives
of the elementary Gaussian maps. These have fixed positive
rates by Lemmas~\ref{ct:class}, \ref{ct:hessian}
and~\ref{mt:pivot}. For example the derivative of an inverse
is a product of two inverses and a derivative, with a minus
sign. Along a descending string a displacement at depth $l$
enters the top distance with coefficient $3^{-l}$. The
distance from a root to the ancestor of a child inside its
cell costs at most a geometric sum of cell margins in top
units. Thus an exponential weight on the top distance can
be distributed among the factors, with one bounded prefactor
per composition. Products through fixed order have bounds
$C_r$ at a rate independent of the string length. In a
difference of two such products use the first unmatched
factor, or its variation inside a common chart. For the
variation, split according to whether the path to the factor
travels at least half the agreement radius. In the other
case that factor has at least half the common radius left,
in its own units or more. This proves the same assertion
for agreement at a decreased fixed rate.

The second bounds are the norms of the corrections. We detail
three conventions for using \eqref{fw:substb} with these norms.

First, assign a quadratic to its first leg, adding all
coefficients of an ordered pair before the estimate. Use both
orientations and take the skew part after multiplication by
$C$. This operation is bounded from twice the required rate
with a further positive margin. Indeed the distance from the
new anchor to any argument is at most twice the old radius,
and the remaining exponential sums over old anchors. Thus
the two moment cancellations in Lemma~\ref{fw:twoleg} apply
to actual rows. For the leading transport of such a row
no reanchoring loss at input is necessary. At fixed first
output leg sum the first mean down its column, then the
second along its row. The column costs at most $C R^4$
times the bound on the row at a larger rate, by summing
over ancestor sites and offsets. The displacement weight
is paid by the two means and the old distance divided by
$R$, up to bounded endpoint factors. This also proves the
column estimate after reversing the two legs.

Second, the distinction between $\sup\sum$ in \eqref{fw:core}
and $\sum\sup$ over the differentiated links in (\avn{ind:smoothnorm}) of
\cite{Averaging} costs a fixed decrease of rate when a spinor
term contributes to a scalar. For $q$ specified arguments
of maximum distance $d$ from the anchor, take the bound
$e^{-\nu d}N_q$ after the leg sum. There are at most
$C_q(1+d)^{4q}$ choices. The same argument applies to a
change of anchor and to two derivatives of an agreement
bound, using a geometric mean of the distance and agreement
bounds. The rate decrease on an old term is made before
projection. In particular a fixed sufficiently long string
pays for it. For scalar to scalar leading transport keep
the supremum inside the derivative sum from the start.
The scalar transport estimates used below are those at
zero noise in \cite[Proposition \avn{ind:transS}]{Averaging}. In this case
the proof there uses only the indicated derivative orders
and the agreement of values. In particular its applications
through order four do not require twelve derivatives.

Third, a small curvature tolerance chosen for an elementary
length suffices for arbitrarily long fixed packets. In a
leading derivative term the map on the $q$ differentiated
links is the tensor power of the derivative of the classical
section, modulo gradients. This quotient map composes,
since varying the parent by a gauge transformation varies
the minimizer by a gauge transformation. Any occurrence
of a discarded gradient in the derivative of an invariant
function gives strictly lower link orders, by differentiating
the gauge identity, also when the transformation rotates
external legs. Thus for leading terms one may iterate the
elementary estimates. At $q\ge3$ for scalars and $q\ge1$
for two or more legs the diagonal factor for each elementary
piece can be made below $1/4$ by Lemma~\ref{fw:subst}
and the proof of \cite[Proposition \avn{ind:transS}]{Averaging}. For four
or more legs at order zero use just the means. For a
conditional expectation with contractions one can first
compose the means, then use the bounded row sum for all
internal noises in Lemma~\ref{ct:substitution}. For any
$a$ retained legs this costs at most a further $C^a$ by
the spare leg radius. The scalar Hessian with zero coefficient
uses the contraction of the same proposition over its fixed
length, which we include in the choice of elementary lengths.
At orders above five a smaller positive rate may be needed
after choosing the logarithmic cutoffs. In that case the
first elementary pieces can restore the original derivative
rate. In fact for the leading derivative use the raw section
rows without subtracting gradients in this initial part.
After a ratio $R$ the old distance is divided by $R$, so
this bounded map into the stronger rate exists as soon as
$R$ exceeds twice the ratio of rates. Its fixed cost is
absorbed by the remaining contractions. These arguments
require no smallness condition of the form $C_r\rho\ll1$
after the packet length is chosen. Errors from replacing
the stationary section by a cut or noisy section tend to
zero at fixed $r$.

\subsection{Common local expressions}\label{mt:divisions}
A regular logarithm is independent of the auxiliary divisions
used at the input and for its failure tests. For the cover
at a prescribed output keep its own mesh and blocks. Its sum
for each tag is intrinsic by Lemma~\ref{ct:canonical}. At the
bare end the original mesh $q_0$ is kept. Every translation
at the first packet end preserves it since $q_0$ divides $r$.

Here is a bounded linear averaging rule to obtain homogeneous
regular cores when a spacing $l$ does not divide a period
$N>100l$. Choose $d=2$ or $3$. Choose $d$ residues in
$[0,l-1]$ uniformly subject to sum $N$ modulo $l$. Use $d$
intervals of lengths $l$ plus these residues. Divide the
remaining ordinary intervals of length $l$ as evenly as
possible between them. Translate uniformly around the circle.
Take three times the average for $d=2$ minus twice that for
$d=3$. The mass is one and the variation at most five. On
any interval shorter than $N/10$ including its margins this
gives exactly the law of a uniformly translated infinite
division of spacing $l$. Indeed in the sum over centres of
a local function subtract its infinite average per site.
Each ordinary interval outside the affected neighbourhoods
contributes zero on summing over its $l$ sites. What remains
is a sum of contributions of single distinguished intervals,
including complete ordinary intervals on either side. Each
depends only on that residue, which has uniform marginal in
both laws. The coefficient $3\cdot2-2\cdot3$ vanishes.

Take products in the axes, using translated short circle
divisions for $N\le100l$. Use independent averages for the
bounded number of auxiliary divisions in this step. All
probability estimates precede this linear combination.
If a read with margins is too large, include a witness around
the circle. This increases length by a fixed factor or charges
$100l$ to one block in the short case. Use the spare rate
before fixing $u_0$. For old reads project the witnesses by
$1/r$. Only projected long terms in the short regular cumulants
use the old divisions, at cost $b^{-P}$ before weights.
Ordinary short terms use site cutoffs alone. The averages
cost a fixed factor per new connected expression. There is
no repeated averaging of an old regular action. Average also
over symmetries of the chart, changing frames back on the
legs. This gives invariant cores and common embedded expressions.
One can still use arbitrary matched divisions for the retained
integral.

\subsection{The logarithm at a quiet output}\label{mt:packet}

We specify the induction used for the integral. We suppress
field independent constants. At a packet end use
\begin{equation}\label{mt:regular}
 -\log P_i=\bar b_i\mathsf C_i+g_i+
 \tfrac12\lambda^{\mathsf T}C(A_i+E_i)\lambda+V_i+
 \mathcal L_i .
\end{equation}
Here $E_i$ denotes a matrix, distinct from the numerical vacuum
constant in \eqref{px:body}. Require zero first jet of $E_i$,
including the constant. The three combined cores are compact
after the first packet. At the entrance use the uncut series
\eqref{IX:series} with the path convention of Section~\ref{ct:cover}.
Use (\avn{ind:smoothnorm}) of \cite{Averaging} for $g$, \eqref{fw:core} for the two
positive degrees, and carry the derivative sums also through
seven. In the latter two norms we require smallness through
order four only. We use exponential agreement through two, also
on cylinders with common short periods. If a short period
prevents comparison, keep the path to its first identification.
For $\mathcal L$ use \eqref{fw:long} through order seven, with
rate $u_0>0$ in place of $8\omega$ and bound $b_i^{-P}$.
We take $P\ge100$. Use Section~\ref{mt:divisions} to average
the presentations of the regular log. For each unmarked
output tag at fixed divisions average also over the auxiliary
divisions of its input. The sum for the tag is unchanged by
Lemma~\ref{ct:canonical}. This fixed presentation can now be
used in any later product, since different tags enter by
their sums. The constant variation of this one averaging is
absorbed in the allowance per tagged block of
\eqref{mk:roughkernel}. Use the cover of Section~\ref{ct:cover}
at arbitrary arguments. It is enough to maintain the empty
input letter bounds of Lemma~\ref{mk:cut}(b) there. Each new
integration can then carry all its prescribed input letters.

\begin{lemma}\label{mt:local}
Suppose $|c(g_i)|\le D$ at the entering packet ends and the
first jets of the combined quadratics stay in the small ball
of Lemma~\ref{mt:pivot}. Take the ordinary pins inside a packet.
The last spinor pin may have an additional factor within
$b_j^{-1/2}$ of one. Through the next output the regular body is
positive, the cover and the estimates of Lemma~\ref{mk:cut} hold
with convergence in part \textup{(d)} whenever also
$[A_i-K_{i,t}]_4\to0$ in the limit of
Section~\ref{px:density}, and
\eqref{mt:regular} holds with
\begin{equation}\label{mt:bounds}
 \|g_j\|\le C_{r,D},\qquad
 [V_j]_4+[E_j]_4\le C_{r,D}/b_j .
\end{equation}
The higher sums are bounded by $C_{r,D}$. For $A$ propagate
without additions inside the packet, and use at its end the
addition matching the first jet of the new combined quadratic.
It is $O_{r,D}(1/b_i)$. In particular the stationary Schur
formula applied to the entering combined quadratic, including
the chosen pins, gives the new one with error $O_{r,D}(1/b_i)$
through order four.
\end{lemma}

\begin{proof}
We detail the regular induction, since using the sign of a
fully integrated Majorana weight in this induction would restrict
the path.

\paragraph{Scales.}
Choose the elementary length and slack as in Lemma~\ref{mt:pivot}
and the chart and noise constants of Lemmas~\ref{ct:input}
and~\ref{ct:substitution}. Use the order in Section~\ref{ct:jets}
for the old price, the number of letters, the growth bounds
and the comparison. We give some details on fitting the regular
estimates into this order. A fixed number of derivatives, at
most seven, will cost a fixed power $b^p$ on discarded terms,
where $b=b_i$. The power is independent of $r$ and of the
logarithmic length constants. One may fix $p=200$, $P=400$
and $k_*=10^6$ from the outset. The bound on $p$ is given
below. Put
$J=\lceil A\log b\rceil$. Make $A$ large for errors
$b^{-4P}$ at the classical and elementary inverse rates.
Thus $k_*/400>4P$.
Allow a core radius $C_*J$ with $C_*$ large compared to $k_*$
and the fixed read margins below. Take $C_L$ large enough for
Lemma~\ref{mt:positive}, the cuts of Section~\ref{ct:jets}
and $10^5 C_* J<L$. Take $u_0$ sufficiently small that a
fixed enlargement of a short read costs at most $b^{1/1000}$
in its block weight. We may decrease the rates for this purpose
in the estimates of Section~\ref{ct:trees}. The radius factor $C_*$ counts concatenations of short
reads, at most a fixed multiple of $k_*$. Use the stationary
rates for these reads and the smaller rates of
Section~\ref{mt:rates} for the correction norms. In taking
an elementary inverse one may subdivide its read allowance
among its successive pivots, increasing $A$ after the
elementary length. Finally take $r$
large enough for
\[
 C_* J_i/r<J/100,\qquad u_0 r J/1000>10P\log b .
\]
Here $J_i$ is the entering cutoff. Adjacent cutoffs differ by
at most a factor two. Analogous inequalities with any fixed
geometric constants in place of $1000$ are understood by
increasing the lower bound on $r$. We always take the side
floor after $r$. Bounds at a fixed $D$ are imposed by increasing
the strength floor. The smallness of the jet ball can be
imposed after $r$.

\paragraph{Reference integration.}
Lemma~\ref{mt:positive} gives (i) of Lemma~\ref{ct:input}
by the entering bounds. In (ii) its classical centre and slot
factor are unchanged. Use the triangular factor of
Lemma~\ref{ct:hessian}. In (iii) use $A_l$ instead of
$D_l^{\rm cl}$. The elementary stationary references agree
across their common end up to their truncation errors. By
Lemma~\ref{mt:pivot} the transported inverse expansion in the
proof of Lemma~\ref{ct:substitution} still has defect less
than $1/2$. For this application use the massless free matrices
with parameter $t$. Take the jet ball small enough for the
finitely many elementary comparisons. In particular the bound
$\kappa/2$ on the substitution of one entering leg holds
independently of the number of elementary strings.

Use cutoffs $J$ in output units in \eqref{ct:chart} and for
the stationary matrices. As in Section~\ref{ct:jets}, fold in
an interval direction and keep whole short axes. One can first
truncate an elementary bottom matrix at $J$ in its own units.
In taking derivatives through seven, the errors of these
operations are $O_r(b^{-4P})$ with $A$ large. For the classical
rows this follows by differentiating the stationary equation,
using \cite[Lemmas \avn{ind:chartS} and \avn{ind:forceS}, Proposition \avn{ind:stat}]{Averaging}.
For the lifted spin rows use the same inside and outside split
as in Lemma~\ref{mt:pivot}. At the highest order needed here,
comparing the inner evaluations costs one more derivative,
available through eight. In the agreement induction at these
orders the outer difference at twice the radius costs an
extra exponential, and the inner change costs $C_r e^{-cR}$
at radius $R$. This proves the assertion at a decreased fixed
rate. Use the actual pinned matrices at the cut centre. A walk
in a stationary inverse carries its entire length as in
\eqref{ct:noise}. Differentiation inserts at most seven marked
factors into its geometric series. The sum over their positions
costs $C(1+l)^7$ for $l$ factors, absorbed by replacing $1/2$
by $3/4$. Path tails beyond $J$ have the stated error.

The same cuts can be used for the determinants.
The triangular link factor has local diagonal blocks obtained
by cutting the single descent inverse square roots. Each
uncut diagonal block is positive with spectrum in a fixed
compact subinterval of $(0,\infty)$. For the odd determinant
of an elementary string use triangular elimination on that
string, with the actual cut bottom matrix. All pivots remain
strictly accretive by Lemma~\ref{mt:pivot}. A pivot $H$ here
has its $C$ removed. Use
\[
 \Tr\log H=\int_0^1\Tr\big((1+x(H-1))^{-1}(H-1)\big)\,dx .
\]
For the link diagonal use the same formula. To see the local
expansion, cut an inverse row by solving on a folded box and
retaining the row to half the radius. Multiplication gives
$1+F$ with exponential row and column error $O_r(b^{-4P})$
at a smaller rate. Use $\sum_{n\ge0}(-F)^n$ for the correction.
In later pivots first omit the corrections to earlier inverses
and then insert them by the inverse identity. This is a finite
induction within an elementary string. Equivalently truncate
at a fixed fraction of $J$ for each of its finitely many
operations. The omitted products have the bound just given
with paths through all their factors. This argument works for
the diagonal blocks of the cut link factor by the same inverse
identity. The log is real on taking the full trace, by
Lemma~\ref{fw:spin} and the positive link Jacobian. In particular
the normalization in this change is positive.

Project the entering long terms by walking their supports as
in Section~\ref{ct:jets}. Retain as short only those of projected
length with margins below $J$. The rest pay $b^{-4P}$ even
with a fixed enlargement and the outgoing block weight, since
their original length is at least $c r J$. The cost of incidence
is at most $C_r L^4$. The combined compact cores have projected
radius less than $J$. At zero use the grouped series of
Proposition~\ref{mk:initial} with tails beyond $J$.
This proves all the projection bounds there without cutting
$\bar b_i\mathsf C_i$ separately from $g_i$ or $A_i$ separately
from $E_i$.

Take out the stationary values, the link Jacobian, the Gaussian
normalizations and the external quadratic. In the scalar value
include
\begin{equation}\label{mt:offset}
 \sum_{l=i}^{j-1}(\bar b_l-\bar b_i)
              \sum_e E_e(X_l^*,X_{l+1,e}^*) .
\end{equation}
In particular changing the reference strength in a pin changes
also its value at the centre. At the cut use the actual compact
values. The two ways of computing the stationary value differ
by the indicated cut errors when the uncut expression includes
the transported $g_i$. Collect the coefficients linear and
quadratic in link noises before estimating, as in the proof
of Lemma~\ref{ct:input}(ii). The gradient is $O_{r,D}(1)$
and the error in the Hessian against the classical Hessian
times $\bar b_i$ is $O_{r,D}(1)$ in rows. Haar factors and pin
normalizers use \cite[Proposition \avn{ind:stat}(a)]{Averaging}.
For the odd terms collect a given pair of legs before using
the smallness of $E_i$. Thus on $|z_\nu|\le b^{1/16}$ the
remaining short exponent has incident bound
$C_{r,D} L^C b^{-1/4}$ by Taylor's formula, since
$b^{-1/2}(b^{1/16})^3=b^{-5/16}$.
The estimates for changed raw slots in \eqref{ct:raw} use
only values and are unchanged. These verifications prove
(ii),(iii) of Lemma~\ref{ct:input}.

\paragraph{The cover and the constant coefficient.}
With input letters apply Lemmas~\ref{ct:insert}, \ref{ct:charge}
and~\ref{ct:gas}. The proof of \eqref{ct:net} uses only
the positive measure of Lemma~\ref{mt:positive} and the ratio
at the repaired argument. For instance, at quiet output with
one removed old rough block the bound after division by its
old price, with the tree weight of \eqref{mk:roughkernel}, is
\[
 C_r b^{C_m}\exp(-\chi b_i+\delta_b p).
\]
Here $p$ is the entering length in that estimate. The price
occurs once in \eqref{ct:likelihood}, including for the removed
tag. There is no division by the value of an old cover member.
For empty input the new nonempty tags satisfy the induction
bound by the same estimate. In using \eqref{ct:log}
one can first divide by the stationary factor only. The
log coefficients with a letter are unaffected by its constant
coefficient in the letters.

For the latter coefficient at quiet output take no restorations
and no letters in the proof of Lemma~\ref{ct:gas}. All failures
are now far failures. Every nonempty object has a small incident
sum. The two rooted sums in Lemma~\ref{ct:insert} therefore
give the logarithm, including the part of degree zero in the
spinors. This proves nonvanishing by exponentiation. Reality
of the body follows from the conjugation in the proof of
Lemma~\ref{fw:pf}, applied at fixed links to the full skew
matrix on the integrated variables. For the sign, multiply
the activities of the disjoint connected parts by a real
parameter from zero to one. The expansion is real in degree
zero after grouping conjugate terms. Indeed the anti-linear
change of spin basis in that proof preserves the
Gaussian functional, each quadratic and the divisions by
real scalars. One can pair conjugate presentations by averaging
at each incoming coefficient. The series stays convergent
on this interval. Its exponential times the positive stationary
factor is positive. This proves the assertion needed to use
Lemma~\ref{ct:canonical}. It uses neither
clause~\ref{fw:l-pos} of Theorem~\ref{fw:main} nor a sign on an
unrestricted terminal Pfaffian.

\paragraph{Differentiation of discarded terms.}
We give details because an old tag need only be measurable
in the slots of its entire read. Use smooth radial tests
equal to one up to $t_b=b^{1/32}$ in scaled displacement,
zero beyond $2t_b$, and take the product over the slots of
the block. Take smooth normalized dummy densities supported
up to $t_b/2$. In the product Gaussian use a smooth taper
equal to one up to $b^{1/16}/2$, zero above $b^{1/16}$,
normalized separately. These choices leave the integral exact.
On the support of all successes including the dummies the
taper is one by the inverse row bound. The normalization of
the taper is included in the stationary factor. All the
probability bounds in Lemmas~\ref{ct:insert} and~\ref{ct:charge}
hold with the smaller failure threshold. For a product of
smooth success weights the avoidance argument in
\eqref{ct:ratio} amounts to introducing independent uniforms
for the tests.

In a connected integral containing a failure hold fixed
\emph{all} reference raw variables $v$ and all the additional
variables $v'_F$ when differentiating. By Section~\ref{ct:jets}
the bottom fields, their draws, old prices and old members
then do not move. The same change may be made with unused
independent variables integrated to one. Here is the bound
that avoids a volume factor in this operation. For differentiation
in one top link $e$, write $z=z(v,Y)$ using \eqref{ct:chart}.
At fixed $v$,
\[
 |\partial_e z_\nu|
 \le C_r b(1+\|z\|_\infty)e^{-c d(e,\nu)} .
\]
This follows by differentiating the logarithm and multiplying
by $\widehat M^{-1}$. Its rows are exponential by the inverse
identity, since the uncut triangular inverse has these rows.
Repeated differentiation gives sums of products on trees
joining the differentiated links to $\nu$, with a factor
$C_r b^2$ per differentiation, by the product rule. For the
density Jacobian use the trace of the inverse times the
differential. Thus even differentiation of the entire reference
law costs a polynomial in $b$ for each fixed set of at most
seven links. Only links in the original read need be summed,
by independence of the original integral from all others.
Their number is at most $C_r L^4 k$ on $k$ enlarged blocks.

In more detail, derivatives on the Gaussian and Haar factors
leave their densities times polynomials on the chart, except
that up to seven individual tapers can be dropped. The
corresponding estimate of Lemma~\ref{ct:insert} uses the
untapered truncated laws at these positions. Its proof still
applies since every failure tail has the same Gaussian bound.
In passing to physical variables in Lemma~\ref{ct:charge}
these tapers are bounded by one in the numerator and all equal
one in the fully passing denominator. Their normalizers cost
a bounded factor. A differentiated dummy is bounded by a
polynomial times a normalized enlarged dummy still inside the
passing region. A differentiated failure retains a displacement
at least $t_b$ at some slot. A differentiated test difference
has the same property. Derivatives on the short scalar
likelihood cost powers of $b$ by \cite[Proposition \avn{ind:K}]{Averaging}
and the cut rows. Derivatives on the stationary odd substitutions
mark factors in the inverse walks as above. All bounds on
entering measurable functions are thus used at fixed arguments.
For the smooth terms without a failure one may instead
differentiate at fixed noises. A differentiated small factor
can lose its small power, at most seven times. These estimates
justify differentiation by domination on each finite grid.
For example one may take $p=200$ for seven derivatives,
allowing $b^{10}$ per derivative for the coordinate and density
factors and $b^{10}$ for a marked increment, and absorbing
powers of $L$ and the choice of differentiated positions in
the remaining power and a fixed exponential in $k$. Such an
exponential is available in the rooted sums.

Expand the short regular exponent with a common complex
parameter of modulus $b^{1/400}$. Its small incident bound,
including the enlarged block weight, still tends to zero.
With failures present apply this parameter only to the
unchanged small increments. Test differences and failures
supply a power smaller than $b^{-4P}$ by \eqref{ct:net} and
the Gaussian estimate in Lemma~\ref{ct:gas}. The same bound
holds for a distinguished discarded path by the choice of
$J$ and for the Taylor tail above $k_*$ by Cauchy's inequality.
The differentiated rooted sums with these distinctions are
therefore bounded by $b^{-P}$ in the long norm. For the
terms without these distinctions we have precisely the
first $k_*$ product cumulants of the short regular exponent,
since the exponential expansion recombines before taking
the logarithm. Attach each to a first centre, averaging over
ties. Their reads are within $C_*J$ by connectedness in
independent variables.

\paragraph{The short cumulants.}
Write $U$ for conditional Gaussian expectation on the stationary
spinors at $X^*$, with projections $U_{\ge4}$ and $U_2$,
the latter giving a matrix. Write $A_+$ for the stationary
output before an addition, $J_{\rm g}$ for the stationary
scalar contribution of the link pins and Haar and slot factors,
including \eqref{mt:offset} and $(\bar b_i-\bar b_j)\mathsf C_j$,
and $J_{\rm f}(A_i)$ for minus the log spinor normalization.
Through order four, with $v=1/\bar b_i$, we have
\begin{align}
 g_j&=\mathcal T_{i:j} g_i+J_{\rm g}+J_{\rm f}(A_i)
                         +O_{r,D}(v),\label{mt:g}\\
 V_j&= U_{\ge4}V_i+O_{r,D}(v),\label{mt:V}\\
 A_j+E_j&=A_++ U_2(\tfrac12\lambda^{\mathsf T}CE_i\lambda+V_i)
                         +O_{r,D}(v).\label{mt:E}
\end{align}
In the last two lines one may average the argument field of
the insertion on the noisy chart instead of evaluating it
at $X^*$. Keep the leg substitutions stationary. With this
convention the sources of order $v$ are bounded independently
of the inductive bounds on $b_i[E_i]_4,b_i[V_i]_4$.

Here are the details of the derivative estimates. For a
bounded number of increments expand their noise dependence
by successive differences on balls about their centres,
setting the other noises to zero. The decay argument of
Proposition~\ref{fw:smooth} applies to a difference as soon
as one derivative in its argument is available. For a distant
odd variable use the row tail and the spare leg weight.
Elementary rows, centre and factor have fixed rates. The old
derivative weights gain a factor $r$ in projection. The sum
of radii is at least half the diameter of the centres of a
nonzero cumulant. Take the working rates small enough that
the remaining exponential after paying for differentiated
arguments sums over all centres and radii. Gaussian moments
of each fixed degree are bounded independently of the cutoff.
For agreement compare the centres, factors and rows on the
inner third of a common cube and charge excursions through
its boundary to the same tails.

For the first cumulant of a transported function no difference
in a noise is required. Differentiate at fixed noises.
The first derivative of the descending field differs from
the classical one by $O_r(b^{-1/2}b^{1/16})$ in rows, apart
from the smaller cut error. On an elementary length of ratio
$R$ the leading terms at order $q$ have factors
\[
 C_q R^{4-2q}+\varepsilon,\qquad
 (C_q R^{4-2q}+\varepsilon)(C R^{-3/2})^a
\]
for scalar transport and $a$ external legs respectively,
by the gauge subtraction in \eqref{fw:substb}. Use these
factors on the stationary transport as in Section~\ref{mt:rates}.
Changing the entire differential to the noisy one then costs
$o_r(1)$ in the leading term, by multilinearity and the
preceding row comparison. With contracted legs extract the external
rows first and sum their choices at cost $C^a$ by the binomial
series and the $\kappa/2$ bound. Derivatives on rows cost
lower orders of the transported function. For a two-leg
insertion with zero jet iterate Lemma~\ref{mt:pivot} on the
differential of the stationary recursion. The zero jet is
preserved by \eqref{px:mobius} and the slope formula of
Lemma~\ref{px:shape}, also with constant rescalings. For a
finite torus correction the comparison with the flat lift in
Lemma~\ref{fw:twoleg} costs in addition $Ce^{-c n_i}[E_i]_4$
by agreement inside radius $n_i/4$ and the leg tails, with
$n_i$ the shortest period. The factor $C_r e^{-c n_i}$ is
small by the side floor. The noisy substitution changes order
zero by $o_r(1)[E_i]_4$. For scalar transport subtract
$c(g_i)\mathsf C_i$ and apply \cite[Proposition \avn{ind:transS}]{Averaging}
at zero noise. The transported coefficient is $c(g_i)$.

Carry the bounded higher orders through seven. At orders six
and seven take a smaller rate, so that on $C_*J$ its
exponential costs at most $b^{1/100}$. At orders at most
five take $r$ large so the projected smaller rate dominates
the required rate. A mixed cumulant with seven derivatives
on one factor has another undifferentiated small factor.
Bound its entire read by $C_*J$ and sum positions at polynomial
cost in $L$. If no seventh derivative occurs use the difference
estimate. A single seventh derivative in the first cumulant
is covered by the leading transport estimate. For estimates
subtract the uncut classical action and $A$ first. Their extra
derivatives are available. The cut errors of these functions
pay the derivative weight by taking that weight below the
stationary rates divided by $100C_*$. The entering compact
and lifted terms in a difference are evaluated at the same
noisy argument. Projected long terms cost $C_r L^C b^{-P}$
before the read weight. For them decrease the short projection
threshold to $\epsilon J$ with $\epsilon$ small for the full
rate, increasing $r$ in the projection inequality. Additional
chart and leg reads have the usual tails by differentiation
in a noise through order five.

Put $a=\bar b_i^{-1/2}$. The classical cubic remainder starts
with $a$ times a cubic in the noises. Other smooth variations
start with $a$ times a linear function. First powers have
zero mean. Second order remainders and products of two first
powers cost $O_r(a^2)$, using scalar derivatives through six
for four output derivatives. One more derivative for the
ball differences uses order seven. Products involving $E_i,V_i$
and another variation are $o_{r,D}(v)$ through four. For
the noise differences at order four interpolate the next
bounded derivative estimate with twice the small bound, losing
at most $b^{1/16}$ and decreasing the rate by a fixed factor
before projection. At order five the transport error for $g_i$
is $o(1)$ by order six. At orders six and seven combine the
first cumulant with the stationary value before estimating
the transport. This proves \eqref{mt:g} to~\eqref{mt:E} with
the noisy convention. For stationary evaluation the $O(v)$
follows from the separate bounds. Through order two this
replacement costs $O_{r,D}(v^{3/2})$ by order three.

Choose the scalar bound first by contraction on $c=0$ and
$|c(g_i)|\le D$. Choose the bounds on $b[V]_4$ next, then on
$b[E]_4$. The leading operators have norm below $1/2$ after
weighting successive orders as in Lemma~\ref{mt:pivot}.
Projection on the two jets costs $O_{r,D}(v)$ by the zero
jet transport, giving the asserted addition. Finally choose
higher bounds in order of differentiation, at equal order
first for $V$, then $E$, then $g$. Contractions to lower
degrees have bounded coefficients. Reverse dependences at
these orders tend to zero by the mixed estimates. Increase
the floor last. This proves \eqref{mt:bounds}. The local
limit in Lemma~\ref{ct:slots} uses convergence of the stationary
rows to their massless values. We verify that condition in
the prefix induction below.
\end{proof}

\subsection{Comparison of the scalar coefficients}\label{mt:scalar}

The $O(1/b_i)$ in \eqref{mt:g} cannot be added over an
arbitrary prefix. We compare with the same integration at
$t=m=0$, indicated by a superscript $\circ$. The link pins
are identical. The comparison uses two trace differences,
one for each Gaussian integration.

In this subsection $D_i^{\rm c}=A_i+E_i$ denotes the combined
quadratic core. Write $K_i=K_{i,0}$, $\upsilon_i=1/\bar b_i$ and
$\Delta F=F-F^\circ$. In sums $i$ ranges over packet ends,
$j=i+s$ and $I$ is the last output. Write $k=i/s$, $n=I/s$.
All constants below may depend on $r$. A subscript $D$ allows
dependence also on the assumed bound for $|c(g)|$.

\begin{lemma}\label{mt:drift}
Suppose the bounds of Lemma~\ref{mt:local} hold up to $I$,
using $|c(g_i)|,|c(g_i^\circ)|\le D$ only at entrances.
Suppose also, for some $\eta<1$, that
\begin{equation}\label{mt:hyp}
 \begin{split}
 [D_i^{\rm c}-K_{i,t}]_4+
 [(D_i^{\rm c})^\circ-K_i]_4
 &\le C_D(\upsilon_i+e\eta^{n-k}),\\
 |\rho_j-1|&\le C_D \upsilon_i .
 \end{split}
\end{equation}
At the last step one may use the trial pin. Then
\[
 |c(\Delta g_I)|\le C+C_D(e+B^{-1/2}).
\]
The first constant is independent of the coefficient bound $D$.
\end{lemma}

\begin{proof}
Use the magnetic field of \cite[Section \avn{sec:indO}]{Averaging},
$B_\mu(x;z)=\exp(z(x_1(e_\mu)_2-x_2(e_\mu)_1)T/2)$ for
a unit colour vector $T$. Keep the Taylor coefficients through
$z^2$. We use $\langle F\rangle_2$ for the second derivative
per site at zero of a sum or trace on this field. On invariant
scalar sums it is $c(F)$ by \cite[Lemma \avn{ind:coeflem}]{Averaging}.
An elementary descent has field $B(z/9)$ up to gauge. Indeed
opposite offsets cancel the skew part of the pin mean and
the pin excess and its first derivatives vanish. The derivative
in a link of a symmetric gauge invariant scalar sum commutes
with $T$, is constant by magnetic translations, and reverses
under inversion of all axes. It is zero. This proves stationarity
and the assertion by the invertible slot Hessian. In particular
it applies to the entire entering $g$ on this field. We take
traces by summing a diagonal over one output cell. For a
fine invariant trace its second derivative in output units
is unchanged, since $3^4(3^{-2})^2=1$. All cyclic permutations
used below are valid by the absolute exponential sums, or
the magnetic shift calculation in \cite[Section \avn{sec:indO}]{Averaging}.
The common phase is removed at the anchor of each row.
Derivatives of the remaining transports cost polynomials
in distances there. We use smaller exponential rates for
these coefficients. This calculation requires no periodic
constant magnetic field.

Put $d_i=c(\Delta g_i)$, and use $d_0=0$. The estimates
\eqref{mt:g}, \eqref{mt:hyp} and Lemma~\ref{mt:pivot} give
\begin{equation}\label{mt:diffg}
 \Delta g_j=\mathcal T_{i:j}\Delta g_i+J_i,\qquad
 \|J_i\|_4\le C\theta^k+C_D(\upsilon_i+e\eta^{n-k})=:\delta_i .
\end{equation}
Here $\|\cdot\|_4$ is the scalar norm through four.
Indeed the common $J_{\rm g}$ cancels. The log spinor
normalization has bounded differential on the elementary
pivot balls by the resolvent identity. For comparison of the
two massless starts integrate that differential along $t$,
using the derivative bound in Lemma~\ref{mt:pivot}. This
gives the first term independently of $D$. All perturbations
of that curve use \eqref{mt:hyp} and \eqref{mt:bounds}.
The same bound holds for $|d_j-d_i|$ since classical transport
preserves $c$. We may increase $\theta,\eta$ strictly below one
and enlarge the constants in $\delta_i$ a fixed number of times.
In particular forward convolution with a fixed decaying
geometric sequence preserves the displayed form, since
$\upsilon_l\le C \upsilon_i$ for $l\le i$ by \eqref{px:time}.

\paragraph{The first correction.}
We record precisely which terms of a stationary expansion are
needed. Denote by $S_i$ the stationary quadratic map at unit
spinor normalizations and by $F_i$ its negative log spinor
factor, both at the given classical link descent. Denote by
$\mathcal U_i$ the corresponding conditional expectation at
$K_i$. Let $G_{i:j}$ be the inverse link Hessian in the slots
of the whole packet, with classical strength one. For a
bottom Hessian $H$ use $G_{i:j}H$ with $H$ pulled back to
these slots by the differential of the bottom field.
Let $R_i$ denote the difference of the magnetic coefficients
of $V_i$ and $V_i^\circ$, in absolute anchored sums through
order two in $z$, including the leg weights. Use $X_i$ for
the corresponding difference of $D_i^{\rm c}$.
On these coefficients we have
\begin{align}
 R_j&=(\mathcal U_i)_{\ge4} R_i+O_D(\upsilon_i \delta_i+\upsilon_i^{3/2}),\label{mt:r}\\
 X_j&=S_i'(K_i) X_i-(\rho_j-1)K_j+
              O_D(\|R_i\|+\upsilon_i \delta_i+\upsilon_i^{3/2})+O(\delta_i^2),\label{mt:x}\\
 d_j-d_i&=\langle F_i'(K_i)X_i\rangle_2+
 \tfrac{\upsilon_i}2\langle\Tr G_{i:j}(\Delta g_i)''\rangle_2
 +O_D(\|R_i\|+\upsilon_i \delta_i+\upsilon_i^{3/2})+O(\delta_i^2).
 \label{mt:d}
\end{align}
Primes on $S_i,F_i$ are matrix differentials. The double
prime on a link function is its link Hessian, evaluated on
the background. The coefficient on $\delta_i^2$ is independent
of $D$.

To verify these formulas, use the exact stationary combined
quadratic as reference in the finite cumulants of
Lemma~\ref{mt:local}. This is equivalent through first order
in $E_i$ to inserting its quadratic once. The Schur and log
normalization Taylor errors are $O_D(\upsilon_i^2)$ by the pivot
bounds. The errors from using $E_i$ on the noisy field are
$O_D(\upsilon_i^{3/2})$ through two magnetic derivatives by the
order four bounds. The same estimate applies to replacing
the one $V_i$ insertion by its stationary expectation.
Two such insertions, or one together with a first variation,
cost $O_D(\upsilon_i^{3/2})$ or less. Here the product estimates
are the bounded cumulant sums in the proof of
Lemma~\ref{mt:local}, using one additional derivative for
a noise difference. Equivalently expand each insertion to
first order with integral remainder and use the summable
rows for that derivative. The bound on $V$ through four
suffices even with two magnetic derivatives.

For the remaining terms expand in $\sqrt{\upsilon_i}$ through second
order. Each term of order one in this parameter is odd in
the link noises. At order two take the mean of the second
coefficient minus half the connected square of the first.
More explicitly, let $u$ be the Gaussian link displacement,
and write $\Phi$ for the classical packet cost in raw
exponential coordinates at its centre. Let $L$ be the
remaining scalar cost excluding $g_i$, including the
Jacobian, the pin normalizers and the pin offsets. Write
$B_{\rm f}$ for the quadratic cost on the entire spinor
history with the moving bottom matrix. The stationary
substitution of spinors is held fixed. The two coefficients
in the exponent with the sign of a cost are
\begin{align*}
 W_1&=\tfrac16\Phi^{(3)}[u^3]+
                 (L+g_i+B_{\rm f})'[u],\\
 W_2&=\tfrac1{24}\Phi^{(4)}[u^4]+
                 \tfrac12(L+g_i+B_{\rm f})''[u^2].
\end{align*}
Here $g_i$ is composed with the bottom field and brackets
denote repeated directional evaluation. In
$\mathbb E W_2-\tfrac12\mathbb E W_1^2$ the expectations
are over both types of internal variables. The separate
mean of $W_1$ vanishes. In particular the only new term
of degree at least four is minus half the link covariance
of the two external quadratic variations of $B_{\rm f}$.
The cross terms with its internal contractions contribute
to degree two or zero. The scalar terms involving both
$L$ and $B_{\rm f}$ are retained in this formula.
Taylor remainders cost $C_D \upsilon_i^{3/2}$, using up to
$2+3+1$ derivatives of $g_i$, $2+5+1$ of the classical cost
and $2+3+1$ of the moving reference. The Gaussian tails from
the taper are smaller. One can keep the pin normalizers
at their actual strengths in these coefficients. Their link
derivatives are uniformly bounded by \cite[Proposition \avn{ind:stat}]{Averaging}.
All derivatives here act on the whole sum before the mean.
In particular the term linear in the noises from $g_i$ is
identically zero on the magnetic field, including its two
magnetic derivatives. Its only contribution is the scalar
$\Tr G_{i:j}g_i''/2$. No second derivative of the coordinate
map contributes because the force vanishes. The remaining
order two terms differ by at most $C_D \delta_i$ before multiplication
by $\upsilon_i$. Indeed they are finite row products of the common
link coefficients and the spinor coefficients, means and
covariances. The latter differ by $O(\delta_i)$ through the
required order by \eqref{mt:hyp} and the inverse identity.
For variations requiring more than four link derivatives
of the quadratic one may first remove $E_i$ as above.
For the second coefficient itself at most four are required
at the background, since it uses at most two link noises.
The contractions are of polynomially weighted rows at one.

The zero order change is the stationary spinor change.
Its linearization error about $K_i$ is $O(\delta_i^2)$ by the
bounded second differential for small $\delta_i$. For the finitely
many early packets where the massless starts need not be
close, use their separate uniform bounds and increase the
constant on $\theta^{2k}$. Ordinary changes of the spinor
pins from one are common and cost $O_D(\upsilon_i \delta_i)$ in this
difference. The last extra rescaling divides the quadratic
by $\rho_j$ and changes the scalar only by a constant.
These facts give \eqref{mt:r} to~\eqref{mt:d}.

The linear map of \eqref{mt:r} contracts in an equivalent
magnetic coefficient norm. At order zero each of at least
four external rows costs $C r^{-3/2}$ and the sum over
preimages costs $r^4$. Contracted legs are paid as in
Lemma~\ref{mt:local}. At order $l=1,2$ the highest coefficient
on the right has the additional factor $r^{-2l}$ from the
background. Differentiating phases or means costs lower
orders only. Polynomial losses in these terms are absorbed
by using successively smaller rates, then smaller weights
on the higher orders. The triangular estimate proves the
contraction. As $R_0=0$,
\begin{equation}\label{mt:small}
 \sum_{i<I}(\|R_i\|+\upsilon_i \delta_i+\upsilon_i^{3/2})
 \le C_D(B^{-1/2}+e/B),\qquad
 \sum_{i<I}\delta_i^2\le C+C_D(B^{-1}+e^2).
\end{equation}
Indeed $b_i\ge B+c(n-1-k)$ at entrances by \eqref{px:time}.
The last output is within a fixed drop of the floor.

\paragraph{The link trace.}
Define scalar functions $P_0=0$ and
\[
 P_j=\mathcal T_{i:j}P_i+(d_j-d_i)\mathsf C_j .
\]
Thus $c(P_i)=d_i$. The difference $\Delta g_i-P_i$ has
coefficient zero and norm through four at most $C \delta_i$
after a geometric convolution, by \eqref{mt:diffg} and
\cite[Proposition \avn{ind:transS}]{Averaging}. Its contribution in
\eqref{mt:d} is bounded by $C \upsilon_i \delta_i$, since two derivatives
of a Hessian require just four derivatives. It remains to
contract the Hessian of $P_i$.

For a single descent write $H,H'$ for the Hessians of
$\mathsf C_l,\mathsf C_{l+1}$ on the pair of magnetic fields.
Let $Q$ be the differential of the minimizing output of the
link pin and $N^{-1}$ its Hessian in the output. The quadratic
pin cost is the form of $N^{-1}$ on $y-Qx$, since the pin
minimum is zero for every $x$. Write $G$ for the inverse
of $H+Q^*N^{-1}Q$ in the tree section, extended by inclusion
and its transpose, and $P=GQ^*N^{-1}$ for the differential
of the classical section. By the gauge identities of
\cite[Section \avn{sec:indO}]{Averaging} one has
\begin{equation}\label{mt:schur}
 \begin{split}
 H'&=N^{-1}-N^{-1}QGQ^*N^{-1},\qquad HP=Q^*H',\\
 P^*HP&=H'-H'NH',\qquad HGH=H-Q^*H'Q .
 \end{split}
\end{equation}
Indeed gradients vanishing at the roots clear the trees
and are killed by both $H$ and $Q$. Thus the stationary
equation holds on all fine links. Multiplying it on the
left by $P^*$ gives the third identity. On the full space
$HG(H+Q^*N^{-1}Q)=H$ by the same clearing, proving the fourth.

Interpolate $P_i$ inside a packet solely by classical transport,
adding the increment times $\mathsf C_j$ only at its end.
Carry $d=d_i$ unchanged inside. Inductively its Hessian has
the form $dH+H U_l H$, starting with $U_0=0$. Since its
force vanishes, transport of a Hessian is multiplication
by $P^*$ and $P$. By \eqref{mt:schur} the recursion is
\[
 U_{l+1}=Q U_l Q^*-dN .
\]
Adding the increment at the end changes only $d$ in the
first term of the Hessian. The two traces satisfy, modulo
numbers independent of the field,
\begin{equation}\label{mt:tr}
 \Tr G(dH+HU_lH)=\Tr H U_l-\Tr H'U_{l+1}.
\end{equation}
In fact $\Tr GH$ is the dimension of the slots minus the
dimension of the output links plus $\Tr NH'$. Use the last
identity of \eqref{mt:schur} for the other term.
The packet trace is the sum of these traces. To see this
directly, sample the coarsest fluctuation first, substituting
at each descent its linear mean $P$ plus an independent
fluctuation of covariance $G$. Completion of the square
gives exactly the inverse packet Hessian. This proves the
assertion by taking the expectation of the bottom quadratic.

The traces on the right of \eqref{mt:tr} have bounded second
derivatives per site, uniformly in the number of steps.
Here is a useful choice of representatives. Discard from
$U$ terms having a covariant gradient on the left or its
transpose on the right. They disappear between the Hessians
and under the trace. They remain of this type after transport
because $Q d_{\rm f}=d_{\rm c}P_0$, with $P_0$ restriction to
roots. Subtract a coarse covariant gradient from $Q$ so that
at $z=0$ only the straight parallel segments remain, as in
\cite[Lemma \avn{ind:free}]{Averaging}. Explicitly use the average of the
initial arms as site potential, with the sign cancelling
the two end arms, transporting its arguments to the root.
This has fixed range. The absolute row sum of the straight
average is three. Its column sum is $3/81$, since a fine
bond belongs to three segments with offsets in the cell,
each with weight $1/81$. Thus on absolute row sums the
leading map costs $1/9$. A sufficiently small exponential
weight preserves strict contraction, since lengths shrink
by three up to fixed endpoint margins. In magnetic order
$l=1,2$ the highest input order has an extra $9^{-l}$.
The derivatives on the other factors and the phases cost
lower orders with polynomial weights. The same triangular
argument used for \eqref{mt:r} bounds $U$ by $C D$ in all
three orders. The pin term $N$ has bounded coefficients by
the local positive Hessian at the minimum. This proves the
trace bound. Consequently \eqref{mt:tr}, multiplied packet
by packet by $\upsilon_i/2$, sums to $O_D(B^{-1})$ by summation
by parts. Indeed $\sum |\upsilon_j-\upsilon_i|\le C_r\sum b_i^{-2}$
by \eqref{fw:drift}.

\paragraph{The spinor trace.}
The first jet of the flat part of $X_i$ will be denoted
$(m_i',q_i)$, with the prime distinguishing a difference of
constant coefficients from a link density. Put $h_0=0$ and
\begin{equation}\label{mt:split}
 h_j=r^{-1}h_i+A_r q_i,\qquad
 X_i=q_i K_i-h_i K_i^2+Z_i
\end{equation}
on magnetic coefficients. The reason for the second term
is the contact covariance of the spinor pin. For the
infinitesimal change $qK-hK^2$ one has
\begin{align}
 S_i'(K_i)(qK_i-hK_i^2)&=qK_j-(h/r+A_r q)K_j^2,\label{mt:spinS}\\
 \langle F_i'(K_i)(qK_i-hK_i^2)\rangle_2
 &=\tfrac h2\langle\Tr K_i\rangle_2
 -\tfrac{h/r+A_r q}2\langle\Tr K_j\rangle_2 .
 \label{mt:spinF}
\end{align}
Indeed if the bottom matrix is invertible its inverse varies
by $-qK_i^{-1}+h$. The top inverse is $A_r+Q_r K_i^{-1}Q_r^*$,
where the composed spinor mean satisfies $Q_rQ_r^*=1/r$
also at curved links. This proves \eqref{mt:spinS}.
The normalization is the quotient of the bottom and top
Pfaffians times a number, by integrating the top spinors.
Log differentiation gives \eqref{mt:spinF}, since the
traces of the identities are constant. These are identities
with only pinned inverses after simplification. They extend
by continuity on finite grids, first adding a small positive
constant. Alternatively use the same calculation with formal
inverses at positive constant in the cyclic trace per cell
and let the constant decrease to zero. The final expressions
and the differentials on the left have uniform exponential
rows by Lemma~\ref{mt:pivot}. This proves the identities
for the magnetic derivatives too.

We bound $\sum\|Z_i\|$. Denote the error
in \eqref{mt:x} by $B_i'$. The projection onto the constant
term there gives
\[
 m_j'=r m_i'+O(\|B_i'\|).
\]
The slope of the stationary image of a perturbation with
zero slope is $-2 A_r r$ times its constant by
Lemma~\ref{px:shape}. The extra rescaling in \eqref{mt:x}
is purely in the slope direction $K_j$. Thus
\[
 |q_j-q_i+(\rho_j-1)|\le C_r |m_i'|+C\|B_i'\|.
\]
Backward summation gives
$\sum_{i\le I}|m_i'|\le C(|m_I'|+\sum_{i<I}\|B_i'\|)$.
Here $|m_I'|\le C_D(e+B^{-1})$ by \eqref{mt:hyp}.
Subtract \eqref{mt:spinS} and the change in the slope.
The linear map on the remainder after removal of its constant
and slope is a contraction. In order zero this is the flat
two-difference estimate of Lemma~\ref{fw:twoleg}, since the
mean has the difference bound of Lemma~\ref{px:free}.
For positive magnetic order $l$ the two means and the
cell sum cost $Cr^{1-2l}$ on the highest input order.
Lower orders enter with bounded coefficients, so decrease
their relative successors' weights as before. The zero
order constant removed costs $C_r |m_i'|$. It follows that
\[
 \sum_{i\le I}\|Z_i\|
 \le C_r\left(\|Z_0\|+|m_I'|+\sum_{i<I}\|B_i'\|\right)
 \le C+C_D(e+B^{-1/2})
\]
by \eqref{mt:small}. The initial difference has bounded
magnetic coefficients by \eqref{IX:series} and finite range
of the Wilson term. The same bound holds for its contribution
and all the $Z_i$ contributions to \eqref{mt:d}, by the
bounded differential of the pinned log. The rest of the
spinor sum telescopes by \eqref{mt:spinF}. Its endpoint
is bounded since $|h_I|\le C\sup_{i<I}|q_i|$ and the two
slopes agree at the massless trees. Together with
\eqref{mt:small} and the link trace estimate this proves
the lemma.
\end{proof}

\subsection{Closing the prefix and reading the density}\label{mt:end}

\begin{proof}[Proof of Lemma~\ref{px:step}]
We use the preceding estimates simultaneously on all bare
masses reaching each end. In particular a comparison between
two masses at a previous end will use only the steps already
constructed. Work first with a bound $D$ on the incoming scalar
coefficients. Constants subscripted by $D$ may also depend
on the fixed ratio. We show how to choose $D$ independently
of the number of steps.

\paragraph{Reading a regular output.}
Here are consequences of \eqref{mt:regular} at any end already
obtained, including a trial output. For the long term
the blocks with their one-layer margins have diameter
$O(L_i|U|)$, so a sufficiently small exponential in this
diameter costs less than half its weight. For a core at $x$
evaluate on the link field folded at radii $d=1,2,\ldots$
about $x$, retaining legs inside the box. Use a fixed minimum
radius large enough for the chart. Keep whole short circles
with their signs. Use the actual term once the box contains
all its reads. Differences of successive evaluations have
absolute coefficient sums bounded by $C e^{-cd}$ times
the core bound, by agreement and the tails on missed legs.
Projection to legs in the box is equivariant, and one can
average the reflected extensions over gauges outside it.
The same construction works for a lifted row by summing its
images first in the short directions. The common regular
radius has the folding slack of Section~\ref{fw:coord}.
The cost of incidence at a site is at most $C(1+d)^4$.
For sums over degrees outside the supremum in \eqref{MX:norm}
use the spare leg radius in the substitution estimate of
Lemma~\ref{ct:substitution}, decreasing the final radius by
a fixed factor. It may be taken above any fixed required
radius by increasing the elementary leg allowance initially.

Apply this argument to $V_i,E_i$, and separately to
$A_i-[A_i(1)]_Y$, with $A_i(1)$ on the lift. In the last
case the differences also have row bound $C v^\sigma$
by Lemma~\ref{mt:pivot}, since folding does not increase the
face bound. Use the geometric mean with the exponential
tail and decrease $\sigma$. A path correction for averaging
the coordinate orders costs $C(1+d)^2v$ on a displacement
of length $d$, by commuting steps through faces. Thus for
the true logarithm
\begin{equation}\label{mt:read}
 \|V_i^{\rm true}\|\le C_D/b_i,\qquad
 \|D_i-[A_i(1)]_Y\|\le C_D(b_i^{-1}+v^\sigma).
\end{equation}
At zero use the regular series directly. The estimate has
no period error on the leading flat part. This is where
summation of $A_i$ from the lift matters.

On the even cubes of side $b_i+O(1)$ in Section~\ref{px:density}
unfolding the periodization of $A_i(1)$ with the specified
tie convention costs $Ce^{-c b_i}$ in a smaller exponential
row norm. Indeed every misassigned displacement and every
omitted image has original length at least half the side.
Translation averaging does not increase the maximum row
or column bound. Therefore
\begin{equation}\label{mt:T}
 \|T_i-A_i(1)\|_{\rm row}\le C_D/b_i,\qquad
 |\mu_i-a_i|\le C_D/b_i .
\end{equation}
For the second estimate apply \eqref{mt:read} on the actual
auxiliary periodic cube, where periodization preserves the
constant exactly. This argument does not require the side
of that cube to grow with $b_i$. A weighted row difference
on the lift gives the same order in \eqref{MX:norm} for
its transports, by summing over paths through an incident
site and decreasing the rate. This proves the first part
of (b). The trial stationary map on $A_i(1)$ differs from
$\mathcal S_r(A_i(1))$ by $O_D(1/b_i)$ in rows by
\eqref{fw:drift} and the inverse identity for the finitely
many pivots. In the same neighbourhood it is Lipschitz
in rows by that identity. Equations \eqref{mt:E} and
\eqref{mt:T} now give \eqref{px:defect}. The neighbourhood
will hold throughout the construction.

\paragraph{The ordinary reference.}
On the ordinary run there are two useful absolute bounds.
At a constructed end
\begin{equation}\label{mt:ordinary}
 |c(g_i^\circ)|\le C_0,\qquad
 |a_i(0,0)|+|\ell_i(0,0)-1|\le C_0/b_i
\end{equation}
with $C_0$ independent of $D$ for a floor large after $D$.
At zero these are the bare formulas. At $t=m=0$ the
density and every pin agree with those in Lemma~\ref{cm:step}(a),
since $\rho_l(0)=1$. This holds already at a trial end.
For $i>0$ the even cubes of side $N=b_i+O(1)$ start at
side $3^iN$ divisible by $q_0$. At level $l\le i$ their
log volume is $4\log N+(i-l)\log81$. By \eqref{px:time},
$\bar b_l\ge b_i+(i-l)\delta_G/2-O(1)$, and
$C_T\delta_G/2>\log81$. Thus the cubes lie in the range
of that lemma. We use \eqref{mt:read} on the separate
mass reading cube.

At one subtract the periodized $D_i^0$ from the quadratic.
By \eqref{fw:regb} the remaining rows with one displacement
moment cost $C/b_i$. Indeed sum the cores over their anchors.
For the long terms sum through the block of the first leg
and its neighbours. The block exponential pays the diameter
$O(L_i|U|)$. Unfolding the classical kernel costs $Ce^{-cN}$
in both moments as in \eqref{mt:T}. Its lifted value and
slope are zero and one. This proves the second assertion
on both cubes and hence for their interpolation.

For the first assertion compare the Hessian
in two links of the true scalar log at one in the two
presentations. The leading $\bar b_i\mathsf C_i$ is common.
After its removal the ordinary Hessian has bounded absolute
rows with two displacement moments, by (\avn{ind:smoothnorm}) of \cite{Averaging}
and \eqref{fw:long}, \eqref{fw:regb}. The long part of \eqref{mt:regular} costs
$C_D(1+L_i)^C b_i^{-P}$ in these moments by the same
block sum, hence at most one for a high enough floor.
Thus the uniform bound holds for the Hessian
of the new $g_i^\circ$ on this cube. Its moments agree with
the infinite ones up to $C_D e^{-c b_i}$ by agreement
through two and the row tails. For example split the anchor
sum at distance $b_i/8$ from the first link, then the second
link sum there at distance $b_i/4$. This proves the claim
by the constant curl formula of \cite[Lemma \avn{ind:coeflem}]{Averaging}.
Only this ordinary comparison and the ordinary pin estimates
use the run with chiral symmetry.

\paragraph{Induction in the mass coordinate.}
At zero $g_0=E_0=V_0=0$, $A_0=K_{0,t}+m$, $\mu_0=m$.
At subsequent entrances assume the construction through $i$
on all the surviving intervals. Use the proof of
Lemma~\ref{px:tangent} through $i$ only. Its cone proof and
the comparison \eqref{px:compare} need the small local error
on those packets, not a mass derivative of the density
bounds. They give positivity of the mass derivative and the
inequality \eqref{px:lipschitz} by summing the old insertions
on the two reading cubes as in Lemma~\ref{px:mass}.
For this use only the fixed small error in \eqref{px:cone}
and the positive lower bound after \eqref{px:true} are
needed. The improvement by an arbitrarily long last string
is unnecessary.

Apply Lemma~\ref{mt:local} at the trial output $j$ and
\eqref{mt:T}. The entrance ball for this application is
verified below starting at zero. Equations \eqref{px:trial}
and \eqref{px:choice} give
\begin{equation}\label{mt:rho}
 |\rho_j-1|\le C_D/b_i .
\end{equation}
To spell out the comparison, the trial slope at the entering
root differs from its entering slope by $O_D(1/b_i)$ by
\eqref{mt:T}, \eqref{px:defect} and Lemma~\ref{px:shape}.
For $i>0$ let $l=i-s$. At the root for $l$ the mass at $i$
is $O_D(1/b_l)$ by the already proved trial recursion and
$1/2<\rho_i<2$. Hence that root survives at $i$. The slope
there after the rescaling is precisely $p_i^{\rm lin}(0)$
for all $t$, by \eqref{CH:K}. Moving to the root at $i$
costs $O_D(1/b_i)$ by \eqref{px:lipschitz}. At $t=0$ the
massless bare point survives by \eqref{mt:ordinary} and
\eqref{mt:T}. These estimates and the initial slope one give
\eqref{mt:rho}, with denominator bounded away from zero.
The trial recursion at a preceding root used only the
factor two, so this estimate does not iterate the constant
in \eqref{mt:rho}.

The adjustment changes the external variable to
$\lambda/\sqrt{\rho_j}$ and multiplies the body by a positive
number independent of links, by \eqref{CH:K}. In particular
the estimates with the chosen pin follow by the same packet
proof. The scalar coefficient is unaffected. From
\eqref{px:mobius} and the adjusted defect,
\[
 \mu_j=F_r(\mu_i)+O_D(1/b_i).
\]
At entrances on this prefix, counting backwards from $i$,
\[
 |\mu_l|\le C_D/b_l+e(2/r)^{(i-l)/s},\qquad
 |\ell_l-1|\le C_D(1/b_l+|\mu_l|).
\]
The first follows by backward iteration as in \eqref{px:back},
the second by moving to the root and using the preceding
slope comparison with \eqref{mt:ordinary}. At the last output
the corresponding bound is $C_D(e+1/b_j)$ by the slope formula
and the trial defect. Thus the first jets of the combined
quadratics satisfy these bounds by \eqref{mt:T} and the
zero jets of $E$. All elementary intermediate jets have the
bounds with a fixed factor $C_r$ by the finite stationary
recursion. This verifies the small ball, including the step
out, for $e$ small and $B$ large. Iterating \eqref{mt:contract}
from the bare mass and adding \eqref{mt:bounds} gives exactly
\eqref{mt:hyp} with $I=j$ and some $\eta<1$. Indeed the
forward geometric sum of $1/b_l$ is bounded by $C/b_i$
and the backward mass bound is a geometric sequence increasing
toward the last end. This also proves the required small
$C^2$ neighbourhood by the two row moments.

There is a useful local version of this verification.
Stop the backward iteration at any entering end $i$ and
replace $e$ by $|\mu_i|$ there. The inequalities for earlier
masses follow from the same adjusted recursion. Thus
\[
 [A_i-K_{i,t}]_4\le C_D(1/b_i+|\mu_i|).
\]
In particular the spinor comparison in Lemma~\ref{ct:slots}
has the required limiting convention at the next packet.
The link comparison there is unchanged since the classical
action and pins are common and $\bar b_i/b_i\to1$. This
establishes the small error for the tangent argument at the
new end without using that argument at the new end.
For any fixed multiple of the length, apply the proof of
Lemma~\ref{mt:local} directly from its entrance using the
same raw kernels. At internal ends the differences of
stationary references now include the additions of
Lemma~\ref{mt:local}, of size $O_D(1/b_l)$, treated as
quadratic increments in Lemma~\ref{ct:substitution}. The
fixed number of these changes leaves all its estimates
unchanged with constants for the longer packet. The same
argument gives the limit when the maximum entering mass
tends to zero. Lemma~\ref{ct:canonical} identifies the sums
for any subdivision. The comparison with the massless flat
law uses Lemma~\ref{px:free} throughout.

We can now impose the scalar bound. By Lemma~\ref{mt:drift}
and \eqref{mt:ordinary} the last coefficient is at most
$C_0+C+C_D(e+B^{-1/2})$. Choose $D>2(C_0+C+1)$ after the
fixed length, then the norm bounds of Lemma~\ref{mt:local},
the side floor, $e$ sufficiently small and $B$ sufficiently
large. This closes the bound even at a first possible exit.
All estimates needed for \eqref{px:cone} at the new end are
now available. Apply that argument and \eqref{px:true}
to get strict increase there. For $B$ large after $e$ the
endpoint values of $\mu_j$ lie beyond $\pm 2e$ on the two
sides, by the adjusted recursion. This proves the interval
and root properties for the next entrance. These operations
start with the bare interval $[-e,e]$. They prove the claimed
induction, including the trial assertion before each adjustment.

\paragraph{The constants of the integral.}
It remains to identify a common vacuum normalization and
prove the bounds on its field dependence. In a packet
subtract the incoming log body at one. Divide the resulting
log body at one by the number of output sites. Its value
differs from a common number $d_{i:j}$ by at most
$C_r e^{-c n_j}$, where $n_j$ is the shortest output side.
Indeed all common terms in the regular log at one agree
until a read reaches distance $c n_j$, by the construction
of Lemma~\ref{mt:local}. Longer witnesses are paid by the
long weight, and for the cores use exponential agreement
after summing over preimages. The classical centre at one is the
identity also after folding, and every classical cost there
is zero. The terms proportional to $\log\bar b_i$ from
the Gaussian dimension and the pin normalizers are common
per site. The remaining determinants have the bounded
row variation proved there. Thus the error bound has no
strength prefactor. The common number is equivalently the
limit on growing cubes. Each $d_{i:j}$ includes the constant
of the last spinor rescaling.

Use $E_0=0$ and $E_j=E_i+3^{-4j}d_{i:j}$ for the number in
\eqref{px:body}. Since $n_l=3^{j-l}n_j$ on a fixed run,
\[
 |\log p_j(1)-E_j V_x|\le
 C_r V_j^{\rm sites}\sum_{l\le j}3^{4(j-l)}
                      e^{-c3^{j-l}n_j}\le C_r V_j^{\rm sites}.
\]
Equation \eqref{mt:regular} and the bounded scalar remainder
give the same error for $\log p_j(Y)+\bar b_j\mathsf C_j(Y)$.
For the classical action we have
$cW\le\mathsf C_j\le CW$ by \cite[Theorem \avn{ind:run}]{Averaging}.
To remove the finite side error in that theorem repeat the
field on arbitrary multiple covers. The classical descent
repeats by uniqueness in the section at every step, and
the initial Wilson cost and all pin costs repeat exactly.
Divide by the number of copies and let it tend to infinity.
This proves \eqref{px:body}. Normalize $m_j$ to have value
$p_j(1)$ at one for the comparison of the two bodies. The
volume estimate of Lemma~\ref{mt:positive} gives the claimed
log ratio. The price estimates use ratios before this
normalization.

\paragraph{Continuity.}
At fixed depth and finite volume the raw integral has
coefficients polynomial in $t,m$ at the bare end. The
measurable choices of filling and the transport draws are
fixed independently of these parameters. On a compact
parameter neighbourhood the pin factors are continuous in
their parameters with bounded coefficients by
\cite[Proposition \avn{ind:K}]{Averaging} and \eqref{CH:K}. Dominated
convergence gives continuity of the integrations, including
ones paired with fixed bounded measurable local coefficients.
The positive regular body permits division. The linear
interpolation of the two even sides agrees at their common
endpoint. Strict increase and the strict endpoint inequalities
give continuity of each new root, also one-sided at a strength
boundary. Equation \eqref{px:choice} therefore continues
the induction on continuous pins.

Locally keep the divisions, cut radii and support conventions
fixed with their slack in the estimates. The physical tests
of old roughness and all raw choices then have fixed arguments
when the raw links are held. The smooth chart tapers and
the matrix inversions in Lemma~\ref{mt:local} are continuous.
The estimates of Lemma~\ref{ct:gas} are summable uniformly
in this neighbourhood, so its integrated linear images on
the carried columns are continuous by truncation and dominated
convergence. Common refinements of reads are allowed since
only their upper bounds enter. On intersections of conventions
the summed regular multiplier is the same ratio of finite
integrals by \eqref{ct:log}. This proves (c) and completes
the proof.
\end{proof}

\end{document}